\documentclass[11pt]{article}
\usepackage[backend=biber,bibencoding=utf8,texencoding=ascii,style=alphabetic,sorting=nyt,maxbibnames=99,
  maxalphanames=4,minalphanames=3,doi=false,url=false,eprint=false,isbn=false]{biblatex}
\DeclareLabelalphaTemplate{%
  \labelelement{%
    \field[final]{shorthand}
    \field[strwidth=3,strside=left,ifnames=1]{labelname}
    \field[strwidth=1,strside=left]{labelname}}
  \labelelement{\field{year}}}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,top=1.02in,bottom=1.07in,left=1.16in,right=1.16in,
            headheight=15pt,headsep=14pt,footskip=28pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{microtype,enumitem,array,booktabs,graphicx,placeins}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta,calc,positioning,decorations.pathreplacing}
\definecolor{ink}{HTML}{143553}
\definecolor{accent}{HTML}{086C68}
\definecolor{rust}{HTML}{9B462B}
\usepackage[unicode,bookmarksnumbered=true,bookmarksdepth=3,colorlinks=true,linkcolor=ink,
            citecolor=accent,urlcolor=accent,pdfdisplaydoctitle=true]{hyperref}
\usepackage{aliascnt}
\usepackage[capitalize,noabbrev,nameinlink]{cleveref}

\usepackage{fancyhdr}
\newcommand{\shorttitle}{}
\newtheorem{theorem}{Theorem}[section]
\newcommand{\sharedtheorem}[2]{%
  \newaliascnt{#1}{theorem}%
  \newtheorem{#1}[#1]{#2}%
  \aliascntresetthe{#1}}
\sharedtheorem{lemma}{Lemma}
\sharedtheorem{corollary}{Corollary}
\sharedtheorem{proposition}{Proposition}
\sharedtheorem{claim}{Claim}
\newtheorem{stepclaim}{Claim}[section]

\crefname{stepclaim}{Claim}{Claims}
\Crefname{stepclaim}{Claim}{Claims}
\sharedtheorem{observation}{Observation}
\theoremstyle{definition}
\sharedtheorem{definition}{Definition}
\sharedtheorem{example}{Example}
\theoremstyle{remark}
\sharedtheorem{remark}{Remark}
\crefname{observation}{Observation}{Observations}
\crefname{claim}{Claim}{Claims}
\crefname{example}{Example}{Examples}
\crefname{definition}{Definition}{Definitions}
\crefname{remark}{Remark}{Remarks}
\newcommand{\titlekeywords}[2]{%
  \par\medskip\noindent\textbf{Keywords:} #1\par
  \noindent\textbf{MSC 2020:} #2\par}

\newcommand{\statementspace}[1][2.7]{%
  \par
  \ifdim\pagegoal<\maxdimen
    \ifdim\pagetotal<\pagegoal
      \ifdim\dimexpr\pagegoal-\pagetotal\relax<#1\baselineskip
        \newpage
      \fi
    \fi
  \fi}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\F}{\mathbb{F}}

\DeclarePairedDelimiter{\abs}{\lvert}{\rvert}
\DeclarePairedDelimiter{\norm}{\lVert}{\rVert}
\DeclarePairedDelimiter{\set}{\lbrace}{\rbrace}
\setlist[enumerate]{leftmargin=*}
\setlist[itemize]{leftmargin=*}
\setlist{topsep=4pt,partopsep=0pt,itemsep=3pt,parsep=1pt}
\allowdisplaybreaks[1]
\date{}
\author{}

\makeatletter
\renewcommand{\@maketitle}{%
  \newpage\null\vskip .7em%
  \begin{center}%
    {\LARGE\color{ink}\@title\par}%
    \ifx\@author\@empty\else
      \vskip 1em{\large\begin{tabular}[t]{c}\@author\end{tabular}\par}%
    \fi
    \ifx\@date\@empty\else\vskip .75em{\large\@date\par}\fi
  \end{center}\par\vskip .55em}
\newcommand{\articlecontents}{%
  \begingroup
    \setcounter{tocdepth}{1}%
    \small
    \renewcommand*\l@section[2]{%
      \@dottedtocline{1}{0em}{2em}{##1}{##2}}%
    \tableofcontents
  \endgroup}
\makeatother

\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\sign}{sign}
\DeclareMathOperator{\col}{col}
\DeclareMathOperator{\row}{row}
\DeclareMathOperator{\bw}{bw}

\DeclareMathOperator{\im}{im}
\newcommand{\mur}{\mu}                 
\newcommand{\Lz}{L_{\Z}}               
\newcommand{\bin}[1]{#1_{2}}           
\newcommand{\dist}{d}                  
\newcommand{\dreg}{\delta}             
\newcommand{\conn}{\operatorname{conn}} 
\newcommand{\proj}[2]{#1|#2}           
\newcommand{\sect}[2]{#1[#2]}          
\newcommand{\layers}{\kappa}           
\newcommand{\T}{^{\mathsf T}}          
\newcommand{\dsym}{\tilde d}           
\newcommand{\sdreg}{\tilde\delta}      
\newcommand{\ev}{\mathcal{E}}          
\newcommand{\allow}{\mathfrak A}        
\newcommand{\cut}{\operatorname{cut}}  
\newcommand{\cyc}{\operatorname{Cyc}}  
\newcommand{\cycd}{\operatorname{dif}} 
\newcommand{\grad}{\nabla_{\Q}}        
\newcommand{\grid}{\operatorname{grid}}
\newcommand{\wall}{\operatorname{wall}}
\newcommand{\dwall}{\operatorname{dwall}}
\newcommand{\rowtwo}{\operatorname{row}_2}
\newcommand{\ones}{\mathbf{1}}         
\newcommand{\pack}{\operatorname{pk}}  
\newcommand{\spr}{\operatorname{spr}}  
\newcommand{\pw}{\operatorname{pw}}    
\newcommand{\spd}{\operatorname{sp}}   
\newcommand{\lmd}{\operatorname{lam}}  
\newcommand{\Att}{\mathcal{V}}         
\newcommand{\defect}{\upsilon}         
\newcommand{\Id}{\mathrm{Id}}          
\newcommand{\lk}{\operatorname{lk}}    
\theoremstyle{plain}
\newtheorem{tooltheorem}{Theorem}

\crefname{tooltheorem}{Theorem}{Theorems}
\Crefname{tooltheorem}{Theorem}{Theorems}

\theoremstyle{definition}
\newtheorem{question}{Question}[section]
\crefname{question}{Question}{Questions}
\Crefname{question}{Question}{Questions}
\renewcommand{\shorttitle}{$\Delta$-modular integer programming}
\hypersetup{pdftitle={A Strongly Polynomial Algorithm for Δ-Modular Integer Programming}}
\title{A Strongly Polynomial Algorithm for\\$\Delta$-Modular Integer Programming}
\author{%
  \begin{tabular}[t]{c}Jonathan Bodine\\ \normalsize\texttt{jonathan.m.bodine@berkeley.edu}\end{tabular}
  \qquad
  \begin{tabular}[t]{c}Phillip Kerger\\ \normalsize\texttt{kerger@berkeley.edu}\end{tabular}
  \\[0.8em]
  \normalsize Department of Industrial Engineering and Operations Research\\
  \normalsize University of California, Berkeley}
\hypersetup{pdfauthor={Jonathan Bodine, Phillip Kerger}}

\begin{document}
\maketitle
\vspace{-.75em}
\begin{abstract}
Fix an integer $\Delta \ge 1$. A matrix $A \in \Z^{m \times n}$ of full column rank is \emph{$\Delta$-modular} if every $n \times n$ submatrix of $A$ has determinant of absolute value at most $\Delta$. Whether integer programs for fixed $\Delta$ are solvable in polynomial time has been a longstanding open question, which we resolve fully in this paper. Specifically, we prove that for every fixed $\Delta \ge 1$, the integer linear program
\[
  \max\bigl\{c^\top x : Ax \le b,\ x \in \Z^n\bigr\}
\]
over all $\Delta$-modular matrices $A \in \Z^{m \times n}$ and integral vectors $b \in \Z^m$, $c \in \Z^n$ admits a deterministic strongly polynomial time algorithm. Passing to row values $y = Ax$ reduces this task to linear optimization over an integer box intersected with a rational affine subspace and a congruence constraint in a finite abelian group of bounded order. We solve this problem in strongly polynomial time when the underlying space has an integral basis whose maximal minors are bounded in absolute value. Our proof establishes the existence of such an algorithm for every fixed choice of parameter bounds, but does not give explicit bounds on its running time as a function of these parameters.

Our result extends to matrices of arbitrary rank when the minors of order $\operatorname{rank} A$
satisfy the same bound. We also allow rational objectives and a congruence constraint
in a finite abelian group of bounded order.

The key structural insight is that reducing the integer vectors in the underlying space
modulo two gives a binary space that differs from the binary row space of a totally
unimodular matrix by only a bounded number of dimensions. We use this structure to
reduce the optimization problem to a collection of totally unimodular blocks coupled
through a signed graph, together with a bounded number of additional linear equations.
We first relax these equations to congruences and then find the smallest modulus
for which an affine upper bound on the objective in terms of the equation residuals
certifies the exact optimum or infeasibility.
\titlekeywords{integer programming, $\Delta$-modular matrices, bounded
subdeterminants, total unimodularity, regular matroids, strongly polynomial
algorithms}{90C10 (primary); 90C27, 05B35, 68Q25 (secondary)}
\end{abstract}

\clearpage
\articlecontents
\part{Results and their proof from three tools}\label{part:I}
\section{Introduction}\label{sec:intro}

\subsection{The \texorpdfstring{$\Delta$}{Delta}-modular integer programming problem}

A matrix $A \in \Z^{m \times n}$ of full column rank is called \emph{$\Delta$-modular} (for a positive integer $\Delta$) if every $n \times n$ submatrix of $A$ has determinant of absolute value at most $\Delta$. Given such a matrix $A$ together with $b \in \Z^m$ and $c \in \Z^n$, we consider the integer linear program
\begin{equation}
\label{eq:intro:ip}
  \max\bigl\{c^\top x : Ax \le b,\ x \in \Z^n\bigr\}.
\end{equation}
When $\Delta=1$, every nonsingular $n\times n$ row submatrix $A_I$ is unimodular.
After the change of variables $x'=A_Ix$, the constraint matrix $AA_I^{-1}$ is
\emph{totally unimodular} (TU), meaning that all its square minors belong to $\{0,1,-1\}$.
Indeed, the rows indexed by $I$ form an identity matrix, so any nonzero minor can be
completed, up to sign, to a maximal minor by adjoining unit rows. The Hoffman--Kruskal
theorem~\cite[Corollary~19.2a]{Schrijver} gives integrality for every integral right-hand side.
Thus \eqref{eq:intro:ip} reduces to a linear program with small matrix entries, solvable in
strongly polynomial time by Tardos's algorithm~\cite{Tardos}.

Beyond the unimodular case, the complexity of \eqref{eq:intro:ip} for fixed $\Delta\ge2$
has been a central open problem in integer programming and polyhedral combinatorics.
The question goes back at least to Shevchenko, as recounted in
\cite[Section~1]{Kober} and \cite[Section~1]{FGHKKOSW}.
N\"agele, N\"obel, Santiago, and Zenklusen state the optimization conjecture
in \cite[Conjecture~1]{NNSZ}. We resolve it for every fixed $\Delta$.

In fact, we allow $c\in\Q^n$ and $A$ of arbitrary rank $s$. We then bound the
\emph{rank-order minors}, the determinants of the $s\times s$ submatrices of $A$.
Write $\Delta(A)$ for their largest absolute value, with the empty determinant equal to one.
For full column rank these are the maximal minors in the definition above.

The difficulty is already visible in the strictly $\Delta$-modular case,
in which $A$ has full column rank and every nonzero maximal minor has absolute
value~$\Delta$. Choosing a set $I$ of $n$ rows with $A_I$ nonsingular and substituting
$z=A_Ix$ turns $A$ into the TU matrix $AA_I^{-1}$, and integrality of $x$ becomes
the condition that $z$ lies in the lattice $A_I\Z^n$. This is a constraint in the
group $\Z^n/A_I\Z^n$ of order $\Delta$, a device that goes back to Gomory's group
relaxation \cite[Section~24.2]{Schrijver}; see also \cite[Lemmas~3
and~8]{NNSZ}. For general $A$, after treating the free directions $\ker A$
(\cref{sec:main:ip} and \cite[Lemma~H.1]{GroupIP}), the substitution
$y=Ax$ moves the problem to the
column space $L=\col A$, where one maximizes over the integral points $y$ of $L$ with
$y\le b$. Integrality of $x$ is again a constraint in a group of order at most
$\Delta$ \cite[Lemma~11.1]{GroupIP}. The space $L$ need not be the kernel of any
TU matrix. What it retains is that the maximal minors of an integral basis of
$L$, divided by their greatest common divisor, are at most $\Delta$ in absolute value. We prove a statement about all rational spaces
with this property (\cref{thm:box}), from which \cref{thm:main} follows.

\subsection{Prior work}\label{sec:intro:prior}

\paragraph{Bounded subdeterminants.}
Veselov and Chirkov~\cite{VC} gave a polynomial-time
feasibility algorithm for $\Delta(A)\le2$ and full column rank, and an optimization algorithm when in addition every
maximal minor is nonzero \cite[Theorem~5]{VC}. Artmann, Weismantel, and
Zenklusen~\cite[Theorem~1.1]{AWZ} solved the optimization problem in strongly
polynomial time (see also Artmann's thesis~\cite{Artmann}). For every fixed
$\Delta$, Artmann et al.~\cite{AEGOVW} solved the nondegenerate case, in which
every maximal minor is nonzero. For strictly $\Delta$-modular matrices,
N\"agele, Santiago, and Zenklusen~\cite{NSZ} gave a randomized feasibility
algorithm for $\Delta=3$, and N\"agele, N\"obel, Santiago, and
Zenklusen~\cite[Theorem~4]{NNSZ} one for $\Delta=4$. The latter conjectured
that strictly $\Delta$-modular programs are polynomial for every fixed
$\Delta$ \cite[Conjecture~2]{NNSZ}.

A second line of work bounds the minors of all orders, that is, assumes that
$A$ is totally $\Delta$-modular, and adds a structural hypothesis. Fiorini, Joret, Weltge, and
Yuditsky~\cite[Theorem~1]{FJWY} solved the case of at most two nonzeros per
row in strongly polynomial time, and observed that two nonzeros per column
reduce to $b$-matching. Kober~\cite[Theorem~4]{Kober} allowed two nonzeros
per row after deleting a bounded number of rows and columns. Aprile et
al.~\cite[Theorem~1]{Aprile} solved the case in which deleting a bounded number of
rows and columns leaves the transpose of a network matrix. Fiorini et
al.~\cite{FGHKKOSW} study classical combinatorial problems through the
subdeterminants of their standard formulations. Polyhedral descriptions face
obstructions even for congruence-constrained matching: Jia, Svensson, and
Yuan~\cite[Theorem~1.2]{JSY} proved an exponential lower bound on the
extension complexity, and N\"agele, N\"obel, and Zenklusen~\cite[Theorem~1]{NNZ}
showed that facets with large coefficients are needed in the original
variables. N\"agele, Sudakov, and Zenklusen~\cite[Theorem~1.1]{NSuZ} minimize a submodular function over a lattice of sets
under a congruence on the cardinality modulo a fixed prime power, in time polynomial in the size of the ground set
with an exponent linear in the modulus.

\paragraph{Recent work leading to this result.}
Two tools used in our proof come from recent work by Bodine and Kerger, who also settled the trimodular case.
\begin{itemize}
\item \emph{Congruence-constrained submodular minimization.}
In \cite{CongruencySFM} they give a deterministic strongly polynomial algorithm for
minimizing a submodular function over a family of sets closed under union and intersection,
subject to a constraint in any fixed finite abelian group. This extends the prime-power
result of \cite{NSuZ} to arbitrary fixed moduli.
\item \emph{Group constraints on TU and structured $\Delta$-modular programs.}
Combining this algorithm with Seymour's decomposition of regular
matroids~\cite{Seymour}, they optimize over TU systems with a group constraint
\cite[Theorem~1.1]{GroupIP}. They also handle strictly $\Delta$-modular matrices for
every fixed $\Delta$, settling Conjecture~2 of \cite{NNSZ}, and matrices whose row
matroid becomes regular after deleting a set of rows of bounded rank
\cite[Theorems~1.4 and~1.5]{GroupIP}. Other applications include uniformly dilated
trimodular polyhedra and, under bounds on minors of all orders, matrices made TU by
deleting boundedly many rows and columns \cite[Theorem~1.8 and Corollary~1.7]{GroupIP}.
\item \emph{Trimodular integer programming.}
Their algorithm handles $\Delta(A)\le3$ without a
matroid or dilation hypothesis \cite[Theorem~1.1]{Trimodular}. The general case $\Delta\ge4$ remained open.
\end{itemize}
\Cref{tab:intro:prior} summarizes the main comparisons.

\paragraph{Structure of $\Delta$-modular matrices.}
The structure of matrices with bounded minors has been studied through the
number of distinct columns. Lee, Paat, Stallknecht, and Xu~\cite{LPSX} gave
bounds polynomial in $\Delta$ and the rank $s$. Geelen, Nelson, and
Walsh~\cite[Theorem~2.2.4]{GNW} and Paat, Stallknecht, Walsh, and
Xu~\cite[Theorem~1.3]{PSWX} gave bounds quadratic in $s$ with a lower-order
term $c(\Delta)s$, the latter with $c$ polynomial in $\Delta$ for large rank. Oxley and Walsh~\cite{OxleyWalsh}
studied the matroids of bimodular matrices. Cook, Gerards, Schrijver, and Tardos~\cite[Theorem~1]{CGST} bound the
distance between linear and integer optima by the number of variables times the largest absolute subdeterminant of
$A$, with later developments by Eisenbrand and
Weismantel~\cite{EW}, Paat, Weismantel, and Weltge~\cite{PWW}, and Celaya,
Kuhlmann, Paat, and Weismantel~\cite{CKPW}. Gribanov et
al.~\cite{Gribanov} and Henk, Kuhlmann, and Weismantel~\cite{HKW} study further
consequences of bounded subdeterminants.

\subsection{Computation model and dependence on the parameters}\label{sec:model}

We use the arithmetic model of \cref{sec:prelim:model,app:model}, following
\cite[Appendix~D]{CongruencySFM} and \cite[Section~2.1 and Appendix~J]{GroupIP}.
\begin{itemize}
\item \textbf{Uniformity.} For each fixed choice of parameters, a single deterministic
program handles all dimensions $m,n\ge0$ and all inputs satisfying the stated hypotheses.
The bound on minors is a promise. The algorithm need not test it.
\item \textbf{Elementary operations.} Registers store exact rational numbers.
Addition, subtraction, multiplication, division by a nonzero number, comparison and integer
division with remainder each count as one numerical operation. For integers $a$ and $b>0$
the last operation returns $\lfloor a/b\rfloor$ and $a-b\lfloor a/b\rfloor$.
Loops may also run until a computed test fails. The charges for indices,
vectors and loops are detailed in \cref{app:model}.
\item \textbf{Strong polynomiality.} The total work is polynomial in the dimensions plus one,
independently of the magnitudes of the input numbers. Every stored number has binary
encoding length polynomial in the total encoding length of the input.
\end{itemize}

\paragraph{Dependence on $\Delta$.}
The proof establishes the existence of a program for each fixed parameter choice.
It does not compute all the constants needed to specify the program or bound the
degree of the polynomial as a function of $\Delta$. In particular, the proofs of
\cref{thm:near-regular,thm:box-opt} use existence bounds. One parameter can be
found during the computation. In \cref{sec:pricing} we test successive moduli
until an affine bound certifies the optimum or infeasibility of an exact system of equations.

\subsection{Main results}\label{sec:intro:results}

We state the results for maximization; minimization is the same after negating
the objective. A \emph{label constraint} is given by a finite abelian group $G$,
written additively and given by its addition table, labels $\gamma_j\in G$ on
the variables and a target $r\in G$; it requires
$\gamma^\top x=\sum_j x_j\gamma_j=r$. A fixed number of congruences with fixed
moduli is the case of a product of cyclic groups \cite[Section~1]{GroupIP}.

\statementspace[6]
\begin{theorem}[$\Delta$-modular integer programming]\label{thm:main}
Fix positive integers $\Delta$ and $g$. There is a deterministic strongly
polynomial algorithm for
\begin{equation}\label{eq:intro:labelled}
  \max\{c^\top x : Ax\le b,\ x\in\Z^n,\ \gamma^\top x=r\}
\end{equation}
where $A\in\Z^{m\times n}$ has all rank-order minors of absolute value at
most~$\Delta$, $b\in\Z^m$, $c\in\Q^n$, and $\gamma\in G^n$ and $r\in G$ for a
finite abelian group $G$ of order at most $g$. The algorithm reports
infeasibility, returns an optimal solution if the optimum is finite, or returns
a feasible point $x$ together with an integral direction $w\in\Z^n$ such that
$Aw\le0$, $c^\top w>0$, and $\gamma^\top w=0$.
\end{theorem}

Taking $G$ trivial gives \eqref{eq:intro:ip}, so \cref{thm:main} proves the
conjecture above, in particular Conjecture~1 of~\cite{NNSZ}, which concerns
full column rank. Integral bounds on the variables can be added as rows when the minors of all
orders are bounded, so the theorem also covers totally $\Delta$-modular
matrices and every class in \cref{tab:intro:prior}.

\paragraph{Formal verification.}
The integer programming result without the group constraint
has been formalized in Lean~4, including an extension to arbitrary rank and rational
data for the bounds and objective. The
\href{https://github.com/JonathanBodine/group-optimization/blob/main/lean/general-delta/PAPER.md}{index of formalized results}
links to the Lean statements and proofs. The source files include the statements in
\path{GeneralDeltaChallenges} and the proofs of \texttt{generalDelta}
and \texttt{fractionalSolvers} in \path{GeneralDeltaIP/Solution/Results.lean}.
They also treat regular approximation starting from integral generators
(\path{GeneralDeltaIP/RegularFromCap/Results.lean}).

\begin{table}[!tb]
\caption{Deterministic strongly polynomial optimization for
\eqref{eq:intro:ip}. The second column says which minors of $A$ are bounded by
a fixed $\Delta$: the maximal minors (full column rank), the rank-order minors,
or the minors of all orders. The last column says whether a label constraint
in a fixed finite abelian group may be added.}
\label{tab:intro:prior}
\medskip
\centering\small
\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.25\linewidth}
                   >{\raggedright\arraybackslash}p{.17\linewidth}
                   >{\raggedright\arraybackslash}p{.39\linewidth}
                   >{\raggedright\arraybackslash}p{.1\linewidth}@{}}
\toprule
Result & Bounded minors & Further hypothesis & Label\\
\midrule
\cite[Theorem~1.1]{AWZ} & Maximal & $\Delta=2$ & No\\
\cite[Theorem~1]{FJWY} & All orders & At most two nonzeros per row & No\\
\cite[Theorem~4]{Kober} & All orders & At most two nonzeros per row after
  deleting boundedly many rows and columns & No\\
\cite[Theorem~1]{Aprile} & All orders & Transpose of a network matrix after
  deleting boundedly many rows and columns & No\\
\cite[Theorem~1.4]{GroupIP} & Maximal & Every nonzero maximal minor has
  absolute value $\Delta$ & Yes\\
\cite[Theorem~1.5]{GroupIP} & Rank-order & Regular row matroid after
  deleting a set of rows of bounded rank & Yes\\
\cite[Corollary~1.7]{GroupIP} & All orders & TU after deleting boundedly many
  rows and columns & Yes\\
\cite[Theorem~1.8]{GroupIP} & Rank-order & $\Delta\le3$; right-hand side $tb'$
  with $b'$ integral and $t\ge2$ an integer & No\\
\cite[Theorem~1.1]{Trimodular} & Rank-order & $\Delta\le3$ & No\\
\Cref{thm:main} & Rank-order & None & Yes\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Spaces of bounded maximal-minor ratio.}
\Cref{thm:main} is a consequence of a statement about rational affine spaces.
Let $E$ be a finite ground set with $N=\abs{E}$ elements, and let
$L\le\Q^E$ be a rational subspace of dimension $s$. The \emph{maximal-minor ratio} $\mur(L)$ is the largest absolute value of an
$s\times s$ minor of an integral matrix whose $s$ columns form a basis of $L$,
divided by the greatest common divisor of these minors, with $\mur(0)=1$; this
is the parameter $\mur$ of \cite[Section~10]{GroupIP}. It does not
depend on the basis, and it equals the largest absolute maximal minor of a
basis of the lattice $\Lz=L\cap\Z^E$. For every $A$, $\mur(\col A)\le\Delta(A)$, with equality when $A$ has full
column rank and coprime maximal minors. The spaces with $\mur(L)=1$ are exactly the kernels of TU matrices. For
$y_0\in\Q^E$, bounds $\ell\in(\Z\cup\{-\infty\})^E$ and $u\in(\Z\cup\{+\infty\})^E$, a profit $p\in\Z^E$, and
a label constraint $\gamma\in G^E$, $r\in G$, consider
\begin{equation}\label{eq:intro:box}
  \max\{p^\top y : y\in(y_0+L)\cap\Z^E,\ \ell\le y\le u,\ \gamma^\top y=r\}.
\end{equation}
An \emph{improving direction} for a feasible point $y$ is an integral $w\in L$
with $p^\top w>0$ and $\gamma^\top w=0$ such that $y+tw$ is feasible for every
integer $t\ge0$.

\statementspace[6]
\begin{theorem}[Box problems at bounded maximal-minor ratio]\label{thm:box}
Fix positive integers $D$ and $g$. There is a deterministic strongly polynomial
algorithm that, given a rational subspace $L\le\Q^E$ with $\mur(L)\le D$, by an
integral basis or by integral equations, a point $y_0\in\Q^E$, bounds
$\ell\in(\Z\cup\{-\infty\})^E$ and $u\in(\Z\cup\{+\infty\})^E$, a profit $p\in\Z^E$, and labels
$\gamma\in G^E$ and a target $r\in G$ in a finite abelian group $G$ of order at
most $g$, solves \eqref{eq:intro:box}. It reports infeasibility, returns an
optimal solution if the optimum is finite, or returns a feasible point together
with an improving direction.
\end{theorem}

In the full-column-rank case the substitution is particularly simple.
For nonsingular $B=A_I$, a row-value vector $y\in\col A$ corresponds to the unique
$x=B^{-1}y_I$. Integrality of $x$ says exactly that $y_I$ represents zero in
$\Z^I/B\Z^n$, a group of order $|\det B|\le\Delta$. Multiplying the objective
$c^\top B^{-1}y_I$ by $|\det B|$ makes its coefficients integral when $c$ is integral.
\Cref{sec:main:ip} also handles rank deficiency and the original labels.

For $D=1$ this is optimization over a TU system with a label constraint
\cite[Theorem~1.1]{GroupIP}. The integer program \eqref{eq:intro:labelled} is the case
$L=\col A$ after the substitution $y=Ax$ (\cref{sec:main-proofs}).
Integer programs in standard form, $\max\{c^\top x: Ax=b,\ \ell\le x\le u,\ x\in\Z^n\}$ with rational $b$ and $c$, lower
bounds in $\Q\cup\set{-\infty}$ and upper bounds in $\Q\cup\set{+\infty}$, rounded inward, and integral $A$ whose
rank-order minors are at most $\Delta$ in absolute value, are the case $L=\ker A$, with or without a label
constraint. If $Ax=b$ has no rational solution, which Gaussian elimination detects, report infeasibility; otherwise
take for $y_0$ a rational solution found by elimination, and scale $c$ to an integral profit. Here $\mur(\ker A)=\mur(\row A)$ by
\cref{lem:prelim:lattice}(ii), and $\mur(\row A)=\mur(\col A^\top)\le\Delta(A^\top)=\Delta(A)$ by the bound above.

\paragraph{Spaces along a tree.}
The next theorem drops the global bound on $\mur(L)$ and asks only for bounded
$\mur$ on pieces arranged along a tree. For $S\subseteq E$ write $\proj LS$ for
the projection of $L$ to $\Q^S$ and $\sect LS=\{z|_S: z\in L,\ z|_{E\setminus S}=0\}$
for the section, and let $\conn_L(S)=\dim\proj LS-\dim\sect LS$; this is the
connectivity function of the matroid of $L$, and $\conn_L(S)=\conn_L(E\setminus S)$.
A \emph{circuit} of $L$ is a nonzero integral vector of $L$ with coprime entries
and inclusion-minimal support. Let $\mathcal T$ be a tree of maximum degree three
whose leaves correspond to the parts of a partition of $E$ into nonempty sets.
Deleting an edge of $\mathcal T$ leaves two components, and the union of the
leaf parts of one of them is a \emph{shore} of that edge. The \emph{order} of
the edge is $\conn_L(S)$ for either of its shores $S$.

\statementspace[6]
\begin{theorem}[Spaces along a tree]\label{thm:tree}
Fix integers $D,g\ge1$ and $k\ge0$. Consider \eqref{eq:intro:box} for a rational
subspace $L\le\Q^E$, given by integral equations or by an integral basis, with no
bound on $\mur(L)$, together with a tree $\mathcal T$ as above such that every
leaf part $S$ satisfies $\mur(\sect LS)\le D$ and $\conn_L(S)\le k$. Let $W$ be
the largest width of the box if all bounds are finite, and otherwise let
$W=2(N+g)c_\infty$ for a supplied integer $c_\infty\ge1$ that bounds the absolute values of
the entries of every circuit of $L$. An instance with $\ell_e>u_e$ for some $e$ is infeasible and is rejected
first, so all widths are nonnegative.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For a shore $S$ let $\omega(S)$ be the largest number of classes modulo
  $\sect LS$ formed by the integral points of $\proj{(y_0+L)}S$ in a box on $S$
  of widths at most $W$. For a vertex $o$ of $\mathcal T$, let $B(o)$ be the
  largest of $1$ and the numbers $\omega(S)$, where $S$ runs over the shores on the
  side away from $o$ of all edges of $\mathcal T$, and let $B$ be the minimum
  of $B(o)$ over all vertices $o$. Then \eqref{eq:intro:box} is solved, with
  the outcomes of \cref{thm:box}, in a number of operations polynomial in $N$, $W$, $B$, the number of vertices of
  $\mathcal T$ and the number of given equations or basis vectors, without being given $B$
  or a vertex attaining it.
\item If every edge of $\mathcal T$ has order at most $k$, and one shore $S$ of every edge
  has an integral matrix with kernel $\sect LS$ whose entries have absolute
  value at most $c_{\mathrm{eq}}$, then $B\le(1+Nc_{\mathrm{eq}}W)^k$.
\end{enumerate}
\end{theorem}

Two integral points of $\proj{(y_0+L)}S$ lie in the same class exactly when
they meet the equations that link $S$ to the rest of $E$ in the same way, so
$\omega(S)$ counts the interface values that the shore $S$ can present. If
$L$ is given as $\ker Q$ for an integral matrix $Q$ whose entries, and the entries of the
circuits of $L$, are at most $c_\infty$ in absolute value, then every section
$\sect LS$ is the kernel of the columns of $Q$ in $S$. So if every edge of the tree has order at most $k$, (ii)
applies with $c_{\mathrm{eq}}=c_\infty$. Once the box has been narrowed to width at most
$2(N+g)c_\infty$ by \cref{lem:prelim:circuitclip}, the number
of operations is polynomial in $N$, $c_\infty$, the number of rows of $Q$ and the number of vertices of $\mathcal T$.
With singleton leaves, every leaf
satisfies the hypotheses for all $D,k\ge1$. Then \cref{thm:tree} solves integer programs
$\max\{p^\top y: Qy=b,\ \ell\le y\le u,\ y\in\Z^E\}$ whose matroid has a
supplied branch decomposition of bounded width, within the same bound. If all bounds are finite, (ii) also applies
with $c_{\mathrm{eq}}$ the largest absolute value of an entry of $Q$, so the number of operations is polynomial in
$N$, $W$, $c_{\mathrm{eq}}$, the number of rows of $Q$ and the number of vertices of the decomposition; this
is the pseudo-polynomial case. The bound $c_\infty$ need not be polynomial in the entries of $Q$,
even at bounded width. The closest prior result is
that of Cunningham and Geelen~\cite{CunninghamGeelen}, who solve
$\max\{c^\top x: Ax=b,\ x\ge0,\ x\in\Z^n\}$ in pseudo-polynomial time when $A$
is nonnegative and its column matroid has bounded branch-width (\cref{sec:main:tree}). In \cref{thm:tree} the
leaves can be arbitrarily large parts, restricted only through $\mur$ and
$\conn_L$, and a label constraint is allowed.

\paragraph{Three tools.}
\Cref{thm:box} follows from three theorems, stated precisely in
\cref{sec:tools} and proved in Parts~II--IV. The
\emph{binary reduction} of $L$ is $\bin L=\Lz\bmod2$, a subspace of $\F_2^E$.
A binary space is \emph{regular} if it is the row space modulo~$2$ of a TU
matrix. The distance of two subspaces is
$\dist(U,V)=\max(\dim U,\dim V)-\dim(U\cap V)$. In a \emph{signed graph} each edge has a sign $+1$ or $-1$.
A cycle is \emph{unbalanced} if the product of the
signs of its edges is negative, in the terminology of Zaslavsky~\cite{Zaslavsky82}.

\medskip\noindent\textbf{Theorem~A} (Bounded distance to regularity of binary reductions;
stated in \cref{sec:tools}). \emph{For every $D\ge1$ there is a constant $C(D)$
such that, for every rational space $L$ with $\mur(L)\le D$, every coordinate minor of
$\bin L$ (a projection of a section, \cref{sec:prelim}) and of its orthogonal complement is within distance $C(D)$ of
a regular binary space. Given a binary basis of such a minor, a TU matrix whose
binary row space is within this distance is found in time polynomial in the number of coordinates.}

\medskip
In the language of matroid structure theory, the binary matroids of the
reductions $\bin L$ with $\mur(L)\le D$ are perturbations of bounded rank of
regular matroids, uniformly in their size. The bounds on the number of distinct columns above
concern the rational matroid of a $\Delta$-modular matrix and use structure
theory for minor-closed classes of matroids, at large rank or under high
connectivity. Theorem~A concerns the binary reduction and holds for every
space and all its coordinate minors, with no connectivity assumption.

\medskip\noindent\textbf{Theorem~B} (Approximation by TU blocks coupled through
a signed graph; stated in \cref{sec:tools}). \emph{Given an integral basis of a rational
space $L$ and any TU matrix with binary row space $V$, put
$\beta=\dist(\bin L,V)+\lfloor\log_2\mur(L)\rfloor$. One can construct in
polynomial time a rational space $R$ with $\dist(L,R)=O(\beta^2)$, whose
nonzero maximal minors, divided by their greatest common divisor, are in absolute value powers
of two at most $2^{O(\beta)}$. The space $R$ is a direct sum, on disjoint sets
of coordinates, of row spaces and kernels of matrices formed by TU blocks,
each attached to at most three vertices of a signed graph, together with
signed edges of that graph; at most $O(\beta)$ unbalanced cycles of the
signed graph are pairwise vertex-disjoint. At fixed $\mur(L)$ the construction is
strongly polynomial.}

\medskip
Some distance linear in $\beta$ is necessary: for the spaces of the example after \cref{thm:approx}, every space $R$
whose nonzero normalized maximal minors are powers of two in absolute value has $\dist(L,R)\ge\beta/4$. Given the TU matrix, the
construction is explicit, and the constants in the $O(\cdot)$ bounds are absolute. With Theorem~A, a suitable TU
matrix can be found, and so every space with $\mur(L)\le D$ is within distance
bounded in terms of $D$ of a space of this form, found in strongly polynomial
time (\cref{cor:near-signed}).

Here the \emph{terminals} of a block are the vertices through which it interacts
with other blocks. The \emph{link graph} joins every two terminals of each block,
using the signs specified in \cref{def:tools:system}. An \emph{independent} system
has linearly independent rows.

\medskip\noindent\textbf{Theorem~C} (Box optimization on TU blocks coupled through
a signed graph; stated in \cref{sec:tools}). \emph{Fix $D,g,h,q$. Let $R$ be the row
space or the kernel of an independent system of TU blocks coupled through a
signed graph whose link graph has at most $q$ vertex-disjoint unbalanced cycles,
and let $Z\subseteq R$ be a subspace of codimension at most $h$ with
$\mur(R),\mur(Z)\le D$. Given the system and an integral basis of $Z$, the
problem \eqref{eq:intro:box} on any rational translate of $Z$, with a label in a
group of order at most $g$, is solved in strongly polynomial time.}

\medskip
Two extreme cases of $R$ are the kernel of one TU matrix with no vertices,
where Theorem~C with $Z=R$ reduces to \cite[Theorem~1.1]{GroupIP}, and the row
space or kernel of a signed incidence matrix, in which every block is a single
column. Row spaces of signed incidence matrices are the column spaces of
matrices with at most two nonzeros per row, each $\pm1$, a special case of the
setting of Fiorini, Joret, Weltge, and Yuditsky~\cite{FJWY}.

\paragraph{Finding the least modulus.}
Theorem~C leads to a question about a finite set $X$ of integer points and a few
equations $Fy=t$. Suppose we can test membership in $X$ and optimize over $X$ with the equations imposed
only modulo $m$. When can this relaxation certify the optimum with equality imposed
over the integers? For a profit with ties broken, we seek an affine upper bound in
the residual $Fy-t$ that is tight at an exact optimizer. We also allow a certificate
of emptiness. Testing $m=1,2,\dots$ and keeping the best point seen at each value
of $Fy$ finds the least successful $m$ using at most $|FX|+m$ optimization calls
in total, where $FX=\{Fy:y\in X\}$. \Cref{prop:pricing} gives the precise statement
and \cref{sec:proof-c} proves the bound on $m$ for Theorem~C.
The next result gives a certificate for each entire slice of the box problem,
including when the two parts share a label constraint.

\statementspace[6]
\begin{corollary}[Least-modulus pricing for the box problem]\label{cor:box:pricing}
Under the assumptions of \cref{thm:box}, after the reduction to a finite box
of width at most $2(N+g)D$ in \cref{lem:prelim:clip}, the algorithm can partition
the remaining feasible set into polynomially many slices, each given by
\[
 X=\{y\in(v+R)\cap\Z^E:\ell\le y\le u,\ \gamma^\top y=r\},
 \qquad Wy=t.
\]
Here $\ell,u$ are the new bounds, $R$ is the approximating space of
\cref{sec:main:box}, and the number of rows and the absolute entries of
the integral matrix $W$ are bounded in terms of $D$. For the profit used
after this reduction, refined as in \eqref{eq:pricing:radix}, the algorithm
returns on each slice the least modulus $m$ and an exact price certificate
as in \cref{sec:pricing}, with $F=W$. The modulus is bounded in terms of
$D,g$ and the search uses at most $|WX|+m$ linear optimizations over
the congruence relaxations of the slice. The algorithm is strongly polynomial.
\end{corollary}
The proof in \cref{sec:product-prices} explains why a single modulus works
across the two parts.

\paragraph{Further results.}
Several steps are proved in a form that is more general than \cref{thm:box}
needs. Along any ordered partition $(E_1,\dots,E_t)$ of the coordinates, with $E_{\le j}=E_1\cup\dots\cup E_j$, at
most $2\lfloor\log_2\mur(L)\rfloor$ of the \emph{layers} $(\proj{\bin L}{E_{\le j}})[E_j]$ of $\bin L$ are nonregular
(the largest such number is the \emph{layer number}), and this bound is attained for
every power of two. No coordinate minor of $\bin L$ is a direct sum of
$\lfloor\log_2\mur(L)\rfloor+1$ summands, each the Fano plane or its dual
(\cref{sec:arith}). Binary spaces with boundedly many nonregular layers and a
large clique minor are within bounded distance of a space built from a graph by attaching pieces at no more than three vertices apiece (\cref{sec:cliques}). The normalized nonzero
maximal minors of TU blocks coupled through a signed graph are, in absolute value, exactly the
powers of two up to a bound given by packings of unbalanced cycles
(\cref{sec:signed}). Group-labeled potentials and flows with tables on signed
graphs with boundedly many vertex-disjoint unbalanced cycles in each component
are optimized in
strongly polynomial time, extending \cite[Theorems~6.1 and~9.1]{GroupIP} from
directed graphs (\cref{sec:potentials}). If a TU matrix has at most $q$
pairwise disjoint positive circuits (minimal nonempty supports of nonnegative kernel vectors), then every fractional
packing of positive circuits has weight bounded in terms of $q$ (\cref{thm:split:circuits}). For
incidence matrices of directed graphs the positive circuits are the directed
cycles, and the bound follows from Younger's conjecture, proved by Reed, Robertson, Seymour, and
Thomas~\cite[(1.3)]{RRST}, applied to the line digraph. For minimal directed cuts the precedent is the min--max
theorem of Lucchesi and Younger~\cite[Theorem~19.17]{KorteVygen}.

\subsection{Overview of the proof}\label{sec:intro:overview}

\Cref{fig:intro:plan} shows how the results depend on each other.
We reduce \cref{thm:main} to \cref{thm:box} as in \cite[Section~11]{GroupIP}. After we remove the
lineality space \cite[Lemma~H.1]{GroupIP}, the substitution $y=Ax$ moves the
problem to $L=\col A$, and integrality of $x$ joins the label constraint in one
group of order at most $\Delta g$ \cite[Lemma~11.1]{GroupIP}. Everything else
concerns a space $L$ with $\mur(L)\le D$.

\begin{figure}[!tb]
\centering
\begin{tikzpicture}[
  font=\small,
  block/.style={draw=ink, rounded corners=2pt, fill=ink!3, align=center,
               minimum height=1.05cm,text width=4.5cm,inner sep=3pt},
  part/.style={block,draw=accent,fill=accent!5},
  ext/.style={block,draw=ink!70,fill=white,dashed,text width=4.6cm},
  link/.style={draw=ink,semithick,-{Stealth[length=2mm]}}]
  \node[block] (A) at (0,0) {Theorem~A\\Binary approximation\\by a regular space\\Part~II, Sections~\ref{sec:arith}--\ref{sec:amalgam}};
  \node[block] (B) at (5.1,0) {Theorem~B\\Rational approximation\\by signed TU blocks\\Part~III, Section~\ref{sec:approx}};
  \node[block] (C) at (10.2,0) {Theorem~C\\Box optimization\\on structured spaces\\Part~IV, Sections~\ref{sec:signed}--\ref{sec:boxproof}};
  \node[ext,text width=4.5cm] (TUopt) at (5.1,2.38) {\cite{GroupIP}\\Decomposition and TU\\optimization with labels};
  \node[ext,text width=4.5cm] (SFM) at (10.2,2.38) {\cite{CongruencySFM}\\Submodular minimization\\with congruences};
  \node[block,draw=rust,fill=rust!5,text width=5.6cm] (box) at (5.1,-2.0)
    {\Cref{thm:box}: box problems\\at bounded $\mur$\\Section~\ref{sec:main-proofs}};
  \node[part] (main) at (1.6,-4.0) {\Cref{thm:main}: $\Delta$-modular\\integer programming\\Section~\ref{sec:main-proofs}};
  \node[part] (tree) at (8.6,-4.0) {\Cref{thm:tree}:\\spaces along a tree\\Section~\ref{sec:main-proofs}};
  \draw[link] (A) |- (box.west);
  \draw[link] (B) -- (box);
  \draw[link] (C) |- (box.east);
  \draw[link] (TUopt.south -| B.north) -- (B.north);
  \draw[link] (TUopt.south east) -- ++(.18,-.18) |- (8.85,1.29) -| ([xshift=-1cm]C.north);
  \draw[link] ([xshift=.5cm]SFM.south) -- ([xshift=.5cm]C.north);
  \draw[link] ([xshift=-1.2cm]box.south) -- (main.north);
  \draw[link] ([xshift=1.2cm]box.south) -- (tree.north);
\end{tikzpicture}
\caption{Dependencies among the main results. An arrow from one box to another
means that the second uses the first. Dashed boxes mark results used without proof.
\Cref{thm:main} also uses
\cite[Lemmas~11.1 and~H.1]{GroupIP}.}
\label{fig:intro:plan}
\end{figure}

\paragraph{Why bounded $\mur$ is close to total unimodularity.}
Total unimodularity reappears in the binary reduction $\bin L$. If every nonzero
maximal minor of a basis of $\Lz$ is odd, then reducing that basis modulo~$2$
keeps exactly the same sets of rows independent, that is, the same bases of the matroid of $L$ on $E$. The matroid of $L$ is then
representable over $\Q$ and over $\F_2$, so it is regular by a theorem of Tutte
\cite[Theorem~6.6.3]{Oxley}, and $\bin L$ is a regular binary space. In general
the $2$-adic valuations of the maximal minors spread over an interval of length
at most $\lfloor\log_2\mur(L)\rfloor$. When the coordinates are split into two
parts, the spreads of the projection to one part and of the section on the
other, together with the rank lost modulo~$2$, add up to at most the spread of
$L$. Since a piece without spread has a regular reduction, this bounds the
number of nonregular layers of $\bin L$ along any ordered partition of the coordinates by
$2\lfloor\log_2\mur(L)\rfloor$ (\cref{sec:arith}). Bounded distance to a regular space bounds the number of
nonregular layers (\cref{lem:arith:lipschitz}); whether the converse holds for every binary space is open
(\cref{q:binary-regular-distance}). Theorem~A bounds the distance for binary reductions of spaces of bounded $\mur$.

\paragraph{Theorem~A.}
Two preparations come first. Besides the layer bound, \cref{sec:arith} shows
that binary reduction commutes with orthogonal complements and that
$\mur(L^\perp)=\mur(L)$, so it suffices to bound the distance of $\bin L$ to a
regular space. \Cref{sec:dist} collects what bounded layer number gives: bounded distance at bounded branch-width,
and stability of large distance when pieces of connectivity at most two are
compressed. The proof uses the \emph{symmetric distance}
$\dsym(U,V)=\dim U+\dim V-2\dim(U\cap V)$, which lies between $\dist(U,V)$ and twice that distance.
Suppose the distance to regularity is unbounded and take the least $D$ for which this happens.
For each $n$ choose a space with $\mur(L)\le D$ on as few coordinates as possible
whose binary reduction has symmetric distance at least $n$ from every regular space. Along this sequence every cut of order $j$ has a shore of size
bounded in terms of $j$. Neither $\bin L$ nor $\bin L^\perp$
has a large clique minor, since a large clique would force a graph with small attached pieces and hence bounded distance. The grid theorem of Geelen, Gerards and
Whittle~\cite[Theorem~1.1]{GGWgrid} then gives growing grid minors, and bounded layer
number makes one of the two spaces project onto the cut spaces of growing
\emph{walls}, the brickwork graphs defined in \cref{sec:cliques}.
After passing to a smaller wall, still of growing order, the corresponding
projection over the rationals is the space of differences of vertex
potentials along the oriented edges (\cref{thm:cliques:ratwall}). Near a large square of the wall the space
becomes regular after a change of bounded rank.
Using the graph minor results of Robertson and Seymour~\cite{RST,GMXIII},
in particular \cite[(9.6), (9.7) and (8.6)]{GMXIII}, we compress the
surrounding pieces until any nonplanar attachments to the wall go to
a single vertex, called the \emph{apex}. A second compression isolates a
large planar region. Its two possible configurations, a \emph{deep disk}
and an \emph{apex grid}, are illustrated and defined in \cref{sec:disk}.
Across the cut between the inside and the outside of either configuration, the space or its dual
is within bounded distance of a space formed by joining two large-width pieces along a graph, which compression stability rules out (\cref{sec:amalgam}). A
recovery algorithm from \cref{sec:dist}, run with the bound just proved, finds
the TU matrix.

\paragraph{Theorem~B: from binary to rational.}
Theorem~B starts from a TU matrix whose binary row space is close to $\bin L$,
such as the one given by Theorem~A, and from its decomposition tree, given by Seymour's theorem in the signed form
of \cref{thm:dist:sumtree}, which extends \cite[Theorem~5.1]{GroupIP}. The proof follows the tree with a budget, the
\emph{defect}, which charges the symmetric distance between $\bin L$ and the binary row space of the TU matrix and
the rank that reduction modulo~$2$ can lose. At a cut of order at most two, either both sides
still differ from their TU counterparts, and we split there with a smaller
budget on each side, or we move towards the side that differs. Each halving of
$\mur$ pays for the rank lost modulo~$2$ when we project or take a section. At a
node where every branch equals its TU counterpart, each branch becomes a TU block attached at no
more than three terminals. The node itself, graphic up to duality (an $R_{10}$ node has bounded size), is replaced
by a signed incidence matrix at bounded distance (\cref{sec:approx}). Signed
incidence matrices have nonzero maximal minors that are powers of two up to sign, and a
bounded packing of unbalanced cycles keeps these powers bounded
(\cref{sec:signed}).

\paragraph{Theorem~C and the main theorems.}
On a space $R$ of TU blocks coupled through a signed graph, proximity
\cite[Corollary~E.4]{GroupIP} first restricts the problem to a box of
polynomial width, and every block is replaced by blocks with at most three terminals (\cref{sec:signed}). Each
block then contributes a table, which gives the best profit inside the block for each value at its terminals and
each label. It is computed by \cite[Theorem~1.1]{GroupIP}. These tables have an exchange property
that extends the splitting property of \cite[Definition~4.1]{GroupIP} (\cref{sec:three}). They are
combined by group-labeled potentials on the signed graph, for row spaces, or
by group-labeled bidirected flows, for kernels (\cref{sec:potentials}). This
extends the potential and flow algorithms of \cite[Theorems~6.1 and~9.1]{GroupIP} from directed graphs to
signed graphs with few disjoint unbalanced cycles. It uses a directed grid
theorem~\cite{KK} and labels of closed walks after bounded deletions
(\cref{sec:cycles}), transversals for polynomial tests that build on \cite{CongruencySFM}
(\cref{sec:transv}), and weighted stable sets in graphs with few disjoint odd
cycles, solved by Fiorini, Joret, Weltge, and Yuditsky~\cite[Theorem~2]{FJWY},
in a form with group-valued tables (\cref{sec:stable}). A subspace $Z$ of
bounded codimension is $R\cap\ker F$ for a few integral rows $F$. A splitting
and rounding theorem for TU matrices with a few extra rows (\cref{sec:split})
guarantees that some bounded modulus suffices to certify the exact equation
$Fy=\tau$ by optimizing with a congruence instead. We can absorb that congruence
into the label. The pricing algorithm finds the first modulus that works
(\cref{sec:pricing,sec:proof-c}).

For \cref{thm:box} we apply Theorems~A and~B to $L$ and group the factors of
$R$ into a row-space part $R^{\mathrm{row}}$ and a kernel part $R^{\ker}$. The vectors of $R^{\mathrm{row}}$, and
those of $R^{\ker}$, whose extension by zero lies in $L$ form subspaces $Z^{\mathrm{row}}$ and $Z^{\ker}$, and
$Z^{\mathrm{row}}\oplus Z^{\ker}$ has bounded codimension in $L$. On a box of polynomial width we enumerate the
values of the few equations that cut $Z^{\mathrm{row}}\oplus Z^{\ker}$ out of $L$. Each value
leaves a product of translates of $Z^{\mathrm{row}}$ and $Z^{\ker}$, which Theorem~C solves
independently for each way of splitting the label target. To obtain the single
certificate of \cref{cor:box:pricing} we combine the splitting arguments
before choosing a modulus (\cref{sec:product-prices}). For \cref{thm:tree},
a subtree keeps only its best solution for each label and each class of
interface values, and the leaves are solved by \cref{thm:box}
(\cref{sec:main-proofs}).

\paragraph{Organization.}
Part~I consists of this introduction, the preliminaries (\cref{sec:prelim}),
the precise statements of Theorems~A--C (\cref{sec:tools}), and the proofs of
\cref{thm:main,thm:box,thm:tree} from them (\cref{sec:main-proofs}); it can be
read alone. Part~II (Sections~\ref{sec:arith}--\ref{sec:amalgam}) proves
Theorem~A, Part~III (\cref{sec:approx}) proves Theorem~B, and Part~IV
(Sections~\ref{sec:signed}--\ref{sec:boxproof}) proves Theorem~C. \Cref{sec:intro:open} collects open questions and directions for further work.
The \hyperref[guide:appendices]{guide on page~\pageref*{guide:appendices}} links the
main results to their proofs and identifies where the proofs use prior work.
The full computation model appears in \cref{app:model}.


\section{Preliminaries}\label{sec:prelim}

This section fixes the notation for rational and binary spaces, collects the facts about the maximal-minor ratio
$\mur$ that all later parts use, and states the model of computation and the two proximity lemmas on which the
proofs in \cref{sec:main-proofs} and Part~IV rest.

\paragraph{Notation.}
Throughout, $E$ is a finite ground set and $N=|E|$. Vectors of $\Q^E$ are columns. A \emph{rational space} is a
subspace of $\Q^E$ and a \emph{binary space} is a subspace of $\F_2^E$. The following letters keep one meaning in all
four parts. Rational spaces are: $L$, the given space (with variants such as $L'$, $L''$, $\proj LS$, $\sect LS$; the subscript in $L_p$ denotes
reduction modulo a prime $p$, and $\bin L$ is the case $p=2$);
$R$, the space of TU blocks coupled through a signed graph in Theorems~B and~C; $Z$, a subspace of $R$ as in
Theorem~C; and $U$, any other rational space. Binary spaces are $V$ and its variants $V'$, $V''$, $V_i$, $\tilde
V$, $\bar V$. The box of the labeled box problem \eqref{eq:prelim:box} has bounds $\ell\le y\le u$ and width $W$; its
label constraint lies in a finite abelian group $G$ with $|G|\le g$, with labels $\gamma\in G^E$ and a target $r\in
G$. The letter $\Delta$ is reserved for the bound on the rank-order minors in \cref{thm:main}, and $D$ for a bound on
$\mur$. The
distance $\dist$ and the symmetric distance $\dsym$ of two spaces and the distance to regularity $\dreg$ are defined
below; the symmetric distance to regularity $\sdreg$ of Part~II is defined like $\dreg$ with $\dsym$ in place of
$\dist$. The connectivity is $\conn$, the maximal-minor ratio is $\mur$, and the layer number of Part~II is $\layers$. A
signed graph is $(H,\sigma)$, with vertex set $V(H)$ and edge set $E(H)$, and the signs at the two ends of an edge
are its end signs $\epsilon,\epsilon'$ (\cref{sec:tools}).

\subsection{Spaces, minors and distances}

A \emph{basis matrix} of a rational space $L$ is a matrix $\Phi\in\Q^{E\times\dim L}$ whose columns
form a basis of $L$. For an integral matrix $T$ we write $\rowtwo T\le\F_2^E$ for the row space of $T$ modulo~$2$.

For $S\subseteq E$ the \emph{projection} and the \emph{section} of $L$ are
\[
  \proj{L}{S}=\set{y|_S : y\in L}\subseteq\Q^S,\qquad
  \sect{L}{S}=\set{y|_S : y\in L,\ y_{E\setminus S}=0}\subseteq\Q^S .
\]
For the matroid of $L$ on $E$, represented by the rows of a basis matrix, they represent the deletion and the
contraction of $E\setminus S$. A \emph{coordinate minor} of $L$ is a space $\proj{(\sect{L}{E\setminus Y})}{X}$ with $X,Y\subseteq E$
disjoint: set the coordinates in $Y$ to zero, then project onto $X$. For $S\subseteq T\subseteq E$ both
$\sect{(\proj{L}{T})}{S}$ and $\proj{(\sect{L}{E\setminus(T\setminus S)})}{S}$ consist of the restrictions to $S$ of
the vectors of $L$ that vanish on $T\setminus S$, so they are equal; hence every sequence of projections and sections
yields a coordinate minor. The same definitions apply to binary spaces.

Orthogonal complements are taken with respect to the standard bilinear form, over $\Q$ or $\F_2$; in both cases
$\dim L^\perp=N-\dim L$. A vector $x\in\Q^S$ annihilates $\proj{L}{S}$ exactly when its extension by zeros
annihilates $L$, so
\begin{equation}\label{eq:prelim:dual}
  (\proj{L}{S})^\perp=\sect{(L^\perp)}{S},\qquad (\sect{L}{S})^\perp=\proj{(L^\perp)}{S},
\end{equation}
the second identity being the first one for $L^\perp$. The \emph{connectivity} of $S$ in $L$ is
$\conn_L(S)=\dim\proj{L}{S}-\dim\sect{L}{S}$. The projection of $L$ onto $E\setminus S$ has as kernel the vectors of
$L$ supported on $S$, so $\dim\sect{L}{S}=\dim L-\dim\proj{L}{E\setminus S}$ and
\[
  \conn_L(S)=\dim\proj{L}{S}+\dim\proj{L}{E\setminus S}-\dim L=\conn_L(E\setminus S),
\]
the connectivity function of the matroid of $L$. By \eqref{eq:prelim:dual},
$\conn_{L^\perp}(S)=(|S|-\dim\sect{L}{S})-(|S|-\dim\proj{L}{S})=\conn_L(S)$.

For two spaces $U,V$ on $E$ over the same field put
\[
  \dist(U,V)=\max(\dim U,\dim V)-\dim(U\cap V),\qquad
  \dsym(U,V)=\dim U+\dim V-2\dim(U\cap V).
\]
Thus $\dist(U,V)$ is the larger of the codimensions of $U\cap V$ in the two spaces, and
$\dist\le\dsym\le2\dist$.

\begin{lemma}[Distances]\label{lem:prelim:dist}
Let $U,V,V'$ be spaces on $E$ over the same field, and let $S\subseteq E$. Both $\dist$ and $\dsym$ satisfy the
triangle inequality, do not increase when both spaces are mapped by the same linear map (in particular under
projection to $S$) or replaced by their sections on $S$, and are unchanged when both spaces are replaced by their
orthogonal complements. For spaces $U,V$ on $E$ and $U',V'$ on a disjoint set $E'$, $\dist(U\oplus U',V\oplus V')\le\dist(U,V)+\dist(U',V')$, and likewise for $\dsym$.
\end{lemma}

\begin{proof}
Write $d_1,d_2,d_3$ for the dimensions of $U,V,V'$. Since $U\cap V$ and $V\cap V'$ lie in $V$,
$\dim(U\cap V')\ge\dim(U\cap V\cap V')\ge\dim(U\cap V)+\dim(V\cap V')-d_2$. With
$\max(d_1,d_3)+d_2\le\max(d_1,d_2)+\max(d_2,d_3)$ this gives the triangle inequality for $\dist$, and directly for $\dsym$. A
linear map $\psi$ induces a surjection $U/(U\cap V)\to\psi U/\psi(U\cap V)$, and
$\psi(U\cap V)\subseteq\psi U\cap\psi V$; hence
$\dim\psi U-\dim(\psi U\cap\psi V)\le d_1-\dim(U\cap V)$, and likewise with $U$ and $V$ exchanged, which
proves monotonicity for both distances. Since $U^\perp\cap V^\perp=(U+V)^\perp$ has dimension
$N-d_1-d_2+\dim(U\cap V)$, both distances are invariant under orthogonal complements. Sections are orthogonal
complements of projections of the complements by \eqref{eq:prelim:dual}, so they do not increase the distances
either. Finally, $(U\oplus U')\cap(V\oplus V')=(U\cap V)\oplus(U'\cap V')$, so the bound for direct sums follows
from $\max(d_1+d'_1,d_2+d'_2)\le\max(d_1,d_2)+\max(d'_1,d'_2)$, where $d'_1,d'_2$ are the
dimensions of $U',V'$, and $\dsym$ is even additive.
\end{proof}

A binary space is \emph{regular} if it equals $\rowtwo T$ for a TU matrix $T$, that is, an
integral matrix whose square submatrices all have determinant $0$ or $\pm1$. The \emph{distance to regularity} of a
binary space $V$ on $E$ is $\dreg(V)=\min\set{\dist(V,V'): V'\le\F_2^E\text{ regular}}$.

\begin{lemma}[Regular spaces]\label{lem:prelim:regular}
Orthogonal complements, projections and sections of regular binary spaces are regular. Consequently
$\dreg(V^\perp)=\dreg(V)$, $\dreg(\proj{V}{S})\le\dreg(V)$, $\dreg(\sect{V}{S})\le\dreg(V)$ and
$\abs{\dreg(V)-\dreg(V')}\le\dist(V,V')$ for binary spaces $V,V'$ on $E$ and $S\subseteq E$.
\end{lemma}

\begin{proof}
Let $T$ be TU. Its nonsingular square submatrices have determinant $\pm1$, which is odd, so a set of rows is
independent over $\Q$ exactly when it is independent over $\F_2$. We may therefore delete rows until $T$ has full row
rank. Pick a set $I$ of columns with $T_{\cdot,I}$ nonsingular. Every maximal minor of $T'=T_{\cdot,I}^{-1}T$ is a
maximal minor of $T$ divided by $\pm1$, and every nonsingular square submatrix of $T'$ completes, by the unit
columns of $T'$ in $I$ for its omitted rows, to a maximal one with the same determinant up to sign; so $T'$ is TU, and
$\rowtwo T'=\rowtwo T$ because $T_{\cdot,I}^{-1}$ is an integral matrix with odd determinant. After a column
permutation $T'=[\,\Id\ B'\,]$, and $\rowtwo[\,\Id\ B'\,]^\perp=\rowtwo[\,-B'^\top\ \Id\,]$ by orthogonality and
dimension count. The matrix $[\,-B'^\top\ \Id\,]$ is TU, since expanding a square submatrix along its unit columns
leaves a square submatrix of $B'^\top$ up to sign. Projections delete columns of $T$, which preserves total unimodularity, and sections are
complements of projections of complements by \eqref{eq:prelim:dual}. The statements about $\dreg$ follow from
\cref{lem:prelim:dist}.
\end{proof}

\subsection{The maximal-minor ratio}

Let $L\le\Q^E$ have dimension $s\ge1$ and let $\Phi$ be an integral basis matrix. For a set $J\subseteq E$ of
$s$ rows write $\Phi_J$ for the square submatrix on these rows, in the order of $E$. Another basis matrix multiplies
every $\det\Phi_J$ by the same nonzero factor, so the \emph{normalized maximal minors}
\[
  \pi_L(J)=\det\Phi_J/\gcd_{J'}\det\Phi_{J'}
\]
are integers determined by $L$ up to one common sign. For a list $J$ of $s$ elements of $E$, in any order and
possibly with repetitions, $\pi_L(J)$ denotes the same quotient with the rows of $\Phi_J$ in the order of the list;
it is $0$ if an element repeats. The \emph{maximal-minor ratio} is
$\mur(L)=\max_J\abs{\pi_L(J)}$. For $L=0$ we put $\pi_0(\varnothing)=1$ and $\mur(0)=1$. This is the parameter $\mur$ of
\cite[Section~10]{GroupIP}. A set $I$ with $\pi_L(I)\ne0$ is a \emph{basis set}; equivalently, the projection
$L\to\Q^I$ is bijective. For $A\in\Z^{m\times n}$ of full column rank, $\mur(\col A)$ is the largest absolute maximal
minor $\Delta(A)$ of $A$ divided by the gcd of the maximal minors, so $\mur(\col A)\le\Delta(A)\le\Delta$ whenever all
maximal minors of $A$ are at most $\Delta$ in absolute value, and $\mur(\col A)=\Delta(A)$ when they are coprime.

We write $\Lz=L\cap\Z^E$, and for a prime $p$ we write $L_p=\Lz\bmod p\le\F_p^E$ for the reduction of $L$ modulo
$p$; the case $p=2$ is the \emph{binary reduction} $\bin{L}=\Lz\bmod 2\le\F_2^E$. A rational number whose reduced
denominator is prime to $p$ has a reduction modulo $p$ in $\F_p$, and so does a matrix of such numbers. A \emph{circuit}
of $L$ is an integral vector of $L$ with coprime entries and inclusion-minimal nonempty support \cite[Section~2.2]{GroupIP}.

For a basis set $I$ of $L$ let $\Phi^I=\Phi\,\Phi_I^{-1}$ be the \emph{chart} of $L$ at $I$: the unique basis matrix
of $L$ that is the identity on the rows $I$. A vector $y$ lies in $L$ exactly when $y=\Phi^Iy_I$. Where vectors are
written as rows (\cref{sec:approx} and \cref{app:approx}), a basis matrix $M$ has its rows as a basis, and its chart
$M_I^{-1}M$ at $I$ is the transpose of $\Phi^I$ for $\Phi=M^\top$.

\begin{lemma}[Lattice bases and duality]\label{lem:prelim:lattice}
Let $L\le\Q^E$ be a rational space.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every basis of the lattice $\Lz$ extends to a basis of $\Z^E$. The maximal minors of a basis matrix of $\Lz$
are coprime, so they are the normalized maximal minors of $L$, and $\mur(L)$ is the largest absolute maximal minor
of any basis matrix of $\Lz$.
\item The normalized maximal minors of $L$ and $L^\perp$ agree in absolute value on complementary sets:
$\abs{\pi_{L^\perp}(E\setminus J)}=\abs{\pi_L(J)}$ for every $J$. In particular $\mur(L^\perp)=\mur(L)$.
\item Every circuit $c$ of $L$ satisfies $\norm{c}_\infty\le\mur(L)$.
\item $(L^\perp)_2=(\bin{L})^\perp$.
\end{enumerate}
\end{lemma}

The equality $\mur(L^\perp)=\mur(L)$ and part (iii) are \cite[Lemma~E.2]{GroupIP}. That complementary maximal minors
of a space and of its orthogonal complement are proportional is classical (Brill's theorem, as stated by Gordan
\cite[Satz~I]{Gordan}); part (ii) is this
proportionality normalized by the gcds.

\begin{proof}
(i) If $jx\in\Lz$ for an integer $j\ne0$ and $x\in\Z^E$, then $x\in\Lz$. So $\Z^E/\Lz$ is torsion-free, and by the
Smith normal form \cite[Section~4.4]{Schrijver} a basis $\Phi$ of $\Lz$ extends to a basis $[\,\Phi\ \Psi\,]$ of
$\Z^E$. Expanding $\det[\,\Phi\ \Psi\,]=\pm1$ along the columns of $\Phi$ writes $\pm1$ as an integral combination of
maximal minors of $\Phi$, so these are coprime.

(ii) Let $\Phi$ be an integral basis matrix of $L$ and $\Phi^\perp$ one of $L^\perp$, so $\Phi^\top\Phi^\perp=0$.
Choose a basis set $I$ of $L$ and let $\Id_{E,I}$ be the matrix of the unit columns $e_i$, $i\in I$. The square matrix
$[\,\Id_{E,I}\ \Phi^\perp\,]$ is nonsingular: if $\Id_{E,I}a+\Phi^\perp b=0$, applying $\Phi^\top$ gives
$\Phi_I^\top a=0$, so $a=0$ and then $b=0$. For every set $J'$ of $N-s$ rows,
\[
  \begin{pmatrix}\Phi^\top\\ \Id_{E,J'}^\top\end{pmatrix}[\,\Id_{E,I}\ \Phi^\perp\,]
  =\begin{pmatrix}\Phi_I^\top&0\\ \ast&\Phi^\perp_{J'}\end{pmatrix}.
\]
Taking determinants, $\pm\det\Phi_{E\setminus J'}\cdot\det[\,\Id_{E,I}\ \Phi^\perp\,]=\det\Phi_I\cdot\det\Phi^\perp_{J'}$,
where the sign comes from expanding along the unit rows. So $\abs{\det\Phi^\perp_{J'}}$ is a fixed multiple of
$\abs{\det\Phi_{E\setminus J'}}$, and dividing both families by their gcds gives (ii).

(iii) Let $S=\supp(c)$. The vectors of $L$ that vanish outside $S$ form the line $\Q c$, so the projection of $L$ to
$E\setminus S$ has dimension $s-1$; choose a set $I_0\subseteq E\setminus S$ of $s-1$ coordinates onto which $L$
projects surjectively, and $i\in S$. The vectors of $L$ vanishing on $I_0$ form the line $\Q c$, and $c_i\ne0$, so
$I=I_0\cup\set{i}$ is a basis set. By the row-replacement formula of \cref{lem:prelim:chart} below (whose proof
does not use (iii)), the vector $\pi_L(I)\Phi^Ie_i$ is integral with entries $\pi_L(I_{i\to j})$, and it vanishes on
$I_0$, so it lies on $\Q c$. Since $c$ has coprime entries, this vector is a nonzero integral multiple of $c$, and
hence $\abs{c_j}\le\abs{\pi_L(I_{i\to j})}\le\mur(L)$ for every $j$.

(iv) Take $\Phi$ and $\Psi$ as in (i), and write the rows of the integral matrix $[\,\Phi\ \Psi\,]^{-1}$ as
$\binom{\Phi'}{\Psi'}$, so $\Phi'\Phi=\Id$ and $\Psi'\Phi=0$. An integral row vector $x^\top=a^\top\Phi'+b^\top\Psi'$
annihilates $L$ exactly when $a^\top=x^\top\Phi=0$. Hence the rows of $\Psi'$ form a basis of $(L^\perp)_{\Z}$. Modulo
$2$ the matrix $[\,\Phi\ \Psi\,]$ stays invertible, so $\bin L$ and $(L^\perp)_2$ have dimensions $s$ and $N-s$,
and they are orthogonal since $\Psi'\Phi=0$. This proves (iv).
\end{proof}

\begin{lemma}[Charts and small bases]\label{lem:prelim:chart}
Let $I$ be a basis set of $L\le\Q^E$. For $i\in I$ and $j\in E$, $(\Phi^I)_{ji}=\pi_L(I_{i\to j})/\pi_L(I)$, where
$I_{i\to j}$ is $I$ with $i$ replaced by $j$ in the same position. Hence $\pi_L(I)\,\Phi^I$ is integral with entries at
most $\mur(L)$ in absolute value, and each column of $\Phi^I$ is a multiple of a circuit of $L$. For a fixed integer
$D\ge1$ and $\mur(L)\le D$, one can compute from any basis or any system of equations of $L$, in strongly polynomial
time, an integral basis matrix of $L$ and an integral matrix $Q$ with $\ker Q=L$, both with entries at most $D$ in
absolute value.
\end{lemma}

\begin{proof}
Row $j$ of $\Phi$ equals $(\Phi^I)_{j\cdot}\,\Phi_I$. Replacing row $i$ of $\Phi_I$ by row $j$ of $\Phi$ therefore
multiplies the determinant by $(\Phi^I)_{ji}$, by multilinearity. A vector of $L$ whose support lies in the support of
column $i$ of $\Phi^I$ vanishes on $I\setminus\set{i}$, so it is a multiple of that column; thus the column spans a
circuit line. For the algorithm, if $L$ is given by equations, first compute a basis by elimination; then compute a
basis set $I$ and $\Phi^I$ by Gaussian elimination, written as $\Phi^I=\hat\Phi/\omega$ with $\omega=\abs{\det\Phi_I}$
and $\hat\Phi=\omega\,\Phi^I$ integral (an adjugate product), and take the least integer $t_0\in\set{1,\dots,D}$ with
$t_0\Phi^I$ integral, testing each entry by dividing $t_0\hat\Phi_{ji}$ by $\omega$ with remainder. Some
$t_0\le\abs{\pi_L(I)}\le D$ works, and then $\abs{t_0(\Phi^I)_{ji}}\le\abs{\pi_L(I_{i\to j})}\le D$. The equations
$t_0\,y_j=\sum_{i\in I}t_0(\Phi^I)_{ji}y_i$,
$j\in E\setminus I$, form the matrix $Q$.
\end{proof}

\begin{lemma}[Projections, sections and reduction modulo a prime]\label{lem:prelim:minors}
Let $L\le\Q^E$, let $X\subseteq E$ and $\bar X=E\setminus X$, and let $\iota_X=[(\proj{L}{X})_{\Z}:\proj{(\Lz)}{X}]$ be the
index of the projected lattice in the lattice of the projected space.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\iota_X\,\mur(\proj{L}{X})\,\mur(\sect{L}{\bar X})\le\mur(L)$. In particular every coordinate minor $L'$ of $L$
has $\mur(L')\le\mur(L)$.
\item Let $p$ be a prime. Then $\dim L_p=\dim L$. More precisely, there is a basis set $I$ such that all entries of the
chart $\Phi^I$ have denominators prime to $p$, and then $\Phi^I\bmod p$ is a basis matrix of $L_p$. Such a basis set
is found from any integral basis matrix of $L$ in time polynomial in the binary encoding lengths of the matrix and
of $p$.
\item Let $p$ be a prime, and put $\varrho_X=\dim\proj{L}{X}$ and $\varrho^{(p)}_X=\dim\proj{(L_p)}{X}$. Then
$p^{\varrho_X-\varrho^{(p)}_X}$ divides $\iota_X$, so $0\le\varrho_X-\varrho^{(p)}_X\le\lfloor\log_p\mur(L)\rfloor$, and both
inclusions $\proj{(L_p)}{X}\subseteq(\proj{L}{X})_p$ and $(\sect{L}{\bar X})_p\subseteq\sect{(L_p)}{\bar X}$ have
codimension $\varrho_X-\varrho^{(p)}_X$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The vectors of $\Lz$ that vanish on $X$ form a sublattice $\mathfrak L_0$ with torsion-free quotient. As in
\cref{lem:prelim:lattice}(i), a basis $\Psi$ of $\mathfrak L_0$ extends to a basis $[\,\Psi\ \Psi'\,]$ of $\Lz$.
Ordering the coordinates as $(X,\bar X)$,
\[
  [\,\Psi\ \Psi'\,]=\begin{pmatrix}0&\Psi'_X\\ \Psi_{\bar X}&\Psi'_{\bar X}\end{pmatrix}.
\]
The columns of $\Psi_{\bar X}$ form a basis of $(\sect{L}{\bar X})_{\Z}$, and those of $\Psi'_X$ a basis of
$\proj{(\Lz)}{X}$; write $\Psi'_X=\Xi\,\Theta$ with $\Xi$ a basis matrix of $(\proj{L}{X})_{\Z}$ and $\Theta$ integral
with $\abs{\det\Theta}=\iota_X$. For row sets $J_X\subseteq X$ and $J_{\bar X}\subseteq\bar X$ of sizes $\varrho_X$ and
$\dim\sect{L}{\bar X}$ the maximal minor on $J_X\cup J_{\bar X}$ is block triangular and equals
$\pm\iota_X\det\Xi_{J_X}\det\Psi_{J_{\bar X}}$. All three matrices are lattice bases, so by
\cref{lem:prelim:lattice}(i) choosing $J_X$ and $J_{\bar X}$ to maximize the two factors gives (i). A coordinate
minor is a projection of a section, and $\mur$ does not increase under either.

(ii) Start from any basis set $I$ of an integral basis matrix $\Phi$. If some entry $(\Phi^I)_{ji}$ has a reduced
denominator divisible by $p$, it is nonzero; replace $i$ by $j$. By \cref{lem:prelim:chart} the nonzero integer
$\abs{\det\Phi_I}$ is multiplied by $\abs{(\Phi^I)_{ji}}$, so the exponent of $p$ in it strictly decreases; after at
most its bit length exchanges every entry of $\Phi^I$ has denominator prime to $p$. Each column of $\Phi^I$,
multiplied by a common denominator $d$ prime to $p$, is a vector of $\Lz$ whose reduction modulo $p$ is $d$ times
that of the column, and $d$ is invertible modulo $p$; and every $y\in\Lz$ equals $\Phi^Iy_I$ with $y_I$ integral. So
$\Phi^I\bmod p$ spans $L_p$, and it has rank $\dim L$ because it is the identity on $I$. Each exchange recomputes
$\Phi^I$ from $\Phi$ by elimination, which takes polynomial bit time.

(iii) Let $\mathfrak L=(\proj{L}{X})_{\Z}$ and $\mathfrak L'=\proj{(\Lz)}{X}$. By (ii) for $\proj{L}{X}$, the space
$(\proj{L}{X})_p=\mathfrak L\bmod p$ has dimension $\varrho_X$, and $\proj{(L_p)}{X}=\mathfrak L'\bmod p$. Since
$\mathfrak L\cap p\Z^X=p\mathfrak L$, the quotient of the first space by the second is $\mathfrak L/(\mathfrak
L'+p\mathfrak L)$, the quotient modulo $p$ of the finite group $\mathfrak L/\mathfrak L'$ of order $\iota_X$. Its order
$p^{\varrho_X-\varrho^{(p)}_X}$ therefore divides $\iota_X$, and $\iota_X\le\mur(L)$ by (i). For the second inclusion,
$\dim(\sect{L}{\bar X})_p=\dim L-\varrho_X$ by (ii) and $\dim\sect{(L_p)}{\bar X}=\dim L-\varrho^{(p)}_X$.
\end{proof}

\begin{lemma}[Intersections and sums]\label{lem:prelim:meet}
Let $L,U\le\Q^E$, put $a=\dim L-\dim(L\cap U)$ and $b=\dim U-\dim(L\cap U)$, and let
$\iota=[(L+U)_{\Z}:\Lz+U_{\Z}]$. Then $\iota$ is finite and
\[
  \iota\cdot\max\bigl(\mur(L\cap U),\,\mur(L+U)\bigr)\le\binom{a+b}{a}\mur(L)\,\mur(U).
\]
\end{lemma}

\begin{proof}
Let $\Psi$ be a basis matrix of $(L\cap U)_{\Z}$ and extend it to bases $[\,\Psi\ \Psi'\,]$ of $\Lz$ and
$[\,\Psi\ \Psi''\,]$ of $U_{\Z}$, as in \cref{lem:prelim:lattice}(i). The matrix $\Upsilon=[\,\Psi\ \Psi'\
\Psi''\,]$ has independent columns, since a dependence would give a vector of $L\cap U$ outside the span of $\Psi$,
and it generates $\Lz+U_{\Z}$. Writing $\Upsilon=\Xi\,\Theta$ with $\Xi$ a basis matrix of $(L+U)_{\Z}$ gives
$\abs{\det\Theta}=\iota$, and $\det\Upsilon_Y=\det\Theta\det\Xi_Y$ for every set $Y$ of $\dim(L+U)$ rows. Choose $Y$
and a subset $X_0\subseteq Y$ of $\dim(L\cap U)$ rows with $\det\Psi_{X_0}\ne0$. Subtracting combinations of the
columns of $\Psi$ with rational coefficients we may assume that $\Psi'$ and $\Psi''$ vanish on $X_0$; this
changes none of the maximal minors of $[\,\Psi\ \Psi'\,]$, $[\,\Psi\ \Psi''\,]$ and $\Upsilon$, and leaves $\Psi$
integral. Expanding along the remaining $a+b$ rows gives
\[
  \det\Psi_{X_0}\cdot\det\Upsilon_Y=\sum_{Y\setminus X_0=Y_1\sqcup Y_2,\ |Y_1|=a}
  \pm\det[\,\Psi\ \Psi'\,]_{X_0\cup Y_1}\cdot\det[\,\Psi\ \Psi''\,]_{X_0\cup Y_2},
\]
since both sides equal $(\det\Psi_{X_0})^2$ times the Laplace expansion of $\det[\,\Psi'\ \Psi''\,]_{Y\setminus
X_0}$. By \cref{lem:prelim:lattice}(i) each term on the right is at most $\mur(L)\mur(U)$ in absolute value. Choosing
$Y$ to maximize $\abs{\det\Xi_Y}=\mur(L+U)\ne0$ and using $\abs{\det\Psi_{X_0}}\ge1$ bounds
$\iota\,\mur(L+U)$; choosing $X_0$ to maximize $\abs{\det\Psi_{X_0}}=\mur(L\cap U)$, and any $Y\supseteq X_0$ with
$\det\Upsilon_Y\ne0$, bounds $\iota\,\mur(L\cap U)$, since then $\abs{\det\Upsilon_Y}\ge\iota$.
\end{proof}

\begin{lemma}[Lattice bases and equations with small entries]\label{lem:prelim:short}
Let $U\subseteq R$ be rational spaces on $E$ and $h=\dim R-\dim U$. Every basis of $U_{\Z}$ extends to a basis of
$R_{\Z}$ by $h$ vectors of $\ell_\infty$-norm at most $\mur(U)-1+h\,\mur(R)$; for $U=0$ there is a basis of $R_{\Z}$
whose vectors have $\ell_\infty$-norm at most $\mur(R)$. Consequently, for a subspace
$Z\subseteq R$ of codimension $h$ there is an integral $h\times E$ matrix $F$ with entries at most
$\mur(R)-1+h\,\mur(Z)$ in absolute value such that $Z=R\cap\ker F$ and $FR_{\Z}=\Z^h$; and for $x\in R$ and every
integer $t\ge1$, $x\in Z+t\Z^E$ holds exactly when $Fx\in t\Z^h$. For a fixed bound on $\mur$ of the spaces involved,
these objects are computed from integral bases in strongly polynomial time.
\end{lemma}

Bombieri and Vaaler \cite[Theorem~2]{BombieriVaaler83} bound the product of the $\ell_\infty$-norms of linearly
independent integral solutions of a linear system by a height of the solution space. The lemma bounds each new
vector separately, in terms of $\mur$, and the vectors complete a lattice basis.

\begin{proof}
Let $I$ be a basis set of $U$, let $\omega_U=\abs{\pi_U(I)}$, and extend $I$ by a set $I'$ to a basis set of $R$. Let
$\omega_R=\abs{\pi_R(I\cup I')}$ and write $U^I$ and
$R^{I\cup I'}$ for the charts. For $y\in R_{\Z}$ the vector $y-U^Iy_I$ lies in $R$ and vanishes on $I$, so
\[
  y=U^Iy_I+R^{I\cup I'}_{\cdot,I'}\,\vartheta(y),\qquad \vartheta(y)=(y-U^Iy_I)_{I'} .
\]
The map $\vartheta$ is a homomorphism from $R_{\Z}$ to $\Q^{I'}$ with kernel $U_{\Z}$. Its image $\mathfrak L$ contains
$\omega_R\Z^{I'}$, as $\omega_RR^{I\cup I'}e_j\in R_{\Z}$ for $j\in I'$ by \cref{lem:prelim:chart}, and lies in
$\omega_U^{-1}\Z^{I'}$, as $\omega_UU^I$ is integral. The integral lattice $\omega_U\mathfrak L$ contains
$\omega_U\omega_R\Z^{I'}$, so it has a triangular basis whose diagonal entries are at most $\omega_U\omega_R$ and whose
other entries lie in $[0,\omega_U\omega_R)$: reduce a triangular basis by subtracting from each vector multiples of
$\omega_U\omega_Re_j$ for later positions $j$, which are combinations of later basis vectors. Dividing by $\omega_U$
gives a basis $\vartheta_1,\dots,\vartheta_h$ of $\mathfrak L$ with $\norm{\vartheta_j}_\infty\le\omega_R$. A lift of
$\vartheta_j$ is $y_j=U^Iz+R^{I\cup I'}_{\cdot,I'}\vartheta_j$ for any $z\in\Z^I$ making it integral; these $z$ form a
coset of the lattice $\proj{(U_{\Z})}{I}$, of index $\omega_U$ in $\Z^I$ by \cref{lem:prelim:lattice}(i). A shortest
path from $0$ to this coset in the group $\Z^I/\proj{(U_{\Z})}{I}$ using the generators $e_i$ visits distinct
elements, so some $z$ in the coset is a sum of at most $\omega_U-1$ unit vectors. With the entry bounds of
\cref{lem:prelim:chart},
$\norm{y_j}_\infty\le(\omega_U-1)\mur(U)/\omega_U+h\omega_R\cdot\mur(R)/\omega_R<\mur(U)+h\mur(R)$, and $y_j$ is
integral. A basis of $U_{\Z}$ together with $y_1,\dots,y_h$ is a basis of $R_{\Z}$, because $\vartheta$ maps $R_{\Z}$
onto $\mathfrak L$ with kernel $U_{\Z}$.

For the equations apply this to $R^\perp\subseteq Z^\perp$, whose ratios equal $\mur(R)$ and $\mur(Z)$ by
\cref{lem:prelim:lattice}(ii): a basis matrix $\Theta^\top$ of $(R^\perp)_{\Z}$ (as rows) extends by the rows of $F$ to
one of $(Z^\perp)_{\Z}$. Then $R\cap\ker F=Z$. By \cref{lem:prelim:lattice}(i) the rows of $\Theta^\top$ and $F$ extend
to a basis of the integral row vectors, so for every $\xi\in\Z^h$ some $y\in\Z^E$ has $\Theta^\top y=0$, that is
$y\in R$, and $Fy=\xi$. This gives $FR_{\Z}=\Z^h$. If $x=z+tw$ with $z\in Z$ and $w\in\Z^E$, then $tw=x-z\in R$, so
$w\in R_{\Z}$ and $Fx=tFw\in t\Z^h$; conversely, if $Fx=t\xi$, lift $\xi$ to $y\in R_{\Z}$, and then
$x-ty\in R\cap\ker F=Z$.

It remains to compute these objects when all the ratios $\mur$ involved are at most a fixed $D$. As in the proof of
\cref{lem:prelim:chart}, Gaussian elimination on the given integral bases yields $U^I$ and $R^{I\cup I'}$ as integral
matrices divided by $d_U$ and $d_R$, the absolute values of the minors of the given basis matrices on $I$ and on $I\cup
I'$; these need not equal $\omega_U$ and $\omega_R$. The residue modulo $\Z^E$ of a vector $\hat v/d$ with $\hat v$
integral is held as $\hat v$ with its entries reduced modulo $d$ by division with remainder, and residues are added
in this form. The residues of the columns of $U^I$ generate a group isomorphic to $\Z^I/\proj{(U_{\Z})}{I}$, since
$U^Iz'$ is integral exactly when $z'\in\proj{(U_{\Z})}{I}$; by \cref{lem:prelim:lattice}(i) it has order $\omega_U\le
D$. A breadth-first search from $0$ that adds the generators lists this group, and so computes $\omega_U$; since the
group has at most $D$ elements, this takes at most $D\abs{I}$ additions of residues and $D^2\abs{I}$ comparisons of residues.
In the same way the group $\Gamma_{\dim R}$ below, generated by the residues of the columns of $R^{I\cup I'}$, gives $\omega_R=|\Gamma_{\dim R}|\le D$. Then $\omega_UU^I$ and $\omega_RR^{I\cup I'}$
are integral and are obtained by exact divisions. Every rational vector below has entries in
$(\omega_U\omega_R)^{-1}\Z$: it is an integral combination of integral vectors, of columns of $U^I$ and $R^{I\cup
I'}$, of vectors $\vartheta$ with $\omega_U\vartheta$ integral (such as $\vartheta(y)$ for integral $y$), and of
products $R^{I\cup I'}_{\cdot,I'}\vartheta$ of such vectors. So it is held as an integral vector
divided by $\omega_U\omega_R$, and its residue modulo $\Z^E$ comes from divisions of the integral entries by
$\omega_U\omega_R$ with remainder. First, a
lattice basis of $R_{\Z}$: write $I\cup I'=\set{i_1,\dots,i_{\dim R}}$; then $R_{\Z}=R^{I\cup I'}\mathfrak L_0$ for the
lattice $\mathfrak L_0$ of $z\in\Z^{I\cup I'}$ with $R^{I\cup I'}z$ integral. Let $\rho_l$ be the residue of the column
$R^{I\cup I'}e_{i_l}$
and $\Gamma_l$ the group generated by $\rho_1,\dots,\rho_l$. All these groups have order at most $\omega_R\le D$,
since $\Gamma_{\dim R}\cong\Z^{I\cup I'}/\mathfrak L_0$ and $\mathfrak L_0$, the projection of $R_{\Z}$ to $I\cup I'$,
has index $\omega_R$ by \cref{lem:prelim:lattice}(i). Let
$b_l\ge1$ be least with $b_l\rho_l\in\Gamma_{l-1}$, and write $b_l\rho_l=\sum_{l'<l}c_{l'}\rho_{l'}$ with integers
$c_{l'}\ge0$, found by a breadth-first search in $\Gamma_{l-1}$. The vectors $b_le_{i_l}-\sum_{l'<l}c_{l'}e_{i_{l'}}$
lie in $\mathfrak L_0$ and form a triangular matrix whose diagonal product $\prod_lb_l=|\Gamma_{\dim R}|$ is the
index of $\mathfrak L_0$, so they are a basis of $\mathfrak L_0$. Since the search finds a shortest sum, $\sum_{l'}c_{l'}\le
|\Gamma_{l-1}|-1$, so the $l$-th vector has $\ell_1$-norm at most $b_l+|\Gamma_{l-1}|-1\le b_l|\Gamma_{l-1}|=|\Gamma_l|\le
\omega_R$. Its image under $R^{I\cup I'}$, whose entries are at most $\mur(R)/\omega_R$ in absolute value by
\cref{lem:prelim:chart}, therefore has $\ell_\infty$-norm at most $\mur(R)$. With $U=0$ (so $I=\varnothing$) this proves
the clause on bases from zero. Next, for the extension, $\omega_U\mathfrak L$ is generated by the vectors
$\omega_U\omega_Re_j$, $j\in I'$, and $\omega_U\vartheta(y)$ for the vectors $y$ of this basis of $R_{\Z}$. Reduce all
entries of the generators modulo $\omega_U\omega_R\le D^2$ using the vectors $\omega_U\omega_Re_j$, which stay among
the generators, and triangularize position by position. At each position, Euclid's algorithm on the leading entries,
all at most $D^2$, produces a generator whose leading entry is their gcd, which then clears that position in all other
generators. Afterwards the entries are reduced again. Because $\omega_U\omega_Re_j$ is a generator, every pivot
divides $\omega_U\omega_R$. After the last position the nonzero generators are triangular, one per position, and they
still generate $\omega_U\mathfrak L$,
since every step is an invertible integral operation on the generators. The reductions keep the entries bounded by $D^2$ between pivots. This uses polynomially many operations and gives the reduced triangular basis above. Finally, the
vector $z$ is read off the breadth-first search above in the group of residues of the vectors $U^Iz'$, $z'\in\Z^I$,
which reaches each element by a shortest sum of generators; the residue to be reached is that of $-R^{I\cup I'}_{\cdot,I'}\vartheta_j$, brought to the denominator $d_U$ of the
search before it is looked up (multiply its integral numerator by $d_U$ and divide exactly by $\omega_U\omega_R$; the
division is exact because the target lies in the searched group, whose elements have denominators dividing $d_U$). The equations are obtained by
the same steps applied to bases of $R^\perp$ and $Z^\perp$, computed by elimination.
\end{proof}

\subsection{Model of computation}\label{sec:prelim:model}

We use the model of computation in \cite[Appendix~D]{CongruencySFM} and
\cite[Section~2.1 and Appendix~J]{GroupIP}, with loops that may also run until a computed test fails. Rational numbers are held exactly in registers. Addition, subtraction,
multiplication, division by a nonzero number, comparison, and integer division with remainder each cost one
operation, whatever the encoding lengths of the operands; a gcd or the binary encoding of a number is not a unit-cost
operation. All algorithms are deterministic. An algorithm is \emph{strongly polynomial} if, for fixed values of the
parameters of the statement, its number of operations is bounded by a polynomial in the dimensions of the input, and
every number it holds has encoding length polynomial in that of the input. Such an algorithm runs in polynomial time
in the bit model, where every operation is charged by the lengths of its operands. A finite abelian group $G$ is given
by its addition table, and a \emph{label constraint} on $y\in\Z^E$ is $\gamma^\top y=r$ for given $\gamma\in G^E$ and
$r\in G$, where $\gamma^\top y=\sum_ey_e\gamma_e$; each term $y_e\gamma_e$ costs one division with remainder by $|G|$
and fewer than $|G|$ table lookups. We say that data are \emph{short} if the integers that make them up, a rational number counting by
its given numerator and denominator, have total binary length bounded by a polynomial in the dimensions. On short
data every algorithm that runs in polynomial time in the bit model is strongly polynomial, a rational output being
read back as the quotient of its numerator and denominator; this is how Theorem~A, which is stated in the bit model, enters strongly polynomial algorithms.

Two conventions differ from those in \cite{GroupIP,Trimodular}. First, the hypotheses on minors are promises: the algorithms do not
check them, and their output is correct whenever the promise holds. Second, the constants that the algorithms use
(the bound $C(D)$ of \cref{thm:near-regular}, the constants passed to \cref{thm:box-opt}, and those derived from them)
are shown to exist but are not computed. Hence our theorems assert, for each fixed value of the parameters, that a
strongly polynomial algorithm exists; the proofs do not construct it. We maximize throughout; minimization is the
same problem with the profit negated. The model is stated in full in \cref{app:model}.

The central problem of the paper is the \emph{labeled box problem} on a rational translate $y_0+L$, $y_0\in\Q^E$:
\begin{equation}\label{eq:prelim:box}
  \max\set{p^\top y : y\in(y_0+L)\cap\Z^E,\ \ell\le y\le u,\ \gamma^\top y=r},
\end{equation}
with $p\in\Z^E$, bounds $\ell\in(\Z\cup\set{-\infty})^E$ and $u\in(\Z\cup\set{+\infty})^E$, and a label constraint in
a group $G$. An instance with $\ell_e>u_e$ for some $e$ is infeasible and is rejected first, so all widths below are
nonnegative. To
\emph{solve} it means to report infeasibility, to return an optimum, or, when the maximum is unbounded, to return a
feasible point $y$ and an integral \emph{improving direction} $w\in L$ with $\gamma^\top w=0$ and $p^\top w>0$ such
that $y+tw$ is feasible for every integer $t\ge0$. The \emph{width} of the box is $\max_e(u_e-\ell_e)$.

\subsection{Proximity and narrow boxes}

\begin{lemma}[Narrow boxes {\cite[Lemma~E.3(i), Corollary~E.4 and Appendix~E.3]{GroupIP}}]\label{lem:prelim:clip}
Fix integers $D,g\ge1$. For instances of \eqref{eq:prelim:box} with $\mur(L)\le D$ and $|G|\le g$, there is a
strongly polynomial algorithm that either reports infeasibility, or replaces the box by a subbox of width at most
$2(\dim L+g-1)D$, possibly after replacing $p$ by $0$ and storing an integral improving direction of label zero, such that the
new instance is feasible exactly when the old one is, and an optimum of the new instance is an optimum of the old
one (respectively, a feasible point of the new instance together with the stored direction solves the old one).
\end{lemma}

The proof in \cite{GroupIP} solves the linear relaxation, keeps an improving direction multiplied by $|G|$ when the
relaxation is unbounded, and uses the proximity bound $\norm{y-x^*}_\infty\le(\dim L+|G|-1)\mur(L)$ between a real
optimum $x^*$ and some labeled integral optimum $y$; with $\mur(L)\le D$ and $|G|\le g$, intersecting the box with the
box of this radius around $x^*$ and rounding the ends inward gives the width in the lemma, as in
\cref{lem:prelim:circuitclip} with $c_\infty=D$. This bound is the label version of the theorem of Cook, Gerards,
Schrijver, and Tardos \cite[Theorem~1]{CGST}, with the group argument of N\"agele, Santiago, and Zenklusen
\cite[Theorem~5]{NSZ} and N\"agele, N\"obel, Santiago, and Zenklusen \cite[Lemma~19]{NNSZ}. The proximity bound uses $\mur(L)$
only through the bound of \cref{lem:prelim:lattice}(iii) on circuits, and \cref{lem:prelim:circuitclip} below builds the
needed chart from circuits as well. For \cref{thm:tree}, where no bound on $\mur$ is
available, we need the same statement with a supplied bound on the circuits.

\begin{lemma}[Narrow boxes from a circuit bound]\label{lem:prelim:circuitclip}
Let $L\le\Q^E$ and let $c_\infty\ge1$ be an integer with $\norm{c}_\infty\le c_\infty$ for every circuit $c$ of $L$, and let
$|G|\le g$. If \eqref{eq:prelim:box} has an optimum, it has one within $\ell_\infty$-distance $(\dim L+g-1)c_\infty$ of any
optimum $x^*$ of its linear relaxation (without integrality and label). Given $c_\infty$, the reduction of
\cref{lem:prelim:clip} to a subbox of width at most $2(\dim L+g-1)c_\infty$ is carried out with a number of operations
polynomial in $N+c_\infty$ and the number of given equations or basis vectors of $L$, with numbers of polynomial
encoding length.
\end{lemma}

\begin{proof}
Let $y$ be a labeled integral optimum closest to $x^*$ in the $\ell_1$-norm. By \cite[Lemma~2.2]{GroupIP} the vector
$y-x^*\in L$ is a conformal sum of positive multiples of at most $\dim L$ circuits. Split each multiple into its whole
copies and a fractional remainder. If there were $g$ or more whole copies, some nonempty sublist would have label sum
zero (partial sums in $G$ repeat). Its sum $w$ is integral, and both $x^*+w$ and $y-w$ satisfy the bounds and lie in
the affine space by conformality. Optimality of $x^*$ for the relaxation gives $p^\top w\le0$, so $y-w$ is a
labeled integral optimum closer to $x^*$, a contradiction. Hence $\norm{y-x^*}_\infty\le(\dim L+g-1)c_\infty$.

For the algorithm, compute a chart $\Phi^I$ of $L$. By \cref{lem:prelim:chart} each column is a multiple of a circuit,
whose entry on $I$ is a nonzero integer of absolute value at most $c_\infty$; the least $t_0\in\set{1,\dots,c_\infty}$
with $t_0\Phi^Ie_i$ integral, tested as in the proof of \cref{lem:prelim:chart}, gives this circuit. The resulting
basis matrix has entries at most $c_\infty$, so the relaxation
$\max\set{p^\top(y_0+\Phi\theta):\ell\le y_0+\Phi\theta\le u}$ is a linear program to which \cite[Lemma~2.1]{GroupIP}
applies with an index of order $\log c_\infty$. The rest is as in \cite[Appendix~E.3 and Corollary~E.4]{GroupIP}: if the
relaxation is unbounded, scale the improving direction to an integral vector, multiply it by $|G|$ to give it label
zero, and continue with zero profit; then intersect the box with the box of radius $(\dim L+g-1)c_\infty$ around an optimum
of the relaxation and round the ends inward.
\end{proof}

The radius cannot be lowered by more than one: maximizing $-y$ over the integers $y\ge0$ with $y\equiv g-1\pmod g$
has relaxation optimum $0$ and integral optimum $g-1$, while $\dim L=c_\infty=1$.

\section{The three tools}\label{sec:tools}

This section states the three theorems from which \cref{sec:main-proofs} derives the main results: bounded
distance to regularity of binary reductions (Theorem~A, proved in Part~II), the approximation of a space by TU blocks coupled
through a signed graph (Theorem~B, proved in Part~III), and box optimization on such systems (Theorem~C, proved in
Part~IV). It ends by checking that the output of Theorem~B meets the hypotheses of Theorem~C.

\subsection{Bounded distance to regularity of binary reductions}

\begin{tooltheorem}[Bounded distance to regularity of binary reductions]\label{thm:near-regular}
For every integer $D\ge1$ there is an integer $C(D)$ with the following property. Let $L\le\Q^E$ be a rational space
with $\mur(L)\le D$. Every coordinate minor $V$ of $\bin L$ and every coordinate minor $V$ of $(\bin L)^\perp$ satisfies
$\dreg(V)\le C(D)$. Moreover, for each fixed $D$ there is an algorithm that, given a basis of such a minor
$V\le\F_2^X$, returns in time polynomial in $|X|+1$ a TU matrix $T$ of full row rank with $\dist(V,\rowtwo T)\le
C(D)$.
\end{tooltheorem}

By \cref{lem:prelim:regular}, the first assertion is equivalent to $\dreg(\bin L)\le C(D)$ for all $L$ with
$\mur(L)\le D$. Minors of $\bin L$ are in general not reductions of minors of $L$ (\cref{lem:prelim:minors}(iii)),
and the algorithm accepts any of them. The input of the algorithm consists of bits, so its polynomial bound counts bit
operations. Part~II proves \cref{thm:near-regular}.

\subsection{TU blocks coupled through a signed graph}

A \emph{signed graph} $(H,\sigma)$ is a multigraph $H$ with a sign $\sigma(e)\in\set{1,-1}$ on each edge; a cycle is
\emph{balanced} if the product of the signs of its edges is $1$ and \emph{unbalanced} otherwise. Two parallel edges of
opposite signs form an unbalanced cycle of length two. This is the terminology of Zaslavsky \cite{Zaslavsky82}.

\begin{definition}[TU blocks coupled through a signed graph]\label{def:tools:system}
Let $E$ be partitioned into sets $E_1,\dots,E_t$. A \emph{system of TU blocks coupled through a signed graph} on $E$
consists of
\begin{itemize}
\item an integral matrix $\binom{M}{P}$ with columns indexed by $E$, where $M=\operatorname{diag}(M_1,\dots,M_t)$ is
block diagonal, each $M_i$ is a TU matrix with columns $E_i$ (possibly without rows), and the rows of $P$ are indexed
by a finite set $V(H)$ of \emph{vertices};
\item for each block $i$ a list $\Lambda_i$ consisting of $0$ and of signed unit vectors $\epsilon_ue_u$, with
$\epsilon_u\in\set{1,-1}$, at distinct vertices $u$, the \emph{terminals} of block $i$;
\end{itemize}
such that for every circuit $z$ of $\ker M_i\le\Q^{E_i}$, extended by zeros to $E$, the vector $Pz$ is a difference
of two elements of $\Lambda_i$, which may be equal. Its \emph{link graph} is the
signed graph $(H,\sigma)$ on $V(H)$ with an edge $uv$ of sign $\epsilon_u\epsilon_v$ for every block $i$ and every two
terminals $\epsilon_ue_u,\epsilon_ve_v$ of block $i$. The system is \emph{independent} if $\binom MP$ has full row
rank, and its \emph{spaces} are $\row\binom MP$ and $\ker\binom MP$ in $\Q^E$.
\end{definition}

A single TU matrix is a system with one block and no vertices. A signed incidence matrix is a system in which every
column is a block without rows: the column $e_u-e_v$ with list $\set{0,e_u,e_v}$ gives a positive edge, the column
$e_u+e_v$ with list $\set{0,e_u,-e_v}$ a negative edge, and a column $\pm e_u$ (a half-edge) a vertex with no link.
Blocks may share terminals.

\subsection{Approximation by TU blocks coupled through a signed graph}

Theorem~B produces its systems in a form with explicit edge columns. An integral matrix $\binom{M}{P}$ of full row
rank on a set $E'$ of columns, with terminals as below, is a \emph{system in edge form} if the following hold.
\begin{itemize}
\item $M$ is block diagonal with TU blocks $M_1,\dots,M_t$ on disjoint column sets and is zero on the remaining
columns, the \emph{edge columns}.
\item Every edge column of $P$ is zero, a signed unit vector $\pm e_u$, or $\epsilon e_u+\epsilon'e_v$ with $u\ne v$
and $\epsilon,\epsilon'\in\set{\pm1}$, the \emph{end signs} of the column at $u$ and at $v$.
\item Each block $i$ has a set of at most three terminals $\epsilon_ue_u$ at distinct vertices, such that $P$
restricted to $\ker M_i$ has rank at most two and maps every circuit of $\ker M_i$, extended by zeros, to a difference
of two elements of $\set{0}\cup\set{\epsilon_ue_u : u\text{ a terminal of block }i}$.
\end{itemize}
Making every edge column a block without rows
turns it into an independent system in the sense of \cref{def:tools:system} (\cref{lem:tools:interface}), and its link
graph is the link graph of that system: an edge $uv$ of sign $-\epsilon\epsilon'$ for every edge column $\epsilon
e_u+\epsilon'e_v$ and an edge $uv$ of sign $\epsilon_u\epsilon_v$ for every two terminals of one block. When an edge
$e$ of a signed graph with ends $u,v$ is given by such a column, we write its end signs as $\epsilon_e,\epsilon'_e$, so
that the column is $\epsilon_ee_u+\epsilon'_ee_v$ and $\sigma(e)=-\epsilon_e\epsilon'_e$; Part~IV uses this notation.

\begin{tooltheorem}[Approximation by TU blocks coupled through a signed graph]\label{thm:approx}
There is an absolute positive integer $c_B$ with the following property. Let $L\le\Q^E$ be given by an integral basis matrix,
let $T$ be a TU matrix with columns indexed by $E$, and put
\[
  \beta=\dist(\bin L,\rowtwo T)+\lfloor\log_2\mur(L)\rfloor,\qquad K=c_B\,\beta .
\]
In time polynomial in the binary encoding length of $L$ and $T$ one can construct a rational space $R\le\Q^E$ such
that:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\dist(L,R)\le K^2$, and the absolute value of every nonzero normalized maximal minor of $R$ is a power of two
at most $2^K$; in particular $\mur(R)\le2^K$;
\item $R$ is the coordinate direct sum, over a partition of $E$, of spaces each of which is the row space or the
kernel of an explicitly given system in edge form;
\item the disjoint union of the link graphs of these systems has no $K+1$ vertex-disjoint unbalanced cycles.
\end{enumerate}
For a fixed $D$ and $\mur(L)\le D$ the construction is strongly polynomial.
\end{tooltheorem}

Some distance linear in $\beta$ is necessary, even when $\rowtwo T=\bin L$. Let $L\le\Q^{2n}$ be spanned by $n$ copies
of the row $(1,3)$ on disjoint pairs of coordinates, and $T$ the matrix of $n$ copies of $(1,1)$; then $\bin
L=\rowtwo T$, $\mur(L)=3^n$ and $\beta=\lfloor n\log_23\rfloor$. Let $X$ be the set of second coordinates of the
pairs, and recall the reductions $L_3$ and $R_3$ modulo $3$ (\cref{sec:prelim}). Then $\dim\proj{L}{X}=n$ while $\proj{(L_3)}{X}=0$, as $L_3$ is spanned by the vectors
$(1,0)$ on the pairs; so projecting to $X$ loses rank $n$ under reduction modulo $3$. For $R$ as in (i) this loss
is zero. A set of coordinates on which the rows of a lattice basis of $R_{\Z}$ are independent completes to a basis
set, where the maximal minor is a nonzero normalized maximal minor of $R$ (\cref{lem:prelim:lattice}(i)), a power of
two up to sign, hence nonzero modulo $3$, so $\dim\proj{(R_3)}{X}=\dim\proj{R}{X}$. Reducing $(L\cap R)_{\Z}$ modulo
$3$ gives a common subspace of $L_3$ and $R_3$ of dimension $\dim(L\cap R)$, and reduction keeps the dimensions of
$L$ and $R$ (\cref{lem:prelim:lattice}(i)). So $\dist(L_3,R_3)\le\dist(L,R)$. By \cref{lem:prelim:dist}, the rational projections to $X$ and the
reduced ones each differ in dimension by at most $\dist(L,R)$. Hence $n\le2\dist(L,R)$.

Part~III proves \cref{thm:approx}. Combined with \cref{thm:near-regular}, which supplies $T$, it shows that every
rational space of bounded maximal-minor ratio lies within bounded distance of a coordinate direct sum of spaces of TU
blocks coupled through a signed graph with few disjoint unbalanced cycles.

\begin{corollary}[Spaces of bounded $\mur$ near TU blocks coupled through a signed graph]\label{cor:near-signed}
For every $D\ge1$ put $K_D=c_B(C(D)+\lfloor\log_2D\rfloor)$, with $C(D)$ from \cref{thm:near-regular} and $c_B$ from
\cref{thm:approx}. Given an integral basis of a rational space $L$ with $\mur(L)\le D$, one constructs in strongly
polynomial time a space $R$ with the properties (i)--(iii) of \cref{thm:approx} for $K=K_D$: $\dist(L,R)\le K_D^2$, the
absolute values of the nonzero normalized maximal minors of $R$ are powers of two at most $2^{K_D}$, $R$ is a coordinate
direct sum of row spaces and kernels of explicitly given systems in edge form, and the disjoint union of their link
graphs has no $K_D+1$ vertex-disjoint unbalanced cycles.
\end{corollary}

\begin{proof}
By \cref{lem:prelim:chart} compute an integral basis matrix of $L$ with entries at most $D$, and from it a basis of
$\bin L$ by \cref{lem:prelim:minors}(ii). These inputs are short, and so is the TU matrix produced below, so the
bit-model algorithms of \cref{lem:prelim:minors}(ii) and \cref{thm:near-regular} run in strongly polynomial time on
them (\cref{sec:prelim:model}). By \cref{thm:near-regular} applied to $\bin L$ itself, this gives a TU matrix $T$ with
$\dist(\bin L,\rowtwo T)\le C(D)$. Then $\beta\le C(D)+\lfloor\log_2D\rfloor$, so $K=c_B\beta\le K_D$, and
\cref{thm:approx} with $T$ gives $R$, in strongly polynomial time since $\mur(L)\le D$. Properties (i)--(iii) for $K$
imply them for $K_D\ge K$.
\end{proof}

\subsection{Box optimization on TU blocks coupled through a signed graph}

\begin{tooltheorem}[Box optimization on TU blocks coupled through a signed graph]\label{thm:box-opt}
Fix integers $D,g\ge1$ and $h,q\ge0$. Suppose given an independent system of TU blocks coupled through a signed
graph on $E$ (\cref{def:tools:system}) whose link graph has no $q+1$ vertex-disjoint unbalanced cycles, counting
cycles of length two. Let $R$ be its row space or its kernel, and suppose given an integral basis matrix of a space
$Z\subseteq R$ with $\dim R-\dim Z\le h$ and $\mur(R),\mur(Z)\le D$. Then the labeled box problem
\eqref{eq:prelim:box} on every rational translate $y_0+Z$, with a label constraint in any finite abelian group of
order at most $g$, is solved by a deterministic strongly polynomial algorithm.
\end{tooltheorem}

The translates are those of the subspace $Z$, not of $R$: this is what allows \cref{sec:main-proofs} to impose a bounded
number of extra equations. Part~IV proves \cref{thm:box-opt}.

\subsection{From Theorem B to Theorem C}

\begin{lemma}[Interface]\label{lem:tools:interface}
Let $R$ be the output of \cref{thm:approx}, with constant $K$, and put $q=K$. Let $E^{\mathrm{row}}$ be the union of
the coordinate sets of the factors given as row spaces and $E^{\ker}$ that of the factors given as kernels, so
$R=R^{\mathrm{row}}\oplus R^{\ker}$ with $R^{\mathrm{row}}\le\Q^{E^{\mathrm{row}}}$ and $R^{\ker}\le\Q^{E^{\ker}}$.
Then there are independent systems of TU blocks coupled through a signed graph, on $E^{\mathrm{row}}$ and on
$E^{\ker}$, computable from the systems in edge form of \cref{thm:approx} in linear time, such that $R^{\mathrm{row}}$
is the row space of the first and $R^{\ker}$ the kernel of the second. Their link graphs have together no $q+1$
vertex-disjoint unbalanced cycles, and $\mur(R^{\mathrm{row}}),\mur(R^{\ker})\le2^K$.
\end{lemma}

\begin{proof}
Consider one system $\binom{M}{P}$ in edge form. Keep the matrix, keep each block $M_i$ with the list
$\set{0}\cup\set{\epsilon_ue_u}$ of its terminals, and make every edge column $j$ a block without rows: its kernel is
$\Q e_j$, its circuits are $\pm e_j$, and we give it the list $\set{0}$ if the column is zero, $\set{0,\epsilon e_u}$
if it is $\epsilon e_u$, and $\set{0,\epsilon e_u,-\epsilon'e_v}$ if it is $\epsilon e_u+\epsilon'e_v$. Then
$P(\pm e_j)$ is a difference of two listed elements, as $\epsilon e_u+\epsilon'e_v=\epsilon e_u-(-\epsilon'e_v)$, so
\cref{def:tools:system} holds. The new list of an edge column $\epsilon e_u+\epsilon'e_v$ links $u$ and $v$ with sign
$\epsilon\cdot(-\epsilon')$, the sign the edge form assigns, and the lists of the blocks give the same links as
before; so the link graph is unchanged.

Now group the systems of the row-space factors into one block-diagonal system on $E^{\mathrm{row}}$, keeping their
vertex sets disjoint, and likewise the kernel factors on $E^{\ker}$. A block-diagonal combination of matrices of full row rank has
full row rank, its row space is the direct sum of the row spaces and its kernel the direct sum of the kernels, and its
link graph is the disjoint union of the link graphs; so \cref{thm:approx}(iii) bounds the packing of unbalanced cycles
of both systems together by $q=K$. Finally $R^{\mathrm{row}}=\proj{R}{E^{\mathrm{row}}}$ and
$R^{\ker}=\proj{R}{E^{\ker}}$, so both have $\mur$ at most $\mur(R)\le2^K$ by \cref{lem:prelim:minors}(i) and
\cref{thm:approx}(i).
\end{proof}

\section{Proofs of the main theorems}\label{sec:main-proofs}

This section derives the main theorems from Theorems~A, B and~C. \Cref{sec:main:box} proves \cref{thm:box}, the
labeled box problem at bounded maximal-minor ratio; it is the only place where the three tools are used.
\Cref{sec:main:tree} proves \cref{thm:tree} on spaces along a tree with \cref{thm:box} at the leaves, and
\cref{sec:main:ip} deduces \cref{thm:main} on integer programs.

\subsection{The labeled box problem at bounded maximal-minor ratio}\label{sec:main:box}

Recall that \cref{thm:box} asserts, for fixed $D,g\ge1$, a deterministic strongly polynomial algorithm for the
labeled box problem \eqref{eq:prelim:box} on $y_0+L$ when $\mur(L)\le D$ and the group has order at most $g$, the space
being given by an integral basis or by integral equations.

The idea is to replace $L$ by a product of two spaces on which Theorem~C optimizes. Theorems~A and~B give a nearby
space $R=R^{\mathrm{row}}\oplus R^{\ker}$ split into a row-space part and a kernel part. Inside $L$ we keep only the
directions of each part that stay in $L$ when the other part is switched off. This product $Z^{\mathrm{row}}\oplus
Z^{\ker}$ has bounded codimension in
$L$, so in a narrow box we can enumerate its translates, and on each translate the two parts are optimized
independently.

\begin{proof}[Proof of \cref{thm:box}]
If $N=0$ test the empty vector. Otherwise apply \cref{lem:prelim:clip}: after it, the box is finite of width
$W\le2(\dim L+g-1)D\le2(N+g)D$, and it suffices to solve the new instance, whose profit may be zero.

\emph{The approximating product.} By \cref{cor:near-signed} compute a space $R$, the output of \cref{thm:approx}
for a TU matrix supplied by \cref{thm:near-regular}, with constant $K\le K_D=c_B(C(D)+\lfloor\log_2D\rfloor)$. By
\cref{lem:tools:interface}, $R=R^{\mathrm{row}}\oplus R^{\ker}$ on $E=E^{\mathrm{row}}\sqcup E^{\ker}$. Put
\[
  U=L\cap R,\qquad k_L=\dim L-\dim U,\qquad k_R=\dim R-\dim U ,
\]
so $k_L,k_R\le\dist(L,R)\le K_D^2$, and for $\star\in\set{\mathrm{row},\ker}$ let
\[
  Z^\star=\set{z\in R^\star:\ z\text{ extended by zeros lies in }L}=\sect{U}{E^\star}.
\]
The space $Z^\star$ is the kernel of the map $R^\star\to R/U$, $z\mapsto z+U$ (with $z$ extended by zeros), whose image
has dimension at most $k_R$; so $\dim R^\star-\dim Z^\star\le k_R$. The space $Z=Z^{\mathrm{row}}\oplus Z^{\ker}$ lies
in $U\subseteq L$, and
\[
  \dim L-\dim Z\le\dim L-\dim R+2k_R=k_L+k_R\le2K_D^2 .
\]
By \cref{lem:prelim:meet}, $\mur(U)\le\binom{k_L+k_R}{k_L}\mur(L)\mur(R)\le D_0:=\binom{2K_D^2}{K_D^2}D\,2^{K_D}$, and
by \cref{lem:prelim:minors}(i), $\mur(Z^\star)\le\mur(U)\le D_0$; also $\mur(R^\star)\le2^{K_D}\le D_0$ by
\cref{lem:tools:interface}. Hence each $Z^\star$, inside the system for $R^\star$ given by \cref{lem:tools:interface},
satisfies the hypotheses of \cref{thm:box-opt} with the constants $D_0$, $g$, $h=K_D^2$ and $q=K_D$, which depend
only on $D$ and $g$.

\emph{Equations for the product.} Compute bases of $U=L\cap R$ and of its sections $Z^\star$ by elimination; by
\cref{lem:prelim:chart} each $Z^\star$ then has an integral basis and integral equations on $E^\star$ with entries at
most $D_0$. Extended by zeros to $E$, the equations of $Z^{\mathrm{row}}$ and of $Z^{\ker}$ together cut $Z$ out of
$\Q^E$, hence out of $L$. Keep a maximal subset of them that is linearly independent as functionals on $L$, and let $F$
be the matrix of the kept rows. Then $L\cap\ker F=Z$, the matrix $F$ has at most $\dim L-\dim Z\le2K_D^2$ rows, and
its entries are at most $D_0$ in absolute value.

\emph{Enumerating translates of the product.} For every feasible $y$ of the narrowed instance, each entry of $Fy$ is
an integer in an interval of length at most $ND_0W$, computed from the box ends and the signs of the
coefficients. Enumerate all integral vectors $\tau$ in the product of these intervals; there are at most
$(1+ND_0W)^{2K_D^2}$ of them. For each $\tau$, compute some $y_\tau\in y_0+L$ with $Fy_\tau=\tau$, or skip $\tau$
if there is none. Then
\[
  \set{y\in y_0+L: Fy=\tau}=y_\tau+Z=(y_\tau|_{E^{\mathrm{row}}}+Z^{\mathrm{row}})\times(y_\tau|_{E^{\ker}}+Z^{\ker}).
\]
The box, the profit and the label all split over $E^{\mathrm{row}}\sqcup E^{\ker}$. For each $r^{\mathrm{row}}\in G$
and $r^{\ker}=r-r^{\mathrm{row}}$ solve the labeled box problem on $y_\tau|_{E^\star}+Z^\star$, with the restrictions
of the box, of $p$ and of $\gamma$ and target $r^\star$, by \cref{thm:box-opt}; an empty coordinate set contributes the
empty vector, of label $0$. Since the box is finite, each call returns an optimum or reports infeasibility. Keep the
best concatenation of two optima over all $\tau$ and $r^{\mathrm{row}}$, and report infeasibility if no pair of calls
succeeds.

\emph{Correctness and running time.} Every feasible $y$ of the narrowed instance lies in the fiber $\tau=Fy$, and its
two parts are feasible for the calls with $r^{\mathrm{row}}=\gamma|_{E^{\mathrm{row}}}^\top y|_{E^{\mathrm{row}}}$; conversely every pair of feasible parts
of one fiber concatenates to a feasible point, with additive profit and label. Hence the best concatenation is an
optimum of the narrowed instance, and \cref{lem:prelim:clip} turns it, or a feasible point together with the
stored direction, into the answer for the original instance. The number of calls to \cref{thm:box-opt} is at most
$2g(1+ND_0W)^{2K_D^2}$, polynomial in $N$ for fixed $D$ and $g$ since $W\le2(N+g)D$; each call and all linear algebra, done by
Gaussian elimination from bases with small entries, are strongly polynomial, and only a bounded number of elimination stages are
composed.
\end{proof}

By \cref{lem:prelim:minors}(i) every coordinate minor $L'$ of $L$ has $\mur(L')\le\mur(L)$, so \cref{thm:box} applies
to translates of coordinate minors directly.

\subsection{Spaces along a tree}\label{sec:main:tree}

Recall the setting of \cref{thm:tree}: a tree $\mathcal T$ whose leaf parts $S$ have $\mur(\sect{L}{S})\le D$ and
$\conn_L(S)\le k$, the width $W$, the shores, the counts $\omega(S)$ and $B(o)$, and $B=\min_oB(o)$; there is no global
bound on $\mur(L)$.

Fix integral equations $Q$ with $\ker Q=L$ and at most $N$ rows, computed by elimination from the input with a number
of operations polynomial in $N$ and the number of given equations or basis vectors. For a set $S\subseteq E$ write
$Q_S$ for the columns of $Q$ in $S$ and $\bar S=E\setminus S$. The \emph{interface value} of an integral point $y_S$ of
$\proj{(y_0+L)}{S}$ is $Q_Sy_S$. Two points of $\proj{(y_0+L)}{S}$ have the same interface value exactly when their
difference, extended by zeros, lies in $L$, that is, lies in $\sect{L}{S}$; so the interface values of the points in
a box are the classes counted by $\omega(S)$. The \emph{interface table} of $S$ stores, for each pair of an interface
value and a label $\gamma_S^\top y_S\in G$ that occurs, an integral point $y_S$ of $\proj{(y_0+L)}{S}$ in the box with
this pair and the largest profit $p_S^\top y_S$. Its size is at most $g\,\omega(S)$.

\begin{lemma}[Interface table rule]\label{lem:main:table}
Let $S\subseteq E$ be partitioned into at most three sets $S_j$. The interface table of $S$ is obtained from the
interface tables of the sets $S_j$ as follows: for every choice of one stored point $y_{S_j}$ in each of them, put
$\xi=\sum_jQ_{S_j}y_{S_j}$, keep the choice if $Qy_0-\xi\in\im Q_{\bar S}$, and store the concatenation under
$(\xi,\sum_j\gamma_{S_j}^\top y_{S_j})$ if it has the largest profit among the kept choices with this pair.
\end{lemma}

In words: a subtree can discard all but its best solution for each label and each contribution to the outside
equations.

\begin{proof}
The condition $Qy_0-\xi\in\im Q_{\bar S}$ says that some rational $y_{\bar S}$ completes the concatenation to a point
of $y_0+L$, so the kept concatenations are exactly the integral points of $\proj{(y_0+L)}{S}$ in the box built from
stored points. Let $y_S$ be any integral point of $\proj{(y_0+L)}{S}$ in the box. Its restriction $y_{S_j}$ is an
integral point of $\proj{(y_0+L)}{S_j}$ in the box, and the interface table of $S_j$ stores a point $y'_{S_j}$ with the
same interface value and label and at least the same profit. The difference $y'_{S_j}-y_{S_j}$, extended by zeros,
lies in $L$. So replacing each $y_{S_j}$ by $y'_{S_j}$ keeps the point in $\proj{(y_0+L)}{S}$, keeps its interface
value and label, and does not decrease its profit. The rule therefore finds a best point for every pair that occurs.
\end{proof}

\begin{lemma}[Counting interface values]\label{lem:main:count}
Let $S\subseteq E$ and let $Q'$ be an integral matrix with columns $S$ and entries at most $c_{\mathrm{eq}}$ in
absolute value whose kernel meets $\proj{L}{S}$ in $\sect{L}{S}$. Then the interface values of the integral points of
$\proj{(y_0+L)}{S}$ in a box of width at most $W$ number at most $(1+Nc_{\mathrm{eq}}W)^{\conn_L(S)}$, and at most that
many solutions of linear systems list translates of $\sect{L}{S}$, each contained in the fiber of a single interface
value, among which are the fibers of all these interface values.
\end{lemma}

\begin{proof}
On $\proj{L}{S}$ the rows of $Q'$ have rank $\conn_L(S)$, since their common kernel there is $\sect{L}{S}$. Choose
$\conn_L(S)$ rows independent on $\proj{L}{S}$; their values determine the values of all rows of $Q'$ on
$\proj{(y_0+L)}{S}$, and hence the class modulo $\sect{L}{S}$. Each chosen row takes integral values in an interval of
length at most $Nc_{\mathrm{eq}}W$ on the box. For each tuple of values, intersecting $\proj{(y_0+L)}{S}$ with the
chosen equations gives either nothing or a translate of $\sect{L}{S}$.
\end{proof}

\begin{proof}[Proof of \cref{thm:tree}]
If some bound is infinite, so that $W=2(N+g)c_\infty$, apply \cref{lem:prelim:circuitclip} with the bound $c_\infty$; this uses a number of operations polynomial in
$N+c_\infty\le N+W$ and the number of given equations or basis vectors, and leaves a box of width at most $W$. Otherwise the box is finite of width $W$. In both cases it
suffices to solve the problem on a finite box of width at most $W$.

\emph{Leaf interface tables.} Let $S$ be a leaf part. By \cref{lem:prelim:chart}, applied to $\sect{L}{S}$ with $\mur\le D$,
compute integral equations $Q'$ for $\sect{L}{S}$ with entries at most $D$. By \cref{lem:main:count} with $D$ in
place of $c_{\mathrm{eq}}$, at most $(1+NDW)^k$ translates $y_S+\sect{L}{S}$ are listed, each in the fiber of a single
interface value on $\proj{(y_0+L)}{S}$, and among them are all fibers that meet the box. For each listed translate and
each label $a\in G$, solve the labeled box problem on $y_S+\sect{L}{S}$ with the box, profit and labels restricted to
$S$ and target $a$ by \cref{thm:box}, which applies because $\mur(\sect{L}{S})\le D$; the box is finite, so each call
returns an optimum or reports infeasibility. Storing each optimum under its interface value $Q_Sy_S$ and label gives
the interface table of $S$, since each listed translate lies in a single fiber. This takes at most $g(1+NDW)^k$ calls,
each strongly polynomial.

\emph{Rooted runs.} For a vertex $o$ of $\mathcal T$, the run rooted at $o$ processes the vertices in order of
decreasing distance from $o$. A leaf other than $o$ passes its interface table toward $o$; every other vertex combines
the interface tables it receives, at most two, by \cref{lem:main:table}, and passes the result on; the root combines the at most
three interface tables it receives, together with its own leaf interface table if it is a leaf. Every interface
table passed toward $o$ is the interface table of a shore whose component avoids $o$, so it has at most $g\,B(o)$
entries. At the root the interface table of $E$ has a single interface value, $Qy_0$, and its entry with label $r$, if
any, is an optimum; otherwise the instance is infeasible. For a root $o$ with $B(o)=B$ every combination step handles at most $(gB)^2$ tuples, and the root at most
$(gB)^3$ or $gB\cdot g(1+NDW)^k$, each tuple costing one membership test by elimination.

\emph{Choosing the root.} The value $B$ and a minimizing vertex are not known. Run the rooted runs for all vertices in
parallel, giving each one operation in turn, and stop when the first run finishes; every run that finishes gives a
correct answer. In each run, generate tuples one at a time and store
only entries already computed. Use nested loops over the existing tables
rather than allocating a vector for the product of their sizes. Thus even
an unfinished run stores at most one additional entry per operation, with
indices bounded by the input dimensions and the work already performed.
The run at a minimizing vertex finishes within a number of operations polynomial in $N$, $W$, $B$, the
number of vertices and the number of given equations or basis vectors, so the interleaved algorithm does too, up to a factor equal to the number of vertices. Every
linear system is built afresh from the input bases, so no bit length accumulates along the tree.

\emph{The criterion on equations.} Call a shore \emph{light} if $\sect{L}{S}$ has integral equations with entries at
most $c_{\mathrm{eq}}$. Restricting such equations to the columns of a subset $S'\subseteq S$ gives equations with
entries at most $c_{\mathrm{eq}}$ for $\sect{L}{S'}$, since the vectors of $\sect{L}{S}$ supported on $S'$ form
$\sect{L}{S'}$. Orient every edge of $\mathcal T$ toward a shore that is not light, if there is one, and arbitrarily
otherwise. Following the orientation from any vertex ends at a sink $o$. Each shore of an edge at $o$ on the side away
from $o$ is light, since one of the two shores of that edge is light and the edge points into $o$; and every shore
whose component avoids $o$ is contained in one of these, hence also light. By \cref{lem:main:count} and
$\conn_L(S)\le k$, each such shore has $\omega(S)\le(1+Nc_{\mathrm{eq}}W)^k$, so $B\le
B(o)\le(1+Nc_{\mathrm{eq}}W)^k$. No equations need to be
given: they enter only this bound, not the algorithm.
\end{proof}

When $L$ is given as $\ker Q$ for an integral matrix $Q$ whose entries and the circuits of $\ker Q$ are bounded by $c_\infty$, every
section $\sect{L}{S}=\ker Q_S$ has equations with entries at most $c_\infty$. Since \cref{lem:prelim:circuitclip} applies to every box,
we may first narrow the box to width at most $2(\dim L+g-1)c_\infty\le2(N+g)c_\infty$ and then run the algorithm with this width.
With $W\le2(N+g)c_\infty$ the criterion on equations, with $c_{\mathrm{eq}}=c_\infty$, gives $B\le
(1+2N(N+g)c_\infty^2)^k$. So for a tree whose edges all have order at most $k$ and leaf parts with
$\mur(\sect{L}{S})\le D$, the algorithm uses a number of operations polynomial in $N$, $c_\infty$, the number of rows of
$Q$ and the size of $\mathcal T$. Cunningham and Geelen \cite[Theorem~6]{CunninghamGeelen} solve integer programs $\max\set{c^\top x:Mx=b,\ x\ge0,\
x\in\Z^n}$ with $M\in\Z^{m\times n}$ and $b\in\Z^m$ both nonnegative, given a branch decomposition of the column matroid of $M$ of
width $\bw$, in time $O((\norm{b}_\infty+1)^{2\bw}mn+m^2n)$, by dynamic programming over the decomposition; with
bounds on the variables, nonnegativity of $M$ can be dropped \cite[Section~6]{CunninghamGeelen}. \Cref{thm:tree}
replaces the bounded width of every cut by bounded $\mur$ at the leaves and counts interface values only on one side of
each cut.

\subsection{Integer programs}\label{sec:main:ip}

Recall that \cref{thm:main} concerns $\max\set{c^\top x:Ax\le b,\ x\in\Z^n,\ \gamma^\top x=r}$ with $A\in\Z^{m\times
n}$ whose rank-order minors are at most $\Delta$ in absolute value, $b\in\Z^m$, $c\in\Q^n$, and a label constraint in
a group of order at most $g$, for fixed $\Delta$ and $g$. As in \cite[Section~11]{GroupIP}, we pass to the
values $y=Ax$.

\begin{proof}[Proof of \cref{thm:main}]
Multiply $c$ by the product of its denominators to make it integral. The
\emph{lineality space} consists of the directions along which one can move
arbitrarily far in both senses without changing $Ax$. It is $\ker A$.
If $c$ does not vanish on this space, choose a nonsingular submatrix of order
$\operatorname{rank} A$. Set one nonbasic variable to the determinant of this
submatrix and the other nonbasic variables to zero, and solve for the basic
variables so that $Ax=0$. Cramer's rule gives integral vectors, and varying
the chosen nonbasic variable gives a basis of $\ker A$ over $\Q$.
For rank zero use the unit vectors. Take a basis vector of nonzero profit,
choose its sign and multiply by $|G|$ to obtain $w\in\Z^n$ with
$Aw=0$, $c^\top w>0$ and $\gamma^\top w=0$.
Keep $w$ and solve only the feasibility problem below, with zero objective.
Any feasible point returned, together with $w$, certifies unboundedness of
the original problem. If no point exists, the original problem is infeasible.

The objective now in use vanishes on $\ker A$. Apply
\cite[Lemma~H.1]{GroupIP} to remove this space. The reduced integral matrix
$A'\in\Z^{m\times n'}$ has full column rank, the same column space, and
maximal minors of absolute value at most $\Delta$. Its label group is a quotient
of $G$. The reduction lifts feasible points and, when needed, improving directions
in strongly polynomial time for fixed $\Delta$ and $g$. We can therefore assume
full column rank. If $n=0$, test $0\le b$ and $0=r$.

Choose a set $I$ of $n$ rows with $A_I$ nonsingular, so $\abs{\det A_I}\le\Delta$. Every integral $y\in\col A$ is
$y=Ax$ for a unique rational $x=A_I^{-1}y_I$. Write $\Pi(x)=\gamma^\top x$. By \cite[Lemma~11.1]{GroupIP}, we can reject an unattainable
target or construct, in strongly polynomial time, a group $\hat G$ of order $\abs{\det A_I}\cdot|\Pi(\Z^n)|\le\Delta g$, a homomorphism $\psi:\Z^I\to\hat G$ and a target $\hat r$ such that $\psi(y_I)=\hat r$ holds
exactly when $A_I^{-1}y_I$ is integral and has label $r$. This combines integrality and the label into one group, a
device that goes back to Gomory's group relaxations (see \cite[Section~24.2]{Schrijver}). A related congruence appears
after a unimodular change of variables in \cite[Proposition~2.3]{Trimodular}. Now solve, by \cref{thm:box} with
$D=\Delta$ and the group bound $\Delta g$, the labeled box problem on the space $\col A\le\Q^m$, whose ratio
$\mur(\col A)$ is at most $\Delta$, with the bounds $y\le b$, the integral profit $\abs{\det A_I}\,c^\top A_I^{-1}y_I$
on the coordinates $I$ (integral since $\abs{\det A_I}A_I^{-1}$ is the adjugate up to sign), the labels $\psi(e_i)$ on
$i\in I$ and $0$ elsewhere, and the target $\hat r$. Its feasible points are exactly the vectors $Ax$ for the feasible
$x$, with the objective multiplied by $\abs{\det A_I}>0$. An improving direction $w'$ is integral with
$\psi(w'_I)=0$; the kernel of $\psi$ is $A_I\ker\Pi$, so $w=A_I^{-1}w'_I$ is integral, has label $0$, satisfies
$Aw=w'\le0$, and has $c^\top w>0$.
\end{proof}

\part{Binary reductions of spaces of bounded maximal-minor ratio are close to regular}\label{part:II}
\section{Arithmetic of the binary reduction}\label{sec:arith}

This section compares a rational space with its binary reduction and proves that the layer number of the reduction is
at most twice the binary logarithm of~$\mur$. Part~II uses this bound in every step, and \cref{sec:dist} turns it
into tools for bounding the distance to regularity.

\subsection{Outline of Part II}\label{sec:arith:outline}

Part~II proves \cref{thm:near-regular}: for every fixed~$D$, every coordinate minor of $\bin{L}$ and of
$\bin{L}^{\perp}$ is within bounded distance of a regular binary space when $\mur(L)\le D$. A totally unimodular
matrix whose binary row space is that close is found in polynomial bit time from a binary basis of the minor.

The proof is by contradiction from a minimal counterexample. Two preparations come first. In
\cref{sec:arith} we recall from \cref{sec:prelim} that $\bin{(L^{\perp})}=\bin{L}^{\perp}$ and
$\mur(L^\perp)=\mur(L)$, and we prove that the \emph{layer number} $\layers(\bin{L})$, the largest number of
nonregular layers along an ordered partition of the elements, is at most $2\lfloor\log_2\mur(L)\rfloor$
(\cref{thm:arith:layers}). Since regularity is preserved and the distance to regularity is invariant under orthogonal
complements and does not increase on coordinate minors (\cref{lem:arith:basic}), it suffices to bound
$\dreg(\bin{L})$. In \cref{sec:dist} we collect what bounded layer number gives: bounded distance at bounded
branch-width (\cref{thm:dist:bw}), the graphic structure of a regular space under a choice of small sides
(\cref{thm:dist:graphic}), a reduction theorem (\cref{thm:dist:reduction}), stability under device compression
(\cref{thm:dist:compress}), and the recovery algorithm (\cref{thm:dist:recovery}).

The argument proper has eight steps.
\begin{enumerate}
  \item \emph{Minimal counterexample} (\cref{sec:cliques}). Take the least $D$ for which the distance is unbounded,
  and for each $n$ a space with fewest elements whose reduction has symmetric distance at least $n$ from every regular
  space. Along this sequence the layer number stays bounded, the distance tends to infinity in both polarities, and
  on every cut of order~$j$ the smaller shore has size at most $s(j)$, for one nondecreasing function~$s$.
  \item \emph{No large cliques} (\cref{sec:cliques}). For some fixed $p\ge5$, neither the reduction nor its
  orthogonal complement has a minor $M(K_p)$; otherwise a graphic frame with small cells would force bounded
  distance through \cref{thm:dist:reduction}.
  \item \emph{A wall in one polarity} (\cref{sec:cliques}). Grid minors grow, by the grid theorem of Geelen,
  Gerards and Whittle \cite[Theorem~1.1]{GGWgrid}, and with the layer number bounded one
  polarity projects exactly onto the cut spaces of growing subdivided walls.
  \item \emph{An exact rational wall} (\cref{sec:cliques}). Passing to the rational space of that polarity, which
  has the same $\mur$, it projects exactly onto the rational gradients of a smaller subdivided wall inside each
  wall, of order still tending to infinity.
  \item \emph{A regular square} (\cref{sec:disk}). Near a growing central square of the wall, a nearby space has all
  wall gradients and a product of local relations with regular projection.
  \item \emph{A rural compass} (\cref{sec:disk}). A bounded edit, a device compression and another bounded edit (\cref{def:dist:amalgam}) give
  a rural compass of growing height with an apex.
  \item \emph{A deep disk} (\cref{sec:disk}). A second device compression gives a deep disk or a layered apex grid,
  across a cut whose two shores have projections of width tending to infinity.
  \item \emph{The contradiction} (\cref{sec:amalgam}). At such a cut one polarity is within bounded distance of a
  graphic amalgam. By \cref{thm:dist:compress}, after two rounds of edits and compressions no polarity can be.
\end{enumerate}
The recovery algorithm of \cref{thm:dist:recovery}, applied with the bound just proved, gives the algorithmic part.
\Cref{fig:arith:map} shows how the sections depend on each other.

\begin{figure}[b]
\centering
\begin{tikzpicture}[
  box/.style={draw, rounded corners=2pt, align=center, font=\small, inner sep=4pt, fill=black!4},
  arr/.style={-{Stealth[length=2.2mm]}, thick, black!70}]
\node[box] (a) at (0,0) {Section~\ref{sec:arith}\\ binary reduction,\\ layer bound};
\node[box] (b) at (3.6,0) {Section~\ref{sec:dist}\\ width, readouts,\\ reduction theorem,\\ compression, recovery};
\node[box] (c) at (7.4,1.1) {Section~\ref{sec:cliques}\\ minimal counterexample,\\ exact rational wall};
\node[box] (d) at (7.4,-1.1) {Section~\ref{sec:disk}\\ regular square,\\ compass, deep disk};
\node[box] (e) at (11.0,0) {Section~\ref{sec:amalgam}\\ contradiction,\\ \cref{thm:near-regular}};
\draw[arr] (a) -- (b);
\draw[arr] (b) -- (c);
\draw[arr] (b) -- (d);
\draw[arr] (c) -- (d);
\draw[arr] (d) -- (e);
\draw[arr] (c) -- (e);
\draw[arr] (b.south) to[out=-30,in=-150] (e.south);
\end{tikzpicture}
\caption{Dependencies among the sections of Part~II.}\label{fig:arith:map}
\end{figure}

\subsection{Spaces, layers and distance}\label{sec:arith:prelim}

We use the projections, sections, coordinate minors, connectivity, distances and regular spaces of \cref{sec:prelim}
for binary spaces, with \cref{lem:prelim:dist,lem:prelim:regular} throughout. In the column matroid $M(V)$, with rank
function $r_V(S)=\dim\proj{V}{S}$, projection onto $S$ deletes $E\setminus S$ and the section on $S$ contracts
$E\setminus S$ \cite[Proposition~3.1.6]{Oxley}, and $\conn_V(S)=r_V(S)+r_V(E\setminus S)-\dim V$. A binary space $V$
is regular exactly when $M(V)$ is a regular matroid \cite[Theorem~6.6.3 and Lemma~10.1.3]{Oxley}, and by Tutte's
excluded-minor theorem exactly when $M(V)$ has no minor isomorphic to the Fano plane $F_7$ or its dual $F_7^*$
\cite[Theorem~10.1.2]{Oxley}.

\begin{definition}[Layers]\label{def:arith:layers}
Let $V$ be a binary space on $E$ and let $(E_1,\dots,E_t)$ be an ordered partition of $E$ into possibly empty
parts, with $E_{\le j}=E_1\cup\dots\cup E_j$. The $j$-th \emph{layer} is the coordinate minor
$(\proj{V}{E_{\le j}})[E_j]$: set the earlier parts to zero and project onto $E_j$. The \emph{layer number}
$\layers(V)$ is the largest number of nonregular layers over all ordered partitions of~$E$.
\end{definition}

Thus $\layers(V)=0$ exactly when $V$ is regular. The same count results if the layers are written
$(\sect{V}{E\setminus E_{\le j-1}})|E_j$, since both are the vectors of $V$ vanishing on $E_{\le j-1}$, projected to
$E_j$.

\begin{lemma}[Basic properties]\label{lem:arith:basic}
Let $V,V',V''$ be binary spaces on~$E$ and $X\subseteq E$.
\begin{enumerate}
  \item Regular spaces are closed under direct sums, and with \cref{lem:prelim:regular} under coordinate minors and
  orthogonal complements.
  \item Both $\dist$ and $\dsym$ do not increase when both spaces are intersected with a common subspace. With
  \cref{lem:prelim:dist}, both satisfy the triangle inequality, are invariant under orthogonal complements, and do not
  increase under a common linear map.
  \item By \cref{lem:prelim:regular}, $\dreg(V^\perp)=\dreg(V)$ and $\dreg$ does not increase on coordinate minors.
  \item Connectivity satisfies $\conn_{V^\perp}=\conn_V$ and does not increase on coordinate minors.
  \item The layer number satisfies $\layers(V^\perp)=\layers(V)$, does not increase on coordinate minors, and
  $\layers(\proj{V}{X})+\layers(\sect{V}{E\setminus X})\le\layers(V)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The block-diagonal sum of TU matrices is TU \cite[Section~19.4, (44)]{Schrijver}. (2) Intersecting with a common
subspace $F$ embeds $(V'\cap F)/(V'\cap V''\cap F)$ in $V'/(V'\cap V'')$, and likewise with $V'$ and $V''$ exchanged. (4) The
identity $\conn_{V^\perp}=\conn_V$ is shown in \cref{sec:prelim}, and the minor statement is
\cite[Corollary~8.2.5]{Oxley}.

(5) Every minor is a section of a projection, $\sect{(\proj{V}{S})}{T}$ with $T\subseteq S$ (\cref{sec:prelim}). Given an
ordered partition $(E_1,\dots,E_t)$ of $T$, consider the ordered partition
$(S\setminus T,E_1,\dots,E_t,E\setminus S)$ of $E$. By the second description of layers after
\cref{def:arith:layers}, its layer at $E_j$ consists of the restrictions to $E_j$ of the vectors of $V$ vanishing on
$(S\setminus T)\cup E_1\cup\dots\cup E_{j-1}$, which is the $j$-th layer of the minor. So the minor has at most
$\layers(V)$ nonregular layers. In the same way, concatenating an ordered partition of $X$ with one of $E\setminus X$
gives an ordered partition of $E$ whose layers are those of $\proj VX$ followed by those of $\sect V{E\setminus X}$.
For the complement, reverse an ordered partition $(E_1,\dots,E_t)$. The layer of
$V^\perp$ at $E_j$ is $\proj{(\sect{(V^\perp)}{E_{\le j}})}{E_j}$, and by the identities
$(\proj PS)^\perp=\sect{(P^\perp)}{S}$ and $(\sect PS)^\perp=\proj{(P^\perp)}{S}$ of \cref{sec:prelim} its
orthogonal complement in $\F_2^{E_j}$ is $\sect{(\proj V{E_{\le j}})}{E_j}$, the $j$-th layer of $V$. Regularity is invariant
under orthogonal complements, so both partitions have the same number of nonregular layers.
\end{proof}

\subsection{The binary reduction}\label{sec:arith:reduction}

Recall the binary reduction $\bin{L}=\Lz\bmod 2$ and the maximal-minor ratio $\mur(L)$ of \cref{sec:prelim}; by
\cref{lem:prelim:lattice}(i), $\mur(L)$ is the largest absolute maximal minor of a lattice basis of $\Lz$. In this part
we write bases of spaces as rows. The \emph{$2$-adic spread} $\spr(L)$ is $\max_I v_2(\det M_I)-\min_I v_2(\det M_I)$,
where $M$ is any rational row basis of $L$, $I$ runs over the column bases of $M$, and $v_2$ is the $2$-adic
valuation; set $\spr(0)=0$.
A change of basis shifts all valuations by one constant, so $\spr$ is well defined. For a lattice basis the gcd of the
maximal minors is one, so $\spr(L)$ is then the largest valuation of a maximal minor, and
$\spr(L)\le\lfloor\log_2\mur(L)\rfloor$.

The duality statements of the next theorem for $\bin L$ and $\mur$ are those of
\cref{lem:prelim:lattice,lem:prelim:minors}; what is new here concerns the spread.

\begin{theorem}[Reduction and duality]\label{thm:arith:reduction}
Let $L\le\Q^E$ be a rational space. Every lattice basis of $\Lz$ reduces modulo two to a basis of $\bin{L}$, so
$\dim\bin{L}=\dim L$. Moreover
\[
  \bin{(L^\perp)}=(\bin{L})^\perp,\qquad \mur(L^\perp)=\mur(L),\qquad \spr(L^\perp)=\spr(L),
\]
and if $\spr(L)=0$, in particular if $\mur(L)=1$, then $\bin{L}$ is regular.
\end{theorem}

\begin{proof}
The equality $\dim\bin L=\dim L$ is \cref{lem:prelim:minors}(ii). A lattice basis spans $\Lz$, so its reduction spans
$\bin L$ with $\dim L$ vectors and is a basis. The first two displayed equalities are
\cref{lem:prelim:lattice}(iv) and~(ii). By \cref{lem:prelim:lattice}(i) and~(ii) the normalized maximal minors of $L^\perp$ are, up to sign, those of $L$ on the
complementary sets, so their valuations agree and $\spr(L^\perp)=\spr(L)$. If $\spr(L)=0$, let $P$ be a lattice basis;
its maximal minors have gcd one, so every nonzero one is odd. Then a set of $\dim L$ elements is a basis for $P$ over $\Q$
exactly when it is one for $P\bmod2$ over $\F_2$. So $M(\bin{L})$ is representable over $\Q$ and over $\F_2$, hence
regular \cite[Theorem~6.6.3]{Oxley}, and $\bin{L}$ is regular.
\end{proof}

\subsection{The drop inequality and the layer bound}\label{sec:arith:layers}

\begin{lemma}[Drop inequality]\label{lem:arith:drop}
Let $L\le\Q^E$, let $S\subseteq E$ and $T=E\setminus S$, and put $\eta_L(S)=r_L(S)-r_{\bin{L}}(S)$. Then $\eta_L(S)\ge0$ and
\[
  \spr(\proj{L}{S})+\spr(\sect{L}{T})+\eta_L(S)\le\spr(L).
\]
Consequently $0\le\conn_L(S)-\conn_{\bin{L}}(S)\le2\spr(L)$.
\end{lemma}

\begin{proof}
The sublattice of $\Lz$ of vectors vanishing on $S$ is a direct summand, since the quotient embeds in $\Z^S$, so $\Lz$
has a lattice basis of the form
\[
  M=\begin{pmatrix} M_S & X\\ 0 & M_T\end{pmatrix},
\]
where $M_S$ is an integral row basis of $\proj{L}{S}$ and $M_T$ is a lattice basis of $\sect{L}{T}\cap\Z^T$. The
rank of $M_S\bmod 2$ is $r_{\bin{L}}(S)$. In the Smith normal form of $M_S$, exactly $\eta_L(S)$ diagonal entries are
even, so every maximal minor of $M_S$ has valuation at least $\eta_L(S)$. Choose column bases $I_S$ of $M_S$ and $I_T$ of $M_T$ of
largest valuation. The block-triangular column basis $I_S\cup I_T$ of $M$ has valuation
$v_2(\det(M_S)_{I_S})+v_2(\det(M_T)_{I_T})\ge \eta_L(S)+\spr(\proj{L}{S})+\spr(\sect{L}{T})$, and this is at most
$\spr(L)$ because $M$ is a lattice basis.

For the consequence, $\dim\bin{L}=\dim L$ (\cref{thm:arith:reduction}) and the formula for $\conn$ in \cref{sec:prelim}
give $\conn_L(S)-\conn_{\bin{L}}(S)=\eta_L(S)+\eta_L(T)$. Spreads are nonnegative, so the inequality just proved,
applied at $S$ and at $T$, puts each of $\eta_L(S)$ and $\eta_L(T)$ between $0$ and $\spr(L)$.
\end{proof}

\begin{lemma}[Lipschitz bound]\label{lem:arith:lipschitz}
For binary spaces $V,V'$ on the same elements,
\[
  \abs{\layers(V)-\layers(V')}\le \dsym(V,V')\le2\dist(V,V').
\]
In particular $\layers(V)\le 2\dreg(V)$, and $\dreg(F_7^{\oplus m})\ge\lceil m/2\rceil$.
\end{lemma}

\begin{proof}
Let $\tilde V\le V$ have codimension $a$, and fix an ordered partition with layers $V_j\ge \tilde V_j$. The kernel of
$\proj{V}{E_{\le j}}\to\proj{V}{E_{\le j-1}}$ is $V_j$, so $\dim V_j=r_V(E_{\le j})-r_V(E_{\le j-1})$, and summing over $j$ telescopes:
$\sum_j(\dim V_j-\dim \tilde V_j)=a$. Hence at most $a$ layers change, and $\abs{\layers(V)-\layers(\tilde V)}\le a$. Apply this to
$V\cap V'$ inside $V$ and inside~$V'$. For a regular $V'$ we have $\layers(V')=0$, which gives the second claim, and the
direct sum $F_7^{\oplus m}$ has $m$ nonregular layers along its summands.
\end{proof}

\begin{theorem}[Sharp layer bound]\label{thm:arith:layers}
For every rational space $L$,
\[
  \layers(\bin{L})\le2\spr(L)\le2\lfloor\log_2\mur(L)\rfloor .
\]
The bound is attained: for every $t\ge0$ there is a rational space $L^{(t)}\le\Q^{14t}$ with $\mur(L^{(t)})=2^t$,
$\spr(L^{(t)})=t$ and $\layers(\bin{L^{(t)}})=2t$.
\end{theorem}

\begin{proof}[Proof of the upper bound]
We induct on $t=\spr(L)$. If $t=0$ then $\bin{L}$ is regular by \cref{thm:arith:reduction}. Let $t\ge1$ and fix an
ordered partition with $m$ parts and layers $V_1,\dots,V_m$. If $m=1$ there is one layer and $1\le2t$, so let
$m\ge2$. For $1\le j<m$, the layers up to $j$ are
layers of $\proj{\bin{L}}{E_{\le j}}$ and the later ones are layers of $\sect{\bin{L}}{E\setminus E_{\le j}}$.

\emph{Case 1: some $j<m$ has $a=\eta_L(E_{\le j})\ge1$.} Put $t_1=\spr(\proj{L}{E_{\le j}})$ and $t_2=\spr(\sect{L}{E\setminus E_{\le j}})$,
so $t_1+t_2+a\le t$ by \cref{lem:arith:drop}. By \cref{lem:prelim:minors}(iii) the binary projection and section have
codimension $a$ in, respectively contain with codimension $a$, the reductions of the rational ones. By
\cref{lem:arith:lipschitz} and induction the number of nonregular layers is at most $(2t_1+a)+(2t_2+a)\le2t$.

\emph{Case 2: no rank is lost at any $E_{\le j}$.} Then the binary projection and section at each $E_{\le j}$ are the reductions
of the rational ones. If some $j$ has both spreads positive, both are at most $t-1$ and sum to at most $t$, and
induction gives the bound. Otherwise let $j^*$ be the last $j$ with $0\le j<m$ and $\spr(\proj{L}{E_{\le j}})=0$, which exists since $E_{\le 0}=\emptyset$
gives spread zero; the spread of
projections is nondecreasing in $j$ by \cref{lem:arith:drop}. Then $\proj{\bin{L}}{E_{\le j^*}}$ is regular, and if
$j^*+1<m$ the section beyond $E_{\le j^*+1}$ has spread zero and is regular. Only $V_{j^*+1}$ can be nonregular.
\end{proof}

For the lower bound we use the $7\times14$ integer matrix
\[
  A_*=\left(\begin{array}{rrrrrrr|rrrrrrr}
   1&1&0&0&1&1&0&-1&-1&0&0&0&0&0\\
   1&0&1&0&1&0&1&-1&-1&0&0&0&0&0\\
  -1&0&0&1&0&-1&1&0&0&0&0&0&0&0\\
   2&0&0&0&0&0&0&-1&-1&-1&-1&0&0&0\\
   0&0&0&0&0&0&0&0&1&1&0&-1&0&0\\
   0&0&0&0&0&0&0&0&1&0&-1&0&-1&0\\
   0&0&0&0&0&0&0&0&0&1&1&0&0&-1
  \end{array}\right)
\]
and $L_*=\row_\Q(A_*)$, with elements $E_1=\set{1,\dots,7}$ on the left and $E_2=\set{8,\dots,14}$ on the right.

\begin{proof}[Proof of the lower bound]
The $\binom{14}{7}=3432$ maximal minors of $A_*$ are evaluated exactly, by Gaussian elimination over the rationals
\cite[Theorem~3.3]{Schrijver}; a reader can repeat this with any exact arithmetic, one determinant for each set of
seven columns. Their absolute values are $0$, $1$ and $2$, with counts $2188$, $928$ and $316$. For instance the minor
on columns $\set{1,2,3,8,9,10,12}$ is $\pm1$ and the one on $\set{1,2,3,4,9,10,12}$ is $\pm2$. Since some maximal minor is $\pm1$, say on the columns $J$, every integral $x=yA_*$ has $y=x_J(A_{*,J})^{-1}$ integral, so
the rows of $A_*$ form a lattice basis of $L_*\cap\Z^{14}$. Hence $\mur(L_*)=2$, $\spr(L_*)=1$, and
$\bin{(L_*)}=\row_{\F_2}(A_*\bmod2)$ by \cref{thm:arith:reduction}.

The two layers of the partition $(E_1,E_2)$ can be checked by hand. Modulo two, rows $4$--$7$ vanish on $E_1$, so
$\proj{\bin{(L_*)}}{E_1}$ is spanned by rows $1$--$3$ on $E_1$, whose seven columns are
\[
  (1,1,1)\T,\ (1,0,0)\T,\ (0,1,0)\T,\ (0,0,1)\T,\ (1,1,0)\T,\ (1,0,1)\T,\ (0,1,1)\T ,
\]
the seven nonzero vectors of $\F_2^3$. This is $F_7$. The section $\sect{\bin{(L_*)}}{E_2}$ has dimension $7-3=4$ and is
spanned by rows $4$--$7$ on $E_2$. Its orthogonal complement in $\F_2^7$ is spanned by
$(0,0,1,1,1,1,0)$, $(0,1,0,1,1,0,1)$ and $(1,0,0,1,0,1,1)$, whose seven columns are again the seven nonzero vectors
of $\F_2^3$; so the section is $F_7^*$. Both layers are nonregular, and $\layers(\bin{(L_*)})=2$ by the upper bound.

Let $L^{(0)}=0\le\Q^0$, with $\mur=1$, $\spr=0$ and no nonregular layer. For $t\ge1$ let $L^{(t)}=L_*^{\oplus t}$. A
nonzero maximal minor of the block-diagonal basis takes seven columns from each block and is the product of the block
minors. Some product is $\pm1$, so this basis is a lattice basis as before, $\mur(L^{(t)})=2^t$ and $\spr(L^{(t)})=t$. The reduction is
$\bin{(L_*)}^{\oplus t}$, and the ordered partition $(E_1^{(1)},E_2^{(1)},\dots,E_1^{(t)},E_2^{(t)})$ of the copies of $E_1$ and $E_2$ in the blocks has $2t$
nonregular layers.
\end{proof}

\begin{remark}\label{rem:arith:witness}
Replacing row~$4$ of $A_*$ by the first unit vector gives a matrix whose $3432$ maximal minors lie in
$\set{0,\pm1}$ (by the same exact check: $448$ of them are nonzero). Normalizing it on a unimodular basis gives a TU matrix whose binary row
space shares the six other rows with $\bin{(L_*)}$. Hence $\dreg(\bin{(L_*)})=1$: the layer number can be twice the
distance to regularity.
\end{remark}

\begin{corollary}[Lower bound]\label{cor:arith:lower}
For every integer $D\ge1$ there is a rational space $L$ with $\mur(L)\le D$ and $\dreg(\bin{L})\ge\lfloor\log_2D\rfloor$.
Hence every constant $C(D)$ as in \cref{thm:near-regular} satisfies $C(D)\ge\lfloor\log_2D\rfloor$.
\end{corollary}

\begin{proof}
Let $t=\lfloor\log_2D\rfloor$ and $L=L^{(t)}$. Then $\mur(L)=2^t\le D$ and $\layers(\bin{L})=2t$ by
\cref{thm:arith:layers}, so $\dreg(\bin{L})\ge t$ by \cref{lem:arith:lipschitz}. The space $\bin{L}$ is a coordinate
minor of itself, so the constant of \cref{thm:near-regular} must be at least~$t$.
\end{proof}

\subsection{Further results: the \texorpdfstring{$2$}{2}-adic linking pairing}\label{sec:arith:pairing}

The rest of this section is not used later. The layer bound counts nonregular layers. A finer invariant reads the
obstruction to regularity from a single integer lift. Let $p$ be a prime and let $V\le\F_p^E$ have dimension $n$. A
\emph{lift} of $V$ is an integer matrix $A\in\Z^{E\times n}$ whose columns reduce modulo $p$ to a basis of $V$; put
$\bar A=A\bmod p$. A \emph{cycle} is a vector $x\in V^\perp$ and a \emph{cocycle} is a vector $y=\bar At\in V$. For a
cycle and a cocycle with disjoint supports, the \emph{linking pairing} is
\[
  \lk_A(x,y)=\tilde x\T A\tilde t/p\bmod p,
\]
where $\tilde x$ and $\tilde t$ are integer lifts and $\tilde x$ is supported on $\supp x$. The numerator is
divisible by $p$ because $x\in V^\perp$, and the value does not depend on the lifts. Replacing $\tilde t$ by
$\tilde t+ps$ changes the numerator by $p\,\tilde x\T As\in p^2\Z$, since $\tilde x\T A\equiv x\T\bar A=0\pmod p$.
Replacing $\tilde x$ by $\tilde x+pr$ with $\supp r\subseteq\supp x$ changes it by $p\,r\T A\tilde t\in p^2\Z$, since
$A\tilde t\equiv y\pmod p$ vanishes on $\supp x$. A \emph{triangular list} for $A$ is a sequence of disjoint pairs
$(x_i,y_i)_{i\le k}$ with $\supp x_i\cap\supp y_j=\emptyset$ for $i\le j$, $\lk_A(x_i,y_i)\ne0$ and $\lk_A(x_i,y_j)=0$
for $i<j$; it is \emph{cross-disjoint} if the supports are disjoint for all $i,j$. For binary $V$ let
$\operatorname{tri}(V)$, respectively $\operatorname{tri}^{\times}(V)$, be the least over lifts $A$ of the largest
length of a triangular, respectively cross-disjoint triangular, list.

\begin{theorem}[Linking pairing]\label{thm:arith:pairing}
Let $A$ be a lift of $V\le\F_p^E$, and let $c$ be the largest exponent of $p$ dividing a nonzero maximal minor of~$A$.
\begin{enumerate}
  \item Every triangular list has length $k\le c$. Moreover $p^k$ divides the determinant of every row basis of $A$
  over $\Q$ whose rows in $S_j=\bigcup_{i\le j}\supp x_i$ span, over $\Q$, all rows of $A$ in $S_j$, for every~$j$.
  \item Every coordinate minor of $V$ has a lift whose pairing is the restriction of $\lk_A$ along linear injections of
  cycles and of cocycles that preserve disjointness.
  \item For $p=2$, $V$ is regular if and only if $\lk_A$ agrees on its domain with a bilinear form on
  $V^\perp\times\F_2^n$.
  \item The invariants satisfy $\operatorname{tri}^{\times}\le\operatorname{tri}$. Both do not increase on
  coordinate minors and vanish exactly on regular spaces. The invariant $\operatorname{tri}^{\times}$ is additive on
  direct sums, and a direct sum of $m$ nonregular spaces has $\operatorname{tri}\ge m$.
\end{enumerate}
\end{theorem}

The proof is in \cref{sec:app:pairing}. Part~(1) counts classes of the vectors $\tilde x_i\T A/p$ modulo the row module
of an adapted row basis over the rationals with denominators prime to~$p$. Part~(3) turns a bilinear form $Z$ into
the correction $A-2\tilde Z$, after which the even entries of every chart of the corrected lift are divisible by four;
rounding one chart modulo four to entries in $\set{0,\pm1}$ gives a totally unimodular matrix. The converse reads the
form from a totally unimodular chart.

The \emph{Fano packing number} $\pack(V)$ of a binary space $V$ is the largest $m$ such that $V$ has a coordinate minor
equal, up to a permutation of elements, to a direct sum of $m$ spaces each isomorphic to $F_7$ or~$F_7^*$.

\begin{corollary}[Fano exclusion]\label{cor:arith:fano}
For every binary space $V$, $\pack(V)\le\operatorname{tri}^{\times}(V)\le\operatorname{tri}(V)$. If $L$ is a rational
space with $\mur(L)\le D$, then $\pack(\bin{L})\le\operatorname{tri}(\bin{L})\le\lfloor\log_2D\rfloor$.
\end{corollary}

\begin{proof}
The spaces $F_7$ and $F_7^*$ are nonregular, so $\operatorname{tri}^{\times}(F_7),\operatorname{tri}^{\times}(F_7^*)\ge1$;
additivity and minor monotonicity give $\pack\le\operatorname{tri}^{\times}$, and
$\operatorname{tri}^{\times}\le\operatorname{tri}$ is \cref{thm:arith:pairing}(4). For the second claim, let the rows
of $P$ form a lattice basis of $\Lz$. By \cref{thm:arith:reduction}, $A=P\T$ is a lift of $\bin{L}$. Its maximal minors
are coprime (\cref{lem:prelim:lattice}(i)), so they are the normalized maximal minors of $L$, and every nonzero one has
$2$-adic valuation at most $\log_2\mur(L)$. So $c\le\lfloor\log_2D\rfloor$, and \cref{thm:arith:pairing}(1) bounds
every triangular list for $A$ by $\lfloor\log_2D\rfloor$.
\end{proof}

\subsection{Further results: layer number and Fano packing}\label{sec:arith:packing}

Bounded layer number and bounded Fano packing are the same condition.

\begin{theorem}[Layers and packing]\label{thm:arith:packing}
Let $V$ be a binary space. Then $\pack(V)\le\layers(V)$, and for every integer $t\ge1$,
\[
  \layers(V)\ge2(2^{12}+1)^{2^{12}(3t-3)+1}\quad\Longrightarrow\quad\pack(V)\ge t,
\]
where the summands may be required to be identical.
\end{theorem}

The proof is in \cref{sec:app:packing}. For the converse, a column basis adapted to an ordered partition makes the
representation block upper triangular with a fixed chart of $F_7$ or $F_7^*$ on the diagonal; a Ramsey selection makes
the blocks above the diagonal equal, and contracting and deleting elements of the intermediate positions clears them.

\section{Distance to regularity at bounded layer number}\label{sec:dist}

This section proves the tools that bound the distance to regularity of binary spaces of bounded layer number on
pieces of special shape: bounded branch-width, graphic frames with small cells, and device compressions.
\Cref{sec:cliques,sec:disk,sec:amalgam} use them, and the section ends with the recovery algorithm that the proof of
\cref{thm:near-regular} needs. Throughout, all spaces are binary, and \emph{bounded} means bounded by a function of
the displayed parameters alone.

\subsection{Sums of regular spaces}\label{sec:dist:sums}

Regular matroids are closed under $1$-, $2$- and $3$-sums, a theorem of Brylawski \cite[Section~1, p.~306]{Seymour}. We use the following forms. An element $s$ is
a \emph{non-loop} of $V$ if $\proj{V}{\set{s}}=\F_2$, and an ordered triple $S=(s_1,s_2,s_3)$ is a \emph{triangle} of
$V$ if $\proj{V}{S}=\set{(a,b,a+b)}$.

\begin{proposition}[Sums]\label{prop:dist:sums}
Let $V_1$ and $V_2$ be regular spaces on disjoint element sets. The following spaces are regular: the direct sum $V_1\times V_2$;
the parallel extension $\set{(u,u(f)):u\in V_1}$ for an element $f$ of $V_1$; for non-loops $s$ of $V_1$ and $s'$ of $V_2$, the
\emph{$2$-gluing} of pairs $(u,v)\in V_1\times V_2$ with $u(s)=v(s')$, with $s$ and $s'$ dropped; and for triangles $S$ of
$V_1$ and $S'$ of $V_2$, the \emph{triangle gluing} of pairs with $u|_S=v|_{S'}$, with $S$ and $S'$ dropped.
\end{proposition}

\begin{proof}
The first two follow from block-diagonal sums and repeated columns of TU matrices. For the triangle gluing, choose TU
generators of $V_1$ and $V_2$ in which $s_1,s_2$ (respectively $s'_1,s'_2$) are unit columns in the first two rows; after
signing, column $s_3$ is $(1,1,0,\dots)\T$. Write the generators as
\[
  T_1=\begin{pmatrix}1&0&1&a_1\T\\0&1&1&a_2\T\\0&0&0&A_1\end{pmatrix},\qquad
  T_2=\begin{pmatrix}1&0&1&b_1\T\\0&1&1&b_2\T\\0&0&0&B_1\end{pmatrix},\qquad
  T=\begin{pmatrix}a_1\T&b_1\T\\a_2\T&b_2\T\\A_1&0\\0&B_1\end{pmatrix}.
\]
A vector of $\row_{\F_2}T_1$ with coefficients $\theta_1,\theta_2$ on the top rows has the values $\theta_1,\theta_2$ on
$s_1,s_2$, and likewise for $T_2$; so the pairs agreeing on the triangles are the vectors with equal top coefficients, and
the binary row space of $T$ is the gluing. Consider a square submatrix of $T$ with $r_1$ rows in $A_1$ and $k_1$ columns on the
$V_1$ side, and likewise $r_2,k_2$. It is singular if $r_1>k_1$ or $r_2>k_2$, since then the rows from $A_1$ or $B_1$ are
dependent. It is block triangular unless it uses both top rows and $r_1=k_1-1$, $r_2=k_2-1$; then expanding the top rows by
multilinearity gives $\pm(\alpha_1\alpha'_2-\alpha_2\alpha'_1)$, where $\alpha_r,\alpha'_r\in\set{0,\pm1}$ are minors of
$T_1,T_2$ and $\alpha_2-\alpha_1,\alpha'_2-\alpha'_1\in\set{0,\pm1}$ by expanding along column $s_3$. These conditions
force $\abs{\alpha_1\alpha'_2-\alpha_2\alpha'_1}\le1$. The $2$-gluing is the same argument with one top row.
\end{proof}

We write $\ev(S)$
for the even-weight subspace of $\F_2^S$.

\begin{lemma}[Attaching regular pieces]\label{lem:dist:attach}
Let $V$ have elements $E$, and let $S_i\subseteq E$ be sets of size at most three, possibly overlapping, on which every
vector of $V$ has even weight. Let $B_i$ be pairwise disjoint sets of new elements, and let $V'_i$ be regular on $S_i\cup B_i$
with $\proj{V'_i}{S_i}=\ev(S_i)$. Put
$V^+=\set{x: x|_E\in V,\ x|_{S_i\cup B_i}\in V'_i\text{ for all }i}$. Then $\dreg(V)\le\dreg(V^+)\le3\dreg(V)$.
\end{lemma}

The proof is in \cref{sec:app:attach}. It rests on a criterion (\cref{lem:app:signedlift}): a binary space of
dimension $r$ is regular exactly when some $r$-dimensional rational space contains, for each vector, a rational vector with
entries $0,\pm1$ and the same support. For a regular center we sign each interface so that the signed sum vanishes on
the rational spaces of the center and of every piece, and glue vector by vector. For general $V$ we pin to zero, in a
nearest regular space $\bar V$, at most $\dreg(V)$ interfaces whose sums span all interface sums restricted to~$\bar V$.

\subsection{Bounded branch-width}\label{sec:dist:bw}

For a matroid $M$ on $E$ with rank function $r$, the \emph{branch-width} $\bw(M)$ is the least $w$ for which some tree
with all inner degrees three and leaf set $E$ has $r(X)+r(E\setminus X)-r(E)\le w$ for every set $X$ of leaves cut off
by a tree edge, and $\bw(M)=0$ if $\abs E\le1$. For $M=M(V)$ these orders are $\conn_V(X)$. The value is one less than
the usual convention, and subcubic trees give the same value. For a rational space $L$ the same definition applies to
the matroid of $L$, whose orders are $\conn_L(X)$. By \cref{lem:arith:drop}, on every tree each edge has order under
$L$ at least its order under $\bin{L}$ and at most that plus $2\spr(L)$. Applying this to a best tree for each of the
two matroids, the matroid of $L$ has branch-width at least $\bw(M(\bin{L}))$ and at most $\bw(M(\bin{L}))+2\spr(L)$.

\begin{theorem}[Bounded branch-width]\label{thm:dist:bw}
For every binary space $V$, $\dreg(V)\le2\layers(V)\bw(M(V))$.
\end{theorem}

\begin{proof}
Induct on $\layers(V)$; let $\bw(M(V))\le w$. If $\layers(V)=0$ then $V$ is regular. Otherwise $V$ is nonregular,
so $\abs E\ge7$, and $w\ge1$, since at width zero every element $e$ has $\conn_V(\set e)=0$ and is a loop or a coloop.
Root a branch decomposition of width at most $w$ at a leaf $e_0$. If
$\proj{V}{E\setminus\set{e_0}}$ is regular, $V$ is within distance one of a regular space. Otherwise take a deepest
vertex $v$ with $\proj{V}{A_v}$ nonregular, where $A_v$ is its set of leaves; its children $A_1,A_2$ have regular
projections. With $E'=E\setminus A_v$, the ordered partition starting with $A_v$ shows
$\layers(\sect{V}{E'})\le\layers(V)-1$, and pruning the tree shows $\bw(\sect{V}{E'})\le w$, so induction applies to
$\sect{V}{E'}$. Compare $V$ with $V'=\proj{V}{A_1}\oplus\proj{V}{A_2}\oplus\sect{V}{E'}$: a vector of $V$ lies in $V'$
exactly when its restriction to $E'$ lies in $\sect{V}{E'}$, so $\dim V-\dim(V\cap V')=\conn_V(A_v)\le w$, and
$\dim V'-\dim(V\cap V')\le\conn_V(A_1)+\conn_V(A_v)\le2w$. The triangle inequality finishes the induction.
\end{proof}

\subsection{Regular spaces under a small-side designation}\label{sec:dist:graphic}

Seymour's decomposition \cite{Seymour} builds every regular matroid from graphic and cographic matroids and copies of
$R_{10}$ by $1$-, $2$- and $3$-sums. We use it in a signed form and first fix the terms. For a binary matroid $M$ we
write $\cyc(M)$ for its \emph{cycle space}, the binary kernel of any binary representation, whose vectors are the
indicator vectors of the disjoint unions of circuits.

A \emph{tree of sums} on a finite set $E$ of \emph{real} elements is a tree whose nodes, the \emph{bags}, carry binary
matroids on pairwise disjoint element sets. Every real element lies in exactly one bag, and every tree edge $f$ has
a \emph{separator} $D_f$ of size zero, one or three, with one copy in each of the two bags of $f$ and
a fixed bijection between the two copies. The copies are the \emph{virtual} elements, and every element of a bag is real or
virtual. A family of cycles $(c_{\mathfrak b})_{\mathfrak b}$, one in each bag, is \emph{matched} if at every edge the two cycles meet the
two copies of its separator in corresponding elements. The tree \emph{represents} the binary matroid on $E$ whose cycles
are the sets $E\cap\bigcup_{\mathfrak b} c_{\mathfrak b}$ over all matched families. Deleting an edge $f$ leaves two
subtrees; each is a tree of sums once the copy of $D_f$ in it is declared real, and the matroid it represents
is a \emph{side} of $f$. The edge is a \emph{proper} $1$-, $2$- or $3$-sum, according as
$\abs{D_f}=0,1,3$, if each side of $f$ contains at least $\abs{D_f}+1$ elements of $E$ and,
in each of the two bags of $f$, a copy of size one is neither a loop nor a coloop and a copy of size three is a
triangle containing no cocircuit. For a tree with two bags these are Seymour's $1$-, $2$- and $3$-sums of binary
matroids \cite[Section~1, p.~305]{Seymour}.

In a \emph{signed} tree of sums each bag $\mathfrak b$ carries a totally unimodular matrix $A_{\mathfrak b}$ whose column matroid is
the matroid of $\mathfrak b$, and each edge carries a \emph{signed identification}, a sign for each pair of corresponding elements
of its two copies. A family $(x_{\mathfrak b})_{\mathfrak b}$ of integer vectors with $A_{\mathfrak b} x_{\mathfrak b}=0$ is \emph{matched} if at every
edge each coordinate on one copy equals its sign times the corresponding coordinate on the other. A bag is
\emph{directed graphic}, respectively \emph{directed cographic}, if a digraph with arc set its element set is given whose
integer circulations, respectively integer tensions, form $\ker_\Z A_{\mathfrak b}$; a \emph{tension} is a vector
$(\varphi(\mathrm{head}\,a)-\varphi(\mathrm{tail}\,a))_a$ for a potential $\varphi$ on the vertices.

\begin{theorem}[Signed sum trees]\label{thm:dist:sumtree}
For every totally unimodular matrix $T\in\set{0,\pm1}^{k\times n}$ with $n\ge1$, a deterministic algorithm constructs a
signed tree of proper $1$-, $2$- and $3$-sums representing the column matroid of $T$, with at most $10n$ bags and at most
$61n$ element occurrences, real and virtual. Every column of $T$ is a real element occurring once, the separators at each
bag are pairwise disjoint, and at every edge whose separator has size three the three signs of its identification are
equal. The signed identifications recover $\ker_\Z T$ exactly: the restrictions to the real elements of
the matched families of integer kernel vectors of the bags form $\ker_\Z T$. Each bag has a totally unimodular matrix and
is of one of three kinds:
\begin{enumerate}
  \item directed graphic on a loopless digraph, in which every virtual triangle is a directed cycle;
  \item directed cographic on a connected loopless digraph, in which every virtual triangle consists of the three arcs at
  a vertex of degree three, all directed into it or all directed out of it;
  \item an explicit parallel extension of $R_{10}$ whose separators are singletons or empty.
\end{enumerate}
The number of arithmetic operations, the running time and the bit lengths of all numbers are polynomial in $n+k$.
\end{theorem}

This extends \cite[Theorem~5.1]{GroupIP}, which gives a signed tree with the first two kinds of nodes and, as the third
kind, any totally unimodular matrix of rank at most five without separators of size three. Here the signs are fixed at
every split by a factorization lemma, all sums are proper, the third kind is an explicit parallel extension of $R_{10}$,
and the size bound is explicit. Bodine and Kerger~\cite{GroupIP} credit the unordered tree to Gurjar and Vishnoi \cite[Lemma~3.7]{GV} and the
star decompositions at $3$-sums to Aprile and Fiorini \cite{AF} and to Chandrasekaran, Chekuri and Zhu \cite{CCZ}. The proof is in
\cref{sec:app:sumtree}. Below we use the following consequences for the binary cycle spaces.

\begin{corollary}[Sides of a sum tree]\label{cor:dist:sumtree}
Let a tree of sums on $E$ represent the binary matroid $M$. Suppose that in every bag the copies of distinct
separators are disjoint and contain no real elements, and that at every edge, in each of its two bags, a copy of size one
of its separator is neither a loop nor a coloop and a copy of size three is a triangle containing no cocircuit; by
\cref{thm:dist:sumtree} this holds for the tree constructed there. Fix an edge with separator $D$, let
$X$ and $\bar X$ be the real elements of its two subtrees, and let $M_X$ on $X\cup D$ and $M_{\bar X}$ on $\bar X\cup D$
be its two sides. Put $\langle\ones_D\rangle=0$ if $\abs{D}\le1$; if $\abs{D}=3$ it is the line spanned by $\ones_D=(1,1,1)$.
\begin{enumerate}
  \item The cycle space $\cyc(M)$ consists of the vectors $(x|_X,x'|_{\bar X})$ with $x\in\cyc(M_X)$,
  $x'\in\cyc(M_{\bar X})$ and $x|_D=x'|_D$.
  \item The space $\cyc(M_X)$ projects onto $\F_2^D$, and the restrictions to $D$ of its vectors vanishing on $X$ form
  exactly $\langle\ones_D\rangle$. The same holds for $M_{\bar X}$.
  \item The connectivity is $r_M(X)+r_M(\bar X)-r(M)=\abs{D}-\dim \langle\ones_D\rangle$, which is $0$, $1$ or $2$ for $\abs D=0,1,3$.
\end{enumerate}
\end{corollary}

\begin{proof}
A matched family on the whole tree is the same as a matched family on each subtree, the two agreeing across the deleted
edge; restricting to real elements gives part~(1) for every edge.

For part~(2) we prove more. Call a subtree $\mathcal S$ with the separators of the edges leaving it declared real a
\emph{piece}. We show by induction on the number of bags that for every piece and every edge leaving it, with copy
$D'$ in the piece, the cycle space of the piece projects onto $\F_2^{D'}$, and the restrictions to $D'$ of its cycles
vanishing outside $D'$ form exactly $\langle\ones_{D'}\rangle$. For a single bag this is the hypothesis. A vector $u\in\F_2^{D'}$ is
orthogonal to all traces of cycles exactly when $u$, extended by zeros, lies in the row space of a binary
representation, so the projection is onto unless $D'$ contains a nonzero cocycle, hence a cocircuit; this excludes
only a coloop in the singleton case. A loop is a cycle $\set{e}$, and the only cycles inside a triangle are $\emptyset$
and the triangle.

If the piece has two or more bags, delete an edge inside it with separator $S$. This splits the piece into two pieces,
$\mathcal S_1$ containing the copy $D'$ and $\mathcal S_2$, and by the first paragraph the cycles of the piece are the
gluings of cycles $x$ of $\mathcal S_1$ and $x'$ of $\mathcal S_2$ with $x|_S=x'|_S$. Given $t\in\F_2^{D'}$, choose $x$
with $x|_{D'}=t$ by induction, then $x'$ with $x'|_S=x|_S$ by induction for $\mathcal S_2$, and glue; so the
projection is onto. Let a glued cycle vanish outside $D'$. Then $x'$ vanishes outside $S$, so $x'|_S\in \langle\ones_S\rangle$ by
induction, and $x|_S=x'|_S$. If $x|_S=0$, then $x$ vanishes outside $D'$ and $x|_{D'}\in \langle\ones_{D'}\rangle$. Otherwise $\abs S=3$
and $x|_S=(1,1,1)$; by induction $\mathcal S_1$ has a cycle $s$ supported on $S$ with $s|_S=(1,1,1)$, and $x+s$
vanishes outside $D'$ with the same restriction to $D'$, which therefore lies in $\langle\ones_{D'}\rangle$. Conversely, every element of
$\langle\ones_{D'}\rangle$ is the restriction of a cycle of $\mathcal S_1$ supported on $D'$, which glues with $x'=0$. Applied to the two
subtrees of the fixed edge this is part~(2).

For part~(3), let $K=\cyc(M_X)$ and $K'=\cyc(M_{\bar X})$. By part~(2) the map $(x,x')\mapsto x|_D-x'|_D$ from $K\times K'$
to $\F_2^D$ is onto, so the matched pairs form a space of dimension $\dim K+\dim K'-\abs D$. By part~(1) it maps onto
$\cyc(M)$, and its kernel consists of the pairs of cycles supported on $D$ with the same restriction to $D$; by part~(2)
these restrictions range over $\langle\ones_D\rangle$ and determine the pair. Hence $\dim\cyc(M)=\dim K+\dim K'-\abs D-\dim \langle\ones_D\rangle$. The
cycles of $M$ inside $X$ are the restrictions $x|_X$ of the $x\in K$ with $x|_D\in \langle\ones_D\rangle$; these $x$ form a space of
dimension $\dim K-\abs D+\dim \langle\ones_D\rangle$, and the restriction to $X$ has the kernel of dimension $\dim \langle\ones_D\rangle$ found above. So $M$ has
a cycle space of dimension $\dim K-\abs D$ inside $X$, and likewise $\dim K'-\abs D$ inside $\bar X$. Since the rank of a
set is its size minus the dimension of the cycles inside it,
\begin{align*}
  r_M(X)+r_M(\bar X)-r(M)&=(\abs X-\dim K+\abs D)+(\abs{\bar X}-\dim K'+\abs D)\\
  &\qquad-(\abs E-\dim\cyc(M))\\
  &=\abs D-\dim \langle\ones_D\rangle .
\end{align*}
\end{proof}

A \emph{small-side designation} of order $w$ for $V$ chooses, for each cut $(X,\bar X)$ with $\conn_V(X)<w$, exactly
one of $X,\bar X$ as small, such that every singleton of order less than $w$ is small and no three small sets,
repetitions allowed, cover~$E$. For example, the choice of the smaller shore is one when shores of bounded order have
bounded size and $E$ is large.

\begin{theorem}[Graphic structure under a small-side designation]\label{thm:dist:graphic}
Let $V$ be a binary space on a nonempty set $E$, let $V'$ be regular with $\dist(V,V')\le t$, and let $w>2t+10$. Fix a
small-side designation of order $w$ for~$V$. Then there are $V''\in\set{V',(V')^\perp}$ and pairwise disjoint small sets
$S_i$, possibly none, with $\conn_{V'}(S_i)\le2$ and $\conn_V(S_i)\le2t+2$, with the following property. Let
$V''_\oplus=\bigoplus_i\sect{V''}{S_i}$, extended by zeros, and let $\mathcal Z$ be the set of nonzero vectors of
$(V''_\oplus)^\perp$ of inclusion-minimal support. Then $\set{(x\cdot z)_{z\in\mathcal Z}:x\in V''}$ is exactly the space of edge differences of vertex
potentials on some graph with edge set~$\mathcal Z$, loops and parallel edges allowed.
\end{theorem}

The proof is in \cref{sec:app:attach}. We take the tree of \cref{thm:dist:sumtree} for $V'$, orient every edge
toward its large shore, and read $V'$ and $(V')^\perp$ at a sink bag. Every cut keeping the branches at the sink whole has
connectivity at most the rank of the bag, so the covering condition rules out $R_{10}$. In a graphic or cographic bag
the readings of the minimal vectors are differences of vertex potentials.

\subsection{Graphic readouts}\label{sec:dist:readout}

Graphic structure is read through linear maps that send minimal vectors to pairs. A vector of a space is
\emph{elementary} if it is nonzero and its support is inclusion-minimal among the supports of nonzero vectors of the
space. A \emph{display} $(T,P)$ on physical elements $E$ and outputs $O$ consists of a space $T\le\F_2^E$ and a linear
map $P:T\to\F_2^O$, whose \emph{readout} is the graph $\operatorname{graph}(T,P)=\set{(u,Pu):u\in T}$ of~$P$. The
display satisfies the \emph{pair bound} if $\abs{Pu}\le2$ for every elementary $u\in T$; its readout is then a
\emph{graphic readout}. A \emph{relation} is any space $S\le\F_2^E\times\F_2^O$; it is \emph{pair-generating} if for
every $Y\subseteq E$ the outputs attainable with zeros on $Y$ are spanned by vectors of weight at most two. A relation
is \emph{even} if all its outputs have even weight.

\begin{lemma}[Readout calculus]\label{lem:dist:display}
\begin{enumerate}
  \item A display satisfies the pair bound if and only if its readout is pair-generating.
  \item Pair generation is preserved by products on disjoint elements, by pinning an output to zero, by replacing two
  outputs by their sum, and by equating two outputs and dropping both.
  \item If $(T,P)$ is a display and $S$ is a pair-generating relation with $\dist(\operatorname{graph}(T,P),S)\le b$, then there is a
  display $(T',P')$ with the pair bound, $\dist(T,T')\le b$ and $\dist(\ker P,\ker P')\le b$.
\end{enumerate}
\end{lemma}

The proof is in \cref{sec:app:readout}. For a display $(T,P)$ and a coordinate basis of $T$ (a set of elements on which
projection is bijective), the \emph{array} of the basis has the rows $Pu$ for the preimages of the unit vectors. Let
$k(T,P)$ be the largest, over coordinate bases, of the least rank of a change of the array to rows of weight at most
two. For a relation $S$ let $t(S)$ be the largest dimension of a section of $S$ with three pairwise disjoint coordinate
bases among the outputs.

\begin{theorem}[Graphic readout]\label{thm:dist:readout}
There are functions $h_0,h_1$ with the following properties.
\begin{enumerate}
  \item For a display with readout $S$, $t(S)\le3k(T,P)$.
  \item Every even relation $S$ is within distance $h_0(t(S))$ of an even pair-generating relation on the same elements.
  If, after each choice of physical pins, the attainable outputs of a relation $S$ are within distance $k$ of a space
  generated in weight at most two, then $S$ is within distance $h_0(3k)$ of a pair-generating relation.
  \item If $k(T,P)\le k$, there is a display $(T_*,P_*)$ with the pair bound such that the two readouts, the spaces $T$ and
  $T_*$, and the spaces $T\cap\ker P$ and $T_*\cap\ker P_*$ are within distance $h_1(k)$, and, for every linear
  extension of $P$ to $\F_2^E$, the map $P_*$ has a linear extension to $\F_2^E$ with $\rank(P-P_*)\le h_1(k)$. If
  $P$ is even on $T$, then $P_*$ can be taken even on $T_*$.
\end{enumerate}
\end{theorem}

The proof, in \cref{sec:app:readout}, gives $h_0$ explicitly and $h_1(k)=2h_0(3k)$; its enlargement step rests on a
minimum-cut exposure for binary linear forms (\cref{lem:app:mincut}).

\subsection{The reduction theorem}\label{sec:dist:reduction}

A space $V$ on $E$ is \emph{three-connected} if $\abs{E}\ge4$ and $\conn_V(X)\ge\min(2,\abs{X},\abs{E\setminus X})$ for all
$X$, and \emph{internally four-connected} if moreover $\conn_V(X)\ge3$ whenever both shores have at least four elements.
For a finite set $\Theta$, $\ev(\Theta)$ is the even-weight space on $\Theta$, whose weight-two vectors are \emph{pairs}.

\begin{definition}[Graphic amalgams, frames and compressions]\label{def:dist:amalgam}
Let $V$ be a binary space on~$E$.
\begin{enumerate}
  \item A \emph{graphic amalgam} across a partition $E=A\sqcup B$ is a space
  $\set{(x,y)\in S_A\times S_B:p_A(x)=p_B(y)}$ for spaces $S_A,S_B$ on $A,B$ and linear maps $p_A,p_B$ into some
  $\ev(\Theta)$ that send every elementary vector to a vector of weight at most two.
  \item A \emph{graphic frame with small cells} on a partition $\mathcal C$ of $E$ is given by a finite set $\Theta$ of
  \emph{vertices}, a binary space $\Pi_C$ for each cell $C\in\mathcal C$, and vectors $x_e\in\ev(\Theta)\oplus\Pi_C$ for
  $e\in C$, all inside $\ev(\Theta)\oplus\bigoplus_{C}\Pi_C$; the frame is the space
  $V'=\set{(\alpha(x_e))_{e\in E}:\alpha\text{ a linear form on }\ev(\Theta)\oplus\bigoplus_C\Pi_C}$. The components of
  a vector in $\ev(\Theta)$ and in $\bigoplus_C\Pi_C$ are its \emph{public} and \emph{private parts}. It is required
  that for each cell $C$ some set $T_C\subseteq\Theta$ of at most three vertices contains the support of the public
  part of every sum $\sum_{e\in Y}x_e$, $Y\subseteq C$, whose private part vanishes.
  \item A \emph{device compression} $V\to \bar V$ partitions $E=E_0\sqcup\bigsqcup_iE_i$ and has \emph{devices}
  $\mathfrak D_i\le\F_2^2\times\F_2^{E_i}$ projecting onto $\F_2^2$. For each device let $J_i$ be the set of nonzero
  linear forms $j$ on $\F_2^2$ such that some pins on $E_i$ leave $\ker j$ as the attainable inputs; its elements are
  the \emph{marks} of $\mathfrak D_i$, and $m_i(z)=(j(z))_{j\in J_i}$. Then $\bar V$ is a space on
  $E_0\sqcup\bigsqcup_iJ_i$ with $\proj{\bar V}{J_i}\subseteq m_i(\F_2^2)$ and
  $V=\set{(x,(x_i)_i):\exists(z_i)_i,\ (x,(m_i(z_i))_i)\in \bar V,\ (z_i,x_i)\in\mathfrak D_i\text{ for all }i}$.
  \item A \emph{bounded edit} replaces $V$ by a binary space $V'$ on the same elements with $\dist(V,V')$ bounded in
  terms of the fixed parameters.
\end{enumerate}
\end{definition}

In a graphic amalgam the two shores talk only through edges of a graph on~$\Theta$. In a graphic frame a small cell may
carry any private part, but the sums from the cell whose private part vanishes are supported on at most three public
vertices. A device compression replaces each device, which talks to the rest through two bits, by at most three
elements.

\begin{theorem}[Reduction theorem]\label{thm:dist:reduction}
For all integers $k,a\ge0$ there is a bound, depending only on $k$ and $a$, on $\dreg(V)$ for every binary space $V$ with
$\layers(V)\le k$ that satisfies one of the following.
\begin{enumerate}
  \item Every internally four-connected coordinate minor $\tilde V$ of $V$ has $\dreg(\tilde V)\le a$.
  \item The branch-width satisfies $\bw(M(V))\le a$; then $\dreg(V)\le2ka$.
  \item Some graphic frame $V'$ with $\dist(V,V')\le a$ has small cells $C$ each satisfying $\dreg(\proj{V'}{C})\le a$ or
  $\bw(M(\proj{V'}{C}))\le a$.
  \item The space is $V=\row\binom{M}{P}$ with $\dreg(\row M)\le a$ and $\abs{Pz}\le2$ for every elementary $z\in\ker M$.
\end{enumerate}
\end{theorem}

\begin{proof}[Idea of the proof]
Part~(2) is \cref{thm:dist:bw}. For part~(1) we induct on $k$. If the distance is large, every cut of bounded order
has a small side with regular projection and section, and the block partition of \cref{lem:app:blocks} has a center of
bounded distance. We set aside a bounded family of bad blocks (\cref{lem:app:marked}), detach bad blocks of order one
(\cref{lem:app:detach}), and reattach the remaining blocks to the center by \cref{lem:dist:attach}. For part~(3) the
cells of the frame are the devices of a device compression of the frame onto a graphic space, and
\cref{thm:dist:compress}(1) applies; part~(4) produces such a frame with \cref{lem:app:cells}. The full proof is in
\cref{sec:app:redproof}.
\end{proof}

\subsection{Stability under device compression}\label{sec:dist:compress}

\begin{theorem}[Compression stability]\label{thm:dist:compress}
\begin{enumerate}
  \item For every device compression $V\to \bar V$, $\layers(\bar V)\le\layers(V)$, and $\dreg(V)$ is bounded in terms of
  $\layers(V)$, $\dreg(\bar V)$ and $\max_i\dreg(\proj{V}{E_i})$, read as $0$ if there are no devices.
  \item Let $V$ run over a sequence with $\layers(V)\le k$, $\dreg(V)\to\infty$ and
  $\min(\abs{S},\abs{E\setminus S})\le s(\conn_V(S))$ for all $S$, for a fixed nondecreasing function $s$. Perform two
  rounds. In round one replace $V$ by a space $V_1$ on the same elements with $\dist(V,V_1)$ bounded along the
  sequence, and apply a device compression $V_1\to \bar V_1$, possibly with no devices, such that
  $\bw(M(\proj{V_1}{E\setminus E_i}))\to\infty$ uniformly over its devices $\mathfrak D_i$. In round two choose
  $Y_1\in\set{\bar V_1,\bar V_1^\perp}$, on elements $E'$, replace it by a space $V_2$ on $E'$ with $\dist(Y_1,V_2)$
  bounded, and apply a device compression $V_2\to \bar V_2$, possibly with no devices, such that
  $\bw(M(\proj{V_2}{E'\setminus E_i}))\to\infty$ uniformly over its devices $\mathfrak D_i$.
  Then for $j=1,2$: $\layers(\bar V_j)$ is bounded and $\dreg(\bar V_j)\to\infty$; every cut of $\bar V_1$ of bounded order has a shore
  of bounded projection rank, and every cut of $\bar V_2$ of bounded order has a shore $X$ with $\bw(M(\proj{\bar V_2}{X}))$
  bounded; and neither $\bar V_j$ nor $\bar V_j^\perp$ is within bounded distance of graphic amalgams across cuts whose two shore
  projections $\proj{\bar V_j}{X}$ both have branch-width tending to infinity.
  \item For all $b\ge0$ and $n\ge3$ there is $m$ such that the following hold. If $\dist(V,V')\le b$ and $V$ has a
  coordinate minor equal to $\cut(K_m)$, the cut space of $K_m$, then $V'$ has a coordinate minor equal to
  $\cut(K_n)$. If $V\to\bar V$ is a device compression and $\bar V$, respectively $\bar V^\perp$, has a coordinate minor
  equal to $\cut(K_m)$, then $V$, respectively $V^\perp$, has a coordinate minor equal to $\cut(K_n)$. In particular
  bounded clique minors in both polarities persist under bounded edits and device compressions.
\end{enumerate}
\end{theorem}

The proof is in \cref{sec:app:compress}. Every device has a minor that reads its marks directly, one element for each
mark, or a minor that reads a free star $(a+t,b+t,t)$ whose pair sums are its three marks; so $\bar V$ arises from a
minor of $V$ by disjoint star conversions. A star conversion keeps every nonregular layer. An internally
four-connected minor of $V$ either stays close to one device or is obtained from $\bar V$ by pins and attachments of
the cut space of $K_4$, so part~(1) of \cref{thm:dist:reduction} gives the bound in part~(1). Part~(2) splits every
device with two marks into two factors with one mark each, assigns each factor to the side holding the majority of
its marks, and uses that graphic amalgams have dual frames with cells of order at most two
(\cref{lem:app:amalgamframe}). Part~(3) transfers cliques by a Ramsey selection and a count over subcliques.

\subsection{Regular binary recovery}\label{sec:dist:recovery}

The last tool turns a bound on the distance into an algorithm. We use the model of computation in
\cite[Appendix~J]{GroupIP}.

\begin{theorem}[Regular recovery]\label{thm:dist:recovery}
For every fixed integer $a\ge0$ there are a constant $K_1(a)$ and an algorithm with the following property. Given a
binary basis of a space $V\le\F_2^E$, $\abs{E}=N$, such that $\dist(V,V')\le a$ for some regular space $V'$ that is not
supplied, it outputs in time polynomial in $N+1$ a full-row-rank TU matrix $T$ whose binary row space $V''$ satisfies
$\dist(V,V'')\le K_1(a)$.
\end{theorem}

The algorithm combines four ingredients. A regularity test signs a chart by parity equations on chordless cycles (on a
cycle of length $2t$ the number of negative entries is congruent to $t$ modulo two) and checks the signed chart with
\cite[Corollary~B.2]{GroupIP}. The graphic approximation of \cref{thm:app:graphic} is tried on $V$ and $V^\perp$. A
search for cuts of connectivity at most $2+4a$ pivots in a symmetric chart matrix, organized in a partition tree.
When the search fails, a side that agrees with the hidden regular space is compressed to at most three ports, justified
by Seymour's decomposition in the form of \cite[Corollary~19.6b]{Schrijver} and the signed factorization of
\cref{lem:app:factor}. The proof, with the induction on the budget, is in \cref{sec:app:recovery}.

\section{Large cliques, grids and walls}\label{sec:cliques}

This section begins the proof of \cref{thm:near-regular} by contradiction. From a minimal counterexample it
extracts an excluded clique minor in both polarities, then grid minors, and finally, in one polarity, large walls on
whose edges the rational space is exactly a space of oriented gradients. Sections~\ref{sec:disk}
and~\ref{sec:amalgam} turn these walls into a contradiction; the hand-over is \cref{prop:cliques:minimal,prop:cliques:walls}.

\paragraph{Conventions.} A binary space $V\le\F_2^E$ is identified with its column matroid $M(V)$: a set
$X\subseteq E$ has rank $\dim(\proj{V}{X})$, and the minors of $V$ are its coordinate minors (\cref{sec:prelim}), with
deletion of $E\setminus X$ the projection $\proj{V}{X}$ and contraction of $E\setminus X$ the section $\sect{V}{X}$.
We often represent $V$ by columns: a family $(x_e)_{e\in E}$ of vectors of a binary space represents $V$ if $V$
consists of the vectors $(\alpha(x_e))_{e\in E}$ for the linear forms $\alpha$ on that space. Then deletion drops
columns, and contraction of $P$ passes to the quotient of that space by $\langle x_e:e\in P\rangle$. A binary space is
determined by its column matroid \cite[Proposition~6.4.1]{Oxley}. We recall from \cref{lem:arith:basic} that regular spaces are closed under
minors, direct sums and orthogonal complements, that $\dist$ and $\dsym$ are invariant under orthogonal complements and
do not increase under common projections and sections, that $\dreg(V^\perp)=\dreg(V)$, and that $\conn_{V^\perp}=\conn_V$.
The layer number $\layers$ of \cref{def:arith:layers} does not increase on minors and satisfies
$\layers(V^\perp)=\layers(V)$ (\cref{lem:arith:basic}(5)), and it is Lipschitz (\cref{lem:arith:lipschitz}):
\begin{equation}\label{eq:cliques:lip}
  \abs{\layers(V)-\layers(V')}\le \dsym(V,V')\le 2\dist(V,V').
\end{equation}
For a finite set $\Theta$ write $\ev(\Theta)\le\F_2^\Theta$ for the space of
even subsets; its vectors of weight two are \emph{pairs}. For a graph $H$ the \emph{cut space}
$\cut(H)\le\F_2^{E(H)}$ consists of the vectors $(a_x+a_y)_{xy\in E(H)}$ for $a\in\F_2^{V(H)}$; its column matroid is
the cycle matroid of $H$. We say that $V$ has an \emph{$M(K_n)$-minor on $Q$} if
$\proj{(\sect{V}{E\setminus P})}{Q}=\cut(K_n)$ up to relabeling, for some $P\subseteq E\setminus Q$.

\subsection{The minimal counterexample}\label{sec:cliques:minimal}

The minimal counterexample is chosen for the symmetric distance to regularity
$\sdreg(V)=\min\{\dsym(V,V'):V'\le\F_2^E\text{ regular}\}$ (\cref{sec:prelim}). Since $\dsym(V,V')$ is the sum of the two codimensions of $V\cap V'$ and $\dist(V,V')$ is the larger one,
$\dreg(V)\le\sdreg(V)\le2\dreg(V)$. Across a cut of bounded order the cost $\dsym$ of a comparison is determined by
bounded data on each shore (\eqref{eq:cliques:cost}), and this is why the replacement of \cref{prop:cliques:replace}
preserves $\sdreg$ exactly.

\begin{lemma}[The cost of a cut with regular sides]\label{lem:cliques:localcost}
Let $V\le\F_2^E$ and $S\subseteq E$ be such that $\sect VS$ and $\proj VS$ are regular, and put
$q=\conn_V(S)$. Then every regular $V'$ with $\dsym(V,V')=\sdreg(V)$ satisfies
\[
  \dsym(\sect VS,\sect{V'}S)\le2q,\qquad \dsym(\proj VS,\proj{V'}S)\le2q,\qquad \conn_{V'}(S)\le5q.
\]
\end{lemma}

\begin{proof}
Write $\bar S=E\setminus S$, $I=V\cap V'$ and $i=\dim(\sect VS\cap\sect{V'}S)=\dim\sect IS$. The space
$V''=\sect VS\oplus\proj{V'}{\bar S}$ is regular. A vector of $V$ whose restriction to $S$ lies in $\sect VS$ has its
restriction to $\bar S$ in $\sect V{\bar S}$, so $V\cap V''=\sect VS\oplus(\sect V{\bar S}\cap\proj{V'}{\bar S})$. Since
$\proj I{\bar S}\subseteq\proj V{\bar S}\cap\proj{V'}{\bar S}$ has dimension $\dim I-i$ and $\sect V{\bar S}$ has
codimension $q$ in $\proj V{\bar S}$, we get $\dim(V\cap V'')\ge\dim\sect VS+\dim I-i-q$. Using
$\dim V''-\dim V'=\dim\sect VS-\dim\sect{V'}S$,
\[
  \dsym(V,V'')-\dsym(V,V')\le\dim\sect VS-\dim\sect{V'}S-2(\dim\sect VS-i-q)=2q-\dsym(\sect VS,\sect{V'}S).
\]
Minimality of $V'$ gives the first bound. The second is the first applied to $V^\perp$ and $V'^\perp$, because
$\sect{V^\perp}S=(\proj VS)^\perp$ and $\dsym$ and $\conn$ are invariant under orthogonal complements. The two bounds
change $\dim\proj VS$ and $\dim\sect VS$ by at most $2q$ each, so $\conn_{V'}(S)\le q+4q$.
\end{proof}

\begin{proposition}[Bounded replacement of a shore]\label{prop:cliques:replace}
For integers $D\ge1$ and $b\ge0$ there is an integer $M(D,b)$ with the following property. Let $L\le\Q^E$ satisfy
$\mur(L)\le D$, and let $S\subseteq E$ satisfy $\conn_L(S)=\conn_{\bin L}(S)\le b$ with $\sect{\bin L}S$ and
$\proj{\bin L}S$ regular. Write $\bar S=E\setminus S$. Then there are a finite set $S'$ with $\abs{S'}\le M(D,b)$ and a
rational space $L'\le\Q^{S'\sqcup\bar S}$ with $\mur(L')=\mur(L)$ and $\sdreg(\bin{L'})=\sdreg(\bin L)$, with
$\conn_{L'}(S')=\conn_{\bin{L'}}(S')=\conn_L(S)$, with $\proj{L'}{\bar S}=\proj L{\bar S}$, $\sect{L'}{\bar
S}=\sect L{\bar S}$ and likewise for the binary reductions, and with $\sect{\bin{L'}}{S'}$ and $\proj{\bin{L'}}{S'}$
regular.
\end{proposition}

The proof, in \cref{app:cliques:replace}, describes the shore $S$ by finitely many data, bounded in terms of $D$ and $b$. These data are the maximal minors it contributes and the ways it can be matched by regular comparison spaces, which by
\cref{lem:cliques:localcost} have bounded cut order. Any other shore with the same profile gives the same $\mur$ and
the same $\sdreg$, and the smallest shore with a given profile has bounded size.

\begin{proposition}[Minimal counterexamples]\label{prop:cliques:minimal}
Suppose that for some $D_0$ the distance $\dreg(\bin L)$ is unbounded over rational spaces $L$ with
$\mur(L)\le D_0$. Let $D$ be the least integer for which $\sdreg(\bin L)$ is unbounded over
$\{L:\mur(L)\le D\}$, and for every $n\ge1$ choose $L^{(n)}\le\Q^{E_n}$ with $\mur(L^{(n)})\le D$ and
$\sdreg(\bin{L^{(n)}})\ge n$, with $\abs{E_n}$ as small as possible. Put $V_n=\bin{L^{(n)}}$ and
$k=2\lfloor\log_2D\rfloor$. Then $D\ge2$, and:
\begin{enumerate}[label=(\roman*)]
  \item $\layers(V_n)\le k$ and $\layers(V_n^\perp)\le k$ for all $n$;
  \item $\dreg(V_n)\to\infty$ and $\abs{E_n}\to\infty$;
  \item there is a nondecreasing function $s:\N_0\to\N$ with $\min(\abs S,\abs{E_n\setminus S})\le
  s(\conn_{V_n}(S))$ for every $n$ and every $S\subseteq E_n$;
  \item (i)--(iii) hold, with the same $k$ and $s$, for the sequence of orthogonal complements $(L^{(n)})^\perp$, whose
  binary reductions are $V_n^\perp$ and which satisfy $\mur((L^{(n)})^\perp)\le D$.
\end{enumerate}
\end{proposition}

\begin{proof}
Unboundedness of $\dreg$ and of $\sdreg$ are equivalent, so $D$ exists, and $D\ge2$ because $\mur(L)=1$ makes $\bin
L$ regular (\cref{thm:arith:reduction}). Item (i) is the layer bound $\layers(\bin L)\le2\lfloor\log_2\mur(L)\rfloor$ of
\cref{thm:arith:layers} together with $\layers(V^\perp)=\layers(V)$. For (ii), $\dreg(V_n)\ge\sdreg(V_n)/2\ge n/2$, and
$\abs{E_n}\ge\dreg(V_n)$ because the zero space is regular.

For (iii) we use \cref{lem:prelim:minors}: for $X\subseteq E$ with $\bar X=E\setminus X$, the
rank $\varrho_X=\dim\proj LX$ exceeds $\varrho^{(2)}_X=\dim\proj{\bin L}X$ by at most $\lfloor\log_2\mur(L)\rfloor$. The
inclusions $\proj{\bin L}X\subseteq\bin{(\proj LX)}$ and $\bin{(\sect L{\bar X})}\subseteq\sect{\bin L}{\bar X}$ have
codimension $\varrho_X-\varrho^{(2)}_X$. And $\iota_X\,\mur(\proj LX)\,\mur(\sect L{\bar X})\le\mur(L)$ for a positive
integer $\iota_X$ divisible by $2^{\varrho_X-\varrho^{(2)}_X}$. In particular every minor of $L$ has $\mur\le\mur(L)$.

Fix $b\ge0$ and a cut $(S,\bar S)$ of $E_n$ with $\conn_{V_n}(S)\le b$, and write $L=L^{(n)}$. Suppose that $\proj
LS$ or $\sect LS$ has $\mur<D$. By the choice of $D$ its binary reduction has $\sdreg$ bounded in terms of $D$. In the
first case $\proj{\bin L}S$ has codimension at most $\lfloor\log_2D\rfloor$ in $\bin{(\proj LS)}$. In the second,
$\bin{(\sect LS)}$ has codimension at most $\lfloor\log_2D\rfloor$ in $\sect{\bin L}S$, which has codimension
$\conn_{\bin L}(S)\le b$ in $\proj{\bin L}S$. Since $\dsym$ obeys the triangle inequality, $\sdreg(\proj{\bin L}S)$ is
bounded in terms of $D$ and $b$ in both cases. If this happened on both shores, then, as $\bin L$ has codimension $\conn_{\bin
L}(S)\le b$ in $\proj{\bin L}S\oplus\proj{\bin L}{\bar S}$ and a direct sum of regular spaces is regular,
$\sdreg(\bin L)$ would be bounded in terms of $D$ and $b$. This fails for large $n$. So for large $n$ one shore, say
$\bar S$, has $\mur(\proj L{\bar S})=\mur(\sect L{\bar S})=D$.

The product inequality for $X=\bar S$ now gives $\mur(\sect LS)=1$ and $\iota_{\bar S}=1$, so $\bar S$
loses no rank modulo two; for $X=S$ it gives $\mur(\proj LS)=1$ and no rank loss on $S$. Hence
$\conn_L(S)=\conn_{\bin L}(S)$. \Cref{lem:prelim:minors} also gives $\proj{\bin L}S=\bin{(\proj LS)}$ and
$\sect{\bin L}S=\bin{(\sect LS)}$, both regular since their lifts have $\mur=1$. Now
\cref{prop:cliques:replace} applies to $S$. It produces $L'$ with $\mur(L')\le D$ and $\sdreg(\bin{L'})\ge n$ on
$\abs{E_n}-\abs S+\abs{S'}$ elements, so minimality of $\abs{E_n}$ gives $\abs S\le M(D,b)$.

We have shown: for every $b$ there are $n_b$ and $M_b$ such that $\min(\abs S,\abs{E_n\setminus S})\le M_b$ whenever
$n\ge n_b$ and $\conn_{V_n}(S)\le b$. Put $s_0(b)=\max(\{M_b\}\cup\{\abs{E_n}:n<n_b\})$ and $s(b)=\max_{j\le b}s_0(j)$.
For $n\ge n_b$ the bound $M_b\le s(b)$ applies, and for $n<n_b$ the trivial bound $\abs{E_n}\le s(b)$ does; this is
(iii). Finally (iv) holds because $\mur(L^\perp)=\mur(L)$, $\bin{(L^\perp)}=(\bin L)^\perp$ (\cref{thm:arith:reduction}),
$\conn_{V^\perp}=\conn_V$, and $\layers$ and $\dreg$ are invariant under orthogonal complements.
\end{proof}

\subsection{Spanning cliques and modular cliques}\label{sec:cliques:spanning}

Suppose that $V$ has a \emph{spanning clique}: a set $Q\subseteq E$ such that $\proj VQ$ is the cut space
$\cut(K_\Theta)$ of the complete graph on a vertex set $\Theta$, and $\dim V=\abs\Theta-1$. Projection to $Q$ is then
injective on $V$, and $V$ is the row space of a matrix $[A(K_\Theta)\mid S]$ with rows indexed by $\Theta$, where
$A(K_\Theta)$ is the vertex-edge incidence matrix and every other column $e$ is the
indicator of an even set $S_e\subseteq\Theta$. The representation is unique up to renaming $\Theta$. A clique with a
few extra columns is far from regular only if these columns are far from pairs; the next theorem bounds how far,
in terms of the layer number.

\begin{theorem}[Spanning cliques]\label{thm:cliques:spanning}
For every $k\ge0$ there is an integer $f(k)$ such that the following holds. Let $V\le\F_2^E$ have
$\layers(V)\le k$ and a spanning clique $Q$ on $\Theta$, with the other columns $S_e$ ($e\in E\setminus Q$). Then
there is a subspace $\mathcal Y\le\F_2^\Theta$ of dimension at most $f(k)$ such that every $S_e$ is $u_e+p_e$ with
$u_e\in\mathcal Y$ and $p_e$ zero or a pair. Consequently $\dreg(V)\le f(k)$.
\end{theorem}

One may take $f(0)=0$, $f(1)=6$ and $f(k)=\max\bigl(503+f(k-1),(66k+8)\,2^{5+37f(k-1)}\bigr)$ for $k\ge2$. The proof
is in \cref{app:cliques:spanning}. It rests on one observation: if $\abs{S_e}\ge4$, then the column $e$ and the clique
on $S_e$ have a Fano minor (contract a perfect matching of all but four vertices of $S_e$). So the columns with large support produce nonregular layers, and bounded $\layers$ allows only boundedly many
of them to be independent in the relevant sense; an induction on $k$ makes this precise.

\begin{proof}[Proof of the consequence]
Replace every column $S_e$ by $p_e$ and sign each pair with one $+1$ and one $-1$. The result is the incidence
matrix of a directed graph with some zero columns, hence totally unimodular, and its binary row space $V'$ is regular.
Both matrices have rank $\abs\Theta-1$, and all columns of their difference lie in $\mathcal Y$. So the difference has
row space of dimension at most $f(k)$ and $V\subseteq V'+\row(\text{difference})$, which gives
$\dim V-\dim(V\cap V')=\dim(V+V')-\dim V'\le f(k)$.
\end{proof}

\Cref{thm:cliques:spanning} sits beside a theorem of Geelen and Nelson \cite[Theorem~1.2]{GeelenNelsonClique}:
a matroid with a spanning clique restriction on a basis $B$ and no $U_{s,2s}$-minor and no large projective-geometry
minor has a perturbation of bounded distance that is framed by $B$. For binary spaces of bounded layer number,
\cref{thm:cliques:spanning} puts all column corrections in a single subspace $\mathcal Y$ of dimension at most
$f(k)$, an explicit bound, and its proof is direct.

A second way to recognize a graph inside a binary space is through a clique that meets every sublist in pairs. For
columns $(x_e)_{e\in I}$ write $\langle S\rangle$ for the span of $\{x_e:e\in S\}$; the order of a cut $(X,Y)$ of $I$ is
$\dim\langle X\rangle+\dim\langle Y\rangle-\dim\langle I\rangle$.

\begin{lemma}[Modular cliques are graphic]\label{lem:cliques:modular}
Let $(x_e)_{e\in I}$ be binary columns spanning a space $\mathcal W$, and let $\mathcal Q\le\mathcal W$ be identified
with $\ev(T)$ for a finite set $T$ with $\abs T\ge4$. Suppose that $\langle S\rangle\cap\mathcal Q$ is spanned by pairs
for every $S\subseteq I$, and that after adjoining a copy of every pair of $\ev(T)$ to the columns, every cut of order
at most two has a side whose columns span $\mathcal W$. Then there are a finite set $\Theta\supseteq T$ and an
injective linear map $\psi:\mathcal W\to\ev(\Theta)$ extending the identification $\mathcal Q=\ev(T)$, with every
$\psi(x_e)$ zero or a pair.
\end{lemma}

The proof (\cref{app:cliques:modular}) is an induction on $\dim\mathcal W$ that splits at cuts of order three and
glues the two graphic pieces along the four boundary vertices. It uses a parity obstruction. Consider a graph with
terminal set $T$ in which every nonempty set of nonterminals has at least four neighbors outside it. Then no extra
column with even support
of size at least four can meet $\mathcal Q$ in pairs only. Applied cell by cell after compressing every nonspanning cut of order at
most two, the lemma gives the triangle-cell decomposition \cref{lem:app:cells} used in \cref{sec:dist}; the proof is
in \cref{app:cliques:cells}.

\subsection{Group-labeled cliques and rooted models}\label{sec:cliques:labelled}

Large clique minors are studied through graphs whose edges carry gains in a finite abelian group $\mathfrak G$, here a
binary space. We use the terms of Geelen and Gerards \cite{GG}. A \emph{$\mathfrak G$-labeled graph} is an oriented graph
with a gain $\eta(e)\in\mathfrak G$ on each edge; the gain of a walk adds the gains of edges traversed forwards and
subtracts those traversed backwards. \emph{Shifting} at a vertex $v$ by $a\in\mathfrak G$ adds $a$ to the
gains of edges with head $v$ and subtracts it from those with tail $v$. For a subgroup $\mathfrak G'\le\mathfrak G$ the graph is
\emph{$\mathfrak G'$-balanced} if a sequence of shifts makes all gains lie in $\mathfrak G'$, equivalently if every cycle has
gain in $\mathfrak G'$. A \emph{labeled minor} is obtained by deleting vertices and edges, contracting edges of gain zero
and shifting; edges keep their identities. The labeled graph $K(\mathfrak G',n)$ is the graph on $[n]$ with one edge
from $i$ to $j$ of gain $a$ for all distinct $i,j$ and all $a\in\mathfrak G'$.

\begin{theorem}[Geelen and Gerards {\cite[Theorems~1.3 and~2.8]{GG}}]\label{thm:cliques:gg}
Let $\mathfrak G$ be a finite abelian group and $n\ge1$.
\begin{enumerate}[label=(\alph*)]
  \item Let $\mathfrak G'\le\mathfrak G$. If a $\mathfrak G$-labeled graph $H$ has a labeled minor $H'$ isomorphic to
  $K(\mathfrak G',32n\abs{\mathfrak G}^2)$, then either there is $X\subseteq V(H)$ with $\abs X<8n\abs{\mathfrak G}^2$ such that the unique block of
  $H-X$ that contains most edges of $H'$ is $\mathfrak G'$-balanced, or for some subgroup $\mathfrak G''$ properly
  containing $\mathfrak G'$ the graph $H$ has a labeled minor $K(\mathfrak G'',n)$ whose edges are edges of $H'$.
  \item There is $l$ such that every $\mathfrak G$-labeled graph whose underlying graph has a $K_l$-minor has a labeled
  $K(\{0\},n)$-minor.
\end{enumerate}
\end{theorem}

Their proof rests on the theorem of Chudnovsky, Geelen, Gerards, Goddyn, Lohman and Seymour on packing nonzero
$A$-paths \cite[Theorem~1.1]{CGGGLS}; an algorithm for the packing is due to Chudnovsky, Cunningham and Geelen
\cite{CCG}. We use \cref{thm:cliques:gg}(a) as stated and the argument of (b) in the proof of
\cref{prop:cliques:balance}.

Linking terminals in a clique model needs the following lemma, of the same kind as the rooted-minor lemmas of Robertson and
Seymour \cite{GMXIII}; we include its short proof. A \emph{separation} of a graph $H$ is a pair $(A,B)$ of vertex sets
with $A\cup B=V(H)$ and no edge between $A\setminus B$ and $B\setminus A$; its order is $\abs{A\cap B}$. A \emph{clique
model} is a family of disjoint connected vertex sets (\emph{branches}), any two joined by an edge.

\begin{lemma}[Rooted sets with adjacent spares]\label{lem:cliques:rooted}
Let $r,t\ge1$ and $p\ge\lfloor3r/2\rfloor+t$. Let a finite simple graph $H$ have a clique model $C_1,\dots,C_p$ and a set
$X$ of $r$ vertices such that no separation $(A,B)$ of order less than $r$ has $X\subseteq A$ and $A\cap C_j=\emptyset$
for some $j$. Then there are $r+t$ disjoint connected vertex sets: one set $Y_x$ with $Y_x\cap X=\{x\}$ for each
$x\in X$, and $t$ sets missing $X$, each adjacent to all other $r+t-1$ sets.
\end{lemma}

\begin{proof}
We allow the $C_i$ to lose connectivity as long as every component of a $C_i$ that misses $X$ is all of $C_i$, and we
keep the hypothesis on separations and the adjacency of every $C_i$ missing $X$ to all others. We repeat the following
moves. While some edge has both ends in $X$, or some isolated vertex lies outside all $C_i$, delete it. This keeps the
hypothesis. An isolated root $x$ would give the forbidden separation $(X,V(H)\setminus\set x)$, and a separation of the
new graph is one of the old graph after putting the deleted vertices on its second side. Otherwise contract one edge
whose ends do not lie in two different $C_i$, if the separation hypothesis survives; outputs lift by expanding the
contracted vertex. As edges inside $X$ are deleted before every contraction, no contraction merges two roots.

Suppose the contraction of $uv$ fails. Pulling back the offending separation gives $(A,B)$ of order exactly $r$ with
$X\subseteq A$, $C_j\cap A=\emptyset$ for some $j$, and $u,v\in A\cap B$. Pass to $H[B]$ with terminal set $X'=A\cap
B$ and the sets $C_i\cap B$. This graph is smaller: an end of $uv$ lies outside $X$, as edges inside $X$ were deleted, so $X'\ne X$ and some root
lies in $A\setminus B$. Every $C_i$ meets $B$, since it is adjacent to $C_j\subseteq B\setminus A$. A component of
$C_i\cap B$ in $H[B]$ that misses $X'$ lies in $B\setminus A$, so every edge of $H$ at it lies in $H[B]$; hence it is a
component of $C_i$ that misses $X$, and so it is all of $C_i$. Thus a set $C_i\cap B$ missing $X'$ equals $C_i$, lies in
$B\setminus A$, and is joined to every other $C_l\cap B$ by its edges to $C_l$. A separation of $H[B]$ violating the
separation hypothesis would extend by $A$ to one of the original graph. By Menger's theorem \cite[Theorem~3.3.1]{Diestel} there are
$r$ disjoint $X$--$X'$ paths in $H[A]$, because a smaller separator would give a forbidden separation. Attaching these
paths to the rooted sets found in $H[B]$ gives the conclusion.

When no edge can be contracted, every vertex lies in some $C_i$, every edge joins two different $C_i$, and every
$C_i$ with at least two vertices consists of terminals. Let $X_2$ be the terminals in such sets and $F$ the
nonterminal singletons. There are at most $\lfloor\abs{X_2}/2\rfloor$ such sets, so $\abs F-\abs{X_2}\ge p-\lfloor
r/2\rfloor-r\ge t$, and the vertices of $F$ are pairwise adjacent and adjacent to every singleton $C_i$. There is a matching of $X_2$ into $F$. Otherwise, by Hall's theorem \cite[Theorem~2.1.2]{Diestel}, some $T\subseteq X_2$ has fewer than $\abs T$
neighbors in $F$, forming $N$. Then $(X\cup N,(X\setminus T)\cup F)$ is a separation of order $r-\abs T+\abs N<r$ whose
first side contains $X$ and misses a singleton of $F$, which is forbidden. Each matching edge is a rooted set, each other terminal a singleton rooted set, and $t$
unused vertices of $F$ are the spares.
\end{proof}

We now describe what a large clique minor looks like near a graphic frame. We use the graphic frames with small cells
of \cref{def:dist:amalgam}, called \emph{frames} here. A frame $Y\le\F_2^E$ is represented by columns $x_e$ in
$\ev(\Theta)\oplus\bigoplus_{C\in\mathcal C}\Pi_C$, where the cells $C\in\mathcal C$ partition $E$, the
\emph{private spaces} $\Pi_C$ and the \emph{public} space $\ev(\Theta)$ are in direct sum, and
$x_e\in\ev(\Theta)\oplus\Pi_C$ for $e\in C$. For every cell $C$ a set $T_C\subseteq\Theta$ with $\abs{T_C}\le3$ contains
the public support of every sum $\sum_{e\in S}x_e$ ($S\subseteq C$) whose private part vanishes. Such a set $S$, viewed
as a vector of $\F_2^C$, is a \emph{private dependency} of $C$. The private dependencies of $C$ form a space, and a nonzero
one is \emph{elementary} if its support is inclusion-minimal. The vertices of $\Theta$ are \emph{ordinary}.

The public images of the private dependencies of $C$ form zero, a line spanned by a pair, or the plane $\ev(T_C)$ with
$\abs{T_C}=3$. The \emph{frame graph} of $Y$ has vertex set $\Theta$ together with a new \emph{cell vertex} for each cell
of the third kind. A cell of the second kind gives an edge (a \emph{link}) between the two vertices of its pair. A
cell of the third kind gives a \emph{star}, three \emph{arms} joining its cell vertex to the vertices of $T_C$. An
elementary private dependency reading a pair $\set{u,v}$ \emph{traverses} the link or the two arms of its cell joining $u$
and $v$. A cell is \emph{connected} if its space of private dependencies has no direct splitting along a nontrivial
partition of $C$.

Let $\mathfrak G$ be a binary space. A binary space $V\le\F_2^E$ has a \emph{gained presentation} over $Y$ with \emph{gain
space} $\mathfrak G$ and \emph{hidden space} $\mathfrak K$ if there are vectors $\eta_e\in\mathfrak G$ as follows. The \emph{lifted columns}
$x_e+\eta_e\in\ev(\Theta)\oplus\bigoplus_C\Pi_C\oplus\mathfrak G$ span a space containing $\mathfrak K$, with
$\mathfrak K\cap\mathfrak G=0$, and their images modulo $\mathfrak K$ represent $V$. The \emph{gain} of a private dependency $S$ is
$\sum_{e\in S}\eta_e$. For a set $P$ of elements, two ordinary vertices $u,v$ are in the same \emph{pin class} if
$e_u+e_v$ lies in the span of the frame columns $x_e$, $e\in P$ (gains and $\mathfrak K$ ignored).

\begin{proposition}[Gain balancing at a large clique model]\label{prop:cliques:balance}
Let $k,t,c\ge0$. Consider a sequence of binary spaces $V$ with $\layers(V)\le k$, frames $Y$ with $\dist(V,Y)\le t$, and
disjoint element sets $P,Q$ with $\proj{(\sect{V}{E\setminus P})}{Q}=\cut(K_n)$, $n\to\infty$, such that every cell of
$Y$ contains at most $c$ elements of $Q$. Then, on a subsequence, after refining the cells of $Y$ so that every cell is
connected and after moving three elements from $Q$ to $P$, the following hold.
\begin{enumerate}[label=(\alph*)]
  \item $V$ has a gained presentation over $Y$ with $\dim\mathfrak G\le t$ and $\dim\mathfrak K\le t$.
  \item There are a bounded set of ordinary vertices, the \emph{deleted} vertices, and a $2$-connected block $J$ of
  the frame graph minus these vertices, such that $J$ contains a clique model of diverging order with the following
  properties. Every branch contains an ordinary vertex; the ordinary vertices of a branch lie in one pin class of $P$,
  different branches give different classes, and these classes contain no deleted vertex. For ordinary vertices $u,v$
  in two different branches, $e_u+e_v$ equals the frame column of an element of $Q$ modulo the span of the frame columns
  of $P$, with distinct elements for distinct pairs of branches.
  \item There is a subspace $\mathfrak G_0\le\mathfrak G$ with $\dim\mathfrak G_0\le f(k)$, where $f$ is the function of
  \cref{thm:cliques:spanning}, such that after adding $\sum_{v\in\Theta}(x_e)_v\,\phi(v)$ to every gain $\eta_e$,
  for a suitable map $\phi:\Theta\to\mathfrak G$, every elementary private dependency that reads a pair and whose traversal (its link, or its two
  arms) lies in $J$ has gain in $\mathfrak G_0$.
\end{enumerate}
\end{proposition}

The change of gains in (c) is a linear change of coordinates fixing $\mathfrak G$ and the frame columns modulo $\mathfrak G$, so
it keeps (a) and (b). In \cref{prop:cliques:hub} a \emph{spoke} of \emph{type} $h$ at an ordinary vertex $v$ is a
vector $e_v+h$ with $h$ in a hub space $\mathcal A$ and $h$ odd for a fixed parity functional on $\mathcal A$.

\begin{proposition}[Hub localization]\label{prop:cliques:hub}
Let $K\ge0$ and put $b=f(K)$. Consider a sequence of binary spaces $V$ with $\layers(V)\le K$ and
gained presentations over frames with connected cells, with $\dim\mathfrak G$ and $\dim\mathfrak K$ bounded. Suppose that, after deleting a bounded set of ordinary vertices, the frame graph has a $2$-connected block $J$ on which
every elementary private dependency that reads a pair and whose traversal (its link, or its two arms) lies in $J$ has gain
zero. Suppose also that $J$
contains a clique model of
diverging order with the properties of \cref{prop:cliques:balance}(b) for element sets $P,Q$. Then, on a
subsequence, there is a binary space $V'$ with $\dist(V,V')\le b+f(K+2b)$ of the following form.
\begin{enumerate}[label=(\alph*)]
  \item \emph{(Presentation.)} $V'$ is represented by columns in $(\F_2^O\oplus\mathcal A\oplus\bigoplus_j\Pi_j)/\mathfrak K_0$,
  where $O$ is a set of ordinary vertices, the \emph{hub} $\mathcal A$ and $\mathfrak K_0$ have bounded dimension, and the
  private spaces $\Pi_j$, all in direct sum, belong to \emph{components} that partition the elements. A parity functional
  on $\mathcal A$ makes the ordinary weight plus the hub parity of every column even. The private dependencies of each
  component are connected, and its columns use only its private space, the hub, and the units of its
  \emph{contacts}, the ordinary vertices appearing in the readings of its private dependencies. Components without
  contacts are \emph{invisible}.
  \item \emph{(Groups.)} The visible components are grouped into \emph{links}, \emph{stars} and \emph{single-contact
  groups}, whose contacts lie within the two ends, the three leaves, or the single contact. The links and stars, with
  a new cell vertex for each star, form a graph on $O$ and the cell vertices that contains a clique model of diverging order. A
  star is one component whose private dependencies read exactly the even sets on its three leaves, with zero hub part. Every
  link reads its ordinary pair, with zero hub part, on some elementary private dependency. Every elementary private dependency of
  a visible component reads an ordinary pair, a spoke, or an element of $\mathcal A$ (possibly zero). A link that
  reads a spoke of type $h$ reads a spoke of type $h$ at both ends.
  \item \emph{(Clique elements survive.)} Fix $\omega$. Over all separations $(I,B)$ of this graph of order at most
  $\omega$ in which $I$ misses a branch, the least number of distinct links and stars that have at least two
  contacts outside $I$ and contain an element of $Q$ tends to infinity.
  \item \emph{(The hidden space is local.)} Some such separation of bounded order has in $I$ the ordinary support of
  $\mathfrak K_0$ and all contacts of every visible group on which $\mathfrak K_0$ has a nonzero private part.
\end{enumerate}
\end{proposition}

The proofs are in \cref{app:cliques:balance,app:cliques:hub}. Here is the idea. In \cref{prop:cliques:balance} the
gains turn the frame graph into a group-labeled graph. The doubling argument behind \cref{thm:cliques:gg}(b) and
repeated use of \cref{thm:cliques:gg}(a) give a subgroup $\mathfrak G_0$ that balances a large block, and a random choice
of gains in every cell does this for all scalar functionals at once. Disjoint copies of a labeled clique on $\mathfrak G_0$
give, in one copy that avoids $\mathfrak K$, a spanning clique with extra columns, and \cref{thm:cliques:spanning} bounds
$\dim\mathfrak G_0$. In \cref{prop:cliques:hub} everything outside the block is folded into the hub. The remaining gains
and the hidden space are tested by linking (\cref{lem:cliques:rooted}) to spanning cliques, and
\cref{thm:cliques:spanning} bounds what cannot be localized.

\subsection{Large cliques force a graphic frame}\label{sec:cliques:frames}

\begin{theorem}[Large cliques force a graphic frame]\label{thm:cliques:frame}
For every $k\ge0$ there are integers $b(k)$, $c(k)$ and $n_0(k)$ such that every binary space $V$ with
$\layers(V)\le k$ and an $M(K_n)$-minor on $Q$, $n\ge n_0(k)$, is within distance $b(k)$ of a frame each of whose
cells contains at most $c(k)$ elements of $Q$.
\end{theorem}

\Cref{thm:cliques:frame} sits beside the structure theory of Geelen, Gerards and Whittle for minor-closed classes of matroids
\cite{GGWsurvey}, announced in \cite{GGWhighly}, whose frame templates play a similar role.

\begin{proof}
Put $k_1=k+2f(k)$, $c_1=f(k_1)+f(k_1+2f(k_1))$ and $k_2=k+2(f(k)+c_1)$. Let $h_1=h_1(f(k_2))$ with the function
$h_1$ of \cref{thm:dist:readout}(3), and set
\[
  b=f(k)+c_1+h_1+7f(k_2),\qquad c=\tbinom{2b+3}{2}.
\]
Suppose that no $n_0$ works for these $b$ and $c$. For every $m$ choose a counterexample $V_m$ on $E_m$, with an
$M(K_{n_m})$-minor on $Q_m$ by contracting $P_m$ and $n_m\ge m$, that minimizes $\abs{E_m\setminus Q_m}$.

\emph{Step 1: distance $b+1$.} If $P_m=\emptyset$ and $\dim V_m=n_m-1$, then $Q_m$ is a spanning clique. By
\cref{thm:cliques:spanning}, replacing each other column by its pair or zero part gives a frame with singleton cells
within distance $f(k)\le b$, which is impossible. Otherwise contract one element $e$, taken from $P_m$ or outside the
span of $Q_m$. This keeps the clique minor, keeps $\layers\le k$ and lowers $\abs{E_m\setminus Q_m}$, so by minimality
$V_m/e$ is within $b$ of a frame with at most $c$ clique elements per cell. Adding $e$ as a zero column in a cell of its
own gives a frame $Y_m$ for $V_m$ with at most $c$ clique elements per cell and $\dist(V_m,Y_m)\le b+1$, because
$\sect{V_m}{E_m\setminus\set e}$ has codimension at most one in $V_m$.

\emph{Step 2: localization.} Apply \cref{prop:cliques:balance} with $(k,b+1,c)$. It moves three elements of $Q_m$ into
$P_m$; write $\widehat Q_m\subseteq Q_m$ for the remaining clique elements, and keep $Q_m$ for the original minor. Let
$\bar V_m$ be the space presented by the same lifted columns modulo $\mathfrak K+\mathfrak G_0$, after the change of gains in (c).
Restricting the functionals to those vanishing on $\mathfrak G_0$ shows $\dist(V_m,\bar V_m)\le\dim\mathfrak G_0\le f(k)$, so
$\layers(\bar V_m)\le k_1$ by \cref{lem:arith:lipschitz}. In the presentation of $\bar V_m$ with gain space
$\mathfrak G/\mathfrak G_0$ and hidden space $(\mathfrak K+\mathfrak G_0)/\mathfrak G_0$, which meets $\mathfrak G/\mathfrak G_0$ trivially because
$\mathfrak K\cap\mathfrak G=0$, every elementary private dependency reading a pair whose traversal lies in $J$ has gain zero. The pin classes and the elements of
\cref{prop:cliques:balance}(b) ignore gains, so they are unchanged. \Cref{prop:cliques:hub} with $K=k_1$ now gives, on
a subsequence, spaces $V'_m$ with $\dist(\bar V_m,V'_m)\le c_1$ and the structure (a)--(d), with $\widehat Q_m$ in (c).
Hence $\dist(V_m,V'_m)\le f(k)+c_1$ and $\layers(V'_m)\le k_2$.

\emph{Steps 3--5, outline.} The details are in \cref{app:cliques:frame}. We choose a separation $(I,B)$ of bounded
order, containing the vertex sets of \cref{prop:cliques:hub}(d) on its first side, that minimizes its order plus a penalty
for spoke types offered outside $I$. Let $X$ be the elements of the components with all contacts in $I$; the other
components are \emph{exterior}. The separator $S_0=I\cap B$, together with one vertex for each spoke type, is linked
by \cref{lem:cliques:rooted} to distinct spare branches. Contracting gives a minor of $V'_m$ consisting of the columns
of $X$ and a clique on terminals and spares. \Cref{thm:cliques:spanning} applied to this clique shows that every
terminal is, up to a bounded space $\mathcal Y$, a single vertex of a spanning subclique $F'$. Applied after each choice of a coordinate basis of the vectors on $X$ that read even sets on the clique, it shows that
these readings are close to pairs. The readout repair \cref{thm:dist:readout}(3) makes them pairs at cost $h_1$. Linearizing the exterior readings costs $7f(k_2)$.
\Cref{lem:app:cells} then turns the repaired space into a frame $Y'_m$ whose cells refine the exterior components and
$X$, with
\[
  \dist(V_m,Y'_m)\le f(k)+c_1+h_1+7f(k_2)=b.
\]

\emph{Counting clique elements.} A cell $C$ of $Y'_m$ has $\conn_{Y'_m}(C)\le2$, since its span meets the other spans
only in even sets on at most three vertices. Passing to a subspace of codimension one changes $\conn$ by at most one,
so $\conn_{V_m}(C)\le2+2b$. Deletion and contraction do not increase the order of an induced cut, so the induced cut of
the clique minor $\cut(K_{n_m})$ has order at most $2+2b$. In a cut of the edges of $K_n$ one side spans (the
complement of a disconnected graph is connected), so the other side has rank $r$ at most $2+2b$. If its edges form components on $n_i$ vertices, then
$r=\sum_i(n_i-1)$, so it has at most $\sum_i\binom{n_i}2\le\binom{r+1}2\le c$ edges. By \cref{prop:cliques:hub}(c) applied to the separation of Step~3, diverging numbers of
distinct exterior links and stars contain elements of $\widehat Q_m$, and each cell of $Y'_m$ meets at most one of them.
So $\abs{Q_m\setminus C}\to\infty$ uniformly in $C$, and $C\cap Q_m$ is the small side. Thus every cell contains at
most $c$ elements of $Q_m$, contradicting the choice of $V_m$.
\end{proof}

\begin{theorem}[No large cliques in a counterexample sequence]\label{thm:cliques:noclique}
Let $k\ge0$ and let $s:\N_0\to\N$ be nondecreasing. Along every sequence of binary spaces $V\le\F_2^E$ with
$\layers(V)\le k$, $\dreg(V)\to\infty$ and $\min(\abs S,\abs{E\setminus S})\le s(\conn_V(S))$ for all $S\subseteq E$,
the largest $n$ for which $V$ or $V^\perp$ has an $M(K_n)$-minor is bounded.
\end{theorem}

\begin{proof}
Suppose that a subsequence has $M(K_n)$-minors on sets $Q$ with $n\to\infty$. For $n\ge n_0(k)$,
\cref{thm:cliques:frame} gives a frame $Y$ with $\dist(V,Y)\le b=b(k)$ and at most $c(k)$ elements of $Q$ per cell. As in
the count above, every cell $C$ has $\conn_V(C)\le2+2b$, hence $\min(\abs C,\abs{E\setminus C})\le s(2+2b)$. Once
$\binom n2-c(k)>s(2+2b)$, the complement of a cell contains more than $s(2+2b)$ elements of $Q$, so every cell has at
most $s(2+2b)$ elements and $\dreg(\proj YC)\le\abs C\le s(2+2b)$. \Cref{thm:dist:reduction}(3) with
$a=\max(b,s(2+2b))$ bounds $\dreg(V)$, a contradiction. The space $V^\perp$ satisfies the same hypotheses, since
$\layers$, $\dreg$ and $\conn$ are invariant under orthogonal complements (\cref{lem:arith:basic}).
\end{proof}

\subsection{Grids}\label{sec:cliques:grids}

For $m\ge1$ let $\grid_m$ be the graph on $[m]^2$ in which two vertices are adjacent when they differ by one in exactly
one coordinate. Branch-width is as in \cref{sec:dist:bw}, with $\conn$ itself and without the shift by one used in some papers.

\begin{theorem}[Geelen, Gerards and Whittle {\cite[Theorem~1.1]{GGWgrid}}]\label{thm:cliques:ggw}
For every finite field $\F$ and every $m\ge1$ there is $\omega$ such that every $\F$-representable matroid of
branch-width at least $\omega$ has a minor isomorphic to the cycle matroid of $\grid_{m+1}$.
\end{theorem}

(Their $\theta$ by $\theta$ grid has $(\theta+1)^2$ vertices, so it is our $\grid_{\theta+1}$.) We use
\cref{thm:cliques:ggw} as stated and do not reprove it. Its proof rests on the linear bound of Geelen and Whittle for
simple matroids with no $U_{2,q+2}$- or $M(K_n)$-minor \cite[Theorem~2.1, proved in Section~3]{GWcliques}, which
enters as \cite[Theorem~3.2 and Corollary~3.3]{GGWgrid}, on bundles \cite[Theorem~3.5 and Corollary~3.8]{GGWgrid},
and on linking sets and their strands \cite[Theorem~4.5 and Lemma~4.12]{GGWgrid}; none of these is used separately
here. What is ours in this subsection is only the passage to the counterexample sequence: \cref{lem:cliques:bw}, a
balanced-edge argument, turns the small-shore property of \cref{prop:cliques:minimal} into large branch-width, and
\cref{cor:cliques:grids} reads the grid minor of the column matroid back as a cut space of the binary space.

\begin{lemma}[Small sides force large branch-width]\label{lem:cliques:bw}
Let $V\le\F_2^E$ with $\abs E\ge2$ and let $s$ be nondecreasing with $\min(\abs S,\abs{E\setminus S})\le s(\conn_V(S))$
for all $S\subseteq E$. If $M(V)$ has branch-width at most $w$, then $\abs E\le3s(w)$.
\end{lemma}

\begin{proof}
Take a branch-decomposition of width at most $w$. If some tree edge displays at least $\abs E/3$ elements on both sides,
its separation has order at most $w$ and both sides have more than $s(w)$ elements unless $\abs E\le3s(w)$. Otherwise
orient every tree edge towards its side with more than $2\abs E/3$ elements and follow the orientation to a vertex with
no outgoing edge. A leaf displays at most one element, so that vertex has degree three, and its three branches each
display fewer than $\abs E/3$ elements, which together is fewer than $\abs E$, a contradiction.
\end{proof}

\begin{corollary}[Grids in a counterexample sequence]\label{cor:cliques:grids}
Let binary spaces $V\le\F_2^E$ form a sequence with $\abs E\to\infty$ and with one nondecreasing $s$ such that
$\min(\abs S,\abs{E\setminus S})\le s(\conn_V(S))$ for all $S$. For every $m\ge1$ all late terms have a minor equal,
up to relabeling, to $\cut(\grid_m)$.
\end{corollary}

\begin{proof}
By \cref{lem:cliques:bw} the branch-width of $M(V)$ tends to infinity, so by \cref{thm:cliques:ggw} with $\F=\F_2$
all late $M(V)$ have a minor isomorphic to the cycle matroid of $\grid_{m+1}$, and deleting the edges at the last row
and the last column of vertices gives one isomorphic to the cycle matroid of $\grid_m$. This minor of $M(V)$ is the column
matroid of a minor of $V$, and a binary space is determined by its column matroid, so that minor of $V$ is
$\cut(\grid_m)$.
\end{proof}

\subsection{Walls}\label{sec:cliques:walls}

The \emph{elementary wall} $\wall_r$ of order $r\ge2$ is obtained from the grid graph on $[2r]\times[r]$ by deleting
the vertical edges whose lower end has even coordinate sum and then the two vertices of degree one
(\cref{fig:cliques:wall}). A \emph{subdivided wall} of order $r$ replaces every edge of $\wall_r$ by a path of length
at least one with new internal vertices. Walls here are undirected graphs in the sense of Robertson and Seymour
\cite{GMXIII}. For an
orientation $\vec H$ of a graph $H$, the \emph{rational gradient space} $\grad(\vec H)\le\Q^{E(H)}$ is the row space of
the oriented incidence matrix, that is, the vectors $(a_{\mathrm{head}(e)}-a_{\mathrm{tail}(e)})_e$ for $a\in\Q^{V(H)}$.
Its binary reduction is $\cut(H)$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.62,every node/.style={circle,fill=black,inner sep=1.1pt}]
  \foreach \j in {1,2,3}{
    \pgfmathsetmacro{\xs}{ifthenelse(\j==1,2,1)}
    \pgfmathsetmacro{\xe}{ifthenelse(\j==3,5,6)}
    \draw[thick] (\xs,\j) -- (\xe,\j);}
  \foreach \i in {1,...,6}{\foreach \j in {1,2}{
    \pgfmathtruncatemacro{\pp}{mod(\i+\j,2)}
    \ifnum\pp=1 \draw[thick] (\i,\j) -- (\i,\j+1); \fi}}
  \foreach \i in {1,...,6}{\foreach \j in {1,2,3}{
    \pgfmathtruncatemacro{\skipa}{(\i==1)*(\j==1)+(\i==6)*(\j==3)}
    \ifnum\skipa=0 \node at (\i,\j) {}; \fi}}
  \begin{scope}[xshift=8.2cm]
  \foreach \j in {1,2,3}{
    \pgfmathsetmacro{\xs}{ifthenelse(\j==1,2,1)}
    \pgfmathsetmacro{\xe}{ifthenelse(\j==3,5,6)}
    \draw[thick] (\xs,\j) -- (\xe,\j);}
  \foreach \i in {1,...,6}{\foreach \j in {1,2}{
    \pgfmathtruncatemacro{\pp}{mod(\i+\j,2)}
    \ifnum\pp=1 \draw[thick] (\i,\j) -- (\i,\j+1); \fi}}
  \foreach \i in {1,...,6}{\foreach \j in {1,2,3}{
    \pgfmathtruncatemacro{\skipa}{(\i==1)*(\j==1)+(\i==6)*(\j==3)}
    \ifnum\skipa=0 \node at (\i,\j) {}; \fi}}
  \foreach \p in {(2.5,1),(3.5,1),(1.5,2),(4.5,2),(5.5,2),(3.5,3),(1,2.5),(6,1.35),(6,1.7),(3,2.5),(2,1.5)}
    {\node[fill=white,draw=black,inner sep=1.1pt] at \p {};}
  \end{scope}
\end{tikzpicture}
\caption{Left: the elementary wall $\wall_3$, the grid on $[6]\times[3]$ with every second vertical edge deleted and
its two vertices of degree one removed. Right: a subdivided wall of order three; the white vertices subdivide
edges.}\label{fig:cliques:wall}
\end{figure}

The first wall theorem is purely binary.

\begin{theorem}[Walls from grids]\label{thm:cliques:wall}
For integers $k\ge0$ and $r\ge4$ there is an integer $m_0(k,r)$ with the following property. If $V\le\F_2^E$ has
$\layers(V)\le k$ and a minor equal to $\cut(\grid_m)$ with $m\ge m_0(k,r)$, then there is a subdivided wall $H$ of order
$r$ with $E(H)\subseteq E$ such that $\proj V{E(H)}=\cut(H)$ or $\proj{V^\perp}{E(H)}=\cut(H)$.
\end{theorem}

The proof, with an explicit $m_0(k,r)$, is in \cref{app:cliques:wall}; here is its plan. Tutte's theorem \cite[Theorem~10.1.2]{Oxley} says that a
binary space is regular if and only if it has no $F_7$- or $F_7^*$-minor. Each nonregular layer can be cut away from a
large patch of the grid by pinning a witness of rank at most four and choosing rows and columns of the grid whose
witness parts agree. This costs one exponential in the size of the grid per layer and leaves a regular restriction
with a large grid minor. The graphic structure of regular spaces near a large grid (\cref{thm:dist:graphic} at distance zero, applied to the minority sides of the low-order cuts of the grid) shows that this restriction is graphic or cographic
on the retained elements. In the graphic case the grid appears in the representing graph and contains a subdivided
wall. In the cographic case the representing graph carries a large grid with extra edges. If some square of side
$2r+6$ carries no crossing extra edge, planar duality turns the cycle space into a cut space and the wall appears
again. Otherwise the crossings, arranged in an array of tiles, give the cut space of a cone over a large grid as a
minor of $V^\perp$. For cones the cographic outcome is excluded by a $K_5$, so Steps~1--4 of the proof, applied to
$V^\perp$ and the cone, give the wall in $V^\perp$.

The second wall theorem lifts an approximate binary wall to an exact rational one on a smaller wall.

\begin{theorem}[Exact rational walls]\label{thm:cliques:ratwall}
For integers $D\ge1$, $b\ge0$ and $t\ge4$ there is an integer $r_*(D,b,t)$ with the following property. Let $L\le\Q^E$
have $\mur(L)\le D$, and let $H$ be a subdivided wall of order at least $r_*(D,b,t)$ with $E(H)\subseteq E$ and
$\dist(\proj{\bin L}{E(H)},\cut(H))\le b$. Then $H$ has a subgraph $H'$ that is a subdivided wall of order $t$, and $H'$
has an orientation with $\proj L{E(H')}=\grad(\vec H')$.
\end{theorem}

\begin{proof}
Put $c=\lfloor\log_2D\rfloor$, $h=\max(b,c)$, $\nu=2^h$, and for $l\ge4$ put $u=(h+1)l$ and
$m(l)=2+\nu u+2u\nu^{\nu u}$.

\emph{Removing binary error.} We claim: if $V\le\F_2^{E(H)}$ and $\dist(V,\cut(H))\le h$ for a subdivided wall $H$ of
order at least $m(l)$, then $H$ contains a subdivided wall $H'$ of order $l$ with $\proj V{E(H')}=\cut(H')$. Choose at
most $h$ vectors of $V$ spanning $V$ modulo $V\cap\cut(H)$ and read them together as a vector of $\F_2^h$ on each
edge. Use the horizontal paths at interior heights as \emph{rows}. For each column pair $(2j-1,2j)$ other than the first
and the last, the \emph{zigzag} follows the unique vertical edge of the pair at each height. Different rows are
disjoint, and so are different zigzags. Integrate the $\F_2^h$-vectors along each row and each zigzag. A
row and a zigzag share one horizontal path, on which their potentials differ by a constant; color the crossing by
this constant. Among $\nu u$ rows there are at most $\nu^{\nu u}$ color strings, so at least $2u$ zigzags have the same string,
and $u$ of the rows have the same color in it. Correcting each selected zigzag by that color makes the potentials
agree at every crossing. So the chosen vectors are gradients on the union of these rows and zigzags. This union contains a
subdivided wall of order $u$. Use the selected rows in order as its rows and the selected zigzags in order as its
$2u$ columns. At each needed crossing take the end of the shared path with the required vertical exit, link successive
points along the row, and take the vertical segments along the zigzags between consecutive selected rows. Such a
segment meets no other selected row, and on each row the crossing points occur in column order. On it, $V$ projects into the gradients with codimension at most $h$, because potentials
on a subgraph extend. This wall contains $h+1$ vertex-disjoint subdivided walls of order $l$ in diagonal blocks, and
the cut space of the union is the product of theirs. The joint projection of $V$ has codimension at most $h$ in this
product, so one of the $h+1$ walls has codimension zero, as claimed.

\emph{An exactness test.} Suppose $\mur(L')=1$ and $\proj{\bin{L'}}{E(H)}=\cut(H)$ for a subdivided wall $H$, and put
$L_H=\proj{L'}{E(H)}$. By \cref{lem:prelim:minors}, $\bin{(L_H)}=\cut(H)$ and $\dim L_H=\abs{V(H)}-1$. For a vertex $v$ and a component
of $H-v$, the potentials vanishing on all other edges are constant on the component and on its complement. So the
binary section of $\cut(H)$ on the edges from $v$ to the component is the all-ones line. Since $\mur(L_H)=1$, the
rational section is a line of $\mur=1$ reducing to it, so it is spanned by a vector with entries $\pm1$. Summing these
over the components of $H-v$ gives a vector $z_v\in L_H$ supported on the edges at $v$ with entries $\pm1$. There
are $\abs{V(H)}$ of them in a space of dimension $\abs{V(H)}-1$. In a nonzero dependence the coefficients have equal
absolute values along every edge, hence everywhere, and flipping signs makes the two entries of every edge opposite.
The flipped vectors are the rows of an oriented incidence matrix of $H$, so $\grad(\vec H)\subseteq L_H$, with equality
by dimension.

\emph{Descent.} Put $n_0=m(t)$, $n_{i+1}=m(2n_i)$ and $r_*(D,b,t)=n_c$. We move through pairs $(H,L')$ of a
subdivided wall $H$ and a projection $L'$ of $L$ to a set containing $E(H)$. With $i$ rounds left, $H$ has order at
least $n_i$, $\dist(\proj{\bin{L'}}{E(H)},\cut(H))\le h$ and $\mur(L')<2^{i+1}$. We start with $(H,L)$ and $i=c$, where
$\mur(L)\le D<2^{c+1}$. For $i>0$ the claim gives a subwall of order $2n_{i-1}$ with exact binary projection. Take two
vertex-disjoint subwalls $H_1,H_2$ of it of order $n_{i-1}$ and put $L_{H_j}=\proj{L'}{E(H_j)}$. By
\cref{lem:prelim:minors}, $\cut(H_j)=\proj{\bin{L'}}{E(H_j)}\subseteq\bin{(L_{H_j})}$ with codimension at most $c$, since
$\mur(L')\le\mur(L)\le D$; so $\dist(\bin{(L_{H_j})},\cut(H_j))\le c\le h$. Also $\mur(L_{H_j})\le\mur(L')$, and a strict
inclusion gives $\mur(L_{H_j})\le\mur(L')/2$.

Some $j$ has $\mur(L_{H_j})<2^i$. Indeed, suppose both have $\mur(L_{H_j})\ge2^i$. Then both inclusions are equalities, so
$\dim L_{H_j}=\dim\cut(H_j)$. The binary projection of $L'$ onto $E(H_1)\cup E(H_2)$ is $\cut(H_1)\times\cut(H_2)$, so the
rational projection has dimension at least $\dim L_{H_1}+\dim L_{H_2}$ and equals $L_{H_1}\times L_{H_2}$. The product inequality of
\cref{lem:prelim:minors} gives $\mur(L')\ge\mur(L_{H_1}\times L_{H_2})\ge\mur(L_{H_1})\mur(L_{H_2})\ge2^{2i}\ge2^{i+1}$, a
contradiction. We continue with $(H_j,L_{H_j})$ and $i-1$ rounds left. At $i=0$ we have $\mur(L')=1$; the claim gives a
subwall $H'$ of order $t$ with exact binary projection, and the exactness test gives the orientation. As projections
compose, $\proj L{E(H')}=\proj{L'}{E(H')}=\grad(\vec H')$.
\end{proof}

\subsection{Walls in a minimal counterexample}\label{sec:cliques:handover}

We combine the results of this section along the sequence of \cref{prop:cliques:minimal}.

\begin{proposition}[Walls in a minimal counterexample]\label{prop:cliques:walls}
Let $L^{(n)}$, $V_n$, $D$, $k$ and $s$ be as in \cref{prop:cliques:minimal}. There is an integer $p\ge5$ such that
neither $V_n$ nor $V_n^\perp$ has an $M(K_p)$-minor for any $n$. Moreover, after passing to a subsequence and either
replacing every $L^{(n)}$ by $(L^{(n)})^\perp$ or none of them, there are subdivided walls $H_n$ with
$E(H_n)\subseteq E_n$, of orders $t_n\to\infty$, and orientations $\vec H_n$ such that
\[
  \proj{L^{(n)}}{E(H_n)}=\grad(\vec H_n)\qquad\text{for every }n.
\]
After the replacement, the conclusions of \cref{prop:cliques:minimal}(i)--(iii), with the same $k$ and $s$, and the
exclusion of $M(K_p)$ in both polarities still hold, and $\mur(L^{(n)})\le D$.
\end{proposition}

\begin{proof}
By \cref{prop:cliques:minimal}(i)--(iii) the sequence $(V_n)$ satisfies the hypotheses of
\cref{thm:cliques:noclique}, which bounds the clique minors of $V_n$ and $V_n^\perp$; take $p\ge5$ above the bound.
By \cref{prop:cliques:minimal}(ii),(iii) and \cref{cor:cliques:grids}, for every $m$ all late $V_n$ have a minor
$\cut(\grid_m)$. With the threshold $m_0(k,r)$ of \cref{thm:cliques:wall}, let $r_n$ be the largest $r$ with $4\le r\le n$ such that
$V_n$ has a minor $\cut(\grid_{m_0(k,r)})$ (and $r_n=4$ if there is none). Then $r_n\to\infty$, and since $\layers(V_n)\le
k$, \cref{thm:cliques:wall} gives, for all late $n$, a subdivided wall of order $r_n$ onto whose cut space $V_n$ or
$V_n^\perp$ projects exactly. One of the two polarities occurs infinitely often; pass to those $n$. If it is
$V_n^\perp$, replace every $L^{(n)}$ by $(L^{(n)})^\perp$. By \cref{prop:cliques:minimal}(iv) the new sequence has
$\mur\le D$, binary reductions $V_n^\perp$ and properties (i)--(iii) with the same $k$ and $s$, and the exclusion of
$M(K_p)$ in both polarities is symmetric. Now $\dist(\proj{\bin{L^{(n)}}}{E(H)},\cut(H))=0$ for the wall $H$ of order
$r_n$. Discard the finitely many $n$ with $r_n<r_*(D,0,4)$, and for the others let $t_n$ be the largest $t$ with
$4\le t\le r_n$ and $r_*(D,0,t)\le r_n$. Then $t_n\to\infty$, and
\cref{thm:cliques:ratwall} with $b=0$ gives $H_n$ of order $t_n$ and its orientation.
\end{proof}

\section{From a wall to a deep disk}\label{sec:disk}

This section turns the exact rational wall of \cref{prop:cliques:walls} into one of two planar configurations, a deep
disk or an apex grid with levels (\cref{thm:disk:deep}); \cref{sec:amalgam} shows that both force a graphic
amalgam, which is the contradiction that proves \cref{thm:near-regular}.

First the readings that the rest of the space attaches to the wall are put in a normal
form, and a large square of the wall is found on which they are local and regular (\cref{thm:disk:square}). Then
the graph-minor theory of Robertson and Seymour, applied to a graph that we extract from the space, gives a flat wall
whose only nonplanar attachments go to a single apex (\cref{thm:disk:apex}). Finally the plane structure of that wall
yields the deep disk or the apex grid (\cref{thm:disk:deep}).

Throughout, spaces are binary unless they are called rational, and minors are coordinate minors (projections and
sections). The connectivity $\conn_V$ is that of \cref{sec:prelim}; it is invariant under $V\mapsto V^\perp$ and does
not increase under minors (\cref{lem:arith:basic}). The branch-width $\bw(V)$ is that of \cref{sec:dist:bw}. A graph $H$ always carries its binary \emph{cut space} $\cut(H)\le\F_2^{E(H)}$, the row space of its
vertex-edge incidence matrix; its column matroid is the cycle matroid $M(H)$.

\subsection{Walls with attached readings}\label{sec:disk:walls}

We use the walls of \cref{sec:cliques:walls}. Let $H$ be a subdivided wall of order $r$, obtained from the elementary
wall $\wall_r$ on $[2r]\times[r]$. Its original vertices are its \emph{wall vertices}; every wall vertex \emph{owns}
itself and the internal vertices of the (at most two) subdivided paths that leave it towards increasing coordinates.
Every vertex of $H$ is owned by exactly one wall vertex. The edges of $H$ are its \emph{steps}; unless an orientation is given,
they are oriented towards increasing coordinates. Distances between wall vertices are measured in the maximum norm of their coordinates, the
\emph{center} of the wall is the point $(r,r/2)$, and a \emph{square} of side $t$ is the set of wall vertices in $t$
consecutive rows and $t$ consecutive columns. For a field $\F$ and an oriented graph, $\nabla a\in\F^{E}$ is the
gradient of a potential $a\in\F^{V(H)}$, with entry $a_{\mathrm{head}}-a_{\mathrm{tail}}$ on each edge.

\begin{definition}[Attached readings]\label{def:disk:readings}
Let $H$ be a connected oriented graph, $F$ a finite set disjoint from $E(H)$, $T\le\F^F$ a subspace and
$P\colon T\to\F^{V(H)}$ a linear map whose values have coordinate sum zero (over $\F_2$: even weight). The \emph{space
with attached readings} is
\[
  \Att_H(T,P)=\set*{(\nabla a,w)\in\F^{E(H)}\times\F^F : w\cdot z=a\cdot Pz\ \text{for all }z\in T},
\]
where $a$ ranges over all potentials. A \emph{part decomposition} is a partition of $F$ into \emph{parts} such that $T$
is the direct sum of its subspaces $T_Q$ supported on the parts $Q$. A wall vertex is \emph{active} on a part $Q$ if
some vertex it owns lies in the support of $P(T_Q)$.
\end{definition}

The coordinate sum condition makes the definition independent of adding a constant to $a$. The projection of
$\Att_H(T,P)$ onto $E(H)$ is the full gradient space, and the readings $w$ that occur together with $\nabla a=0$ form
the annihilator $T^\perp$ of $T$. Conversely, let $V$ be a space on $E(H)\sqcup F$, over any field, whose projection
onto $E(H)$ is the full gradient space. Put $V_0=\set{w:(0,w)\in V}$ and $T=V_0^\perp$. For $z\in T$ the map
$(\nabla a,w)\mapsto w\cdot z$ is a well-defined linear form in $\nabla a$, because the readings that occur with a given
gradient form a coset of $V_0$. Since $H$ is connected, the potentials with gradient zero are the constants, so this
form is $a\mapsto a\cdot Pz$ for a unique zero-sum vector $Pz$, and $V\subseteq\Att_H(T,P)$. The two spaces are equal:
both have the full gradient space as projection, and the readings that occur with a given gradient form a coset of
$V_0$ in $V$ and a coset of $T^\perp=V_0$ in $\Att_H(T,P)$.

We write the readings of $T$ as a \emph{chart}: on a basis $z_1,\dots,z_n$ of $T$ the chart has the rows $(z_i,Pz_i)$,
with columns the extra elements $F$, called \emph{positions}, and one \emph{mark} for every vertex of $H$. Its row space
$V_{T,P}=\set{(z,Pz):z\in T}$ determines the space: with $\nabla$ also denoting the matrix of the gradient map,
\[
  \Att_H(T,P)^\perp=\set{(x,z):z\in T,\ \nabla\T x=-Pz}=\psi^{-1}(V_{T,P}),\qquad\psi(x,z)=(z,-\nabla\T x),
\]
because $(x,z)$ is orthogonal to the pairs $(0,w)$, $w\in T^\perp$, exactly when $z\in T$, and then $x\cdot\nabla
a+z\cdot w=a\cdot(\nabla\T x+Pz)$ for all elements $(\nabla a,w)$. Over $\F_2$ this gives a distance bound. The preimage
$\psi^{-1}(V_{T,P})$ is the projection onto the first factor of the intersection of $\F_2^{E(H)\sqcup F}\times V_{T,P}$ with the
graph of $\psi$, so by \cref{lem:arith:basic}(2), for two charts with row spaces $V_{T_1,P_1},V_{T_2,P_2}$,
\[
  \dist\bigl(\Att_H(T_1,P_1),\Att_H(T_2,P_2)\bigr)\le\dist(V_{T_1,P_1},V_{T_2,P_2}).
\]
Suppose the second chart is obtained from the first by adding a matrix of rank $h$ with even rows on the marks, and
that the position parts of its $n$ rows stay independent (as when the added matrix vanishes on the positions). Then
the combinations of rows on which the added matrix vanishes span a common subspace of $V_{T_1,P_1}$ and $V_{T_2,P_2}$
of dimension at least $n-h$, so the two spaces are within distance $h$. In particular, changing $P$
by a map of rank $h$ that keeps the values zero-sum changes $\Att_H(T,P)$ by distance at most $h$.

\subsection{Grid readings near clique-free spaces}\label{sec:disk:grids}

Four lemmas control readings attached to a square grid.

\begin{lemma}[Disjoint nonsingular blocks]\label{lem:disk:witness}
Let $A$ be a matrix over a field $\F$ and $q\ge1$. Let $t$ be the largest size of a row set $I$ for which there are
pairwise disjoint column sets $C_1,\dots,C_q$ with every $A[I,C_j]$ square and nonsingular, and let $\rho$ be the least
rank of $A-B$ over matrices $B$ with fewer than $q$ nonzero entries in each row. Then $t\le q\rho$ and $\rho\le(q+1)t$.
\end{lemma}

\begin{proof}
For $t\le q\rho$, fix a witness $I,C_1,\dots,C_q$ and a minimizing $B$. Every row $i\in I$ has fewer than $q$ nonzeros
in $B$, so $B[i,C_j]=0$ for some $j$; let $I_j$ be the rows of $I$ for which this holds. The rows of $(A-B)[I_j,C_j]=
A[I_j,C_j]$ are independent, so $\abs{I_j}\le\rho$ and $t\le\sum_j\abs{I_j}\le q\rho$.

For $\rho\le(q+1)t$, fix a witness of size $t$ and put $C=\bigcup_jC_j$. Let $V$ be the span of the rows $a_k$, $k\in
I$. For $i\notin I$ and each $j$ there is $w_{ij}\in V$ agreeing with $a_i$ on $C_j$, because $A[I,C_j]$ is
nonsingular; put $r_{ij}=a_i-w_{ij}$. Some $r_{ij}$ has fewer than $q$ nonzeros outside $C$. Otherwise choose columns
$d_1,\dots,d_q\notin C$ greedily with $r_{ij}(d_j)\ne0$ and $d_j\notin\set{d_1,\dots,d_{j-1}}$, which is possible
because each $r_{ij}$ has at least $q$ nonzeros outside $C$; the blocks on $I\cup\{i\}$ and $C_j\cup\{d_j\}$ have
determinant $\pm r_{ij}(d_j)\det A[I,C_j]\ne0$, a witness of size $t+1$. Let $B$ vanish on the rows of $I$ and on $C$,
and let row $i\notin I$ of $B$ equal such an $r_{ij}$ outside $C$. Every row of $A-B$ lies in $V+\F^C$, which is
spanned by $t$ rows and $qt$ unit vectors.
\end{proof}

The second lemma places disjoint connected sets in a grid with prescribed marked vertices. Let $\grid_n$ be the square grid on $[n]^2$ with the maximum-norm distance and
\emph{depth} measured from its perimeter.

\begin{lemma}[Connected sets at marked clusters]\label{lem:disk:clusters}
For every integer $c_{\mathrm{num}}\ge1$ there are integers $c_{\mathrm{gap}},c_{\mathrm{dep}}\ge4$ with the following
property. Let $\Pi$ be a set of at most $c_{\mathrm{num}}$ vertices of $\grid_n$ ($n\ge2c_{\mathrm{dep}}+1$) of depth at
least $c_{\mathrm{dep}}$. Group the values of each coordinate of $\Pi$ in increasing order, starting a new group at
every gap larger than $c_{\mathrm{gap}}$; a \emph{cluster} is a nonempty intersection of $\Pi$ with a product of two
groups. Let $\Sigma$ be a simple plane graph with at most $c_{\mathrm{num}}$ vertices and edges. Assign some clusters to
vertices of $\Sigma$, distinct clusters to distinct vertices, and some further two-point clusters, none of them
assigned to a vertex, to edges of $\Sigma$, distinct clusters to distinct edges, with one point at each end; every
cluster assigned to neither is \emph{forbidden}. Then $\grid_n$ has disjoint connected sets, one for each vertex of
$\Sigma$, avoiding the forbidden points, with a grid edge between the sets of every edge of $\Sigma$ and containing
exactly the marked points that the assignment prescribes.
\end{lemma}

Its proof, a construction in the grid, is in \cref{sec:diskapp:clusters}. The third lemma shows that readings
attached to a grid at separated vertices must be sparse unless the space contains a large clique minor.

\begin{lemma}[Sparse readings at separated vertices]\label{lem:disk:sparse}
For integers $p\ge5$, $b\ge0$ and $\omega\ge2$ there are integers $c_{\mathrm{sep}},k\ge1$ as follows. Let $\F$ be a field, orient
the edges of $\grid_n$, $n\ge2$, arbitrarily, let $A$ be a matrix over $\F$ with columns indexed by $V(\grid_n)$ and
all row sums zero, and put
\[
  X_A=\set*{(\nabla a,Aa):a\in\F^{V(\grid_n)}}.
\]
Suppose that
\begin{enumerate}
  \item[(a)] over all one-dimensional minors of $X_A$ together, at most $\omega$ distinct scalars occur as ratios
  $\pm x_i/x_j$, $x_j\ne0$, of coordinates of a vector $x$ spanning the minor, and
  \item[(b)] the space $X_A$ is within distance $b$ of a space on the same elements that has no minor equal, up to
  relabeling, to the gradient space of $K_p$ in any orientation.
\end{enumerate}
Then for every set $\Pi$ of vertices at pairwise distance at least $c_{\mathrm{sep}}$:
\begin{enumerate}
  \item if all vertices of $\Pi$ have depth at least $c_{\mathrm{sep}}$, some matrix of rank at most $k$ added to $A[\,\cdot\,,\Pi]$
  leaves every row with at most one nonzero entry; if $\F$ has characteristic zero, this already holds after
  replacing at most $k$ columns of $A[\,\cdot\,,\Pi]$ by zero;
  \item for every partition $\Pi=S\sqcup S'$ in which the vertices of $S$ have depth at least $c_{\mathrm{sep}}$, some matrix of rank
  at most $k$ added to $A[\,\cdot\,,\Pi]$ leaves no row meeting both $S$ and $S'$.
\end{enumerate}
Moreover, over every field, a space within distance $b$ of a space with no minor equal, up to relabeling, to the
gradient space of $K_p$ in any orientation has no such minor for $K_{p+4b}$.
\end{lemma}

Over $\F_2$ hypothesis~(a) holds with $\omega=2$, since the only ratios are $0$ and $1$, and the gradient space of
$K_p$ in every orientation is $\cut(K_p)$; so~(b) says that $X_A$ is within distance $b$ of a binary space with no
$M(K_p)$-minor. \Cref{sec:diskapp:sparse} gives the proof. Its idea is that two readings that are independent on two
separated sets of vertices can be placed, by \cref{lem:disk:clusters}, at the two ends of an edge of a clique
template. Enough such readings build a gradient minor of a large clique. The rank statement then
follows from \cref{lem:disk:witness} with $q=2$, and readings near the perimeter are first exchanged for readings at
deep vertices.

The fourth lemma decomposes a chart simultaneously for several batchings of the kind provided by
\cref{lem:disk:sparse}.

\begin{lemma}[Simultaneous block decompositions]\label{lem:disk:blocks}
Over any field, let $A$ be a matrix with $n$ rows whose columns are split into \emph{positions} $F$ and \emph{marks},
where a set $I\subseteq F$ of $n$ positions forms an identity matrix. Each of $t$ \emph{batchings} partitions a set of
marks, its \emph{batched} marks, into \emph{batches} and calls some batches \emph{flexible}; different batchings may
share marks. A \emph{witness} of size $m$ in a batching consists of a set $Y$ of $n-m$ positions and two lists
$\Pi_1,\Pi_2$ of $m$ batched marks each, taken from $2m$ distinct batches with those of $\Pi_1$ flexible, such that
$Y\cup\Pi_1$ and $Y\cup\Pi_2$ are both column bases. Suppose no batching has a witness of size larger than $k$, and put
$h_0=0$, $q_j=2k+h_j$ and $h_{j+1}=h_j+q_j+4q_j^2$. Then each batching can discard at most $2k$ of its batches, and
there is a matrix $B$ of rank at most $2^th_t$ vanishing on the columns $I$, such that in every batching the following
holds. The positions and the marks of the surviving batches of the batching are partitioned into \emph{blocks}: one
for each surviving flexible batch, containing all marks of that batch and no other surviving mark of the batching, and
one \emph{residual} block. Assign each row to the block of its column in $I$. Then every entry of $A-B$ whose row and
column, the latter among the positions and the surviving marks of the batching, lie in different blocks is zero.
\end{lemma}

The proof (\cref{sec:diskapp:blocks}) grows a witness in one batching along shortest exchange paths between the two
bases. When no exchange path remains, the sets reached from the flexible batches separate them, the entries between
the resulting blocks have bounded rank, and elimination removes them. The batchings are then combined over the groups
of columns that are batched by the same batchings, which is why the costs compound.

\subsection{The regular square}\label{sec:disk:square}

The next lemma shows that attached readings that are local
near the center of a wall can be made local and regular on a large square.

\begin{lemma}[Regular patches]\label{lem:disk:patch}
Fix integers $D\ge2$, $p\ge5$ and $b\ge0$. Let $H$ be a subdivided wall of order $r$ whose steps are oriented towards
increasing coordinates, let $L$ be a rational space on $E(H)\sqcup F$ with $\mur(L)\le D$ whose projection onto $E(H)$
is the rational gradient space of $H$, and suppose $\bin L$ has no $M(K_p)$-minor. Let $V=\Att_H(T,P)$ be a binary
space with attached readings with $\dist(\bin L,V)\le b$.
\begin{enumerate}
  \item There is $h=h(D,p,b)$ as follows. Take a square of the wall of side $t$, all of whose $t^2$ points are wall
  vertices, the subdivided path $f$ of one wall edge of $H$, with both ends outside the square, and $m$ distinct wall
  vertices in its
  concentric half, the square of wall vertices at least $\lceil t/4\rceil$ rows and columns away from each side of the
  square, with one owned vertex chosen at each. Suppose that for some set $Y_0\subseteq
  F$ the subspace $T_0=\set{z\in T:z|_{Y_0}=0}$ has dimension $m$ and is mapped by $P$ injectively both to the $m$
  chosen coordinates and to the internal vertices of $f$. Then $m\le h$.
  \item Fix also $a_0\ge1$, let $F$ carry a part decomposition, and let a set of at most $a_0$ wall vertices, the
  \emph{exceptional} ones, be given such that every part active at a nonexceptional wall vertex within distance
  $r/1000$ of the center has its nonexceptional active wall vertices within diameter $a_0$. There are $\eta_0>0$ and
  integers $B_1,r_1$ depending only on $D,p,b,a_0$ such that for $r\ge r_1$ there are a refinement of the part
  decomposition and a change of $P$ of rank at most $B_1$, keeping values zero-sum, with the following properties, where activity is counted after
  the change. The change touches only coordinates owned by exceptional wall vertices and the vertex of a single wall
  vertex $o$ within distance five of a corner of the wall. There is a square $S$ of side at least $\eta_0 r$ within
  distance $r/1000$ of the center and disjoint from the exceptional wall vertices such that every part active on $S$
  has its active wall vertices within diameter $a_0$ after ignoring the vertex (but not the internal vertices) owned by
  $o$. If $J$ consists of the steps of the subdivided paths that leave wall vertices of $S$ towards increasing
  coordinates and all parts active on $S$, then the projection of the changed space on $J$ is regular, and the
  changed space is within distance $B_1$ of $\bin L$.
\end{enumerate}
\end{lemma}

\begin{proof}[Proof idea]
For part~1, use the steps of $f$ as additional variables: the internal potentials of $f$ become its initial
potential plus partial sums of its steps. The readings of the chosen subspace, together with the equation that the
steps of $f$ sum to the difference of its ends, then give $n_1+1$ readings on a contraction of the wall to a square
grid. Here we keep $m_1\ge m/(2c_0+1)^2$ of the $m$ wall vertices at pairwise distance at least a constant $c_0$, and
$n_1\ge m_1-c_{\mathrm{loss}}$ is the dimension left after passing to the rational space $L$, with
$c_{\mathrm{loss}}=b+\lfloor\log_2D\rfloor$. Their total coefficient vanishes at every measured block, so each nonzero column needs at least two
readings. Every minor of $L$ has $\mur\le D$, hence at most $2D^2+1$ coordinate ratios over all one-dimensional
minors together, and no gradient minor of $K_{p+8\lfloor\log_2D\rfloor}$ in any orientation, by \cref{lem:prelim:minors}
and the last assertion of \cref{lem:disk:sparse}. So the characteristic-zero form of \cref{lem:disk:sparse}(1), with
distance zero, clique size $p+8\lfloor\log_2D\rfloor$ and $\omega=2D^2+1$, leaves at least $n_1-2c_{\mathrm{loss}}-c_{\mathrm{del}}$ nonzero
columns after deleting a bounded number $c_{\mathrm{del}}$ of them. Hence $2(n_1-2c_{\mathrm{loss}}-c_{\mathrm{del}})\le
n_1+1$, which bounds $n_1$ and with it $m$.

For part~2, a part active far from the exceptions sees exceptional coordinates only through boundedly many wall paths,
and by part~1 these readings have bounded rank on a large square. Erasing them, except for one reading at a vertex $o$
near a corner that evenness forces, is a bounded-rank change. Regularity then comes from the layer number
(\cref{thm:arith:layers,lem:arith:lipschitz}). The changed space has bounded layer number, and on many disjoint, widely
separated subsquares the projections onto the sets $J$ split as a direct sum. So they are the layers of an ordered
partition, and all but boundedly many of them are regular. The full proof is in
\cref{sec:diskapp:patch}.
\end{proof}

\begin{theorem}[Regular square]\label{thm:disk:square}
For integers $D\ge2$ and $p\ge5$ there are integers $a,b,r_0\ge1$ and a real $\eta>0$ such that the following holds
for every $r\ge\max(4,r_0)$. Let $H$ be a subdivided wall of order $r$ whose steps $E(H)$ carry any orientation
$\vec H$, and let $L$ be a rational space on $E(H)\sqcup F$ with $\mur(L)\le D$ and $\proj L{E(H)}=\grad(\vec H)$.
Suppose that $\bin L$ has no $M(K_p)$-minor. Then there are a binary space with attached readings $V=\Att_H(T,P)$ with
$\dist(\bin L,V)\le b$, a part decomposition of $F$, and a set of at most $a$ wall vertices, the \emph{exceptional}
ones, such that:
\begin{enumerate}
  \item every part active at a nonexceptional wall vertex within distance $r/1000$ of the center has its
  nonexceptional active wall vertices within diameter $a$;
  \item within that distance there is a square $S$ of side at least $\eta r$, disjoint from the exceptional wall
  vertices, such that every part active on $S$ has all its active wall vertices within diameter $a$ after ignoring
  the vertex (but not the internal vertices) owned by a single wall vertex $o$ within distance five of a corner of
  the wall;
  \item if $J$ consists of the steps of the subdivided paths that leave wall vertices of $S$ towards increasing
  coordinates and all parts active on $S$, then $\proj VJ$ is regular.
\end{enumerate}
\end{theorem}

We call $S$ a \emph{regular square} of $V$.

\begin{proof}[Outline of the proof]
The full proof is in \cref{sec:diskapp:square}; all constants depend only on $D$ and $p$, and $r$ is taken large.

\emph{The chart.} After reversing the signs of some coordinates, which changes neither $\mur(L)$ nor $\bin L$, the
steps are oriented towards increasing coordinates. Binary reduction loses at most $c=\lfloor\log_2D\rfloor$ dimensions on
the gradient coordinates (\cref{lem:prelim:minors}(iii)), so adjoining the missing gradients gives a space
$V'=\Att_H(T,P)\supseteq\bin L$ within distance $c$ of $\bin L$. We work with its chart, normalized to the identity on a
set $I$ of positions.

\emph{Moving one wall vertex.} Let $c_{\mathrm{sep}},k$ be the constants of \cref{lem:disk:sparse}(2) over $\F_2$ for clique size
$p$, distance $c$ and $\omega=2$, put $c_{\mathrm{far}}=2000(c_{\mathrm{sep}}+2)$, color wall vertices by their coordinates modulo $4c_{\mathrm{far}}$, and exempt
the wall vertices within distance $20$ of a corner. For nonexempt wall vertices of at most two colors at pairwise
distance at least $c_{\mathrm{far}}$, the wall contracts to a square grid of blocks of side between $60$ and $400$ such that at each
chosen wall vertex any one owned vertex can be moved by itself between two blocks, with all other assignments fixed
(\cref{lem:diskapp:square-move}). The measured blocks are at pairwise distance at least $c_{\mathrm{sep}}$, and those within distance
$r/500$ of the center have depth at least $c_{\mathrm{sep}}$.

\emph{Bounded witnesses.} Every pair of colors, possibly equal, is one batching of \cref{lem:disk:blocks}, whose
batches are the marks owned by groups of at most two wall vertices at distance less than $c_{\mathrm{far}}$, flexible when they meet the box of
radius $r/1000$ about the center. A witness of size $m$ is exposed by pins as a matrix of readings that is nonsingular
on both lists. Moving the chosen vertices makes the contracted readings nonsingular on both lists of measured blocks,
and \cref{lem:disk:sparse}(2) then gives $2(m-k)\le m$, so $m\le2k$.

\emph{Parts.} \Cref{lem:disk:blocks} with witness bound $2k$ discards at most $4k$ batches per batching and changes the
chart by a bounded rank; one more change of rank at most one, at an exempt vertex, restores evenness. The parts are the
connected components of the graph on positions that occur together in a row of the changed chart. A part active at a
nonexceptional wall vertex $u$ in the box lies in the flexible block of the batch of $u$ in every batching containing
$u$, so its nonexceptional active wall vertices lie within distance $c_{\mathrm{far}}$ of $u$. This is property~1.

\emph{The square.} For a square $S$ in the box disjoint from the exceptions and a wall vertex $o$ near a corner, the
\emph{forced change} erases all exceptional readings of the parts active on $S$ except at the vertex $o$; it keeps
properties~1 and~2. \Cref{lem:disk:patch}(2) shows that some such pair also has property~3 with a forced change of
bounded rank, because on the concentric half of its square (\cref{lem:disk:patch}(1)) its change agrees with the forced
change on the parts active there, and the other parts do not affect the projection on $J$. Among the
pairs with property~3, one minimizing the rank of the forced change plus $r$ divided by the side of $S$ is chosen.
\end{proof}

\subsection{Graph-minor inputs and plane topology}\label{sec:disk:gm}

The next step extracts a graph from the space and applies three theorems of graph-minor theory. We state them in the
form we use, with the wall conventions of Robertson and Seymour. For an even integer $h\ge2$, an \emph{$h$-wall} is a
subdivision of the graph on $\{0,\dots,2h+1\}\times\{0,\dots,h\}$ with all horizontal edges and the vertical edges
$(x,y)(x,y+1)$ with $x+y$ odd, with the vertices $(0,0)$ and $(2h+1,h)$ deleted. After the shift
$(x,y)\mapsto(x+1,y+1)$ this is the elementary wall $\wall_{h+1}$, so an $h$-wall is a subdivided wall of order
$h+1$. Its \emph{perimeter} is the cycle bounding the drawing, and its \emph{corners} are the ends of its first and
last rows. Different identifications of one subgraph with an $h$-wall can have different corners, and flatness depends
on them; so a wall comes with its identification, and in particular with its corners. A \emph{subwall} of height $h'\le h$ (with $h'$ even) is the corresponding subdivision of the subgraph of the elementary
wall induced on a translate, by even offsets, of the coordinate box of the elementary wall of height $h'$, with the two
corresponding vertices removed.
A \emph{wall in} a graph $\Gamma$ is a subgraph that is an $h$-wall for some $h$. For a wall $H$ in $\Gamma$ with
perimeter $C$, the \emph{compass} of $H$ is the subgraph of $\Gamma$ induced by $V(C)$ and the vertex set of the
component of $\Gamma\setminus V(C)$ that contains a vertex of $H$. A \emph{cross} is a pair of
vertex-disjoint paths in the compass joining the two pairs of opposite corners, and $H$ is \emph{flat} if its compass
has no cross. For a wall $H$ in $\Gamma$, an \emph{$H$-path} is a path with distinct ends in $V(H)$ and no edge or internal vertex in
$H$, and a subwall $H'$ of $H$ is \emph{dividing} in $\Gamma$ if no $H$-path has one end inside the perimeter of $H'$
and the other outside it, in the drawing of $H$.

A \emph{division} of a compass $K$ is a cover of $K$ by subgraphs (\emph{flaps}) with pairwise disjoint edge sets.
The \emph{nodes} of a flap $A$ are the corners in $A$ and the vertices of $A$ incident with edges of $K$ outside $A$.
Distinct flaps meet exactly in common nodes and have different node sets; each flap has at most three nodes, has an
edge or vertex not in any other flap, has as many vertex-disjoint paths of $K$ from its nodes to the corners as it has nodes,
and has paths inside it between any two of its nodes avoiding its other nodes. The division is \emph{rural} if the
bipartite incidence graph of flaps and nodes can be drawn, topologically, in a closed disk with the four corners on
the boundary in their perimeter order (in the sense made precise before \cref{lem:diskapp:plane-straighten}); this is
the definition of Robertson and Seymour \cite[Section~8]{GMXIII}. The graphs of \cite{GMXIII} and of \cite{RST} may
have loops and multiple edges, and Robertson and Seymour state \cite[(5.1)]{GMX} for hypergraphs. So the three
theorems below apply to multigraphs.

\begin{theorem}[Walls or bounded branch-width]\label{thm:disk:wall-or-bw}
For every even $h\ge2$ there is $w$ such that every graph $\Gamma$ with at least two edges either contains an
$h$-wall as a subgraph or has a tree with all vertices of degree one or three and leaves in bijection with $E(\Gamma)$
in which, for every tree edge, at most $w$ vertices of $\Gamma$ are incident with edges on both sides. In the second
case $\bw(\cut(\Gamma))\le w$. A graph with at most one edge has $\bw(\cut(\Gamma))=0\le w$.
\end{theorem}

\begin{proof}
Let $m=2h+2$ and choose $w$ divisible by three with $w/3-1>20^{2m^5}$. A graph of branch-width at least $w/3$ has tree-width at least
$w/3-1$, since branch-width is at most tree-width plus one \cite[(5.1)]{GMX}. By the theorem of Robertson, Seymour
and Thomas \cite[(1.6)]{RST} it therefore has an $m\times m$ grid minor, and hence a minor isomorphic to the elementary
wall of height $h$, which is a subgraph of that grid. This is the hypothesis of \cite[(7.1)]{GMXIII}, whose algorithm
(7.2) returns, for every graph $\Gamma$, either a branch-decomposition of width at most $w$ or a wall of height $h$
that is a subgraph of $\Gamma$. A branch-decomposition of width at most $w$ is a tree as stated, by the definition of
its width; the algorithm needs $\abs{E(\Gamma)}\ge2$, and a graph with at most one edge has $\bw(\cut(\Gamma))=0$ by
definition. Finally, for a set $X$ of edges, let $j$ be the number of vertices incident with edges of $X$ and of
$E(\Gamma)\setminus X$. The cut space of a set of edges has dimension equal to the number of vertices it touches minus
its number of components, so $\conn_{\cut(\Gamma)}(X)=j-c(X)-c(E(\Gamma)\setminus X)+c(E(\Gamma))$, where $c$
counts components of the subgraphs formed by the edge sets. This is at most $j$, since $c(X)+c(E(\Gamma)\setminus
X)\ge c(E(\Gamma))$.
\end{proof}

\begin{theorem}[Flat dividing subwalls; Robertson and Seymour]\label{thm:disk:flat}
For all integers $p,t\ge0$ and every even $h\ge2$ there is an even $h'\ge p^2+2$ with the following property. Let $H$
be a wall of height $h'$ in a graph $\Gamma$. Then $\Gamma$ has a $K_p$ minor, or there are a set $X\subseteq V(\Gamma)$ with
$\abs X<\binom p2$ and $t$ mutually vertex-disjoint subwalls of $H$ of height $h$, disjoint from $X$, each flat and
dividing in $(\Gamma\setminus X)\cup H$. For fixed $p$, $t$ and $h$, an algorithm finds one of the two outcomes in time
$O(n_Vn_E)$, where $n_V=\abs{V(\Gamma)}+1$ and $n_E=\abs{E(\Gamma)}+\abs{V(\Gamma)}+1$; the height $h'$ is only
shown to exist.
\end{theorem}

\begin{proof}
This is \cite[(9.6) and (9.7)]{GMXIII}, with the definitions given above, which are those of that paper.
\end{proof}

\begin{theorem}[Rural divisions; Robertson and Seymour]\label{thm:disk:rural}
The compass of a flat wall has a rural division, and one can be found in time $O(n_Vn_E)$, where $n_V$ is the
number of vertices of the compass plus one and $n_E$ the number of its vertices plus edges plus one.
\end{theorem}

\begin{proof}
The \emph{society} of a wall $H$ in $\Gamma$ is its compass together with the cyclic order of the four corners along the
perimeter, and a \emph{cross} in this society is a pair of vertex-disjoint paths of the compass whose ends are the four
corners in alternating order, that is, a cross as defined above. The algorithm \cite[(8.6)]{GMXIII} returns a cross or
a rural division of a society in time $O(n_Vn_E)$, and the definition of a (rural) division there is the one
above. For a flat wall there is no cross.
\end{proof}

\emph{Drawings.} All drawings in this section and the next are piecewise linear, as in \cite[Sections~4.1 and~4.2]{Diestel},
except that loops and parallel edges are allowed. The sphere is $\mathbb S^2=\R^2\cup\{\infty\}$, the one-point
compactification of the plane. A \emph{polygonal arc} is a union of segments $[v_0,v_1],\dots,[v_{k-1},v_k]$ of $\R^2$,
$k\ge1$, in which consecutive segments meet only in their common end and all other pairs are disjoint. A
\emph{polygonal closed curve} is defined in the same way with $k\ge3$ and $v_k=v_0$, the segments $[v_{k-1},v_k]$ and
$[v_0,v_1]$ also counting as consecutive. The points $v_j$ are the \emph{bends}. A graph is \emph{drawn}, or
\emph{embedded}, in the plane or the sphere if its vertices are distinct points of $\R^2$, every edge is a polygonal arc
between its ends (a polygonal closed curve through its vertex, for a loop), and two edges meet only in common ends,
with no edge passing through another vertex. Its \emph{faces} are the components of its complement in $\mathbb S^2$. The
\emph{sides} of a simple closed curve are the components of its complement in $\mathbb S^2$. A \emph{polygonal closed disk}
$\mathbb D$ is the closure of a side of a polygonal closed curve; the curve is its \emph{boundary} $\partial\mathbb D$ and the
side is its \emph{interior} $\operatorname{int}\mathbb D$ (by \cref{lem:disk:jordan}, these are its topological boundary
and interior). A curve or cycle \emph{separates} two sets if they lie in different sides of it. A \emph{closed annulus}
is a set $\mathbb S^2\setminus(\operatorname{int}\mathbb D_1\cup\operatorname{int}\mathbb D_2)$ for disjoint polygonal closed disks
$\mathbb D_1,\mathbb D_2$; its \emph{boundary circles} are $\partial\mathbb D_1$ and $\partial\mathbb D_2$, and
$\mathbb S^2\setminus(\mathbb D_1\cup\mathbb D_2)$ is the \emph{open annulus}. Every arc, curve, disk and annulus constructed below is
polygonal. The elementary properties of polygonal sets that we use are proved in \cref{sec:diskapp:plane}, together with the next two lemmas.

\begin{lemma}[Jordan curves and crosscuts]\label{lem:disk:jordan}
\leavevmode
\begin{enumerate}
  \item Every simple closed curve $C$ in $\mathbb S^2$ has exactly two sides, and each side has boundary $C$. The closure of
  each side admits a homeomorphism onto the closed unit disk extending any given homeomorphism of $C$ onto the unit
  circle.
  \item Let $\mathbb D$ be a polygonal closed disk, and let $A$ be a polygonal arc with distinct ends $x,y$ on
  $\partial\mathbb D$ and all other points in $\operatorname{int}\mathbb D$. Let $B_1,B_2$ be the two arcs of $\partial\mathbb D$
  between $x$ and $y$. Then $\operatorname{int}\mathbb D\setminus A$ has exactly two components, a side of $A\cup B_1$
  and a side of $A\cup B_2$. Their closures $\mathbb D_1$ and $\mathbb D_2$ are polygonal closed disks with boundaries
  $A\cup B_1$ and $A\cup B_2$; they cover $\mathbb D$ and meet exactly in $A$.
\end{enumerate}
\end{lemma}

\begin{proof}[Proof idea]
Part~1 is the Jordan--Schoenflies theorem in the plane \cite[Theorem~3.1]{Thomassen}; an inversion of the sphere moves
the side that contains $\infty$ to a bounded side. Part~2 is a form of the $\theta$-curve lemma for polygonal arcs
(compare \cite[Lemma~4.1.2]{Diestel}); we include a proof to keep the paper self-contained. The two components are the
sides of the curves $A\cup B_1$ and $A\cup B_2$ away from the outside of $\mathbb D$. A point of $\operatorname{int}\mathbb D$
in neither of them would be joined to the outside of $\mathbb D$ by a polygonal path whose numbers of crossings with $A$,
$B_1$ and $B_2$ have incompatible parities. The proofs are in \cref{sec:diskapp:plane}.
\end{proof}

\begin{lemma}[Annuli]\label{lem:disk:annulus}
Let $\mathbb D_1,\mathbb D_2$ be disjoint polygonal closed disks in $\mathbb S^2$. Then the closed annulus
$\mathbb S^2\setminus(\operatorname{int}\mathbb D_1\cup\operatorname{int}\mathbb D_2)$ is homeomorphic to $S^1\times[0,1]$ by a map
sending $\partial\mathbb D_1$ onto $S^1\times\{0\}$ and $\partial\mathbb D_2$ onto $S^1\times\{1\}$.
\end{lemma}

\begin{proof}[Proof idea]
Two parallel segments from the interior of $\mathbb D_1$ to the interior of $\mathbb D_2$ contain disjoint segments $A_1,A_2$
across the annulus. Cutting along $A_1$, an arc of $\partial\mathbb D_2$ and $A_2$, and then along the other arc of
$\partial\mathbb D_2$ (\cref{lem:disk:jordan}(2) twice), splits the annulus into two polygonal closed disks that meet
exactly in $A_1\cup A_2$. Homeomorphisms of these disks onto the two halves of $S^1\times[0,1]$ that agree on
$A_1\cup A_2$ exist by \cref{lem:disk:jordan}(1), and they glue to the required map. The proof is in
\cref{sec:diskapp:plane}.
\end{proof}

\subsection{A flat wall with an apex}\label{sec:disk:apex}

We now apply the graph-minor inputs to a graph extracted from a space with a regular square. The extraction uses a
device compression (\cref{def:dist:amalgam}): pieces of the space of connectivity at most two are replaced by at most
three elements each, and the compressed space is the cut space of a graph whose edges are these elements.

\begin{definition}[Rural compass with an apex]\label{def:disk:compass}
Let $h\ge2$ be even, let $H$ be an $h$-wall in a graph, and let $K$ be the compass of $H$ in that graph, with a rural
division. Add a new vertex $o$ (the \emph{apex}) and a finite set of new edges, each joining $o$ to a vertex of $K$ (the
\emph{apex edges}; parallel edges are allowed), and let $\Gamma$ be the resulting graph. Let $F$ be a finite set
disjoint from $E(\Gamma)$ (the \emph{extra elements}). A \emph{rural compass with an apex} on $H$ is a binary space on
$E(\Gamma)\sqcup F$ of the form
\[
  \set*{(\nabla a,\ \mathfrak M a+z): a\in\F_2^{V(\Gamma)},\ z\in V_F},
\]
where $\mathfrak M\colon\F_2^{V(\Gamma)}\to\F_2^F$ is a linear map that depends only on the potentials of the perimeter
vertices of $H$ and of $o$ and vanishes on constant potentials, and $V_F\le\F_2^F$ is a subspace.
\end{definition}

\begin{theorem}[Finding a rural compass with an apex]\label{thm:disk:apex}
Let $p\ge5$ and $b,\alpha\ge1$ be integers, and let $(V_i)$ be a sequence of binary spaces such that neither $V_i$ nor
$V_i^\perp$ has an $M(K_p)$-minor. For every $i$ let $\dist(V_i,\Att_{H_i}(T_i,P_i))\le b$, where $H_i$ is a
subdivided wall of order $r_i$, from which at most $\alpha$ edges of the elementary wall (whole subdivided paths) may be omitted (keeping their ends) so that $H_i$ stays connected, $r_i\to\infty$,
and $T_i$ carries a part decomposition. Suppose that there are a square $S_i$ of the wall, of side tending to infinity,
all of whose wall vertices lie within distance $r_i/100$ of the center, containing no end of an omitted edge, and a wall vertex $v_i$ within
distance $\alpha$ of a corner, such that:
\begin{enumerate}
  \item every part active on $S_i$ has its active wall vertices within diameter $\alpha$ after ignoring the vertex
  $v_i$ itself (not the internal vertices it owns);
  \item the projection of $\Att_{H_i}(T_i,P_i)$ onto the steps of the subdivided paths that leave wall vertices of $S_i$
  towards increasing coordinates and all parts active on $S_i$ is regular.
\end{enumerate}
Then there are a subsequence and a fixed polarity, $\tilde V_i=V_i$ for all $i$ or $\tilde V_i=V_i^\perp$ for all $i$, such that for
every $i$ of the subsequence there are a space $V'_i$ with $\dist(\tilde V_i,V'_i)$ bounded, a device compression
$V'_i\to \bar V_{1,i}$, possibly with no devices, and a space $V''_i$ with $\dist(\bar V_{1,i},V''_i)$ bounded that is a
rural compass with an apex on an $h_i$-wall, where $h_i$ is even and $h_i\to\infty$. Moreover, the branch-widths of
the projections of $V'_i$ onto the complements of the devices tend to infinity uniformly over the devices.
\end{theorem}

Here ``bounded'' means bounded independently of $i$.

\begin{proof}[Proof idea]
The full proof is in \cref{sec:diskapp:apex}. We ground the vertex $v_i$ by evenness and split the parts into connected
summands. A \emph{charge} is a reading $Pz$ with the coordinate of $v_i$ removed, and it has odd weight exactly when the
coordinate of $v_i$ in $Pz$ is one. On a subsequence, either the squares free of parts with odd charges grow, or every square of a fixed side meets
such a part. On a growing subwall well inside the square, the projection $\check V$ onto its steps and the parts active on
its concentric half is regular. After an edit of distance one the space is $\set{(x,\Upsilon x+\eta):x\in\check V,\ \eta\in V_{\mathrm{ext}}}$,
where $\Upsilon$ reads only steps near the boundary of the subwall.

Two local properties hold in $\check V$ and in $\check V^\perp$. Elements lying inside and outside a wide square annulus have independent
projections (cut a vector of $\check V$ along the middle of the annulus, where its potential is constant; an odd charge there
forces the constant to vanish). The elements touching the middle of a wide region lie in one component of every
projection that contains the elements meeting the region (bricks or vertex stars link the steps, and the charges link
the parts). A brick count turns the cuts of connectivity at most ten of $\check V$ into a small-side designation, and
\cref{thm:dist:graphic} gives a polarity $\check V'$ and small groups of connectivity at most two. Their connected pieces
have bounded diameter by the two properties, and compressing every piece gives the cut space of a graph~$\Gamma_0$.

The supports in $\Gamma_0$ of separated regions have no cut vertex and share at most one vertex, and the support of a
growing disk has diverging branch-width, hence contains a growing wall. \Cref{thm:disk:flat} gives four flat dividing
subwalls after deleting a bounded vertex set. One band around the disk meets that set at most once and separates the
disk from the boundary, and one subwall has its compass inside the band. Compressing only the pieces inside the band,
identifying the deleted set to an apex and absorbing the outside potentials gives the rural compass with an apex. A
wall reserved outside the band gives the width condition.
\end{proof}

\subsection{A deep disk or an apex grid}\label{sec:disk:deep}

The last step of this section takes a rural compass with an apex to one of two configurations that \cref{sec:amalgam}
can test. Both consist of an \emph{inside} and an \emph{outside} part of a graph with free binary potentials, every
edge reading the difference of its end potentials. To these are added extra readings that are linear in some boundary
potentials and invariant under adding a common constant, plus an arbitrary subspace on the extra elements. Graphs may
have loops and parallel edges.

\begin{definition}[Deep disks and apex grids with levels]\label{def:disk:settings}
Let $n\ge1$.
\begin{enumerate}
  \item A \emph{deep disk of depth $n$} is a connected graph drawn without crossings in a closed disk $\mathbb D$ whose
  boundary $\partial\mathbb D$ is a cycle of the graph, the \emph{rim}; the drawing is polygonal in the sense of
  \cref{sec:disk:gm}, and $\mathbb D$ is a polygonal closed disk in $\mathbb S^2$. Extra readings use rim potentials. For a cycle $C$ of the graph that is disjoint from
  the rim, let $\mathbb D(C)$ be the closure of the component of the complement of $C$ that misses $\partial\mathbb D$; it is a closed disk
  bounded by $C$ and contained in the interior of $\mathbb D$ (\cref{lem:disk:jordan}). There are an \emph{input cycle}
  $C_0$ and $n$ further cycles $C_1,\dots,C_n$, all of length at least two, pairwise vertex-disjoint and disjoint from
  the rim, that are \emph{strictly nested}, which means that $\mathbb D(C_{k-1})$ lies in the interior of $\mathbb D(C_k)$ for
  $1\le k\le n$.
  The \emph{inside} consists of the edges drawn in $\mathbb D(C_0)$.
  \item An \emph{apex grid with $3n$ levels} consists of an inside graph and an outside graph with disjoint edge sets
  that share exactly a nonempty set $B$ of ordinary vertices and an apex $o$; edges at $o$ are \emph{apex edges}, the
  others \emph{ordinary}. The ordinary outside vertices have \emph{levels} $0,1,\dots,3n$, with $B$ exactly the level
  $3n$; every level $\ell$ with $1\le\ell\le3n-1$ is nonempty and induces a connected subgraph of the outside graph;
  and every ordinary outside edge changes the level by at most one. Extra readings use level zero and $o$. Some
  deletions and contractions of inside edges that keep the shared vertices distinct give a graph in which the inside
  has an $n\times n$ grid disjoint from $B\cup\set o$ with an apex edge at every vertex of its top row, and in which
  there are $n$ vertex-disjoint ordinary paths, each from a vertex of level $2n$ to one of these top vertices, that
  meet the grid only at their last vertices; their edges are inside edges of this graph or outside edges joining
  vertices of levels $2n,\dots,3n$.
\end{enumerate}
In both cases all other elements, including the extra elements, are \emph{outside}. \Cref{fig:disk:settings} shows both
settings.
\end{definition}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[scale=0.9,every node/.style={font=\footnotesize}]
  \filldraw[fill=gray!25,draw=black,very thick,dashed] (0,0) circle (0.7);
  \draw[very thick] (0,0) circle (2.0);
  \foreach \r in {1.65,1.35,1.05} {\draw (0,0) circle (\r);}
  \node at (0,0) {inside};
  \node at (0,-2.35) {rim};
  \node[right] at (2.05,1.55) {nested cycles};
  \draw[->] (2.1,1.3) -- (1.2,0.75);
  \node[right] at (2.05,-1.2) {input cycle};
  \draw[->] (2.1,-1.05) -- (0.62,-0.33);
  \begin{scope}[xshift=7.0cm,yshift=-2.4cm]
    \fill[gray!25] (-0.35,-0.35) rectangle (2.15,2.1);
    \node at (0.9,-0.65) {inside};
    \foreach \x in {0,0.6,1.2,1.8} {\draw (\x,0) -- (\x,1.8);}
    \foreach \y in {0,0.6,1.2,1.8} {\draw (0,\y) -- (1.8,\y);}
    \foreach \x in {0,0.6,1.2,1.8} {\foreach \y in {0,0.6,1.2} {\fill (\x,\y) circle (1.2pt);}}
    \foreach \y/\l in {2.45/{$3n$ ($B$)},2.85/{$3n-1$},3.9/{$2n$},4.9/{$1$},5.3/{$0$}}
      {\draw (-0.8,\y) -- (2.6,\y); \node[left] at (-0.8,\y) {\l};}
    \node[left] at (-0.8,3.42) {$\vdots$};
    \node[left] at (-0.8,4.45) {$\vdots$};
    \node[right] at (2.6,3.9) {levels};
    \node[circle,fill=black,inner sep=1.3pt,label=above:{$o$}] (o) at (0.9,6.4) {};
    \foreach \x in {0,0.6,1.2,1.8} {\draw[densely dotted] (o) -- (\x,1.8);}
    \foreach \x in {0,0.6,1.2,1.8} {\draw[line width=1.4pt] (\x,3.9) -- (\x,1.8);
      \fill (\x,1.8) circle (1.8pt); \fill (\x,3.9) circle (1.5pt);}
  \end{scope}
\end{tikzpicture}
\caption{The two settings of \cref{def:disk:settings}. Left: a deep disk of depth three, with the rim (thick), three
nested cycles, and the input cycle (dashed), which bounds the inside (shaded). Right: an apex grid with $n=4$. The
horizontal lines are outside levels, from level $0$ at the top to level $3n$, which is the shared set $B$; only some
levels are drawn. Below $B$ lies the inside (shaded) with a $4\times4$ grid. Apex edges (dotted) join the apex $o$ to the
four top vertices of the grid. Four disjoint paths (thick) run from level $2n$ through the levels $2n,\dots,3n$ to these
top vertices, meeting the grid only there.}\label{fig:disk:settings}
\end{figure}

\statementspace[8]
\begin{theorem}[Deep disk or apex grid]\label{thm:disk:deep}
Let $(V_i)$ be a sequence of rural compasses with an apex on walls of heights tending to infinity. On a subsequence
there are device compressions $V_i\to\bar V_i$, possibly with no devices, such that the branch-widths of the projections
of $V_i$ onto the complements of the devices tend to infinity uniformly over the devices, and $\bar V_i$ is the space of
a deep disk of depth $n_i$ or of an apex grid with $3n_i$ levels, where $n_i\to\infty$ and the projections of $\bar V_i$
onto the inside and onto the outside have branch-widths tending to infinity.
\end{theorem}

\begin{proof}[Outline of the proof]
The full proof is in \cref{sec:diskapp:deep}. Replacing every flap of the rural division by a clique on its nodes gives
the node graph, which has a polygonal drawing obtained from a drawing of the incidence graph of flaps and nodes, made polygonal by
\cref{lem:diskapp:plane-straighten} (\cref{lem:diskapp:deep-draw}). Every room of the wall, a block of $20$ rows and $40$ columns, contains a node, since a
room inside a single flap would leave that flap through four nodes towards the four corners. The rooms therefore give a
model of a large grid in the node graph. Tracing the boundaries of squares of this model gives cycles whose disks
are strictly nested for nested squares and disjoint for disjoint ones (\cref{lem:diskapp:deep-squares}). One of two
disjoint squares has a disk that avoids the perimeter, and we work inside it; the other carries a grid of the compass
that keeps the projections onto all relevant complements wide (\cref{lem:diskapp:deep-width}).

Call a node near the apex if a flap containing it contains an end of an apex edge. If arbitrarily large squares
have disks free of such nodes, we compress the flaps with a node in a slightly smaller concentric disk, so that all their
nodes lie in the free disk. Each has at most three nodes; the differences of their potentials against one of them, padded
by free coordinates when there are fewer than three nodes, are the two inputs, and the compressed elements are the edges
of the clique on its nodes. The node graph inside a slightly smaller cycle is then a deep
disk, with nested square cycles. Otherwise every square of a fixed side contains such a node. An $n\times n$ array of
such squares inside a working cycle gives the inside grid, its apex edges and the shared set $B$. Further fences
around it, $3n-1$ of them, are the intermediate levels, separated by \cref{lem:diskapp:deep-sep}; and paths leaving the top squares
upwards give the $n$ disjoint paths from level $2n$. No devices are used in this case.
\end{proof}

\section{Graphic amalgams across a disk and the proof of Theorem~A}\label{sec:amalgam}

This section proves that a deep disk or an apex grid with levels of bounded layer number is, in one polarity, close to a
graphic amalgam across its inside and outside (\cref{thm:amalgam:disk}), and then assembles the proof of
\cref{thm:near-regular}.

We use the graphic amalgams of \cref{def:dist:amalgam}(1), with the even-weight spaces $\ev(\Theta)$ of
\cref{sec:dist:reduction}, and the relations of \cref{sec:dist:readout}, with their physical elements and outputs,
elementary vectors, pair generation, evenness and the quantity $t(S)$. A relation \emph{admits error $b$} if it lies
within distance $b$ of an even pair-generating relation on the same elements.

For a binary matrix $A$ we write $\spd(A)$ for the least rank of $A-A'$ over matrices $A'$ with at most two nonzero
entries in each row, and $\lmd(A)$ for the least rank of $A-A'$ over matrices $A'$ with \emph{laminar} row supports
(any two nested or disjoint). If the columns of $A$ are cyclically ordered, $\cycd A$ is the matrix whose columns are the
differences of consecutive columns of $A$. The \emph{path-width} $\pw(V)$ of a binary space is the least $w$ for which
some linear order of its elements has $\conn_V(X)\le w$ for every prefix $X$.

\subsection{Bordered representations of bounded path-width}\label{sec:amalgam:bordered}

The following theorem turns a minimality property of a basis into a bound on path-width. It is used
in \cref{thm:amalgam:disk} to show that the graph between two separated parts of a deep disk or an apex grid
can be crossed by only boundedly many disjoint paths.

\begin{theorem}[Bordered representations]\label{thm:amalgam:bordered}
For every $h\ge1$ there is $w(h)$ as follows. Let $A$ be an $m\times n$ binary matrix with an \emph{input border}
$Y_{\mathrm{in}}$ ($m\times s$) and an \emph{output border} $Y_{\mathrm{out}}$ ($r\times n$), where $r,s\le h$. Suppose
that for every nonempty nonsingular square submatrix $A[I,J]$, with inverse and products over $\F_2$,
\begin{equation}\label{eq:amalgam:border}
  Y_{\mathrm{out}}[\,\cdot\,,J]\;A[I,J]^{-1}\;Y_{\mathrm{in}}[I,\,\cdot\,]\ne0 .
\end{equation}
Then $\pw(\row[\Id_m\mid A])\le w(h)$.
\end{theorem}

\Cref{eq:amalgam:border} says that no exchange of the rows $I$ against the columns $J$ in the basis chart
$[\Id_m\mid A]$ preserves the response of the outputs to the inputs. The theorem has a consequence for matroid minors.

\begin{corollary}[Unique minor partitions]\label{thm:amalgam:unique}
Let $h\ge1$ and let $w(h)$ be as in \cref{thm:amalgam:bordered}. Let $M$ be a binary matroid, $S\subseteq E(M)$ with
$\abs S\le h$, and $M'$ a matroid on $S$. If exactly one ordered partition $(C,D)$ of $E(M)\setminus S$ satisfies
$M/C\setminus D=M'$, then some linear order of $E(M)$ has $r_M(X)+r_M(E(M)\setminus X)-r_M(E(M))\le w(h)+2h$ for
every prefix $X$.
\end{corollary}

Both proofs are in \cref{sec:diskapp:unique} and the subsections after it. If charts with the bordered condition
\eqref{eq:amalgam:border} had unbounded path-width, they would contain arbitrarily long \emph{admissible paths}:
repeated patterns in which the rows are the sites of a path and the columns its ties. A compactness argument pairs
the readings of such paths. A well-quasi-order argument turns such a pairing into a system of exchanges with zero
response, which \eqref{eq:amalgam:border} forbids. For the corollary, a basis chart of $M$ adapted to the unique
partition turns the hypothesis into the bordered condition.

\subsection{Sparse-or-laminar charts}\label{sec:amalgam:tables}

A cyclically ordered boundary of a planar region reads the outside through a \emph{chart}, a matrix whose columns are
boundary gaps. Graphic amalgams correspond to two kinds of charts: those whose differences are sparse (two ones per
row) and those with laminar row supports. This subsection gives three tools for charts: a criterion for laminar
supports up to a bounded change, a way to make the alternative between the two kinds uniform over all bases, and a
reduction from bounded samples of columns to the whole chart. They are used in \cref{sec:amalgam:tests,sec:amalgam:disk}.

A \emph{forbidden sequence of length $h$} in a binary matrix consists of $h$ ordered copies, each with an ordered pair
of distinct rows (its \emph{roles}) and an ordered triple of distinct columns (its \emph{slots}), with disjoint columns
and pairwise distinct rows across copies, such that the $2\times3$ block on the rows of copy $i$ and the columns of
copy $j$, in these orders, depends only on whether $i=j$, $i<j$ or $i>j$, and the difference of the diagonal block and
the block above the diagonal has the three columns $10$, $01$, and $11$ in some order.

\begin{lemma}[Forbidden sequences and laminar supports]\label{lem:amalgam:laminar}
For every function $h\colon\N_0\to\Z_{\ge2}$ there is $c_h\ge1$ such that every binary matrix $A$ (with at least one
column) has $\lmd(A)\le c_h$ whenever, for each $\rho\le c_h$, no matrix within rank $\rho$ of $A$ has a forbidden
sequence of length $h(\rho)$.
\end{lemma}

The proof is in \cref{sec:diskapp:laminar}. Rows of a matrix can be complemented to laminar supports exactly when no
two rows show all four bit pairs on the columns. A refinement of the columns by offending pairs either ends after
boundedly many steps or produces a forbidden sequence, and the resulting cells are then merged a bounded number of
times, each merge costing a bounded change.

A chart read off a full-row-rank system depends on the choice of basis. The next lemma shows that the alternative
between a small distance $\spd(\cycd A^I)$ and a small value $\lmd(A^I)$ can be made uniform over all bases. For a
full-row-rank binary matrix $\mathcal R$, a matrix $Y$ on the same rows and a column basis $I$ of $\mathcal R$, put
$A^I=\mathcal R_I^{-1}Y$, with rows indexed by $I$.

\begin{lemma}[Uniform alternative over bases]\label{lem:amalgam:swap}
For every integer $k\ge0$ there is $\phi(k)$ as follows.
\begin{enumerate}
  \item Let $I_0$ be a basis and $I$ a basis with $\spd(A^I)>k$ such that no basis $I'\ne I$ with
  $I_0\cap I\subseteq I'\subseteq I_0\cup I$ has $\spd(A^{I'})>k$. Then
  $\rank A^I[I\setminus I_0,\,\cdot\,]\le\phi(k)$. Moreover, if some basis has $\spd(A^I)>k$, then for every
  basis $I_0$ there is a basis $I$ with $\spd(A^I)>k$ such that $A^I$ is within rank $\phi(k)$ of
  $A^{I_0}$ once the rows at $I\cap I_0$ are matched and the rows at $I\setminus I_0$ are paired with those
  at $I_0\setminus I$ by any bijection.
  \item If the columns of $Y$ are cyclically ordered and at every basis $\spd(\cycd A^I)\le k$ or $\lmd(A^I)\le
  k$, then either $\spd(\cycd A^I)\le k$ at every basis or $\lmd(A^I)\le k+\phi(k)+1$ at every basis.
\end{enumerate}
\end{lemma}

\begin{proof}[Proof idea]
For part~1, $A^I$ and $A^{I_0}$ differ by the exchange of $I\setminus I_0$ against $I_0\setminus I$, and minimality
means that undoing any part of this exchange destroys $\spd>k$. A large rank of the exchanged rows would yield a
bounded set of rows whose exchange can be undone while keeping a witness for $\spd>k$. For part~2, apply part~1 to
$\cycd Y$. For every basis $I_0$ the interpolation clause gives a basis $I$ with $\spd(\cycd A^I)>k$ whose
differenced chart is within rank $\phi(k)$ of that of $I_0$. So the charts themselves are within rank $\phi(k)+1$,
since $\cycd$ kills only the constant vectors, and the alternative at $I$ then bounds $\lmd$ at $I_0$. The proof is in
\cref{sec:diskapp:swap}.
\end{proof}

The next lemma reduces the alternative to bounded samples of gaps. For a set $J$ of columns of a
cyclically ordered matrix $P$, write $P_J$ for the restriction in the inherited cyclic order.

\begin{lemma}[From samples to the whole chart]\label{lem:amalgam:sample}
For every integer $c\ge0$ there are $m_0$ and $c'$ such that for every $m\ge m_0$ and every binary matrix $P$ with at
least $m$ cyclically ordered columns:
\begin{enumerate}
  \item if $\spd(\cycd P_J)\le c$ for every $m$-element $J$, then $\spd(\cycd P)\le c'$;
  \item if for every $m$-element $J$ either $\spd(\cycd P_J)\le c$ or $\lmd(P_J)\le c$, then $\spd(\cycd P)\le c'$ or
  $\lmd(P)\le c'$.
\end{enumerate}
\end{lemma}

\begin{proof}[Proof idea]
If $\spd(\cycd P)>c$, then $\spd$ already exceeds $c$ on boundedly many columns of $\cycd P$
(\cref{lem:diskapp:witness}), and every sample containing the ends of these columns keeps them as columns of its
differences. If $\lmd(P)$ is large, \cref{lem:amalgam:laminar} gives a forbidden
sequence after a bounded change, and three of its copies with equal data on the change give a forbidden sequence of
length three, whose row supports are never laminar (\cref{lem:diskapp:three}); its columns again witness the cost. The
proof is in \cref{sec:diskapp:sample}.
\end{proof}

\subsection{Boundary tests}\label{sec:amalgam:tests}

We now attach charts to grids and annuli. The first lemma is planar duality for a grid with readings of its perimeter.
Let $\grid_n$ have perimeter cycle $C$ with edges $E(C)$ in clockwise order, and for a set $\pi\subseteq E(C)$ let
$\partial_C\pi$ be the set of vertices of $C$ incident with an odd number of edges of $\pi$.

\begin{lemma}[Dual grid]\label{lem:amalgam:dualgrid}
Let $n\ge2$, let $(\pi_f)_{f\in F}$ be subsets of $E(C)$, and let $V\le\F_2^{E(\grid_n)\sqcup F}$ be the row space
of the incidence matrix of $\grid_n$ extended by the columns $\chi_{\partial_C\pi_f}$. Let $H_0$ be the dual grid on the
bounded faces, with the interior edges, and let $\mathrm{Bd}$ be the face-edge incidence matrix on the faces and $E(C)$.
If $\Pi$ is the matrix with rows $\chi_{\pi_f}$, then, on the elements ordered as interior edges, perimeter edges and $F$,
\[
  V^\perp=\row\begin{pmatrix}\mathrm{Inc}(H_0)&\mathrm{Bd}&0\\0&\Pi&\Id_{F}\end{pmatrix}.
\]
\end{lemma}

\begin{proof}
Draw $\grid_n$ with unit segments; its bounded faces are the $(n-1)^2$ open unit squares, every interior edge lies on
exactly two of them, and every perimeter edge on one. Both spaces have dimension $(n-1)^2+\abs{F}$, since
$\dim V=n^2-1$: the incidence matrix of the connected graph $\grid_n$ has rank $n^2-1$, and the rows of the extended
matrix sum to zero because every set $\partial_C\pi_f$ is even. The rows of the right-hand side are orthogonal to $V$:
the row of a face is the indicator of the four edges of its boundary, a cycle, which meets every star in an even number
of edges, and the row $(0,\chi_{\pi_f},e_f)$ has inner product $\abs{\pi_f\cap E(v)}+[v\in\partial_C\pi_f]\equiv0$
with the row of a vertex $v$, where $E(v)$ is the set of edges at $v$. The rows are independent. By the identity block, a dependency involves only face rows,
and for a nonempty set of unit squares the top edge of a highest square of the set lies on no other square of the set,
so the sum of their rows is not zero.
\end{proof}

For a relation $S$, the quantity $t(S)$ of \cref{sec:dist:readout} is the largest dimension of a section of $S$ (by
arbitrary zero pins) that has three disjoint coordinate bases among its outputs. For a relation of the form
$S=\{(x,Px):x\in\mathcal J\}$, the graph of a linear map on a subspace $\mathcal J$ of the physical elements, let
$\spd^*(S)$ be the largest value of $\spd$ over the charts of unit preimages of all coordinate bases of $\mathcal J$.

\begin{theorem}[Boundary tests]\label{thm:amalgam:tests}
\leavevmode
\begin{enumerate}
  \item \emph{(Three bases.)} Graphs of maps with even outputs satisfy $t(S)\le3\spd^*(S)$ and $\spd^*(S)\le4t(S)$.
  Every even relation with $t(S)\le t_0$ is within $b_0(t_0)$ of an even pair-generating relation, and every even
  graph of a map with $\spd^*(S)\le a$ is within $b_1(a)$ of an even graph of a map sending every elementary vector of
  its domain to weight at most two.
  \item \emph{(Perimeter readings.)} For every $k$ there is $c_2(k)$ such that for $n\ge2$, if the space of gradients of $\grid_n$
  together with readings $Pu$ of the clockwise perimeter differences $u$, for an arbitrary binary matrix $P$, has
  layer number at most $k$, then $\spd(\cycd P)\le c_2(k)$ or $\lmd(P)\le c_2(k)$.
  \item \emph{(Apex readings.)} For every $k$ there is $c_3(k)$ such that for $n\ge2$, if the space of gradients of $\grid_n$ with an
  added apex joined to every top vertex, together with readings $Mx$ of the apex differences $x$ for an arbitrary
  binary matrix $M$, has layer number at most $k$, then $\spd(M)\le c_3(k)$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof idea]
Part~1 is \cref{lem:disk:witness} with $q=3$ applied to the charts, together with the repair of relations in
\cref{thm:dist:readout} (three disjoint output bases versus distance to row weight two). For parts~2 and~3 we work in the
orthogonal complement, which \cref{lem:amalgam:dualgrid} represents by the dual grid with one attachment column per
perimeter edge. A chart far from sparse yields, after a bounded change, many rows with three isolated changes along
the perimeter, and in part~2 a forbidden sequence yields many pairs of rows reading the three nonzero patterns on
three perimeter edges. Concentrating these readings on one side and joining them through the inner grid by nested
paths gives disjoint three-rung ladders (part~2) or four-cycles (part~3, where the spokes supply the second pattern),
each of which contracts to $F_7$. The readings are arranged to vanish above a block diagonal, so these configurations
are successive nonregular layers, and their number is at most the layer number plus twice the rank of the change. The
details are in \cref{sec:diskapp:tests}.
\end{proof}

The next lemma finds a grid inside an annulus that is crossed by many paths.

\begin{lemma}[Cylindrical grids]\label{lem:amalgam:cylinder}
Let $d\ge3$ and $t\ge1$. Let $\Gamma$ be a finite multigraph embedded in a closed annulus on the sphere, with $d$
vertex-disjoint paths from distinct vertices $o_1,\dots,o_d$ on the outer boundary circle, listed in their circular
order, to vertices on the inner boundary circle, and with at least $(d+2)t$ vertex-disjoint nested cycles in the open
annulus, each separating the two boundary circles. Then $\Gamma$ has a minor $C_d\,\square\,P_t$ ($t$ rings of length $d$,
consecutive rings joined by a matching) in which $o_1,\dots,o_d$ lie in distinct branch sets of the first ring, in this
cyclic order. In particular, let $p\ge3$, $d\ge4p$ and $t=p+1$, let $a$ range over the binary potentials on the vertices
of $\Gamma$, and let $u(a)$ list the differences $a(o_i)+a(o_{i+1})$ at the $d$ gaps. Then for every binary matrix $\mathcal R$ of
full row rank, every binary matrix $\mathcal H$ with as many rows and $d$ columns, every column basis $I$ of $\mathcal R$,
and every set $J$ of $4p$ gaps, the space $\{(\nabla a,w):\mathcal Rw=\mathcal Hu(a)\}$ has as a minor, by zero pins and
projections, the space $\{(\nabla a',(\mathcal R_I^{-1}\mathcal H)_{:,J}\,u_C(a'))\}$ on the edges of the square grid with
$p+1$ vertices per side and the elements $I$, where $a'$ ranges over the potentials on the grid and $u_C(a')$ lists the differences of $a'$ along the $4p$
perimeter edges, indexed by $J$ in its cyclic order.
\end{lemma}

\begin{proof}[Proof idea]
Choose the $d$ paths by a minimum-cost flow in which traversing an edge off the listed cycles costs one. Its potentials are monotone
along every path, and a path that returned from a ring to an earlier ring would make $d+1$ intermediate cycles
straddle one potential level, which is impossible. So every path visits the rings, the listed cycles with indices
$d+2,2(d+2),\dots$ counted from the outside, in order.
Between consecutive paths, polygonal fans in the two caps cut the annulus into disks, and each ring contributes a
subpath between consecutive paths inside such a disk; contracting gives $C_d\,\square\,P_t$. For the binary statement,
pinning $w$ off the basis $I$ reads $w_I=\mathcal R_I^{-1}\mathcal Hu(a)$, contracting the ring edges at the gaps outside $J$
leaves $C_{4p}\,\square\,P_t$, and peeling square shells from the outside turns the rings into the square grid with the
first ring as its perimeter. The proof is in \cref{sec:diskapp:cylinder}.
\end{proof}

The charts of the last two results describe how an exterior reads a cyclic boundary. We now relate them to relations.
Take a nonempty cyclic list of distinct vertices with potentials $a$ and successive differences $u(a)$, and a linear
system $\mathcal Rw=\mathcal Hu(a)$ with $\mathcal R$ of full row rank on vectors $w$ on the physical elements. Its
\emph{gap relation} $S_g=\{(w,u(a))\}$ has the differences as outputs, and its \emph{vertex relation}
$S_v=\{(y,v):y^\top w=v^\top a\text{ for all solutions}\}$ has the vertex coefficients as outputs. For each column basis
$I$ of $\mathcal R$ put $P^I=\mathcal R_I^{-1}\mathcal H$.

\begin{proposition}[Transport of tests]\label{prop:amalgam:transport}
\leavevmode
\begin{enumerate}
  \item For every integer $c\ge0$ there is $b_2(c)$ such that if at every basis $I$ either $\spd(\cycd P^I)\le c$ or
  $\lmd(P^I)\le c$, then $S_v$ or $S_g$ admits error $b_2(c)$. Conversely, for every integer $b\ge0$ there is
  $c_{\mathrm{conv}}(b)$ such that, for a system $w=Pu(a)$, if $S_v$ admits error $b$ then
  $\spd(\cycd P)\le c_{\mathrm{conv}}(b)$, and if $S_g$ admits error $b$ then $\lmd(P)\le c_{\mathrm{conv}}(b)$.
  \item Let $\Gamma$ be a finite multigraph embedded in a closed annulus that meets the outer boundary circle exactly in
  the listed vertices, in their circular order, and the inner boundary circle in a nonempty set of vertices. Adjoin the
  edge differences $\nabla a'$ of $\Gamma$ as physical elements, where $a'$ ranges over the potentials on the vertices of
  $\Gamma$ and replaces $a$ on the listed vertices, and take the vertices on the inner circle, in their circular order, as
  the new list. If $S_g$ or $S_v$ admits error $b$, then so does the gap or the vertex relation of the new system,
  respectively. Zero pins and projections of physical elements, in the original or in the new system, also preserve
  each error bound; for a system in which the pins restrict the potentials, the two relations are defined by the same
  formulas.
  \item Let the list have at least two vertices, and let $\Gamma_{\mathrm{in}}$ be a finite multigraph embedded in a closed disk whose
  boundary is a cycle of $\Gamma_{\mathrm{in}}$ through exactly the listed vertices in their order, so that its edges are the gaps. Let
  $V$ be the space of all $(w,\nabla a')$ on the physical elements and $E(\Gamma_{\mathrm{in}})$, where $a'$ is a potential on the vertices of
  $\Gamma_{\mathrm{in}}$ and $\mathcal Rw=\mathcal Hu(a')$ for the restriction of $a'$ to the list. If $S_g$ admits error $b$, then $V$ is within $b$ of a
  graphic amalgam across the physical elements and $E(\Gamma_{\mathrm{in}})$; if $S_v$ admits error $b$, then so is $V^\perp$.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof idea]
For part~1, \cref{lem:amalgam:swap}(2) makes the alternative uniform over all bases. If the differenced charts
$\cycd P^I$ are close to sparse at every basis, they are exactly the charts of the vertex relation, which is the
graph of a map on the row space of $\mathcal R$, and the results of \cref{sec:dist:readout} repair it to an even
pair-generating relation. If the charts are close to laminar at every basis, the gap relation has $t(S_g)\le5r$, where
$r=c+\phi(c)+1$, and the even repair of \cref{sec:dist:readout} applies again. The converse reads the charts of the
repaired relation. For part~2 with vertex outputs, a vector on the annular graph acts on potentials through the
parities of its degrees, so the new vertex relation is obtained from the old one by this parity map. With gap outputs,
adjoining the arcs of the two boundary circles as edges gives a graph drawn in the sphere whose gradients are the
vectors with even sums on all faces (\cref{lem:diskapp:faces}). The new gap relation is obtained by equating the outer
gaps with the old outputs and dropping them, which keeps the relation pair-generating. For part~3, match the vertex
relation with the edge sets of the disk graph of even degree off the boundary, whose outputs are their boundary
parities. This is $V^\perp$, and a repaired even pair-generating relation becomes a graphic amalgam after merging
outputs along the components of their weight-two generators. The gap relation gives $V$ in the same way, through the
face graph of the disk. The proof is in \cref{sec:diskapp:transport}.
\end{proof}

\subsection{The graphic amalgam at a deep disk or an apex grid}\label{sec:amalgam:disk}

\begin{theorem}[Graphic amalgam at a deep disk or an apex grid]\label{thm:amalgam:disk}
For every $k\ge0$ there are $n_0$ and $b$ such that the following holds for every $n\ge n_0$. Let $V$ be the binary
space of a deep disk of depth $n$ or of an apex grid with $3n$ levels (all edge differences and extra readings, with
potentials forgotten), and suppose $\layers(V)\le k$. Then $V^\perp$ or, for a deep disk, $V$ is within distance $b$ of
a graphic amalgam across the inside and the outside.
\end{theorem}

\begin{proof}[Proof idea]
The outside reads the inside through the potentials on the interface: the input cycle of a deep disk, or $B\cup\set o$
for an apex grid. These readings form an \emph{exterior system}, with a vertex relation and, for a deep disk, a gap
relation. A bounded error in the vertex relation gives the amalgam for $V^\perp$, and in the gap relation the amalgam
for $V$, by \cref{prop:amalgam:transport}(3) and its counterpart for an apex grid. So we assume that neither relation admits
a bounded error, and derive a contradiction in four steps.
\begin{enumerate}
  \item \emph{Virtual inputs.} A large error forces a chart of large cost. Restricting the interface potentials
  (vanishing differences outside a bounded sample of gaps, by \cref{lem:amalgam:sample}, or identifying all interface
  vertices outside three disjoint nonsingular blocks with the apex, by \cref{lem:disk:witness}) and keeping a bounded set
  $Q$ of observations gives a final system with boundedly many free inputs whose relations admit no error $b_L$. Here $b_L$
  is the error that the two tests below guarantee.
  \item \emph{Clearing a strip.} In a long strip of nested cycles or levels away from $Q$, choose a coordinate basis
  that contains the inputs, avoids $Q$ and has the same response of $Q$ to the inputs, maximizing the number of
  horizontal minus the number of vertical basis elements. Its chart satisfies the hypothesis of \cref{thm:amalgam:bordered}, so after
  contracting the horizontal basis edges and deleting the vertical nonbasis edges the graph inside the strip has gradients
  of bounded path-width. Then only boundedly many disjoint paths cross a long part of the strip.
  \item \emph{Testing before specialization.} With the interface unrestricted, the crossing bound in the strip and
  Menger's theorem give a separator $X$ of bounded size. The part of the outside beyond $X$ is a new exterior with interface $X$ (and the apex). It is
  linked to the inside grid with its apex edges, or through an annulus with many nested cycles, so the apex test
  \cref{thm:amalgam:tests}(3) or the perimeter test \cref{thm:amalgam:tests}(2) with \cref{lem:amalgam:cylinder} bounds
  its error by $b_L$.
  \item \emph{Returning.} Gluing the rest of the outside back on (\cref{prop:amalgam:transport}(2) and its counterpart
  for an apex grid), restricting the interface, and pinning the remaining basis elements give the final system with error
  at most $b_L$, a contradiction.
\end{enumerate}
The full proof is in \cref{sec:diskapp:disk}.
\end{proof}

\subsection{Proof of Theorem~A}\label{sec:amalgam:proof}

We now prove \cref{thm:near-regular}: the coordinate minors of $\bin L$ and of $(\bin L)^\perp$ have $\dreg$ bounded in
terms of $\mur(L)$, and a nearby totally unimodular matrix can be found in polynomial time.

\begin{proof}[Proof of \cref{thm:near-regular}]
\emph{Reduction to $\bin L$.} Since $\dreg$ does not increase on coordinate minors and $\dreg(V^\perp)=\dreg(V)$
(\cref{lem:arith:basic}(3)), and $(\bin L)^\perp=\bin{(L^\perp)}$ with $\mur(L^\perp)=\mur(L)$
(\cref{thm:arith:reduction}), it suffices to bound $\dreg(\bin L)$ over all $L$ with $\mur(L)\le D$.

\emph{A minimal counterexample.} Suppose this fails for some $D$. \Cref{prop:cliques:minimal} gives the least such $D\ge2$,
a sequence $L^{(n)}$ with binary reductions $V_n$, and $k=2\lfloor\log_2D\rfloor$ and a nondecreasing $s$ with
$\layers(V_n)\le k$, $\dreg(V_n)\to\infty$ and $\min(\abs S,\abs{E_n\setminus S})\le s(\conn_{V_n}(S))$, in both
polarities. By \cref{prop:cliques:walls} there is $p\ge5$ such that neither $V_n$ nor $V_n^\perp$ has an $M(K_p)$-minor.
After passing to a subsequence and possibly replacing every $L^{(n)}$ by its orthogonal complement, the same
proposition gives subdivided walls $H_n$ of orders $t_n\to\infty$ with $\proj{L^{(n)}}{E(H_n)}=\grad(\vec H_n)$.

\emph{The regular square.} For $t_n\ge\max(4,r_0(D,p))$, \cref{thm:disk:square} applied to $L^{(n)}$ on
$E(H_n)\sqcup(E_n\setminus E(H_n))$ gives spaces with attached readings $\Att_{H_n}(T_n,P_n)$ within distance $b(D,p)$
of $V_n$, with regular squares of side at least $\eta t_n$.

\emph{First compression.} Apply \cref{thm:disk:apex} with $b=b(D,p)$ and $\alpha=\max(a(D,p),5)$ to the sequence
$(V_n)$, with the walls $H_n$ (no omitted edges), the squares $S_n$ of \cref{thm:disk:square}(2) and the wall vertices
$o_n$ given there as $v_n$. Its hypotheses hold: the sides of $S_n$ tend to infinity, all wall vertices of $S_n$ lie
within distance $t_n/1000\le t_n/100$ of the center, $o_n$ lies within distance five of a corner,
\cref{thm:disk:square}(2) gives hypothesis~1, and the projection in \cref{thm:disk:square}(3) is the projection of
hypothesis~2. So, on a subsequence and in one fixed polarity, which we call $V_n$ again (the hypotheses on $V_n$ are
symmetric under orthogonal complements), there are a bounded edit $V_n\to V'_n$, a device compression
$V'_n\to \bar V_{1,n}$, possibly with no devices, and a bounded edit $\bar V_{1,n}\to V''_n$ such that $V''_n$ is a rural
compass with an apex on walls of growing even height. The branch-widths of the projections of $V'_n$ onto the
complements of the devices tend to infinity uniformly.

\emph{Second compression.} By \cref{thm:disk:deep}, on a further subsequence a device compression $V''_n\to \bar V_{2,n}$,
with the branch-widths of the projections of $V''_n$ onto the complements of the devices tending to infinity
uniformly, makes $\bar V_{2,n}$ a deep disk of depth $m_n$ or an apex grid with $3m_n$ levels, $m_n\to\infty$, whose inside
and outside projections have branch-widths tending to infinity.

\emph{Stability.} These are the two rounds of the stability theorem for device compressions (\cref{thm:dist:compress}(2)): round one
is $V_n\to V'_n\to \bar V_{1,n}$, and round two keeps the polarity $\bar V_{1,n}$, edits to $V''_n$ and compresses to
$\bar V_{2,n}$, both with the width condition on device complements. Since $\layers(V_n)\le k$, $\dreg(V_n)\to\infty$ and the
smaller sides are bounded by $s$, that theorem bounds $\layers(\bar V_{2,n})$ by some $k'$. It also shows that neither
$\bar V_{2,n}$ nor $\bar V_{2,n}^\perp$ is at bounded distance from graphic amalgams across cuts whose two sides have
projections of branch-widths tending to infinity.

\emph{The contradiction.} By \cref{thm:amalgam:disk} with $k'$, for all large $n$ the space $\bar V_{2,n}^\perp$ or
$\bar V_{2,n}$ is within a fixed distance $b(k')$ of a graphic amalgam across the inside and the outside, and the branch-widths
of both sides tend to infinity. This contradicts the stability theorem, so $\dreg(\bin L)$ is bounded by some
$C_0(D)$ over all $L$ with $\mur(L)\le D$.

\emph{Recovery.} Given a binary basis of a coordinate minor $V$ of $\bin L$ or $(\bin L)^\perp$, we have $\dreg(V)\le
C_0(D)$, so the binary recovery algorithm of \cref{thm:dist:recovery}, run with the promise $a=C_0(D)$, returns in polynomial time
a totally unimodular matrix $T$ of full row rank with $\dist(V,\rowtwo T)\le K_1(C_0(D))$. Take $C(D)=\max(C_0(D),K_1(C_0(D)))$.
\end{proof}

\part{Approximation by TU blocks coupled through a signed graph}\label{part:III}
\section{Approximation by TU blocks coupled through a signed graph}\label{sec:approx}

This section proves \cref{thm:approx}. \Cref{sec:main-proofs} uses it,
through \cref{cor:near-signed}, to replace a space of bounded $\mur$ by a
nearby space in the form required by \cref{thm:box-opt}.

\paragraph{What is proved.}
We use the terms of \cref{sec:tools}: systems in edge form, with their TU
blocks, edge columns and terminals, their link graphs, and balanced and
unbalanced cycles. Throughout this section $L\le\Q^E$ is given by an
integral basis matrix, $T$ is a TU matrix with columns $E$, $V=\rowtwo T$,
and
\[
 \beta=\dist(\bin L,V)+\lfloor\log_2\mur(L)\rfloor
\]
as in \cref{thm:approx}. We construct a space $R$ with properties
(i)--(iii) of \cref{thm:approx} for $K=c_B\beta$, where $c_B$ is an
absolute positive integer determined at the end of the proof
(\cref{sec:approx:proof}, paragraph Totals). We also prove the strongly
polynomial statement of \cref{thm:approx} at fixed $\mur$. That some
distance linear in $\beta$ is necessary is shown after \cref{thm:approx}.

\paragraph{Sketch of the proof.}
We measure the distance of the pair $(L,V)$ from an exact match by the
\emph{defect} $\defect(L,V)=\dsym(\bin L,V)+2\lfloor\log_2\mur(L)\rfloor$,
which is at most $2\beta$ and vanishes exactly when $L$ is the row space of a
TU matrix with binary row space $V$. Seymour's decomposition of the TU
matrix gives a tree whose edge cuts have order at most two in $V$
(\cref{lem:approx:tree}). At each cut, the projections and sections of $L$
and $V$ on the two sides split the defect (\cref{lem:approx:split}). If
some cut has an inexact minor on both sides, we replace $L$ by a direct
sum of two minors of smaller defect, at a cost of at most $2+\defect$ in
distance, and recurse. Otherwise a node of the tree has only exact
branches around it. Its branches are then TU blocks meeting a graph at no
more than three vertices, and they can be signed to agree with $L$ exactly
(\cref{lem:approx:sign}). What remains is a space $U$ on the edges of the
graph, with $\mur(U)=\mur(L)$ (\cref{lem:approx:subst}); we replace
$U$ by the row space of a signed incidence matrix at distance $O(\defect)$
(\cref{thm:approx:lift}) and substitute it back. The recursion makes at
most $2\defect$ splits, which gives the quadratic distance; the defects of
the leaves sum to at most $\defect$, which gives the linear bounds on the
packing and on $\log_2\mur(R)$.
\Cref{fig:approx:deps} shows how the results of this section depend on
each other.

Throughout, $\bar X=E\setminus X$. In this section and in \cref{app:approx}
vectors are rows: a basis matrix of a space has its rows as a basis, and a
\emph{chart} is the transpose of a chart $\Phi^I$ of \cref{sec:prelim},
that is, a basis matrix equal to the identity on the columns $I$. Exact elimination
(rank, bases, determinants, charts) is done as in \cite[Section~2.1]{GroupIP}.

\subsection{Distances and the defect}

We first show that the defect splits across any cut. We use $\dist$ and
$\dsym$ with the properties of \cref{lem:prelim:dist}.

\begin{lemma}[Splitting the symmetric distance]\label{lem:approx:esplit}
Let $U,U'$ be subspaces of $\F^E$ over one field and $X\subseteq E$. Then
\[
  \dsym(\proj UX,\proj{U'}X)+\dsym(\sect U{\bar X},\sect{U'}{\bar X})\le \dsym(U,U').
\]
\end{lemma}

\begin{proof}
For every space $C$ on $E$, the projection $C\to\proj CX$ has kernel
$\sect C{\bar X}$ (extended by zeros), so
$\dim C=\dim\proj CX+\dim\sect C{\bar X}$. Apply this to $U$, $U'$ and
$U\cap U'$, and use $\proj{(U\cap U')}X\subseteq\proj UX\cap\proj{U'}X$ and
$\sect{(U\cap U')}{\bar X}=\sect U{\bar X}\cap\sect{U'}{\bar X}$.
\end{proof}

Binary reduction interacts with a cut as follows. For $X\subseteq E$
put $\varrho_X=\dim\proj LX$ and $\varrho^{(2)}_X=\dim\proj{\bin L}X$. By
\cref{lem:prelim:minors}(i) and (iii),
the inclusions $\proj{\bin L}X\subseteq\bin{(\proj LX)}$ and
$\bin{(\sect L{\bar X})}\subseteq\sect{\bin L}{\bar X}$ both have
codimension $\varrho_X-\varrho^{(2)}_X$, and, since $2^{\varrho_X-\varrho^{(2)}_X}$ divides the index
$\iota_X$ there,
\begin{equation}\label{eq:approx:rankloss}
  2^{\varrho_X-\varrho^{(2)}_X}\,\mur(\proj LX)\,\mur(\sect L{\bar X})\le\mur(L).
\end{equation}

\begin{definition}[Defect]\label{def:approx:defect}
For a rational space $L$ and a binary space $V$ on $E$, the \emph{defect}
of the pair is
$\defect(L,V)=\dsym(\bin L,V)+2\lfloor\log_2\mur(L)\rfloor$. The pair is
\emph{exact} if $\defect(L,V)=0$, that is, if $\mur(L)=1$ and $\bin L=V$.
The \emph{options} of a pair at a side $X\subseteq E$ are the two pairs
$(\proj LX,\proj VX)$ and $(\sect LX,\sect VX)$.
\end{definition}

Since $\dsym\le2\dist$, we have $\defect(L,V)\le2\beta$. The exact pairs are described by the following lemma.

\begin{figure}[t]
\centering
\begin{tikzpicture}[every node/.style={font=\footnotesize,align=center},
  box/.style={draw=ink,rounded corners=2pt,inner sep=3pt,minimum height=1.6em},
  >=Stealth]
\node[box] (split) at (0,0) {Splitting the defect\\ \cref{lem:approx:split}};
\node[box] (tree) at (3.7,0) {Tree with TU branches\\ \cref{lem:approx:tree}};
\node[box] (subst) at (7.55,0) {Terminal coordinates\\ \cref{lem:approx:test,lem:approx:subst}};
\node[box] (sign) at (10.8,0) {Signing\\ \cref{lem:approx:sign}};
\node[box] (lift) at (10.8,-1.6) {Approximation by a signed\\ incidence matrix, \cref{thm:approx:lift}};
\node[box] (B) at (5.4,-1.6) {\cref{thm:approx}};
\foreach \a in {split,tree,subst,sign,lift} \draw[->,ink] (\a) -- (B);
\end{tikzpicture}
\caption{Dependencies in \cref{sec:approx}. An arrow points from a result to a
result whose proof uses it. The proofs of \cref{lem:approx:tree},
\cref{lem:approx:sign} and \cref{thm:approx:lift} are in
\cref{app:approx}.}
\label{fig:approx:deps}
\end{figure}

\statementspace[12]
\begin{lemma}[Spaces with $\mur=1$]\label{lem:approx:tu}
Let $L$ be a rational space on $E$.
\begin{enumerate}[label=(\alph*)]
\item $\mur(L)=1$ if and only if some chart of $L$ is TU, if and only if
      every chart of $L$ is TU. In that case $\Lz$ is generated by the rows
      of any chart, and $\bin L$ is the binary row space of the chart.
\item If $\mur(L)=1$, then every projection and section of $L$ has
      $\mur=1$, and $\bin{(\proj LX)}=\proj{\bin L}X$ and
      $\bin{(\sect LX)}=\sect{\bin L}X$ for all $X\subseteq E$.
\item Given an integral basis of $L$ and a TU matrix with binary row space
      $V$, one decides in strongly polynomial time whether $(L,V)$ is
      exact.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A chart is $B_I^{-1}B$ for an integral basis $B$ and a column basis
$I$, so its maximal minors are $\det B_J/\det B_I$. If $\mur(L)=1$, all
nonzero $\abs{\det B_J}$ are equal, so these are $0$ or $\pm1$. Every
nonsingular square submatrix of the chart extends, by the identity columns of
its omitted rows, to a maximal minor, up to sign, so the chart is TU. A TU chart has maximal minors in
$\{0,\pm1\}$ with gcd one, so $\mur(L)=1$. The coordinates of an integral
point of $L$ on the chart rows are its entries on $I$, hence integers.

(b) Deleting columns of a TU chart and then dependent rows gives a TU
matrix, so $\mur(\proj LX)=1$ and, by (a), $\bin{(\proj LX)}=\proj{\bin L}X$.
If $[\Id\ A]$ is a TU chart of $L$, then $[-A\T\ \Id]$ is a TU chart of
$L^\perp$. Sections follow by duality, since $(\sect LX)^\perp=\proj{L^\perp}X$,
$\mur(L^\perp)=\mur(L)$ and $\bin{(L^\perp)}=(\bin L)^\perp$
(\cref{lem:prelim:lattice}(ii) and (iv)).

(c) Compute a chart, reject unless its entries are in $\{0,\pm1\}$, test
total unimodularity by \cite[Corollary~B.2]{GroupIP}, and compare the
binary row space of the chart with $V$ by binary elimination.
\end{proof}

\begin{lemma}[Splitting the defect]\label{lem:approx:split}
For a rational space $L$, a binary space $V$ on $E$ and $X\subseteq E$,
\[
 \defect(\proj LX,\proj VX)+\defect(\sect L{\bar X},\sect V{\bar X})\le\defect(L,V).
\]
\end{lemma}

\begin{proof}
Put $j=\varrho_X-\varrho^{(2)}_X$. Enlarging or shrinking a space by $j$
dimensions changes $\dsym$ by at most $j$. By the codimensions above and
\cref{lem:approx:esplit},
\begin{align*}
 \dsym(\bin{(\proj LX)},\proj VX)+\dsym(\bin{(\sect L{\bar X})},\sect V{\bar X})
 &\le \dsym(\proj{\bin L}X,\proj VX)+\dsym(\sect{\bin L}{\bar X},\sect V{\bar X})+2j\\
 &\le \dsym(\bin L,V)+2j .
\end{align*}
Taking logarithms in \eqref{eq:approx:rankloss} gives
\[
 j+\lfloor\log_2\mur(\proj LX)\rfloor+\lfloor\log_2\mur(\sect L{\bar X})\rfloor\le\lfloor\log_2\mur(L)\rfloor,
\]
because the left side is an integer at most $\log_2\mur(L)$. Adding twice
this inequality to the previous one proves the lemma.
\end{proof}

\subsection{A decomposition tree of the comparison space}

The second ingredient is a tree decomposition of the TU comparison whose
edge cuts have order at most two. We take it from the signed sum tree of
\cref{thm:dist:sumtree}, which extends the signed decomposition of
\cite[Theorem~5.1]{GroupIP}. As there, the underlying decomposition is
Seymour's \cite{Seymour}, with precedents in Gurjar and Vishnoi
\cite[Lemma~3.7]{GV}, Aprile and Fiorini \cite[Theorem~3, Lemma~B.6, and
Proposition~C.1]{AF}, and Chandrasekaran, Chekuri, and Zhu \cite{CCZ}.

For a set $S$ of size zero, one or three, the \emph{allowed values} on
$S$ form the binary space $\allow_S$ equal to $0$, to $\F_2^S$, or to the
even triples $\{z\in\F_2^3:z_1+z_2+z_3=0\}$, respectively. Let $V_0$ be a
binary space on $E_0\cup\partial X_1\cup\dots\cup\partial X_k$ and $V_j$ a binary space on
$X_j\cup\partial X_j$ for $j=1,\dots,k$, all sets disjoint. Their \emph{join} is
the space on $E_0\cup X_1\cup\dots\cup X_k$ of all vectors
$(z|E_0,w_1|X_1,\dots,w_k|X_k)$ with $z\in V_0$, $w_j\in V_j$ and
$z|\partial X_j=w_j|\partial X_j$ for all $j$. The elements of $\partial X_j$ are \emph{ports}, the
others \emph{physical} elements.

\begin{lemma}[Tree with TU branches]\label{lem:approx:tree}
Let $V$ be the binary row space of a given TU matrix on a nonempty set $E$.
In polynomial bit time one constructs a tree with $O(\abs E)$ nodes and a
map assigning each element to a node, such that for the element sets
$X,\bar X$ of the two sides of every tree edge,
\[
  \conn_V(X)=\dim\proj VX+\dim\proj V{\bar X}-\dim V\le2 .
\]
For any specified node $c$, let $E_0$ be its elements and $X_1,\dots,X_k$ the element sets of the components of the tree
minus $c$ (\emph{branches}). One constructs in polynomial bit time port
sets $\partial X_j$ of size $0$, $1$ or $3$, a binary space $V_0$ (the
\emph{center}) on $E_0\cup\bigcup_j\partial X_j$, and for each $j$ a TU matrix on
$X_j\cup\partial X_j$ with binary row space $V_j$, such that:
\begin{enumerate}[label=(\alph*)]
\item $V_j|\partial X_j=\allow_{\partial X_j}$, and every $w\in V_j$ with $w|X_j=0$ has
      $w|\partial X_j=0$;
\item $V_0|\partial X_j=\allow_{\partial X_j}$ for every $j$;
\item either the join is $V$ and $V_0$ is the binary row space of a
      parallel extension of $R_{10}$, so $\dim V_0=5$, with no port set of
      size three; or the join is $V$ or
      $V^\perp$, as the output specifies, and $V_0$ is the cut space (binary
      incidence row space) of a given graph in which every port set of size
      one is a nonloop edge and every port set of size three is a triangle
      on three distinct vertices. In the case $V^\perp$, the spaces $V_j$
      in (a) and their TU matrices are those of the recoded kernels of the
      branches, constructed in the proof.
\end{enumerate}
\end{lemma}

The proof is in \cref{app:approx:tree}. A cographic center becomes a
graph after passing to $V^\perp$, where each port star at a vertex of
degree three is replaced by the triangle on its neighbors, as in the
triangle--star exchange of \cite[Lemma~5.2 and Figure~2]{GroupIP}.

\subsection{TU blocks with terminal coordinates}

The branches at a center will become TU blocks of a system in edge form. This subsection
proves the two facts about such blocks that the construction uses: a test
for the terminal condition, and the equality of maximal minors after the
graph coordinates are substituted. Let $J_0$ be the empty matrix,
$J_1=[1]$ and $J_2=[e_1,e_2,e_1+e_2]$; the columns of $J_r$ are the
indicator vectors of the intervals in $\{1,\dots,r\}$. For a TU chart $T$ on a column set $Y$, the \emph{graph} of $T$ is the
bipartite graph on $Y$ joining a basis element to a nonbasis element when the
corresponding entry of $T$ is nonzero; $T$ is \emph{connected} if this
graph is connected. \emph{Circuits} of $T$ are the primitive integral vectors of
$\ker T$ with inclusion-minimal nonempty support; since $T$ is TU, their
entries are $0$ and $\pm1$.

\begin{lemma}[Terminal test]\label{lem:approx:test}
Let $T$ be a TU chart on $Y$ and $A$ a rational $r\times Y$ matrix with $r\le2$ that is zero on the basis columns of
$T$. The matrix $\begin{psmallmatrix}T&0\\A&J_r\end{psmallmatrix}$ is TU if
and only if $Az$ is zero or $\pm$ a column of $J_r$ for every circuit $z$
of $T$.
\end{lemma}

\begin{proof}
The matrix contains an identity (the basis columns of $T$ and the unit
columns of $J_r$), so it is TU if and only if all its maximal minors are
$0$ or $\pm1$. A nonzero maximal minor uses a column basis $B'$ of $T$.
Subtracting multiples of the top rows clears the bottom rows on $B'$. A
selected column $j\notin B'$ of the top block then has bottom part $Az$,
where $z$ is the circuit with $z_j=1$ supported on $B'\cup\{j\}$, since
$\det T_{B'}=\pm1$. The minor is therefore $\pm\det$ of an $r\times r$
matrix whose columns are such vectors $Az$ and columns of $J_r$. Every
circuit arises in this way at a suitable basis, up to sign. Suppose all $Az$ are
signed interval indicators, and let $Q$ be such an $r\times r$ matrix, whose
columns are signed indicators of intervals $[a,b]\subseteq\{1,\dots,r\}$.
Subtracting from each row $i\ge2$ the original row $i-1$ does not change
the determinant and turns the indicator of $[a,b]$ into $e_a-e_{b+1}$,
with $e_{r+1}=0$. So every column of the new matrix has, up to its sign,
at most one entry $1$ and at most one entry $-1$. Such a matrix has
determinant $0$ or $\pm1$, by induction on $r$: a zero column gives $0$, a
column with one nonzero entry is expanded along, and otherwise, after
negating some columns, every column is $e_a-e_{a'}$ with $a\ne a'$, so the
rows sum to zero and the determinant is $0$. (Interval matrices are classical examples
of TU matrices \cite[Section~19.3, Example~7]{Schrijver}.)
Conversely let the matrix be TU and $a=Az$. Completing $a$ by $r-1$ unit
columns shows $a_i\in\{0,\pm1\}$. Completing it by the interval from $i$
to $j$ and the units off $\{i,j\}$ shows $\abs{a_i-a_j}\le1$, so the
nonzero entries of $a$ have one sign. If $a$ had entries $1,0,1$ (up to a
common sign) at $i<j<k$, completing by the intervals $[i,j]$, $[j,k]$ and
the units off $\{i,j,k\}$ would give a determinant $\pm2$. So $a$ is
$\pm$ an interval indicator.
\end{proof}

\begin{lemma}[Substituting terminal coordinates]\label{lem:approx:subst}
For $i=1,\dots,k$, let $T_i$ be a connected TU chart on $Y_i$ and $A_i$ an
$r_i\times Y_i$ matrix with $r_i\le2$ that is zero on the basis columns of $T_i$, such that $\binom{T_i}{A_i}$ has full
row rank and $\begin{psmallmatrix}T_i&0\\A_i&J_{r_i}\end{psmallmatrix}$ is
TU; the $Y_i$ are disjoint and disjoint from a further set $E_0$. Let
$T=\bigoplus_iT_i$, extended by zero on $E_0$, and
$A_\oplus=\bigoplus_iA_i\oplus\Id_{E_0}$. Let $C_0$ be a full-row-rank integral
matrix whose columns are indexed by the rows of $A_\oplus$, and let
$J=\bigoplus_iJ_{r_i}\oplus\Id_{E_0}$. Then
$\binom{T}{C_0A_\oplus}$ has full row rank, $C_0A_\oplus$ maps every circuit of
$T_i$ to zero or $\pm$ a column of $C_0J$ belonging to block $i$, and
$\binom{T}{C_0A_\oplus}$ and $C_0J$ have the same set of nonzero absolute maximal
minors.
\end{lemma}

\begin{proof}
Full row rank holds because the rows of $A_\oplus$ vanish on the basis columns
of $T$ and are independent modulo the rows of each $T_i$. By
\cref{lem:approx:test}, a circuit $z$ of $T_i$ has $A_iz=\pm J_{r_i}e_t$ for
some column $t$, or $A_iz=0$; so $C_0A_\oplus z$ is zero or $\pm$ the column of
$C_0J$ indexed by $(i,t)$.

A nonzero maximal minor of $\binom T{C_0A_\oplus}$ uses a column basis $B_i$ of
each $T_i$. Clearing the bottom rows on these bases, as in the proof of
\cref{lem:approx:test}, leaves in each selected column of a block the
image of a circuit, which is zero or a signed column of $C_0J$, and leaves the
columns of $E_0$ unchanged. Thus the minor equals, up to sign, a maximal minor of
$C_0J$ (zero if a column repeats up to sign). This proves one inclusion.

For the reverse inclusion take a nonzero maximal minor of $C_0J$, and
realize it block by block by a maximal minor of $\binom T{C_0A_\oplus}$ with the
same columns in $E_0$. It uses at most $r_i$ columns of block $i$, since
these lie in the span of the $r_i$ columns of $C_0$ for that block. If it
uses none, choose any basis of $T_i$. If it uses $r_i$ of them, choose any
basis $B_i$ of $T_i$ and $r_i$ further columns of $Y_i$ whose residuals after
clearing are independent; they exist because $\binom{T_i}{A_i}$ has full
row rank. Both the residuals and the selected columns of $J_{r_i}$ are
then two bases of $\Q^{r_i}$ formed by signed columns of $J_{r_i}$, and any
such basis has determinant $\pm1$, so the two minors agree up to sign. The
remaining case is $r_i=2$ with one selected column $J_2e_t$. We need a
circuit $z$ of $T_i$ with $A_iz=\pm J_2e_t$; then we extend
$\operatorname{supp}z$ minus one element to a basis $B_i$, and the column
of $Y_i$ left out has residual $\pm J_2e_t$. The nonbasis columns of $A_i$
are zero or signed columns of $J_2$, and at least two distinct ones occur
up to sign since $A_i$ has rank two. Suppose
$\pm J_2e_t$ itself does not occur, and let $u,v$ be the other two. Take
nonbasis elements $j,j'$ with columns $\pm u,\pm v$ at minimum distance in
the graph of $T_i$; the nonbasis elements inside a shortest path between
them have zero $A_i$-column. As the path has no chord, we can choose
coefficients $\pm1$ on its nonbasis elements, starting with $1$ at $j$, so
that each basis element on the path receives two cancelling contributions.
This determines a kernel vector $z$ of $T_i$ whose free coordinates are
these coefficients. Any kernel vector supported inside
$\operatorname{supp}z$ satisfies the same cancellations, so it is a
multiple of $z$, and $z$ is a circuit. Then $A_iz=\pm u\pm v\ne0$ is a
signed column of $J_2$ by \cref{lem:approx:test}, and the only one of that
form is $\pm J_2e_t$.
\end{proof}

The last lemma of this subsection lets one signing of the coordinates
match two nested TU spaces at once.

\begin{lemma}[Signing nested TU lifts]\label{lem:approx:sign}
Let $T$ be a connected TU chart on $Y$ and $A$ an $r\times Y$ matrix
($r\le2$), zero on the basis columns of $T$, such that $\hat T=\binom TA$ has
full row rank and $\begin{psmallmatrix}T&0\\A&J_r\end{psmallmatrix}$ is TU.
Let $U'\subseteq U''$ be rational spaces on $Y$ with $\mur(U')=\mur(U'')=1$,
$\bin{U'}=\bin{(\row T)}$ and $\bin{U''}=\bin{(\row\hat T)}$. Then every
diagonal $\pm1$ matrix $\Xi$ with $(\row T)\Xi=U'$ also satisfies
$(\row\hat T)\Xi=U''$. Such a $\Xi$ exists and is found in polynomial time from
$T$ and a TU basis of $U'$.
\end{lemma}

The existence and computation of $\Xi$ is \cite[Claim~B.C]{GroupIP} applied
to $T$ and a TU basis of $U'$, which have the same binary row space. The
other assertion rests on the following invariance, proved in
\cref{app:approx:sign}: if $\Psi$ is a rational diagonal matrix with
$(\row T)\Psi\subseteq\row\hat T$, then $(\row\hat T)\Psi\subseteq\row\hat T$. Granting it,
let $\Xi$ carry $\row T$ onto $U'$ and let $\Xi'$ carry $\row\hat T$ onto $U''$
(again by \cite[Claim~B.C]{GroupIP}). Then $(\row T)\Xi\Xi'\subseteq U''\Xi'=\row\hat T$,
so $(\row\hat T)\Xi\Xi'=\row\hat T$ and $(\row\hat T)\Xi=U''$.

\subsection{Lifting a space to a signed graph}

The core of the construction replaces a rational space whose binary
reduction is close to the cut space of a graph by the row space of a
signed incidence matrix of that graph. A \emph{signed incidence matrix} $P_H$
has rows indexed by a finite set $V(P_H)$ of \emph{vertices} and columns that are zero, signed units ($\pm e_u$,
\emph{half-edges}) or signed pairs $\epsilon e_u+\epsilon'e_v$ with $u\ne v$ and \emph{end signs}
$\epsilon,\epsilon'\in\{1,-1\}$. Its
graph has an edge $uv$ of sign $-\epsilon\epsilon'$ for each pair column, and
balanced and unbalanced cycles are as for link graphs (\cref{sec:tools}).
It is
\emph{rooted} if every connected component of its graph of pairs,
isolated vertices included, contains a vertex with a half-edge.

\begin{theorem}[Approximation by a signed incidence matrix]\label{thm:approx:lift}
There is an absolute positive integer $c_0$ with the following property. Let $U$
be the row space of a full-row-rank integral matrix on a finite set $F$,
let $H$ be a multigraph with edge set $F$ (loops allowed) and cut space
$\cut(H)$, and let $\mathcal R$ be a finite list of rational vectors
orthogonal to $U$. Suppose the nonloop edges in the support of each
$\rho\in\mathcal R$ meet at most $\omega$ vertices, and put
$\beta'=\dist(\bin U,\cut(H))+\lfloor\log_2\mur(U)\rfloor$ and
$K'=c_0(\omega+1)\beta'$. A strongly polynomial algorithm constructs
a rooted signed incidence matrix $P_H$ with columns $F$ and vertex set
$V(P_H)\subseteq V(H)$ such that
\begin{enumerate}[label=(\alph*)]
\item every loop of $H$ has a zero column, and every other edge has its
      column supported exactly on its ends that lie in $V(P_H)$;
\item the graph of $P_H$ has no $K'+1$ vertex-disjoint unbalanced cycles;
\item $P_H\rho=0$ for all $\rho\in\mathcal R$, $\dist(U,\row P_H)\le K'$ and
      $\mur(\row P_H)\le2^{K'}$.
\end{enumerate}
The algorithm does not need $\beta'$ or $\mur(U)$. With $\mathcal R$ empty, a
distance linear in $\beta'$ is necessary in general.
\end{theorem}

The proof is in \cref{app:approx:lift}. Its idea is that the star of a
vertex should carry a signed incidence row. When the section of $U$ on a
star fails to look like that, deleting the vertex lowers the defect, so
only $O(\beta')$ vertices are deleted. Several independent rounds of deletions
produce local signings that are compared on one spanning forest; their
disagreements are confined to $O(\beta')$ vertices and can be removed. We use
two elementary facts about signed incidence matrices. A rooted signed
incidence matrix has full row rank: a dependence among its rows vanishes
at a vertex with a half-edge and then along every pair column. Every
nonsingular square signed incidence matrix has determinant $\pm2^j$:
expanding along rows and columns with one nonzero entry leaves a matrix
with two nonzeros in every row and column, the incidence matrix of
disjoint cycles, and each cycle contributes a factor $\pm2$ if it is
unbalanced and $0$ if it is balanced. This determinant formula is
classical in the theory of signed graphs \cite[Lemma~8A.3]{Zaslavsky82}.

\subsection{Proof of Theorem B}\label{sec:approx:proof}

We now assemble the proof. The input is a full-row-rank integral matrix
with row space $L$ and a TU matrix with binary row space $V$ on $E$; we
write $\defect=\defect(L,V)$. If the pair is exact, or $L=0$, we return a
TU chart of $L$ as a single block with no vertices (exactness is tested by
\cref{lem:approx:tu}(c)). Otherwise we build the tree of
\cref{lem:approx:tree} for $V$ and examine, at every tree edge with sides
$X,\bar X$, the four options $(\proj LX,\proj VX)$, $(\sect LX,\sect VX)$,
$(\proj L{\bar X},\proj V{\bar X})$ and $(\sect L{\bar X},\sect V{\bar X})$.
A side is \emph{bad} if at least one of its two options is not exact. TU
matrices for $\proj VX$ and $\sect VX$ are computed from the given TU
matrix by deleting columns, or by pivoting and deleting
(\cref{lem:approx:tu}(b)).

\paragraph{Splitting.}
Suppose both sides of some tree edge are bad. On each side choose one
option as follows. If both sides have an exact option, take them. If only
$X$ has one, take it on $X$; on $\bar X$ take the option complementary to
the inexact option of $X$ (the projection on one side is complementary to
the section on the other). If neither side has an exact option, take a
complementary pair. Let $\defect_1,\defect_2$ be the defects of the chosen
options. By \cref{lem:approx:split}, applied to the complementary pairs,
\[
  \defect_1+\defect_2\le\defect,\qquad \defect_1,\defect_2<\defect .
\]
For instance, in the second case $\defect_2\le\defect-\defect'$ with
$\defect'>0$ the defect of the inexact option of $X$, and $\defect_1=0$.
Let $L^\oplus$ be the coordinate direct sum of the two chosen minors of $L$. We
recurse on both chosen pairs and return the direct sum $R$ of the two
outputs.

The replacement costs $\dist(L,L^\oplus)\le\conn_L(X)$. Indeed
$\Sigma=\sect LX\oplus\sect L{\bar X}\subseteq L\subseteq\Pi=\proj LX\oplus\proj L{\bar X}$,
and both inclusions have codimension $\conn_L(X)$, since
$\dim\proj LX-\dim\sect LX=\dim\proj L{\bar X}-\dim\sect L{\bar X}=\conn_L(X)$
and $\dim L=\dim\proj LX+\dim\sect L{\bar X}$. The space $L^\oplus$ is one of
the four sums of a projection or section on $X$ with one on $\bar X$. If
$L^\oplus=\Sigma$ or $L^\oplus=\Pi$, then $L^\oplus$ is comparable with $L$ and
$\dist(L,L^\oplus)=\conn_L(X)$. Otherwise $L^\oplus$ is a mixed sum, which contains
$\Sigma$ with codimension $\conn_L(X)$ and has dimension $\dim L$; then
$L\cap L^\oplus\supseteq\Sigma$ and $\dist(L,L^\oplus)\le\conn_L(X)$. On each side, the two
options have total defect at least
$\abs{\dim\proj LX-\dim\proj VX}+\abs{\dim\sect LX-\dim\sect VX}\ge\abs{\conn_L(X)-\conn_V(X)}$,
and the same bound holds on $\bar X$, since $\conn_L(\bar X)=\conn_L(X)$ and $\conn_V(\bar X)=\conn_V(X)$.
The four options have total defect at most $2\defect$ by
\cref{lem:approx:split}, so one side has total at most $\defect$, and
$\conn_L(X)\le\conn_V(X)+\defect\le2+\defect$. Hence
\begin{equation}\label{eq:approx:splitcost}
  \dist(L,R)\le2+\defect+\dist(L',R')+\dist(L'',R''),
\end{equation}
where $L',L''$ are the chosen minors and $R',R''$ their outputs, since
$\dist$ is subadditive over direct sums.

\paragraph{The center.}
Suppose no tree edge has two bad sides. Orient each edge towards its bad
side if it has one, and arbitrarily otherwise. Following outgoing edges in
a tree ends at a node $c$ with no outgoing edge. Every branch $X_j$ at $c$
is then not bad: both $(\proj L{X_j},\proj V{X_j})$ and
$(\sect L{X_j},\sect V{X_j})$ are exact. We apply
\cref{lem:approx:tree} at $c$ and treat its two alternatives.

If $V_0$ comes from $R_{10}$, so $\dim V_0=5$, and the join is $V$, we return
$R=\bigoplus_j\sect L{X_j}$, extended by zero on $E_0$; it is the row space
of a system in edge form whose TU blocks are TU charts of the
$\sect L{X_j}$, whose edge columns are $E_0$, and whose vertex set is
empty. The tuples of the join with $z=0$ give vectors of
$\bigoplus_j\sect V{X_j}$, since each $w_j$ then has zero readings; they have codimension at most
$\dim V_0=5$ among all tuples, and the tuples map onto $V$. So
$\dim V-\sum_j\dim\sect V{X_j}\le5$. As $R\subseteq L$ and
$\dim\sect L{X_j}=\dim\sect V{X_j}$ by exactness,
\[
 \dist(L,R)=\dim\bin L-\sum_j\dim\sect V{X_j}\le \dsym(\bin L,V)+5\le\defect+5 .
\]

In the other alternative, if the join is $V^\perp$, we replace $(L,V)$ by
$(L^\perp,V^\perp)$. This keeps the defect, since $\mur(L^\perp)=\mur(L)$
and $\bin{(L^\perp)}=(\bin L)^\perp$ (\cref{lem:prelim:lattice}(ii) and
(iv)) and $\dsym$ is unchanged under complements (\cref{lem:prelim:dist}); it
swaps projections and sections, and so keeps every branch exact. At the
end we return the orthogonal complement of the space constructed, which
is the kernel of the same system in edge form. Its distance from $L$ is the
same by \cref{lem:prelim:dist}, and its normalized maximal minors are the
same in absolute value, on complementary sets, by
\cref{lem:prelim:lattice}(ii). So assume that the join
is $V$ and that $V_0$ is the cut space of a graph $H_0$. The construction
then proceeds in five steps, illustrated in \cref{fig:approx:center}.

\begin{figure}[b]
\centering
\begin{tikzpicture}[scale=.9,every node/.style={font=\footnotesize},
  vx/.style={circle,fill=ink,inner sep=1.3pt},
  blk/.style={draw=ink,fill=ink!8,rounded corners=3pt,minimum width=1.5cm,minimum height=.8cm}]
\node[vx,label=left:$u_1$] (x) at (0,0) {};
\node[vx,label=above:$u_2$] (y) at (1.5,1.2) {};
\node[vx,label=right:$u_3$] (z) at (3,0) {};
\node[vx] (a) at (4.6,1.2) {}; \node[vx] (b) at (4.6,-.6) {};
\draw[ink] (x)--(y) (y)--(z) (x)--(z) (z)--(a) (a)--(b) (b)--(z) (y)--(a);
\draw[ink,dashed] (x) to[bend left=25] (y) (y) to[bend left=25] (z) (x) to[bend right=25] (z);
\draw[ink,dashed] (a) to[bend left=30] (b);
\node[blk] (B1) at (1.5,-1.9) {block $Y$};
\node[blk] (B2) at (6.6,.3) {block $Y'$};
\draw[ink!60,thick] (B1) -- (x) (B1) -- (y) (B1) -- (z);
\draw[ink!60,thick] (B2) -- (a) (B2) -- (b);
\end{tikzpicture}
\caption{The center step. Solid lines are edges of the center graph, which
carry the elements $E_0$ of the center. A component $Y$ with port rank two receives a copy of the port triangle
$u_1u_2u_3$ (dashed). A component $Y'$ with port rank one receives a copy of one port edge. In the final system in
edge form, $Y$ is a TU block whose circuits map to differences of terminals at $u_1,u_2,u_3$.}
\label{fig:approx:center}
\end{figure}

\emph{Step 1 (ports that the center can absorb).} For each $j$ let
$C_j$ be the set of restrictions $z|\partial X_j$ of the vectors $z\in V_0$ that
vanish outside $\partial X_j$, a subspace of $\allow_{\partial X_j}$ by (b) of
\cref{lem:approx:tree}. The restrictions of the
coordinate functionals of the ports to $\allow_{\partial X_j}$ are exactly its nonzero
linear forms, each once: for $\abs{\partial X_j}=1$ there is one, and for a triple
the three forms $z_1,z_2,z_1+z_2=z_3$. So the forms vanishing on $C_j$ are
the coordinates of a subset $\partial'X_j\subseteq \partial X_j$, and the restriction map
$\allow_{\partial X_j}\to\F_2^{\partial'X_j}$ has kernel $C_j$. Its image $\allow'_j$ has dimension
$r_j=\dim\allow_{\partial X_j}-\dim C_j\in\{0,1,2\}$, and $\abs{\partial'X_j}=0$, $1$ or $3$
for $r_j=0,1,2$. Let $V'_0$ and $V'_j$ be the projections of $V_0$ and
$V_j$ that delete the ports in $\partial X_j\setminus \partial'X_j$; then $V'_0$ is the cut
space of $H_0$ minus these edges.

\begin{stepclaim}\label{claim:approx:absorb}
\begin{enumerate}[label=(\alph*)]
\item $V$ is the join of $V'_0$ and the $V'_j$.
\item $\proj{V'_0}{\partial'X_j}=\proj{V'_j}{\partial'X_j}=\allow'_j$, and a vector of $V'_j$ is
      determined by its part on $X_j$.
\item $\proj V{X_j}=\{w|X_j:w\in V'_j\}$ and
      $\sect V{X_j}=\{w|X_j:w\in V'_j,\ w|\partial'X_j=0\}$.
\item Every vector of $V'_0$ is the center part of a tuple of the join.
\end{enumerate}
\end{stepclaim}

\begin{proof}
(a) Projection keeps agreement, so the join of the projections contains
$V$. Conversely let $z'\in V'_0$ and $w'_j\in V'_j$ agree on every $\partial'X_j$,
and extend them to $z\in V_0$ and $w_j\in V_j$. For each $j$, the difference
$z|\partial X_j-w_j|\partial X_j$ lies in $\allow_{\partial X_j}$ and vanishes on $\partial'X_j$, so it lies in
$C_j$, and some $c_j\in V_0$ supported on $\partial X_j$ has
$c_j|\partial X_j=z|\partial X_j-w_j|\partial X_j$. Then $z-\sum_jc_j\in V_0$ agrees with every $w_j$
on $\partial X_j$ and with $z$ on $E_0$, so the given physical parts form a vector
of $V$.

(b) The first equalities follow from (a) and (b) of \cref{lem:approx:tree}
by restriction. If $w\in V'_j$ vanishes on $X_j$, an extension of it vanishes on
$X_j$, so it vanishes on $\partial X_j$ by (a) of \cref{lem:approx:tree}.

(c) A vector $w\in V_j$ has readings in $\allow_{\partial X_j}=\proj{V_0}{\partial X_j}$, so some
$z\in V_0$ agrees with it on $\partial X_j$; the readings of $z$ on the other port
sets are allowed values, which the other branches realize. So $w|X_j$ is
the physical part of a vector of $V$, which gives the first equality. For
the second, let a vector of $V$ vanish outside $X_j$, coming from a tuple
$(z,(w_i)_i)$. For $i\ne j$, $w_i$ vanishes on $X_i$ and hence on $\partial X_i$, so
$z$ is supported on $\partial X_j$, $z|\partial X_j\in C_j$, and $w_j$ vanishes on $\partial'X_j$.
Conversely, if $w\in V_j$ vanishes on $\partial'X_j$, then $w|\partial X_j\in C_j$, so the
vector $c\in V_0$ supported on $\partial X_j$ with $c|\partial X_j=w|\partial X_j$, with zero vectors
on the other branches, completes a tuple whose physical part is $w|X_j$
extended by zero.

(d) Given $z'\in V'_0$, its readings on each $\partial'X_j$ lie in $\allow'_j$, which
$V'_j$ realizes by (b).
\end{proof}

From now on we write $V_0,V_j,\partial X_j$ for $V'_0,V'_j,\partial'X_j$, and $H_0$ for the
graph without the deleted ports.

\emph{Step 2 (branch charts).} Fix $j$ and write $X=X_j$, $\partial X=\partial X_j$ and
$r=r_j$. A TU matrix of $V_j$ is the given one with the deleted port
columns removed and dependent rows discarded. Choose $r$ ports $B_\partial$ forming
a basis of $\allow'_j$, and extend them by physical elements $B_X$ to a column
basis; normalize on it. The rows at $B_X$ vanish on $B_\partial$, hence on all
ports, because by (b) of \cref{claim:approx:absorb} the readings on $\partial X$ are
determined by those on $B_\partial$. So these rows, restricted to $X$, form a matrix
$T$ whose binary row space is contained in $\sect VX$ by (c), and it is all
of $\sect VX$ by counting: $\dim V_j=\dim\sect VX+r$, since the reading map
of $V_j$ onto $\allow'_j$ has kernel isomorphic to $\sect VX$. If $r=2$, the
third port column has two nonzero entries $\pm1$ in the rows at $B_\partial$;
changing the signs of port columns and of the rows at $B_\partial$ makes it
$(1,1)\T$ there while keeping the identity on $B_\partial$. The result is a TU chart
\[
 \begin{pmatrix}T&0\\A&J_r\end{pmatrix},
\]
with $T$ an identity on $B_X$ and $A$ zero on $B_X$. If $r=2$, every column
of $A$ is $0$ or $\pm$ a column of $J_2$: its entries $a_1,a_2$ lie in
$\{0,\pm1\}$, and the $2\times2$ minor with the column $(1,1)\T$ gives
$\abs{a_1-a_2}\le1$. For $r\le1$ this is immediate.

\emph{Step 3 (components).} Split $X$ into the connected components $Y$ of
the graph of $T$, isolated elements included. A row of $T$ is nonzero only at
its pivot and at elements adjacent to the pivot, so the rows with pivot in
$Y$ vanish outside $Y$ and $T$ is the direct sum of the blocks $T_Y$ of
rows with pivots in $Y$, restricted to $Y$. Let $r_Y$ be the rank of $A|Y$.
\begin{itemize}
\item If $r_Y=0$, we keep no ports for $Y$ and put $A_Y$ empty.
\item If $r_Y=1$, the nonzero columns of $A|Y$ are $\pm$ one column $J_re_t$,
      because two different columns of $J_2$ are independent. So
      $A|Y=J_re_t\,a_Y$ for a row $a_Y$ with entries in $\{0,\pm1\}$; we keep
      the port $t$ and put $A_Y=a_Y$.
\item If $r_Y=2$, we keep all three ports and put $A_Y=A|Y$.
\end{itemize}
Then $T_Y$ is connected, $\binom{T_Y}{A_Y}$ has full row rank ($T_Y$ is an
identity on its pivots and $A_Y$ vanishes there and has rank $r_Y$), and
$\begin{psmallmatrix}T_Y&0\\A_Y&J_{r_Y}\end{psmallmatrix}$ is TU: for
$r_Y=2$ it is a submatrix of the chart, and for $r_Y=1$ it is the submatrix
on the rows of $T_Y$, one port row in which $J_re_t$ has entry $1$, and the
columns $Y\cup\{t\}$.

Each component $Y$ receives its own copies of its kept ports: a copy of
the edge $t$ ($r_Y=1$) or of the triangle $\partial X$ ($r_Y=2$), parallel to the
original edges of $H_0$. Let $H$ be the graph obtained from $H_0$ by
deleting all port edges and adding all copies, and let $F$ be its edge set:
the elements $E_0$ of $c$ and the copies. Let $V_Y$ be the binary row space of
$\begin{psmallmatrix}T_Y&0\\A_Y&J_{r_Y}\end{psmallmatrix}$, on $Y$ and the
copies of $Y$.

\begin{stepclaim}\label{claim:approx:components}
\begin{enumerate}[label=(\alph*)]
\item $V$ is the join of the cut space $\cut(H)$ of $H$ and the spaces $V_Y$,
      with the copies as ports, and every cut vector of $H$ is the center
      part of a tuple.
\item $\sect VY=\bin{(\row T_Y)}$ and $\proj VY=\bin{(\row\tbinom{T_Y}{A_Y})}$,
      and a vector of $V_Y$ is determined by its part on $Y$.
\end{enumerate}
\end{stepclaim}

\begin{proof}
Work modulo two with the chart of Step 2, which is a basis of $V_j$ by
\cref{lem:approx:tu}(a). A vector of $V_j$ with coefficients $b$ on the
rows of $T$ and $\rho_\partial$ on the rows at $B_\partial$ has readings $\rho=\rho_\partial J_r$ on
$\partial X$ and physical part $x$ with $x|Y=b_YT_Y+\rho_\partial A|Y$ for every $Y$, where $b_Y$ is the part of $b$ on
the rows of $T_Y$. If
$r_Y=1$, then $\rho_\partial A|Y=(\rho_\partial J_re_t)a_Y=\rho_ta_Y$; if $r_Y=2$, then
$\rho_\partial=\rho|B_\partial$. In both cases $x|Y$ is the physical part of the vector of
$V_Y$ with coefficients $b_Y$ and readings $\rho$ on the copies of $Y$.
Since the blocks $T_Y$ are independent, $V_j$ consists exactly of the
families of vectors of the $V_Y$, over the components of $X_j$, whose
readings on the copies are the restrictions of one $\rho\in\allow'_j$.
Substituting this into \cref{claim:approx:absorb}(a), $V$ consists of the
physical parts of a center vector $z\in V_0$ and vectors of the $V_Y$ whose
readings on the copies of $Y$ are those of $z$ on the corresponding ports.
A potential on the vertices of $H_0$ gives the same values on an edge and
on its parallel copies, and the port edges carry no physical element, so
these are the tuples of the join of $\cut(H)$ and the $V_Y$. The last part of
(a) is \cref{claim:approx:absorb}(d).

(b) By \cref{claim:approx:absorb}(c), $\sect VY$ consists of the parts on
$Y$ of vectors of $V_j$ with zero readings that vanish on $X_j\setminus Y$,
that is, of the rows of $T_Y$ modulo two; and $\proj VY$ consists of the
parts on $Y$ of all vectors of $V_j$, which are $b_YT_Y+\rho_\partial A|Y$ with
$\rho_\partial$ arbitrary, that is, $\bin{(\row\binom{T_Y}{A_Y})}$. Finally
$\binom{T_Y}{A_Y}$ has full row rank modulo two, because $T_Y$ is an
identity on its pivots and the nonzero columns of $A_Y$ modulo two span
$\F_2^{r_Y}$; so a vector of $V_Y$ with zero part on $Y$ has zero
coefficients and zero readings.
\end{proof}

\emph{Step 4 (signing).} On each component $Y\subseteq X_j$ the spaces
$\sect LY=\sect{(\sect L{X_j})}Y$ and $\proj LY=\proj{(\proj L{X_j})}Y$
have $\mur=1$ and binary reductions $\sect VY$ and $\proj VY$, by exactness
of both options at $X_j$ and \cref{lem:approx:tu}(b). By
\cref{claim:approx:components}(b) these are $\bin{(\row T_Y)}$ and
$\bin{(\row\tbinom{T_Y}{A_Y})}$. By \cref{lem:approx:sign} we sign the columns of
$Y$ (compensating by row signs) so that afterwards $\row T_Y=\sect LY$
and $\row\binom{T_Y}{A_Y}=\proj LY$. Column signs keep the TU conditions of
Step 3 and change no binary space.

\emph{Step 5 (changing the graph).} Let $M=\bigoplus_YT_Y$, extended by
zero on $E_0$, and $A_\oplus=\bigoplus_YA_Y\oplus\Id_{E_0}$. The rows of $M$ lie
in $L$. Every $x\in L$ satisfies $x|Y=b_YT_Y+\eta_YA_Y$ for unique
coefficients, by Step 4, so $x=\sum_Yb_YT_Y+\eta A_\oplus$ with
$\eta=((\eta_Y)_Y,x|E_0)$, and $\eta A_\oplus\in L$. Hence $L=\row M\oplus\{\eta A_\oplus:\eta\in
C\}$, where $C$ is the space of such coefficient vectors. Let $C_0$ be a
full-row-rank integral matrix with row space $C$, so
$L=\row\binom{M}{C_0A_\oplus}$. Let $J=\bigoplus_YJ_{r_Y}\oplus\Id_{E_0}$ and
$U=\row(C_0J)$, a space on the edge set $F$ of $H$. By
\cref{lem:approx:subst}, $\mur(U)=\mur(L)$.

The map $\psi\colon x\mapsto\eta J$ takes $L$ onto $U$. It takes $\Lz$
onto $U_\Z$: the coefficients of an integral $x$ are integral because
$\binom{T_Y}{A_Y}$ is TU of full row rank, and conversely an integral point $\eta J$ of $U$ has integral $\eta$ (the
columns of $J$ include a unit column for each coordinate of $\eta$) and comes from the integral point $\eta A_\oplus$. The
same integral formulas define a binary linear map $\psi_2$ on all
binary vectors $x$ with $x|Y\in\bin{(\proj LY)}$ for every $Y$, a space
containing both $\bin L$ and $V$. Thus $\psi_2(\bin L)=\bin U$. For a
vector of $V$ given by a tuple of the join of
\cref{claim:approx:components}(a), the coefficients $\eta_Y$ are the readings
of the cut vector on the copies of $Y$ (on the first $r_Y$ of them), so
$\eta J$ is that cut vector, and $\psi_2(V)=\cut(H)$; every cut vector arises
by the last part of \cref{claim:approx:components}(a). Linear maps do not increase $\dsym$, so
\[
 \dist(\bin U,\cut(H))+\lfloor\log_2\mur(U)\rfloor\le \dsym(\bin L,V)+\lfloor\log_2\mur(L)\rfloor\le\defect .
\]
For each component $Y$ with $r_Y=2$, with copies $f_1,f_2,f_3$ of the
triangle in the order of the columns of $J_2$, the vector
$\rho_Y=e_{f_1}+e_{f_2}-e_{f_3}$ is orthogonal to $U$, and its support
meets three vertices.

We apply \cref{thm:approx:lift} to $U$ (with basis $C_0J$), $H$ and the
list of all $\rho_Y$, with $\omega=3$. It returns a
rooted signed incidence matrix $P_H$ with $V(P_H)\subseteq V(H)$, $\dist(U,\row P_H)\le K'$, no
$K'+1$ vertex-disjoint unbalanced cycles, $\mur(\row P_H)\le2^{K'}$ and
$P_H\rho_Y=0$, where $K'=4c_0\beta'\le4c_0\defect$ and $\beta'$ is the left side of
the last display. Since $P_H\rho_Y=0$, we have $P_H=P_0J$
with $P_0$ the restriction of $P_H$ to the columns other than the $f_3$;
$P_0$ has full row rank because $P_H$ is rooted. We return
\[
 R=\row\begin{pmatrix}M\\P_0A_\oplus\end{pmatrix}.
\]

\emph{Distance.} The maps $\eta\mapsto\eta A_\oplus$ and $\eta\mapsto\eta J$ are injective,
and $\row M$ meets $\{\eta A_\oplus\}$ only in zero, so
$\dist(L,R)=\dist(\row C_0A_\oplus,\row P_0A_\oplus)=\dist(\row C_0,\row P_0)=\dist(U,\row P_H)\le K'$.

\emph{Minors.} By \cref{lem:approx:subst} with $P_0$ in place of $C_0$, the
matrix $\binom{M}{P_0A_\oplus}$ has full row rank and the same nonzero absolute
maximal minors as $P_0J=P_H$. These are powers of two, so the absolute value of every nonzero normalized
maximal minor of $R$ is a power of two, at most $\mur(\row P_H)\le2^{K'}$.

\emph{Edge form.} The matrix $\binom M{P_0A_\oplus}$ is an independent integral
system in edge form with vertex set $V(P_H)$: its TU blocks are the $T_Y$, on
the disjoint column sets $Y$, and $E_0$ is the set of edge columns, on
which $M$ vanishes and the columns of $P_0A_\oplus$ are those of $P_H$, hence
zero, $\pm e_u$ or $\epsilon e_u+\epsilon'e_v$ with $u\ne v$. Its terminals are
as follows. Let $Y$ have $r_Y=2$ and let its triangle have vertices
$u_1,u_2,u_3$, with $f_1=u_1u_2$, $f_2=u_2u_3$ and $f_3=u_1u_3$; write $n_1,n_2,n_3=n_1+n_2$
for the columns of $P_H$. Put $\epsilon_1=(n_1)_{u_1}$, $\epsilon_2=-(n_1)_{u_2}$ and
$\epsilon_3=-(n_2)_{u_3}$, an entry being zero if its vertex is not in $V(P_H)$. Since
$n_3$ vanishes at $u_2$, $(n_2)_{u_2}=-(n_1)_{u_2}$, and so $n_1=\epsilon_1e_{u_1}-\epsilon_2e_{u_2}$,
$n_2=\epsilon_2e_{u_2}-\epsilon_3e_{u_3}$ and $n_3=\epsilon_1e_{u_1}-\epsilon_3e_{u_3}$. The terminals of $Y$ are the
nonzero vectors among $\epsilon_1e_{u_1},\epsilon_2e_{u_2},\epsilon_3e_{u_3}$, at
distinct vertices. A circuit $z$ of $T_Y$ has $A_Yz$ zero or a signed
column of $J_2$ (\cref{lem:approx:test}), so the system maps it to $0$,
$\pm n_1$, $\pm n_2$ or $\pm n_3$: a difference of two elements of
$\{0,\epsilon_1e_{u_1},\epsilon_2e_{u_2},\epsilon_3e_{u_3}\}$. The image of $\ker T_Y$ lies in the span of
$n_1,n_2$, so it has rank at most two. For $r_Y=1$, let the copy have ends $u_1,u_2$ and column $n$, and put
$\epsilon_1=n_{u_1}$ and $\epsilon_2=-n_{u_2}$, an entry being zero if its vertex is not in $V(P_H)$; then
$n=\epsilon_1e_{u_1}-\epsilon_2e_{u_2}$, the terminals of $Y$ are the nonzero vectors among $\epsilon_1e_{u_1}$ and
$\epsilon_2e_{u_2}$, and circuits map to $0$ or $\pm n$. For $r_Y=0$ the block has no terminals and its circuits map
to $0$. Two terminals $\epsilon_ie_{u_i}$ and $\epsilon_ke_{u_k}$ of $Y$ give an edge $u_iu_k$ of the link graph of sign
$\epsilon_i\epsilon_k$, which equals the sign $-(n_t)_{u_i}(n_t)_{u_k}$ of the edge of $P_H$ given by the column
$n_t$ of the corresponding copy; for instance $n_1=\epsilon_1e_{u_1}-\epsilon_2e_{u_2}$ gives
$-(n_1)_{u_1}\cdot(n_1)_{u_2}=\epsilon_1\epsilon_2$. Both ends of a copy
are terminals exactly when its column $n_t$ is a pair. So the link graph
of the system is the graph of $P_H$, with the same signs, and it has no
$K'+1$ vertex-disjoint unbalanced cycles.

\paragraph{Totals.}
The center step costs at most $\max(5+\defect,4c_0\defect)\le c_1\defect$
in distance, with $c_1=\max(6,4c_0)$, since $\defect\ge1$ at a center, and
at most $4c_0\defect$ in packing and in $\log_2\mur$. Consider the
recursion tree, rooted at the input pair of defect $\defect_0\le2\beta$.
Every split has children of smaller defect and total defect at most that
of the parent. Let $b(\defect)$ bound the number of splits below a pair of
defect $\defect$. Then $b(0)=0$, and $b(\defect)\le2\defect-1$ for
$\defect\ge1$, by induction: at a split with children of defects
$\defect_1\ge\defect_2$,
\begin{itemize}
\item if $\defect_1=\defect_2=0$, then $b=1\le2\defect-1$;
\item if $\defect_1\ge1$ and $\defect_2=0$, then
      $b\le1+b(\defect_1)\le2\defect_1\le2\defect-2$, as $\defect_1<\defect$;
\item if $\defect_2\ge1$, then
      $b\le1+(2\defect_1-1)+(2\defect_2-1)\le2\defect-1$.
\end{itemize}
The leaves are exact pairs, pairs with $L=0$ (which cost nothing), or centers, and their defects sum to at most
$\defect_0$. By \eqref{eq:approx:splitcost}, applied at every split, and
since a leaf pair of defect $\defect_\ell$ costs at most $c_1\defect_\ell$,
\[
 \dist(L,R)\le(2\defect_0-1)(2+\defect_0)+c_1\defect_0 .
\]
The packing numbers add over direct sums, since the link graph of a
direct sum is the disjoint union of the link graphs and the orthogonal
complement of a system in edge form is the kernel of the same system; and
normalized maximal minors of a coordinate direct sum are products of those
of the summands. So the link graphs have no $4c_0\defect_0+1$
vertex-disjoint unbalanced cycles in total, and the absolute value of every nonzero normalized
maximal minor of $R$ is a power of two at most $2^{4c_0\defect_0}$. With
$\defect_0\le2\beta$ and $\beta\ge1$, all claims of \cref{thm:approx}(i)--(iii)
hold for $K=c_B\beta$ with $c_B=\max(8c_0,\,16+2c_1)$, since
$(4\beta-1)(2+2\beta)+2c_1\beta\le(16+2c_1)\beta^2\le(c_B\beta)^2$ and
$4c_0\defect_0\le8c_0\beta\le c_B\beta$.
For $\beta=0$ the pair is exact and $R=L$, a single TU block.

\paragraph{Running time.}
The recursion tree has at most $\max(1,4\defect_0)\le1+8\beta$ nodes, and $\beta$ is at most
$\abs E$ plus the bit length of the input. Every space handled at a node
is a coordinate minor of $L$ (some coordinates fixed to zero, others
dropped) or of $L^\perp$, and we compute its basis afresh from the input
by one elimination, so all numbers have polynomial bit length
\cite[Section~2.1]{GroupIP}; the same holds for the minors of $V$. The
exactness tests use \cref{lem:approx:tu}(c), the tree and center use
\cref{lem:approx:tree}, the signing \cref{lem:approx:sign}, and the lift
\cref{thm:approx:lift}. The coefficient matrix $C_0$ is obtained by
elimination, using unit subdeterminants of the $\binom{T_Y}{A_Y}$ to read
coefficients. Each step takes polynomial bit time. This proves the
polynomial bit-time statement of \cref{thm:approx}.

\paragraph{Fixed $\mur$.}
Suppose $\mur(L)\le D$ for a fixed $D$. The following lemma shortens the
input. We also discard dependent rows of the given TU matrix, by exact
elimination over its entries $0,\pm1$, which is strongly polynomial; it
then has at most $\abs E$ rows. After these steps every number in the
algorithm has bit length polynomial in $\abs E$, so the polynomial
bit-time algorithm takes $\abs E^{O(1)}$ steps and is strongly
polynomial.

\begin{lemma}[Small charts at fixed $\mur$]\label{lem:approx:short}
Fix $D\ge1$. Given a full-row-rank integral matrix with row space $L$
and $\mur(L)\le D$, one computes in strongly polynomial time a chart of $L$
whose entries are fractions $a/b$ with $\abs a\le D$ and $1\le b\le D$,
each given by its numerator and denominator, and a chart with odd
denominators, whose binary reduction is a basis of $\bin L$.
\end{lemma}

\begin{proof}
Compute any chart by elimination. Its entry in row $i$ and column $j$ is
$\pi_L(I_{i\to j})/\pi_L(I)$ by \cref{lem:prelim:chart}, where $I$ is the column basis, $I_{i\to j}$ is $I$ with $i$
replaced by $j$ in the same position, and $\pi_L(J)$ denotes the normalized maximal minor on the list $J$ (zero if $J$
repeats an element). Both are integers of absolute
value at most $D$, so the entry is identified by comparing it with the
finitely many fractions $a/b$ as stated; the constants are formed from a
nonzero input entry by division and addition. If an entry in row $i$ and
column $j$ has even denominator in lowest terms, exchanging $i$ for $j$ in the basis
lowers the power of two in $\pi_L(I)$, so at most $\lfloor\log_2D\rfloor$
exchanges give a chart with odd denominators. The binary reduction of such a
chart is a basis of $\bin L$ (\cref{lem:prelim:minors}(ii)).
\end{proof}

The entries of a given TU matrix are read by comparison with $0$ and
$\pm1$. This completes the proof of \cref{thm:approx}. \qed

\part{Optimization on TU blocks coupled through a signed graph}\label{part:IV}
\section{TU blocks coupled through a signed graph}\label{sec:signed}
This section shows that every system of TU blocks coupled through a signed graph can be rewritten, on the same
columns and with the same row space and kernel, so that each block has at most three terminals and an explicit TU
description; it also determines the normalized maximal minors exactly. \Cref{sec:boxproof} uses both.

\subsection*{Outline of Part IV}

Part~IV proves \cref{thm:box-opt}: for fixed $D,g,h,q$, the labeled box problem on a rational translate
of a space $Z$ is strongly polynomial when $Z$ has codimension at most $h$ in the row space or kernel $R$ of an
independent system of TU blocks coupled through a signed graph (\cref{def:tools:system}) whose link graph has no $q+1$
vertex-disjoint unbalanced cycles, and $\mur(R),\mur(Z)\le D$. Recall that a block $M_i$ sees the rest of the system
only through its \emph{terminals}: every circuit of $\ker M_i$ is mapped by the coupling rows $P$ to a difference of
two of them.

The proof has two halves. The first optimizes over $R$ itself (\cref{thm:box:whole}). After clipping the box
(\cref{lem:prelim:clip}) we replace every block by blocks with at most three terminals (\cref{thm:signed:three}). For
each block we tabulate the best cost at every value of its three terminal coordinates and every label, by
\cite[Theorem~1.1 and Corollary~5.4]{GroupIP}. These tables have an exchange property (\cref{sec:three}). On a row
space the tables are combined by group-labeled potentials on the link graph, on a kernel by group-labeled bidirected
flows (\cref{sec:potentials}). Both theorems extend the results of \cite[Theorems~6.1 and~9.1]{GroupIP} for directed graphs to signed graphs
with few disjoint unbalanced cycles. They rest on the structure of such graphs (\cref{sec:cycles}), on transversals for
polynomial tests (\cref{sec:transv}) and on stable sets with group-valued tables (\cref{sec:stable}).

The second half passes from $R$ to the section $Z$, cut out of $R$ by at most $h$ further integral equations
$Fy=\tau$. An integral kernel vector of a TU matrix whose level $Fz$ is $n\zeta$, with $\zeta$ primitive, splits
conformally into integral kernel vectors of levels $j\zeta$ with $j$ bounded (\cref{thm:split:main}); \cref{sec:boxproof}
applies this after passing to a TU section, for row spaces and kernels alike. Therefore $Fy=\tau$ may be relaxed to a congruence modulo a fixed integer, which joins the
label, and the exact equation is restored by slicing (\cref{sec:boxproof}). The splitting theorem rests on fractional packing bounds for circuits of TU matrices, which use the directed grid theorem of
\cref{sec:cycles}. \Cref{tab:signed:map} lists where each ingredient is proved and used.

\subsection{Systems, terminals and the link graph}

\begin{table}[b]
\caption{Dependency map of Part~IV. Each row names the section, what it proves, and where it is used.}
\label{tab:signed:map}
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
Section & Main results & Used in\\
\midrule
\ref*{sec:signed} & three terminals, minor formula & \ref*{sec:boxproof}\\
\ref*{sec:three} & exchange property of tables; planar networks & \ref*{sec:potentials}, \ref*{sec:boxproof}\\
\ref*{sec:cycles} & grid theorem; word labels; balancing; signed flows & \ref*{sec:potentials}, \ref*{sec:split}, \ref*{sec:boxproof}\\
\ref*{sec:transv} & transversals for polynomial tests & \ref*{sec:stable}\\
\ref*{sec:stable} & stable sets, two-variable systems & \ref*{sec:potentials}\\
\ref*{sec:potentials} & potentials and balances with tables & \ref*{sec:boxproof}\\
\ref*{sec:split} & splitting and rounding for TU plus a few rows & \ref*{sec:boxproof}\\
\ref*{sec:boxproof} & optimization on $R$; proof of Theorem~C & \ref*{sec:main-proofs}\\
\bottomrule
\end{tabular}
\end{table}

We use the notation of \cref{def:tools:system}: a system on $E$ is an integral matrix $S=\binom MP$ with $M=\operatorname{diag}(M_1,\dots,M_t)$,
TU blocks $M_i$ on disjoint column sets $E_i$, rows of $P$ indexed by the vertex set $V(H)$, and for each block a
list $\Lambda_i$ of \emph{terminals}. In this part a list may or may not contain $0$; a list containing $0$ is
\emph{grounded}, and \cref{def:tools:system} is the case in which every list is grounded. The other elements of a list
are signed unit vectors $\epsilon_ue_u$ at distinct vertices. The \emph{terminal condition} requires that for every
circuit $z$ of $\ker M_i$ (a primitive integral vector of minimal nonempty support), extended by zeros, $Pz$ is zero
or a difference of two elements of $\Lambda_i$. A block may have no private rows ($M_i$ empty); each of its columns is then zero, a signed unit $\pm e_u$, or a
signed pair $\epsilon e_u+\epsilon'e_v$ with $u\ne v$, and for a signed pair the terminal condition puts
$\epsilon e_u,-\epsilon'e_v$ or $-\epsilon e_u,\epsilon'e_v$ into the list, which gives the link $uv$ of sign
$-\epsilon\epsilon'$ by the rule below. The \emph{link graph} $(H,\sigma)$ has an edge
$uv$ of sign $\epsilon_u\epsilon_v$ for every two nonzero terminals $\epsilon_ue_u,\epsilon_ve_v$ of one block. A
vertex is \emph{grounded} if it carries a terminal of a grounded list. We count cycles of length two (two parallel
edges of opposite signs) as unbalanced cycles throughout.

\paragraph{Signed graphs as bidirected graphs.} Sections~\ref{sec:three}--\ref{sec:potentials} use the following
conventions, which agree with the link graph. Each edge $e$ of a loopless multigraph $H$ with ends $u,v$ carries
\emph{end signs} $\epsilon_e,\epsilon'_e\in\set{1,-1}$; its incidence column is $\epsilon_ee_u+\epsilon'_ee_v$ and its sign is
$\sigma(e)=-\epsilon_e\epsilon'_e$. This is a bidirected graph in the sense of Edmonds and Johnson \cite{EdmondsJohnson70}.
An edge of sign $+1$ is an arc in the usual sense. The terminal difference $\epsilon_ue_u-\epsilon_ve_v$ has end
signs $\epsilon_u,-\epsilon_v$ and sign $\epsilon_u\epsilon_v$, as in the link graph. A \emph{word} is a nonempty set
of edges whose indicator lies in the kernel of the incidence matrix, that is, with signed degree zero at every vertex.
\emph{Switching} at a vertex negates the end signs at that vertex of all edges incident to it; it preserves words and
the signs of cycles. A signed graph is balanced (has no unbalanced cycle) if and only if its vertices split into two
sets such that exactly the negative edges join the two sets; this is Harary's criterion, see Zaslavsky
\cite[Proposition~2.1(ii)]{Zaslavsky82}. In switching form \cite[Corollary~3.3]{Zaslavsky82}: a signed graph is
balanced if and only if some switching makes every edge positive.
The \emph{double cover} $\Gamma_H$ of a signed graph $H$ is the digraph with two \emph{states} $(v,1),(v,-1)$ for each vertex $v$, in which each edge $e$ with end signs
$\epsilon_e,\epsilon'_e$ at $u,v$ gives the two arcs
\[
  (u,\epsilon_e)\to(v,-\epsilon'_e),\qquad (v,\epsilon'_e)\to(u,-\epsilon_e).
\]
The \emph{mate} of a state is $(v,\epsilon)^*=(v,-\epsilon)$; taking mates reverses arcs, paths and cycles. A path of the double cover
from $(v,1)$ to $(v,-1)$ projects to a closed walk of sign $-1$, which contains an unbalanced cycle. A cycle of the
double cover that uses at most one state per vertex projects to a cycle of $H$ whose edge set is a word. Deleting a vertex deletes both its states.
Edges may carry \emph{labels} in a finite abelian group; both arcs of an edge carry its label.

\subsection{Connected TU blocks}

The first lemma shows that the terminal condition is rigid on a connected block: all differences of the used
terminals occur. \Cref{lem:approx:test} turns the condition into a TU test, and \cref{lem:approx:subst} compares the
maximal minors after the terminal coordinates are substituted.

\begin{lemma}[Terminal differences in connected blocks]\label{lem:signed:connected}
Let $T$ be a TU matrix containing an identity column basis, and let $P$ be a rational matrix on the same columns, zero
on the basis columns, such that every circuit $z$ of $\ker T$ has $Pz=0$ or $Pz=a-a'$ for two points $a,a'$ of a given
affinely independent list. Call $T$ \emph{connected} if the bipartite graph joining basis and nonbasis columns at the
nonzero entries of $T$ is connected. If $T$ is connected and $P$ has rank $r>0$, exactly $r+1$ points $a_0,\dots,a_r$
of the list occur in circuit images, every ordered difference of two of them occurs, and $P=QA$ where $Q$ has the
columns $a_{j-1}-a_j$ ($1\le j\le r$) and $A$ is the unique integral matrix with $r$ independent rows, zero on the
basis.
\end{lemma}

\begin{proof}
On the span of the differences of an affinely independent list, a vector has unique coefficients on the list, and they
sum to zero. A nonzero allowed image has exactly two nonzero coefficients. For a nonbasis column $c$, the kernel vector with coordinate $1$ at $c$ and $0$ at the other nonbasis columns is a
circuit, the \emph{fundamental circuit} of $c$. Its image under $P$ is the column $P_c$, as $P$ vanishes on the basis. The
fundamental circuits span $\ker T$, so the points with a nonzero coefficient in some circuit image are exactly those with
a nonzero coefficient in some column of $P$. The equations and the circuits of different components are separate, so we
work in one component.

Fix two used points $a\ne a'$. Take a shortest path in the bipartite graph from the set of nonbasis columns whose column
of $P$ has a nonzero coefficient at $a$ to the set of those with a nonzero coefficient at $a'$. If one column has both, its
fundamental circuit has image $\pm(a-a')$. Otherwise the inner nonbasis columns of the path have zero coefficients at
both points, and neither end column has a nonzero coefficient at the other point. Set the first nonbasis coordinate on the
path to one, choose each following nonbasis coordinate on the path so that the basis row between it and its predecessor
cancels, set all other nonbasis coordinates to zero, and solve for the basis. Since the path has no chord, every basis row
on the path meets exactly two nonbasis columns of the path, so the chosen coordinates are signed units, and the vector is
in the kernel. On its support the ratios of the nonbasis coordinates are forced by these cancellations, so it is a circuit.
Its image is a signed sum of the columns of $P$ at the nonbasis columns of the path; its coefficients at $a$ and $a'$ come
only from the two end columns, so they are nonzero. Being an allowed
image, it is $\pm(a-a')$; negating gives the opposite difference.

Order the used points as $a_0,\dots,a_r$. The successive differences $a_{j-1}-a_j$ are independent (read the coefficients
from $a_0$ on), and every difference $a_j-a_k$ is a signed sum of an interval of them. So the number of successive differences
equals the rank $r$ of $P$, there are $r+1$ used points, and $P=QA$ for a unique $A$ with $r$ independent rows; $A$ vanishes on
the basis, and its columns, the coefficients of the circuit images $P_c$ in the successive differences, are zero or signed
interval indicators, hence integral.
\end{proof}

\subsection{Reduction to three terminals}

A block with many terminals is cut along separations of order at most two of its column matroid until the remaining
part is graphic; the graph then carries the block's exports through new vertices.

\begin{lemma}[Graphic host reduction]\label{lem:signed:host}
Let $S$ be a system on $E$ in which no list is grounded. An algorithm running in time polynomial in the binary
encoding constructs a system
$S'$ on $E\cup E'$, with a set $E'$ of new columns and possibly further vertices, such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item blocks with at most three terminals are unchanged, and every other block is replaced by TU blocks with at most
three terminals each; a terminal at a new vertex has sign $+1$, and a terminal at an old vertex $v$ is the terminal
at $v$ of the replaced block;
\item $\ker S=\set{x:(x,0)\in\ker S'}$; hence
$\row S$ is the restriction of $\row S'$ to the columns $E$, with the same $\mur$.
\end{enumerate}
\end{lemma}

\begin{proof}[Idea of the proof]
Fix a block with $m\ge4$ terminals $\epsilon_je_{v_j}$. After its private rows are normalized, the block exports
through traces $\xi\in\Q^m$ with $\sum_j\xi_j=0$, read by $e_j\mapsto\epsilon_je_{v_j}$. Its columns together with
the \emph{anchors} $e_j-e_k$ ($j<k$) of the trace space form a TU matrix, the first \emph{host}. The columns are
grouped into \emph{sites}: TU systems whose circuits export to zero or to a signed vector of one host vector or of
one triangle of the host.

While the host has a partition $(X,Y)$ with $\conn(X)=k\le2$ and both sides of rank at least $k+1$, which matroid
intersection finds, one side, say $Y$, spans the anchors. A unimodular change of coordinates makes every residual
reading of either side on $U_{XY}=\langle X\rangle\cap\langle Y\rangle$ a signed member of one vector ($k=1$) or one
triangle ($k=2$) of $U_{XY}$. The sites on $X$ merge into one site exporting into that set, with copies of the vectors of
$X$ as new columns, and $X$ leaves the host, whose dimension drops.

When no such partition is left, the signed sum tree of \cref{thm:dist:sumtree} has a single bag. It is not $R_{10}$,
which has no triangle, and it is cographic only when the host is the anchor clique on four terminals. So the host is
graphic, its anchor triangles identify $m$ vertices of the graph with the terminals, and each site becomes a block
whose terminals are the two or three ends of its edge or triangle. The complete proof is in \cref{app:host}.
\end{proof}

The construction follows the method of Seymour's decomposition \cite{Seymour} in the signed form of
\cite[Theorem~5.1]{GroupIP}. Separations are found by Edmonds' matroid intersection algorithm
\cite[Section~13.5]{KorteVygen}.

\begin{theorem}[Three terminals and the minor set]\label{thm:signed:three}
Let $S$ be a system of TU blocks coupled through a signed graph on $E$, with lists grounded or not. An algorithm
running in time polynomial in the binary encoding constructs a system $S'$ on the same columns $E$, possibly with more vertices, such that $\row S'=\row S$ and $\ker
S'=\ker S$, and with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item After ordering its columns, each block of $S'$ has private matrix $T=[\Id\ T']$, a list $a_0,\dots,a_r$ of
terminals with $1\le r\le2$, one of which may be $0$, or an empty list ($r=0$), and coupling rows $QA$, where $Q$ has the
columns $a_{j-1}-a_j$ ($1\le j\le r$), $A$ has $r$ rows and vanishes on the
identity columns, and $\binom TA$ has independent rows.
\item Each block has explicit TU descriptions of its contribution. For the kernel, $x$ lies in $\ker S'$ if and only
if for every block $Tx_i=0$ and, with the \emph{trace} $\xi_i$ equal to $0$ for $r=0$, to $(\zeta,-\zeta)$ for $\zeta=Ax_i$ when
$r=1$, and to $(\zeta_1,\zeta_2-\zeta_1,-\zeta_2)$ for $\zeta=Ax_i$ when $r=2$, the terminal contributions $\sum_j\xi_{ij}a_{ij}$ of all
blocks sum to zero. For the row space, $x$ lies in $\row S'$ if and only if there are potentials
$\varphi\in\Q^{V(H')}$ and, for every block, $x_i=T\T\varrho_i+A\T\theta_i$ in which the trace $\theta_i$ for $r=1$, or
$(\theta_{i1},\theta_{i2},-\theta_{i1}-\theta_{i2})$ for $r=2$, equals the successive (for $r=2$ cyclic) differences of the terminal values, a
terminal $\epsilon e_v$ having value $\epsilon\varphi_v$ and $0$ having value $0$; for $r=0$, $x_i=T\T\varrho_i$. In both descriptions the space of
pairs (coordinates of the block, trace) allowed by the block has an explicit TU row basis.
\item Let $(H',\sigma')$ be the link graph of $S'$. For each component $C$ of $H'$ let $q_C$ be the largest number of
vertex-disjoint unbalanced cycles of $C$, and put $\eta_C=1$ if $q_C>0$ and $C$ has no grounded vertex, $\eta_C=0$
otherwise. Then the nonzero absolute maximal minors of an integral row basis of $S$, divided by their greatest
common divisor, form exactly the set
\[
  \set{2^j: j\in\Z,\ 0\le j\le \textstyle\sum_C(q_C-\eta_C)}.
\]
The same holds for each component and its blocks separately.
\end{enumerate}
The algorithm does not compute the numbers $q_C$.
\end{theorem}

For the system of \cref{def:tools:system}, in which every list is grounded, the grounded vertices are read in the
output $S'$, whose lists need not all contain $0$. In particular $\mur(\row S)=\mur(\ker S)=2^{\sum_C(q_C-\eta_C)}$, the first equality by duality
\cite[Lemma~E.2]{GroupIP}. For a signed incidence matrix (all blocks single columns) the formula is the classical
computation of the maximal minors of signed incidence matrices, which are $0$ or $\pm2^j$ (Zaslavsky
\cite[Lemmas~8A.2 and~8A.3]{Zaslavsky82}; for the unsigned case Grossman, Kulkarni and Schochetman
\cite[Theorem~2.2]{GKS95}).
\Cref{thm:signed:three} adds the exact set of values for TU blocks with arbitrary terminal lists.

The construction runs in polynomial time in the binary encoding. In \cref{sec:boxproof} it is applied after the
following preprocessing, which makes it strongly polynomial. In each block discard dependent private rows and clear the
coupling rows on a basis of the private columns by adding multiples of private rows. This keeps the row space, the
kernel and the circuit images, and it takes polynomially many arithmetic operations on numbers of polynomial encoding
length, by Gaussian elimination \cite[Theorem~3.3]{Schrijver}. Afterwards the coupling rows vanish on the basis, and
the coupling column of every other private column $c$ is the image of the fundamental circuit of $c$
(defined in the proof of \cref{lem:signed:connected}), which is integral because the basis has determinant $\pm1$. By the terminal
condition this column is zero or a difference of two terminals of the list, which are signed units at distinct
vertices or $0$, so all entries of the cleared system lie in $\set{0,\pm1}$. Its encoding length is then polynomial
in its dimensions, so the construction on it uses a number of operations polynomial in the dimensions, on numbers of
polynomial encoding length.

\begin{proof}
\emph{Removing the ground.} Only the rational kernel matters, since the row space is its annihilator. Add two
vertices $o,o'$, replace every $0$ in a list by $e_o$, and give the $o$ row of a grounded block the negative of the sum
of its listed rows times their terminal signs; this supplies the missing coefficient on each circuit, as the
coefficients of a difference sum to zero. Adjoin two columns without private rows, with exports $e_o+e_{o'}$ and
$e_o-e_{o'}$ and lists $\set{e_o,-e_{o'}}$ and $\set{e_o,e_{o'}}$; projecting away these two columns recovers the original
kernel, because their exports span both new coordinates. Apply \cref{lem:signed:host} to this ground-free system; it
leaves the two new blocks unchanged. Delete the new columns of the lemma (setting them to zero); a circuit of a TU block with some columns deleted is,
extended by zeros, a circuit of the block, so the terminal condition persists. Then delete the two
auxiliary columns together with the rows $o,o'$, and replace the terminals at $o,o'$ by $0$. This keeps the kernel and
leaves at most three terminals per list.

\emph{Charts.} In each block discard dependent private rows, pivot on a basis to $T=[\Id\ T']$, and clear the coupling
rows on the basis by private rows; this keeps $T$ TU and does not change circuit images. Split the block along the
components of the bipartite support graph of $T'$; each circuit lives in one component. Signed units at distinct
vertices together with $0$ are affinely independent, so \cref{lem:signed:connected} gives $Q,A$ as in (i), after
discarding the terminals that occur in no circuit image (in particular an unused $0$, so that grounded vertices are read
from the terminals that remain; on a component where the coupling rows vanish the list becomes empty, with $r=0$ and
$A$ empty). \Cref{lem:approx:test} then gives that $\begin{pmatrix}T&0\\A&J_r\end{pmatrix}$ is TU. The kernel rule of
(ii) is the identity $QAx=\zeta_1a_0+(\zeta_2-\zeta_1)a_1-\zeta_2a_2$ for $r=2$, with $\zeta=Ax$ (a single difference
for $r=1$), and the row rule is its transpose: $Q\T\varphi$ reads the successive differences of the potentials; the
trace of a row vector is well defined because $\binom TA$ has independent rows.

For the row orientation, the space of pairs (coordinates of the block, trace) is the row space of
$\begin{pmatrix}T&0\\A&J_r\end{pmatrix}$, with the column of $J_2$ indexed by the interval $\set{1,2}$ negated when
$r=2$ (the row $(\theta_{i1},\theta_{i2})$ of the right part then reads $(\theta_{i1},\theta_{i2},-\theta_{i1}-\theta_{i2})$);
negating a column keeps the matrix TU. For the kernel orientation write $T=[\Id\ T']$ and let $A'$ be the part of $A$
on the nonbasis columns, so that the kernel vectors are $(-T'x',x')$ and their traces are linear in $x'$. The space of
pairs is the row space of $[-T'^{\top}\ \ \Id\ \ \Xi\T]$, where the rows of $\Xi$ are the trace rows: $\alpha_1$ and
$-\alpha_1$ for $r=1$, and $\alpha_1$, $\alpha_2-\alpha_1$, $-\alpha_2$ for $r=2$, with $\alpha_1,\alpha_2$ the rows of
$A'$. Since $[\Id\ B]$ is TU if and only if $B$ is, it suffices that $\binom{-T'}{\Xi}$ is TU. Every square submatrix
of $\binom{T'}{A'}$ is a square submatrix of the TU matrix above. Take a square submatrix of $\binom{-T'}{\Xi}$; signs
of rows do not matter, and a submatrix using two rows that are negatives of each other is singular. If it uses the row
$\alpha_2-\alpha_1$ together with $\alpha_1$ or with $\alpha_2$, adding one row to the other turns it into a square
submatrix of $\binom{T'}{A'}$ up to signs (and it is singular if all three occur). If it uses $\alpha_2-\alpha_1$ alone
among the trace rows, with a set $Y'$ of rows of $T'$ and columns $X$, consider the square submatrix of
$\begin{pmatrix}T'&0\\A'&J_2\end{pmatrix}$ on the rows $Y'$, $\alpha_1$, $\alpha_2$ and the columns $X$ together with
the column of the interval $\set{1,2}$; subtracting the row $\alpha_1$ from the row $\alpha_2$ and expanding along the
added column, which is then nonzero only in the row $\alpha_1$, shows that the determinant on $Y'$, $\alpha_2-\alpha_1$
and $X$ is $0$ or $\pm1$. For $r=0$ the trace is zero and the row basis is $[-T'^{\top}\ \Id]$.

\emph{Reading the minors.} The normalized list of nonzero absolute maximal minors does not depend on the row basis:
two row bases differ by an invertible rational matrix, which scales all maximal minors by one nonzero factor. The
output factors over the components of $H'$ and the blocks with empty lists: up to the order of rows and columns, $S'$
is the direct sum of their parts, so its nonzero maximal minors on a row basis are the products of those of the parts.
A block with an empty list has no coupling rows, and its private matrix $T=[\Id\ T']$ is TU with independent rows, so
its nonzero maximal minors are $\pm1$ and it contributes the factor $1$. On one component let $Q_0$ be the concatenation of the matrices $Q$ of its
blocks (a block without private rows is split into its columns, and a nonzero column $c$ has $Q=\pm P_c$ and $A=(\pm1)$),
and fix a set of its rows that forms a basis of its row space. Apply \cref{lem:approx:subst} to the blocks of the
component, with $T_i$ and $A_i$ the matrices $T$ and $A$ of its $i$th block and with $E_0$ empty; its hypothesis
$r_i\le2$ holds by (i). Take for $C_0$ the restriction of $Q_0$ to the fixed rows, which has full row rank. Then $A_\oplus=\bigoplus_iA_i$ and $J=\bigoplus_iJ_{r_i}$; write $\hat Q_0=Q_0J$, so that $C_0J$ is the restriction of
$\hat Q_0$ to the same rows. The block parts of $\hat Q_0$ are the matrices $QJ_r$. Their columns are the differences
$a_j-a_l$ ($j<l$) of the terminals of the block: the links $\epsilon_ue_u-\epsilon_ve_v$ of the component and, for a
grounded list, the signed units at its grounded vertices. Since $J$ has full row rank, because every $J_r$ contains an
identity, the rows of $\hat Q_0$ satisfy the same linear relations as those of $Q_0$, so the fixed rows form a row basis
of $\hat Q_0$ as well. The component's part of $S'$ consists of the private rows $\bigoplus_iT_i$ of its blocks and the
coupling rows $Q_0A_\oplus$, one for each vertex of the component. Every row of $Q_0$ is a combination of the fixed
rows, so every coupling row is the same combination of the rows of $C_0A_\oplus$. Hence the matrix
$\binom{\bigoplus_iT_i}{C_0A_\oplus}$ of all private rows and the fixed coupling rows, which has full row rank by
\cref{lem:approx:subst}, is a row basis of the component's part of $S'$. By the same lemma its nonzero absolute maximal
minors are those of $C_0J$, the restriction of $\hat Q_0$ to the fixed rows; and $\hat Q_0$ is a signed incidence
matrix with half-edges at grounded vertices.

If the component has no unbalanced cycle, switch so that every link is a difference $e_u-e_v$; then all nonzero
maximal minors are $\pm1$. Otherwise all vertex rows are independent: if $y\T\hat Q_0=0$, every link
$\epsilon_ue_u-\epsilon_ve_v$ gives $\epsilon_uy_u=\epsilon_vy_v$, so going around an unbalanced cycle gives $y=-y$ on
its vertices, and connectivity spreads the zero. In a nonsingular square submatrix every
component of the selected links is square, hence a tree with one half-edge or a unicyclic graph whose cycle is
unbalanced. Expanding on leaves \cite[Lemma~8A.2]{Zaslavsky82}, a tree with a half-edge contributes $\pm1$ and an unbalanced cycle contributes $\pm2$
(its two permutation terms agree), a balanced one $0$. So the minors are $\pm2^c$, with $c$ the number of cycles
selected. Every $c$ with $1\le c\le q_C$ is attained: take $c$ disjoint unbalanced cycles and attach the remaining
vertices one edge at a time. The value $c=0$ is attained exactly when the component has a grounded vertex: start from a
half-edge there; without grounded vertices every component of the selected links needs a cycle. Dividing by the gcd
gives exponents $0,\dots,q_C-\eta_C$ for the component, and products over components add the exponent ranges.
\end{proof}

\section{Tables on three terminals}\label{sec:three}

A block with three terminals is seen by the rest of a system only through its \emph{trace}, the three numbers it
contributes at its terminals, and through its label. This section proves that the best costs of a TU block, tabulated
by trace and label, have an exchange property that survives the operations used later, gives a proximity bound for
signed flows with such tables, and represents the cheapest costs by planar networks.
\Cref{sec:potentials,sec:boxproof} use these results.

\subsection{The exchange property}

Write $\Z^3_0=\set{\xi\in\Z^3:\xi_1+\xi_2+\xi_3=0}$. We follow \cite[Section~3]{GroupIP}, where this lattice is denoted by $W$.
A \emph{table} is a function $C$ on $\Z^3_0\times G$, with $G$ a finite abelian group,
whose values are rational or $+\infty$; the pairs of finite value are its \emph{entries}, of which there are finitely
many, and
\[
  f(\xi)=\min_{a\in G}C(\xi,a),\qquad \Omega=\set{\xi:f(\xi)<+\infty}
\]
are its \emph{cheapest cost} and its set of \emph{allowed traces}. We use the same convention of minimizing costs.
A \emph{unit transfer} is a vector $e_i-e_k$ with $i\ne k$. A vector $x$ is \emph{conformal}
to $\zeta$ if $x_i\zeta_i\ge0$ and $\abs{x_i}\le\abs{\zeta_i}$ for every $i$. A table is
\emph{TU-realizable} if it is the minimum cost, at each trace and label, over the integer points of a boxed TU
kernel with three trace coordinates, every integral kernel vector having its trace in $\Z^3_0$ even before the box is
imposed \cite[Definition~3.1]{GroupIP}.

\begin{definition}[Exchange property]\label{def:tables:exchange}
A table $C$ has the \emph{exchange property} if for every two entries $(\xi,a)$ and $(\xi',a')$ there is a finite
list of \emph{steps} $(z_j,\iota_j,c_j)\in\Z^3_0\times G\times\Q$, $j=1,\dots,n$, with
\[
  \sum_jz_j=\xi'-\xi,\qquad \sum_j\iota_j=a'-a,\qquad \sum_jc_j=C(\xi',a')-C(\xi,a),
\]
in which every $z_j$ is zero or a unit transfer conformal to $\xi'-\xi$, such that for every sublist
$J\subseteq\set{1,\dots,n}$ the pair $\bigl(\xi+\sum_{j\in J}z_j,\ a+\sum_{j\in J}\iota_j\bigr)$ is an entry and
\[
  C\Bigl(\xi+\sum_{j\in J}z_j,\ a+\sum_{j\in J}\iota_j\Bigr)\le C(\xi,a)+\sum_{j\in J}c_j .
\]
\end{definition}

The exchange property is the splitting property of \cite[Definition~4.1]{GroupIP} with an individual cost for
each step.

\begin{lemma}[Exchange property]\label{lem:tables:exchange}
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every TU-realizable table has the exchange property.
\item A table with the exchange property has the splitting property of \cite[Definition~4.1]{GroupIP}. Hence its allowed traces are the
points of $\Z^3_0$ in a coordinate box, and its cheapest cost satisfies the \emph{root inequalities}
\[
  f(\xi+\vartheta_1)+f(\xi+\vartheta_2)\le f(\xi)+f(\xi+\vartheta_1+\vartheta_2)
\]
for unit transfers $\vartheta_1,\vartheta_2$ with $\vartheta_1=\vartheta_2$ or $\vartheta_1\T\vartheta_2=1$, whenever $f(\xi)$ and
$f(\xi+\vartheta_1+\vartheta_2)$ are finite.
\item The exchange property survives restricting the traces to a coordinate box, translating the traces, adding to the
costs an affine function of the trace, adding to the labels a function $\xi\mapsto a^0+\lambda(\xi-\xi^0)$, with
$\xi^0$ an allowed trace and $\lambda$ a homomorphism to $G$ from the lattice generated by differences of allowed
traces, and restricting the group to a subgroup containing all labels (in these operations a table may become empty).
\item \emph{One cutoff.} Let $w=C+\psi$, with $\psi$ an affine function of the trace, be nonnegative on all
entries, let $T>0$ be rational, and let the table have at most $m$ entries. Some $t\in\set{2^{-j}T:0\le j\le m}$ has
the property that the entries of weight $w\le t$ form a (possibly empty) table with the exchange property; it contains every entry of
weight at most $2^{-m}T$ and none of weight above $T$. Such a $t$ is found with $O(m^2+1)$ arithmetic operations and
comparisons.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Take minimizing integral lifts of both entries in the TU kernel. By \cite[Lemma~2.2]{GroupIP}, their
difference is a sum of circuits conformal to it, each with entries in $\set{0,\pm1}$. Adding any subfamily of these
circuits to the first lift stays in the box, by conformality. A circuit changes the trace by an integral vector of
$\Z^3_0$ with entries in $\set{0,\pm1}$, hence by zero or a unit transfer, conformal to the trace difference; take as
step its trace change, its label and its cost. This follows the proof of \cite[Lemma~4.2]{GroupIP},
retaining the individual step costs from that proof.

(ii) Given a partition of the step list into $b'$ parts, add the inequality of
\cref{def:tables:exchange} for each part. The right sides sum to $C(\xi',a')+(b'-1)C(\xi,a)$, giving
\cite[(4.1)]{GroupIP}. By \cite[Lemma~4.5]{GroupIP}, the allowed traces therefore fill their box.
For the root inequalities take entries $(\xi,a)$ and $(\xi+\vartheta_1+\vartheta_2,a')$ attaining $f$. In both cases
$\xi+\vartheta_1$ lies coordinatewise between $\xi$ and $\xi+\vartheta_1+\vartheta_2$, and $\xi+\vartheta_2$ is the reflected point, so
\cite[Lemma~4.2(ii)]{GroupIP} gives labels $a_1,a_2$ with
$f(\xi+\vartheta_1)+f(\xi+\vartheta_2)\le C(\xi+\vartheta_1,a_1)+C(\xi+\vartheta_2,a_2)\le f(\xi)+f(\xi+\vartheta_1+\vartheta_2)$.

(iii) A box contains every trace between two of its points, so step lists between surviving entries stay valid.
Translations move all entries together. Affine changes of cost and label are absorbed by adding their linear parts to
the steps; each step $z_j=(\xi+z_j)-\xi$ is a difference of allowed traces, so $\lambda(z_j)$ is defined and is added
to $\iota_j$. If all labels lie in a subgroup, so does each $\iota_j$, which is the label difference of the sublist
$\set{j}$.

(iv) Take two entries of weight at most $t$ and a step list between them; for the affine weight the steps carry costs
$c_j+\psi(z_j)-\psi(0)$. For a sublist $J$ and its complement, the two resulting entries have weights
whose sum is at most the sum of the two endpoint weights, so each is at most $2t$, as both are nonnegative. The $m+1$
intervals $(2^{-j}T,2^{1-j}T]$, $0\le j\le m$, are disjoint and the table has at most $m$ entries, so one of them
contains no weight; for the corresponding $t=2^{-j}T$ every sublist entry between two kept entries has weight at most
$t$ and is kept.
\end{proof}

In potential coordinates part (ii) reads as an uncrossing inequality, by \cite[Lemma~4.2(ii)]{GroupIP}. For
$\phi\in\Z^3$ put $\xi^\phi=(\phi_2-\phi_1,\phi_3-\phi_2,\phi_1-\phi_3)\in\Z^3_0$, and for $\phi,\chi\in\Z^3$ let $\phi\wedge\chi$ and
$\phi\vee\chi$ be the coordinatewise minimum and maximum. For every table with the splitting property, in particular every
table with the exchange property, and entries
$(\xi^\phi,a)$ and $(\xi^\chi,a')$ there are labels $a_1+a_2=a+a'$ with
\[
  C(\xi^{\phi\wedge\chi},a_1)+C(\xi^{\phi\vee\chi},a_2)\le C(\xi^\phi,a)+C(\xi^\chi,a'),
\]
so $\phi\mapsto f(\xi^\phi)$ is submodular on $\Z^3$. Indeed $\xi^{\phi\wedge\chi}+\xi^{\phi\vee\chi}=\xi^\phi+\xi^\chi$, and
$\xi^{\phi\wedge\chi}-\xi^\phi=\xi^{\min(0,\chi-\phi)}$ is conformal to $\xi^\chi-\xi^\phi$, since $\min(0,\cdot)$ is
monotone and $1$-Lipschitz; so $\xi^{\phi\wedge\chi}$ lies coordinatewise between $\xi^\phi$ and $\xi^\chi$.

\begin{lemma}[Composing unit transfers and an $\ell_1$ penalty]\label{lem:tables:compose}
Let $C$ be a table with the exchange property.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $(\xi+\vartheta_1,a_1)$ and $(\xi+\vartheta_2,a_2)$ are entries and $\vartheta_1,\vartheta_2$ are unit transfers with
$\vartheta_1+\vartheta_2=0$ or $\vartheta_1+\vartheta_2$ a unit transfer, then there are entries $(\xi,a')$ and $(\xi+\vartheta_1+\vartheta_2,a'')$
with $a'+a''=a_1+a_2$ and
\[
  C(\xi,a')+C(\xi+\vartheta_1+\vartheta_2,a'')\le C(\xi+\vartheta_1,a_1)+C(\xi+\vartheta_2,a_2).
\]
\item For every $\xi^0\in\Z^3_0$, the table $C(\xi,a)+\tfrac12\norm{\xi-\xi^0}_1$ has the exchange property; note
$\tfrac12\norm{\zeta}_1=\norm{\zeta}_\infty$ on $\Z^3_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) If $\vartheta_1+\vartheta_2=0$, a step list from $(\xi+\vartheta_1,a_1)$ to $(\xi+\vartheta_2,a_2)$ has nonzero trace steps
$-\vartheta_1,-\vartheta_1$, since $-\vartheta_1$ is the only unit transfer conformal to $-2\vartheta_1$. Split it into one $-\vartheta_1$
step and the rest, and apply \cref{def:tables:exchange} to both parts. Otherwise, after renaming, $\vartheta_1=e_i-e_k$
and $\vartheta_2=e_k-e_l$ with $i,k,l$ distinct; the difference $\vartheta_2-\vartheta_1$ has exactly the conformal unit transfers
$-\vartheta_1$ and $\vartheta_2$, each once, and the same splitting works.

(ii) Translate to $\xi^0=0$. Along a step list each coordinate moves monotonically from $\xi_i$ to $\xi'_i$. Assign to
step $j$ the extra cost $\tfrac12\sum_i\alpha_{ji}$, where $\alpha_{ji}=\pm z_{ji}$ is the change of
$\abs{\xi_i}$ if the coordinate stays on one side of zero; if it crosses zero, $\alpha_{ji}=-1$ on the first
$\abs{\xi_i}$ steps that move it and $+1$ on the others. Then the extra costs sum to the change of
$\tfrac12\norm{\cdot}_1$, and on every sublist they bound it from above by the triangle inequality.
\end{proof}

\subsection{Proximity with a label}

The exchange property turns a comparison of two optimal solutions into a list of unit changes, any subfamily of which
is feasible. The usual pigeonhole argument on prefix sums in $G$ then bounds the distance between an optimum without
the label constraint and an optimum with it.

\begin{lemma}[Proximity for signed flows with tables]\label{lem:tables:proximity}
Let $G$ have order $g$, and let all tables below have the exchange property, with integral costs. Consider fixed
integral balances at the vertices; each table places its three trace coordinates at specified vertices with specified
signs, and native integral variables in finite intervals, with linear costs and labels, contribute signed pairs (two
unit coefficients of arbitrary signs at distinct vertices). From any optimum without the label constraint, every
attainable target has an optimum that differs from it by at most $g-1$ moves in total, each a simple cycle of the
double cover of the signed pairs and table steps or a single step of zero trace. In particular every native variable
and every trace coordinate changes by at most $2(g-1)$, and by at most $g-1$ for ordinary flows (all placements
positive, native pairs of opposite signs).
\end{lemma}

\begin{proof}
Fix the optimum $y^0$ without the label constraint and an optimum $y$ with the target. In each table take a step list
from the entry of $y^0$ to that of $y$. We group all changes into \emph{moves} such that every subfamily of moves,
applied to $y^0$, gives a feasible solution ignoring the target, at cost at most the cost of $y^0$ plus the sum of the
assigned cost changes. By optimality of $y^0$ every subfamily then has nonnegative assigned cost. If there are at
least $g$ moves, among the prefix sums of the labels of the first $g$ of them, together with $0$, two agree, so a
nonempty consecutive segment has label zero; removing it keeps the target and does not increase the cost. Repeating
leaves at most $g-1$ moves, and the result is an optimum with the target.

Split each native change into signed unit pairs, multiplying both coefficients of the variable by the sign of
the change, and turn a table step $e_i-e_k$ into the pair with end $\epsilon_i$ at the placement of coordinate $i$ and end
$-\epsilon_k$ at the placement of coordinate $k$ (kept separately even when the two placements coincide). Both solutions
satisfy the balances, so at every vertex the positive and negative ends of all these pairs can be matched bijectively.
Following pairs and matched ends alternately partitions the pair occurrences into closed trails. Traversing a pair from
its end $\epsilon$ at $u$ to its end $\epsilon'$ at $v$ uses the arc $(u,\epsilon)\to(v,-\epsilon')$ of the double cover and enters the state
$(v,-\epsilon')$, which is the departure state of the next pair, since the matched end at $v$ has sign $-\epsilon'$. So each trail,
in either orientation, is a closed walk of the double cover using one arc per pair occurrence; split it at repeated
states into simple cycles, loops allowed. These cycles and the zero-trace steps are the moves. At each visit of a
cycle to a state $(v,\epsilon)$ the entering end contributes $-\epsilon$ and the leaving end $\epsilon$ at $v$, so every subfamily of moves
respects the balances. The unit pairs of one native variable all change it in the same direction, so every subfamily
keeps it in its interval, and the steps of a table in a subfamily form a sublist of its step list. The deletion
argument therefore applies. In a simple cycle of the double cover the incidences of one sign at a vertex $v$ occur at
most twice: once leaving the state $(v,\epsilon)$ and once entering the state $(v,-\epsilon)$. A native variable has a fixed sign at
each end, and a trace coordinate changes in one direction (conformality) at a fixed placement, so each changes by at
most $2$ per move, hence by at most $2(g-1)$. For ordinary flows every arc of the double cover keeps the state sign, so
a cycle stays on one sign and meets each incidence at most once, which gives $g-1$.
\end{proof}

The argument is the circuit form of \cite[Lemma~2.3]{GroupIP}, after Cook, Gerards, Schrijver and Tardos
\cite[Theorem~1]{CGST} and N\"agele, Santiago and Zenklusen \cite[Theorem~5]{NSZ}.

\subsection{Planar networks for the cheapest costs}

The cheapest cost of a table with the exchange property, integral costs and a box of bounded widths is, up to a
constant, the cost of a network flow with three network terminals, and also the cost of a network tension. \Cref{sec:potentials} uses this to treat all tables at default
options as parts of one signed graph.

\begin{theorem}[Planar three-terminal networks]\label{thm:tables:planar}
Let $\rho\ge1$ be an integer and let $f$ take integral values on a nonempty finite set $\Omega\subseteq\Z^3_0$ that is
the set of points of $\Z^3_0$ in a coordinate box of widths at most $2\rho$, and $+\infty$ elsewhere. Suppose $f$ satisfies
the root inequalities of \cref{lem:tables:exchange}(ii) whenever all four values are finite. Then one can construct a
point $\xi^0\in\Omega$, namely the point with the largest first coordinate and, among those, the largest second
coordinate, the integer $f_0=f(\xi^0)$, and two connected loopless planar directed multigraphs, each with three network terminals
in cyclic order on the outer face, integral arc costs and integral arc bounds of width at most one, with at most
$18\rho^2+6\rho+4$ vertices and $27\rho^2+6\rho+3$ arcs, such that for every $\xi\in\Z^3_0$ the value $f(\xi)-f_0$ is
\begin{enumerate}[label=\textup{(\roman*)}]
\item the least cost of an integral flow in the first network with net inflow $\xi_i$ at network terminal $i$ and zero
elsewhere, and
\item the least cost of an integral tension (head minus tail potentials) in the second network whose
potentials $\eta$ at the network terminals satisfy $\eta_i-\eta_{i+1}=\xi_i$ (indices modulo $3$),
\end{enumerate}
with empty minima $+\infty$. Moreover,
\begin{enumerate}[label=\textup{(\roman*)},resume]
\item deleting from the first network the three arcs joining its network terminals, whose bounds have width zero, leaves a
network with bounds $[0,1]$ on all arcs in which, for every $\zeta\in\Z^3_0$, the value $f(\xi^0+\zeta)-f_0$ is the least
cost of an integral flow with net inflow $\zeta_i$ at network terminal $i$ and zero elsewhere.
\end{enumerate} The construction takes a number of operations polynomial in $\abs\Omega$.
\end{theorem}

\begin{proof}[Idea of the proof]
Lift $f$ to the $p$-subsets of $\bar n$ \emph{slots}, divided into three consecutive runs, one for each
coordinate, through the numbers of selected slots in the runs. The root inequalities give the cheapest cost, as a function of the $p$-subset, a four-point identity. In a
grid of $p$ rows and $m=\bar n-p$ columns, with unit flows entering on the left and leaving at the bottom, the least cost of a
flow selecting a $p$-subset satisfies the same identity for every choice of arc costs, because vertex-disjoint paths in
the grid cannot have alternating ends. The identity determines both functions from their values on staircase subsets,
where the flow is forced, and costs on the entry and east arcs make these values agree. Joining each run to one network terminal gives
(iii), three arcs with fixed values between the network terminals shift the net inflows by $\xi^0$ and give (i), and the corner
values of the grid give the tension network of (ii). The proof is in \cref{app:planar}.
\end{proof}

The identity of \cref{lem:app-planar:four} is the positive tropical three-term Pl\"ucker relation. Speyer and
Williams proved that every real solution of these relations lies in the positive tropical Grassmannian
\cite[Theorem~3.9]{SpeyerWilliams}, whose points are exactly the least weights of families of vertex-disjoint paths in
a planar grid network with weights on its faces \cite[Theorem~3.12]{SpeyerWilliams}; the staircase sets of
\cref{lem:app-planar:determine} are the sets $K(i,j)$ of their proof. This gives the grid network behind (iii) with
real weights. We include a self-contained proof, which also gives integral arc costs, the size bounds and the networks
of (i) and (ii). The representation is related to the transformation of
$M^\natural$-concave functions by networks, which preserves $M^\natural$-concavity \cite[Section~6.2]{Murota16}.

\section{Signed graphs with few disjoint unbalanced cycles}\label{sec:cycles}

This section collects the structure of signed graphs, and of their double covers, that have no $q+1$
vertex-disjoint unbalanced cycles: a directed grid theorem for intersecting brambles, the labels of words after
bounded deletion, a bound on cutwidth with a balancing step, an exact algorithm for binary signed flows with a cut
certificate, vertex lengths, and ordered partitions. \Cref{sec:potentials,sec:split,sec:boxproof} use them.

Throughout, a signed graph is a loopless multigraph with end signs as in \cref{sec:signed}, possibly disconnected,
with edge labels $\gamma_e$ in a finite abelian group $G$ when labels are present. The \emph{label} of a set of
edges, or of a walk, is the sum of the labels of its edges, a walk counting every traversal. Write $\mathcal S(H)$
for the set of labels of words of $H$, together with $0$, and $\mathcal H(H)$ for the subgroup of $G$ generated by the
labels of the cycles of the double cover. Pairing opposite end signs at every vertex splits a word into closed walks
of the double cover, so $\mathcal S(H)\subseteq\mathcal H(H)$. Two states \emph{communicate} if each is reachable from the
other.

\subsection{The directed grid theorem}

An \emph{intersecting bramble} of a digraph $\Gamma$ is a family of nonempty strongly connected subgraphs any two
of which share a vertex; its \emph{order} is the smallest size of a vertex set meeting every member. Let $\mathrm{tow}_0(x)=x$
and $\mathrm{tow}_{i+1}(x)=2^{\mathrm{tow}_i(x)}$. Walls, rings and subdivisions are defined in \cref{sec:app-grid:defs}; the elementary
cylindrical wall $\dwall_r$ of order $r$ has $r$ disjoint directed cycles, its \emph{rings}.

\begin{theorem}[Directed grid theorem for intersecting brambles]\label{thm:cycles:grid}
Let $r\ge2$ be an integer and let $\Gamma$ be a finite digraph. If $\Gamma$ has an intersecting bramble of order at
least $\mathrm{tow}_{500}(\max(128,r))$, then $\Gamma$ contains a subdivision of $\dwall_r$. In particular $\Gamma$ has $r$
vertex-disjoint directed cycles.
\end{theorem}

The theorem is a form, with an explicit bound, of the directed grid theorem of Kawarabayashi and Kreutzer
\cite[Theorem~1.2]{KK}, who state it for digraphs of large directed tree-width. Hatzel, Kreutzer, Garlet Milani and
Muzi \cite{WallHKMM,WallHKMMII} give a better bound, a power tower of height $22$, and Campos, Ibiapina, Lopes,
Nogueira and Sau \cite{WallCILNS} have announced a polynomial bound. We use the form above because its hypothesis is
the one our arguments produce, and we prove it in \cref{app:grid}, following the method of \cite{KK}. Deleting loops
and parallel arcs keeps every member of the bramble strongly connected and leaves the order unchanged, and a
subdivision of $\dwall_r$ in the rest lies in $\Gamma$; so it suffices to prove the theorem for digraphs without loops
or parallel arcs, which \cref{app:grid} does. The rings of the wall give the cycles of the last sentence.

\emph{Idea of the proof.} The proof has three steps; linkages, well-linked sets, fences and butterfly minors are
defined in \cref{sec:app-grid:defs}. A large intersecting bramble gives either the wall or a dense configuration, in
which a few paths of one linkage all meet many paths of a second linkage attached to a well-linked set
(\cref{lem:app-grid:dichotomy}). In the dense configuration a flow potential orders the contacts of the two linkages;
this gives many disjoint paths that cross many others in a fixed order, hence a fence
(\cref{lem:cycles:fence,lem:app-grid:dense}). Finally the well-linked set links many disjoint returns from the last
third of the bottoms of the fence to the first third of its tops. In the union of a fence with enough rows and these
returns, \cref{lem:app-grid:thirds} finds a cylindrical grid as a butterfly minor, using
\cref{lem:app-grid:close,lem:app-grid:wlfence}, and the grid yields the subdivided wall (\cref{lem:app-grid:lift}).

A large bramble also gives a wall that survives deletions. For a bramble of order at least $b$ and $\abs X<b$, the
members disjoint from $X$ pairwise intersect, so they lie in one strong component $Q_\Gamma(X)$ of $\Gamma-X$.

\begin{lemma}[Rooted walls]\label{lem:cycles:rooted}
Let $r>s\ge1$ be integers and let a finite digraph $\Gamma$ have an intersecting bramble of order at least
$b=\max(1,s-1)\,\mathrm{tow}_{500}(\max(128,r))$. Then $\Gamma$ contains a subdivision of $\dwall_r$ such that
for every vertex set $X$ with $\abs X<s$ some ring of the subdivision lies in $Q_\Gamma(X)$.
\end{lemma}

\begin{proof}
Put $a=\max(1,s-1)$. We may replace $\Gamma$ by the union of the members, which is strongly connected; members stay
strongly connected, the order is unchanged, and a rooted wall there is rooted in $\Gamma$. Start from the partition of the vertices into singletons, keeping all parts strongly connected. For $\abs X<s$,
delete from the quotient digraph of the parts all parts meeting $X$; the union of the parts of a strong component of the
rest is strongly connected in $\Gamma-X$, so it lies inside or outside $Q_\Gamma(X)$. While some such component has at
least two parts and lies outside $Q_\Gamma(X)$, merge its parts and attach $X$ to the new part.

Let $\Gamma'$ be the final quotient; it is strongly connected. The images of the
members are strongly connected and pairwise intersect. A member meeting a merged part $P$ meets the set $X_P$ attached
to it, since a member missing $X_P$ lies in $Q_\Gamma(X_P)$, which misses $P$. So a set of $t$ parts meeting all images
yields at most $at$ vertices meeting all members, and $\Gamma'$ has an intersecting bramble of order at least
$\lceil b/a\rceil\ge \mathrm{tow}_{500}(\max(128,r))$. By \cref{thm:cycles:grid}, $\Gamma'$ contains a subdivision of $\dwall_r$.
Every vertex of the subdivision has in-degree one or out-degree one, so it expands to $\Gamma$ by paths inside each part,
along a directed tree from the entering arc or toward the leaving arc, with disjoint paths in distinct parts. Given
$\abs X<s<r$, some ring meets no part meeting $X$; it visits at least two parts, so its strong component in the
quotient without these parts has at least two parts and lies in $Q_\Gamma(X)$ by the stopping rule, and so does the
expanded ring.
\end{proof}

\subsection{Labels of words after bounded deletion}

The next theorem is the signed form of the cut theorem in \cite[Theorem~7.1]{GroupIP}. A \emph{port} is a
half-edge with one signed end at a vertex; ports are split into two lists $A,B$. A \emph{binary selection} uses
every edge and port at most once and has signed end sum zero at every vertex. A \emph{port walk} starts and ends with
a port and uses edges in between, with opposite signs at every turn; it may repeat objects. A collection of port
walks is \emph{balanced} if it has as many port occurrences in $A$ as in $B$. Ports, like edges, carry labels; the
label of a selection or of a collection of walks is the sum of the labels of the objects used, counted with
multiplicity.

\begin{theorem}[Cut theorem for signed graphs]\label{thm:cycles:cut}
Fix $q\ge0$. Let a signed graph with ports in lists $A,B$ and labels on its edges and ports in a finite abelian group
$G$ with $\abs G\ge2$ have at most $q$ vertex-disjoint unbalanced cycles. Suppose some element of $G$ is not the label of a binary selection using
equally many ports of $A$ and of $B$, at most $2(\abs G-1)$ of each. Then one can delete a number of vertices bounded in
terms of $q$ and $\abs G$, with all objects at them, such that the labels of all balanced finite collections of surviving
port walks lie in a common proper subgroup of $G$.
\end{theorem}

\begin{proof}[Idea of the proof]
Every object is replaced by two nodes joined by a link, and any two oppositely signed ends at a vertex are joined by a
link. After deleting the leaves of the prescribed ports, each perfect matching
gives a binary selection with exactly those ports. Conversely, pair the selected
ends of opposite signs at each vertex to obtain a matching. Several pairings
can give the same selection, but their link monomials are distinct. The skew-symmetric matrix with one
indeterminate per link, twisted by a character of $G$, has Pfaffians that expand over these matchings, and the
missing label makes a character sum of Pfaffians vanish; this is the signed analogue of the determinant identity
behind \cite[Theorem~7.1]{GroupIP}. Testing the identity on few vectors gives a nontrivial character $\psi$ such that
the leaf part of the inverse matrix for $\psi$, after a constant rescaling at the ports, agrees with the one for the
trivial character up to a matrix of bounded rank. Differentiating this agreement in the link indeterminates couples
the inverse columns at the two ends of every link through $\psi$. Objects with a nondiagonal coupling are few, since many of them would give many vertex-disjoint unbalanced cycles;
where the coupling degenerates modulo their columns, a bounded deletion cuts off all port walks. On the
surviving port walks the couplings multiply to the value of $\psi$ at the label, and the rescalings at the ports
cancel in balanced collections, so the labels lie in $\ker\psi$. The proof is in \cref{app:cut}.
\end{proof}

\begin{theorem}[Labels of words after bounded deletion]\label{thm:cycles:words}
Fix integers $q\ge0$ and $g\ge2$. There is an integer $c_{\mathrm{del}}=c_{\mathrm{del}}(q,g)$ with the following properties for every
finite abelian group $G$ of order at most $g$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $H$ be a signed graph with labels in $G$ and at most $q$ vertex-disjoint unbalanced cycles in total. After
deleting a suitable set of at most $c_{\mathrm{del}}$ vertices, the surviving graph $H'$ satisfies $\mathcal S(H')=\mathcal H(H')$. In
particular, if $\mathcal S(H)\ne G$, then after at most $c_{\mathrm{del}}$ deletions all cycles of the double cover have labels in
a proper subgroup of $G$.
\item \textup{\cite[Theorem~1.3]{GroupIP}} Let $\Gamma$ be a finite directed multigraph with arc labels in
$G$. After deleting a suitable set of at most $c_{\mathrm{del}}$ vertices, the labels of the packings of vertex-disjoint cycles of
the surviving digraph form the subgroup generated by its cycle labels.
\end{enumerate}
\end{theorem}

Both parts are Erd\H{o}s--P\'osa-type statements for labels: after a bounded deletion, the labels of words together with $0$,
respectively of cycle packings, form the subgroup generated by the labels of the cycles of the double cover,
respectively of the digraph. Part (ii) restates \cite[Theorem~1.3]{GroupIP} in the form we need.
That theorem gives, for $2\le\abs G\le g$
and when the labels $\Sigma(\Gamma)$ of the cycle packings of $\Gamma$ miss an element of $G$, a proper subgroup $G'$
and a set $X$ of boundedly many vertices with $\Sigma(\Gamma-X)=G'$. If $\Sigma(\Gamma)=G$, take $X=\emptyset$; the
subgroup generated by the cycle labels contains $\Sigma(\Gamma)$, so both equal $G$. Otherwise every single cycle of
$\Gamma-X$ is a packing, so the subgroup generated by the cycle labels of $\Gamma-X$ lies in $G'=\Sigma(\Gamma-X)$, and it
contains $\Sigma(\Gamma-X)$, since packing labels are sums of cycle labels; so the two agree. Part (ii) is also the case
of part (i) for a signed graph without unbalanced cycles, obtained by splitting every vertex $v$ into $v^-,v^+$ joined by
an edge of label zero with end signs $-1$ at $v^-$ and $+1$ at $v^+$ and turning every arc $uv$ into an edge of the same label with end
signs $-1$ at $u^+$ and $+1$ at $v^-$; but this is no second proof, since the proof of (i) uses (ii).

\emph{Idea of the proof of (i).} Group the graphs into classes by the group, the bound $q$ on the number of
vertex-disjoint unbalanced cycles and the set $\mathcal S$ of word labels, and take a class on which the number of
deletions needed is unbounded, with $(\abs G,q,\abs{\mathcal S})$ lexicographically least. Both $\mathcal S$ and $\mathcal H$ are sums over the mate
orbits of the strong components of the double cover, so after any bounded deletion exactly one orbit generates $G$;
\cite[Theorem~1.3]{GroupIP} rules out a pair of mate components, and the orbit is a single self-mate component $\Omega_X$.
A path through these components carries many vertices whose two states communicate with $\Omega_X$; linkages between them,
rounded to paths with at most one state per vertex, yield an alternating fence anchored at these vertices. A box of
this fence, after a shift by a potential to label zero, extends every binary selection with at most $2(\abs G-1)$ ports per list to
a word of the same label, so \cref{thm:cycles:cut} gives a bounded deletion and a proper subgroup for the port walks
outside the box, which the detecting exterior walks of the box contradict. The proof is in \cref{app:words}, with the three fence steps in \cref{app:fence}.

\subsection{Cutwidth and balancing}

The \emph{cutwidth} of a graph is the least, over vertex orders, of the largest number of edges between a prefix and
its complement. The following covering lemma for pairs of intervals is used in the cutwidth bound.

\begin{lemma}[Two-interval families]\label{lem:cycles:intervals}
Let $b\ge1$, and let a finite family consist of sets each of which is the union of a nonempty interval of a linear order
$O_1$ and a nonempty interval of a disjoint linear order $O_2$. If no $b+1$ members are pairwise disjoint, then at most
$8b$ elements of $O_1\cup O_2$ meet every member.
\end{lemma}

Tardos proved the bound $2b$, and Kaiser extended it to $d$-intervals (see \cite[p.~262]{Matousek}); the weaker bound has the following short proof.

\begin{proof}
If the family is empty, the empty set meets every member. Otherwise, on each order $O_r$ keep one element of $I\cap J$
for any two intervals $I,J$ of members on $O_r$ that meet, $I=J$ included, and restrict all intervals to the kept
elements. They stay nonempty intervals of the restricted orders, which are finite; two members meet after the
restriction exactly when they met before; and kept elements meeting every restricted member meet every member. So we
may assume that $O_1$ and $O_2$ are finite.

For probability weights $w_i$ on the members $S_i$, two independent draws meet with probability at least $1/b$: merging
the weights of two intersecting members onto the better of the two does not increase this probability, and at the end
at most $b$ pairwise disjoint members carry weight, where the sum of squares is at least $1/b$. Let $f_r(j)$ be the
first element of the interval of $S_j$ on $O_r$, and $c(x)=\sum_{i:x\in S_i}w_i$. If $S_i\cap S_j\ne\emptyset$, their
intervals meet on some order $r$, and the later of the two first elements lies in both; so
$\mathbf 1\{S_i\cap S_j\neq\emptyset\}\le\sum_{r}\bigl(\mathbf 1\{f_r(j)\in S_i\}+\mathbf 1\{f_r(i)\in S_j\}\bigr)$.
Summing with weights $w_iw_j$,
\[
  \frac1b\le\sum_{i,j}w_iw_j\mathbf 1\{S_i\cap S_j\ne\emptyset\}\le2\sum_jw_j\bigl(c(f_1(j))+c(f_2(j))\bigr)\le4\max_xc(x).
\]
So for every weighting some element has coverage at least $a=1/(4b)$. By the minimax theorem for the finite game
between elements and members, some probability distribution on the elements gives every member mass at least $a$. Every member
then has mass at least $a/2$ on one of its two intervals. On each order, repeatedly choose the last element of the
earliest-ending interval of mass at least $a/2$ not yet hit. The chosen intervals on each order are disjoint and each
has mass at least $a/2$; as $O_1$ and $O_2$ together have mass $1$, at most $2/a=8b$ elements are chosen in all.
\end{proof}

\begin{lemma}[Orders along tracks]\label{lem:cycles:tracks}
Let $H$ be a finite graph whose vertices are covered by $k$ disjoint paths, the \emph{tracks}, each with a fixed
direction, and an independent set of further vertices, with no edges between different tracks. Suppose that for every
subfamily of tracks, in the subgraph induced by these tracks and all further vertices, at most $b$ vertex-disjoint
paths join a prefix of one of its tracks to the remaining suffix. Then $H$ has a vertex order in which, at every
prefix, the edges leaving the prefix are covered by at most $k(2b+1)$ vertices.
\end{lemma}

\begin{proof}
Induct on $k$; for $k=0$ the graph has no edges and every order works. Fix a track $P$ and, for each prefix length $i$ of $P$, a minimum separation $(A_i,B_i)$ of $H$ with the
prefix in $A_i$ and the suffix in $B_i$; its order $\abs{A_i\cap B_i}$ is at most $b$ by Menger's theorem for vertex sets
\cite[Theorem~3.3.1]{Diestel}. Choosing $A_i$ inclusion-minimal for $1\le i<\abs P$, submodularity of the order
makes these sets nested; put $A_0=\emptyset$ and $(A_{\abs P},B_{\abs P})=(V(H),\emptyset)$, a separation of order $0$. Order the differences
$D_i=A_i\setminus A_{i-1}$ consecutively; inside $D_i$ put first its vertices on $P$, in the order of $P$, and then its
other vertices in the order given by induction for the graph obtained by deleting $P$ (which satisfies the hypothesis
with $k-1$ tracks). Let $p_i$ be the vertex of $P$ at position $i$. A vertex of $P$ at an earlier position lies in $A_{i-1}$, so every
vertex of $P$ in $D_i$ other than $p_i$ lies in the suffix of position $i$, hence in $A_i\cap B_i$. Consider a prefix of the order ending inside $D_i$, and an edge from the prefix to a later
vertex. If the edge starts in $A_{i-1}$, it ends outside $A_{i-1}$; as no edge joins $A_{i-1}\setminus B_{i-1}$ to
$B_{i-1}\setminus A_{i-1}$, it meets $A_{i-1}\cap B_{i-1}$. If it ends outside $A_i$, it meets $A_i\cap B_i$ for the same
reason. Otherwise both ends lie in $D_i$; if one end is on $P$, that end is $p_i$ or lies in $A_i\cap B_i$, and if
neither end is on $P$, the edge leaves a prefix of the inductive order and is covered by its cover. So at most
$b+b+1+(k-1)(2b+1)=k(2b+1)$ vertices cover the crossing edges; cuts between two differences are covered by one
separator.
\end{proof}

\begin{proposition}[Cutwidth and balancing]\label{prop:cycles:balance}
Call a signed graph \emph{directed} if every edge has end signs $+1$ and $-1$; then its incidence matrix is TU.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $H$ be a signed graph with incidence matrix $P_H$ that has at most $a$ pairwise edge-disjoint words, at most $q$
vertex-disjoint unbalanced cycles, and $\norm{P_H\ones}_1\le b$. There is a computable bound $\omega=\omega(a,q,b)$ on the
cutwidth of $H$. One can delete at most $(1+2\omega)(a+q)$ vertices, or instead at most $2\omega(1+2\omega)(a+q)$ edges,
so that the double cover of the rest is acyclic and some switching makes the rest directed. An optimal order, such
deletions and the switching are found in $(2+\abs{V(H)}+\abs{E(H)})^{O(\omega+1)}$ bit operations.
\item If some $k$ edges balance a signed graph, then a set of at most $8k+64k^2$ edges, found in polynomial time,
has the property that deleting it and switching make the graph directed. Under the hypotheses of (i) this applies with
$k=2\omega(1+2\omega)(a+q)$, which gives a computable bound $c_{\mathrm{bal}}(a,q,b)$.
\end{enumerate}
\end{proposition}

A balanced signed graph switches to a directed one, so in (i) the edge bound is a value of $k$ for (ii).

\begin{proof}[Idea of the proof of (i)]
We add at most $b$ edges so that every vertex is balanced, and run along an Euler tour of each component that arrives at
and leaves every vertex with opposite end signs; a piece between two visits to a vertex is a word if both visits leave it
with the same end sign, and contains an unbalanced cycle otherwise. If the visits could not be laid out
with small cuts, recombining pieces of the tour at repeated vertices would give more than $a+b$ edge-disjoint words or more
than $q+b$ vertex-disjoint unbalanced cycles. Cutting the tour into vertex-simple tracks whose contacts are orderly, and
bounding the families of parallel chains of contacts, bounds the disjoint paths across every cut of a track, and
\cref{lem:cycles:tracks} gives the order. The deletions then hit, greedily in this order, the intervals spanned by unbalanced
cycles and by projections of cycles of the double cover. The proof is in \cref{app:balance}.
\end{proof}

\begin{proof}[Proof of (ii)]
Give the edges lengths in $[0,1]$ of least total length $T$ such that every unbalanced cycle has length at least one; this is
a linear program over the undirected double cover (each vertex has copies $(v,\pm1)$, an edge of sign $\epsilon$ joins $(u,i)$
to $(v,\epsilon i)$, and the two copies of every vertex must be at distance at least one). It has polynomial size, with a
variable for each edge length and for each distance between two copies, the triangle inequalities and distances at
most the length along each edge of the double cover; it is
solved in polynomial time, and $T\le k$. Delete the edges of
length at least $\frac18$, at most $8T$ of them. While an unbalanced cycle remains, take a ball of radius in
$[\frac14,\frac38]$ around one of its vertices, chosen so that at most $8T$ edges cross its boundary, delete these edges and set the ball aside. An edge crosses the
boundary for radii in an interval of length at most its length, so the number of crossing edges has integral at most
$T$ over $[\frac14,\frac38]$, and some radius among the finitely many breakpoints achieves at most $8T$. The ball is balanced, since a conflict would give an unbalanced closed walk of length at most
$2\cdot\frac38+\frac18<1$, and it contains at least $\frac18$ of the total length, because the cycle leaves it by an edge
shorter than $\frac18$. So there are at most $8T$ rounds, and at most $8T+64T^2\le8k+64k^2$ edges are deleted. Signs along
spanning forests then switch every remaining edge to an arc.
\end{proof}

\subsection{Algorithms on signed graphs}

The first algorithm solves binary signed flows exactly. Its certificate is what \cref{sec:potentials} uses to decompose
an optimal change.

\begin{proposition}[Binary signed flows with cut certificates]\label{prop:cycles:flows}
Given a signed graph $H$ with incidence matrix $P_H$ (columns $\epsilon_ee_u+\epsilon'_ee_v$), integral demands
$b\in\Z^{V(H)}$ and integral costs $c\in\Z^{E(H)}$, a strongly polynomial algorithm finds $y^*\in\set{0,1}^{E(H)}$
minimizing $c\T y$ subject to $P_Hy=b$, or reports that none exists. When $y^*$ exists, let $P_H^*$ and $c^*$ arise
from $P_H$ and $c$ by negating the columns and costs with $y^*_e=1$. The algorithm also returns $\varphi\in\Q^{V(H)}$,
$\rho\in\Q^{E(H)}_{\ge0}$ and a list of polynomially many pairs $(X,e)$ with $X\subseteq V(H)$ and $e\in E(X,\bar X)$,
where $\bar X=V(H)\setminus X$ and $E(X,\bar X)$ is the set of edges with exactly one end in $X$, with weights
$\alpha_{X,e}>0$, such that both $X$ and $\bar X$ contain an unbalanced cycle and
\[
    c^*=(P_H^*)\T\varphi+\rho+\sum_{(X,e)}\alpha_{X,e}\bigl(\ones_{E(X,\bar X)}-2\ones_e\bigr).
\]
\end{proposition}

Each term certifies optimality: a binary change $z$ keeps the demands if and only if $P_H^*z=0$, and then $z(E(X,\bar X))$ is
even for every $X$, so $z(E(X,\bar X))-2z_e\ge0$, and $(c^*)\T z\ge0$. The problem is a binary $b$-matching problem on a
bidirected graph, of the kind Edmonds and Johnson showed to be well solved \cite{EdmondsJohnson70};
the cut form of the certificate, with unbalanced cycles on both shores, is what we use.

\begin{proof}[Idea of the proof]
At a feasible point $y$, flipping the support of a binary vector $z$ keeps the demands exactly when $z$ is in the kernel of
the incidence matrix with the columns of the edges with $y_e=1$ negated. The cone generated by these changes is cut out by
$z\ge0$, the kernel equations, and the inequalities $z(E(X,\bar X))\ge2z_e$ for $e\in E(X,\bar X)$. This follows from Edmonds's
description of the matching polytope \cite[Theorem~(P)]{Edmonds65} applied to an auxiliary graph. Max-flow min-cut turns the
cut inequalities into a polynomial extended formulation with entries in $\set{0,\pm1}$. Tardos's algorithm \cite{Tardos}
then finds an improving change, or proves optimality, in strongly polynomial time. A Cramer's rule argument bounds the
number of improvements by $O(\abs{E(H)}^4)$. At the optimum, the dual of the extended formulation gives $\varphi$, $\rho$ and the
cuts, and cuts with a balanced shore are absorbed into $(P_H^*)\T\varphi+\rho$. The proof is in \cref{app:flows}.
\end{proof}

The next result is the signed counterpart of the packings or vertex lengths theorem in \cite[Theorem~8.1]{GroupIP},
in the form used with labels on the double cover.

\begin{proposition}[Vertex lengths or a cheap subgraph that survives deletions]\label{prop:cycles:tolls}
Fix integers $g\ge2$ and $c_{\mathrm{dl}}\ge1$, and put $c_{\mathrm{tol}}=gc_{\mathrm{dl}}+1$, $P_1=1$,
$P_s=1+3(s-1)(c_{\mathrm{dl}}+1)(P_{s-1}+2c_{\mathrm{tol}}+1)$ for $2\le s\le c_{\mathrm{dl}}+1$, $P_0=4P_{c_{\mathrm{dl}}+1}$ and
$F_0=1+3c_{\mathrm{tol}}(c_{\mathrm{dl}}+1)$. Given a finite
loopless directed multigraph on $n$ vertices with nonnegative rational arc weights $w$, a rational scale $a_0>0$ and
arc labels in an abelian group of order at most $g$ given by its table, a strongly polynomial algorithm returns
\begin{enumerate}[label=\textup{(\roman*)}]
\item rational vertex lengths $y\ge0$ with $\sum_vy_v\le P_0$ such that every simple cycle of nonzero label has length at
least one, an arc $uv$ having length $w(uv)/a_0+y_v$; or
\item a list of $P_0n$ simple cycles of nonzero label, with repetitions, each of weight less than $a_0$, every vertex
lying on at most $3n$ of them. Such a list certifies that some subgraph of weight at most $F_0a_0$ has a cycle of nonzero
label after the deletion of any $c_{\mathrm{dl}}$ vertices.
\end{enumerate}
\end{proposition}

\begin{proof}[Idea of the proof]
Multiplicative weights on the vertices either reach vertex lengths under which no cycle of nonzero label is short, or
produce many short cycles of nonzero label, each vertex on few of them. In a list of such cycles with load at most one
and large total mass, either $c_{\mathrm{dl}}+1$ of them are disjoint, or one cycle $Q_0$ meets a large mass. In the second case,
integral flows give, near each of $c_{\mathrm{dl}}+1$ parts of $Q_0$, many disjoint paths that change the label and many disjoint
paths that return. Every deletion of $c_{\mathrm{dl}}$ vertices leaves one part with a surviving path of each kind, and two closed
walks through them have different labels. The proof is in \cref{app:flows}.
\end{proof}

Finally, ordered partitions cut a few short cycles into few pieces; this replaces the cover by pairs of balls in
\cite[Lemma~9.5]{GroupIP} when the cycles may run in both directions.

\begin{lemma}[Ordered partitions]\label{lem:cycles:order}
Fix an integer $c_C\ge1$. Given a finite loopless directed multigraph with nonnegative rational lengths, one constructs, in
strongly polynomial time, a directed acyclic graph of polynomial size whose \emph{stages} carry vertex sets, from the
stage carrying all vertices to the stage carrying none, in which each transition from $X$ to $X'\subsetneq X$ emits the
\emph{piece} $X\setminus X'$ together with a \emph{center}, not necessarily in the piece, from which every vertex of
the piece has distance at most $\frac14$ in both directions in the whole graph. For every list of at most $c_C$ simple paths or cycles of total length at most $c_C$, some path
of the directed acyclic graph from start to finish orders the pieces so that every prefix of pieces is crossed by at most
$20000\,c_C^2(12+\lceil\log_2c_C\rceil)$ arc occurrences of the list, in both directions, counted with multiplicity. If the
arcs also carry labels in a finite abelian group and every simple cycle of nonzero label has length at least one, the
algorithm supplies on each piece a potential whose difference along every arc of the piece shorter than $\frac14$ is its
label.
\end{lemma}

\begin{proof}[Idea of the proof]
The directed acyclic graph does not depend on the list: its stages are all sets described by a bounded number of balls about
vertices, with radii among the distances and the multiples of a fine grid, and its transitions emit a piece of bounded
description with a center, followed by single vertices. The potentials are the labels of shortest paths from the center. For
a given list, a tree of cuts by pairs of balls, a backward ball about the tail and a forward ball about the head of a median
arc of a short segment of the list, halves the part of that segment in every cell outside the intersection of the two balls,
and the intersection is a piece. The radii are chosen so that each ball is crossed by at most $33c_C$ occurrences of the list.
After $12+\lceil\log_2c_C\rceil$ cuts per segment the remaining fragments in a cell have total length below $\frac1{1000}$, and
inside such a cell backward balls with no entrance along the remaining fragments peel off their initial subpaths together.
The proof is in \cref{app:order}.
\end{proof}

Rescaling the lengths by a factor $4$ gives the same statement with radius $\frac1{16}$, arcs shorter than $\frac1{16}$, and
lists of total length at most $c_C/4$, under the same hypothesis on cycles of nonzero label.

\section{Transversals for polynomial tests in several characteristics}\label{sec:transv}

This section proves that positive sets of a supermodular function which fail one of several polynomial tests over
different prime fields have a transversal of bounded size, and expresses equations in a finite abelian group by such
tests. \Cref{sec:stable} uses both to block profitable changes by few elements.

Throughout, $E$ is a finite set, $\mathcal L\subseteq2^E$ is a \emph{ring family} (closed under union and
intersection) containing $\emptyset$, and $\mathfrak F\colon\mathcal L\to\R$ (denoted by $F$ in \cite{CongruencySFM}) is \emph{supermodular}, $\mathfrak F(X)+\mathfrak F(Y)\le \mathfrak F(X\cup Y)+\mathfrak F(X\cap Y)$, with
$\mathfrak F(\emptyset)=0$. A set $X\in\mathcal L$ is \emph{positive} if $\mathfrak F(X)>0$. A \emph{transversal} meets every positive set;
$\tau(\mathfrak F)$ is the least size of one. Polynomials are evaluated on membership bits $x_e=\mathbf 1\{e\in X\}$, and a
polynomial \emph{passes} at $X$ if it is nonzero there.

\begin{theorem}[Transversals for polynomial tests]\label{thm:transv:main}
Fix distinct primes $p_1,\dots,p_r$ and integers $d_1,\dots,d_r\ge0$. For each $i$ let $P_i$ be a polynomial over $\F_{p_i}$
of degree at most $d_i$ that passes at $\emptyset$. If at every positive set some $P_i$ vanishes, then $\tau(\mathfrak F)$ is bounded
by a number depending only on $p_1,\dots,p_r$ and $d_1,\dots,d_r$.
\end{theorem}

\Cref{app:transv} obtains the bound by induction on the number of fields and the degree; we use only that it is a constant.

\begin{lemma}[One polynomial test]\label{lem:transv:one}
If a polynomial $P$ over a field passes at $\emptyset$ and vanishes at every positive set, then $\tau(\mathfrak F)\le\deg P$. In
particular, if $f$ over $\F_p$ has $f(\emptyset)=0$ and degree at most $d$, and $\mathfrak F\le0$ wherever $f=0$, then $\tau(\mathfrak F)\le(p-1)d$.
\end{lemma}

\begin{proof}
Let $\mathcal F$ be the family of inclusion-minimal positive sets; a transversal of
$\mathcal F$ meets every positive set. Put $\Psi(z)=P(\ones-z)/P(0)$, so that $\Psi(z(X))=P(X)/P(\emptyset)$ with
$z_v(X)=\mathbf 1\{v\notin X\}$, and $\deg\Psi=\deg P$. Then $\Psi(z(\emptyset))=1$. For nonempty
$\mathcal F'\subseteq\mathcal F$ the union $\bigcup\mathcal F'$ lies in $\mathcal L$ and is positive by
\cite[Lemma~3.1]{CongruencySFM}, so $\Psi(z(\bigcup\mathcal F'))=0$. Hence \cite[Lemma~4.2]{CongruencySFM} gives a
transversal of $\mathcal F$ of size at most $\deg P$. For the second assertion take $P=1-f^{p-1}$, which is $1$ at
$\emptyset$ and $0$ wherever $f\ne0$, by Fermat's little theorem.
\end{proof}

The next lemma turns an equation in a finite abelian group into one test per prime.

\begin{lemma}[Group equations as polynomial tests]\label{lem:transv:indicator}
Let $G$ be a finite abelian group, let $\rho\in G$, and let $\gamma=\sum_{j=1}^n\gamma_j$ with
$\gamma_j\colon\mathcal L\to G$. Suppose that for every $j$, every $\theta\in G$ and every prime $p$ dividing $\abs G$, some
polynomial over $\F_p$ of degree at most $t$ equals the indicator $[\gamma_j(S)=\theta]$ on $\mathcal L$. Then for every prime
power $p^e$ exactly dividing $\abs G$ there is a polynomial $I_p$ over $\F_p$, with values in $\set{0,1}$ on $\mathcal L$ and of
degree at most $t\abs G(p^e-1)$, such that $\gamma(S)=\rho$ if and only if $I_p(S)=1$ for every $p$. Consequently, if
$\gamma(\emptyset)=\rho$ and $\mathfrak F\le0$ wherever $\gamma=\rho$, then $\tau(\mathfrak F)=0$ when $\abs G=1$ and $\tau(\mathfrak F)\le t\abs G(p^e-1)$ when
$\abs G=p^e$.
\end{lemma}

\begin{proof}
Write $G=\bigoplus_pG_p$ with $G_p$ the Sylow $p$-subgroup, of exponent dividing $p^e$, and $\operatorname{pr}_p$ for
the projection. Then $\gamma=\rho$ if and only if $\operatorname{pr}_p(\gamma)=\operatorname{pr}_p(\rho)$ for every $p$. Fix
$p$ and let $n_\theta(S)$ be the number of $j$ with $\gamma_j(S)=\theta$. Since $p^e\operatorname{pr}_p(\theta)=0$,
\[
  \operatorname{pr}_p(\gamma(S))=\sum_{\theta\in G}\bigl(n_\theta(S)\bmod p^e\bigr)\,\operatorname{pr}_p(\theta),
\]
so $\operatorname{pr}_p(\gamma)$ is determined by the base-$p$ digits $b_{\theta,i}(S)$, $0\le i<e$, of the numbers
$n_\theta(S)$. By Lucas's theorem \cite[Section~XXI]{Lucas1878}, $b_{\theta,i}\equiv\binom{n_\theta}{p^i}\pmod p$,
and $\binom{n_\theta}{p^i}$ is the coefficient of $\varsigma^{p^i}$ in $\prod_j(1+u_{j\theta}\varsigma)=(1+\varsigma)^{n_\theta}$,
where $u_{j\theta}$ is the polynomial representing $[\gamma_j=\theta]$. That coefficient is the elementary symmetric
polynomial of degree $p^i$ in the $u_{j\theta}$, of degree at most $tp^i$. Let $\mathcal A$ be the set of digit tables
$(a_{\theta,i})$ for which $\sum_\theta(\sum_ia_{\theta,i}p^i)\operatorname{pr}_p(\theta)=\operatorname{pr}_p(\rho)$, and put
\[
  I_p=\sum_{a\in\mathcal A}\ \prod_{\theta\in G}\prod_{i<e}\Bigl(1-\bigl(b_{\theta,i}-a_{\theta,i}\bigr)^{p-1}\Bigr).
\]
Each factor is the indicator of $b_{\theta,i}=a_{\theta,i}$, so at most one product is nonzero and $I_p\in\set{0,1}$ is the
indicator of $\operatorname{pr}_p(\gamma)=\operatorname{pr}_p(\rho)$. Its degree is at most $\sum_\theta\sum_{i<e}(p-1)tp^i=t\abs G(p^e-1)$. If $\abs G=1$ there
is nothing to test, and no set is positive. If $\abs G=p^e$, apply \cref{lem:transv:one} to $I_p$.
\end{proof}

For one term per element, $E=\set{1,\dots,n}$ and $\gamma_j(S)=a_j\mathbf 1\{j\in S\}$, we may take $t=1$, and for $\abs G=p^e$ the second
assertion gives the bound $\abs G(p^e-1)$. For groups of prime-power order the exact bound is smaller.
By \cite[Proposition~4.1]{CongruencySFM}, it is $h^*(G)=\sum_i(p^{a_i}-1)\le\abs G-1$ for
$G=\bigoplus_i\Z/p^{a_i}\Z$. The lemma trades the exact
constant for arbitrary terms $\gamma_j$.

\subsection{Two lemmas on the Boolean cube}

The proof of \cref{thm:transv:main} combines tests over different fields through two properties of polynomials on the Boolean
cube.

\begin{lemma}[Common values on the cube]\label{lem:transv:common}
Fix primes $p_1,\dots,p_r$, not necessarily distinct, and integers $d_0,k\ge0$. Put $s_0=1$ and
$s_j=s_{j-1}\bigl(1+(p_j-1)kd_0(1+s_{j-1})^{d_0}\bigr)$. For $n\ge s_r$, let $f_{j,\ell}\in\F_{p_j}[x_1,\dots,x_n]$, for
$1\le j\le r$ and $1\le\ell\le k_j\le k$, have degree at most $d_0$. Then some nonzero $x\in\set{0,1}^n$ has
$f_{j,\ell}(x)=f_{j,\ell}(0)$ for all $j,\ell$.
\end{lemma}

\begin{proof}
Induct on $r$; for $r=0$ any unit vector will do. Let $p=p_r$, $t=s_{r-1}$ and $B=s_r/t$, and split $tB$ coordinates into
pools $U_1,\dots,U_t$ of size $B$, the other coordinates fixed to zero. We choose nonempty $S_i\subseteq U_i$ in turn so
that every $f_{r,\ell}$ takes the value $f_{r,\ell}(0)$ at every $x(y)=\sum_{u\le i}y_u\ones_{S_u}$, $y\in\set{0,1}^i$. If
$d_0=0$ take $S_i=U_i$. Otherwise, for each $y'\in\set{0,1}^{i-1}$ of weight less than $d_0$ (at most $(1+t)^{d_0}$ of
them) and each $\ell$, put $h_{\ell,y'}(u)=f_{r,\ell}(x(y')+u)$ on $\set{0,1}^{U_i}$, and
\[
  P(u)=\prod_{\ell,y'}\Bigl(1-\bigl(h_{\ell,y'}(u)-h_{\ell,y'}(0)\bigr)^{p-1}\Bigr),
\]
of degree at most $k(1+t)^{d_0}(p-1)d_0=B-1$ and with $P(0)=1$. A multilinear polynomial vanishing at every nonzero point of
$\set{0,1}^{B}$ and equal to $1$ at $0$ is $\prod_v(1-u_v)$, of degree $B$; so $P(\ones_{S_i})\ne0$ for some nonempty
$S_i$. Now $y\mapsto f_{r,\ell}(x(y))$ has a multilinear representative of degree at most $d_0$ which equals
$f_{r,\ell}(0)$ at all points of weight at most $d_0$, hence everywhere (its coefficients vanish by induction on the
support). Finally the polynomials $f_{j,\ell}(\sum_iy_i\ones_{S_i})$, $j<r$, have degree at most $d_0$ in $y$, and the
induction hypothesis on $t=s_{r-1}$ coordinates gives a nonzero $y$; disjointness of the $S_i$ makes $x(y)\ne0$.
\end{proof}

\begin{lemma}[Multilinear forms against a test in another characteristic]\label{lem:transv:tensor}
Let $p$ be a prime, let $d\ge1$ and $d_P\ge0$ be integers, and let $A$ be a $d$-linear form over $\F_p$ on $d$ Boolean
vectors of length $s$ with $A(e_i,\dots,e_i)\ne0$ for every $i$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $p'\ne p$ be a prime and let $P$ be a polynomial over $\F_{p'}$ of degree at most $d_P$ in the $ds$ input
bits with $P(0)\ne0$. If $s\ge[16(d_P+1)]^d$, some Boolean input makes both $A$ and $P$ nonzero.
\item \emph{Several primes.} Let $p_2,\dots,p_r$, $r\ge2$, be distinct primes other than $p$, and for $2\le j\le r$ let
$P_j$ be a polynomial over $\F_{p_j}$ of degree at most $d_P$ in the $ds$ input bits with $P_j(0)\ne0$. Put
$\hat S_2=[16(d_P+1)]^d$ and, for $3\le j\le r$,
\[
  \hat S_j=\hat S_{j-1}\,[16(\hat d_j+1)]^d,\qquad \hat d_j=(p_j-1)\,d_P\,(1+d\hat S_{j-1})^{d_P}.
\]
If $s\ge\hat S_r$, some Boolean input makes $A$ and all $P_j$ nonzero.
\end{enumerate}
\end{lemma}

\begin{proof}[Idea of the proof]
Part (i) is the case $r=2$ of part (ii). For (i) and $d=1$, a primitive $p$-th root of unity $\omega$ in an extension of $\F_{p'}$ turns the condition $\sum_ia_ix_i\ne0$ into
$\omega^{\sum_ia_ix_i}\ne1$. If $P$ vanished wherever the linear form does not, then multiplying $P$ by the product of the
functions $1+(\omega^{a_i}-1)x_i$ would leave it unchanged, which degree counting rules out once $s>2d_P$. For $d>1$,
suppose that $P$ vanishes wherever $A$ is nonzero. Then the matrix $A(e_j,e_i,\dots,e_i)$ sends every Boolean input $x$ with
$P(x,0,\dots,0)\ne0$, a set of density at least $2^{-d_P}$, to a vector of small weight. A count of disjoint sets of
$d_P+2$ independent rows, against the density of nonzero points of a polynomial of degree $d_P$, leaves a part of rank at
most $d_P+1$, on which a linear functional reduces the problem to $d=1$. The proof, with the recursion $t_1=2d_P+1$,
$t_d=1+(d_P+2)(3t_{d-1}+2d_P)\le16(d_P+1)t_{d-1}$, is in \cref{app:tensor}. Part (ii) follows from (i) by
induction on $r$: the coordinates are split into $\hat S_{r-1}$ pools, and in each pool (i) gives one vector per input slot, on which $A$ is
nonzero, such that $P_r$ keeps its value at zero for every choice of switches turning these vectors on or off,
independently in each input slot of each pool chosen so far; on these choices $A$ is a $d$-linear form with nonzero diagonal on $\hat S_{r-1}$ coordinates, to which the induction
applies. \Cref{app:tensor} proves (ii) with the smaller thresholds of \cref{lem:app-tensor:fields}; the proof of
\cref{thm:transv:main} uses \cref{lem:app-tensor:fields} itself.
\end{proof}

\subsection{Idea of the proof of the transversal theorem}

The proof of \cref{thm:transv:main} is in \cref{app:transv}. It inducts on the number of fields. Singling out one prime $p$, the
polynomial $a=1-P_1^{\,p-1}$ vanishes at $\emptyset$ and equals one at every positive set that passes the other tests, and we bound
$\tau$ by induction on the degree of such an $a$. The minimal positive sets and the classes of vertices lying in the same minimal
positive sets give, by \cref{lem:transv:common}, a large set $B$ with $a(B)=0$ that passes the other tests. Inside it
lie \emph{parts}: disjoint sets on which the top-degree part of $a$, a multilinear form, is nonzero and from which
subsets can be removed at bounded loss of $\mathfrak F$. A deletion of least maximum of $\mathfrak F$ and a submodular
cost on removals let the parts shrink while the form stays nonzero (\cref{lem:app-transv:protect}), so that parts can be
accumulated. Removing subsets of many parts then gives a cube of
positive sets passing the other tests, by \cref{lem:transv:common} and \cref{lem:app-tensor:fields}, the sharper form of \cref{lem:transv:tensor} (for two or more fields), on which the alternating sum of $a$ is a nonzero
value of the form, although $a$ equals one at every corner.

\paragraph{Scope.} For one group equation with additive labels over a finite abelian group, Bodine and Kerger
prove $\tau\le12(\abs G-1)$ \cite[Theorem~1.2]{CongruencySFM}, with the exact bound $h^*(G)$ when $\abs G$ is a prime power
\cite[Proposition~4.1]{CongruencySFM}. They also prove a transversal bound for tables of labels under the uncrossing condition
of \cite[Theorem~6.1 and (6.1)]{CongruencySFM}. A sum of $\nu$-ary terms (terms that depend on the membership of at most $\nu$ elements) with values in $G$ is in general neither additive nor
uncrossing; by \cref{lem:transv:indicator} it is covered by \cref{thm:transv:main}, with tests over the distinct primes
dividing $\abs G$.


\section{Stable sets and two-variable systems with group-valued tables}\label{sec:stable}

This section proves listing theorems for stable sets and for systems with two variables per inequality whose
signed graph has few disjoint unbalanced cycles; \cref{sec:potentials} uses them to optimize potentials with
tables.

The labels in this section are more general than the linear labels $\gamma\T x$ of \cite{CongruencySFM,GroupIP}. For a
finite set $E$ we identify a subset $X\subseteq E$ with its indicator vector. A \emph{term of arity at most
$\nu$} is a function $f\colon 2^E\to G$ to an abelian group whose value depends only on the membership of at most
$\nu$ specified elements. A \emph{sum of $\nu$-ary terms} is a finite sum $\psi=\sum_jf_j$ of such terms. Linear
labels are sums of $1$-ary terms.

\subsection{Blocking by few elements}

\begin{lemma}[Blocking positive sets by few elements]\label{lem:stable:block}
For all integers $g,\nu\ge1$ there is an integer $c_*(g,\nu)$ with the following property. Let $E$ be a finite set,
let $\mathcal L\subseteq2^E$ be closed under union and intersection with $\emptyset\in\mathcal L$, and let
$\mathfrak F\colon\mathcal L\to\R$ be supermodular with $\mathfrak F(\emptyset)=0$. Let $\psi$ be a sum of $\nu$-ary terms with
values in an abelian group $G$ of order at most $g$. If $\psi(X)\ne\psi(\emptyset)$ for every
$X\in\mathcal L$ with $\mathfrak F(X)>0$, then a set of at most $c_*(g,\nu)$ elements meets every $X\in\mathcal L$ with
$\mathfrak F(X)>0$. In particular, if $\psi(X)\ne\psi(\emptyset)$ for every nonempty $X\subseteq E$, then
$|E|\le c_*(g,\nu)$.
\end{lemma}

\begin{proof}
If $|G|=1$, no set is positive and the empty set will do. Let $|G|\ge2$. For a term $f_j$ and a value
$a\in G$, the indicator of $f_j(X)=a$ is the sum, over the patterns on the at most $\nu$ elements read by $f_j$
at which $f_j$ takes the value $a$, of the products of the bits and complemented bits $1-x_e$ that describe the
pattern. It is a polynomial with integer coefficients of degree at most $\nu$ and values in $\set{0,1}$, so it
represents the indicator over every prime field. By \cref{lem:transv:indicator}, applied to
the terms of $\psi$ and the target $\psi(\emptyset)$, the equation $\psi(X)=\psi(\emptyset)$ holds exactly when, for each
prime power $\varpi^e$ exactly dividing $|G|$, a $\set{0,1}$-valued polynomial $I_\varpi$ over $\F_\varpi$ of
degree at most $\nu|G|(\varpi^e-1)$ takes the value one. All of them take the value one at $\emptyset$. By
hypothesis, at every $X\in\mathcal L$ with $\mathfrak F(X)>0$ some $I_\varpi$ vanishes. The primes dividing $|G|$ are
distinct, so \cref{thm:transv:main} gives a set meeting every such $X$ whose size is bounded in terms of these
primes and degrees, that is, in terms of $|G|$ and $\nu$. Let $c_*(g,\nu)$ be the largest of $1$ and these bounds
over the orders $2\le|G|\le g$. For the last assertion take $\mathcal L=2^E$ and $\mathfrak F(X)=|X|$, which is modular: every singleton
is positive, so a set meeting all of them contains $E$.
\end{proof}

The last assertion bounds the number of independent switches that each change a label; it is used to combine
components and exceptional tables below.

\subsection{Stable sets at bounded odd cycle packing}

For a graph $H$ and vertex weights $w$ write $\alpha_w(H)$ for the largest weight of a stable set. Fiorini,
Joret, Weltge, and Yuditsky \cite[Theorem~2]{FJWY} solve the weighted stable set problem in strongly polynomial
time on graphs without $q+1$ vertex-disjoint odd cycles, for every fixed $q$. Earlier, Conforti, Fiorini, Huynh,
Joret, and Weltge \cite[Theorem~1.2]{CFHJW} treated those of them that embed in a surface of
bounded Euler genus. We need a version that also returns a sparse
fractional packing of odd cycles certifying the gap between $w(V(H))$ and $2\alpha_w(H)$, and we include a
self-contained proof.

\begin{theorem}[Stable sets with a packing certificate]\label{thm:stable:packing}
Fix an integer $q\ge1$. Given a graph $H$ with no $q+1$ vertex-disjoint odd cycles and integral vertex weights
$w$, a maximum-weight stable set $S$ can be found in strongly polynomial time. If moreover $w>0$ and nonnegative
rational edge masses $\omega$ with $\sum_{e\ni i}\omega_e=w_i$ for every vertex $i$ are given, the algorithm
also returns nonnegative rational coefficients on at most $|V(H)|$ edges and odd cycles in total, such that the
coefficients of the sets containing $i$ sum to $w_i$ for every $i$, and the total coefficient $\theta$ of the
odd cycles satisfies
\begin{equation}\label{eq:stable:cert}
  w(V(H))-2w(S)\le16q\theta .
\end{equation}
\end{theorem}

The algorithm branches on an odd cycle that an optimum stable set nearly alternates on. The certificate
\eqref{eq:stable:cert} is what finds such a cycle, and \cref{thm:stable:lists} uses it again in a priced form.

\begin{proof}
Write $n=|V(H)|$. For positive weights saturated by edge masses consider the linear program
\begin{equation}\label{eq:stable:lp}
  \theta=\max\sum_Ct_C\quad\text{subject to}\quad
  \sum_{C\ni i}t_C+\sum_{e\ni i}z_e=w_i\ \ (i\in V(H)),\qquad t,z\ge0,
\end{equation}
where $C$ runs over the odd cycles and containment means vertex membership. It is feasible ($z=\omega$, $t=0$).
Its dual minimizes $w\T a$ over prices $a\in\R^{V(H)}$ with $a_i+a_j\ge0$ on every edge $ij$ and
$\sum_{i\in C}a_i\ge1$ on every odd cycle $C$.

\begin{stepclaim}\label{clm:stable:carve}
If $w>0$ is saturated by edge masses $\omega$ and $H$ has at most $q_1$ vertex-disjoint odd cycles, then
$w(V(H))-2\alpha_w(H)\le16q_1\theta$.
\end{stepclaim}

\begin{proof}
Fix a feasible dual $a$ and give the edge $ij$ the length $\operatorname{len}_{ij}=a_i+a_j\ge0$; an odd cycle $C$ then has
length $2\sum_{i\in C}a_i\ge2$. We construct a random stable set in stages (\cref{fig:stable:carve}). Start
with all vertices active. If the active graph has an odd cycle, choose one of least length $\varrho$; every odd
closed walk of the active graph has length at least $\varrho$, since it contains an odd cycle. Cut the cycle by
arclength into four half-open quarters and choose a center $o$ in each occupied quarter, so that every vertex of the
cycle is within $\varrho/4$ of a center. Draw independent radii $\rho_o$ uniformly from $(\varrho/4,\varrho/2)$ and let
$d_o$ be the distance in the active graph. \emph{Mark} $i$ if $|d_o(i)-\rho_o|\le|a_i|$ for some center $o$, and let
$B_o=\{i:d_o(i)<\rho_o\}$.

If $ij$ is an edge with both ends unmarked, then $i$ and $j$ lie in the same balls: otherwise
$|d_o(i)-d_o(j)|>|a_i|+|a_j|\ge\operatorname{len}_{ij}$ for some $o$, contradicting the triangle inequality. So each
component of unmarked vertices inside $\bigcup_oB_o$ lies in a single ball $B_o$. Color it by the parity of
the number of edges of a fixed shortest path to $o$. For an edge $ij$ of the component the two paths and the
edge form a closed walk of length less than $2\rho_o-|a_i|-|a_j|+\operatorname{len}_{ij}\le2\rho_o<\varrho$, which is therefore even,
so the colors of $i$ and $j$ differ. Select the heavier color class of each such component, and every marked
vertex with $a_i<0$. Vertices of negative price are pairwise nonadjacent, and if $a_i<0$ and $ij$ is an
active edge then $|d_o(i)-d_o(j)|\le a_j-|a_i|$, so whenever $i$ is marked so is $j$. Now delete all marked
vertices and all unmarked vertices in the balls. The selected vertices are stable and have no active
neighbor, and the whole chosen cycle is deleted. Repeat. There are at most $q_1$ stages, since the chosen cycles
are disjoint, and the remaining graph is bipartite; select the heavier color class of each of its components.

Put $b_i=-1$ for a marked vertex with $a_i<0$, $b_i=1$ for any other marked vertex, and $b_i=0$ otherwise.
The selected set contains every vertex with $b_i=-1$ and at least half the weight of the vertices with
$b_i=0$, so
\[
 w(V(H))-2\alpha_w(H)\le\sum_iw_ib_i=\sum_{ij}\omega_{ij}(b_i+b_j).
\]
In one stage an active vertex with $a_i\ge0$ is marked with probability at most $4\cdot2a_i/(\varrho/4)\le16a_i$,
so $\mathbb E[b_i+b_j]\le16q_1\operatorname{len}_{ij}$ when $a_i,a_j\ge0$. If $a_i<0\le a_j$, then $b_i+b_j$ is at most the
indicator that some stage marks $j$ but not $i$ while both are active: two unmarked ends stay or leave together,
a marked $i$ forces a marked $j$ with cancelling signs, and $b_i\le0$. For each center the radii marking $j$ but
not $i$ form a set of length at most $2(a_j-|a_i|)=2\operatorname{len}_{ij}$, so this probability is again at most
$16q_1\operatorname{len}_{ij}$. Taking expectations, $w(V(H))-2\alpha_w(H)\le16q_1\sum_{ij}\omega_{ij}\operatorname{len}_{ij}=16q_1\,w\T a$, and
an optimal dual gives $w\T a=\theta$ by linear programming duality.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.95,every node/.style={font=\small}]
  \foreach \a in {0,40,...,320} \fill (\a:1.6) circle (1.4pt);
  \draw[thick] (0,0) circle (1.6);
  \foreach \a/\l in {0/o_1,80/o_2,160/o_3,280/o_4}{
     \fill (\a:1.6) circle (2.4pt);
     \node at (\a:2.05) {$\l$};}
  \draw[dashed,gray] (0:1.6) circle (1.05);
  \draw[dashed,gray] (80:1.6) circle (0.95);
  \draw[dashed,gray] (160:1.6) circle (1.15);
  \draw[dashed,gray] (280:1.6) circle (1.0);
  \node[align=left,anchor=west] at (3.1,0.3) {solid: a shortest odd cycle, length $\varrho$};
  \node[align=left,anchor=west] at (3.1,-0.3) {dashed: balls of radius $\rho_o\in(\varrho/4,\varrho/2)$};
\end{tikzpicture}
\caption{One stage of the rounding in \cref{clm:stable:carve}. One center is taken in each occupied quarter of
a shortest odd cycle, so the random balls cover the cycle. Two shortest paths from a center and an edge between
unmarked vertices of its ball form a closed walk shorter than $\varrho$, hence even, so the unmarked vertices of each
ball are two-colored by the parity of the number of edges of a shortest path to the center. Vertices within $|a_i|$
of a ball boundary are marked, where $a$ is the dual price.}
\label{fig:stable:carve}
\end{figure}

\emph{Solving \eqref{eq:stable:lp}.} If $n=0$ the packing is empty. For each root vertex $i_0$ build a layered directed
graph $\Gamma_{i_0}$ on the copies $(i,l)$, $i\in V(H)$, $0\le l\le n$, with an arc from $(i,l)$ to $(j,l+1)$ and one from $(j,l)$ to
$(i,l+1)$ for every edge $ij$ of $H$ and every $l<n$, and an arc from every copy $(i_0,l)$ with $l$ odd to a private sink
$s_{i_0}$. A flow $\chi_{i_0}\ge0$ on $\Gamma_{i_0}$ sends value $f_{i_0}$ from $(i_0,0)$ to $s_{i_0}$ and is conserved at all other copies. A
traversal of an arc between copies of $i$ and $j$ charges half of its flow to $i$ and half to $j$, and a filler
$z_e\ge0$ on an edge $e$ charges its value to both ends. The linear program maximizes $\sum_{i_0}f_{i_0}$ subject to these
conservation constraints and to the condition that the total charge at every vertex $i$, over all roots, equals
$w_i$. Its entries lie in $\{0,\pm1,\pm\tfrac12\}$ and its size is polynomial in $n$.

Its value is $\theta$. An odd cycle $C$ with coefficient $t_C$, rooted at one of its vertices $i_0$, lifts to a path of
$|C|\le n$ traversals in $\Gamma_{i_0}$ from $(i_0,0)$ to an odd copy of $i_0$ carrying $t_C$, which charges exactly $t_C$ to each
vertex of $C$. Conversely, decompose each $\chi_{i_0}$ into paths from $(i_0,0)$ to $s_{i_0}$ (the graph $\Gamma_{i_0}$ is acyclic). Each
path projects to a closed walk of odd length in $H$ through $i_0$; splitting it at repeated vertices yields at least one
simple odd cycle, and we keep one such cycle with coefficient the path flow $f$. Each remaining traversal of the walk
charges $f/2$ to each of its ends, and it becomes a filler of value $f/2$ on its edge. Charges are preserved, so this is a
feasible point of \eqref{eq:stable:lp} of value $\sum_{i_0}f_{i_0}$. Solving the explicit program by \cite[Lemma~2.1]{GroupIP} and
extracting the cycles gives polynomially many odd cycles on which \eqref{eq:stable:lp} attains $\theta$; an optimal
vertex of \eqref{eq:stable:lp} restricted to these cycles and the edges has at most $n$ positive coefficients on
cycles and edges together, since the program has $n$ equations.

\emph{The algorithm.} We compute $\alpha_w$ on induced subgraphs with at most $q_1$ vertex-disjoint odd cycles by
induction on $q_1$, starting with $q_1=q$. Discard vertices of nonpositive weight and take all isolated vertices.
Solve the fractional stable set program $\max\{w\T x:x\ge0,\ x_i+x_j\le1\ (ij\in E(H))\}$ and its dual
$\min\{\sum_ey_e:y\ge0,\ \sum_{e\ni i}y_e\ge w_i\}$. Let $I=\{x=1\}$, $X_0=\{x=0\}$ and let $H'$ be the graph
induced by the fractional vertices. By complementary slackness every edge with $y_e>0$ at a vertex of $X_0$
leads to $I$ and every vertex of $I$ is saturated, so a stable set $T$ satisfies $w(T\cap
X_0)\le w(I\setminus T)$; hence $\alpha_w(H)=w(I)+\alpha_w(H')$. This persistence is the theorem of Nemhauser
and Trotter \cite[Theorem~2]{NemhauserTrotter}, stated there for optima with entries in $\set{0,\frac12,1}$; we
have included its short proof.
Complementary slackness also shows that $y$ restricted to $E(H')$ saturates $w$ on $V(H')$, so the
certificate applies to $H'$. If $\theta=0$, \cref{clm:stable:carve} gives $\alpha_w(H')\ge w(V(H'))/2$, and
the saturating masses give the reverse inequality. If $\theta>0$, fix an optimum stable set $T$ of $H'$. An
odd cycle $C$ has exactly $m_C(T)=|V(C)|-2|T\cap V(C)|$ edges disjoint from $T$, so the packing equations and
\cref{clm:stable:carve} give
\[
 \sum_Ct_Cm_C(T)+2\sum_{e\cap T=\emptyset}z_e=w(V(H'))-2w(T)\le16q_1\sum_Ct_C ,
\]
and some listed cycle with $t_C>0$ has at most $16q_1$ edges disjoint from $T$. Enumerate the listed cycles and
the sets of at most $16q_1$ of their edges as the edges disjoint from $T$; this determines $T\cap V(C)$ up to two
choices. For each consistent pattern $A=T\cap V(C)$, delete $V(C)$ and the neighbors of $A$; the remaining
graph has at most $q_1-1$ vertex-disjoint odd cycles, and we recurse and add $w(A)$. The largest branch value is
$\alpha_w(H')$. The recursion has depth at most $q$ and polynomially many branches per level, and every linear
program has entries in $\{0,\pm1,\pm\frac12\}$, so the algorithm is strongly polynomial
\cite[Lemma~2.1]{GroupIP}. An optimum set is recovered by deleting vertices one at a time whenever the value
does not drop, and the certificate is the packing computed for $H$ itself.
\end{proof}

\subsection{One list of stable sets for all group-valued labels}

\begin{theorem}[Simultaneous lists of stable sets]\label{thm:stable:lists}
Fix integers $q\ge0$ and $g,\nu\ge1$. There is a deterministic strongly polynomial algorithm that, given a graph
$H$ with at most $q$ vertex-disjoint odd cycles and integral vertex profits $p$, lists polynomially many stable
sets with the following property. For every abelian group $G$ of order at most $g$, every sum $\psi$ of
$\nu$-ary terms on $V(H)$ with values in $G$, and every $r\in G$, if some stable set $X$ has $\psi(X)=r$, then
the list contains a stable set maximizing $p$ among all such sets. In particular, given $G$ by its addition
table, the terms by their values and the target $r$, one finds an optimum or reports infeasibility in strongly
polynomial time.
\end{theorem}

In the proof (\cref{app:stable:lists}), let $Y$ be the unknown optimum for one target. By \cref{lem:stable:block}, among the changes from $Y$ toward any other
stable set, a bounded number of pinned elements blocks every profitable change. We merge these local blocking
sets into one bounded set $J$ of priced vertices, chosen with the scaling device of
\cite[Lemma~3.2]{CongruencySFM}. Either fixing the bits of $Y$ on $J$ recovers $Y$, or the fractional stable
set relaxation gains at least twice as much over $Y$ as the best stable set does; the certificate of
\cref{thm:stable:packing} then exposes an odd cycle on which $Y$ nearly alternates, and we branch on it.

\subsection{Two variables per inequality}

A \emph{reading} is a linear form $\pm x_i$ or $\epsilon_1x_i+\epsilon_2x_j$ with $i\ne j$ and
$\epsilon_1,\epsilon_2\in\{1,-1\}$. The constraint matrix of a system of upper bounds on readings has at most two nonzero entries $\pm1$ in every row;
its transpose is the constraint matrix of a matching problem in the sense of Edmonds and Johnson, a class they showed
to be well solved \cite{EdmondsJohnson70}.
Its \emph{signed graph} has a vertex per variable and an edge of sign $-\epsilon_1\epsilon_2$ for each reading
$\epsilon_1x_i+\epsilon_2x_j$; as in \cref{sec:cycles}, a cycle is \emph{unbalanced} if the product of its edge signs is $-1$,
and digons count as cycles.

\begin{theorem}[Two-variable systems with group-valued labels]\label{thm:stable:pairs}
Fix integers $q\ge0$ and $g,\nu\ge1$. Consider integral upper bounds on readings defining a bounded polyhedron
$\mathcal Q\subseteq\R^n$, in whose signed graph every component has at most $q$ vertex-disjoint unbalanced cycles,
and integral profits $c\in\Z^n$. Designate some readings as \emph{two-sided} by giving both an upper and a lower
bound on each, and let $\Xi$ be the sum of their widths. There is a deterministic algorithm that lists integral points
of $\mathcal Q$, using a number of operations polynomial in $n$, the number of readings and $\Xi$, such that for every
abelian group $G$ of order at most $g$, every $\gamma\in G^n$, every family of functions $f_j$ each depending on at
most $\nu$ two-sided readings, and every value $r$ of the label $\gamma\T x+\sum_jf_j(x)$ attained on
$\mathcal Q\cap\Z^n$, the list contains a maximizer of $c\T x$ among the integral points of $\mathcal Q$ of label $r$.
\end{theorem}

When $\Xi$ is polynomial in the dimensions, for example when every two-sided reading has range $\{0,1\}$, the
algorithm is strongly polynomial. Fiorini, Joret, Weltge, and Yuditsky \cite[Theorem~1]{FJWY} solve integer programs
with two nonzeros per row and bounded subdeterminants in strongly polynomial time, by a reduction to stable sets;
\cref{thm:stable:pairs} adds group-valued labels and lists that serve all of them at once. Points with entries in
multiples of $\frac12$ are also the starting point of the approximation algorithms of Hochbaum, Megiddo, Naor, and
Tamir \cite{HochbaumMegiddo} for integer programs with two variables per inequality.

The proof (\cref{app:stable:pairs}) first shows by a prefix-sum argument that every query has an optimum within
distance $\Xi+g$ of a vertex $x^*$ of $\mathcal Q$ maximizing $c$, so we may clip the system to that box. In the clipped
system, at the optimum $x$ for a query, the point $z$ maximizing a generic profit within distance $\frac12$ of
$x$ is reached from $x$ by half-steps. The profitable feasible flips from $x$ form a ring family on which the
label changes, so by \cref{lem:stable:block} at most $c_*(g,2\nu)$ of the half bounds suffice to cut $z$ back to
$x$. After guessing these bounds, linear programming leaves a binary rounding choice per variable, and the
legal roundings are the stable sets of a graph whose odd cycles project to unbalanced cycles of the signed
graph; \cref{thm:stable:lists} lists them. Components are combined with the last clause of
\cref{lem:stable:block}: an optimum differs from the best unlabeled point on at most $c_*(g,2\nu)$ components.

\section{Potentials and balances with tables on signed graphs}\label{sec:potentials}

This section extends two optimization results for tables, one over potentials
\cite[Theorem~6.1]{GroupIP} and one over flows \cite[Theorem~9.1]{GroupIP}, from directed graphs to signed graphs
with few disjoint unbalanced cycles; \cref{sec:boxproof} combines the block tables of a signed-graphic space with
them. Tables are as in \cref{sec:three} and \cite[Section~3]{GroupIP}, except that here their finite costs are
integral: a table $C$ gives integral
costs $C(\xi,a)$, possibly infinite, at traces $\xi\in\Z^3$ with $\xi_1+\xi_2+\xi_3=0$ and labels $a\in G$; its cheapest
cost is $f(\xi)=\min_aC(\xi,a)$. As in \cref{sec:three}, we minimize costs.

\subsection{Potentials}

Let $x\in\Z^{V(H)}$ be integral potentials on a finite vertex set $V(H)$, with integral upper bounds on readings
$\pm x_i$ and $\epsilon_1x_i+\epsilon_2x_j$ as in \cref{sec:stable}. A \emph{terminal} evaluates to $0$ or to a signed potential
$\pm x_i$. A table is placed on three ordered terminals $y_1,y_2,y_3$ (a vertex may repeat, with the same
sign within the table); its trace is the vector of cyclic differences
$\cycd(y)=(y_3-y_1,y_1-y_2,y_2-y_3)$, as in \cite[equation~(3.2)]{GroupIP}. Each allowed trace
has a nonempty explicit list of \emph{options}, each with an integral cost. The signed graph $(H,\sigma)$ of the system
has an edge for every reading $\epsilon_1x_i+\epsilon_2x_j$ and for every pair of distinct vertices placed in one table,
with sign $\epsilon_i\epsilon_j$ if the table places them as $\epsilon_ix_i$ and $\epsilon_jx_j$: the trace coordinate
$\epsilon_ix_i-\epsilon_jx_j$ is then a reading, whose edge sign is $-\epsilon_i(-\epsilon_j)$. Readings
$\epsilon_1x_i+\epsilon_2x_j$ give edges of sign $-\epsilon_1\epsilon_2$, as in \cref{sec:stable}.

\begin{theorem}[Potentials with tables on signed graphs]\label{thm:pot:potentials}
Fix integers $q\ge0$ and $g,\nu\ge1$. Consider integral potentials with integral upper bounds on readings and
explicit tables as above, such that the system including the trace ranges of all tables is bounded and every
component of its signed graph has at most $q$ vertex-disjoint unbalanced cycles. Assume that the allowed traces
of each table are the integer points of the sum-zero plane in a coordinate box, and that its cheapest cost
satisfies the root inequalities of \cref{lem:tables:exchange},
\begin{equation}\label{eq:pot:root}
  f(\xi+\vartheta_1)+f(\xi+\vartheta_2)\le f(\xi)+f(\xi+\vartheta_1+\vartheta_2)
\end{equation}
for unit transfers $\vartheta_1,\vartheta_2$ with $\vartheta_1=\vartheta_2$ or $\vartheta_1\T\vartheta_2=1$ whenever all four values are finite. (This holds for
TU-realizable tables, \cref{lem:tables:exchange}.) Then there is a deterministic algorithm that lists feasible
potentials with one option per table, using a number of operations polynomial in the dimensions and the number
of explicit entries, such that for every abelian group $G$ of order at most $g$, every label that is a linear
group weight on the potentials plus a sum of functions each of at most $\nu$ table selections (trace and option),
and every attainable value of this label, the list contains a solution minimizing a given linear cost on the
potentials plus the option costs among the solutions of that label.
\end{theorem}

For a directed graph (all edge signs positive) with one potential fixed to zero and tables with linear labels,
Bodine and Kerger~\cite[Theorem~6.1]{GroupIP} solve this problem for every fixed group in strongly
polynomial time with computable degrees. Here the signed graph may have unbalanced cycles and the labels may
be sums of terms of bounded arity.

\begin{proof}
Take the first cheapest option at each trace as its default. Among the optimal solutions of a given label,
choose one with the fewest selections that are not defaults. Switching any nonempty set of these exceptional
selections back to the default option at the same trace changes the label, by the minimal choice. Each summand
of the label reads at most $\nu$ of these switches, so \cref{lem:stable:block} bounds their number by $c_*(g,\nu)$.
We enumerate the at most $c_*(g,\nu)$
exceptional tables together with their traces and options and fix those traces by equations.

Every other table contributes its cheapest cost $f$. By \cref{thm:tables:planar}, applied with radius one plus
the largest trace width, $f$ is up to a constant the least cost of integral tensions in a planar network with
three network terminals and arcs of width one. Substitute these networks, with fresh private potentials, giving
network terminal $i$ the signed terminal value $y_{i-1}$ (indices modulo $3$), so that
$\eta_i-\eta_{i+1}=y_{i-1}-y_i=\xi_i$ as \cref{thm:tables:planar}(ii) requires. An arc whose two ends carry the same
signed terminal value, or two zero terminals, has constant tension; we check its bounds directly, add its cost to the
constant and delete it, and an arc with exactly one zero end becomes a unary reading. The networks preserve the packing
bound: inside one network
all arcs are positive; a path through it between two distinct placed vertices has sign the product of their
terminal signs, which is the sign of the edge already joining them; a return to the same vertex is positive
by the consistent signs. So shortcutting the private parts of an unbalanced cycle leaves an unbalanced cycle on the
original vertices, and disjoint cycles stay disjoint. The trace coordinates become two-sided readings of total
width polynomial in the number of entries, and every label term now reads at most $3\nu$ two-sided readings. Apply
\cref{thm:stable:pairs} with negated costs, project the list back and restore the selections. On the branch
of the chosen solution, any cheaper solution of the same label would give a cheaper projection with its
cheapest extension.
\end{proof}

\subsection{Balances}

Now place each coordinate of a table at a vertex with a sign: table $j$ places coordinate $i$ at vertex
$v_{ji}\in V(H)$ with sign $\epsilon_{ji}\in\{1,-1\}$, at distinct vertices within a table; a coordinate that is
identically zero may be unplaced. The \emph{link graph} joins every two placed vertices of a table by an edge
whose sign is the product of their placement signs. A selection of one entry $(\xi_j,a_j)$ per table has
\emph{balance} $\sum_j\sum_i\epsilon_{ji}\xi_{ji}e_{v_{ji}}$ and label $\sum_ja_j$.

\begin{theorem}[Balances with tables on signed graphs]\label{thm:pot:balances}
Fix integers $q\ge0$ and $g\ge2$. There is a deterministic strongly polynomial algorithm for the following
problem. Given an abelian group $G$ of order at most $g$ by its addition table, finitely many explicit tables
with integral costs and the exchange property of \cref{def:tables:exchange}, placed with signs at distinct vertices of each table,
such that every component of the link graph has at most $q$ vertex-disjoint unbalanced cycles (digons
included), a balance $b\in\Z^{V(H)}$ and a target $r\in G$: choose one entry per table of least total cost with
balance $b$ and label $r$, or report that none exists. The number of operations is polynomial in the number
of vertices, tables and explicit entries.
\end{theorem}

For a directed graph, where every table places its coordinates with positive signs, this is the flow
problem of \cite[Theorem~9.1]{GroupIP}. The proof follows the approach of \cite[Sections~8--9]{GroupIP}.

\emph{Idea of the proof} (\cref{app:pot:balances}). First solve the problem without the label, by the flow
representation of the cheapest costs, in its binary form with demands shifted by base points of the tables
(\cref{thm:tables:planar}(iii)), and the bidirected $0/1$ flows with cut
certificates of \cref{prop:cycles:flows}. Then center at that solution. Its dual certificate has two kinds of
terms. If the terms on cuts both of whose shores contain unbalanced cycles carry enough weight, some such cut is
crossed by at most two flips of a cheapest routing of an optimal change; we try every cut of the certificate, guess
the at most two tables containing those flips, and recurse on both shores, where the packing bound drops.
Otherwise the optimal change splits, by the exchange property, into at most $|G|-1$ cycles of the double cover
of the link graph, of small total reduced cost. Either a bounded set of cheap repairs exists, which
contradicts optimality through the theorem on word labels after bounded deletion (\cref{thm:cycles:words}), or
the vertex lengths of \cref{prop:cycles:tolls} give every cycle of label outside a proper subgroup $G_1$ length
at least one. With these lengths the ordered partition of \cref{lem:cycles:order} cuts the remaining changes
into pieces of small radius, crossed boundedly often. Inside a piece the labels of cheap changes are given by
potentials modulo $G_1$, built from shortest paths from the center of the piece. Correcting the labels by these
potentials leaves a problem over $G_1$, a smaller group. The recursion is on the packing bound plus the group order.

\section{Splitting and rounding for TU matrices with a few extra rows}\label{sec:split}

This section proves that a TU matrix $T$ with $k$ added integral rows $F$, such that $[T;F]$ has bounded
maximal minors, has bounded conformal splitting along the levels $Fx$ and rounds small fractional kernel
points with divisible level to $0/1$ kernel points (\cref{thm:split:main}). \Cref{sec:boxproof} uses this to
show that imposing $Fx=t$ only modulo a constant loses nothing under mixtures. Bodine and Kerger
\cite[Lemmas~10.2 and~10.3]{GroupIP} prove bounds of this kind when every prefix $[T;F_1;\dots;F_i]$ has
bounded $\mur$. We follow their method of conformal decompositions and interpolation, but require the bound
only for the full matrix $[T;F]$.

Except in \cref{lem:split:width,lem:split:interp,lem:split:interior,lem:split:tests,lem:split:copies}, which hold for
any integral matrix and are applied in \cref{sec:boxproof} to one that is not TU, $T$ is a TU matrix whose columns are indexed by a
finite set $E$, and $N=|E|$. A \emph{binary kernel vector} is a vector of $\ker T\cap\{0,1\}^E$, and a \emph{word}
is a nonzero one (for a signed incidence matrix these are the words of \cref{sec:signed}). A
\emph{positive circuit} is a minimal nonempty support of a nonnegative vector of $\ker T$. Two vectors are
\emph{conformal} if they agree weakly in sign in every coordinate, and a \emph{conformal sum} is a sum of
pairwise conformal vectors. We use three elementary properties of TU kernels. First, every vector of $\ker T$ is a conformal
sum of at most $\dim\ker T$ positive multiples of circuits, and the circuits of a TU kernel have entries in
$\{0,\pm1\}$ \cite[Lemma~2.2]{GroupIP}; an integral kernel vector $z$ is moreover a conformal sum of
$\norm{z}_\infty$ integral kernel vectors with entries in $\{0,\pm1\}$, by the integer decomposition property
of Baum and Trotter \cite[Theorem~19.4]{Schrijver} applied to the TU system $Tx=0$ with $x$ between $0$ and the
sign vector of $z$. In particular every nonnegative integral kernel vector is a sum of indicators of positive
circuits. Second, a kernel point in an integral box is a convex combination of integral kernel points in that box,
by the theorem of Hoffman and Kruskal \cite[Corollary~19.2a]{Schrijver}. Third, coordinate sections and
projections of TU kernels are TU kernels, since submatrices of TU matrices are TU and pivoting preserves total unimodularity
\cite[p.~280, (43)]{Schrijver}. For a set $K\subseteq\R^k$ the \emph{width} is
$\min_a(\max_{v\in K}av-\min_{v\in K}av)$ over nonzero integral rows $a$.

\subsection{Fractional packing of positive circuits}

The proofs in this and the next subsection work on the signed sum tree of \cref{thm:dist:sumtree}, whose separators
have size $0$, $1$ or $3$. At a tree edge the \emph{trace} of an integral vector of either side is empty if the
separator is empty, its value $w$ on the virtual element if the separator has one element, and
$\cycd(a_1,a_2,a_3)=(a_3-a_1,a_1-a_2,a_2-a_3)$ of its values on the virtual triangle, in the supplied order, if it has
three; across the tree edge the two traces agree up to the supplied sign. For a subtree rooted at a bag, its
\emph{coupled lattice} consists of the integral vectors on its real elements, with one trace for each tree edge inside
the subtree and, if present, one for the tree edge to the parent, such that every bag of the subtree has an integral
vector (a circulation, a tension, or a kernel vector) with these real values and these traces at its tree edges. The
coupled lattice of the whole tree, projected to the real elements, is $\ker_\Z T$. Indeed, \cref{thm:dist:sumtree}
describes $\ker_\Z T$ by families of bag vectors that agree in \emph{values} on the virtual elements, and such families
have matching traces. Conversely, two values on a virtual triangle with equal traces differ by $c(1,1,1)$ for an integer
$c$. Here $(1,1,1)$ on the virtual triangle is an integral vector of either bag, vanishing on all other elements: a
circulation of the directed triangle in a graphic bag, and in a cographic bag the tension of the potential $\mp1$ at the
star center (of degree three), with the sign fixed by the orientation of the star. The virtual elements of distinct
tree edges at a bag are disjoint, so subtracting multiples of these vectors bag by bag, from the root downwards, turns a
family that matches in traces into one that matches in values, without changing real values.

\begin{lemma}[TU systems on subtrees]\label{lem:split:subtree}
For every rooting of a signed sum tree of a TU matrix as in \cref{thm:dist:sumtree}, every rooted subtree has a TU
matrix whose integer kernel is exactly its coupled lattice. In particular the whole tree and each side of every tree
edge, with the trace of that tree edge, have such matrices.
\end{lemma}

This plays the role of \cite[Lemma~5.3]{GroupIP} for the decompositions used here. Our trees have signed
identifications, all-in and all-out stars, and bags from $R_{10}$, so we give the proof (\cref{app:split:subtree}).

\begin{theorem}[Fractional packing of positive circuits]\label{thm:split:circuits}
For every integer $q\ge0$ there is an integer $c_{\mathrm{circ}}(q)$ with the following property. If at most $q$
positive circuits of a TU matrix are pairwise disjoint, then every fractional packing of positive circuits, that is,
nonnegative weights on positive circuits with total weight at most one through each coordinate, has total
weight at most $c_{\mathrm{circ}}(q)$.
\end{theorem}

For the incidence matrix of a directed graph the positive circuits are the directed cycles, and the statement
follows from Younger's conjecture, proved by Reed, Robertson, Seymour, and Thomas \cite[(1.3)]{RRST}: they bound the
number of vertices needed to meet all directed cycles in terms of the largest number of vertex-disjoint ones. Applied
to the line digraph, this bounds the number of arcs meeting all directed cycles in terms of the largest number of
arc-disjoint ones, and a fractional packing of directed cycles with load at most one on every arc has weight at most
that number of arcs. For a TU matrix whose kernel is the tension space of a connected digraph, such as the matrix of
its fundamental cycles with respect to a spanning tree, the positive circuits are the minimal directed cuts, for which
Lucchesi and Younger proved a min--max theorem \cite[Theorem~19.17]{KorteVygen}. We include a short proof of the directed-cycle case from the directed grid theorem of
\cref{sec:cycles}, to keep the paper self-contained.

\begin{proof}[Proof outline]
The directed case is proved by induction on $q$ (for vertex capacities, from which arc capacities follow on
the line digraph): if the weight is large, deleting fewer than $t$ vertices leaves more than half of it in one
strong component, so the strongly connected subgraphs carrying more than half the weight pairwise intersect and
have hitting number at least $t$, and \cref{thm:cycles:grid} gives $q+1$ disjoint cycles. For a general TU
matrix take a signed sum tree (\cref{thm:dist:sumtree}, which extends the signed decomposition in
\cite[Theorem~5.1]{GroupIP}); on every subtree the coupled lattice is the integer kernel of a TU matrix
(\cref{lem:split:subtree}). A positive circuit crosses each tree edge of its subtree with a trace that is a signed
unit or a unit transfer, and rounding shows that less than $6(q+1)$ weight crosses a tree edge. Greedily, at most
$q$ bags meet all circuit subtrees, so it suffices to bound the weight through one bag. A graphic bag turns the
circuits into directed cycles of an auxiliary digraph, a cographic bag into directed cuts given by monotone
potentials, and a matrix bag has at most ten column classes. The details are in \cref{app:split:circuits}.
\end{proof}

\subsection{Labeled words}

For labels $\gamma\in G^E$ in a finite abelian group write $\Sigma(T)=\{0\}\cup\{\gamma\T x:x\text{ a word of }T\}$
for the set of labels of words, together with $0$. This is the analog for TU matrices of the set of packing
gains of a directed graph \cite[Theorem~1.3]{GroupIP}.

\begin{theorem}[Fractional packing of words with labels outside a subgroup]\label{thm:split:words}
Let $G$ be a finite abelian group. There is a number $c_{\mathrm{word}}(G)$ with the following property. Let $T$ be a TU
matrix with column labels $\gamma\in G^E$, and let $G_1\le G$ be a subgroup containing every subgroup of $G$
contained in $\Sigma(T)$. Then every fractional packing of words with labels outside $G_1$ (nonnegative weights
with total at most one through each column) has total weight at most $c_{\mathrm{word}}(G)$. In particular, if the columns also
carry integer values and every word of label $0$ has value $0$, then for every prime $\varpi\nmid|G|$ the positive
circuits of value nonzero modulo $\varpi$ have fractional packing weight bounded in terms of $G$ and $\varpi$.
\end{theorem}

\begin{proof}[Proof of the particular case]
Apply the theorem to $G\times\Z/\varpi$, recording label and value modulo $\varpi$, with $G_1=G\times\{0\}$. A subgroup in
$\Sigma$ containing an element $(a,b)$ with $b\ne0$ contains $|G|(a,b)=(0,|G|b)$, the label of a word of label
$0$ and nonzero value, which does not exist. Positive circuits of TU kernels are words.
\end{proof}

The proof of the main statement (\cref{app:split:words}) takes a counterexample sequence minimizing $|G|$ and
then $|\Sigma(T)|$, so that $\Sigma(T)$ has no nonzero period. At each tree edge of a signed sum tree it compares
the two sides through their \emph{growing} traces, those along which words of unbounded size exist, and shows
that on one side the labels are linear in the trace for large transfers. Orienting every tree edge away from such a
side leads to a central bag. A graphic central bag reduces to cycle packings in a directed graph, where
\cite[Theorem~1.3]{GroupIP} confines packing gains to a subgroup. A cographic central bag reduces to
upsets of a poset, where a bounded set of pins meets every upset of marked label; a matrix bag has bounded
rank.

\subsection{Width, interpolation and splitting}

Fix integral matrices $T$ and $F$ on the same columns, $F$ with $k$ rows. Call $Fx$ the \emph{level} of $x$
(following \cite[Section~10]{GroupIP} for one added row). An integral vector $\zeta\ne0$ is \emph{primitive} if its entries have gcd one.
We say that $T,F$ have \emph{splitting bound} $B$ if every $z\in\ker_\Z T$ with $Fz=n\zeta$, for $\zeta$ primitive and
$n\ge1$ an integer, is a conformal sum of vectors of $\ker_\Z T$ with levels $j\zeta$, $1\le j\le B$.

\begin{lemma}[Integer points in wide rational polytopes]\label{lem:split:flat}
If the convex hull of finitely many rational points of $\R^k$ has width at least $(4^k-1)/3$, it contains an
integer point.
\end{lemma}

The lemma is an elementary form of the flatness theorem; it is proved in
\cref{app:split:interp} by slicing at the middle integral level of a thinnest direction.

\begin{lemma}[Large width forces a marked packing]\label{lem:split:width}
Let $T$ and $F$ be integral, $F$ with $k\ge1$ rows, with $[T;F]$ of full row rank and largest absolute maximal minor
$D$, and let $D_T$ be the largest absolute maximal minor of $T$ divided by the gcd of its maximal minors. Let
$\mathcal K=F\{x\in[0,1]^E:Tx=0\}$ have width $w$. Let $\varpi>\max(D,D_T)$ be a prime and $a$ an integral row nonzero
modulo $\varpi$; call a primitive nonnegative circuit $\kappa$ of $\ker T$ \emph{marked} if $aF\kappa\not\equiv0\pmod\varpi$. Then
the marked circuits carry a fractional packing of total weight at least $3w/(2(4^k-1)D)$.
\end{lemma}

\begin{proof}
Assume $w>0$, put $c_k=(4^k-1)/3$ and $\mathcal C=(c_k/w)\mathcal K$. By \cref{lem:split:flat} and a limit argument,
every translate of $\mathcal C$ contains an integer point. Choose a unit vector $e$ with $ae\not\equiv0\pmod\varpi$ and slide
$\mathcal C$ to $\mathcal C+e$. The integer points met form a chain of overlapping time intervals from a point of $\mathcal C$ to its
translate by $e$, so two consecutive ones, $i$ and $j$, differ modulo $\varpi$ in $a$. At their common time $t$
take an integer point $z$ of $\mathcal C-te$; then $i+z$ and $j+z$ lie in $2\mathcal C$ and one of them, $\omega$, has
$a\omega\not\equiv0\pmod\varpi$. Write $\omega=Fx$ with $Tx=0$ and $0\le x\le\eta\ones$, $\eta=2c_k/w$. The vector $x$
dominates a convex combination of nonnegative solutions $y$ of $Ty=0$, $Fy=\omega$ with independent support
columns. Completing these to a basis of $[T;F]$ shows that $by$ is integral for some $0<b\le D$, so $y\ge1/D$
on its support. Peeling positive circuits off $by$ shows that the support of $y$ contains a marked circuit: each step
subtracts the largest multiple of a primitive positive circuit inside the current support that keeps the vector
nonnegative, which divides a current entry by an entry of that circuit, of absolute value at most $D_T<\varpi$, so all
coefficients have denominators prime to $\varpi$; if every circuit used were unmarked, then
$b\,a\omega=aF(by)\equiv0\pmod\varpi$, against $0<b\le D<\varpi$ and $a\omega\not\equiv0$. Weighting one marked circuit per $y$ by
its mixture weight divided by $D\eta$ gives loads at most one and the stated total.
\end{proof}

The next lemma is the interpolation step. For one row it reduces to
\cite[Lemma~10.3]{GroupIP}, proved there with Graver vectors of the prefix systems.

\begin{lemma}[Interpolation from bounded splitting]\label{lem:split:interp}
Let $T,F$ be integral with splitting bound $B$, let $\gamma$ be a homomorphism from $\Z^E$ to a finite abelian group $G$,
and put $B_G=|G|B$, $\hat B=B_G\cdot B_G!$ and $S=M\hat B$ for an integer $M\ge2(k+1)$. Let $X$ be the set of integral
points $x$ of a bounded integral box $[\ell,u]$ with $Tx=b$, $\gamma(x)=r$ and $Fx\in t+S\Z^k$, for integral $b,t$ and
$r\in G$. For every integral price $c$ and every convex combination of points of $X$ with mean
level $t$, some $x\in X$ has level exactly $t$ and $c\T x$ at most the mean price.
\end{lemma}

\begin{proof}
Group the parts of a splitting into minimal zero sums of labels, each with at most $|G|$ parts: then every
$z\in\ker_\Z T$ of label zero and level $n\zeta$ is a conformal sum of label-zero kernel vectors with levels $j\zeta$,
$j\le B_G$. Two consequences follow. If some positive multiple of an integral direction $\omega\ne0$ is the level of a
label-zero kernel vector, then so is $\hat B\omega$ (repeat one part). And a label-zero kernel vector of level in $2\hat B\Z^k$ has a
label-zero part, between zero and itself, of exactly half its level (batch the parts of each size $j$ in lots
of $B_G!/j$; less than $\hat B$ of the level is left over).

The levels of the mixture are $t+M\hat B\omega_i$ with $\omega_i\in\Z^k$. Moving weight along affine dependences
without increasing the mean price, we may assume the $\omega_i$ affinely independent, so that the simplex $\mathcal S$
with vertices $M\omega_i$ contains $0$. Every integral point $\omega\in\mathcal S$ is the level, minus $t$ and divided by
$\hat B$, of an integral point satisfying the equations and the label, the box ignored: let $x_i$ be the mixture point
of level $t+M\hat B\omega_i$; the integral vector $\omega-M\omega_0$ is a rational combination of the $\omega_i-\omega_0$, so a positive
multiple of it is an integral combination of the levels $M\hat B(\omega_i-\omega_0)$ of the label-zero kernel vectors
$x_i-x_0$, and by the first consequence $\hat B(\omega-M\omega_0)$ is the level of a label-zero kernel vector, which we add to
$x_0$ (if $\omega=M\omega_0$, take $x_0$). On this fiber minimize the pair $(d(x),\ c\T x)$ lexicographically, where
$d(x)=\sum_e\max(\ell_e-x_e,0,x_e-u_e)$ is the $\ell_1$ distance to the box $[\ell,u]$, and let $\operatorname{val}(\omega)$ be the
minimum; $d$ takes integer values and has finite sublevel sets on the fiber, so the minimum is attained. By the second
consequence $\operatorname{val}$ is midpoint convex on integral points: the two optimal points for $\omega\pm\omega'$, with $\omega'\in\Z^k$, differ by a
label-zero kernel vector of level in $2\hat B\Z^k$, and moving half of it from one to the other keeps the sum and
keeps every coordinate between its two old values, so by convexity of each term of $d$ it does not increase the sum
of the two distances. Subtract from $\operatorname{val}$ the affine interpolation of $(0,c\T x_i)$ at the
vertices and maximize the difference over the integral points of $\mathcal S$, breaking ties by the largest
Euclidean norm. Every integral point of $\mathcal S$ that is not a vertex is the midpoint of two distinct integral
points of $\mathcal S$ (write $\omega=\sum_i\tau_i\omega_i$ with $\tau_i\ge0$ and $\sum_i\tau_i=M$; if two $\tau_i$ are at least one,
use $\omega\pm(\omega_i-\omega_j)$; otherwise, as there are at most $k+1$ of them, some $\tau_i$ exceeds $M-k\ge M/2$ and we use $M\omega_i$
and $2\omega-M\omega_i$), and the norm of one of them is larger. So a vertex maximizes, the
difference at $0$ is at most $(0,0)$, and the point for $\omega=0$ lies in the box with price at most the mean.
\end{proof}

\Cref{lem:split:interp} turns a mixture into one point once the residue class is right. The next lemma shows
that the residue class can be reached when it is wide.

\begin{lemma}[Interpolation in a wide residue class]\label{lem:split:interior}
Let $T,F,\gamma,X$ be as in \cref{lem:split:interp} without the congruence on $Fx$, let $B_G=|G|B$,
$S=2(k+1)\hat B$ with $\hat B=B_G\cdot B_G!$, $\mathcal K=\operatorname{conv}(FX)$ and $\mathcal P=\operatorname{conv}(FX\cap(t+S\Z^k))$
for some $t\in\Z^k$, and fix an integer $l\ge1$ with $S'=lS+S+1$ and $\eta=(S+1)/(lS)$. If $\mathcal P$ has width at
least $SS'(4^k-1)/3$, then $\mathcal K\subseteq\mathcal P+\eta(\mathcal P-\mathcal P)$, and every
$z\in t+S\Z^k$ with $z+\eta(\mathcal P-\mathcal P)\subseteq\mathcal K$ belongs to $FX$.
\end{lemma}

The proof (\cref{app:split:interp}) starts every segment from a level $\omega\in\mathcal P$ congruent to the target
modulo $S'$, found by \cref{lem:split:flat}, and moves along the segment by a fraction $lS/S'$ using whole lots of
the splitting.

The last lemma of this subsection reduces splitting to rounding a few parts of a longest conformal partition.
A \emph{conformal partition} of $x$ in a subgroup $Y\le\Z^E$ is an expression of $x$ as a conformal sum of
nonzero elements of $Y$; a \emph{longest} one has the most parts. A \emph{Graver element} of $Y$ is a nonzero
element with no conformal partition of length two in $Y$ \cite{Graver,Onn}.

\begin{lemma}[Splitting from rounding on longest partitions]\label{lem:split:tests}
Let $Y\le\Z^E$ be a subgroup, $F$ integral with $k\ge1$ rows, $0<\rho\le1$ and $s\ge1$ an integer. Suppose
that for every $x\in Y$ and every longest conformal partition of $x$ in $Y$ the following holds: for parts $y_i$
with linearly independent levels, signs $\epsilon_i\in\{1,-1\}$ and rationals $\alpha_i\ge0$ with $\sum_i\alpha_i\le\rho$,
if $\omega=\sum_i\alpha_i\epsilon_iFy_i\in s\Z^k$, then some $z\in Y$ of level $\omega$ lies in the box with corners
$-\sum_{\epsilon_i=-1}y_i$ and $\sum_{\epsilon_i=1}y_i$. Then there is $B$ depending only on $k,s,\rho$ such that $Y$ and
$F$ have splitting bound $B$ (with $\ker_\Z T$ replaced by $Y$), and every conformal partition in $Y$ of a
Graver element of $Y\cap\ker F$ has at most $(2B\cdot B!)^k$ parts.
\end{lemma}

\begin{proof}
The test also holds without independence: a representation of $\omega$ with fewest nonzero $\alpha_i$ has independent
signed levels, and its box lies in the original one. Fix $x$ and, among its longest partitions, one minimizing
the sum of the squared lengths of the levels. Fix an integer $a>2$ with $2/a\le\rho$ and put $c_1=sa(a+1)$.
Two parts $y,y'$ with distinct levels $\omega\ne\omega'$ congruent modulo $c_1$ cannot occur: for $j\in\{a,a+1\}$ the test
with weights $1/j,1/j$ and signs $+,-$ gives $z$ of level $(\omega-\omega')/j$ between $-y'$ and $y$, and $y-z,y'+z$
replace $y,y'$ conformally with levels dividing the segment at fractions $1/j$ and $1-1/j$, which lowers the sum of
squares. For one of the two values of $j$ both new parts are nonzero: $y-z=y'+z=0$ is impossible for nonzero
conformal $y,y'$, and if $y-z=0$ for one value of $j$ and $y'+z=0$ for the other, then $\omega'=(1-j)\omega$ and
$\omega=(1-j')\omega'$ with $\set{j,j'}=\set{a,a+1}$, so $(1-(j-1)(j'-1))\omega=0$ and $\omega=\omega'=0$, a contradiction. The same one cannot vanish for both values of $j$
either: $y-z=0$ for both would give $(\omega-\omega')/a=\omega=(\omega-\omega')/(a+1)$, and $y'+z=0$ for both would give
$(\omega-\omega')/a=-\omega'=(\omega-\omega')/(a+1)$; either way $\omega=\omega'$. So at most $c_2=c_1^k$ distinct levels occur.

Now let $Fx=n\zeta$ with $\zeta$ primitive, let $n_l$ be the multiplicities of the distinct levels, and put
$\bar m=1+\lceil sc_2/\rho\rceil$ and $B=2s\bar m^{c_2}$. If $n>B$, the pigeonhole principle on the vectors
$(isn_l/n\bmod s)_l$, $0\le i\le\bar m^{c_2}$, gives $0<\theta=js/n<\frac12$ and $b_l\in s\Z$ with
$|\theta n_l-b_l|<\rho/c_2$. Select $b_l$ parts of the $l$-th level and correct the errors by the test, using one
unselected part for each positive error and one selected part for each negative error. The result is a
conformal part of $x$ of level $js\zeta$ with complement of level $(n-js)\zeta$, and induction on $n$ gives the
splitting bound.

For the second claim put $Q=2B\cdot B!$. A conformal partition of a Graver element of $Y\cap\ker F$ into more
than $Q^k$ parts has two equal prefix sums of levels modulo $Q$ among the $Q^k+1$ prefixes that omit the last
part (the empty prefix included), which splits the element conformally into two
nonzero vectors of opposite levels $\pm n\zeta$ with $Q\mid n$. If $n=0$, both lie in $Y\cap\ker F$, which is impossible. Otherwise each of them has, by the splitting
bound, a conformal part of level $\pm B!\,\zeta$ (some multiplier $j$ occurs at least $B!/j$ times), and the two
parts sum to a proper nonzero part of zero level, which is impossible.
\end{proof}

On copies of the coordinates, one copy for each unit of each part, the test of \cref{lem:split:tests} becomes a
rounding statement; this is the form in which \cref{sec:boxproof} verifies it. A \emph{copy matrix} on a finite set
$E'$ of \emph{copies} is a matrix $C\in\{0,1,-1\}^{E\times E'}$ with exactly one nonzero entry in every column and at
least one in every row. It sums disjoint groups of signed copies back to the coordinates, and every coordinate has a
copy.

\begin{lemma}[Splitting from rounding on signed copies]\label{lem:split:copies}
Let $\Theta^{\mathsf T}$ and $F$ be integral matrices with columns indexed by $E$, $F$ with $k\ge1$ rows, let
$0<\rho\le1$, and let $s\ge1$ be an integer. Suppose that the following \emph{copy test} holds for every copy matrix
$C$ on a set $E'$, every $J\subseteq E'$ such that the section $\sect{\ker(\Theta^{\mathsf T}C)}{J}$ contains $\ones_J$
and has at most $k$ nonzero binary vectors with pairwise disjoint supports, and every diagonal sign matrix $\Sigma_J$
on $E'$: every $x\ge0$ in $\ker(\Theta^{\mathsf T}C\Sigma_J)$ supported on $J$ with $\norm{x}_\infty\le\rho$ and
$FC\Sigma_Jx\in s\Z^k$ has a binary $z\in\ker(\Theta^{\mathsf T}C\Sigma_J)$ supported on $J$ with
$FC\Sigma_Jz=FC\Sigma_Jx$. Then $Y=\ker_\Z\Theta^{\mathsf T}$ and $F$ satisfy the hypothesis of \cref{lem:split:tests},
so they have a splitting bound depending only on $k,s,\rho$.
\end{lemma}

\begin{proof}
Fix $x\in Y$, a longest conformal partition of $x$ in $Y$, parts $y_1,\dots,y_m$ of it with linearly independent
levels, signs $\epsilon_i\in\{1,-1\}$ and rationals $\alpha_i\ge0$ with $\sum_i\alpha_i\le\rho$ and
$\omega=\sum_i\alpha_i\epsilon_iFy_i\in s\Z^k$; then $m\le k$. Each part of the partition is conformal to $x$, so in every
coordinate $e$ the nonzero entries of $y_1,\dots,y_m$ have the sign of $x_e$. For each $i$ let $J_i$ consist of $\abs{(y_i)_e}$ copies
of every coordinate $e$, each with the sign of $(y_i)_e$. Let $J$ be the disjoint union of the $J_i$, add outside $J$
one copy of every coordinate with sign $1$, and let $C$ be the resulting copy matrix. Then $C\ones_{J_i}=y_i$, and
for every $v$ on $J_i$ with $0\le v\le\ones_{J_i}$ the vector $Cv$ lies coordinatewise between $0$ and $y_i$, since
all copies of a coordinate in $J_i$ have one sign.

The copy test applies to $C$ and $J$. First, $C\ones_J=\sum_iy_i\in\ker\Theta^{\mathsf T}$, so the section contains
$\ones_J$. Second, suppose that $v_1,\dots,v_{k+1}$ are nonzero binary vectors of the section with pairwise disjoint
supports, and put $v_0=\ones_J-\sum_jv_j$, also a binary vector of the section. Every copy in $J$ of a coordinate $e$
has the sign of $x_e$, so the vectors $Cv_j$ are integral, lie in $Y$, agree weakly in sign with $x$, and sum to
$\sum_iy_i$. Moreover $Cv_j\ne0$ for $j\ge1$, since $(Cv_j)_e$ is the sign of $x_e$ times the number of copies of $e$
in the support of $v_j$. Replacing $y_1,\dots,y_m$ by the nonzero vectors among $Cv_0,\dots,Cv_{k+1}$ therefore gives
a conformal partition of $x$ in $Y$ with at least $k+1-m\ge1$ more parts, against the choice of the partition.

Let $\Sigma_J$ be $\epsilon_i$ on $J_i$ and $1$ on the other copies, and let $x^0$ be $\alpha_i$ on $J_i$ and $0$ on
the other copies. Then $x^0\ge0$ is supported on $J$, $\norm{x^0}_\infty\le\sum_i\alpha_i\le\rho$ and
$C\Sigma_Jx^0=\sum_i\alpha_i\epsilon_iy_i$, so $\Theta^{\mathsf T}C\Sigma_Jx^0=0$ and $FC\Sigma_Jx^0=\omega\in s\Z^k$. The
copy test gives a binary $z$ supported on $J$ with $\Theta^{\mathsf T}C\Sigma_Jz=0$ and $FC\Sigma_Jz=\omega$. Write $z_i$
for the vector equal to $z$ on $J_i$ and zero elsewhere. The vector $C\Sigma_Jz=\sum_i\epsilon_iCz_i$ is integral, lies
in $Y$ and has level $\omega$, and $\epsilon_iCz_i$ lies between $0$ and $\epsilon_iy_i$. In each coordinate $e$ the
nonzero entries of the $y_i$ share one sign, so $(C\Sigma_Jz)_e$ lies between $-\sum_{\epsilon_i=-1}(y_i)_e$ and
$\sum_{\epsilon_i=1}(y_i)_e$: the vector $C\Sigma_Jz$ lies in the box of \cref{lem:split:tests}.
\end{proof}

\subsection{Rounding, covers and splitting}

We now fix the setting of the main results. Let $k,D\ge1$. The matrix $T$ is TU of full row rank and $F$ has $k$
integral rows independent on $\ker T$, with every maximal minor of $[T;F]$ at most $D$ in absolute value. Put
\[
  \mathcal K(T,F)=F\{x:Tx=0,\ 0\le x\le\ones\},\qquad \mathcal A(T,F)=\{0\}\cup\{Fx:x\text{ a word of }T\} .
\]
The binary points of $\ker T$ are $0$ and the words, so by the second elementary property
$\mathcal K(T,F)=\operatorname{conv}\mathcal A(T,F)$. The first result says that
rounding small fractional points is equivalent to statements about hyperplane covers and polynomials vanishing on
the word levels, and that it gives splitting one rank higher.

\begin{theorem}[Covers, polynomials and rounding]\label{thm:split:equiv}
Fix $k,D\ge1$ and consider pairs $T,F$ as above except that $F$ has $k'$ rows, for some $1\le k'\le k$: $T$ is TU of
full row rank, the $k'$ integral rows of $F$ are independent on $\ker T$, and every maximal minor of $[T;F]$ is at
most $D$ in absolute value. The following are
equivalent, with constants uniform over all such pairs.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For each $0<\vartheta\le\frac12$ and $d\ge1$, the width of $\mathcal K$ is bounded whenever $\ker T$ meets
  $[\vartheta,1-\vartheta]^E$ and $\mathcal A$ is covered by $d$ proper affine hyperplanes.
\item For each $0<\vartheta\le\frac12$ there is $w_\vartheta$ such that, under the same margin hypothesis, if a
  nonzero real polynomial of degree $d\ge1$ vanishes on $\mathcal A$, then the width of $\mathcal K$ is at most
  $w_\vartheta d$.
\item There are $\rho>0$ and an integer $s\ge1$ such that every $x\in\ker T$ with $0\le x\le\rho\ones$
  and $Fx\in s\Z^{k'}$ has $Fx\in\mathcal A$.
\end{enumerate}
Under any of them, the pairs of this kind with $k+1$ rows in $F$, and the same $D$, have a common splitting bound.
\end{theorem}

The implication (3)$\Rightarrow$(2) places a large integral grid inside $\mathcal A$ (by \cref{lem:split:flat}
and rounding), on which no polynomial of degree $d$ vanishes; (2)$\Rightarrow$(1) takes the product of the
affine forms. The last assertion is proved by verifying the test of \cref{lem:split:tests} for $Y=\ker_\Z T$:
on a longest conformal partition the parts with independent levels are positive circuits after reorienting
columns, so \cref{thm:split:circuits} bounds their fractional packing, hence the width of $\mathcal K$ on copies
of their columns, and then deleting a bounded set of copies lowers the rank, where rounding applies. The
implication (1)$\Rightarrow$(3) uses this splitting together with \cref{lem:split:interior}. The proof is in
\cref{app:split:main}.

\subsection{Splitting and rounding}

\begin{theorem}[Splitting and rounding]\label{thm:split:main}
For all integers $k,D\ge1$ there are positive integers $B$ and $s$ and a real $\rho>0$ such that every
$T,F$ as above satisfy the following.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{(Splitting.)} The pair $T,F$ has splitting bound $B$. In particular, if $z$ is a word of level $n\zeta$ with
  $\zeta$ primitive and $n>B$, there is a word $x\le z$ of level $j\zeta$ with $0<j<n$.
\item \emph{(Rounding.)} Every $x\in\ker T$ with $0\le x\le\rho\ones$ and $Fx\in s\Z^k$ has
  $Fx\in\mathcal A(T,F)$.
\item \emph{(Width transfer.)} For every integer $Q\ge1$, along any sequence of such pairs on which the width of
  $\mathcal K(T,F)$ tends to infinity, so does the width of $\operatorname{conv}(\mathcal A(T,F)\cap Q\Z^k)$.
\end{enumerate}
\end{theorem}

Part (iii) is proved by contradiction from
\cref{thm:split:words,lem:split:width}: if $\mathcal K$ is wide but a primitive row $a$ has bounded range on
$\mathcal A\cap Q\Z^k$, label the columns by $F$ modulo a large multiple $Q_1$ of $Q$ and give them the value
$aF$; words of label zero then have value zero, \cref{thm:split:words} bounds the fractional packing of positive
circuits of value nonzero modulo a prime $\varpi>\max(Q_1,D)$, while \cref{lem:split:width} forces a large one.
Parts (i) and (ii) are proved together by induction on $k$: the last assertion of \cref{thm:split:equiv} gives
splitting at rank $k$ from rounding at lower ranks, and rounding at rank $k$ then follows from splitting, the
width transfer and \cref{lem:split:interior}. The proofs are in \cref{app:split:main}.

The splitting test also bounds conformal decompositions of Graver elements. This extends the conformal
length bound of \cite[Lemma~10.2]{GroupIP} to the case without the prefix hypothesis.

\begin{corollary}[Graver length]\label{cor:split:graver}
For all integers $k,D\ge1$ there is an integer $B'$ such that, for every $T,F$ as above, every conformal
decomposition of a Graver element of $\ker_\Z[T;F]$ into nonzero vectors of $\ker_\Z T$ has at most $B'$ parts.
\end{corollary}

\begin{proof}
By \cref{thm:split:main}(ii), applied at every rank $k'<k$, rounding holds for all pairs with fewer than $k$ rows
in $F$, with constants depending only on $k'$ and $D$; take the smallest threshold and a common multiple of the
moduli. The proof of the last assertion of \cref{thm:split:equiv} (\cref{app:split:main}) shows that under this
hypothesis the subgroup $Y=\ker_\Z T$ and the level map $F$ satisfy the test of \cref{lem:split:tests}, with
constants $\rho',s'$ depending only on $k$ and $D$; at rank zero, rounding holds trivially with the zero
vector. The second conclusion of
\cref{lem:split:tests} then bounds every conformal partition in $Y$ of a Graver element of $Y\cap\ker
F=\ker_\Z[T;F]$ by $(2B''\cdot B''!)^k$ parts, where $B''$ depends only on $k,s',\rho'$. A conformal
decomposition into nonzero vectors of $\ker_\Z T$ is such a partition.
\end{proof}

\section{Box optimization and the proof of Theorem C}\label{sec:boxproof}

This section proves \cref{thm:box-opt}. We first solve the labeled box problem \eqref{eq:prelim:box} on the
whole row space or kernel of a system of TU blocks coupled through a signed graph (\cref{thm:box:whole}), by
tabulating each block with the algorithm of \cite[Theorem~1.1]{GroupIP} and combining the tables with \cref{thm:pot:balances} or
\cref{thm:pot:potentials}. Then we impose the bounded number of extra equations that cut $Z$ out of $R$: modulo a
constant first, which \cref{thm:box:whole} handles with an enlarged group, and then exactly, by slicing
(\cref{lem:box:slice}). That the congruence loses nothing under mixtures is a splitting statement, proved with
\cref{thm:split:main} after passing to a TU section (\cref{lem:box:pins,lem:box:rows}).

Throughout, systems are as in \cref{def:tools:system}: an integral matrix $\mathfrak S=\binom{M}{P}$ with TU blocks $M_i$ on
column sets $E_i$, rows of $P$ indexed by the vertex set $V(H)$, lists $\Lambda_i$ of terminals ($0$ and signed
unit vectors at distinct vertices), the condition that $Pz$ is a difference of two elements of $\Lambda_i$ for
every circuit $z$ of $\ker M_i$, and the link graph $(H,\sigma)$. Cycles of length two count as cycles. Solving
\eqref{eq:prelim:box} means reporting infeasibility, returning an optimum, or returning a feasible point with an
integral improving direction of label zero, and the model of computation is that of \cref{sec:prelim}
\cite[Appendix~J]{GroupIP}.

\subsection{Optimization on the whole space}

\begin{lemma}[Minor bound of a system]\label{lem:box:minors}
Let $\mathfrak S$ be a system of TU blocks coupled through a signed graph, not necessarily independent, whose link graph has
no $q+1$ vertex-disjoint unbalanced cycles. Then $\mur(\row\mathfrak S)=\mur(\ker\mathfrak S)\le2^q$.
\end{lemma}

\begin{proof}
Discard dependent rows of each $M_i$, and then discard rows of $P$ until the rows are independent; the result
$\mathfrak S'$ is an integral basis matrix of $\row\mathfrak S$, so it suffices to bound its maximal minors. Let $J$ be
a set of columns with $\det\mathfrak S'_J\ne0$. The rows of $M_i$ are zero outside
$E_i$, so the rows of $M_i$ restricted to $J\cap E_i$ are independent, and $J\cap E_i$ contains a column basis $I_i$
of these rows. Subtracting multiples of rows of $M_i$ from the rows of $P$, which does not change $\det\mathfrak S'_J$, we
make $P$ vanish on $I_i$. Afterwards the column of $P$ at $e\in(J\cap E_i)\setminus I_i$ equals $Pz$ for the
fundamental circuit $z$ of $e$ with respect to $I_i$ in $\ker M_i$; it is integral since $M_i$ restricted to $I_i$ is unimodular. By the
terminal condition this column is a difference of two elements of $\Lambda_i$: zero, a signed unit vector, or
$\epsilon_ae_a-\epsilon_be_b$ for two terminals $\epsilon_ae_a,\epsilon_be_b$ of block $i$ at distinct vertices.
Order the columns of $J$ with all $I_i$ first and the rows with the rows of $M$ first. The matrix is block upper
triangular, the diagonal block on the rows of $M$ and the columns $\bigcup_iI_i$ has determinant $\pm1$, and so
$\abs{\det\mathfrak S'_J}=\abs{\det Q}$ for the square matrix $Q$ formed by the rows of $P$ and the columns of
$J\setminus\bigcup_iI_i$.

Every column of $Q$ has at most two nonzero entries, each $\pm1$. If a row or column of $Q$ has at most one
nonzero entry, expand along it; this multiplies by $0$ or $\pm1$ and deletes a row and a column. When no such row
or column is left, every column has exactly two nonzero entries and, by counting, so does every row. Such a matrix
is, after permuting, block diagonal with blocks that are cycles: the rows of a block are distinct vertices
$a_1,\dots,a_l$ and its columns are links $\epsilon_je_{a_j}-\epsilon'_je_{a_{j+1}}$ (indices modulo $l$), of signs
$\epsilon_j\epsilon'_j$, forming a cycle of the link graph (a digon if $l=2$). Its determinant is
$\prod_j\epsilon_j\pm\prod_j\epsilon'_j$ with the sign $(-1)^{l+1}(-1)^l=-1$ in front of the second product, so it
equals $\prod_j\epsilon_j\,(1-\prod_j\epsilon_j\epsilon'_j)$: zero if the cycle is balanced and $\pm2$ if it is
unbalanced. The blocks have disjoint rows, so a nonzero $\det Q$ is $\pm2^j$ with $j$ vertex-disjoint unbalanced
cycles, and $j\le q$. Finally $\mur(\ker\mathfrak S)=\mur(\row\mathfrak S)$ by \cref{lem:prelim:lattice}(ii).
\end{proof}

\begin{theorem}[Box optimization on the whole space of a system]\label{thm:box:whole}
Fix integers $g\ge1$ and $q\ge0$. Let $\mathfrak S$ be a system of TU blocks coupled through a signed graph, not necessarily
independent and with lists of arbitrary size, given with its blocks and lists, such that every component of its
link graph has no $q+1$ vertex-disjoint unbalanced cycles. Let $R$ be $\ker\mathfrak S$ or $\row\mathfrak S$. Then the labeled box
problem \eqref{eq:prelim:box} on rational translates $y_0+R$, with a label constraint in an abelian group of order at
most $g$ given by its addition table, is solved by a deterministic strongly polynomial algorithm.
\end{theorem}

For one block and no vertices this is TU optimization with a label constraint
\cite[Theorem~1.1]{GroupIP}. The proof applies that result to each block.

\begin{proof}
Discard dependent rows of each block and clear the rows of $P$ on a column basis of each block, as in the proof of
\cref{lem:box:minors}; this changes neither space, and afterwards the columns of $P$ in block $i$ are zero on the
basis and, off it, the images of their fundamental circuits in $\ker M_i$. The blocks then fall into components of the link graph (blocks without vertices
separately), and $R$ is the coordinate direct sum of the corresponding spaces. Solve each component for every
label in $G$, which gives a \emph{label table} of at most $g$ best profits with witnesses, and combine the tables by
trying all pairs of partial labels, keeping an improving direction from any unbounded component. The combination
starts from the table whose only entry is label $0$ with profit $0$ (the empty sum) and merges in one part at a
time; a merge tries at most $g^2$ pairs, each with one addition and one comparison, so it takes $O(g^2)$ operations
per part. Fix one component and let $N$ be its number of coordinates. By \cref{lem:box:minors}
its space has $\mur\le2^q$.

\emph{Localization.} By \cref{lem:prelim:clip} with $D=2^q$ we may assume that the box is finite with widths at
most $2(N+g-1)2^q$, as the space of the component has dimension at most $N$; the reduction stores the improving
direction when there is one.

\emph{Three terminals.} Replace the system by the one of \cref{thm:signed:three}, on the same columns and with
the same row space and kernel, in which every block has at most three terminals. By its minor formula and
$\mur\le2^q$, every component of the new link graph has at most $q+1$ vertex-disjoint unbalanced cycles. Each block
now has an explicit TU system relating its coordinates to a \emph{trace} $\xi\in\Z^3$ with
$\xi_1+\xi_2+\xi_3=0$ (a scalar trace $t$ is written as $(t,-t,0)$): for the kernel, the trace enters the balance of
signed terminal contributions at the vertices, and for the row space, the trace is the vector of cyclic
differences of signed vertex potentials at the terminals.

\emph{Tables.} The translate makes the trace of a block an integral vector shifted by a rational offset
$\alpha_i$ determined by $y_0$, and the block's coordinates an integral parametrization over the trace
(\cref{app:box:whole}). The box bounds the traces by a polynomial in $N$. For every trace $\xi$ in this range and
every label $a\in G$ let $C_i(\xi,a)$ be the negative of the largest profit of an integral point of block $i$ in the
box with trace $\xi$ and label $a$. This is a TU optimization problem with a label constraint, with the trace fixed
by bounds, and the algorithm of \cite[Theorem~1.1 and Corollary~5.4]{GroupIP} computes each entry and a witness
in strongly polynomial time. That theorem is stated for a fixed group. Groups of order at most $g$ are finitely many up
to isomorphism, and an isomorphism of the given group to one of fixed representatives is found by trying all bijections
against the addition tables, in constant time for fixed $g$. The tables are
TU-realizable, so they have the exchange property and their cheapest costs satisfy the root inequalities
(\cref{lem:tables:exchange}); translations preserve both.

\emph{Combining.} The new link graph can have several components, and a block with an empty list lies in none of
them. Every other block has a nonzero terminal, and its nonzero terminals are pairwise linked, so they lie in one
component. A block reads only the vertices of its own component (a ground terminal enters no balance and has value
zero), so $R$ is again the coordinate direct sum of its parts on the components of the new link graph and on the
blocks with empty lists. A block with an empty list has trace zero, and its table at trace zero is its label
table. Each component is solved for every label, and all label tables are combined as above. For the kernel,
choosing one entry per block of a component subject to the balance equations at its vertices (whose right side is
the integral negative of the offsets' contribution, or else the problem is infeasible) and to the label is the
problem of \cref{thm:pot:balances}, with the ground terminals of the component placed at three new vertices, one
for each position in the lists, whose demands are enumerated. A component with a ground terminal has a grounded
vertex, so by the minor formula it has at most $q$ vertex-disjoint unbalanced cycles, and at most $q+3$ with the
new vertices; any other component has at most $q+1$ by the same formula. For the row space, the shifted traces
$\alpha_i+\xi$ of the blocks of a component must be the cyclic differences of rational potentials $\varphi$ on its
vertices. The offsets impose congruences on $\varphi$ modulo one. Along a spanning tree of the component they
determine every potential modulo one from that of the root, up to sign. The remaining link and ground congruences
then either restrict the root to at most two residues modulo one or leave it free; a free root can be translated
without changing any trace, so we normalize it to zero. In each surviving case we choose a rational solution
$\varphi^0$ and write $\varphi=\varphi^0+z$ with $z$ integral. Translating the table of each block by the integral
vector $\alpha_i-\cycd\varphi^0$ makes the traces the cyclic differences of the integral potentials $z$, and this is
the problem of \cref{thm:pot:potentials} with packing bound $q+1$, one option per label at each translated trace;
the label is the sum of the labels of the selected options, so $\nu=1$. The details of both reductions are in \cref{app:box:whole}.
\end{proof}

\subsection{Reaching a TU section}

The splitting statement in the proof of \cref{thm:box-opt} is proved by rounding on a section of the space that
is a TU kernel. The next two lemmas provide such sections, for kernels and for row spaces of systems. A
\emph{zero pin} sets a coordinate to zero and drops it. We use them only in proofs, so we state them as
existence results.

\begin{lemma}[Few zero pins leave a TU kernel]\label{lem:box:pins}
For all integers $c\ge1$ and $D\ge1$ (respectively $c\ge1$ and $q\ge0$) there is an integer $\Pi$ with the
following property. Let $\mathfrak S$ be a system of TU blocks coupled through a signed graph, let $R=\ker\mathfrak S$
contain $\ones$, and suppose that at most $c$ words of $R$ (nonzero binary vectors in $R$) have pairwise disjoint
supports and that $\mur(R)\le D$ (respectively the link graph has at most $q$ vertex-disjoint unbalanced cycles). Then
some set of at most $\Pi$ zero pins leaves a TU kernel. TU persists under further zero pins and column sign changes.
\end{lemma}

After the three-terminal reduction of \cref{thm:signed:three}, the proof (\cref{app:box:pins}) decomposes the ones vector of each block into binary circuits. Their exports are
zero, signed units or pairs, and the pair exports form a signed graph with bounded disjoint words, bounded
unbalanced-cycle packing and bounded imbalance. The balancing theorem of \cref{prop:cycles:balance} switches it
to an almost balanced graph; then the switched sum of the vertex rows has bounded range on the binary points of
the private blocks, and a dual solution of bounded total size identifies the pins.

For row spaces we work on signed copies of the coordinates, as in \cref{lem:split:copies}.

\begin{lemma}[A TU section for row spaces]\label{lem:box:rows}
For all integers $c,D\ge1$ and $q,k_0\ge0$ there is $c_{\mathrm r}$ with the following property. Let $\mathfrak S$ be an
independent system whose link graph has at most $q$ vertex-disjoint unbalanced cycles, and $R=\row\mathfrak S$. Let
$C$ be a copy matrix on a set $E'$ of copies (\cref{lem:split:copies}), put $R'=\{y\in\Q^{E'}:Cy\in R\}$, let
$J\subseteq E'$, $\Sigma_J$ a diagonal sign matrix on all copies, and $U=\Sigma_JR'$. Suppose that the section
$R'[J]$ contains $\ones$ and has at most $c$ nonzero binary vectors with pairwise disjoint supports, and that
$U=\ker T_U$ for an integral matrix with $[T_U;F_U]$ of independent rows, $k_0$ rows in $F_U$, and maximal minors
at most $D$ in absolute value. Then for every nonnegative $x\in U$ supported on $J$ with $F_Ux$ integral and
$\norm{x}_\infty\le1/c_{\mathrm r}$ there are a subset $J'$ of its support and a nonnegative $x'\in U$ supported on
$J'$ with $F_Ux'=F_Ux$ and $\norm{x'}_\infty\le c_{\mathrm r}\norm{x}_\infty$, such that the section $U[J']$ is the
kernel of a TU matrix.
\end{lemma}

In the row space the coordinates are differences of signed vertex potentials through the blocks. Pinning copies
forces potentials to zero, and once the forced zeros break every unbalanced cycle of the link graph the section is
a TU kernel. The proof (\cref{app:box:rows}) bounds all potentials on binary vectors by $3c+2$, cuts short unbalanced
cycles by bounded pin sets, and for long cycles constructs many cuts with bounded overlap, one of which keeps the level
$F_Ux$ (otherwise their separating functionals would contradict a determinant bound).

\subsection{Slicing}

The last tool enforces equations $Fy=t$ on a set that only a linear optimization oracle describes, provided
mixtures can be replaced by exact points. Compare the tilting of the cost in the proof of the theorem on
ordered equations \cite[Section~10]{GroupIP}.

\begin{lemma}[Exact slices from linear optimization]\label{lem:box:slice}
Let $F\in\Z^{k_0\times E}$, $t\in\Z^{k_0}$ and $p,\ell,u\in\Z^E$ with $\ell\le u$, $N=|E|$, and let
$X\subseteq[\ell,u]\cap\Z^E$ be accessible only through an oracle that returns $\max_{x\in X}a\T x$ and a
maximizer for integral $a$, or reports $X=\emptyset$. Suppose that for every integral price and every convex
combination of points of $X$ with mean level $t$ there is $x\in X$ with $Fx=t$ of price at least the mean. Then
$\max\{p\T x:x\in X,\ Fx=t\}$ can be solved, by returning a maximizer or reporting that no $x\in X$ has $Fx=t$, with
at most $1+|FX|$ oracle calls, and for fixed $k_0$ the work outside the calls is polynomial in $N+|FX|$.
\end{lemma}

\begin{proof}
Encode the point in the low digits of the price, as in \cite[equation~(2.1)]{GroupIP}: with
$b_0=2+\sum_i(u_i-\ell_i)$ put $a(x)=b_0^Np\T x+\sum_ib_0^{i-1}(x_i-\ell_i)$, so that the optimal value
of $a$ determines a maximizer. Let $b_1$ exceed $|a(x)|$ for every $x$ in the box. Starting with no recorded points,
minimize $z$ over $(z,\alpha)\in\R\times\R^{k_0}$ subject to $z\ge-b_1$ and
$z\ge a(x)+\alpha^{\mathsf T}(Fx-t)$ for the recorded points $x$; at an optimum, ask the oracle for a maximizer over $X$
of $a(x)+\alpha^{\mathsf T}(Fx-t)$ multiplied by a positive common denominator of the entries of $\alpha$, which up to
an additive constant is an integral linear price, and record it if it violates its constraint. If the oracle reports
$X=\emptyset$, report that no exact point exists. The constraints depend on $\alpha$ only through its
component in the span of the recorded vectors $Fx-t$, so we restrict $\alpha$ to that span, written in a basis of it.
With the row $(1,0)$ of the bound $z\ge-b_1$, the constraint matrix then has full column rank, so the feasible region,
which is bounded below in $z$, has an optimal vertex. Each of these linear programs has at most $k_0+1$ variables, so
for fixed $k_0$ it is solved by enumerating the square subsystems of constraints, polynomially many, and keeping the best
feasible solution among them. A recorded point is the
maximizer for its level, so each round adds a new level, and there are at most $|FX|$ rounds. At termination
$z$ bounds every exact value from above. Eliminating $\alpha$ by Fourier--Motzkin elimination
\cite[Section~12.2]{Schrijver} writes the optimal $z$ as a convex combination of the constraints cancelling
$\alpha$. If $z=-b_1$, no $x\in X$ has $Fx=t$, since such a point would give $z\ge a(x)>-b_1$, and we report this.
Otherwise the bound $z\ge-b_1$ has weight zero, since dropping its weight and renormalizing would give a valid bound
above $z$; so $z$ is the value of a mixture of recorded points of mean level $t$. By hypothesis an exact point attains
at least this value, so $z$ is the exact optimum, and the digits decode it.
\end{proof}

\subsection{Finding the least modulus for an exact price}\label{sec:pricing}

In \cref{lem:box:slice} the hypothesis about mixtures has to hold on the set
queried by the oracle. We will know that it holds after imposing a congruence
for some bounded modulus, without knowing that modulus. We now show how to
find the first modulus for which a certificate works. The search reuses
information even when successive moduli do not divide one another.

Let $F,t,p,\ell,u,N$ be as in \cref{lem:box:slice} and fix an ordering of $E$.
Here $X\subseteq[\ell,u]\cap\Z^E$ denotes the set \emph{before} the congruence.
Write
\[
 h(x)=Fx-t,\qquad X_j=\{x\in X:h(x)\in j\Z^{k_0}\}\quad(j\ge1),
 \qquad X_{=}=\{x\in X:h(x)=0\}.
\]
We call $Fx$ the \emph{level} of $x$. Put $Q=2+\sum_i(u_i-\ell_i)$ and
$p_{\min}=\min_{\ell\le x\le u}p\T x$, computed by choosing one endpoint in
each coordinate. Use the affine profit
\begin{equation}\label{eq:pricing:radix}
 a(x)=1+Q^N(p\T x-p_{\min})+\sum_{i=1}^N Q^{i-1}(x_i-\ell_i).
\end{equation}
It is positive on $X$. The last sum lies between $0$ and $Q^N-1$,
so the refinement preserves strict profit comparisons. The low $N$ digits of
$a(x)-1$ recover $x-\ell$.

An \emph{exact price certificate at modulus $j$} is a pair
$(z,\lambda)\in\Q\times\Q^{k_0}$ satisfying
\begin{equation}\label{eq:pricing:bound}
 z\ge0,\qquad z+\lambda\T h(x)\ge a(x)\quad(x\in X_j),
\end{equation}
with either $z=0$ or $z=a(x^*)$ for some $x^*\in X_{=}$.
The first case certifies emptiness of $X_{=}$. In the second, the bound is
tight at $x^*$, which therefore maximizes both $a$ and $p\T x$ on $X_{=}$.
The least modulus refers to this fixed refinement and these equations.

\begin{proposition}[Least modulus for affine pricing]\label{prop:pricing}
Suppose membership in $X$ can be tested and, for each $j$ tried, an oracle
optimizes integral linear objectives on $X_j$, returning a maximizer or
reporting emptiness. Suppose that for some $M\ge1$ every convex combination
of points of $X_M$ with mean level $t$ has mean refined profit at most
$a(x)$ for some $x\in X_{=}$. Without being given $M$, one can find the least
modulus $m$ admitting an exact price certificate, return the certificate and
solve the exact problem. Then $m\le M$. There are at most $|FX|+m$ oracle
calls in total, where $FX=\{Fx:x\in X\}$, and at most $m$ membership tests.
For fixed $k_0$ the remaining work is polynomial in $N+|FX|+m+1$.
\end{proposition}

\begin{proof}
Keep a single list $\mathcal L$, initially empty, as $j$ runs through
$1,2,\ldots$. For a given $j$ minimize $z$ subject to \eqref{eq:pricing:bound}
with only the constraints indexed by $\mathcal L\cap X_j$ and the bound $z\ge0$.
The congruence alone tests which recorded points to use. The program is feasible
and bounded below. As in \cref{lem:box:slice}, keep a basis of the columns
of the matrix of recorded residuals in this program and set the omitted
multipliers to zero. This preserves all attainable values on the recorded
points. Together with the row $z\ge0$ the reduced system has full column rank,
so we may find an optimal vertex by enumerating square subsystems.

At the resulting $(z,\lambda)$, maximize $a(x)-\lambda\T h(x)$ on $X_j$.
One oracle call suffices after dropping the constant term and clearing
denominators by a positive multiplier. If the returned point violates the
bound, add it to $\mathcal L$ and repeat at the same $j$. Otherwise, including
when $X_j$ is empty, the bound is valid on $X_j$ and its intercept is the
smallest possible nonnegative one.

If $z=0$, stop. If $z>0$ is integral, decode the low digits of $z-1$ and test
the resulting point for membership in $X$, level $t$, and refined profit $z$.
Stop if all three tests pass. In all other cases advance to $j+1$.
Indeed, any exact optimizer has refined profit at most the minimum intercept.
If a certificate is tight there, its intercept must equal that minimum.
The decoding is unique, so a failed test excludes every certificate at this $j$.

Every violation adds a previously unrecorded level. All points at a given
level have the same residual and the same eligibility for each congruence.
A maximizing point returned for this level therefore has the largest refined
profit of the entire level in $X$. Its constraint suffices for that level at
every later iteration where the level is eligible. This gives at most $|FX|$
violations over the entire search and one final call at each modulus.

To see why the search stops by $M$, suppose we reach its final call.
If the minimum intercept is positive, linear programming duality gives
nonnegative weights on the recorded constraints at this modulus, summing
to one, with weighted residual zero and weighted profit $z$. Indeed the
dual weight on the slack bound $z\ge0$ is zero. Vanishing on the retained
columns implies vanishing on all columns by their linear dependence.
The hypothesis supplies an exact point of profit at least $z$, and the
valid bound forces equality. Decoding therefore succeeds.

For the resource bounds, form all powers up to $Q^N$ by multiplication.
Their bit lengths are $O(1+N\log Q)$. Each restricted price program has at
most $k_0+1$ variables and at most $1+|FX|$ inequalities. Solve each square
system afresh by determinants of the integral data, retaining a positive
common denominator. Integrality and digit tests then use division with
remainder on integers. No new system contains a previous multiplier.
Recorded points lie in the original box, so the data, determinants and
cleared objective coefficients have polynomial bit length in the input
size and $\log(m+1)$. This proves the stated bounds.
\end{proof}

\paragraph{Why test successive moduli?}
Take $X=\{(-3,1),(0,0),(3,1)\}$ in $[-3,3]\times[0,1]$, with
$Fx=x_1$, $t=0$ and profit $x_2$. The base is $Q=9$ and the three
refined profits in the displayed order are $91,4,97$.
At modulus one, averaging the two endpoints forces $z\ge94$, whereas
the only exact point has profit $4$. Modulus two keeps just that point,
so $(z,\lambda)=(4,0)$ works. Modulus three brings both endpoints
back and again precludes a certificate. Thus success need not persist
as the integer modulus increases.

\subsection{Proof of Theorem C}\label{sec:proof-c}

Recall \cref{thm:box-opt}: $D,g\ge1$ and $h,q\ge0$ are fixed; $\mathfrak S$ is an independent system of TU blocks coupled
through a signed graph whose link graph has no $q+1$ vertex-disjoint unbalanced cycles; $R$ is $\ker\mathfrak S$ or $\row\mathfrak S$;
and $Z\subseteq R$ is given by an integral basis matrix, has codimension at most $h$ in $R$, and
$\mur(R),\mur(Z)\le D$.

\begin{proof}[Proof of \cref{thm:box-opt}]
\emph{Localization and equations.} By \cref{lem:prelim:clip} applied to $y_0+Z$ we may assume that the box is finite
with widths at most $2(\dim Z+g-1)D\le2(N+g-1)D$. Choose integral rows $\Theta^{\mathsf T}$ forming a lattice basis of $(R^\perp)_\Z$ and extend them
by $k_0\le h$ rows $F$ with entries at most $D-1+hD$ in absolute value to a lattice basis of $(Z^\perp)_\Z$
(\cref{lem:prelim:short} for $R^\perp\subseteq Z^\perp$, since $\mur(R^\perp)=\mur(R)$ and $\mur(Z^\perp)=\mur(Z)$). Since
$\mur(Z^\perp)=\mur(Z)$ (\cref{lem:prelim:lattice}(ii)), every maximal minor of $[\Theta^{\mathsf T};F]$ is at most $D$ in absolute
value, since $[\Theta^{\mathsf T};F]$ is a lattice basis of $(Z^\perp)_\Z$ and its maximal minors have gcd one
(\cref{lem:prelim:lattice}(i)); these two bounds are all that is used about $\Theta^{\mathsf T}$ and $F$. A point $y\in\Z^E$
lies in $y_0+Z$ if and only if $\Theta^{\mathsf T}y=\Theta^{\mathsf T}y_0$ and $Fy=t:=Fy_0$; if $\Theta^{\mathsf T}y_0$ or $t$
is not integral the problem is infeasible. If $k_0=0$, \cref{thm:box:whole} solves the
problem, so let $k_0\ge1$.

\emph{The relaxation.} We prove below the following splitting claim.

\begin{stepclaim}\label{clm:box:split}
There is $B$ depending only on $D,h,q$ such that every $z\in R_\Z$ with $Fz=n\zeta$, $\zeta$ primitive and
$n\ge1$, is a conformal sum of vectors of $R_\Z$ with levels $j\zeta$, $1\le j\le B$.
\end{stepclaim}

Let $X$ be the integral points of the narrowed box in $y_0+R$ with label $r$.
Membership is tested by the box bounds, $\Theta^{\mathsf T}y=\Theta^{\mathsf T}y_0$
and the group equation. Given the claim, \cref{lem:split:interp} with
$\Theta^{\mathsf T},F,\gamma$ supplies an $M$ bounded in terms of $D,g,h,q$.
Use the negative of the linear part of \eqref{eq:pricing:radix} as the price
in that minimization lemma. The additive constant cancels on averaging.
This proves exactly the mixture hypothesis of \cref{prop:pricing}.

For each tested $j$ use \cref{thm:box:whole} on $y_0+R$ with the label
$(\gamma\T y,Fy\bmod j)$ and target $(r,t\bmod j)$ in
$G\times(\Z/j\Z)^{k_0}$. This is the oracle on $X_j$. Its group order
is at most $gM^h$, so one program for a fixed bound on that order suffices.
This use of a bound in selecting the oracle is distinct from supplying the
search with a stopping modulus. Each coordinate of $Fy$ ranges over an
interval of length at most $2N(N+g-1)D(D-1+hD)$. Hence $|FX|$ is polynomial
in $N$ for fixed parameters. \Cref{prop:pricing} solves the exact problem
in strongly polynomial time and gives the least successful modulus for
the chosen refinement.

\emph{The splitting test.} We prove \cref{clm:box:split} by \cref{lem:split:copies} for $\Theta^{\mathsf T}$ and $F$, with
$k=k_0$; here $\ker_\Z\Theta^{\mathsf T}=R_\Z$. It suffices to verify the copy test with constants $\rho$ and $s$
depending only on $D,h,q$, chosen at the end. Fix a copy matrix $C$ on a set $E'$, a set $J\subseteq E'$ whose section
$\sect{\ker(\Theta^{\mathsf T}C)}{J}$ contains $\ones_J$ and has at most $k_0$ nonzero binary vectors with pairwise
disjoint supports, and a diagonal sign matrix $\Sigma_J$ on $E'$. Put $\Theta'=\Theta^{\mathsf T}C\Sigma_J$ and
$F'=FC\Sigma_J$. The matrix $[\Theta';F']$ consists of signed repeated columns of $[\Theta^{\mathsf T};F]$, every
original column present, so it keeps the full row rank and the minor bound $D$. Let $x\ge0$ in $\ker\Theta'$ be
supported on $J$ with $\norm{x}_\infty\le\rho$ and $b=F'x\in s\Z^{k_0}$. We must find a binary $z$ supported on $J$
with $\Theta'z=0$ and $F'z=b$.

\emph{A TU section.} We find $J'\subseteq J$ such that the section of $\ker\Theta'$ on $J'$ is a TU kernel and the
equations $\Theta'x=0$, $F'x=b$ still have a nonnegative solution supported on $J'$ and bounded by $1/n_1$, for a
fixed $n_1$ to be chosen. For a row space this is \cref{lem:box:rows} with $c=k_0$, $T_U=\Theta'$ and $F_U=F'$: its
hypotheses on the section are those of the copy test, $\ker\Theta'=\Sigma_JR'$, and its bound applies when
$\rho\le1/(n_1c_{\mathrm r})$. For a kernel, the section of $\ker(\Theta^{\mathsf T}C)$ on $J$ is again the kernel of a
system (blocks with signed repeated or deleted columns; a private circuit either cancels two copies of a column or is
an original circuit), with the same lists and packing bound, so \cref{lem:box:pins} gives at most $\Pi$ zero pins
leaving a TU kernel, also after signing. To remove the pins, impose $0\le x\le1/n_1$ on $J$, which $x$ satisfies when
$\rho\le1/n_1$, and move $x$ along dependences of its fractional columns, never increasing the sum of the pinned
entries. At a basic solution every positive entry is at least $1/(n_1D)$ by Cramer's rule, while the pinned sum is at
most its initial value, which is at most $\Pi\rho$ and below $1/(n_1D)$ when $\rho\le1/(2n_1D(1+\Pi))$. So all pinned entries vanish; let
$J'$ be the unpinned set.

\emph{Rounding.} Choose independent TU equations $T''$ for the section of $\ker\Theta'$ on $J'$; they form a lattice
basis of their span, and we extend them by at most $k_0$ rows $F''$ to a lattice basis of the row space of
$[\Theta';F']$ restricted to $J'$. This space is a coordinate projection of the row space of $[\Theta';F']$, so its $\mur$ is
at most $D$ (\cref{lem:prelim:minors}(i)), and so are the maximal minors of $[T'';F'']$. Let $x^1\ge0$ be the
solution on $J'$ found above, with $\Theta'x^1=0$, $F'x^1=b$ and $x^1\le1/n_1$ (the moved $x$ for a kernel, the $x'$ of
\cref{lem:box:rows} for a row space). For every $v$ on $J'$ with $\Theta'v=0$ and $F'v=b$ the level $F''v$ is determined by
$(0,b)$: a row $f$ of $F''$ lies in the row space of $[\Theta';F']$ restricted to $J'$; extend a column basis of this
restriction to a column basis of $[\Theta';F']$ and solve $\lambda\T[\Theta';F']=f$ on the first part and $=0$ on the added
columns. The restriction of $\lambda\T[\Theta';F']$ to $J'$ and $f$ lie in the row space of the restriction and agree on a
column basis of it, so they are equal, and $fv=\lambda\T(0,b)$. By Cramer's rule $\lambda$ has denominators dividing
$D!$, so if $b$ is divisible by $D!\,s_1$ then $F''x^1$ is divisible by $s_1$. If $F''$ has no rows, then $b=F'x^1=0$ and
the zero vector will do. Otherwise, choosing $s_1$ a common multiple of the moduli of \cref{thm:split:main}(ii) for
ranks at most $h$ and bound $D$, and $1/n_1$ below its thresholds, rounding gives a binary kernel vector $z$ on $J'$
with $F''z=F''x^1$, hence with $\Theta'z=0$ and $F'z=b$. So the copy test holds with $s=D!\,s_1$ and
$\rho=\min\set{1/(n_1c_{\mathrm r}),1/(2n_1D(1+\Pi))}$, where $c_{\mathrm r}$ and $\Pi$ are the constants of
\cref{lem:box:rows,lem:box:pins} for $c=k_0$, maximized over $k_0\le h$. These depend only on $D,h,q$, which proves
\cref{clm:box:split} and the theorem.
\end{proof}

\subsection{One price certificate for each slice of the box problem}\label{sec:product-prices}

\begin{proof}[Proof of \cref{cor:box:pricing}]
In \cref{sec:main:box} we split the target label between the two factors
and solve them independently. To price a whole slice, keep the original
label constraint until we need to optimize over a congruence relaxation.

Use the finite box and the translates $v+Z$ enumerated in \cref{sec:main:box},
where $v=y_\tau$ and $Z=Z^{\mathrm{row}}\oplus Z^{\ker}\subseteq
R^{\mathrm{row}}\oplus R^{\ker}=R$. On each factor $i$ take the equations
$T_i=\Theta_i^{\mathsf T}$ for $R^i$ and the extra rows $W_i$ cutting out
$Z^i$ inside $R^i$, as in \cref{sec:proof-c}. We use the same equations
on every translate and keep the box from \cref{sec:main:box}, without
narrowing it separately for different label targets.
Write $T=\operatorname{diag}(T_i)$ and $W=\operatorname{diag}(W_i)$. Here $W$ denotes a matrix,
not the scalar box width of \cref{sec:main:box}.
Then $v+Z$ is given by $Ty=Tv$, $Wy=t:=Wv$. Discard a translate if
$Tv$ or $t$ is nonintegral. Every feasible point belongs to exactly one
remaining translate, since its value of $\tau$ is unique. The bounds on
the two codimensions and minor ratios in \cref{sec:main:box} give the
claimed bounds on $W$. As in \cref{sec:proof-c}, the narrow box now
bounds $|WX|$ by a polynomial in $N$ for fixed $D,g$.

\emph{Combining the splittings.}
Take a common integral bound $B\ge1$ in \cref{clm:box:split} for the
factors with extra rows, and put $H=B!$. We show that $T,W$ have
splitting bound $(B+1)H$. Suppose $z\in\ker_\Z T$ has $Wz=n\zeta$
for $n\ge1$ and primitive $\zeta$. For a nonzero component $\zeta_i$
write $\zeta_i=d_i\eta_i$ with $d_i\ge1$ integral and $\eta_i$ primitive.
Split $z_i$ conformally into parts of levels $j\eta_i$, $1\le j\le B$.
The coefficients $j$ sum to $nd_i$. Group equal coefficients $j$
in batches of $H/j$ parts. The unused coefficients sum to less than
$BH$, since each size leaves a remainder of weight less than $H$.

Whenever $n\ge(B+1)H$, this gives at least $d_i$ full batches on
each such factor, since $nd_i-BH\ge Hd_i$. Take $d_i$ batches there
and the zero vector on any factor with $\zeta_i=0$. The combined part
has level $H\zeta$ and is conformal to $z$. Remove it and repeat
with $n-H$. The final remainder has positive coefficient less than
$(B+1)H$ and includes any untouched zero-level component. This proves
the bound without requiring the two factors to have the same primitive
direction.

Apply \cref{lem:split:interp} to $T,W$ with the original label and the
negative linear part of the refined profit. It supplies the mixture
hypothesis of \cref{prop:pricing} with a modulus bounded in terms of
$D,g$. For a trial modulus $j$, implement one optimization over $X_j$
by trying all $|G|$ splits of $r$ as in \cref{sec:main:box}.
The extra residues $W_i y_i\bmod j$ have prescribed targets on their
own factors. Thus each split needs at most two calls to
\cref{thm:box:whole}, with bounded group orders. Take the best feasible
pair. Membership in $X$ uses just the bounds, $Ty=Tv$ and the label.
If $W$ has no rows, take $m=1$ directly, with intercept
the maximum refined profit or zero for an empty set. For $N=0$ use
the singleton empty vector if the label permits it, and the empty set
otherwise. Otherwise \cref{prop:pricing} gives the
least modulus and the stated count of optimizations. Comparing the
slice optima and using the stored direction, if any, completes the
original reduction.
\end{proof}

\clearpage
\section{Open questions and future directions}\label{sec:intro:open}
\label{sec:open-questions}

For every fixed $\Delta$ the exponent of the polynomial in \cref{thm:main}
is independent of the dimensions and the numerical data. Two questions
remain even for the original integer program \eqref{eq:intro:ip}.
Can we specify the algorithm given $\Delta$? Can we keep the same exponent
as $\Delta$ varies? We start with these questions, then turn to the
structure and optimization results separately. We include both questions
about the general problem and possible improvements to the present proof.

\subsection{Effective bounds and dependence on the parameters}\label{sec:open-quantitative}

\begin{question}[A single algorithm]\label{q:effectivity}
Can one compute all the structural thresholds needed in
\cref{thm:main,thm:box} from $\Delta$ and the group order bound $g$?
More generally, is there a single algorithm that takes these bounds as
input and runs in strongly polynomial time for every fixed pair?
\end{question}

The first question is about this proof. For example, Theorem~A gives a
bound $C(D)$ by ruling out a sequence of minimal counterexamples.
The algorithm for finding the nearby regular space uses a bound as input
to its construction. The pricing search in \cref{prop:pricing} needs no
stopping modulus. It detects success from an affine bound and a point attaining it,
or from a certificate of emptiness. Can one similarly recognize a
sufficiently good structural approximation without knowing its guarantee?

\begin{question}[Fixed-parameter tractability]\label{q:fpt}
Can \eqref{eq:intro:ip} be solved in $f(\Delta)(m+n+1)^c$ operations for a
computable function $f$ and an absolute constant $c$, with the corresponding
bound on the bit lengths of stored numbers? What changes if we allow a
group constraint and replace $f(\Delta)$ by $f(\Delta,g)$?
\end{question}

Even with explicit bounds, the enumeration in \cref{sec:main:box} puts a
parameter in the exponent. Each of a bounded number of equations ranges
over polynomially many values. An improvement would have to handle these
values together, or find a different reduction.

\begin{question}[Small determinant bounds]\label{q:small-delta}
Can one obtain an explicit low-degree algorithm for the trimodular case
of \cite{Trimodular}? Is there a direct strongly polynomial algorithm for
$\Delta=4$ that avoids the grid and wall arguments of Part~II?
\end{question}

\begin{question}[Proximity, randomization and parallelism]\label{q:proximity-random}
In the labeled box problem, how close must some integer optimum be to
a given optimum of the continuous relaxation when both optima exist?
Can the dependence on dimension in the width $2(\dim L+g-1)D$ of
\cref{lem:prelim:clip} be reduced or eliminated? See \cite{CKPW} for
related proximity bounds. Can randomization simplify the algorithm?
For fixed parameters, which steps can be performed in polylogarithmic
parallel time with polynomially many processors in the bit model?
\end{question}

\subsection{Beyond the original integer program}\label{sec:open-ip-extensions}

\begin{question}[Recognition and guarantees outside the promise]\label{q:recognition}
For fixed $\Delta$, can one recognize $\Delta(A)\le\Delta$ in strongly
polynomial time? A weaker goal is to accept any integral matrix $A$ and
either solve the given instance of \eqref{eq:intro:ip} or exhibit a
rank-order minor of absolute value greater than $\Delta$.
Can one meet that goal without a separate recognition algorithm?
\end{question}

\begin{question}[Mixed variables, nonlinear objectives and coupled blocks]\label{q:extensions}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item Does the algorithm extend to
$\max\{c^\top x+d^\top y:Ax+By\le b,\ x\in\Z^{n_1},\ y\in\R^{n_2}\}$
when $[A\ B]$ is integral of full column rank with maximal minors bounded
by $\Delta$ in absolute value, $b$ is integral and $c,d$ are rational?
\item Which nonlinear objectives can replace the linear one in a bounded
box? A first case is minimization of a sum of univariate convex quadratics
with rational coefficients. For more general separable convex or submodular
functions, what information about each function must be supplied?
\item Suppose a bounded number of rows or columns couples many blocks
whose rank-order minors are bounded. Which restrictions on these rows or
columns give polynomial bounds on the number of values a piece must
pass to its neighbor in \cref{thm:tree}?
\end{enumerate}
\end{question}

\begin{question}[Integer hulls and counting]\label{q:polyhedral}
For which subclasses do the integer hulls of $\Delta$-modular systems
have polynomial-size extended formulations, that is, descriptions as
projections of polyhedra with polynomially many inequalities? When do
boundedly many rounds of Chv\'atal--Gomory or split cuts suffice?
For bounded polyhedra, which additional restrictions allow efficient
approximate counting or nearly uniform sampling of their integer points?
\end{question}

The optimization result by itself gives no compact formulation. The
lower bounds for congruence-constrained matching in \cite{JSY,NNZ}
make it important to distinguish the original variables, extended
formulations and the addition of a label constraint. Exact counting
already includes counting perfect matchings in bipartite graphs at
$\Delta=1$, by imposing the degree equations on the edge variables.

\begin{question}[More general labels]\label{q:congruences}
For fixed $\Delta$, does polynomial-time optimization remain possible
when the group is given by its addition table and its order grows, for
example a cyclic group of order polynomial in $m+n$? What can be done
for a fixed nonabelian group if the constraint specifies an ordered
product $g_1^{x_1}\cdots g_n^{x_n}=r$?
\end{question}

The encoding matters. For a cyclic group given only by a binary modulus,
a single congruence on binary variables can impose a subset sum equality
by taking the modulus larger than the target and the sum of the nonnegative
weights. Writing the whole addition table can then require exponentially
more space. In the nonabelian case the product depends on the order, so
combining labels of two interlaced sets of coordinates requires more
information than their two products.

\subsection{Matroid structure and the geometry of rational spaces}\label{sec:open-matroid}

\begin{question}[Binary distance and Fano minors]\label{q:binary-regular-distance}
Does a function $\Phi$ exist such that
$\dreg(V)\le\Phi(\layers(V))$ for every binary space $V$?
Equivalently, can we bound distance to regularity in terms of the Fano
packing number $\pack(V)$ alone? For reductions of rational spaces,
can we bound $\dreg(\bin L)$ in terms of the $2$-adic spread $\spr(L)$
alone, allowing arbitrarily large odd minors?
\end{question}

Here $\layers$ counts nonregular layers and $\pack$ counts summands in
a coordinate minor that is a direct sum of Fano planes and their duals
(\cref{def:arith:layers,thm:arith:packing}). The two binary formulations
are equivalent by \cref{thm:arith:packing}. A positive answer would
give the bound in terms of the spread by \cref{thm:arith:layers}.
The proof of Theorem~A uses the rational space itself at several points.

\begin{question}[Sharp structure bounds]\label{q:structure-odd-primes}
The lower bound in \cref{cor:arith:lower} is $\lfloor\log_2 D\rfloor$.
Can $C(D)$ in Theorem~A be polynomial, or even linear, in $\log(2D)$?
Can the $O(\beta^2)$ distance in Theorem~B be reduced to $O(\beta)$?
Can one classify highly connected spaces directly, up to a bounded
change in rank, in the spirit of Seymour's theorem~\cite{Seymour}?
\end{question}

\paragraph{Odd primes.}
For a prime $p$ let $L_p=\Lz\bmod p$ (\cref{sec:prelim}). For odd $p$ and $\mur(L)\le D$, the space $R$ of
\cref{cor:near-signed} satisfies $\dist(L_p,R_p)\le\dist(L,R)\le K_D^2$, by \cref{lem:prelim:minors}(ii) as in the
example after \cref{thm:approx}. The matroid of $R_p$ is that of $R$, since the absolute values of the nonzero normalized
maximal minors of $R$ are powers of two, and it is representable over every field of characteristic other than $2$. Is $L_p$ within
distance bounded in terms of $D$ and $p$ of a subspace of $\F_p^E$ whose matroid is representable over every field,
that is, regular? Some distance is needed. The row space of the matrix with rows $(1,0,1,1)$ and $(0,1,1,-1)$ has
$\mur=2$, and its reduction modulo $3$ represents the uniform matroid $U_{2,4}$, which is not binary.

Can information at several primes simplify the rational construction
in \cref{sec:approx}? What can be said if we bound only the spread of the
$p$-adic valuations of the nonzero maximal minors?

\paragraph{Distinct columns.}
Heller's theorem bounds the number of distinct columns of a TU matrix with $s$ rows by $s^2+s+1$
\cite[Theorem~21.4]{Schrijver}. For matrices of rank $s$ whose rank-order minors are at most $\Delta$ in absolute
value, the bounds of Geelen, Nelson, and Walsh and of Paat, Stallknecht, Walsh, and Xu (\cref{sec:intro:prior}) have
the form $s^2+c(\Delta)s$. Theorem~A holds for every coordinate minor of $\bin L$, without connectivity assumptions.
Can Theorems~A and~B determine the largest number of distinct columns exactly, for every fixed $\Delta$ and
every~$s$?
How does the answer change if we count only nonzero columns up to
proportionality?

\subsection{Directed grids, transversals and terminal tables}\label{sec:open-comb}

\begin{question}[Directed grids and labeled cycles]\label{q:directed-grid-ep}
How large must the order of an intersecting bramble be to force a
subdivision of $\dwall_r$ in \cref{thm:cycles:grid}? Can the tower bound
be reduced to a single exponential, or even a polynomial, in $r$?
In \cref{thm:cycles:words}, can the number of vertices deleted be made
polynomial in the group order for fixed unbalanced-cycle packing bound?
Which sets of allowed cycle labels admit an analogous alternative between
packing disjoint cycles and hitting all of them?
\end{question}

\begin{question}[Polynomial tests over several fields]\label{q:multi-prime-supermod}
For two prime fields, \cref{lem:transv:tensor} uses $[16(d_P+1)]^d$
positions. For a fixed number of primes, can one keep the bound singly
exponential in the multilinear degree $d$ with the other degrees fixed?
What is the best corresponding bound on the size of a set meeting every
positive set in \cref{thm:transv:main}? Can the same method handle
further congruence constraints on submodular minimization?
\end{question}

\begin{question}[Unique minor realizations]\label{q:unique-minor-width}
In \cref{thm:amalgam:unique} a unique partition into elements to contract
and elements to delete bounds the width of a linear order in terms of
the size $h$ of the retained set. Can one give an effective, preferably
polynomial, bound in $h$? Does the conclusion extend to matroids over
every fixed finite field, or to rational representations of bounded
maximal-minor ratio?
\end{question}

\begin{question}[Four or more terminals]\label{q:discrete-convexity}
Which properties of the three-terminal tables in
\cref{def:tables:exchange,thm:tables:planar} survive with four or more
terminals, or when a TU block is replaced by one of bounded maximal-minor
ratio? Can the algorithms for potentials and balances in
\cref{sec:potentials} be obtained from a common optimization theorem
for these tables?
\end{question}

\subsection{Splitting, interpolation and pricing}\label{sec:open-splitting}

\begin{question}[Bounds for conformal splitting and interpolation]\label{q:conformal-splitting}
In \cref{lem:split:interp} one can take
$S=2(k+1)B_G\cdot B_G!$, where $B_G=|G|B$ and $B$ is the splitting
bound. Can a period polynomial in $k$ and $B_G$ suffice? How small
can one make $B$ for the systems in Theorem~C? How does it compare
with the number of parts in a conformal decomposition of a Graver
element as in \cref{cor:split:graver}?
\end{question}

\begin{question}[The least modulus for an exact price]\label{q:least-modulus-pricing}
Which other problems admit a bounded modulus in \cref{prop:pricing}?
Examples to test include matching and matroid intersection with a
fixed number of extra equations for which optimization subject to
congruences is available. How small is the first successful modulus on
nearly TU instances? Can the affine bounds improve a branch-and-cut
algorithm even before the first successful test?
\end{question}

The period in the interpolation lemma works for every integral objective.
The search in \cref{sec:pricing} asks only about one refined profit and one
target. It would be useful to measure the gap between these two guarantees,
including how much it depends on the choice of equations and tie breaking.

\appendix
\clearpage
\phantomsection\label{guide:appendices}
\addcontentsline{toc}{section}{Guide to the appendices}
\noindent{\Large\color{ink}\bfseries Guide to the appendices}\par\medskip
\noindent Follow a link in the left column for the statement and a link in the
right column for its proof. Part~I derives the main results in \cref{sec:main-proofs}.
The full computation model is in \cref{app:model}. The proof of
\cref{cor:box:pricing} is in the main text, in \cref{sec:product-prices}.
\par\medskip
\begingroup\centering\small
\renewcommand{\arraystretch}{1.05}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.69\linewidth}>{\raggedright\arraybackslash}p{.27\linewidth}@{}}
\toprule
Results of the main text & Proved in\\
\midrule
\multicolumn{2}{@{}l}{\emph{Theorem~A. Binary approximation (Part~II)}}\\
\Cref{thm:arith:pairing} (Linking pairing), \cref{thm:arith:packing} (Layers and packing)
  & \Cref{sec:app:pairing,sec:app:packing}\\
\Cref{lem:dist:attach,thm:dist:graphic,lem:dist:display,thm:dist:readout} & \Cref{sec:app:attach,sec:app:readout}\\
\Cref{thm:dist:reduction} (Reduction theorem) & \Cref{sec:app:reduction,sec:app:redproof}\\
\Cref{thm:dist:compress} (Compression stability) & \Cref{sec:app:compress}\\
\Cref{thm:dist:sumtree} (Signed sum trees), used for Theorem~B as well & \Cref{sec:app:sumtree}\\
\Cref{thm:dist:recovery} (Regular recovery) & \Cref{sec:app:recovery}\\
\Cref{prop:cliques:replace}, \cref{thm:cliques:spanning} and \cref{lem:cliques:modular}
  & \Crefrange{app:cliques:replace}{app:cliques:modular}\\
\Cref{prop:cliques:balance,prop:cliques:hub,thm:cliques:frame} & \Crefrange{app:cliques:balance}{app:cliques:frame}\\
\Cref{thm:cliques:wall} (Walls from grids) & \Cref{app:cliques:wall}\\
\Cref{lem:disk:blocks,lem:disk:clusters,lem:disk:sparse,lem:disk:patch,thm:disk:square}
  & \Crefrange{sec:diskapp:blocks}{sec:diskapp:square}\\
\Cref{lem:disk:jordan,lem:disk:annulus,thm:disk:apex,thm:disk:deep} & \Crefrange{sec:diskapp:plane}{sec:diskapp:deep}\\
\Cref{thm:amalgam:bordered} (Bordered representations), \cref{thm:amalgam:unique}
  & \Crefrange{sec:diskapp:unique}{sec:diskapp:pairing}\\
\Cref{lem:amalgam:laminar,lem:amalgam:sample,lem:amalgam:swap,lem:amalgam:cylinder}, \cref{thm:amalgam:tests}
and \cref{prop:amalgam:transport} & \Crefrange{sec:diskapp:conv}{sec:diskapp:transport}\\
\Cref{thm:amalgam:disk} (Graphic amalgam at a deep disk or an apex grid) & \Cref{sec:diskapp:disk}\\
\midrule
\multicolumn{2}{@{}l}{\emph{Theorem~B. Rational approximation (Part~III)}}\\
\Cref{lem:approx:tree,lem:approx:sign,thm:approx:lift} & \Crefrange{app:approx:tree}{app:approx:lift}\\
\midrule
\multicolumn{2}{@{}l}{\emph{Theorem~C. Optimization (Part~IV)}}\\
\Cref{lem:signed:host} (Graphic host reduction) & \Cref{app:host}\\
\Cref{thm:tables:planar} (Planar three-terminal networks) & \Cref{app:planar}\\
\Cref{thm:cycles:grid} (Directed grid theorem for intersecting brambles) & \Cref{app:grid}\\
\Cref{thm:cycles:cut} (Cut theorem for signed graphs) & \Cref{app:cut}\\
\Cref{thm:cycles:words}(i) (Labels of words after bounded deletion) & \Cref{app:fence,app:words}\\
\Cref{prop:cycles:balance}(i) (Cutwidth and balancing) & \Cref{app:balance}\\
\Cref{prop:cycles:flows,prop:cycles:tolls} & \Cref{app:flows}\\
\Cref{lem:cycles:order} (Ordered partitions) & \Cref{app:order}\\
\Cref{lem:transv:tensor,thm:transv:main} & \Cref{app:tensor,app:transv}\\
\Cref{thm:stable:lists,thm:stable:pairs,thm:pot:balances} & \Crefrange{app:stable:lists}{app:pot:balances}\\
\Cref{lem:split:subtree,thm:split:circuits,thm:split:words} & \Crefrange{app:split:subtree}{app:split:words}\\
\Cref{lem:split:flat,lem:split:interior,thm:split:equiv,thm:split:main} & \Cref{app:split:interp,app:split:main}\\
\Cref{thm:box:whole,lem:box:pins,lem:box:rows} & \Crefrange{app:box:whole}{app:box:rows}\\
\bottomrule
\end{tabular}
\par\endgroup

\clearpage
\phantomsection\label{guide:notation}
\addcontentsline{toc}{subsection}{Notation and dependencies}
\noindent{\Large\color{ink}\bfseries Notation and dependencies}\par\medskip
\noindent Starting from a rational space $L$, we find a regular binary space
close to $\bin L$ and use it to construct a rational space $R$ close to $L$. We then optimize over translates of subspaces $Z$ of $R$.
\par\medskip
\begingroup\small
\renewcommand{\arraystretch}{1.17}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.25\linewidth}>{\raggedright\arraybackslash}p{.70\linewidth}@{}}
\toprule
Notation & Meaning and first detailed use\\
\midrule
$\Lz,\ L_p,\ \bin L$ & $L\cap\Z^E$, its reduction modulo $p$, and the case $p=2$.
Reduce the entire lattice, since an arbitrary integral basis of the space may lose rank
(\cref{lem:prelim:lattice,lem:prelim:minors}).\\
$\mur(L)$ & Largest absolute maximal minor of a lattice basis, equivalently the
largest absolute maximal minor of an integral basis divided by their gcd
(\cref{lem:prelim:lattice}).\\
$\proj LS,\ \sect LS$ & Projection onto $S$, and projection after setting coordinates
outside $S$ to zero. The difference of their dimensions is $\conn_L(S)$
(\cref{sec:prelim}).\\
$\dist,\ \dsym$ & Maximum and sum, respectively, of the two codimensions of
the intersection in the two spaces (\cref{lem:prelim:dist}).\\
$\dreg(V),\ \sdreg(V)$ & Minimum distance and minimum symmetric distance from
a binary space to a regular one on the same coordinates (\cref{sec:dist}).\\
$\layers(V),\ \spr(L)$ & Maximum number of nonregular layers along an ordered partition,
and spread of the $2$-adic valuations of nonzero maximal minors
(\cref{def:arith:layers,thm:arith:layers}).\\
$\mathfrak S,\ (H,\sigma)$ & A system of TU blocks and its signed link graph
(\cref{def:tools:system}). A terminal is a vertex listed for a block.\\
Trace, label & The trace records the values seen at the terminals. A label is
an element of the group. The tables store the least cost for each such pair
(\cref{sec:three}).\\
$X_j,\ X_{=},\ Fx$ & Points satisfying the equations modulo $j$, points satisfying
them exactly, and the level of $x$ before subtracting the target
(\cref{sec:pricing}).\\
\bottomrule
\end{tabular}
\par\endgroup

\paragraph{Earlier results used by the algorithms.}
The reductions rely on the following results of Bodine and Kerger.
The local statements specify the input conventions for each application.
\begin{itemize}
\item \textbf{Lineality and integrality.} In \cref{sec:main:ip} we use
\cite[Lemmas~H.1 and~11.1]{GroupIP} to remove free directions and combine
the lattice constraint with the given group label.
\item \textbf{Short linear programs and proximity.} The matrix bound for linear
programming and the narrowing of boxes use
\cite[Lemma~2.1 and Appendix~E]{GroupIP}. See \cref{app:model,lem:prelim:clip}.
\item \textbf{Decomposition and optimization.} The signed decomposition in
\cref{thm:dist:sumtree} extends \cite[Theorem~5.1]{GroupIP}.
For a private TU block with a prescribed trace and label, see
\cite[Theorem~1.1 and Corollary~5.4]{GroupIP} and \cref{app:box:whole}.
\item \textbf{Group constraints.} For submodular minimization, see
\cite{CongruencySFM}. \Cref{sec:transv} develops the polynomial tests
needed for the present tables.
\end{itemize}
\clearpage

\addtocontents{toc}{\protect\addvspace{.45em}}
\section{Model of computation}\label{app:model}

This appendix gives the full model of computation summarized in \cref{sec:prelim:model}. We follow
\cite[Appendix~D]{CongruencySFM} and \cite[Section~2.1 and Appendix~J]{GroupIP}, with one addition.
A loop may also run until a computed test fails. As in \cite{GroupIP}, division with remainder is an operation
of the model. In \cite{CongruencySFM} it is used only to reduce integer data into the group.

\paragraph{Values.}
An algorithm holds \emph{registers}, each an exact rational number, and \emph{indices}, natural numbers used as
dimensions, positions and loop counts. It also holds bits, pairs of values, and finite vectors of values. Indices and
registers are kept apart: register arithmetic takes no index as an operand. The \emph{encoding length} of a rational
number is one plus the binary lengths of the absolute values of its numerator and its denominator, written in lowest
terms with positive denominator. The input length counts the encodings of all supplied numbers, including both
integers of each supplied fraction, and the ordinary explicit description of the
dimensions, indices, bits and table entries.

\paragraph{Input.}
A vector of $\Q^E$ is a vector of registers in a fixed order of $E$, and a matrix is the vector of its rows. A rational
entry of the input is given by two registers, an integral numerator and a positive integral denominator, because no
operation of the model reads the numerator or the denominator of a register. A rational space is given by an integral
matrix whose rows are equations of it, or by an integral matrix whose columns are a basis of it. A bound $\ell_e$ or
$u_e$ may be $-\infty$ or $+\infty$; such a bound is marked by a bit and carries no number. The finite abelian group
$G$ is given by its addition table: its elements are the indices $0,\dots,|G|-1$, and the table holds the index of
$h+h'$ for every pair $h,h'\in G$. A label constraint $\gamma^\top y=r$ is given by the vector $\gamma\in G^E$ of
indices and the index of $r$. The algorithms receive no other description of $G$: they work uniformly from the table
and find subgroups and quotients by enumeration.

\paragraph{Operations.}
Each of the following costs one operation, whatever the encoding lengths of its operands:
\begin{itemize}
\item on registers, addition, subtraction, multiplication, division by a nonzero register, and comparison;
\item on an integral register $a$ and a positive integral register $b$, division with remainder, which returns
  $\lfloor a/b\rfloor$ and $a-b\lfloor a/b\rfloor$;
\item on indices, addition, subtraction truncated at zero, multiplication, and comparison; on bits, the Boolean
  operations;
\item forming a pair, selecting either component of a pair, reading the length of a vector, and reading an entry of a
  vector by its index.
\end{itemize}
The constants $0$ and $1$ are available as registers (in \cite{CongruencySFM,GroupIP} they are formed from the input), so a fixed integer
costs a bounded number of operations. Programs combine operations by composition, branching, loops, and tabulation, which builds a vector of computed
length by running one program on each index. A loop runs its body either a number of times given by a computed index,
as in \cite{CongruencySFM,GroupIP}, or until a computed test fails; in the second case the analysis of the algorithm bounds the
number of iterations, and its bound on the number of operations includes them. All algorithms are deterministic.
Nothing else has unit cost. In particular, the gcd of two integral registers and the binary encoding of an integral
register are computed from the operations above when they are needed, and are charged for every division used.
Euclid's algorithm starts from the absolute values $(a,b)$, replaces them by $(b,a-b\lfloor a/b\rfloor)$ while $b>0$,
and returns $a$. The binary encoding
records the sign by one comparison and then divides the absolute value by $2$ with remainder until the quotient is
zero; the remainders are the bits. The number of divisions is linear in the encoding lengths of the integers. In the proof of \cref{lem:prelim:short} gcds are taken
of integers at most $D^2$, so each costs $O(\log(2D))$ divisions, a bounded number for fixed $D$. Binary encodings are
used only on short data (below), where the encoding length, and hence the number of divisions, is bounded by a
polynomial in the dimensions.

\paragraph{Charges for indices and vectors.}
We charge indices and vectors as in \cite[Appendix~J]{GroupIP}. A bit or a register occupies one word, an index $i$ occupies $i+1$
words, a pair occupies the words of its two entries plus one, and a vector occupies the words of its entries plus its
length plus one. An operation is charged the square of one plus the number of words it reads and writes; reading an
entry of a vector reads the vector and the index. A loop or a tabulation is charged the charges of its runs of the body (and of the test)
plus the square of one plus its number of iterations, and combining two runs is charged the sum of their charges plus
one. A register occupies one word whatever its encoding length, so register arithmetic, division with remainder
included, is charged the same for every encoding length; an index, by contrast, is charged by its value. In this paper
every index, and the number of words of every value an algorithm holds, is bounded by a polynomial in the quantities
that bound its number of operations: the dimensions of the input for the strongly polynomial algorithms, and $N$, $W$,
$B$, the number of vertices of $\mathcal T$ and the number of given equations or basis vectors for \cref{thm:tree}.
Hence the charge of a run is bounded by a polynomial in its number of operations and these quantities, and we state
all bounds as numbers of operations. Charging index operations by their bit length instead, as in
\cite[Section~2.1]{Trimodular}, changes the bounds by at most a polynomial factor in the same quantities.

\paragraph{Strongly polynomial algorithms.}
An algorithm is \emph{strongly polynomial} if, for fixed values of the parameters of its statement (such as $\Delta$,
$D$ and $g$), it meets two requirements. First, its number of operations is bounded by a polynomial in the dimensions
of the input (the numbers of rows and columns of the given vectors and matrices), whatever the encoding lengths of the
input numbers. Second, every number it holds has encoding length bounded by a polynomial in the encoding length of the
input.
In \cite{CongruencySFM,GroupIP} the second requirement uses a polynomial in the dimensions and the largest encoding length of
an input number. For the input formats here the length of this explicit description is
polynomial in those quantities. Each input number has length at most the
total input length. For the explicit vectors and matrices used here, the dimensions
are bounded by the size of their descriptions, counting each row and each
specified coordinate even when it carries no numerical data.

The \emph{bit model} charges every operation on numbers by the encoding lengths of its operands. Each operation
above, division with remainder included, takes time polynomial in the encoding lengths of its operands and its
results, and each index operation takes time polynomial in the bit lengths of its indices. In a strongly polynomial
algorithm all of these lengths are polynomial in the encoding length of the input, by the second requirement and the
bound on indices. So a strongly polynomial algorithm runs in polynomial time in the bit model.

\paragraph{Group arithmetic.}
The zero of $G$ is the element whose row of the table fixes every column, and the negative of $h$ is the element whose
sum with $h$ is zero; both are found by scanning the table. Since $|G|h=0$ for every $h\in G$, a term $y_e\gamma_e$ of
$\gamma^\top y=\sum_ey_e\gamma_e$ equals $(y_e-|G|\lfloor y_e/|G|\rfloor)\gamma_e$. So it costs one division of $y_e$
by $|G|$ with remainder and fewer than $|G|$ additions read from the table, whatever the encoding length of $y_e$, and
$\gamma^\top y$ costs $O(gN)$ operations. The register $|G|$ is formed once, by $|G|-1$ additions of $1$.

\paragraph{Linear algebra and linear programming.}
Gaussian elimination computes ranks, determinants, bases of kernels and solutions of linear systems in polynomially
many operations. After clearing input denominators, the entries left after each
pivot are ratios of minors of the augmented matrix. Intermediate products and
sums in one pivot thus also have polynomial encoding length
\cite[Theorem~3.3]{Schrijver}. Whenever a later test needs an explicit
numerator and denominator, retain the determinants separately, for example
by solving on independent rows and columns by Cramer's rule. Linear programs whose
matrix entries have bounded bit length are solved by Tardos's algorithm \cite{Tardos} in the form of
\cite[Lemma~2.1]{GroupIP}: for $\min\set{c^\top x:Ax\le b}$ with $A$ integral, given an index bounding the bit lengths
of the entries of $A$, it uses a number of operations polynomial in the dimensions and that index and returns an
optimum, an infeasibility certificate, or a feasible point and an improving direction.

\paragraph{Short data.}
We say that data are \emph{short} if the integers that make them up have total binary length bounded by a polynomial
in the dimensions. A rational number of the data must be given by two integral registers, a numerator and a
denominator, as the input convention provides for input numbers, and its length is the total length of these two integers,
which need not be in lowest terms; where a bit algorithm expects lowest terms, the pair is first reduced by Euclid's
algorithm on these short integers. On short data every algorithm that runs in polynomial time in the bit model is
strongly polynomial. Indeed, each of these integers is written in binary as above, its sign by one comparison and its
absolute value by division by $2$ with remainder until the quotient is zero, in a number of operations linear in its
length. Each bit operation of the algorithm is then a bounded number of operations of the model, and every number it
writes has length at most its running time. Its output is read back into registers by doubling and adding; a rational
output, written as a numerator and a denominator, is then the quotient of the two integers read back. This is how Theorem~A, which is stated in the bit model, enters strongly polynomial
algorithms (as in \cite[Section~2.1]{Trimodular}).

\paragraph{Conventions.}
The conventions on promises, on constants that are shown to exist but not computed, and on maximization are those of
\cref{sec:prelim:model}.

\section{Proofs of the binary tools of Part II}\label{sec:app:tools}

This appendix proves the results of \cref{sec:arith,sec:dist} whose proofs are long.

\subsection{The linking pairing}\label{sec:app:pairing}

This subsection proves \cref{thm:arith:pairing}. Throughout, $p$ is a prime, $V\le\F_p^E$ has dimension $n$, and a
lift $A\in\Z^{E\times n}$ of $V$ is fixed, with $\bar A=A\bmod p$. Rows of $A$ are indexed by the elements. Since the
columns of $\bar A$ are independent, every cocycle $y\in V$ has a unique \emph{parameter} $t\in\F_p^n$ with
$y=\bar At$.

\paragraph{The local ring.}
Let $\mathcal O$ be the ring of rationals whose reduced denominator is prime to~$p$. Reduction modulo $p$ is a ring
homomorphism $\mathcal O\to\F_p$, and determinants commute with it. A square matrix over $\mathcal O$ whose
determinant is a unit of $\mathcal O$, that is, nonzero modulo~$p$, has its inverse over $\mathcal O$ by the adjugate
formula. We extend the definitions of lift and pairing to matrices $A\in\mathcal O^{E\times n}$ with $\bar A$ of rank
$n$, taking $\tilde x\in\mathcal O^E$ supported on $\supp x$ and $\tilde t\in\mathcal O^n$. The argument after the
definition of $\lk_A$ shows that $\lk_A$ is well defined in this setting. The numerator lies in $p\mathcal O$
because $x\T\bar A=0$. A change $\tilde t\mapsto\tilde t+ps$ changes it by $p\,\tilde x\T As\in p^2\mathcal O$. A
change $\tilde x\mapsto\tilde x+pr$, with $r$ vanishing outside a set on which $y$ vanishes, changes it by
$p\,r\T A\tilde t\in p^2\mathcal O$. We state the last point in the form used below.

\begin{stepclaim}[Lifts of cycles]\label{claim:app:cyclelift}
If $x$ is a cycle, $y$ a cocycle, and $\hat x\in\mathcal O^E$ reduces to $x$ modulo $p$ and vanishes outside a set on
which $y$ vanishes, then $\lk_A(x,y)=\hat x\T A\tilde t/p\bmod p$.
\end{stepclaim}

\begin{proof}
The vector $\hat x-\tilde x$ lies in $p\mathcal O^E$ and vanishes wherever both $\hat x$ and $\tilde x$ vanish, so it
is $pr$ with $r$ supported where $y$ vanishes.
\end{proof}

\begin{stepclaim}[Changes of columns]\label{claim:app:colchange}
Let $Q\in\mathcal O^{n\times n}$ have unit determinant. Then $AQ$ is a lift of $V$, it has the same cycles and
cocycles, $\lk_{AQ}=\lk_A$, and the maximal minors of $AQ$ are those of $A$ times $\det Q$.
\end{stepclaim}

\begin{proof}
The column space of $\bar A\bar Q$ is that of $\bar A$. A cocycle with parameter $t'$ for $AQ$ has parameter $\bar Qt'$
for $A$, lifted by $Q\tilde t'$, and $\tilde x\T(AQ)\tilde t'=\tilde x\T A(Q\tilde t')$. The last claim is
multiplicativity of determinants.
\end{proof}

With $Q=d\Id$ for an integer $d$ prime to $p$ this shows that clearing the denominators of a lift over $\mathcal O$ gives
an integer lift with the same pairing and the same $p$-adic valuations of maximal minors.

\begin{stepclaim}[Bilinearity on rectangles]\label{claim:app:rectangle}
Let $x_1,\dots,x_a$ be cycles and $y_1,\dots,y_b$ cocycles with $\supp x_i\cap\supp y_j=\emptyset$ for all $i,j$. Then
for all $\alpha\in\F_p^a$ and $\nu\in\F_p^b$,
\[
  \lk_A\Bigl(\sum_i\alpha_ix_i,\ \sum_j\nu_jy_j\Bigr)=\sum_{i,j}\alpha_i\nu_j\,\lk_A(x_i,y_j).
\]
\end{stepclaim}

\begin{proof}
Put $x=\sum_i\alpha_ix_i$ and $y=\sum_j\nu_jy_j$; these are disjoint, since $\supp x\subseteq\bigcup_i\supp x_i$ and
$\supp y\subseteq\bigcup_j\supp y_j$. The vector $\hat x=\sum_i\tilde\alpha_i\tilde x_i$ reduces to $x$ and vanishes
outside $\bigcup_i\supp x_i$, where $y$ vanishes; and $\sum_j\tilde\nu_j\tilde t_j$ lifts the parameter of $y$. By
\cref{claim:app:cyclelift} the numerator is $\sum_{i,j}\tilde\alpha_i\tilde\nu_j\,\tilde x_i\T A\tilde t_j$, and
each term lies in $p\mathcal O$.
\end{proof}

\begin{proof}[Proof of \cref{thm:arith:pairing}(1)]
The idea is that the cycles of a triangular list produce $p^k$ distinct classes in the cokernel of an adapted row
basis, and this cokernel has $p^{v_p(\det A_B)}$ elements.

Let $(x_i,y_i)_{i\le k}$ be a triangular list and $S_j=\bigcup_{i\le j}\supp x_i$. Let $B\subseteq E$ index $n$ rows of
$A$ that form a basis of $\Q^{1\times n}$ and such that, for every $j$, the rows of $B\cap S_j$ span the rows of $A$
indexed by $S_j$ over $\Q$. Such $B$ exists: take a basis of the rows in $S_1$, extend it by rows in $S_2$ to a basis
of the rows in $S_2$, and so on, and finally extend to a basis of all rows, which have rank $n$ because $\bar A$ does.
Let $\mathfrak M=\mathcal O^{1\times n}A_B$ be the row module of $A_B$.

The ring $\mathcal O$ is a principal ideal domain whose nonzero ideals are $p^d\mathcal O$. The Smith normal form over it gives
$A_B=XDY$ with $X,Y$ invertible over $\mathcal O$ and $D$ diagonal with entries $p^{d_1},\dots,p^{d_n}$, where $\sum_id_i=v_p(\det A_B)$. Hence
$\mathcal O^{1\times n}/\mathfrak M\cong\bigoplus_i\mathcal O/p^{d_i}\mathcal O$, and since
$\mathcal O/p^d\mathcal O\cong\Z/p^d\Z$, this quotient has $p^{v_p(\det A_B)}$ elements.

For $i\le k$ the row vector $\tilde x_i\T A$ reduces to $x_i\T\bar A=0$, so $v_i=\tilde x_i\T A/p$ lies in
$\mathcal O^{1\times n}$. We claim that the $p^k$ vectors $\sum_ia_iv_i$ with $a\in\set{0,\dots,p-1}^k$ lie in
distinct classes modulo $\mathfrak M$. Suppose two of them, with coefficient vectors $a\ne a'$, have difference
$w\in\mathfrak M$, and let $j$ be the largest index with $a_j\ne a'_j$. Then
$w=\sum_{i\le j}(a_i-a'_i)\tilde x_i\T A/p$ is a rational combination of rows of $A$ indexed by $S_j$, hence of the rows
of $B\cap S_j$. Writing $w=\alpha\T A_B$ with $\alpha\in\mathcal O^B$, uniqueness of coordinates in the basis $A_B$ shows
that $\alpha$ vanishes outside $B\cap S_j$. The cocycle $y_j$ vanishes on $S_j$ because $\supp y_j$ is disjoint from
$\supp x_i$ for $i\le j$. Hence
\[
  w\tilde t_j=\sum_{b\in B\cap S_j}\alpha_b(A\tilde t_j)_b\equiv0\pmod p .
\]
On the other hand $w\tilde t_j=\sum_{i\le j}(a_i-a'_i)\,\tilde x_i\T A\tilde t_j/p$, which is congruent to
$\sum_{i\le j}(a_i-a'_i)\lk_A(x_i,y_j)=(a_j-a'_j)\lk_A(x_j,y_j)$ modulo $p$, by the triangular conditions. This is
nonzero, a contradiction.

So $p^k\le p^{v_p(\det A_B)}$. Since $\det A_B$ is a nonzero maximal minor of $A$, it is divisible by $p^k$, and $k\le c$.
\end{proof}

\begin{proof}[Proof of \cref{thm:arith:pairing}(2)]
A minor of $V$ is $\hat V=\set{y|_F:y\in V,\ y|_C=0}$ for disjoint $C,D\subseteq E$ and $F=E\setminus(C\cup D)$, the
contraction of $C$ and deletion of~$D$; iterated minors have this form. Let $C'\subseteq C$ index rows of $\bar A$
forming a basis of the rows indexed by $C$. Then $y|_C=0$ is equivalent to $y|_{C'}=0$ for $y\in V$, so we may move
$C\setminus C'$ into $D$ and assume that the rows of $\bar A$ in $C$ are independent. Extend them by a maximal set
$I\subseteq F$ keeping independence, and then by $J\subseteq D$ to a basis $B=C\cup I\cup J$ of the rows of $\bar A$.

By \cref{claim:app:colchange} the chart $M=AA_B^{-1}\in\mathcal O^{E\times n}$, with columns indexed by $B$ and
$M_B=I$, has the same pairing as $A$. By maximality of $I$ the rows of $\bar M$ in $F$ lie in the span of the unit rows
indexed by $C\cup I$, so $\bar M_{F,J}=0$. A cocycle $\bar Mt$ vanishes on $C$ exactly when $t_C=0$, since
$\bar M_C=[\,I\ 0\ 0\,]$. Hence
\[
  \hat V=\set{\bar M_{F,I}t_I+\bar M_{F,J}t_J}=\col(\bar M_{F,I}),
\]
and $P=M_{F,I}$ has rank $\abs{I}$ modulo $p$ because its rows indexed by $I$ form an identity matrix. So $P$ is a lift
of $\hat V$ over $\mathcal O$, and an integer lift after clearing denominators.

For a cycle $x'$ of $\hat V$, that is $x'^{\mathsf T}\bar P=0$, let $\iota(x')$ equal $x'$ on $F$, zero on $D$, and
$-\bar M_{F,C}\T x'$ on $C$. Then $\iota(x')\T\bar M$ has blocks $x'^{\mathsf T}\bar M_{F,C}-x'^{\mathsf T}\bar M_{F,C}=0$ on $C$,
$x'^{\mathsf T}\bar P=0$ on $I$ and $x'^{\mathsf T}\bar M_{F,J}=0$ on $J$, so $\iota(x')$ is a cycle of $V$. For a cocycle $y'=\bar Pt'$
of $\hat V$ let $\iota'(y')=\bar Mt$ with $t=(0,t',0)$ in the blocks $(C,I,J)$; it equals $y'$ on $F$ and vanishes on
$C$. Both maps are linear and injective, since restriction to $F$ recovers the argument. If $x'$ and $y'$ are
disjoint, so are $\iota(x')$ and $\iota'(y')$: on $F$ they agree with $x'$ and $y'$, on $C$ the second vanishes, and
on $D$ the first vanishes.

For the pairing, lift $t$ by $(0,\tilde t',0)$ and $\iota(x')$ by a vector $\hat x$ that is $\tilde x'$ on $F$, zero on
$D$ and any lift on $C$. Since $M_{C,I}=0$ exactly,
$\hat x\T M(0,\tilde t',0)=\tilde x'^{\mathsf T} M_{F,I}\tilde t'+\hat x_C\T M_{C,I}\tilde t'=\tilde x'^{\mathsf T} P\tilde t'$, so
$\lk_A(\iota x',\iota'y')=\lk_M(\iota x',\iota'y')=\lk_P(x',y')$.
\end{proof}

\begin{proof}[Proof of \cref{thm:arith:pairing}(3)]
The idea is that a bilinear pairing can be removed by an even correction of the lift, and a lift with zero pairing has
charts whose even entries are divisible by four; rounding such a chart gives a TU matrix.

Let $p=2$. Suppose first that $\lk_A(x,y)=b(x,t)$ for all disjoint pairs, where $y=\bar At$ and $b$ is bilinear on
$V^\perp\times\F_2^n$. Extending $b$ by zero on a complement of $V^\perp$ we write $b(x,t)=x\T Zt$ with
$Z\in\F_2^{E\times n}$. Let $\tilde Z$ be its $0/1$ lift and $A'=A-2\tilde Z$. Then $\bar A'=\bar A$, and
$\lk_{A'}(x,y)=\lk_A(x,y)-x\T Zt=0$ for all disjoint pairs. We show that $V$ is regular.

\emph{Even chart entries.} Let $B$ index a basis of the rows of $\bar A'$, and let $M=A'(A'_B)^{-1}$ be the chart over
$\mathcal O$, so $M_B=I$ and $\lk_M=0$ by \cref{claim:app:colchange}. We claim that every entry $M_{e,j}$ with
$M_{e,j}\equiv0\pmod2$ lies in $4\mathcal O$. For $e\in B$ the entries are $0$ or $1$. For $e\notin B$, let
$x$ have $x_e=1$, $x_b=\bar M_{e,b}$ for $b\in B$, and zeros elsewhere. Then $x\T\bar M=\bar M_e+\bar M_e=0$, so $x$ is a
cycle, and $x_j=0$. The cocycle $y=\bar Me_j$ has $y_j=1$, $y_b=0$ for $b\in B\setminus\set{j}$, and $y_e=0$, so it is
disjoint from $x$. With the $0/1$ lift $\tilde x$ we get $\tilde x\T Me_j=M_{e,j}+\sum_{b\in B}\tilde x_bM_{b,j}=M_{e,j}$,
because $M_{b,j}$ is $1$ for $b=j$ and $0$ otherwise and $\tilde x_j=0$. So $0=\lk_M(x,y)=M_{e,j}/2\bmod2$, which is
the claim. This holds for every row basis~$B$.

\emph{Rounding.} Fix one row basis $B$ and its chart $M$. Every entry of $M$ is congruent modulo $4\mathcal O$ to
exactly one of $0,1,-1$: odd entries are congruent to $1$ or $3\equiv-1$, and even entries to $0$ by the previous
step. Let $T\in\set{0,\pm1}^{E\times B}$ be the matrix of these representatives, so $T_B=I$, $T\equiv M\pmod4$ entrywise,
and $\bar T=\bar M$.

Call a basis $B'$ of the rows of $T$ over $\Q$ \emph{reachable} if a sequence of pivots leads from $B$ to $B'$. We
show by induction that for every reachable $B'$ the chart $T'=TT_{B'}^{-1}$ has entries in $\set{0,\pm1}$. Moreover
$B'$ is a basis of the rows of $\bar A'$, $T'\equiv M'\pmod 4$ for the chart $M'=A'(A'_{B'})^{-1}$, and
$\det T_{B'}=\pm1$. This holds for $B'=B$. A pivot
on a nonzero entry $T'_{e,j}=\pm1$ with $e\notin B'$ and $j\in B'$ passes to $B''=B'-j+e$, and the new chart has entries
\[
  T''_{r,j}=T'_{r,j}/T'_{e,j},\qquad T''_{r,k}=T'_{r,k}-T'_{e,k}T'_{r,j}/T'_{e,j}\quad(k\ne j).
\]
Since $1/T'_{e,j}=T'_{e,j}$, these entries lie in $\set{0,\pm1,\pm2}$. The entry $M'_{e,j}\equiv T'_{e,j}$ is odd, so
$B''$ is a basis of the rows of $\bar A'$, and $M''$ is given by the same formulas with $M'$ in place of $T'$. Since
$M'_{e,j}$ and $T'_{e,j}$ are units congruent modulo four, so are their inverses, and therefore $T''\equiv M''\pmod4$.
By the even-entry property every entry of $M''$ is congruent to $0$, $1$ or $3$ modulo four, never to $2$. An entry
$\pm2$ of $T''$ would be congruent to $2$, so all entries of $T''$ lie in $\set{0,\pm1}$. Finally
$T_{B''}=T'_{B''}T_{B'}$. The rows of $T'_{B''}$ indexed by $B'\setminus\set{j}$ are unit vectors and the remaining row
is the row of $e$, so $\det T'_{B''}=\pm T'_{e,j}=\pm1$ and $\det T_{B''}=\pm1$.

Every basis $B^\circ$ of the rows of $T$ over $\Q$ is reachable. If $B'\ne B^\circ$, pick $e\in B^\circ\setminus B'$. In
the chart $T'$ the rows indexed by $B^\circ\cap B'$ are unit vectors, so the row of $e$ has a nonzero entry in some
column $j\in B'\setminus B^\circ$, since otherwise the rows of $B^\circ$ would be dependent. Pivoting there reduces
$\abs{B^\circ\setminus B'}$. Hence every $n\times n$ row submatrix of $T$ has determinant $0$ or $\pm1$.

Let $T[X,K]$ be a square submatrix with $X\subseteq E$ and $K\subseteq B$. If $X$ contains some $b\in B\setminus K$,
then the row of $b$ vanishes on $K$ and the determinant is zero. Otherwise adjoining the rows $B\setminus K$ gives an $n\times n$
row submatrix whose determinant is $\pm\det T[X,K]$, by expansion along these unit rows. So $T$ is TU, and $T\T$ is a TU
matrix whose binary row space is $\col(\bar T)=\col(\bar M)=V$. So $V$ is regular.

\emph{Conversely}, let $V$ be regular, say $V=\row(\bar T_0)$ for a TU integer matrix $T_0$. Nonzero minors of $T_0$
are $\pm1$, hence odd, so the rank of $T_0$ is the same over $\Q$ and over $\F_2$. Choose $n$ rows of $T_0$ that are
independent, and let $T_1\in\Z^{E\times n}$ be their transpose; it is TU and $\bar T_1$ has column space $V$. The rows
of $\bar A$ and of $\bar T_1$ have the same independent sets, since a set $X$ of rows of a matrix whose columns span $V$
is independent exactly when $\proj{V}{X}=\F_2^X$. Choose a row basis $B$; then $\det(T_1)_B=\pm1$ and $M=T_1(T_1)_B^{-1}$ is an integer matrix with $M_B=I$.
It is TU: for $X,K$ as above, $\det M[X,K]$ is zero or $\pm\det M_{X\cup(B\setminus K)}=\pm\det(T_1)_{X\cup(B\setminus K)}/\det(T_1)_B$.

The chart $A_c=AA_B^{-1}$ over $\mathcal O$ satisfies $\bar A_c=\bar M$, since both are the unique matrix with column
space $V$ and identity rows on $B$. So $A_c=M+2Z'$ with $Z'\in\mathcal O^{E\times n}$, and $\lk_A=\lk_{A_c}$ by
\cref{claim:app:colchange}. For a disjoint pair with $y=\bar A_ct$ we get
\[
  \lk_{A_c}(x,y)=\tilde x\T M\tilde t/2+\tilde x\T Z'\tilde t\equiv\lk_M(x,y)+x\T\bar Z't\pmod2 .
\]
It remains to show $\lk_M=0$. Let $Y$ be the zero set of $y$, which contains $\supp x$. Choose rows $X\subseteq Y$ of
$\bar M$ forming a basis of the rows indexed by $Y$, extend to a row basis $B'$, and pass to the chart
$M'=MM_{B'}^{-1}$, an integer TU matrix with $\lk_{M'}=\lk_M$. The parameter of $y$ for $M'$ is $y|_{B'}$; lift it
by its $0/1$ lift $s$, which vanishes on $X$. For $z\in Y$ the row $\bar M'_z$ lies in the span of the unit rows of
$X$, so $\bar M'_{z,b}=0$ for $b\in B'\setminus X$. Entries of the TU matrix $M'$ lie in $\set{0,\pm1}$, so these
entries are $0$ exactly. Hence $(M's)_z=\sum_{r\in X}M'_{z,r}s_r=0$ for every $z\in Y$, and $\tilde x\T M's=0$. So
$\lk_M(x,y)=0$, and $\lk_A(x,y)=x\T\bar Z'(\bar A_B t_A)$ for the parameter $t_A$ of $y$ with respect to $A$,
which is bilinear on $V^\perp\times\F_2^n$.
\end{proof}

\begin{proof}[Proof of \cref{thm:arith:pairing}(4)]
\emph{Existence and $\operatorname{tri}^{\times}\le\operatorname{tri}$.} The cycles of a triangular list are independent. If $\sum_i\alpha_ix_i=0$ with
some $\alpha_i\ne0$, let $j$ be the largest such index. The cycles $x_1,\dots,x_j$ are disjoint from $y_j$, so
\cref{claim:app:rectangle} gives $0=\sum_{i\le j}\alpha_i\lk_A(x_i,y_j)=\alpha_j\lk_A(x_j,y_j)\ne0$. Hence list
lengths are at most $\dim V^\perp$, the maxima and minima in the definitions exist, and $\operatorname{tri}^{\times}\le\operatorname{tri}$ because
cross-disjoint lists are triangular.

\emph{Minors.} Let $\hat V$ be a minor and $A$ a lift of $V$ attaining $\operatorname{tri}(V)$ (for $\operatorname{tri}^{\times}$, take $A$ attaining $\operatorname{tri}^{\times}(V)$). For the lift $P$ of part~(2), a
triangular list $(x'_i,y'_i)$ for $P$ maps to $(\iota x'_i,\iota'y'_i)$, which is a triangular list for $A$ of the
same length, because the maps preserve disjointness and values. So $\operatorname{tri}(\hat V)\le\operatorname{tri}(V)$. Cross-disjointness is also
preserved, so $\operatorname{tri}^{\times}(\hat V)\le\operatorname{tri}^{\times}(V)$.

\emph{Regular spaces.} If $V$ is regular, the TU matrix $M$ constructed in part~(3) is a lift with $\lk_M=0$, so no
list is nonempty and $\operatorname{tri}(V)=\operatorname{tri}^{\times}(V)=0$. If $\operatorname{tri}^{\times}(V)=0$, some lift $A$ has no cross-disjoint list of length one,
so $\lk_A$ vanishes on all disjoint pairs; it agrees with the zero form and $V$ is regular by part~(3). Since
$\operatorname{tri}^{\times}\le\operatorname{tri}$, both vanish exactly on regular spaces.

\emph{A rank description of $\operatorname{tri}^{\times}$.} For a lift $A$ let $\rho(A)$ be the largest rank over $\F_2$ of a matrix
$(\lk_A(x_i,y_j))_{i,j}$ over finite families of cycles $x_i$ and cocycles $y_j$ with $\supp x_i\cap\supp y_j=\emptyset$
for all $i,j$. We claim that $\rho(A)$ is the largest length of a cross-disjoint triangular list for $A$; hence
$\operatorname{tri}^{\times}(V)=\min_A\rho(A)$. A cross-disjoint triangular list gives a lower triangular matrix with nonzero diagonal, of
full rank. Conversely, if such a matrix has an invertible $r\times r$ submatrix $\Pi$ on cycles $x_{i_1},\dots,x_{i_r}$ and
cocycles $y_{j_1},\dots,y_{j_r}$, the cycles $x'_a=\sum_l(\Pi^{-1})_{al}x_{i_l}$ are disjoint from all $y_j$, and by
\cref{claim:app:rectangle} their matrix against $y_{j_1},\dots,y_{j_r}$ is $\Pi^{-1}\Pi=I$. So $(x'_a,y_{j_a})_{a\le r}$ is
a cross-disjoint triangular list.

\emph{Subadditivity of $\operatorname{tri}^{\times}$.} Let $V_1,V_2$ live on disjoint element sets $E_1,E_2$ and let $A_1,A_2$ attain
$\operatorname{tri}^{\times}(V_1),\operatorname{tri}^{\times}(V_2)$. The block-diagonal matrix $A=\operatorname{diag}(A_1,A_2)$ is a lift of $V_1\oplus V_2$. Its
cycles and cocycles are pairs of cycles and of cocycles, and for a disjoint pair the numerator splits, so
$\lk_A(x,y)=\lk_{A_1}(x^1,y^1)+\lk_{A_2}(x^2,y^2)$ with superscripts for the restrictions. For families of cycles and
cocycles with each cycle disjoint from each cocycle, the matrix of $\lk_A$ is the sum of the matrices of $\lk_{A_1}$ and
$\lk_{A_2}$ on the restricted families, which have the same property, so its rank is at most $\rho(A_1)+\rho(A_2)=\operatorname{tri}^{\times}(V_1)+\operatorname{tri}^{\times}(V_2)$.

\emph{Superadditivity of $\operatorname{tri}^{\times}$.} Let $A$ be any lift of $V_1\oplus V_2$. Choose an invertible binary matrix $H$ with
$\bar AH=\operatorname{diag}(\bar B_1,\bar B_2)$ for bases $\bar B_i$ of $V_i$, lift it to a $0/1$ matrix $Q$, whose
determinant is odd, and replace $A$ by $AQ$ (\cref{claim:app:colchange}). Then
\[
  A=\begin{pmatrix}A_1&2X_{12}\\2X_{21}&A_2\end{pmatrix},
\]
where $A_i$ is a lift of $V_i$. Let $x=(x^1,x^2)$ and $y=\bar At$ with $t=(t^1,t^2)$ be a disjoint pair. The components $x^i$
are cycles of $V_i$ and $y^i=\bar A_it^i$, so expanding the numerator gives
\[
  \lk_A(x,y)=\lk_{A_1}(x^1,y^1)+\lk_{A_2}(x^2,y^2)+x^{1\mathsf T}\bar X_{12}t^2+x^{2\mathsf T}\bar X_{21}t^1 .
\]
Let $s_1=\rho(A_1)\ge\operatorname{tri}^{\times}(V_1)$ and choose cycles $x_1,\dots,x_{s_1}$ and cocycles
$y_1,\dots,y_{s_1}$ of $V_1$, each cycle disjoint from each cocycle, with parameters $t_j^1$, whose $\lk_{A_1}$-matrix
$\Pi_1$ is invertible. Extended by zero,
with parameters $(t_j^1,0)$, they are cycles and cocycles of $V_1\oplus V_2$ supported in $E_1$, and their
$\lk_A$-matrix is $\Pi_1$. Let $Z=\bar X_{21}\,[t_1^1\cdots t_{s_1}^1]\,\Pi_1^{-1}\,[x_1\cdots x_{s_1}]\T\bar X_{12}$, a
binary matrix on $E_2\times\F_2^{n_2}$, and $A'_2=A_2-2\tilde Z$, a lift of $V_2$. Choose cycles
$x'_1,\dots,x'_{s_2}$ and cocycles $y'_1,\dots,y'_{s_2}$ of $V_2$, each cycle disjoint from each cocycle, with parameters
$t'_j$, whose $\lk_{A'_2}$-matrix
$\Pi_2$ is invertible, where $s_2=\rho(A'_2)\ge\operatorname{tri}^{\times}(V_2)$. Extend them by zero and by parameters $(0,t'_j)$. In the
combined families each cycle is disjoint from each cocycle, because $E_1$ and $E_2$ are disjoint, and their
$\lk_A$-matrix is
\[
  \begin{pmatrix}\Pi_1&\Pi_{12}\\\Pi_{21}&\Pi_{22}\end{pmatrix},\qquad (\Pi_{12})_{ij}=x_i\T\bar X_{12}t'_j,\quad
  (\Pi_{21})_{ij}=x_i'^{\mathsf T}\bar X_{21}t_j^1,\quad (\Pi_{22})_{ij}=\lk_{A_2}(x'_i,y'_j).
\]
Its rank is $s_1$ plus the rank of the Schur complement $\Pi_{22}-\Pi_{21}\Pi_1^{-1}\Pi_{12}$, whose $(i,j)$ entry is
$\lk_{A_2}(x'_i,y'_j)+x_i'^{\mathsf T}Zt'_j=\lk_{A'_2}(x'_i,y'_j)$. So the rank is $s_1+s_2$, and
$\rho(A)\ge\operatorname{tri}^{\times}(V_1)+\operatorname{tri}^{\times}(V_2)$. Minimizing over $A$ gives superadditivity, so $\operatorname{tri}^{\times}$ is additive.

\emph{Direct sums of nonregular spaces.} If $V_1,\dots,V_m$ are nonregular, then $\operatorname{tri}^{\times}(V_i)\ge1$, so
$\operatorname{tri}(\bigoplus_iV_i)\ge\operatorname{tri}^{\times}(\bigoplus_iV_i)=\sum_i\operatorname{tri}^{\times}(V_i)\ge m$.
\end{proof}

\subsection{Layer number and Fano packing}\label{sec:app:packing}

This subsection proves \cref{thm:arith:packing}. We represent $V$ by a binary matrix whose rows
form a basis of $V$, so that the elements index columns and $M(V)$ is the column matroid. At a column basis $I$ this
matrix becomes a \emph{chart} $[\,\Id\mid M\,]$, with rows indexed by $I$. In a chart, contracting a basis element drops its
row and column, and deleting a nonbasis element drops its column. Let $B_F$ be the $3\times4$ matrix with columns
$(1,1,0)\T,(1,0,1)\T,(0,1,1)\T,(1,1,1)\T$. Then $[\,\Id_3\mid B_F\,]$ represents $F_7$, and $[\,\Id_4\mid B_F\T\,]$
represents $F_7^*$, since its rows span the orthogonal complement. At every basis of $F_7$ the nonbasis columns are the
four nonzero vectors of $\F_2^3$ that are not unit vectors, so after ordering the elements every chart of $F_7$ is
$[\,\Id_3\mid B_F\,]$. Every basis of $F_7^*$ is the complement of a basis of $F_7$, and the chart there is the transpose,
so every chart of $F_7^*$ is $[\,\Id_4\mid B_F\T\,]$ after ordering.

\begin{proof}[Proof of $\pack\le\layers$ in \cref{thm:arith:packing}]
Let $V/C\setminus D$ be a direct sum of copies of $F_7$ and $F_7^*$ on parts $S_1,\dots,S_m$. In the ordered partition
$(C,S_1,\dots,S_m,D)$ the layer of $S_i$ contracts $C\cup S_1\cup\dots\cup S_{i-1}$ and deletes the rest. Contractions
and deletions of disjoint sets commute, so this layer is obtained from the direct sum by contracting
$S_1\cup\dots\cup S_{i-1}$ and deleting $S_{i+1}\cup\dots\cup S_m$, which leaves the $i$-th summand. So at least $m$
layers are nonregular.
\end{proof}

\begin{proof}[Proof of the converse in \cref{thm:arith:packing}]
The idea is to read all chosen Fano minors at once in one block upper triangular chart, to make the strict upper blocks
equal by a Ramsey argument, and then to clear them by contracting and deleting elements in two buffer positions.

\emph{A common chart.} Let $(E_1,\dots,E_\ell)$ attain $\layers(V)$, and let
$M_j=M(V)/E_{\le j-1}|E_j$ be the matroid of the $j$-th layer. For each nonregular layer choose, by Tutte's theorem
\cite[Theorem~10.1.2]{Oxley}, sets $C_j,D_j\subseteq E_j$ with $M_j/C_j\setminus D_j$ isomorphic to $F_7$ or $F_7^*$ on $Z_j=E_j\setminus(C_j\cup D_j)$. Replacing $C_j$ by a basis of
itself in $M_j$ and moving the rest to $D_j$ does not change the minor, since the moved elements become loops; so $C_j$ is
independent in $M_j$. Let $K_j\subseteq Z_j$ be a basis of the minor ordered so that its chart is the fixed one. Then
$C_j\cup K_j$ is independent in $M_j$; extend it to a basis $I_j$ of $M_j$, and for regular layers let $I_j$ be any
basis of $M_j$. The union $I=I_1\cup\dots\cup I_\ell$ is a basis of $M(V)$, and $I_1\cup\dots\cup I_j$ spans $E_{\le j}$. Let
$[\,\Id\mid M\,]$ be the chart at $I$.

An element $e\in E_j$ lies in the span of $I_1\cup\dots\cup I_j$, so its column vanishes on the rows of $I_{j'}$ with
$j'>j$. If $e\in Z_j\setminus K_j$, then $e$ lies in the span of $K_j$ in $M_j/C_j$, hence in the span of
$E_{\le j-1}\cup C_j\cup K_j$, so its column vanishes on $I_j\setminus(C_j\cup K_j)$. Modulo the span of
$E_{\le j-1}\cup C_j$ it equals $\sum_{f\in K_j}M_{f,e}\,e_f$, so the entries $M[K_j,Z_j\setminus K_j]$ form the chart of the
chosen minor at $K_j$, which is $B_F$ or $B_F\T$.

Keep the nonregular layers of the more frequent kind; there are $m\ge\layers(V)/2$ of them, which we index $1,\dots,m$ in
order. Contract every basis element outside the chosen sets $K_j$ and delete every nonbasis element outside the sets
$Z_j\setminus K_j$. The result is a minor with chart $[\,\Id\mid M']$, where $M'=M[\bigcup_jK_j,\bigcup_j(Z_j\setminus
K_j)]$ is block upper triangular with $m$ diagonal blocks equal to $B$, the common one of $B_F$ and $B_F\T$. Each strict
upper block $M'_{ij}$, $i<j$, is a binary $3\times4$ or $4\times3$ matrix, so it takes at most $q=2^{12}$ values.

\emph{Ramsey selection.} Put $k=q(3t-3)+1$ and assume $\layers(V)\ge2(q+1)^k$, so $m\ge(q+1)^k$. Let $J_0=\set{1,\dots,m}$.
For $s=1,\dots,k$ let $i_s=\min J_{s-1}$, partition $J_{s-1}\setminus\set{i_s}$ according to the value of
$M'_{i_sj}$, and let $J_s$ be a largest class and $c_s$ its value. If $\abs{J_{s-1}}\ge(q+1)^{a}$ with $a\ge1$
then
\[
  \abs{J_s}\ge\frac{(q+1)^{a}-1}{q}=\sum_{h<a}(q+1)^h\ge(q+1)^{a-1},
\]
so $\abs{J_s}\ge(q+1)^{k-s}\ge1$ for all $s\le k$, and every step is defined. For $s<s'$ we have
$i_{s'}\in J_s$, so $M'_{i_si_{s'}}=c_s$. Among the $k$ values $c_1,\dots,c_k$ some value $C$ occurs at least $3t-2$
times, since otherwise $k\le q(3t-3)$. Keep the corresponding indices and remove all others by contracting their basis
elements and deleting their nonbasis elements. This leaves a chart with $3t-2$ positions, all diagonal blocks equal to $B$
and all strict upper blocks equal to $C$.

\emph{Clearing.} If $C=0$, the positions are already a direct sum. Otherwise let $r=\rank C$ and choose rows $P$ and
columns $Q$ with $C[P,Q]$ invertible of order $r$. Then
\[
  C=C[:,Q]\,C[P,Q]^{-1}C[P,:].
\]
We use the following chart rule. Let $[\,\Id\mid M\,]$ be a chart at $I$, let $Q$ be a set of nonbasis elements and
$P\subseteq I$, and let $M[P,Q]$ be invertible. Contracting $Q$ and deleting $P$ gives a minor whose chart at
$I\setminus P$ has, for each remaining column $v$, the column
\[
  v'=v[I\setminus P]+M[I\setminus P,Q]\,M[P,Q]^{-1}\,v[P].
\]
Indeed the vectors of this minor come from row combinations $\alpha$ with $\alpha\T M[:,Q]=0$, which determine
$\alpha_P\T=\alpha_{I\setminus P}\T M[I\setminus P,Q]M[P,Q]^{-1}$ from the free part $\alpha_{I\setminus P}$, and then
$\alpha\T v=\alpha_{I\setminus P}\T v'$.

Number the positions $1,\dots,3t-2$. We process $i=1,4,\dots,3t-5$ in order and maintain an invariant. The remaining
positions are $1,4,\dots,i$ and $i+1,\dots,3t-2$, all diagonal blocks equal $B$, the strict upper blocks in the rows of
positions $1,4,\dots,i-3$ are zero, and the strict upper blocks in the rows of later positions equal $C$. This holds
for $i=1$. At step $i$, in position $i+1$ contract the basis elements outside $P$ and delete all nonbasis elements, and in
position $i+2$ contract all basis elements and delete the nonbasis elements outside $Q$. Then contract $Q$ and delete $P$.
The columns $Q$ have the entries $C[:,Q]$ in the rows of position $i$, the entries $C[P,Q]$ in the rows $P$, and zeros
in all other rows, since the blocks in the rows of positions $1,\dots,i-3$ are zero and the chart is upper triangular.
For a column of a position $b\le i$, the entries in rows $P$ vanish, so the column is unchanged. For a column of a
position $b\ge i+3$, the entries in rows $P$ are $C[P,:]$, so by the chart rule its block in the rows of position $i$
becomes $C+C[:,Q]C[P,Q]^{-1}C[P,:]=0$, and its other entries do not change. The invariant holds for $i+3$. After the
last step the positions $1,4,\dots,3t-2$ remain with zero strict upper blocks. The minor is a direct sum of $t$ copies
of the same space $F_7$ or $F_7^*$, so $\pack(V)\ge t$ with identical summands.
\end{proof}

\subsection{Attaching regular pieces and graphic structure}\label{sec:app:attach}

This subsection proves \cref{lem:dist:attach,thm:dist:graphic}. Both rest on lifting binary vectors to signed rational
vectors.

\begin{lemma}[Signed lifts]\label{lem:app:signedlift}
Let $V\le\F_2^E$ be a binary space of dimension $r$. A \emph{signed lift} of $V$ is an $r$-dimensional space $U\le\Q^E$
that contains, for every vector $a$ of $V$, a vector with entries in $\set{0,\pm1}$ and support $\supp a$. Then $V$ is
regular if and only if it has a signed lift. If $V=\row_{\F_2}(T\bmod2)$ for a TU matrix $T$ of full row rank, then
$\row_\Q T$ is a signed lift, and $\dim\proj{(\row_\Q T)}{X}=\dim\proj{V}{X}$ for every $X\subseteq E$.
\end{lemma}

\begin{proof}
Let $T$ be TU of full row rank with $V=\row_{\F_2}(T\bmod2)$, and put $U=\row_\Q T$. Nonsingular square submatrices of
$T$ have determinant $\pm1$, which is odd, so a set of columns of $T$ is independent over $\Q$ exactly when it is
independent modulo two. Hence $\dim\proj UX=\dim\proj AX$ for every $X$, and in particular $\dim U=r$.

Let $a$ be an elementary vector of $V$ with support $S$. A nonzero vector supported in $S$ has support $S$ by minimality, so
it equals $a$. So $\sect{V}{S}$ has dimension one and $\proj{V}{(E\setminus S)}$
has dimension $r-1$. Choose a set $I_0\subseteq E\setminus S$ of $r-1$ elements on which $V$ projects onto $\F_2^{I_0}$, and
any $s\in S$. The vectors vanishing on $I_0$ form a line containing $a$, and $a_s=1$, so $B=I_0\cup\set{s}$ is a
coordinate basis of $V$ and $T_B$ is nonsingular. The chart $T'=T_B^{-1}T$ has entries that are ratios of maximal minors
of $T$ (\cref{lem:prelim:chart}, written for row bases) with denominator $\pm1$, so its entries lie in $\set{0,\pm1}$. Its row $h$ indexed by
$s$ lies in $U$, is one at $s$ and zero on $I_0$, and reduces modulo two to the unique vector of $V$ with these values,
which is $a$. Since its entries are $0,\pm1$, its support is $\supp a$. A general vector is a sum of elementary vectors with
pairwise disjoint supports: it contains an elementary vector $u$ with $\supp u\subseteq\supp a$, and $a+u$ has support
$\supp a\setminus\supp u$. Adding the lifts gives a lift with entries $0,\pm1$. If $V$ is
regular, it is the binary row space of some TU matrix, and deleting dependent rows, which are dependent over $\Q$ and
modulo two alike, gives one of full row rank; so $V$ has a signed lift.

Conversely let $U$ be a signed lift. Fix a coordinate basis $B_0$ of $V$. For $b\in B_0$ let $a_b$ be the vector of $V$
that is one at $b$ and zero on $B_0\setminus\set b$, and let $h_b\in U$ be its lift with $h_b(b)=1$. These $r$ vectors are
independent, so they form a basis of $U$; let $T_0$ be the matrix with rows $h_b$. Its entries lie in $\set{0,\pm1}$,
and $T_0\bmod2$ is the binary chart of $V$ at $B_0$, so $\row_{\F_2}(T_0\bmod2)=V$.

We show that every nonzero maximal minor of $T_0$ is $\pm1$. Call a column set $B$ \emph{good} if $\abs{\det(T_0)_B}=1$
and the chart $T_0^B=(T_0)_B^{-1}T_0$ has entries in $\set{0,\pm1}$ and reduces modulo two to the binary chart of $V$ at
$B$. The set $B_0$ is good. Let $B$ be good and let $B'$ be any column set with $(T_0)_{B'}$ nonsingular, $B'\ne B$. Some
column $j\in B'\setminus B$ has a nonzero entry of $T_0^B$ in a row $i\in B\setminus B'$: otherwise all columns of $T_0^B$
indexed by $B'$ vanish on the rows $B\setminus B'$, since those indexed by $B\cap B'$ are unit vectors; then the
nonsingular matrix $(T_0^B)_{B'}=(T_0)_B^{-1}(T_0)_{B'}$ would have a zero row. This entry is $\pm1$,
so it is odd, and $B''=(B\setminus\set i)\cup\set j$ is a coordinate basis of $V$ and a basis of $U$. Replacing column
$i$ by column $j$ multiplies the basis determinant by this entry (\cref{lem:prelim:chart}), so
$\abs{\det(T_0)_{B''}}=1$. Each row of $T_0^{B''}$ is the vector of $U$ that is one at its own element and zero on the
other elements of $B''$. The lift of the corresponding vector of the binary chart at $B''$, signed to be one at that element,
has these values, since its support misses the other elements of $B''$. A vector of $U$ is determined by its values on the basis $B''$, so the two agree. So $B''$ is good, and $\abs{B'\setminus B''}<\abs{B'\setminus B}$. Repeating reaches $B'$,
so every nonzero maximal minor of $T_0$ is $\pm1$. Finally every square submatrix of $T_0$, with rows $P\subseteq B_0$
and columns $Q$, becomes a maximal submatrix after adding the unit columns $B_0\setminus P$; its determinant is unchanged
up to sign if $Q$ avoids $B_0\setminus P$, and zero otherwise because a column of the submatrix then vanishes. So $T_0$
is TU and $V$ is regular.
\end{proof}

\begin{proof}[Proof of \cref{lem:dist:attach}]
Throughout, $\chi_i(x)=\sum_{s\in S_i}x_s$ is the interface sum on $S_i$; by hypothesis it vanishes on $V$, and
$\proj{V}{S_i}\subseteq\ev(S_i)=\proj{V'_i}{S_i}$.

\emph{Step 1: interface signs.} Let $A$ be regular on $F$, with signed lift $U=\row_\Q T$ for a TU matrix $T$ of full
row rank as in \cref{lem:app:signedlift}, and let $S\subseteq F$ with $\abs S\le3$ and $\proj AS\subseteq\ev(S)$. We
claim there are signs $\varsigma\in\set{\pm1}^S$ with $\sum_{s\in S}\varsigma_sh_s=0$ for all $h\in U$. By
\cref{lem:app:signedlift}, $\dim\proj US=\dim\proj AS\le\dim\ev(S)\le2$. If $\proj AS=0$, any signs work. If
$\dim\proj AS=1$, its nonzero vector is even, so it is one exactly on two elements $s,s'$, and a third element $s''$, if
present, satisfies $\dim\proj U{\set{s''}}=0$. The lift $h$ of a vector $a$ with $a|_S=e_s+e_{s'}$ spans $\proj US$ and has
$h_s,h_{s'}\in\set{\pm1}$; take $\varsigma_s=1$, $\varsigma_{s'}=-h_s/h_{s'}$ and $\varsigma_{s''}=1$. If
$\dim\proj AS=2$, then $\abs S=3$, say $S=\set{1,2,3}$, and $\proj AS=\ev(S)$. Lifts $h,h'$ of vectors that are $(1,1,0)$
and $(1,0,1)$ on $S$ restrict to $(\alpha_1,\alpha_2,0)$ and $(\alpha_3,0,\alpha_4)$ with entries $\pm1$, and span $\proj US$;
the signs $(1,-\alpha_1/\alpha_2,-\alpha_3/\alpha_4)$ annihilate both.

\emph{Step 2: a regular center.} Assume $V$ is regular. Choose signed lifts $U_V$ of $V$ and $U_i$ of $V'_i$ from TU
matrices as in \cref{lem:app:signedlift}. For each $i$ choose, by Step~1 applied to $V$ and $S_i$, signs
$\varsigma^{(i)}$ with $\sum_{s\in S_i}\varsigma^{(i)}_sh_s=0$ on $U_V$, and by Step~1 applied to $V'_i$, signs with the
same property on $U_i$. Negate the coordinates of $U_i$ at the elements of $S_i$ where the two sign vectors differ. The
result is again a signed lift of $V'_i$, the row space of the TU matrix with these columns negated, and it satisfies the
equation of $\varsigma^{(i)}$. Write $P_i\le\Q^{S_i}$ for the solution space of this equation. Then
$\proj{U_i}{S_i}\subseteq P_i$, and both have dimension $\abs{S_i}-1$ if $S_i\ne\emptyset$, since
$\dim\proj{U_i}{S_i}=\dim\ev(S_i)$; so $\proj{U_i}{S_i}=P_i\supseteq\proj{U_V}{S_i}$. Put
\[
  U^+=\set{x\in\Q^{E\cup\bigcup_iB_i}: x|_E\in U_V,\ x|_{S_i\cup B_i}\in U_i\text{ for all }i}.
\]
Every $h\in U_V$ extends to $U^+$: on each $B_i$ choose a vector of $U_i$ that agrees with $h$ on $S_i$, which exists since
$h|_{S_i}\in P_i$; the sets $B_i$ are disjoint, and the interfaces lie in $E$, where $h$ is fixed. The kernel of the
projection $U^+\to U_V$ is the direct sum over $i$ of the vectors of $U_i$ vanishing on $S_i$. The same holds for $V^+\to V$,
with $\proj{V}{S_i}\subseteq\proj{V'_i}{S_i}$, and the kernels have equal dimensions
$\dim U_i-\dim\proj{U_i}{S_i}=\dim V'_i-\dim\proj{V'_i}{S_i}$. Hence $\dim U^+=\dim V^+$.

Let $x\in V^+$. Lift $x|_E$ to $h\in U_V$ and each $x|_{S_i\cup B_i}$ to $u_i\in U_i$, all with entries $0,\pm1$ and the
right supports. On $S_i$ the vector $x$ has weight $0$ or $2$. In the first case $h$ and $u_i$ vanish on $S_i$. In the
second case, on its two elements $s,s'$ both $h$ and $u_i$ have entries $\pm1$ satisfying
$\varsigma^{(i)}_sh_s+\varsigma^{(i)}_{s'}h_{s'}=0$, and the same equation for $u_i$, so $u_i|_{S_i}=\pm h|_{S_i}$; replace $u_i$ by $-u_i$ if
necessary. The vector equal to $h$ on $E$ and to $u_i$ on $B_i$ lies in $U^+$, has entries $0,\pm1$ and support $\supp x$.
So $U^+$ is a signed lift of $V^+$, and $V^+$ is regular by \cref{lem:app:signedlift}.

\emph{Step 3: the general case.} Every $v\in V$ extends to $V^+$ as in Step~2, so $\proj{V^+}{E}=V$. For a regular
$\bar V^+$ on the elements of $V^+$, the projection $\proj{\bar V^+}{E}$ is regular and $\dist(V,\proj{\bar V^+}{E})\le\dist(V^+,\bar V^+)$ by
\cref{lem:prelim:dist,lem:prelim:regular}. This gives $\dreg(V)\le\dreg(V^+)$.

Let $\bar V$ be regular on $E$ with $\dist(V,\bar V)=a=\dreg(V)$. The forms $\chi_i$ vanish on $V\cap \bar V$, which has codimension at
most $a$ in $\bar V$, so their restrictions to $\bar V$ span a space of dimension at most $a$. Choose a set $I_0$ of at most $a$
indices whose restrictions form a basis of that span, put $Y=\bigcup_{i\in I_0}S_i$ and
$\bar V_0=\set{x\in \bar V:x|_Y=0}$. The space $\bar V_0$ is a section of $\bar V$ padded by zero elements, so it is regular, and every
$\chi_i$ vanishes on $\bar V_0$, being a combination of the $\chi_j$ with $j\in I_0$ on $\bar V$. On $V\cap \bar V$ every $\chi_i$
vanishes, so the coordinates on $S_i$ range over $\ev(S_i)$, of dimension at most two; pinning them for $i\in I_0$ cuts at
most $2a$ dimensions. Hence $V\cap \bar V_0$ has codimension at most $3a$ in $V$. With $F$ the space of vectors vanishing on
$Y$, the quotient $\bar V_0/(V\cap \bar V_0)=(\bar V\cap F)/(V\cap \bar V\cap F)$ embeds in $\bar V/(V\cap \bar V)$, so $V\cap \bar V_0$ has codimension at
most $a$ in $\bar V_0$. So $\dist(V,\bar V_0)\le3a$.

Form $\bar V_0^+$ from the center $\bar V_0$ and the same pieces; it is regular by Step~2. The spaces $V^+$, $\bar V_0^+$ and
$V^+\cap \bar V_0^+=(V\cap \bar V_0)^+$ project onto $V$, $\bar V_0$ and $V\cap \bar V_0$, by Step~2, with the same kernel: the vectors that
vanish on $E$ and lie in $V'_i$ on each $S_i\cup B_i$. So $\dist(V^+,\bar V_0^+)=\dist(V,\bar V_0)\le3a$.
\end{proof}

\begin{proof}[Proof of \cref{thm:dist:graphic}]
The idea is to take a sum tree of $V'$, orient its edges toward large shores, and read the space at a sink bag. The
branches at the sink become the small sets $S_i$, the covering condition excludes the bag $R_{10}$, and in a graphic or
cographic bag the readings are differences of potentials.

\emph{Cut orders.} Let $V_1\le V_2$ be binary spaces with $\dim V_2-\dim V_1=c$. For every $X$, both $\dim\proj{V_1}X$ and
$\dim\proj{V_1}{\bar X}$ are at least the corresponding dimension for $V_2$ minus $c$, and at most it. So
$\abs{\conn_{V_1}(X)-\conn_{V_2}(X)}\le c$. Applying this to $V\cap V'$ inside $V$ and inside $V'$ gives
$\abs{\conn_V(X)-\conn_{V'}(X)}\le2t$ for every $X$. Also $\conn_{V'^\perp}=\conn_{V'}$ by \cref{lem:arith:basic}(4).

\emph{The tree.} Since $V'$ is regular, $V'=\row_{\F_2}(T\bmod2)$ for a TU matrix $T$ with $\abs E\ge1$ columns, and
\cref{thm:dist:sumtree} gives a signed tree of proper sums representing the column matroid $M$ of $T$. A set of columns of
$T$ is independent over $\Q$ exactly when it is independent modulo two, so $M=M(V')$. The cycle space of a binary matroid is determined by the matroid, so the cycles represented by the tree form $C=V'^\perp$.

For a tree edge with separator $D$ let $X$ and $\bar X$ be the real elements of its two sides $M_X,M_{\bar X}$, and put
$H_D=\F_2^D/\langle\ones_D\rangle$ with $\langle\ones_D\rangle$ as in \cref{cor:dist:sumtree}. By part~(3) of that corollary,
$\conn_{V'}(X)=\abs D-\dim \langle\ones_D\rangle=\dim H_D\le2$, hence $\conn_V(X)\le2t+2<w$, and exactly one of $X,\bar X$ is small. Let
$Y_X=\proj{\cyc(M_X)}{X}$. For $y\in Y_X$ choose $x\in\cyc(M_X)$ with $x|_X=y$ and put $\pi_X(y)=x|_D+\langle\ones_D\rangle$. This is well
defined, since two choices differ by a cycle vanishing on $X$, whose restriction to $D$ lies in $\langle\ones_D\rangle$ by part~(2), and it
is onto $H_D$, since $\cyc(M_X)$ projects onto $\F_2^D$.

\emph{The sink bag.} Orient each tree edge toward the side whose real elements form the large shore. Following outgoing
edges in a finite tree cannot revisit a bag, so some bag $\mathfrak b$ has no outgoing edge. For the edges $f_i$ at
$\mathfrak b$ let $S_i$ be the real elements of the side not containing $\mathfrak b$; they are small, pairwise disjoint, and
$E=E_{\mathfrak b}\sqcup\bigsqcup_iS_i$, where $E_{\mathfrak b}$ is the set of real elements of $\mathfrak b$. Write $D_i$, $\langle\ones_{D_i}\rangle$, $H_i$, $Y_i$ and $\pi_i$
for the data of $f_i$ on the side of $S_i$. The copies $D_i$ in $\mathfrak b$ are pairwise disjoint by
\cref{thm:dist:sumtree}. In $\mathfrak b$, a copy of size one is neither a loop nor a coloop and a copy of size three is a
triangle without cocircuit. So the cycle space $C_0$ of $\mathfrak b$ projects onto each $\F_2^{D_i}$: a vector of $\F_2^{D_i}$
orthogonal to all these traces would, extended by zeros, be a nonzero cocycle inside $D_i$ and contain a cocircuit. The
cycles of $\mathfrak b$ supported on $D_i$ restrict exactly to $\langle\ones_{D_i}\rangle$, since a singleton copy is not a loop and a triangle copy is
a circuit.

Let $\hat V=\F_2^{E_{\mathfrak b}}\oplus\bigoplus_iH_i$, let $Q$ be the image of $C_0$ under the identity on $E_{\mathfrak b}$ and the quotient maps on the
$D_i$, let $\tilde V=\F_2^{E_{\mathfrak b}}\oplus\bigoplus_iY_i\le\F_2^E$, and let $\theta:\tilde V\to \hat V$ be the identity on $E_{\mathfrak b}$ and $\pi_i$ on
$Y_i$. The map $\theta$ is onto. We claim
\[
  C=\theta^{-1}(Q),\qquad \proj{C}{S_i}=Y_i,\qquad \sect{C}{S_i}=\ker\pi_i .
\]
Applying \cref{cor:dist:sumtree}(1) at each edge at $\mathfrak b$, the vectors of $C$ are the restrictions to $E$ of families
consisting of a cycle $c_0$ of $\mathfrak b$ and cycles $x_i$ of the sides of the $S_i$ with $x_i|_{D_i}=c_0|_{D_i}$. Such a
restriction $v$ lies in $\tilde V$ and has $\theta(v)$ equal to the image of $c_0$, so $C\subseteq\theta^{-1}(Q)$. Conversely let
$v\in \tilde V$ with $\theta(v)\in Q$, the image of some $c_0\in C_0$. Then $c_0|_{E_{\mathfrak b}}=v|_{E_{\mathfrak b}}$, and for each $i$ a lift $x_i$ of
$v|_{S_i}$ has $x_i|_{D_i}-c_0|_{D_i}\in \langle\ones_{D_i}\rangle$; adding to $x_i$ the cycle of its side supported on $D_i$ with this
restriction, which exists by \cref{cor:dist:sumtree}(2), makes the traces agree, so $v\in C$. Since $C_0$ projects onto
$\F_2^{D_i}$, the space $Q$ projects onto $H_i$; given $y\in Y_i$, choose $q\in Q$ with component $\pi_i(y)$ and then
$v\in\theta^{-1}(q)$ with $v|_{S_i}=y$, using that each $\pi_j$ is onto. So $\proj C{S_i}=Y_i$. A vector $y\in\ker\pi_i$,
extended by zeros, maps to $0\in Q$, so it lies in $\sect C{S_i}$. Conversely, if $v\in C$ is supported on $S_i$, then
$\theta(v)$ is the image of a cycle $c_0$ of $\mathfrak b$ that vanishes on $E_{\mathfrak b}$ and has $c_0|_{D_j}\in \langle\ones_{D_j}\rangle$ for $j\ne i$.
Subtracting the cycles of $\mathfrak b$ supported on the $D_j$, $j\ne i$, with these restrictions leaves a cycle supported on
$D_i$, whose restriction lies in $\langle\ones_{D_i}\rangle$; so $\pi_i(v|_{S_i})=0$.

\emph{Cuts through the bag.} Let $(X,\bar X)$ be a cut of $E$ such that every $S_i$ lies in $X$ or in $\bar X$. It splits
$\hat V=\hat V_X\oplus \hat V_{\bar X}$ and $\theta=\theta_X\oplus\theta_{\bar X}$, according to the real elements and the branches on each
side. Then $\proj CX=\theta_X^{-1}(\proj Q{\hat V_X})$: a vector $u$ with $\theta_X(u)=q|_{\hat V_X}$ for some $q\in Q$ extends by any
$u'$ with $\theta_{\bar X}(u')=q|_{\hat V_{\bar X}}$, which exists since $\theta_{\bar X}$ is onto. Hence
$\dim\proj CX=\dim\ker\theta_X+\dim\proj Q{\hat V_X}$, likewise for $\bar X$, and $\dim C=\dim\ker\theta_X+\dim\ker\theta_{\bar X}+\dim
Q$. So
\[
  \conn_{V'}(X)=\conn_C(X)=\dim\proj Q{\hat V_X}+\dim\proj Q{\hat V_{\bar X}}-\dim Q\le\dim \hat V-\dim Q .
\]
The cycles of $\mathfrak b$ mapped to zero are those vanishing on $E_{\mathfrak b}$ with restrictions in the spaces $\langle\ones_{D_i}\rangle$, which are the sums of
cycles supported on single $D_i$; so $\dim Q=\dim C_0-\sum_i\dim \langle\ones_{D_i}\rangle$, and
$\dim \hat V-\dim Q=\abs{E_{\mathfrak b}}+\sum_i\abs{D_i}-\dim C_0$, the rank of the matroid of $\mathfrak b$. Hence $\conn_V(X)\le\rank(\mathfrak b)+2t$.

\emph{The sink is not $R_{10}$.} Suppose $\mathfrak b$ is a parallel extension of $R_{10}$, which has rank five
\cite[p.~328]{Seymour}; parallel copies add no rank. Every union $X$ of some of the sets $S_i$ and singletons of $E_{\mathfrak b}$ then
has $\conn_V(X)\le5+2t<w$. The empty set is small, since $E$ small would give three small sets $E,E,E$ covering $E$. If
$X_1,X_2$ are small unions of this kind, then $X_1\cup X_2$ is small: otherwise its complement is small, and
$X_1,X_2,E\setminus(X_1\cup X_2)$ cover $E$. Singletons and the $S_i$ are small, so adding them one at a time shows that
$E$ is small, a contradiction. So $\mathfrak b$ is graphic or cographic. In both cases the sets $S_i$ are small with
$\conn_{V'}(S_i)\le2$ and $\conn_V(S_i)\le2t+2$.

\emph{Graphic bag.} Take $V''=V'$. Then $\sect{V'}{S_i}=(\proj C{S_i})^\perp=Y_i^\perp$ inside $\F_2^{S_i}$, by the identity
$(\proj{V}{S})^\perp=\sect{(V^\perp)}{S}$ of \cref{sec:prelim}, so $A^\perp=\tilde V$. In a direct sum of coordinate
blocks, a vector meeting two blocks has a vector of smaller support in one of them. So the elementary vectors of $\tilde V$ are
the unit vectors of $E_{\mathfrak b}$ and the elementary vectors of the $Y_i$, the \emph{tests} on $S_i$. For $x\in V'$ the functional
$v\mapsto x\cdot v$ on $\tilde V$ vanishes on $C\supseteq\ker\theta$, so it equals $\psi\circ\theta$ for a functional $\psi$ on $\hat V$
vanishing on $Q$. Conversely, for such $\psi$ the functional $\psi\circ\theta$ on $\tilde V$ extends to $\F_2^E$, and the representing
vector $x$ satisfies $x\cdot c=\psi(\theta(c))=0$ for $c\in C$, so $x\in C^\perp=V'$. Composing $\psi$ with the quotient maps gives
a functional $\hat\psi$ on the elements of $\mathfrak b$ vanishing on $C_0$, and every functional vanishing on $C_0$ arises, since it
vanishes on each $\langle\ones_{D_i}\rangle\subseteq C_0$. The functionals vanishing on the cycle space of the graph of $\mathfrak b$ are given by its
cut space, $\hat\psi(e)=\varphi(u)+\varphi(v)$ for an edge $e$ with ends $u,v$ and a potential $\varphi$. A real test $e_n$ reads
$\hat\psi(e_n)$, the edge difference of $n$. A test $z$ on $S_i$ reads $\psi(\pi_i(z))=\hat\psi(d)$ for any representative $d$ of
$\pi_i(z)$. If $\abs{D_i}=1$ this is zero or the difference on the virtual edge. If $\abs{D_i}=3$, the class of $d$ modulo
$(1,1,1)$ has a representative of weight at most one, so the reading is zero or the difference on one virtual edge.

\emph{Cographic bag.} Take $V''=C$. Then $\sect C{S_i}=\ker\pi_i$, so the tests on $S_i$ are the elementary vectors of
$(\ker\pi_i)^\perp$ in $\F_2^{S_i}$. For a test $z$, the functional $y\mapsto z\cdot y$ on $Y_i$ vanishes on $\ker\pi_i$, so
it equals $\omega_z\circ\pi_i$ for a linear form $\omega_z$ on $H_i$. For $x\in C$ let $c_0\in C_0$ map to $\theta(x)$.
Then a real test reads $c_0(n)$ and a test on $S_i$ reads $\omega_z(c_0|_{D_i}+\langle\ones_{D_i}\rangle)$. As $x$ runs over $C$, the vector
$\theta(x)$ runs over $Q$, so $c_0$ runs over all of $C_0$. The cycle space of the cographic bag is the cut space of its
digraph, $c_0(e)=\varphi(u)+\varphi(v)$. A form $\omega_z$ on $H_i$ is a form on $\F_2^{D_i}$ vanishing on $\langle\ones_{D_i}\rangle$. For a singleton it
reads zero or the virtual edge. For a triangle, which consists of the three arcs at a vertex $o$ of degree three with other
ends $u_1,u_2,u_3$, its coefficient vector has weight zero or two, and $c_0(e_j)+c_0(e_l)=\varphi(u_j)+\varphi(u_l)$.

\emph{The graph.} In both cases keep the vertices of the graph of $\mathfrak b$, adding one vertex if it has none. For each
$z\in \mathcal Z$ add an edge between the two vertices whose potential difference it reads, or a loop if it reads zero. The
readings $(x\cdot z)_{z\in \mathcal Z}$ over $x\in V''$ are then the edge differences of potentials on this graph, and every
potential occurs, because every functional vanishing on $C_0$ occurs in the graphic case and every cycle of $C_0$ occurs in
the cographic case. So the reading space is exactly the space of edge differences.
\end{proof}

\subsection{Graphic readouts}\label{sec:app:readout}

This subsection proves \cref{lem:dist:display} and \cref{thm:dist:readout}. The proof of the theorem repairs a
relation in three moves: it removes vectors with many outputs, it removes large sections in which every vector has at
least four outputs, and it finishes with an enlargement of bounded dimension (\cref{lem:app:enlarge}) built on a
structure lemma for such sections (\cref{lem:app:grouped}).

\paragraph{Conventions.}
A \emph{relation} is a space $S\le\F_2^{E\sqcup O}$; the elements in $E$ are \emph{physical} and those in $O$ are
\emph{outputs}, and both are \emph{positions}. For a set $Y$ of positions, $S\langle Y\rangle$ is the space of vectors of
$S$ that vanish on~$Y$; we say that it is obtained by \emph{pinning} $Y$. These spaces are the sections of $S$ in the
sense of \cref{sec:arith:prelim}, kept inside $\F_2^{E\sqcup O}$, and we call them \emph{sections} of~$S$. The
\emph{support} $\supp X$ of a space is the union of the supports of its vectors. Every section $X$ of $S$ equals $S\langle Y\rangle$ for $Y$ the complement of $\supp X$, and a section
of a section is a section. For $Y\subseteq E$ the \emph{attainable outputs} are
$A_S(Y)=\proj{S\langle Y\rangle}{O}$; thus $S$ is pair-generating if every $A_S(Y)$ is spanned by vectors of weight at
most two. We write $\abs{w}_O$ for the number of outputs of a vector, its \emph{output weight}, and an output is
\emph{active} on a space if some vector of the space is nonzero there. A section is \emph{clean} if every nonzero vector has
output weight at least four, and a \emph{witness} if it has three pairwise disjoint coordinate bases consisting of
outputs; so $t(S)$ is the largest dimension of a witness. Every nonzero vector of a witness has at least three outputs.
Pinning one output of one of its three bases gives a witness of dimension one less, since the other two lists stay
injective; so $S$ has witnesses of every dimension up to $t(S)$. For vectors $x,y$ we write $xy$ for the coordinatewise product.

For a space $X\le\F_2^I$, a \emph{coordinate basis} is a set $B\subseteq I$ such that projection $X\to\F_2^B$ is
bijective, and the \emph{unit preimage} of $b\in B$ is the vector $x_b\in X$ with $x_b|_B$ the unit vector at~$b$.
We use the following elementary properties.
\begin{enumerate}[label=(F\arabic*)]
  \item\label{item:app:decomp} An elementary vector of a section of $X$ is elementary in $X$. Every vector $x\in X$ is a sum of
  elementary vectors of $X$ with pairwise disjoint supports: take an elementary vector $y$ of $X$ with
  $\supp y\subseteq\supp x$; then $\supp(x+y)=\supp x\setminus\supp y$, and we induct. If every elementary vector of a
  relation has output weight at most two, the relation is pair-generating, by applying this to $S\langle Y\rangle$.
  \item\label{item:app:line} If $y$ is elementary in $X$, the vectors of $X$ supported in $\supp y$ are $0$ and $y$, since the
  sum of $y$ and any other such vector has smaller support.
  \item\label{item:app:units} Unit preimages are elementary: a vector supported in $\supp x_b$ vanishes on $B\setminus\set{b}$
  and is therefore $0$ or $x_b$. Conversely every elementary vector $y$ is a unit preimage. Indeed, by \ref{item:app:line} we can
  choose positions $I_0\subseteq I\setminus\supp y$ whose coordinate forms are independent on $X$ and cut out the line of $y$;
  then $I_0\cup\set{b}$, for any $b\in\supp y$, is a coordinate basis with $y$ as the unit preimage of~$b$.
  \item\label{item:app:exchange} If $B$ is a coordinate basis, $b'\notin B$ and $x_b(b')=1$, then $B'=B-b+b'$ is a coordinate
  basis; its unit preimage at $b'$ is $x_b$, and at $c\in B\setminus\set{b}$ it is $x_c+x_c(b')\,x_b$. Any two coordinate
  bases $B,B''$ are joined by such exchanges: for $b'\in B''\setminus B$ the form at $b'$ is a combination of the forms at $B$,
  and some $b\in B\setminus B''$ occurs in it since the forms at $B''$ are independent; exchanging $b$ for $b'$ increases
  $\abs{B\cap B''}$.
  \item\label{item:app:extend} If $B_0$ is a coordinate basis of $X\langle I_1\rangle$, then $B_0$ extends to a coordinate basis
  $B$ of $X$ by positions of $I_1$, since $B_0\cup I_1$ separates $X$ and the forms at $B_0$ are independent on~$X$. The
  unit preimages of $b\in B_0$ in $X\langle I_1\rangle$ and in $X$ coincide, since the former vanish on $B\setminus B_0$.
\end{enumerate}

\begin{lemma}[Minimum-cut exposure]\label{lem:app:mincut}
Let $V_0$ be an $n$-dimensional binary space, $B$ a finite index set of linear forms on $V_0$, and $\tau_1,\tau_2$ finite lists of
linear forms such that both $(B,\tau_1)$ and $(B,\tau_2)$ span the dual $V_0^*$. Write $r(\cdot)$ for the dimension of a span in
$V_0^*$. Put $m=\min_{B=B_1\sqcup B_2}[r(B_1,\tau_1)+r(B_2,\tau_2)-n]$ and fix a minimizing partition, with $Y_1=\ker(B_2,\tau_2)$ and
$Y_2=\ker(B_1,\tau_1)$.
\begin{enumerate}
  \item There are $J_1\subseteq B_1$ and $J_2\subseteq B_2$ giving coordinate bases of $Y_1$ and $Y_2$ such that
  $F_0=\ker(J_1,J_2)$ has dimension $m$, both $\tau_1$ and $\tau_2$ are injective on $F_0$, and $V_0=Y_1\oplus Y_2\oplus F_0$.
  \item If moreover, for every $Y\subseteq B$, the image of $(\tau_1,\tau_2)$ on $\ker Y$ is spanned by vectors of weight at most
  two, then for every $J_0\subseteq B$ on whose kernel $F'$ both $\tau_1$ and $\tau_2$ are injective, $F'$ has a basis whose
  $\tau_1$-values are distinct unit vectors, whose $\tau_2$-values are distinct unit vectors, and whose supports on $B$ are
  pairwise disjoint.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Put $V_{\tau_1}=\operatorname{span}(\tau_1)$ and $V_{\tau_2}=\operatorname{span}(\tau_2)$. We process the forms of $B$ one at a time and
maintain a quotient $\Psi$ of $V_0^*$ of dimension $\bar n$, the set $B'$ of unprocessed forms, and the images
$\bar V_{\tau_1},\bar V_{\tau_2}$ of $V_{\tau_1},V_{\tau_2}$ in $\Psi$. The invariants are that $B'$, $\bar V_{\tau_1}$ and $\bar V_{\tau_2}$ together span $\Psi$ and that
\[
  m(B',\Psi)=\min_{B'=I\sqcup I'}\bigl[r_\Psi(I,\bar V_{\tau_1})+r_\Psi(I',\bar V_{\tau_2})-\bar n\bigr]
\]
equals $m$. Initially $\Psi=V_0^*$ and $B'=B$. Take $e\in B'$ with image $\bar e$. We either \emph{delete} $e$, keeping
$\Psi$, or \emph{quotient} by $e$, replacing $\Psi$ by $\Psi/\langle\bar e\rangle$ and dropping~$e$. Neither operation
increases $m(\cdot)$: for deletion drop $e$ from a minimizing partition; for a quotient with $\bar e\ne0$, in a
minimizing partition the side containing $e$ loses exactly one in rank and the other loses zero or one, while $\bar n$ drops
by one. If $\bar e=0$ deletion changes nothing. If deletion keeps the value $m$ it keeps the spanning property: otherwise
$\bar e$ lies outside the span of $B'\setminus\set e$, $\bar V_{\tau_1}$ and $\bar V_{\tau_2}$, so dropping $e$ from a minimizing partition of
$B'$ lowers the rank of its side by one and gives value $m-1$. A quotient keeps the spanning property.

Suppose that for some $\bar e\ne0$ both operations give values below $m$. Then there are partitions
$I\sqcup I'$ and $K\sqcup K'$ of $B'\setminus\set e$ with
\[
  r(I,\bar V_{\tau_1})+r(I',\bar V_{\tau_2})\le\bar n+m-1,\qquad r(K,\bar V_{\tau_1},e)+r(K',\bar V_{\tau_2},e)\le\bar n+m .
\]
For subspaces $X,X'$ of $\Psi$ and $X_0\le X\cap X'$ we have $\dim X+\dim X'\ge\dim(X+X')+\dim X_0$. Applied to the spans of
$(I,\bar V_{\tau_1})$ and $(K,\bar V_{\tau_1},e)$, and to those of $(I',\bar V_{\tau_2})$ and $(K',\bar V_{\tau_2},e)$, this gives
\[
  r(I,\bar V_{\tau_1})+r(K,\bar V_{\tau_1},e)\ge r(I\cup K\cup\set e,\bar V_{\tau_1})+r(I\cap K,\bar V_{\tau_1}),
\]
and the same with primes. Adding the four inequalities shows that one of the partitions
$(I\cup K\cup\set e)\sqcup(I'\cap K')$ and $(I\cap K)\sqcup(I'\cup K'\cup\set e)$ of $B'$ has value at most $m-1/2$, hence
at most $m-1$, which contradicts the invariant. So one operation keeps both invariants, and we apply it.

When $B'$ is empty, let $\pi:V_0^*\to\Psi$ be the quotient by the quotiented forms. Spanning gives
$\bar V_{\tau_1}+\bar V_{\tau_2}=\Psi$, so $\dim(\bar V_{\tau_1}\cap\bar V_{\tau_2})=\dim\bar V_{\tau_1}+\dim\bar V_{\tau_2}-\bar n=m$. For the fixed partition $B=B_1\sqcup B_2$, with $\pi B_1$ and $\pi B_2$ the images of all
forms of $B_1$ and $B_2$, the value $r(\pi B_1,\bar V_{\tau_1})+r(\pi B_2,\bar V_{\tau_2})-\bar n$ is unchanged by deletions and does not increase
under quotients, by the argument above. It is at least
$\dim\bar V_{\tau_1}+\dim\bar V_{\tau_2}-\bar n=m$. So it equals $m$, which forces $\pi B_1\subseteq\bar V_{\tau_1}$ and $\pi B_2\subseteq\bar V_{\tau_2}$. Since
$(B,\tau_2)$ spans $V_0^*$, we get $\operatorname{span}(\pi B_1)+\bar V_{\tau_2}=\Psi$, hence
$\bar V_{\tau_1}=\operatorname{span}(\pi B_1)+(\bar V_{\tau_1}\cap\bar V_{\tau_2})$, and symmetrically
$\bar V_{\tau_2}=\operatorname{span}(\pi B_2)+(\bar V_{\tau_1}\cap\bar V_{\tau_2})$. Choose $T_1\subseteq B_1$ and $T_2\subseteq B_2$ whose images are bases of
$\bar V_{\tau_1}/(\bar V_{\tau_1}\cap\bar V_{\tau_2})$ and of $\bar V_{\tau_2}/(\bar V_{\tau_1}\cap\bar V_{\tau_2})$. Then the quotient of $\Psi$ by the span of
$\pi(T_1\cup T_2)$ has dimension $m$, and $\bar V_{\tau_1}\cap\bar V_{\tau_2}$ maps onto it isomorphically. Let $K_0\le V_0^*$ be the span of
the quotiented forms and $T_1\cup T_2$; it has dimension $n-m$, and we choose a basis $J_1\sqcup J_2$ of $K_0$ among these
forms, with $J_1\subseteq B_1$ and $J_2\subseteq B_2$. Its kernel $F_0$ has dimension $m$, and since both $V_{\tau_1}$ and $V_{\tau_2}$ span
$V_0^*/K_0\cong F_0^*$, both $\tau_1$ and $\tau_2$ are injective on $F_0$.

A vector of $Y_1$ vanishes on $J_2\subseteq B_2$ and on $\tau_2$; if it also vanishes on $J_1$ it lies in $F_0\cap\ker \tau_2=0$. So
$J_1$ separates $Y_1$ and $\abs{J_1}\ge\dim Y_1$; symmetrically $\abs{J_2}\ge\dim Y_2$. Since
$\dim Y_1+\dim Y_2=(n-r(B_2,\tau_2))+(n-r(B_1,\tau_1))=n-m=\abs{J_1}+\abs{J_2}$, both are equalities, and $J_1,J_2$ are coordinate bases of
$Y_1,Y_2$. If $z+z'+x_0=0$ with $z\in Y_1$, $z'\in Y_2$, $x_0\in F_0$, evaluating on $J_1$ gives $z=0$, on $J_2$ gives $z'=0$,
and then $x_0=0$; the dimensions add up to~$n$.

(2) Every nonzero $x\in F'$ has $\abs{\tau_1(x)}\ge1$ and $\abs{\tau_2(x)}\ge1$. So the vectors of weight at most two that span the
image of $(\tau_1,\tau_2)$ on $F'=\ker J_0$ come from vectors $x$ with unit $\tau_1(x)$ and unit $\tau_2(x)$, and a basis
$x_1,\dots,x_{d'}$ of $F'$ can be chosen among them. By injectivity the values $\tau_1(x_k)$ are distinct and so are the
$\tau_2(x_k)$; hence a sum of $c\ge1$ basis vectors has $\abs \tau_1=\abs \tau_2=c$, and the basis vectors are the only nonzero vectors of
$F'$ with $(\tau_1,\tau_2)$-weight at most two. If two of them, $x_i$ and $x_j$, were both one on a form $e\in B$, then $x_i+x_j$
lies in $\ker(J_0\cup\set e)$, while the vectors of weight at most two there lie in the span of the other basis vectors,
so the hypothesis fails for $Y=J_0\cup\set e$.
\end{proof}

\begin{proof}[Proof of \cref{lem:dist:display}]
(1) Assume the pair bound and let $Y\subseteq E$. By \ref{item:app:decomp} every vector of the section $T\langle Y\rangle$ is a sum
of elementary vectors of $T\langle Y\rangle$, which are elementary in $T$, and so the attainable outputs are spanned by
vectors $Pu$ of weight at most two. Conversely, if $u\in T$ is elementary, pinning the complement of $\supp u$ leaves
$\set{0,u}$ by \ref{item:app:line}, so pair generation gives $\abs{Pu}\le2$.

(2) For a product $S_1\times S_2$ on disjoint positions, the attainable outputs under pins $Y_1\sqcup Y_2$ are the product
of the two attainable spaces, spanned by the union of the two generating sets. For the output operations fix
physical pins, and let $A$ be the attainable space, spanned by a set $\mathcal Q$ of vectors of weight at most two. If an
output $o$ is pinned, the new attainable space is $A_o=\set{x\in A:x_o=0}$. A vector of $A_o$ is a sum of members of
$\mathcal Q$ of which an even number are one at $o$; pairing these and keeping the others writes it as a sum of
vectors of $A_o$ of weight at most two. Replacing two outputs by their sum maps a vector of weight $0,1,2$ on these two
outputs to one of weight $0,1,0$ at the new output, so weights do not increase. Equating two outputs and dropping both is
replacing them by their sum, pinning it to zero and dropping it.

(3) Let $V_0=\set{y:(0,y)\in S}$ be the outputs of $S$ with zero physical part, choose a coordinate basis $O_0\subseteq O$ of
$V_0$, and put $S'=S\langle O_0\rangle$. A vector $(0,y)\in S'$ has $y\in V_0$ and $y|_{O_0}=0$, so $y=0$; and every vector of $S$
is cleared on $O_0$ by adding a vector of $\set0\times V_0$. Hence $S'$ is the graph of a linear map $P'$ on the physical
projection $T'$ of $S$, and $\ker P'=\set{v:(v,0)\in S}$. By part~(2) $S'$ is pair-generating, so $(T',P')$ satisfies the
pair bound by part~(1). Projecting $\operatorname{graph}(T,P)$ and $S$ to the physical elements gives $T$ and $T'$, and intersecting both with
$\F_2^E\times\set0$ before projecting gives $\ker P$ and $\ker P'$. Neither operation increases distance
(\cref{lem:arith:basic}), which gives $\dist(T,T')\le b$ and $\dist(\ker P,\ker P')\le b$.
\end{proof}

\subsubsection{Parceled sections and the enlargement}

For a partition $O_0=O_1\sqcup\dots\sqcup O_r$ of a set $O_0\subseteq O$ into nonempty \emph{parcels} and
$z\in\F_2^{O}$ put $z(F)=\sum_{a\in F}z_a$ for $F\subseteq O$ and $\psi(z)=(z(O_1),\dots,z(O_r))\in\F_2^r$. For a
space $X$, a partition of $\supp X$ into sets $P$ is a \emph{splitting} if $X=\bigoplus_PX\langle\supp X\setminus P\rangle$.

\begin{lemma}[Parceled sections]\label{lem:app:grouped}
Let $S$ be an even relation, let $n>0$ be the largest dimension of a clean section, and let $r$ be the largest number
of active outputs of a clean section of dimension~$n$. A \emph{parceled section} is a section $\Gamma$ of $S$ with parcels
$O_1,\dots,O_r$ partitioning a set $O_0\subseteq O$ and a space $\mathcal C\le\F_2^r$ of dimension $n$, full support and minimum
weight at least four, such that projection of $\Gamma$ to $O$ is injective and has image
$\set{z\in\F_2^O:z|_{O\setminus O_0}=0,\ \psi(z)\in \mathcal C}$. Let $\Gamma$ be a parceled section with $\abs{O_0}$ largest, let $J=\supp \Gamma$, and let $\bar S$ be the
projection of $S$ to the complement of~$J$. Then $O_0=J\cap O$, and the following hold.
\begin{enumerate}
  \item On $\Gamma$ every physical position reads either a linear form of $\psi(z)$ or $z(F)$ for a nonempty proper subset $F$
  of a single parcel. Any two such subsets in one parcel are nested or disjoint.
  \item Every elementary vector of $\bar S$ has zero or two outputs, and each one with two is the restriction of a vector
  of $S$ that vanishes on~$J$.
  \item The finest splitting of $\supp\bar S$ exists. Let $\Pi_1,\dots,\Pi_q$ be its parts that contain an output. Let $S_i$ consist of the vectors of $\bar S$ supported in $\Pi_i$, extended by zeros. Then $S_i\le S$,
  $S=S\langle \Pi_1\cup\dots\cup \Pi_q\rangle\oplus S_1\oplus\dots\oplus S_q$, and every active output of
  $S\langle \Pi_1\cup\dots\cup \Pi_q\rangle$ lies in $O_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
A clean section of dimension $n$ with $r$ active outputs projects injectively to its active outputs, since nonzero
vectors have outputs; with singleton parcels and $\mathcal C$ its output image it is a parceled section. So parceled sections exist.
Identify $\Gamma$ with its output image. For outputs $a\ne b$ in one parcel the \emph{swap} $\varsigma_{ab}$ is the vector of $\Gamma$ with
outputs $a,b$; it exists since its parity vector is $0\in \mathcal C$.

\emph{Representative sections.} For a choice of one \emph{representative} $a_i\in O_i$ per parcel, pinning the other
outputs of $O_0$ gives a section $\Gamma_0$ of $\Gamma$ with one vector for each $c\in \mathcal C$, whose outputs are the $a_i$ with $c_i=1$. So
$\Gamma_0$ is clean of dimension $n$ with $r$ active outputs, as $\mathcal C$ has full support and minimum weight four. In particular
every output of $O_0$ is active on $\Gamma$, which gives $O_0=J\cap O$. The swaps span the vectors of $\Gamma$ with parity vector
zero, since an even subset of a parcel is a union of pairs. Every swap is the sum of the vectors for one $c$ with
$c_i=1$ in two representative sections that differ only in the representative of parcel~$i$. Any one representative
section maps onto $\mathcal C$, so together with the swaps it spans~$\Gamma$; hence the representative sections span~$\Gamma$.

(1) Let $\vartheta$ be the reading of a physical position on $\Gamma$. If $\vartheta$ vanishes on all swaps it factors through $\psi$. Suppose
$\vartheta(\varsigma_{ab})=1$ for $a,b\in O_i$. Take a representative section $\Gamma_0$ with representative $a$ in parcel $i$, and pin the
outputs of $O_0$ other than the representatives and $b$. The result consists of the vectors $h(c)+\alpha\varsigma_{ab}$ with
$h(c)\in \Gamma_0$ and $\alpha\in\F_2$. Pinning the position of $\vartheta$ forces $\alpha=\vartheta(h(c))$ and leaves one vector per $c\in \mathcal C$; each odd
parcel contributes an output, so this section is clean of dimension~$n$. Its outputs $a$ and $b$ read $c_i+\alpha$ and~$\alpha$,
and the representatives of the other parcels are active. Both $a$ and $b$ active would give $r+1$ active outputs, so
$\vartheta(h(c))$ is identically $0$ or identically $c_i$ on~$\Gamma_0$.

If $\vartheta$ were one on swaps $\varsigma_{ab}$ and $\varsigma_{a'b'}$ in two parcels $i\ne k$, keep $a,b,a',b'$ and one representative in
each other parcel, pin the rest of $O_0$, and pin $\vartheta$. For each $c\in \mathcal C$ the coefficients of the two swaps then have a
prescribed sum, so the section has dimension $n+1$. Its vectors with $c=0$ are $0$ and $\varsigma_{ab}+\varsigma_{a'b'}$, with four
outputs, and the others have at least four outputs. This clean section of dimension $n+1$ contradicts the choice of $n$.
So $\vartheta$ detects swaps in at most one parcel~$i$.

Suppose it detects some swap $\varsigma_{ab}$ there, and let $F\subseteq O_i$ be the set of outputs $x\ne a$ with
$\vartheta(\varsigma_{ax})=1$; then $b\in F$ and $a\notin F$. The forms $\vartheta$ and $z(F)$ agree on all swaps: in parcel $i$ because
$\varsigma_{xy}=\varsigma_{ax}+\varsigma_{ay}$, and elsewhere both vanish. On a representative section $\Gamma_0$ through $a$, the form
$\vartheta$ is identically $0$ or identically $c_i$ by the previous paragraph, while $z(F)$ vanishes on $\Gamma_0$. Since $\Gamma_0$
and the swaps span $\Gamma$, we get $\vartheta=z(F)$ or $\vartheta=z(F)+z(O_i)=z(O_i\setminus F)$ on $\Gamma$; both sets are nonempty and proper in $O_i$.

Suppose two positions read $z(F)$ and $z(F')$ with $F,F'\subseteq O_i$ crossing, so that $F\setminus F'$, $F'\setminus F$ and
$F\cap F'$ are nonempty. Keep one output from each of these three sets and one representative in each other parcel, pin
the rest of $O_0$, and pin the two positions. The two pins make the three kept bits of parcel $i$ equal, and their sum
is $c_i$, so all three read $c_i$. This is a clean section of dimension $n$ with $r+2$ active outputs, a contradiction.

(2) Let $\pi:S\to\bar S$ be the projection. Its kernel is $S\langle\bar J\rangle=\Gamma$, where $\bar J$ is the complement of $J$.
All outputs of $\bar S$ lie outside $O_0$; we call them \emph{fresh}. Let $u\in\bar S$ be elementary. By \ref{item:app:line},
$\pi^{-1}\langle u\rangle$ is the section of $S$ on $J\cup\supp u$. Fix a representative section $\Gamma_0$ and pin the
nonrepresentative outputs of $O_0$ in $\pi^{-1}\langle u\rangle$. Every lift of $u$ can be cleared on them by adding swaps
with representatives, and two cleared lifts differ by a vector of $\Gamma_0$. So this section consists of $\Gamma_0$ and one coset of $\Gamma_0$,
and has dimension $n+1$. It is not clean, $\Gamma_0$ is clean, and output weights are even; so some lift $y$ of $u$ has
output weight $0$ or $2$. In particular $u$ has at most two outputs, and their number is even if $y$ has no old output.

If $u$ had exactly one fresh output $d$, then $y$ would have one output $a\in O_i$ besides~$d$. Adjoin $d$ to $O_i$. The
section $\pi^{-1}\langle u\rangle=\Gamma\oplus\langle y\rangle$ projects injectively to outputs, since the bit at $d$ is the
coefficient of $y$, and vanishes off $O_0\cup\set d$. Adding $y$ toggles $a$ and $d$ and keeps the enlarged parity vector,
so its output image is $\set{z:\psi(z)\in \mathcal C}$ for the enlarged parcels. This parceled section has a larger $O_0$, a
contradiction.

If $u$ has two fresh outputs, $y$ has no output in $O_0$. Suppose $y$ is one at a physical position $j\in J$. Since the
representative sections span $\Gamma$, some representative section $\Gamma_1$ is active at~$j$. In $\pi^{-1}\langle u\rangle$ pin the
nonrepresentative outputs of $\Gamma_1$, which gives $\Gamma_1\oplus\langle y\rangle$, and then pin~$j$. The result consists of the vectors
$h+h_jy$ for $h\in \Gamma_1$; distinct $h$ give distinct vectors because $\pi(y)=u\ne0$. The outputs in $O_0$ of $h+h_jy$ are
those of $h$, so this section is clean of dimension~$n$. Some $h$ has $h_j=1$, so both fresh outputs are active, in
addition to the $r$ representatives. This contradicts the choice of $r$, and therefore $y$ vanishes on~$J$.

(3) For $u\in\bar S$ let $\rho(u)$ be the restriction to $J$ of a lift of $u$, taken modulo $\proj{\Gamma}{J}$. Two lifts differ
by a vector of $\Gamma$, so $\rho$ is a well-defined linear map, and $\rho(u)=0$ exactly when $u$ has a lift vanishing on~$J$.
That lift is unique, since two such lifts differ by a vector of $\Gamma$ vanishing on $J=\supp \Gamma$. By part~(2), $\rho$
vanishes on every elementary vector with two fresh outputs.

Choose a basis $u_1,\dots,u_k$ of $\bar S$ with pivot positions $\nu_1,\dots,\nu_k$, $u_a(\nu_b)=[a=b]$; clearing pivots one
at a time produces it. A vector supported in $\supp u_a$ is zero at $\nu_b$ for $b\ne a$ and so is a multiple of $u_a$;
hence each $u_a$ is elementary. Join $u_a$ and $u_b$ if their supports meet. The unions of supports over the components of
this graph form a splitting. In any splitting an elementary vector lies inside one part, since otherwise its pieces in two
parts would be vectors of smaller support. So two meeting basis vectors lie in the same part of every splitting, and the
splitting given by the graph is the finest one.

Consider a component whose part contains a fresh output. Some basis vector in it has that output, hence two fresh outputs
by part~(2). Let $u_{a_0}$ be any basis vector of the component without fresh outputs, and let
$u_{a_0},u_{a_1},\dots,u_{a_\ell}$ be a shortest path in the graph to a basis vector with fresh outputs. Only $u_{a_\ell}$
has fresh outputs, and no two nonconsecutive vectors of the path meet. Consider $v=u_{a_i}+\dots+u_{a_\ell}$ for $i\in\set{0,1}$. A
vector supported in $\supp v$ is a combination of the path vectors, by the pivots. Consecutive vectors $u_{a_c},u_{a_{c+1}}$ share a
position met by no other path vector, and $v$ vanishes there; so the two coefficients agree. Hence all coefficients agree,
and $v$ is elementary. Both sums have the two fresh outputs of $u_{a_\ell}$, so $\rho$ vanishes on both and on their
difference $u_{a_0}$. Thus $\rho$ vanishes on the component. The vectors of $\bar S$ supported in $\Pi_i$ are spanned by its basis vectors, by the
pivots, so each of them has a lift vanishing on $J$, which is the vector extended by zeros; hence $S_i\le S$.

A vector $w\in S$ projects to a sum of vectors of $\bar S$ supported in the parts of the splitting. Subtracting from $w$ the
pieces in $\Pi_1,\dots,\Pi_q$, extended by zeros, leaves a vector vanishing on these parts. Since the $S_i$ are supported in
disjoint sets that avoid the support of $S\langle \Pi_1\cup\dots\cup \Pi_q\rangle$, the sum is direct. An active output of $S\langle \Pi_1\cup\dots\cup \Pi_q\rangle$ outside $O_0$ would be a fresh output of
$\bar S$, hence in some $\Pi_i$, where this section vanishes. So all its active outputs lie in~$O_0$.
\end{proof}

\begin{lemma}[Enlargement]\label{lem:app:enlarge}
Let $S$ be an even relation, let $n\ge0$ be the largest dimension of a clean section, and let $r$ be the largest number
of active outputs of a clean section of dimension~$n$. Then there is a pair-generating relation $S^+\supseteq S$ on the same
positions with $\dim S^+-\dim S\le3r$.
\end{lemma}

\begin{proof}
The relation $S^+$ is a product of the parts that \cref{lem:app:grouped} splits off, which are already pair-generating,
with an \emph{opening} of the rest: we drop a small set of positions and adjoin all output vectors with their prescribed
readings. A cut argument bounds the cost of the dropped positions by $2r$, and the opening costs at most~$r-n$.

\emph{Step 0: the case $n=0$.} Every elementary vector $y$ has output weight $0$ or $2$, since otherwise $\set{0,y}$ would be
a clean section of dimension one. By \ref{item:app:decomp}, $S^+=S$ works.

\emph{Step 1: reductions.} Let $n>0$. Append to $E$ a physical copy of every output. Pinning a copy is the same as
pinning the output, so sections, $n$ and $r$ are unchanged, and the physical projection is now injective. It suffices to enlarge the new relation. Projecting the enlargement off the copies keeps pair generation, since pins on the old physical positions commute with this projection. The projection contains $S$, and it does not increase $\dim S^+-\dim S$, since projection does not increase the codimension of nested spaces. Apply \cref{lem:app:grouped} to a parceled section $\Gamma$
with $\abs{O_0}$ largest. The parts $S_i$ of part~(3) are pair-generating by \ref{item:app:decomp}: their elementary vectors are
elementary vectors of $\bar S$, with zero or two outputs by part~(2). The remaining summand $S'=S\langle \Pi_1\cup\dots\cup \Pi_q\rangle$
contains $\Gamma$, and its sections are sections of $S$. Pinning all but one representative per parcel on $\Gamma$ gives a clean section of dimension $n$ with $r$ active outputs, so $S'$ has the same $n$ and~$r$. Regard $S'$ on the positions outside $\Pi_1\cup\dots\cup \Pi_q$ and $S_i$ on $\Pi_i$. If $S'^+$ is an enlargement of $S'$,
then $S'^+\times S_1\times\dots\times S_q$ is one of $S$ with the same excess, by \cref{lem:dist:display}(2). So we may
assume $S=S'$: the physical projection is injective, the active outputs are exactly $O_0$, and we drop the inactive
outputs and write $O=O_0$. Every parceled section $\Gamma'$ of $S$ with $O'_0=O$ has $\abs{O'_0}$
largest, so \cref{lem:app:grouped}(1) applies to it; from now on parceled sections have $O_0=O$.

\emph{Step 2: positions of a parceled section.} Fix a parceled section $\Gamma$. Let $X$ be the set of physical positions that
vanish on $\Gamma$ (the \emph{exterior}), $Q$ the set of those that read a nonzero form $\chi_x\circ \psi$ on $\Gamma$ (the
\emph{parity positions}), and call the others \emph{typed}. By \cref{lem:app:grouped}(1) a typed position $x$ reads $z(F_x)$
for a nonempty proper subset $F_x$ of one parcel, its \emph{type}. The type is unique: the swaps determine $F_x$ up to
complement in its parcel $O_i$, and $z(O_i)$ is nonzero on $\Gamma$ because $\mathcal C$ has full support. Types in one parcel are nested
or disjoint. Every position outside $X$ is nonzero on $\Gamma$, so $S\langle X\rangle=\Gamma$, and the projection $\bar S=\proj SX$ has
kernel $\Gamma$. For $u\in\bar S$ the output vectors of the lifts of $u$ form a set $\set{z:\psi(z)\in\omega(u)}$ for a coset
$\omega(u)$ of $\mathcal C$ in $\F_2^r$, and a lift is determined by $u$ and its output vector. A typed position $x$ reads
$z(F_x)+\eta_x(u)$ on the lift of $u$ with output vector $z$, and a parity position reads $\chi_x(\psi(z))+\eta_x(u)$, for
linear forms $\eta_x$ on $\bar S$. 

\begin{stepclaim}[Moving a type]\label{claim:app:move}
Let $u\in\bar S$ be elementary and let $d$ be typed with $F=F_d\subseteq O_i$ and $\eta_d(u)=1$. Then $\omega(u)=e_i+e_j+\mathcal C$
for some $j$, and $\Gamma'=S\langle(X\setminus\supp u)\cup\set d\rangle$ is a parceled section with the same $\mathcal C$ and the parcels
$O'_i=O_i\setminus F$, $O'_j=O_j\cup F$ (unchanged if $j=i$) and $O'_k=O_k$ otherwise. On $\Gamma'$ the positions of
$(X\setminus\supp u)\cup\set d$ read zero and those of $X\cap\supp u$ read $z(F)$; a typed position $x$ with
$F_x\ne O_i\setminus F$ is typed or zero for $\Gamma'$, with type exactly $F_x\triangle\eta_x(u)F$; and every parity position of
$\Gamma'$ lies in $Q$ or has type $O_i\setminus F$ for~$\Gamma$.
\end{stepclaim}

\begin{proof}
By \ref{item:app:line} the vectors of $S$ that vanish on $X\setminus\supp u$ are $\Gamma\cup(y+\Gamma)$ for a lift $y$ of $u$; write them as
$\alpha y+l$. Position $d$ reads $z(F)+\alpha$ on the vector with output vector $z$, so $\Gamma'$ consists of these vectors with
$\alpha=z(F)$. Choose $a\in F$, $b\in O_i\setminus F$ and one representative in each other parcel, and pin the other outputs
of $\Gamma'$. For each $\alpha$ and each parity vector in $\mathcal C$ (if $\alpha=0$) or in $\omega(u)$ (if $\alpha=1$) exactly one vector
survives, with output $a$ equal to $\alpha$; so this section has dimension $n+1$ and is not clean. The outputs of a
surviving vector are determined by $\alpha$ and its parity vector, so a nonzero vector with $\alpha=0$ has nonzero parity
vector in $\mathcal C$ and therefore at least four outputs. So some vector with $\alpha=1$ has exactly two
outputs, $a$ and one more, which is $b$ or the representative of some parcel $j\ne i$. Its parity vector $e_i+e_j$ (zero
if $j=i$) lies in $\omega(u)$.

Without the output pins, $\Gamma'$ projects injectively to outputs, since $\alpha=z(F)$ is determined by the outputs, and its
image is $\set{z:\psi(z)+z(F)(e_i+e_j)\in \mathcal C}$. The parity map of the new parcels is $\psi'(z)=\psi(z)+z(F)(e_i+e_j)$, so $\Gamma'$ is a
parceled section. On $\Gamma'$ an exterior position $x$ reads $\alpha u_x=z(F)u_x$, a typed position reads
$z(F_x)+\eta_x(u)z(F)=z(F_x\triangle\eta_x(u)F)$, and a parity position reads
$\chi_x(\psi'(z))+z(F)\bigl(\chi_x(e_i+e_j)+\eta_x(u)\bigr)$.

We apply \cref{lem:app:grouped}(1) to $\Gamma'$. A reading $z(\Upsilon)$ with $\Upsilon$ meeting two new parcels in nonempty proper
subsets detects swaps in two parcels and is impossible. For a typed $x$ with $F'=F_x\subseteq O_k$ and $\eta=\eta_x(u)$ we
check the cases, using that $F'$ and $F$ are nested or disjoint when $k=i$. If $k\ne i$ and $\eta=0$, then $\Upsilon=F'$ is
proper in $O'_k$. If $k\ne i$ and $\eta=1$, then $\Upsilon=F'\cup F$ is proper in $O'_j$ if $k=j$ and meets two parcels
otherwise. If $k=i$ and $F'\subseteq F$, then $\Upsilon$ is $F'$ or $F\setminus F'$, inside $F$. If $k=i$ and $F'\supsetneq F$, then
$\Upsilon=F'\setminus F$ is proper in $O'_i$ if $\eta=1$; if $\eta=0$, then $\Upsilon=F'$ is proper in $O_i$ when $j=i$ and
meets $O'_j$ and $O'_i$ properly when $j\ne i$. If $k=i$ and $F'\cap F=\emptyset$ with $F'\ne O_i\setminus F$, then $\Upsilon=F'$ is proper in $O'_i$ if $\eta=0$, and
$\Upsilon=F'\cup F$ is proper in $O_i$ if $j=i$ or meets two parcels if $j\ne i$. In every possible case $\Upsilon$ is empty or a
nonempty proper subset of one new parcel, which is then the type. A parity position $x$ reads $\chi_x\circ \psi'$, which is
nonzero on $\Gamma'$ because $\chi_x$ is nonzero on $\mathcal C$, or $\chi_x\circ \psi'+z(F)$, which detects the swap of an output in
$F$ with one in $O'_j\setminus F$ and is therefore typed. Exterior positions read zero or $z(F)$, which is typed. Only
positions of type $O_i\setminus F$ remain unaccounted for, which proves the last assertion.
\end{proof}

\begin{stepclaim}[No three detected types]\label{claim:app:three}
No elementary $u\in\bar S$ has $\eta_x(u)=1$ at three typed positions with types $F$, $O_i\setminus F$ and $F'\subseteq O_k$,
$k\ne i$.
\end{stepclaim}

\begin{proof}
Move $F$ by \cref{claim:app:move}, using the position of type $F$. The position of type $F'$ now has type $F'\cup F$, so
$k=j\ne i$. The position of type $O_i\setminus F$ reads $z(O_i\setminus F)+z(F)=z(O'_i)+z(F)$, which detects swaps in $O'_j$
only; by uniqueness of types it is $z(F)$ or $z(O'_j\setminus F)=z(O_j)$ on $\Gamma'$. The first would make $z(O'_i)$ vanish on
$\Gamma'$, which is impossible. In the second case $O_j$ and $F'\cup F$ are types in $O'_j$ that cross, since
$F'\subsetneq O_j$ is nonempty and $F\ne\emptyset$, contradicting laminarity.
\end{proof}

\begin{stepclaim}[A cheap cut]\label{claim:app:cut}
Let $\Gamma$ have the least number $\abs Q$ of parity positions among parceled sections, and let $B_0=E\setminus Q$. There is a
partition $B_0=I_1\sqcup I_2$ with $\dim\proj S{(I_1\cup O)}+\dim\proj S{(I_2\cup Q)}-\dim S\le2r$.
\end{stepclaim}

\begin{proof}
First let $J\subseteq B_0$ be any set such that projection to $Q$ is injective on $S\langle J\rangle$; we show
$\dim\proj{S\langle J\rangle}O\le2r$. Among parceled sections with the same set $Q$ of parity positions choose one with
$\abs{J\cap X}$ largest. Let $d\in J\setminus X$ be typed with $F=F_d\subseteq O_i$ such that no physical position has type
$O_i\setminus F$. Then $\eta_d$ vanishes on $\bar S_J=\set{u\in\bar S:u|_{J\cap X}=0}$. Otherwise \ref{item:app:decomp} gives an
elementary $u\in\bar S_J$ with $\eta_d(u)=1$, and \cref{claim:app:move} gives a parceled section whose parity positions lie
in $Q$, hence are exactly $Q$ by minimality, and whose exterior contains $(J\cap X)\cup\set d$. This contradicts the choice.

A laminar family of nonempty proper subsets of $O_i$ contains at most one complementary pair $\set{F,O_i\setminus F}$.
Indeed, for two distinct pairs some side $A$ of one lies strictly inside a side $A'$ of the other, by laminarity, and
then $O_i\setminus A$ and $A'$ cross. Let $Y_J$ be the set
of $z\in\proj{S\langle J\rangle}O$ with $\psi(z)=0$ and $z(F)=0$ for one type $F$ of each complementary pair of types; these
are at most $2r$ conditions. Let $z\in Y_J$ and let $l\in \Gamma$ be its lift. It vanishes on $X$, and on $Q$ since $\psi(z)=0$.
At a typed $d\in J$ it reads $z(F_d)$. If $F_d$ belongs to a complementary pair this is zero, since both sums of the pair
vanish when $\psi(z)=0$. Otherwise take $w\in S\langle J\rangle$ with output vector $z$; its projection lies in $\bar S_J$, so
$0=w_d=z(F_d)+\eta_d(\proj wX)=z(F_d)$. So $l\in S\langle J\rangle$ vanishes on $Q$, hence $l=0$ and $z=0$. Thus
$\dim\proj{S\langle J\rangle}O\le2r$.

Now let $V_1=S\langle B_0\cup O\rangle$, a space supported in $Q$. Apply \cref{lem:app:mincut} on $V_0=S/V_1$ with the forms
$B=B_0$, the list $\tau_1$ of outputs, and a list $\tau_2$ forming a basis of $\operatorname{span}(Q)\cap V_1^{\perp}$. Here
$\operatorname{span}(Q)$ is the span of the forms at $Q$ in $S^*$ and $V_1^\perp$ is the annihilator of $V_1$. The forms at
$B_0\cup O$ vanish on $V_1$, and $(B_0,\tau_1)$ spans $(S/V_1)^*$ by the definition of $V_1$. The physical projection is injective, so the forms at $B_0\cup Q$ span $S^*$. A form vanishing on $V_1$ is $\varrho+\rho$ with $\varrho$ in the span of $B_0$ and $\rho$ in
that of $Q$, and then $\rho$ vanishes on $V_1$; so $(B_0,\tau_2)$ spans $(S/V_1)^*$. For $I\subseteq B_0$, restriction to $V_1$ maps the
span of $I\cup Q$ onto $V_1^*$, as $V_1$ is supported in $Q$, with kernel the span of $(I,\tau_2)$; so
$r(I,\tau_2)=\dim\proj S{(I\cup Q)}-\dim V_1$, while $r(I,\tau_1)=\dim\proj S{(I\cup O)}$. Hence the value of a partition
$B_0=I_1\sqcup I_2$ in \cref{lem:app:mincut} is $\dim\proj S{(I_1\cup O)}+\dim\proj S{(I_2\cup Q)}-\dim S$. For a minimizing
partition, part~(1) gives $J=J_1\cup J_2\subseteq B_0$ whose kernel $F_0$ in $S/V_1$ has dimension $m$, the minimum, with $\tau_1$
and $\tau_2$ injective on $F_0$. In $S$ the kernel of $J$ is $S\langle J\rangle\supseteq V_1$ with $S\langle J\rangle/V_1=F_0$.
Projection to $Q$ is injective on $S\langle J\rangle$: a vector vanishing on $Q$ lies in $V_1$ because $\tau_2$ is injective on $F_0$,
and $V_1$ is supported in $Q$. Finally $\dim\proj{S\langle J\rangle}O=\dim F_0=m$ because $\tau_1$ is injective on $F_0$ and vanishes
on~$V_1$. By the first paragraph $m\le2r$.
\end{proof}

For a parceled section $\Gamma$ let $B_0=E\setminus Q$, and for $z\in\F_2^O$ let $\phi_z\in\F_2^{B_0\cup O}$ have outputs $z$,
zeros on $X$, and $z(F_x)$ at every typed position~$x$. The \emph{opening} of $\Gamma$ is
$S^\circ=\proj S{(B_0\cup O)}+\set{\phi_z:z\in\F_2^O}$, a relation with physical positions $B_0$. The vectors of
$\proj S{(B_0\cup O)}$ coming from $\Gamma$ are the $\phi_z$ with $\psi(z)\in \mathcal C$, a space of dimension $\abs O-r+n$; so
$\dim S^\circ\le\dim\proj S{(B_0\cup O)}+r-n$. Adding $\phi_z$ to the restriction of a lift of $u$ shows
\begin{equation}\label{eq:app:opening}
  S^\circ=\set{(u,\ y,\ (y(F_x)+\eta_x(u))_{x\text{ typed}}):u\in\bar S,\ y\in\F_2^O},
\end{equation}
with $u$ on $X$ and $y$ on the outputs. So for $Y\subseteq B_0$ the attainable outputs are the $y$ for which some
$u\in\bar S$ with $u|_{Y\cap X}=0$ has $y(F_x)=\eta_x(u)$ at every typed $x\in Y$.

\begin{stepclaim}[Openings]\label{claim:app:open}
The opening of every parceled section is pair-generating.
\end{stepclaim}

\begin{proof}
Suppose not, and choose a parceled section $\Gamma$ and pins $Y\subseteq B_0$ at which its attainable outputs $A$ are not spanned in
weight at most two, with the least number of typed positions in $Y$. Put $\bar S_0=\set{u\in\bar S:u|_{Y\cap X}=0}$.

\emph{Pinned types come in complementary pairs.} Let $d\in Y$ be typed, $F=F_d\subseteq O_i$, with $\eta_d\ne0$ on $\bar S_0$, and
suppose no position of $Y$ has type $O_i\setminus F$. Take an elementary $u\in\bar S_0$ with $\eta_d(u)=1$ by
\ref{item:app:decomp}, and move $F$ by \cref{claim:app:move}. The positions of $Y$ avoid the new parity positions, $Y\cap X$ and
$d$ lie in the new exterior, and the other typed positions of $Y$ keep the literal types $F_x\triangle\eta_x(u)F$. We
claim that the two openings have the same projection to $Y\cup O$, so that $(\Gamma',Y)$ fails as well with fewer typed pins.
Both contain $\proj S{(Y\cup O)}$. The vectors $\phi_z$ and $\phi'_z$ agree on $O$ and on $Y\cap X$, and at a typed
$x\in Y$ they read $z(F_x)$ and $z(F_x)+\eta_x(u)z(F)$, where $\phi'_z(d)=0$. So $\phi_z-\phi'_z=z(F)\varpi$ on $Y\cup O$, where
$\varpi$ is zero on $O$ and $Y\cap X$ and equals $\eta_x(u)$ at the typed $x\in Y$. Choose a lift $w$ of $u$ with output
vector $z'$ satisfying $z'(F)=0$, using a swap across $F$ if needed. Then $w+\phi_{z'}$ and $w+\phi'_{z'}$ both restrict to
$\varpi$ on $Y\cup O$; so $\varpi$ lies in both projections, and they coincide. This contradicts minimality, so every typed
$d\in Y$ with $\eta_d\ne0$ on $\bar S_0$ has a position of the opposite type in~$Y$.

\emph{Only the pairs are pinned.} In a parcel in which positions of both types $F,O_i\setminus F$ are pinned, call the two sides
\emph{blocks}; every other parcel is a block. Suppose that some other typed positions are pinned. They have $\eta_x=0$ on
$\bar S_0$ and impose $y(F_x)=0$, where each $F_x$ lies inside a block by laminarity. Remove all of them from $Y$. By
minimality the new attainable
space $A'$ is spanned in weight at most two, and $A'$ is the preimage under the block-sum map $\varrho$ of a space $\Sigma$
of block-sum vectors; so $\Sigma=\varrho(A')$ is spanned in weight at most two. In a block $K$ the imposed sets form a
laminar family. By induction on inclusion, the conditions $y(F_x)=0$ are equivalent to $y(\rho)=0$ for the
\emph{regions} $\rho$, each member minus its maximal proper submembers. The regions are disjoint, and every output in a member lies in the region of the least member containing it. If the
members cover $K$, the sum $y(K)$ is forced to zero; otherwise $K$ has a \emph{free} output in no member. Pinning the forced block sums keeps $\Sigma$
spanned in weight at most two by \cref{lem:dist:display}(2). Lifting each generator by one free output in each block where it is one, and adding pairs inside each region and
inside the set of free outputs of each block, spans $A$ in weight at most two, a contradiction. So
$Y$ has no such positions.

\emph{Signals.} Now the pinned types are the blocks of the paired parcels; for each such type $K$ let its \emph{list} be the
pinned positions of type $K$. Let $\bar S_1\le\bar S_0$ be the space on which $\eta_x$ is constant on each list, with
common value the \emph{signal} $\xi_K(u)$. Then $A$ is the set of $y$ with $(y(K))_K\in\xi(\bar S_1)$. If
$\xi(\bar S_1)$ were spanned in weight at most two, then lifts by single outputs of the blocks, pairs inside blocks and
single outputs of unpaired parcels would span $A$ in weight at most two. So by \ref{item:app:decomp} some elementary vector $v$ of
$\bar S_1$ has at least three nonzero signals. Pinning in addition the exterior positions outside $\supp v$ does not change
the number of typed pins, replaces $\bar S_1$ by its vectors supported in $\supp v$, which are $0$ and $v$, and keeps the
failure. It also replaces $\bar S_0$ by its vectors supported in $\supp v$. So we may assume $\bar S_1=\set{0,v}$ and
$\supp u\subseteq\supp v$ for all $u\in\bar S_0$. If unpinning some typed positions and adding exterior pins ever leaves
$\bar S_1$ a line $\set{0,v'}$ with at least three nonzero signals on the remaining lists, that is a failure with fewer
typed pins, because the block sums of the attainable outputs then form the space $\set{0,\xi(v')}$. We call this the
\emph{rule}.

Fix a reference position in each list. The differences $\eta_x-\eta_{x_0}$, taken over all lists and all positions $x$ of
a list other than its reference $x_0$, are jointly linearly independent on $\bar S_0$; otherwise one of them is a
combination of the others, and unpinning its position leaves $\bar S_1$ and the signals unchanged, against the rule. A
list of size one has nonzero signal on $v$, since otherwise unpinning it violates
the rule. Consider a list $\mathcal L$ of size $l>1$ and let $\bar S_{\mathcal L}\le\bar S_0$ be cut out by the differences of the
other lists. Since all differences together cut $\bar S_0$ down to the line $\bar S_1$ and are independent, $\dim\bar S_{\mathcal L}=l$
and the $l-1$ differences of $\mathcal L$ map $\bar S_{\mathcal L}$ onto $\F_2^{l-1}$. Let $D_*:\bar S_{\mathcal L}\to\F_2^{\mathcal L}$ be the
readings of the list. Then $(u,c)\mapsto D_*u+c\ones$ maps the $(l+1)$-dimensional space $\bar S_{\mathcal L}\times\F_2$ onto
$\F_2^{\mathcal L}$, and its kernel is the line spanned by $(v,\xi_{\mathcal L}(v))$.

Suppose $\xi_{\mathcal L}(v)=0$. Then $(u,c)\mapsto c$ vanishes on the kernel and induces a nonzero form on $\F_2^{\mathcal L}$, so
some unit vector at $x_1\in\mathcal L$ equals $D_*u+\ones$ for some $u\in\bar S_{\mathcal L}$. Unpin $x_1$. The vectors $u$ and
$v+u$ read one on the rest of $\mathcal L$, satisfy all remaining equalities, and span with $v$ the new space $\bar S_1$, which
is two-dimensional by independence. Since $\supp u\subseteq\supp v$, they are nonzero vectors with disjoint supports. Pinning the
exterior outside $\supp u$ leaves the line of $u$, and the rule gives $u$ at most two nonzero signals, one of which is on
$\mathcal L$; the same holds for $v+u$. But $v$ has at least three nonzero signals off $\mathcal L$, each of them nonzero on $u$
or on $v+u$, a contradiction. So every list has nonzero signal on $v$, there are at least four lists since they come
in complementary pairs, and for $l>1$ the map $D_*$ is bijective. For $x_1\in\mathcal L$ let $u_1=D_*^{-1}(e_{x_1})$ and unpin
$x_1$. As before $u_1$ and $v+u_1$ are nonzero with disjoint supports and span the new $\bar S_1$, and the vector $u_1$ has signal zero on
$\mathcal L$ and $v+u_1$ signal one. By the rule $u_1$ has at most two nonzero signals and $v+u_1$ at most one off
$\mathcal L$; since $v$ has all signals one, there are exactly four lists and $u_1$ has exactly two nonzero signals on the other
three. Summing over $x_1\in\mathcal L$ gives $\sum u_1=D_*^{-1}(\ones)=v$, whose signals on the other three lists are all
one; but a sum of vectors of weight two in $\F_2^3$ has even weight. Hence every list is a singleton, $\bar S_1=\bar S_0$, and
$v$ is elementary in $\bar S$ with $\eta=1$ on both types of one pair and on a type in another parcel, which
\cref{claim:app:three} excludes.
\end{proof}

\emph{Step 3: assembly.} Take $\Gamma$ with $\abs Q$ least, the partition $B_0=I_1\sqcup I_2$ of \cref{claim:app:cut}, and the
opening $S^\circ$ of $\Gamma$, and put
\[
  S^+=\proj{S^\circ}{(I_1\cup O)}\times\proj S{(I_2\cup Q)} .
\]
It contains $S$, since $S^\circ\supseteq\proj S{(B_0\cup O)}$. Under physical pins $Y$ the attainable outputs are those of
$S^\circ$ under the pins $Y\cap I_1$, so $S^+$ is pair-generating by \cref{claim:app:open}. Projection to $I_1\cup O$ does not
increase the codimension of $\proj S{(B_0\cup O)}$ in $S^\circ$, so
$\dim S^+\le\dim\proj S{(I_1\cup O)}+(r-n)+\dim\proj S{(I_2\cup Q)}\le\dim S+3r$ by \cref{claim:app:cut}. Undoing the
reductions of Step~1 completes the proof.
\end{proof}

\subsubsection{Repairing relations}

\begin{lemma}[Witness bound]\label{lem:app:witness}
Let $S$ be a relation and $k\ge0$ such that for every $Y\subseteq E$ the space $A_S(Y)$ is within distance $k$ of a space
spanned by vectors of weight at most two. Then $t(S)\le3k$.
\end{lemma}

\begin{proof}
Let $S\langle Y\rangle$ be a witness of dimension $n=t(S)$ with pins $Y=Y_E\sqcup Y_O$, and let $A_0$ be its output image.
Then $A_0=A_S(Y_E)\cap\set{y:y|_{Y_O}=0}$. Let $V'$ be a space spanned in weight at most two with
$\dist(A_S(Y_E),V')\le k$, and let $V''=V'\cap\set{y:y|_{Y_O}=0}$. Intersection with a common subspace does not increase
distance, so $\dist(A_0,V'')\le k$, and $V''$ is spanned in weight at most two by the pinning argument in the proof of \cref{lem:dist:display}(2). The three
coordinate bases $B_1,B_2,B_3$ of the witness are injective on $A_0$, which has dimension $n$. Put
$a=\dim V''-\dim(A_0\cap V'')\le k$. The kernel of $B_i$ on $V''$ meets $A_0\cap V''$ only in zero, so it has dimension at
most $a$. A basis of $V''$ of vectors of weight at most two splits into three classes by a list $B_i$ that each vector
misses, and each class is independent inside the kernel of its list; so $\dim V''\le3a$. Hence
$n\le\dim(A_0\cap V'')+k=\dim V''-a+k\le2a+k\le3k$.
\end{proof}

\begin{lemma}[Arrays give pinned distances]\label{lem:app:tables}
If a display $(T,P)$ has $k(T,P)\le k$, its readout satisfies the hypothesis of \cref{lem:app:witness} with~$k$.
\end{lemma}

\begin{proof}
Let $Y\subseteq E$ and choose a coordinate basis $B_Y$ of $T\langle Y\rangle$; by \ref{item:app:extend} it extends by positions of
$Y$ to a coordinate basis $B$ of $T$, with the same unit preimages $x_b$ for $b\in B_Y$. The attainable outputs are
$A=\operatorname{span}\set{Px_b:b\in B_Y}$. Let $R$ be a change of rank at most $k$ of the array of $B$ to rows of weight
at most two, and let $V'$ be the span of the rows $Px_b+R_b$, $b\in B_Y$. The coefficient vectors $c\in\F_2^{B_Y}$ with
$\sum_bc_bR_b=0$ form a subspace of codimension at most $k$, on which both spans take the same values; so $A$ and $V'$
each contain this common image with codimension at most $k$, and $\dist(A,V')\le k$.
\end{proof}

\begin{lemma}[Exchanging pins]\label{lem:app:pins}
Let $S$ be a relation whose positions are partitioned as $J\sqcup K$, and let $k\ge0$ be such that $S$ has a witness of
dimension~$k$. Among witnesses $Y=S\langle I\rangle$ of dimension $k$, with three disjoint output bases $B_1,B_2,B_3$, choose
one with $\abs{I\cap J}$ least, and put $I_J=I\cap J$, $B=B_1\cup B_2\cup B_3$ and $Y^+=S\langle I\setminus I_J\rangle$.
\begin{enumerate}
  \item The forms at $I_J$ are independent on $Y^+$, and $Y^+=Y\oplus\operatorname{span}\set{v_d:d\in I_J}$ for vectors $v_d\in Y^+$
  reading the unit vector at $d$ on~$I_J$.
  \item Call $d$ \emph{irregular} if $v_d|_{O\setminus B}\notin\proj Y{(O\setminus B)}$, and let $y_i\in Y$ agree with $v_d$ on
  $B_i$. For irregular $d$,
  \[
    v_d|_K=(y_1y_2+y_2y_3+y_3y_1)|_K .
  \]
  \item The restrictions $v_d|_K$ of the irregular $d$ lie in a space containing $\proj YK$ of dimension at most
  $k(k+1)/2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) If the form at some $d\in I_J$ depended on $Y^+$ on those at $I_J\setminus\set d$, the pins $I\setminus\set d$ would define the same
witness. So the forms are independent, $\dim Y^+=k+\abs{I_J}$, and $Y$ is their common kernel.

(2) Irregularity does not depend on the choice of $v_d$ modulo~$Y$. Suppose that at some $e\in K$ the bit of $v_d$ differs
from those of $y_i$ and $y_{i'}$, $i\ne i'$, and let $i''$ be the third index. The section $S\langle(I\setminus\set d)\rangle$ is
$Y\oplus\langle v_d\rangle$, of dimension $k+1$, and on it the kernel of the list $B_i$ is the line of $v_d+y_i$. Pin $e$
instead of $d$. Since $v_d+y_i$ and $v_d+y_{i'}$ are one at $e$, the new section $Y''=S\langle(I\setminus\set d)\cup\set e\rangle$ has
dimension $k$, and $B_i$ and $B_{i'}$ are injective on it, hence coordinate bases. The kernel of $B_{i''}$ on
$Y\oplus\langle v_d\rangle$ is the line of $v_d+y_{i''}$, which is nonzero on $O\setminus B$ by irregularity; so
$B_{i''}\cup(O\setminus B)$ is injective on $Y''$ and contains a third coordinate basis, disjoint from $B_i\cup B_{i'}$. This
witness has fewer pins in $J$, a contradiction. So at every $e\in K$ the bit of $v_d$ agrees with at least two of the
$y_i$, which is the majority formula.

(3) For $y,y'\in Y$ the product $yy'$ is bilinear, and with a basis $b_1,\dots,b_k$ of $Y$ every product lies in the span of
the $b_ab_c$, $a\le c$, which contains $b_ab_a=b_a$. Restricting to $K$ gives the space.
\end{proof}

\begin{lemma}[Long vectors]\label{lem:app:long}
Let $S$ be even with $n=t(S)\ge1$, and suppose some elementary vector has more than $F(n)$ outputs, where
$F(n)=(4n+2)(4n+n(n+1)/2+4)^{n-1}$. Then for some $a\ge1$ there is a subspace $S_1\le S$ of codimension $a$ with
$t(S_1)\le n-a$.
\end{lemma}

\begin{proof}
Put $\theta_0=2$, $\theta_1=4n+2$ and $\theta_{c+1}=(4n+n(n+1)/2+4)\theta_c$ for $1\le c<n$, so $\theta_n=F(n)$. Let
$\omega(\theta)$ be the largest dimension of a witness whose nonzero vectors all have more than $\theta$ outputs. Then
$\omega(\theta_0)=n$, because every nonzero vector of a witness has at least three outputs, $\omega$ is nonincreasing, and
$\omega(\theta_n)\ge1$, because the line of the long elementary vector is a witness by \ref{item:app:line}. So
$\omega(\theta_c)=\omega(\theta_{c+1})=a\ge1$ for some $c<n$; put $\theta=\theta_c$ and $\theta'=\theta_{c+1}$. In both cases
$c=0$ and $c\ge1$ we have $\theta'\ge3\theta$ and $\theta'\ge4n+2\ge4a+2$. Let $\Gamma$ be a witness of dimension $a$ whose nonzero
vectors have more than $\theta'$ outputs, $J=\supp \Gamma$, $K$ its complement, and $\bar S=\proj SK$; the kernel of the
projection is $S\langle K\rangle=\Gamma$.

\emph{Short lifts.} Every elementary $q\in\bar S$ has a lift with at most $\theta$ outputs. Otherwise its preimage
$\Gamma\cup(y+\Gamma)$, the section pinning $K\setminus\supp q$, has dimension $a+1$ and all nonzero vectors with more than $\theta$
outputs, as vectors of $\Gamma$ have more than $\theta'\ge\theta$. If all of them have more than $2a+2$ outputs, three disjoint output bases can be chosen one after the other,
since removing $2a+2$ outputs leaves every nonzero vector with an output. Otherwise some nonzero vector has at most $2a+2$ outputs; it is not in $\Gamma$, since $\theta'\ge2a+2$, so it is a lift $y$
with between three and $2a+2$ outputs, as $\theta\ge2$. Choose three disjoint output bases of $\Gamma$
avoiding the outputs of $y$, possible as $(2a+2)+2a\le\theta'$, and add to each a different output of $y$; since the bases
vanish on $y$, the extended lists are injective. Either way $\omega(\theta)\ge a+1$, a contradiction. A lift with at most
$\theta$ outputs is unique, and the short lifts of three elementary vectors with sum zero have sum zero: the
differences lie in $\Gamma$ and have at most $3\theta\le\theta'$ outputs.

\emph{A linear lift.} Fix a coordinate basis of $\bar S$ and define a linear map $\ell:\bar S\to S$ by the short lifts of its
unit preimages. Under an exchange \ref{item:app:exchange} the new unit preimages are old ones or sums of two old ones, all
elementary, and the sum property keeps $\ell$ equal to the short lift on them. Every coordinate basis is reached by
exchanges, and every elementary vector is a unit preimage, so $\ell(q)$ is the short lift of every elementary $q$. Let
$S_1=\ell(\bar S)$; then $S=\Gamma\oplus S_1$, $S_1$ has codimension $a$, and projection to $K$ is injective on~$S_1$.

\emph{The bound.} Suppose $S_1$ has a witness of dimension $k=n-a+1\le n$, and apply \cref{lem:app:pins} to $S_1$ with
$J,K$. Since projection to $K$ is injective on $S_1$ and the $v_d$ read units on $I_J$, the restrictions $v_d|_K$ of the
irregular $d$ are independent modulo $\proj YK$; by \cref{lem:app:pins}(3) there are at most $k(k+1)/2$ of them. For
nonirregular $d$ the vector $v_d$ agrees on $O\setminus B$ with a vector of $Y$, so the output image of $Y$ and these $v_d$ lies in
$\proj YO$ plus the vectors supported in $B$, of dimension at most $k+3k$. Hence $\dim\proj{Y^+}O\le3k+k+k(k+1)/2$. The space $Y^+$
uses pins in $K$ only, so it is $\ell$ of a section of $\bar S$ and is spanned by short lifts of elementary vectors. Choosing
among them a set whose output images form a basis, the set $A$ of active outputs of $Y^+$ satisfies
$\abs A\le\theta(4k+k(k+1)/2)$.

We claim $\abs A+2a\le\theta'$. If $c\ge1$ this follows from $\theta'-\theta(4n+n(n+1)/2)=4\theta\ge2a$. If $c=0$ then $a=n$ and
$k=1$, so $Y=\set{0,y}$ and the space of \cref{lem:app:pins}(3) is $\proj YK$; since the irregular restrictions are
independent modulo $\proj YK$, no $d$ is irregular. Then
$\proj{Y^+}{(O\setminus B)}=\proj Y{(O\setminus B)}$ has dimension at most one and is spanned by restrictions of short lifts,
of weight at most two. The vector $y$ is one on the three outputs of $B$ and has even output weight, so this restriction has
weight one. So $\abs A\le4$ and $\abs A+2a\le4+2n\le4n+2=\theta'$.

Now $S\langle I\setminus I_J\rangle=\Gamma\oplus Y^+$, since $\Gamma$ vanishes on $K$. Pinning $I_J$ as well gives a section
$X'=S\langle I\rangle$ of dimension $a+k$, because the forms at $I_J$ are already independent on $Y^+$. Write its vectors as $l+w$
with $l\in \Gamma$, $w\in Y^+$. Off $A$ they read $l$, so three disjoint coordinate bases $B'_1,B'_2,B'_3$ of $\Gamma$ can be chosen
among outputs outside $A$, since vectors of $\Gamma$ have more than $\theta'\ge\abs A+2a$ outputs. The lists $B'_i\cup B_i$ are
disjoint, as $B_i\subseteq A$, and injective on $X'$: zero on $B'_i$ forces $l=0$, then $w\in Y$, and zero on $B_i$ forces
$w=0$. So $X'$ is a witness of dimension $a+k=n+1$ in $S$, a contradiction. Hence $t(S_1)\le n-a$.
\end{proof}

\begin{lemma}[Large clean sections]\label{lem:app:clean}
Let $S$ be even with $n=t(S)\ge1$, put $m_n=4(n+1)+(n+1)(n+2)/2+3$ and $s_n=n+2^{2n+1}(4(n+1)+2^{n+1}m_n)$, and suppose some
clean section has dimension greater than $s_n$. Then there is an even relation $S_2\supseteq S$ with $\dim S_2=\dim S+1$ and
$t(S_2)\le n-1$.
\end{lemma}

\begin{proof}

\begin{stepclaim}[Predictions]\label{claim:app:predict}
In a binary matrix choose a set $I$ of rows, as large as possible, with two disjoint sets $C_1,C_2$ of columns such that
both submatrices on $I\times C_1$ and $I\times C_2$ are invertible. For every other row $\rho$ and $i\in\set{1,2}$ let
the \emph{prediction} $\pi_i$ be the combination of the rows of $I$ that agrees with $\rho$ on $C_i$. Then $\pi_1$ or
$\pi_2$ differs from $\rho$ in at most one column outside $C_1\cup C_2$.
\end{stepclaim}

\begin{proof}
Otherwise choose a column $c_1$ outside $C_1\cup C_2$ where $\rho\ne\pi_1$, and a different one $c_2$ where $\rho\ne\pi_2$. The row
$\rho-\pi_i$ vanishes on $C_i$ and is one at $c_i$, so adjoining $\rho$ to $I$ and $c_i$ to $C_i$ keeps both submatrices
invertible, against maximality.
\end{proof}

\emph{Rows with two outputs per coefficient.} Let $\Gamma$ be a clean section of dimension greater than $s_n$. Outputs
separate $\Gamma$, so it has a coordinate basis $\mathcal M$ of outputs, with unit preimages $w_b$. The span of any set of them
is a section, obtained by pinning the other outputs of $\mathcal M$. Apply \cref{claim:app:predict} to the matrix with rows
$w_b$ and columns the outputs outside $\mathcal M$. The span of the rows $I$ has the three disjoint output bases $I$, $C_1$
and $C_2$, so $\abs I\le n$. Classify the other rows by their bits on $C_1$ and $C_2$ and by an index $i$ of a prediction
with at most one error; there are at most $2^{2n+1}$ classes, so some class has more than $N_0=4(n+1)+2^{n+1}m_n$ rows.
Its rows share a prediction $\pi$. If they were zero on $C_1\cup C_2$, then $\pi=0$ and each row would have at most two
outputs, which is impossible in a clean section. So all rows of the class are one at a common output $c^*\in C_1\cup C_2$.
The sum of two rows $w_b,w_{b'}$ of the class has the outputs $b,b'$ and, outside $\mathcal M\cup C_1\cup C_2$, the sum of their
two errors; it has at least four outputs, so the errors $\epsilon_b$ are distinct unit vectors. Hence on the vectors
$\sum c_bw_b$ of the class with $\sum c_b=0$, obtained by pinning $c^*$ and the other outputs of $\mathcal M$, each coefficient $c_b$ is read at exactly the two
outputs $b$ and $\epsilon_b$, and all other outputs read zero.

\emph{Blocks.} Apply \cref{claim:app:predict} to the matrix whose rows are the physical positions and whose columns are
the rows of the class, and let $I'$, $C'_1$, $C'_2$ be the sets it gives, with $j=\abs{I'}$. Keep the $2j$ rows of
$C'_1\cup C'_2$ and pin the $j$ positions $I'$. The resulting section has dimension $j$, and the coefficients on either
$C'_i$ determine the others. Pinning $c^*$ gives dimension at least $j-1$ with four disjoint separating output lists,
the outputs $b$ and the errors $\epsilon_b$ of the rows in $C'_1$ and in $C'_2$; so $j\le n+1$. The class has more than
$N_0-2j\ge2^{n+1}m_n$ other rows, and $I'$ allows at most $2^{n+1}$ patterns, so we can choose $m_n$ of them that agree
on $I'$. By \cref{claim:app:predict}, every other
physical position agrees on these rows with a combination of the positions $I'$, which is constant on them, with at most
one exception. So on the vectors $\sum c_bw_b$ of the chosen rows with $\sum c_b=0$, every position reads zero or a single
coefficient. Let $\mathcal B_b$ be the set of positions reading $c_b$; it contains exactly two outputs. These \emph{blocks}
are disjoint, and the section $\Xi$ they give, with support $J=\bigcup_b\mathcal B_b$, consists of the sums
$\sum c_b\ones_{\mathcal B_b}$ with $\sum c_b=0$, by the indicator vectors~$\ones_{\mathcal B_b}$.

\emph{Adjoining an indicator.} Let $S_2=S+\langle\ones_{\mathcal B}\rangle$ for one block $\mathcal B$. It is even, has dimension $\dim S+1$
since $\ones_{\mathcal B}\notin\Xi=S\langle K\rangle$ with $K$ the complement of $J$, and $S_2\langle K\rangle$ is the span of all
indicators. A witness of $S_2$ meets $S$ in a section of codimension at most one with the same three injective lists,
so $k=t(S_2)\le n+1$. Apply \cref{lem:app:pins} to $S_2$ with $J$ and $K$. The space $Y^+$ uses pins in $K$ only, so it
contains every indicator, and $\ones_\gamma\in Y+\sum_{d\in\gamma\cap I_J}v_d$ by evaluation on $I_J$.

At most $3k$ blocks meet $B$. For a block $\gamma$ avoiding $B$ without an irregular pin, its pair of outputs
$\ones_\gamma|_{O\setminus B}$ lies in $\proj Y{(O\setminus B)}$; these pairs are disjoint, so there are at most $k$ such blocks.
For the blocks $\gamma$ with at least two pins in $I_J$, one of them irregular, choose an irregular pin $d_\gamma$. The vectors
$v_{d_\gamma}|_K$ are independent: a sum of them vanishing on $K$ is a combination of indicators, hence constant on each
block, while it reads one at $d_\gamma$ and zero at another pin of $\gamma$. They lie in the space of \cref{lem:app:pins}(3),
so there are at most $k(k+1)/2$ such blocks. Since $m_n-4k-k(k+1)/2\ge3$, two blocks $\gamma,\gamma'$ avoid $B$ and have exactly
one pin each, which is irregular. Unpinning these two pins gives $Y\oplus\langle\ones_\gamma,\ones_{\gamma'}\rangle$.
Its intersection with $S$ is a section of $S$ of dimension $k+1$ that maps onto $Y$ along the indicators with kernel
the line of $\ones_\gamma+\ones_{\gamma'}$, as a single indicator is not in~$S$. Extend $B_1,B_2,B_3$ by three distinct
outputs of $\gamma\cup\gamma'$; each extended list is injective, since it reads the $Y$-part on $B_i$ and detects the kernel at the
added output. This witness of dimension $k+1$ in $S$ gives $k\le n-1$.
\end{proof}

\begin{proof}[Proof of \cref{thm:dist:readout}]
Let $h_0(0)=0$ and $h_0(n)=n+3s_nF(n)$ for $n\ge1$, with $s_n$, $m_n$ and $F(n)$ as in
\cref{lem:app:long,lem:app:clean}. For $n\ge1$ every factor and summand is nondecreasing in $n$, so $h_0$ is
nondecreasing.

(1) By \cref{lem:app:tables} and \cref{lem:app:witness}, $t(S)\le3k(T,P)$.

(2) Let $S$ be even and $n=t(S)$. While $t(S)\ge1$ and \cref{lem:app:long} or \cref{lem:app:clean} applies, replace $S$ by the
relation it gives. Each step costs distance $a$ or $1$ and lowers $t$ by at least as much, so the total cost is at most
$n$, and the relations stay even. If the final relation $S'$ has $t(S')=0$, every elementary vector has at most two outputs,
since the line of an elementary vector with three or more outputs is a witness, and $S'$ is pair-generating by \ref{item:app:decomp}.
Otherwise $n'=t(S')\le n$, every elementary vector has at most $F(n')\le F(n)$ outputs, and every clean section has dimension
at most $s_{n'}\le s_n$. A clean section is spanned by unit preimages of a coordinate basis, which are elementary in $S'$, so
it has at most $s_nF(n)$ active outputs. \Cref{lem:app:enlarge} gives a pair-generating $S^+\supseteq S'$ with
$\dim S^+-\dim S'\le3s_nF(n)$. To restore evenness, fix an output $o^*$ and apply the linear map that adds the total output
parity of a vector to its bit at $o^*$. It fixes even vectors, sends pairs to pairs and single outputs to pairs or zero, and
commutes with physical pins. So the image of $S^+$ is even, pair-generating, contains $S'$ and has dimension at most
$\dim S^+$. The
triangle inequality gives distance at most $n+3s_nF(n)=h_0(n)$ from~$S$.

For the second assertion append to $S$ an output $o_+$ that reads the output parity, $w\mapsto w^+=(w,\abs{w}_O\bmod2)$, and let $\hat S=\set{w^+:w\in S}$. The
relation $\hat S$ is even. For each $Y\subseteq E$ its attainable outputs are the image of $A_S(Y)$ under the injective map
$y\mapsto(y,\abs y\bmod2)$, which sends vectors of weight one or two to vectors of weight two; so the hypothesis holds for
$\hat S$ with the same $k$, and $t(\hat S)\le3k$ by \cref{lem:app:witness}. The first assertion gives an even
pair-generating relation within $h_0(3k)$ of $\hat S$. Dropping $o_+$ is a common linear map, which does not increase
distance, and it maps $\hat S$ to~$S$. It keeps pair generation, since it maps vectors of weight at most two to vectors
of weight at most two.

(3) Let $S=\operatorname{graph}(T,P)$ and $h=h_0(3k)$. By \cref{lem:app:tables}, $S$ satisfies the hypothesis of the second
assertion of part~(2), so there is a pair-generating $S^\sharp$ with $\dist(S,S^\sharp)\le h$. If $P$ is even on $T$,
then $S$ is even with $t(S)\le3k$ by \cref{lem:app:witness}, and the first assertion gives such an $S^\sharp$ that is
also even, since $h_0$ is nondecreasing. The vertical space $\set{(0,y)\in S^\sharp}$ meets $S$ only in zero, so its dimension
$\zeta$ is at most $h$. Choose a coordinate basis $O_v$ of it among the outputs and put $S_*=S^\sharp\langle O_v\rangle$. It is
pair-generating by \cref{lem:dist:display}(2), it has no nonzero vertical vector, and it has the same physical projection
$T_*$ as $S^\sharp$, since vertical vectors clear $O_v$. So $S_*=\operatorname{graph}(T_*,P_*)$ for a linear map $P_*$ on $T_*$, even if $S^\sharp$ is
even, and $\dist(S,S_*)\le h+\zeta\le2h$. Projecting $S$ and $S^\sharp$ to the physical elements gives $\dist(T,T_*)\le h$, and
intersecting both with zero outputs first gives $\dist(T\cap\ker P,T_*\cap\ker P_*)\le h$, since the pins $O_v$ are
automatic on zero outputs. By \cref{lem:dist:display}(1), $(T_*,P_*)$ satisfies the pair bound. For the rank, both maps are extended to
$\F_2^E$: let $P$ be extended in any way, and extend $P_*$ by $P$ on a complement $V_*$ of $T_*$. Then $P-P_*$ vanishes on $V_*$ and on the physical projection of $S\cap S_*$, and these
spaces meet trivially. The forms at $O_v$ are independent on $S^\sharp$, so $\dim S_*=\dim S^\sharp-\zeta$, and
$S\cap S_*$ is obtained from $S\cap S^\sharp$ by the same $\zeta$ pins. Hence
\[
  \rank(P-P_*)\le\dim T_*-\dim(S\cap S_*)=\dim S_*-\dim(S\cap S_*)\le\dim S^\sharp-\dim(S\cap S^\sharp)\le h .
\]
All bounds are at most $2h_0(3k)=h_1(k)$.
\end{proof}

\subsection{Lemmas for the reduction theorem}\label{sec:app:reduction}

This subsection proves the four lemmas on blocks that the proof of \cref{thm:dist:reduction} uses, and states the
triangle-cell decomposition, which is proved in \cref{app:cliques:cells}. All spaces are binary.

\paragraph{Columns and connectivity.}
Let $V$ be a binary space on $E$. The \emph{column} of an element $e$ is the coordinate functional $x_e\in V^*$, $u\mapsto
u_e$, and for $X\subseteq E$ we write $\langle X\rangle$ for the span of the columns of $X$ and $r(X)=\dim\langle
X\rangle=\dim\proj{V}X$. The kernel of $V\to\proj{V}{\bar X}$ is $\sect{V}X$, so $\dim\sect{V}X=\dim V-r(\bar X)$, and
$\langle X\rangle+\langle\bar X\rangle=V^*$. Hence
\begin{equation}\label{eq:app:boundary}
  \conn_V(X)=r(X)+r(\bar X)-\dim V=\dim \operatorname{bd}(X),\qquad \operatorname{bd}(X)=\langle X\rangle\cap\langle\bar X\rangle .
\end{equation}
We call $\operatorname{bd}(X)$ the \emph{boundary space} of $X$. A functional lies in $\langle\bar X\rangle$ exactly when it vanishes on
$\sect{V}X$, so $\operatorname{bd}(X)$ is the set of functionals that depend only on $u|_X$ and vanish on $\sect{V}X$; it is the dual of
$\proj{V}X/\sect{V}X$. The rank function is submodular, so $\conn_V$ is submodular and, as $\conn_V(\emptyset)=0$, subadditive. A space is \emph{simple} if its
columns are nonzero and pairwise distinct. In a simple space a set of at least one, two or four elements has rank at
least one, two or three, because a binary space of dimension at most two has at most three nonzero vectors.

Deleting an element is projection onto the other elements, and contracting it is the section on the other elements. Under
contraction of a set $C$ the columns of the remaining elements become their images in $V^*/\langle C\rangle$, since the
section is the annihilator of the columns of~$C$.

\paragraph{Blocks and clearing.}
For a \emph{block} $D\subseteq E$ write $P_D=\proj{V}D$ and $S_D=\sect{V}D$. A set $J_D\subseteq D$ of \emph{private basis
coordinates} is a coordinate basis of $S_D$: restriction to $J_D$ maps $S_D$ bijectively onto $\F_2^{J_D}$. The
\emph{private rows} of $D$ are the vectors $\rho_j\in S_D$, $j\in J_D$, with $\rho_j|_{J_D}$ the unit vector at $j$,
extended by zeros to $E$; they lie in $V$ and span a space $\Pi_D$. Fix a family of disjoint blocks with private bases
and put $J=\bigcup_DJ_D$. Pinning and dropping $J$ gives the \emph{center} $C$. A \emph{boundary direction} of $D$ is a
nonzero linear form on $P_D/S_D$; it defines the functional $u\mapsto\phi(u|_D+S_D)$ on $V$, a nonzero element of
$\operatorname{bd}(D)$, and every nonzero element of $\operatorname{bd}(D)$ arises in this way. A \emph{representative} of a direction is an element of
$C$ whose coordinate on $C$ equals this form, vectors of $C$ being extended by zeros on~$J$. A block of order one or two is
\emph{good} if adjoining all its boundary directions to $P_D$ as elements gives a regular space, and \emph{bad} otherwise.
We use three properties of clearing.
\begin{enumerate}[label=(C\arabic*)]
  \item Put $V_0=\set{u\in V:u|_J=0}$. Then $V=\bigoplus_D\Pi_D\oplus V_0$, and restriction maps $V_0$ isomorphically
  onto $C$, so $\dim C=\dim V-\sum_D\dim S_D$. Indeed $u-\sum_{j\in J}u_j\rho_j\in V_0$ for every $u\in V$, because
  private rows of different blocks vanish on each other's blocks; a vector of $V_0$ vanishing off $J$ is zero.
  \item For each block $D$ the map $V_0\to P_D/S_D$, $u\mapsto u|_D+S_D$, is surjective, by the clearing in (C1), since
  $\Pi_D\subseteq S_D$ and the other private rows vanish on~$D$. For $u\in V_0$ the restriction $u|_D$ is the unique
  element of its class that vanishes on $J_D$. So each element $e\in D\setminus J_D$ reads on $C$ a linear form of the class,
  either zero or a boundary direction, called its \emph{residual}, and the residuals of $D$ span the forms on $P_D/S_D$.
  \item Write $c_e\in C^*$ for the column of an element $e$ of $C$, and $r_C$, $\conn_C$ for rank and connectivity in $C$.
  If the blocks partition $E$ and $Z$ is a union of blocks with complement $Z'$, then
  \[
    r(Z)=\sum_{D\subseteq Z}\dim S_D+r_C(Z\setminus J),\qquad \conn_V(Z)=\conn_C(Z\setminus J).
  \]
  For the first identity, the columns $x_j$, $j\in J_D$, are the coordinates of $\Pi_D$ and vanish on $V_0$ and on the
  other $\Pi_{D'}$, so $\langle Z\rangle$ is the direct sum of the duals of the $\Pi_D$ with $D\subseteq Z$ and of the span
  of the restrictions $c_e$. The second follows from the first and (C1).
\end{enumerate}

\subsubsection{Partitions into small blocks}

A small-side designation and the notions of three-connected and internally four-connected spaces are as in
\cref{sec:dist:graphic,sec:dist:reduction}; here the designation is only needed for cuts of order at most~$\nu$.

\begin{lemma}[Blocks]\label{lem:app:blocks}
Let $\nu\in\set{1,2}$, fix a small-side designation for cuts of order at most $\nu$ in which singletons are small and no three small sets cover $E$, and if $\nu=2$ assume $V$ three-connected. Then there is a partition
of $E$ into small blocks of order at most $\nu$ with private bases such that the simplification of the center, if it has
more than three elements, is three-connected for $\nu=1$ and internally four-connected for $\nu=2$. For $\nu=2$ every nonsingleton block has order two and all three directions of every nonsingleton block have representatives, inside the block itself when the block is bad.
\end{lemma}

The simplification keeps one element for each nonzero column of $C$ and deletes the others; the representatives lie in
$C$ before simplification.

\begin{proof}
We choose a partition that maximizes the total private rank $\sum_D\dim S_D$ under side conditions, and show that a
cut of the simplified center violating the connectivity would lift to a small shore whose merging increases the
private rank.

\emph{Lifting cuts.} Fix a partition into blocks with private bases, its center $C$ and the simplification $K$ of $C$,
with element set $E_K$. Let $(X_K,Y_K)$ be a cut of $K$. An \emph{assignment} puts every block on one side so that all
residuals of the block lie in the span of the columns of that side of $K$. It exists for a block of order at most one,
which has at most one direction: put it on the side of the element of $K$ with that column (some element of the block has
it by (C2)), or anywhere if the order is zero. It exists for a block of order two whose three directions are columns of
$K$: put it on the side containing at least two of these three elements, whose columns span the plane of residuals. Let $Z$
and $Z'$ be the unions of the blocks assigned to the two sides. Since the residuals of $Z$ lie in the span of $X_K$ and
those of $Z'$ in the span of $Y_K$, and all columns of $C$ span $C^*$, (C3) gives
\begin{equation}\label{eq:app:lift}
  \conn_V(Z)=r_C(Z\setminus J)+r_C(Z'\setminus J)-\dim C\le r_K(X_K)+r_K(Y_K)-r_K(E_K)=\conn_K(X_K),
\end{equation}
with equality only if the residuals of $Z$ span the same space as the columns of $X_K$, and those of $Z'$ the same
space as $Y_K$. Moreover, by (C1) and (C3),
\begin{equation}\label{eq:app:gain}
  \dim\sect{V}Z=\dim V-r(Z')\ge\sum_{D\subseteq Z}\dim S_D+r_K(E_K)-r_K(Y_K),
\end{equation}
and symmetrically for $Z'$. If $(X_K,Y_K)$ has order $t$ and sides of size at least one, two or four for $t=0,1,2$,
then both sides have rank larger than $t$ because $K$ is simple, so $r_K(Y_K)<r_K(E_K)$ and $r_K(X_K)<r_K(E_K)$. Hence
each of $Z,Z'$ has strictly more private rank than the sum over the blocks it contains.

\emph{Order one.} Let $\nu=1$. Among partitions of $E$ into small blocks of order at most one, with any private bases,
choose one of largest total private rank; the partition into singletons is one. Suppose the simplification $K$ has at
least four elements and is not three-connected, and take a cut $(X_K,Y_K)$ of order $t\le1$ with sides of size at least
one if $t=0$ and at least two if $t=1$. Every block has order at most one, so an assignment exists, and
\eqref{eq:app:lift} and \eqref{eq:app:gain} give a cut $(Z,Z')$ of $V$ of order at most one in which both sides gain
private rank, so both are nonempty. One side is small, say $Z$. Replacing the blocks inside $Z$ by the single block $Z$,
with any coordinate basis of $\sect{V}Z$, gives an admissible partition of larger total private rank, a contradiction.

\emph{Order two.} Let $\nu=2$, so $V$ is three-connected. A shore $X$ with $\abs X\le2$ has $\conn_V(X)\ge\abs X\ge
r(X)$, so $\sect{V}X=0$. In particular $V$ has no vector with at most two nonzero entries, and no column of $V^\perp$ is
zero or repeated. A \emph{wing} is a small shore of order two with at least three elements and positive private rank.
For a wing $Z$ with a private basis $J_Z$ we use the residuals of (C2); they are local to $Z$, being the forms $u\mapsto
u_e$ for $u\in P_Z$ with $u|_{J_Z}=0$, and they span the plane $(P_Z/S_Z)^*$. A private basis \emph{exposes} a direction
if some element of $Z\setminus J_Z$ has it as residual.

\begin{stepclaim}\label{claim:app:wing}
A wing with at least four elements has a private basis exposing all three directions.
\end{stepclaim}

\begin{proof}
Suppose not, and take a private basis $J_Z$ with the largest number of nonzero residuals. The residuals span the
plane, so exactly two directions $\alpha\ne\alpha'$ occur; let $I$ and $K'$ be the elements with residual $\alpha$ and
$\alpha'$ and $O$ the other elements of $Z\setminus J_Z$. Pivoting an element $e\notin J_Z$ into the slot $i\in J_Z$ with
$\rho_i(e)=1$ gives the private basis $J_Z-i+e$ and changes the representatives zero on the basis by adding multiples of
$\rho_i$. Hence the departing element $i$ gets the residual of $e$, and every other element $f\notin J_Z$ with $\rho_i(f)=1$
gets its residual plus that of $e$; the rest is unchanged. 

\emph{There are at least three nonzero residuals.} The number of elements in $Z\setminus J_Z$ is
$\abs Z-\dim S_Z=\dim\proj{V^\perp}Z$, and $\proj{V^\perp}Z$ is simple, so it has dimension at least three because
$\abs Z\ge4$. If only two residuals were nonzero, then $\abs I=\abs{K'}=1$ and $O\ne\emptyset$. Suppose a private row $\rho_i$
meets $O$ and the element $z$ of $I$, and pivot $z$ into slot $i$. Then $z$ is lost, while $i$ and the elements of $O$ in $\rho_i$ gain $\alpha$, and the element
of $K'$ keeps a nonzero residual ($\alpha'$, or $\alpha+\alpha'$ if it lies in $\rho_i$). So the count grows, against the
choice of $J_Z$. The same holds for $K'$. So the rows meeting $O$
avoid $I\cup K'$. Let $O'$ consist of $O$ and the slots of these rows. These rows are supported in $O'$, the other rows
vanish on $O'$, and vectors of $V$ vanishing on $J_Z$ vanish on $O\cup J_Z$. Hence $V=\sect{V}{O'}\oplus\sect{V}{E\setminus
O'}$, and $\conn_V(O')=0$ with both sides nonempty, against three-connectivity.

\emph{A row meeting both $I$ and $K'$ contains $I\cup K'$.} Pivot an element $z\in I\cap\rho_i$ into slot $i$. Then $i$ gets
$\alpha$, the elements of $K'$ in $\rho_i$ get $\alpha+\alpha'$, and an element of $K'$ outside $\rho_i$ would keep $\alpha'$; so
all of $K'$ lies in $\rho_i$. Exchanging the roles of $I$ and $K'$ gives $I\subseteq\rho_i$.

Call a row \emph{partial} if it meets $I$ but does not contain $I$. Let $\Gamma$ be the bipartite incidence graph between
the private rows and the elements of $O$.

\emph{No component of $\Gamma$ contains a partial row and a row meeting $K'$.} Otherwise take a shortest path
$\rho_{i_0},o_1,\rho_{i_1},\dots,o_m,\rho_{i_m}$ in $\Gamma$ from a partial row to a row meeting $K'$. By the previous
step the partial row misses $K'$, so $m\ge1$. The inner rows miss $K'$ and are not partial, so on $I$ they are zero or
the indicator of $I$. Pivot $o_1$ into slot $i_0$, then $o_2$ into slot $i_1$, and so on. Elements of $O$ have zero
residual, so no residual changes, and the basis stays optimal. Since the path is shortest, $o_l$ lies only in the rows
$i_{l-1},i_l$ of the path, so the $l$-th pivot adds the current row $i_{l-1}$ to row $i_l$ and does not touch the later
path rows or their incidences. At the end row $i_m$ equals $\rho_{i_0}+\dots+\rho_{i_m}$ on $I\cup K'$. It meets $K'$, as
only $\rho_{i_m}$ does, and it is partial, because $\rho_{i_0}$ is partial and the others add zero or the indicator of $I$.
This contradicts the previous step for the new basis.

\emph{Conclusion.} Let $X$ be the union of $I$ with the elements of $O$ and the slots of all components of $\Gamma$ that
contain a partial row. The rows in these components miss $K'$, and their elements in $O$ lie in $X$, so they are
supported in $X$. Every other row is zero or the indicator of $I$ on $X$, and a vector of $V$ vanishing on $J_Z$ reads
$\alpha$ on all of $I$ and zero on the rest of $X$. Hence $\proj{V}X$ is spanned by the rows supported in $X$ and the
indicator of $I$, while $\sect{V}X$ contains these rows; so $\conn_V(X)\le1$. Since $\conn_V(Z)=2$, the complement of $Z$
has at least two elements, so $E\setminus X$ has at least two elements and three-connectivity forces $\abs X\le1$. So
$\abs I\le1$, and by symmetry $\abs{K'}\le1$, against the first step.
\end{proof}

A wing $Z$ with three elements has $r(Z)=\conn_V(Z)+\dim S_Z=3$, so its columns are independent and $S_Z$ is spanned by a
vector; this vector is $111$, because $V$ has no vector with at most two nonzero entries. The three directions are the pairwise
sums of the coordinates, so the augmented projection is $\set{(x,x_1+x_2,x_1+x_3,x_2+x_3):x\in\F_2^3}$, the cut space
of $K_4$ (potentials $0,x_1,x_2,x_3$). It is regular, since the vertex-arc incidence matrix of a directed graph is TU \cite[Section~19.3, Example~2]{Schrijver}. So three-element wings
are good. With one coordinate as private basis, the other two elements expose two of the three directions.

Call a family of disjoint wings with private bases \emph{admissible} if every wing with at least four elements exposes
all three directions, and for every wing with three elements the direction it does not expose has a representative in
the center (all other elements being singleton blocks, with private rank zero). The empty family is admissible. Choose an
admissible family with the largest total private rank, let $C$ be its center and $K$ the simplification. Bad blocks have
at least four elements, so the last two assertions of the lemma hold. Suppose $\abs{E_K}\ge4$ and $K$ has a cut
$(X_K,Y_K)$ of order $t\le2$ with sides of size at least one, two or four for $t=0,1,2$. Every block has an assignment, so
\eqref{eq:app:lift} and \eqref{eq:app:gain} give a cut $(Z,Z')$ of $V$ of order at most $t$ in which both sides have
positive private rank. By the first paragraph of this case both have at least three elements, so three-connectivity gives
$\conn_V(Z)=t=2$, the equality case of \eqref{eq:app:lift} holds, and $\abs{X_K},\abs{Y_K}\ge4$. One side is small, say
$Z$; it is a wing. We replace the blocks inside $Z$ by the wing $Z$ and show that a private basis of $Z$ keeps the
family admissible. Its total private rank is larger, which is the desired contradiction.

Write $B_Z=\operatorname{bd}(Z)$, of dimension two. Let $D'\subseteq Z'$ be a three-element wing whose missing direction $\phi\in \operatorname{bd}(D')$ is
represented by an element $s$, so that $x_s-\phi\in\langle J\rangle$; write $x_s-\phi=a+b$ with $a\in\langle J\cap Z\rangle$ and
$b\in\langle J\cap Z'\rangle$. Then $x_s-a=\phi+b$. If $s\in Z'$, both sides lie in $\langle Z'\rangle$; if $s\in Z$, the left
side lies in $\langle Z\rangle$ and the right side in $\langle Z'\rangle$, so both lie in $B_Z$. A functional in $\langle
J\cap Z\rangle\cap\langle Z'\rangle$ vanishes on $S_Z$, which contains the private rows of the blocks in $Z$; evaluating
on them shows that it is zero. So if $s\in Z'$ we get $a=0$ and $x_s-\phi=b$, and $s$ still represents $\phi$ after the
change, because the pins in $Z'$ are kept. If $s\in Z$, then $\psi=\phi+b$ is an element of $B_Z$, nonzero because $\phi$
does not vanish on $V_0$ by (C2), and $\phi\equiv \psi$ modulo the pins of $Z'$.

If $\abs Z\ge4$, choose a private basis $J_Z$ exposing all three directions by \cref{claim:app:wing}. For every element
$z\in Z\setminus J_Z$, the column $x_z$ is congruent modulo $\langle J_Z\rangle$ to its residual in $B_Z$. So for $s\in Z$ the
element of $Z$ exposing $\psi$ represents $\phi$ in the new center. Wings in $Z'$ with at least four elements keep their
exposed directions, which are local. So the new family is admissible.

If $\abs Z=3$, the gain in private rank forces all blocks in $Z$ to be singletons with no pins, so $a=0$ above and a
supplier $s\in Z$ would have $x_s=\phi+b\in\langle Z'\rangle$. But $\langle Z'\rangle$ consists of the functionals vanishing
on the vector $111$ of $S_Z$, and $x_s$ does not. So no supplier lies in $Z$, and the opposite wings keep their
representatives. It remains to supply the missing direction of $Z=\set{z_1,z_2,z_3}$. The columns $c_{z_i}$ are
independent and span the same space as $X_K$, and each $c_{z_i}$ is the column of an element of $X_K$, because $\set{z_i}$
was assigned to that side. Since $\abs{X_K}\ge4$, some element $y\in X_K$ has a column outside $\set{c_{z_1},c_{z_2},c_{z_3}}$,
and $y$ belongs to a block in $Z'$, as the blocks in $Z$ are the $\set{z_i}$. So $c_y$ is a residual of $Z'$ and lies
in the span of $Z$. These two spans meet in a plane, as $\conn_C(Z)=\conn_V(Z)=2$. This plane contains the image of
$B_Z$, which is a plane too: an element of $B_Z$ vanishes on the private rows of both sides, so by (C1) it is zero if it
vanishes on $V_0$. Since $B_Z$ consists of the sums $x_{z_i}+x_{z_j}$ and zero, $c_y$ is one of the $c_{z_i}+c_{z_j}$. Say $c_y=c_{z_1}+c_{z_2}$.
Take $J_Z=\set{z_3}$. The missing direction is then $x_{z_1}+x_{z_2}$, and $x_y-x_{z_1}-x_{z_2}\in\langle J\cap Z'\rangle$,
so $y$ represents it. The family is admissible, which completes the proof.
\end{proof}

\subsubsection{Detaching blocks of order one}

\begin{lemma}[Detaching order-one blocks]\label{lem:app:detach}
Fix $k\ge0$ and let $\layers(V)\le k$. Let $\mathcal D$ be a family of disjoint blocks with $\conn_V(D)=1$ and
$P_D$ nonregular after adjoining the boundary form. With $X=E\setminus\bigcup\mathcal D$ there is a
partition $\mathcal D=\mathcal D_1\sqcup \mathcal D_2$ such that
\[
  \dist\Bigl(V,\ P_X\oplus\bigoplus_{D\in \mathcal D_1}S_D\oplus\bigoplus_{D\in \mathcal D_2}P_D\Bigr)
\]
is bounded in terms of~$k$.
\end{lemma}

Here $P_X=\proj{V}X$, and the comparison space is the direct sum on the disjoint element sets $X$ and $D\in\mathcal D$. The
proof gives the bound $2(2^{2k+6}-1)$.

\begin{proof}
For $D\in\mathcal D$ let $\phi_D$ be the nonzero linear form on $P_D$ with kernel $S_D$. We select a largest subfamily
$D_1,\dots,D_q$ whose union $Y$ has order $q$, bound $q$ by the layer number, and then show that the remaining blocks are
controlled by the $q$ selected boundary bits.

\emph{The selected family.} Always $P_Y\subseteq\bigoplus_iP_{D_i}$ and $S_Y\supseteq\bigoplus_iS_{D_i}$, so
$\conn_V(Y)\le\sum_i\conn_V(D_i)=q$, with equality exactly when $P_Y=\bigoplus_iP_{D_i}$ and $S_Y=\bigoplus_iS_{D_i}$.

\emph{The bound on $q$.} Clear the selected blocks as in (C1) and let $V_0$ be the vectors of $V$ vanishing on their
private bases. By (C2) and $P_Y=\bigoplus_iP_{D_i}$, the map $V_0\to\F_2^q$, $u\mapsto(\phi_{D_i}(u|_{D_i}))_i$, is
surjective. A vector of $V_0$ vanishing on $E\setminus Y$ lies in $S_Y=\bigoplus_iS_{D_i}$ and vanishes on the private
bases, so it is zero; hence the columns of $E\setminus Y$ span $V_0^*$. Choose $B\subseteq E\setminus Y$ whose columns form
a basis of $V_0^*$ modulo the span of the $q$ forms $\phi_{D_i}$, and let $V_1\subseteq V_0$ be the vectors vanishing on
$B$. Then the forms map $V_1$ isomorphically onto $\F_2^q$, and every element $e\in E\setminus(Y\cup B)$ reads on $V_1$ a vector
$v_e\in\F_2^q$; these vectors span $\F_2^q$, so at least $q$ of them are distinct. The section of $V$ by $B$ is
$\bigoplus_i\Pi_{D_i}\oplus V_1$, because the private rows vanish outside~$Y$.

Suppose $q\ge2^{2k+6}$. Start with a set $\mathcal A_0$ of $q$ distinct vectors $v_e$. As long as
$\abs{\mathcal A_{s-1}}\ge2$, choose an index $i_s$ on which the vectors of $\mathcal A_{s-1}$ do not all agree, let
$\mathcal A_s$ be a larger class by the bit $c_s$ at $i_s$, and designate an element $e_s$ whose vector lies in the other
class. Earlier indices are constant on $\mathcal A_{s-1}$, so the indices $i_s$ are distinct, and at least $2k+6$ steps
are possible. For $s'<s$ the vector $v_{e_s}$ lies in $\mathcal A_{s'}$, so it has bit $c_{s'}$ at $i_{s'}$, while it has
bit $1-c_s$ at $i_s$. Keep $m=k+3$ steps with a common bit $c$ and renumber them $1,\dots,m$. In the section by $B$, pin
all elements of the other selected blocks, which kills their private rows and bits, and delete all elements outside the
kept blocks $D_{i_1},\dots,D_{i_m}$ and the elements $e_1,\dots,e_m$. The resulting minor $\breve V$ is parametrized by the private
coordinates and a free vector $b\in\F_2^m$: the block $D_{i_j}$ reads an arbitrary element of $P_{D_{i_j}}$ with
$\phi$-value $b_j$, and $e_l$ reads $\sum_jT_{jl}b_j$, where $T_{jl}=c$ for $j<l$ and $T_{ll}=1-c$. If $c=1$, let $\breve V'$ be the
space with the same parametrization in which $e_l$ reads $\sum_j(T_{jl}+1)b_j$; it agrees with $\breve V$ on the hyperplane
$\sum_jb_j=0$, so $\dist(\breve V,\breve V')\le1$. If $c=0$ put $\breve V'=\breve V$. In $\breve V'$ the element $e_l$ reads $b_l+\sum_{j>l}T'_{jl}b_j$ for
some bits $T'_{jl}$.

Order the parts of $\breve V'$ as $D_{i_m}\cup\set{e_m},\dots,D_{i_1}\cup\set{e_1}$. When the part with index $l$ is reached, the
pinned blocks with indices $j>l$ force $b_j=0$, after which the pinned elements $e_j$ impose nothing more, while $b_l$ and
the private coordinates of $D_{i_l}$ are free. So the layer is $\set{(x,\phi_{D_{i_l}}(x)):x\in P_{D_{i_l}}}$, which is
nonregular by hypothesis. Thus $\layers(\breve V')\ge k+3$, and \cref{lem:arith:lipschitz} gives $\layers(\breve V)\ge k+1$. But $\breve V$ is
a minor of $V$, so $\layers(\breve V)\le k$. Hence $q\le2^{2k+6}-1$.

\emph{The partition.} By maximality, every unselected $D$ has $\conn_V(Y\cup D)\le q$, so it violates
$P_{Y\cup D}=P_Y\oplus P_D$ or $S_{Y\cup D}=S_Y\oplus S_D$. Put the first kind in $\mathcal D_1$; put the others and the selected
blocks in~$\mathcal D_2$.

Let $D\in \mathcal D_1$, and let $K_D\subseteq P_D$ be the set of $x$ with $(0,x)\in P_{Y\cup D}$. Then $S_D\subseteq K_D$ and $\dim
P_{Y\cup D}=\dim P_Y+\dim K_D<\dim P_Y+\dim P_D$, so $K_D=S_D$, as $S_D$ has codimension one. Hence there is a linear form
$\psi_D$ on $P_Y$ with $\phi_D(u|_D)=\psi_D(u|_Y)$ for all $u\in V$. A vector of $S_{D_i}$, extended by zeros, is a vector of
$V$ vanishing on $D$, so $\psi_D$ vanishes on every $S_{D_i}$. As $P_Y=\bigoplus_iP_{D_i}$, the form $\psi_D$ is a
combination of the $q$ forms $\phi_{D_i}$.

For $\mathcal D_2$ we argue in $V^\perp$. Orthogonality gives $\proj{(V^\perp)}A=(\sect{V}A)^\perp$ and $\sect{(V^\perp)}A=(\proj
VA)^\perp$ inside $\F_2^A$. So the selected blocks have the same properties in $V^\perp$, every $D$ has
$\conn_{V^\perp}(D)=1$, and for $D\in \mathcal D_2$ unselected, $\dim S_{Y\cup D}>\dim S_Y+\dim S_D$ turns into
$\dim\proj{(V^\perp)}{(Y\cup D)}<\dim\proj{(V^\perp)}Y+\dim\proj{(V^\perp)}D$. The argument for $\mathcal D_1$, applied in $V^\perp$,
shows that the boundary form $\phi^\perp_D$ of $D$ in $V^\perp$ is a combination of the $q$ selected forms
$\phi^\perp_{D_i}$. The map $\proj{(V^\perp)}{\bigcup \mathcal D_2}\to\F_2^{\mathcal D_2}$ collecting all forms $\phi^\perp_D$, $D\in \mathcal D_2$, therefore has
rank at most $q$. Its kernel is $\bigoplus_{D\in \mathcal D_2}\sect{(V^\perp)}D$, since the sections extend by zeros. With the
orthogonality relations this reads
\begin{equation}\label{eq:app:detachL}
  \sum_{D\in \mathcal D_2}\dim P_D\le\dim S_{\bigcup \mathcal D_2}+q .
\end{equation}

Let $V'=P_X\oplus\bigoplus_{D\in \mathcal D_1}S_D\oplus\bigoplus_{D\in \mathcal D_2}P_D$. A vector $u\in V$ with $\phi_D(u|_D)=0$ for all $D\in \mathcal D_1$
lies in $V'$. These conditions factor through the $q$ forms $\phi_{D_i}$, so $\dim(V\cap V')\ge\dim V-q$. Next,
$\dim V=\dim P_X+\dim S_{E\setminus X}$ and $S_{E\setminus X}\supseteq\bigoplus_{D\in \mathcal D_1}S_D\oplus S_{\bigcup \mathcal D_2}$, so
\eqref{eq:app:detachL} gives $\dim V'\le\dim V+q$. Hence $\dist(V,V')\le2q\le2(2^{2k+6}-1)$.
\end{proof}

\subsubsection{Six-element parcels}

A \emph{triangle} of a binary space is a set of three elements whose columns are nonzero, distinct and sum to zero. For
a graph $H$ (loops and parallel edges allowed) the \emph{graphic} space on $E(H)$ is the cut space $\set{(p_x+p_y)_{xy\in
E(H)}:p\in\F_2^{V(H)}}$, and the \emph{cographic} space is its orthogonal complement, the space of even edge sets.
Deleting an edge of $H$ deletes the element from the graphic space and contracting it contracts the element; for the
cographic space the roles are exchanged.

\begin{lemma}[Six-element parcels]\label{lem:app:sixlabel}
For every $n_p\ge1$ there is $n_0$ such that the following holds. Let $V$ be the graphic space of a graph $H$, or the
cographic space of a simple graph $H$. Select $n\ge n_0$ pairwise disjoint triangles of $V$, the \emph{selected sets}, which in the cographic case
are the stars of vertices of degree three, and assume every cut keeping the selected sets whole has order at least twice the
smaller number of selected sets on a side. Then some $n_p$ selected triples, the \emph{targets}, are kept by a minor obtained by
deleting and contracting elements outside the targets, and this minor is a direct sum of $n_p$ parcels of six elements. In each parcel the triple reads $a,b,a+b$ on independent bits,
and the other three elements read $a,b,a+b$ or $\zeta,\zeta+a,\zeta+b$ for a fresh bit~$\zeta$.
\end{lemma}

\begin{proof}
We turn every selected set into the star of a vertex, find many selected sets whose stars are joined to a common path by disjoint
arms, and then use the order in which the arms meet the path to build $n_p$ parcels. Throughout, edge sets are unions of
whole selected stars and unselected edges unless said otherwise.

\emph{Stars and boundaries.} In the graphic case a triangle of $V$ is a $3$-cycle of $H$: its edges are not loops, not
parallel, and form an even subgraph with three edges. Replace each selected $3$-cycle on $x,y,z$ by a new vertex joined
to $x,y,z$, giving the three new edges the elements of the old ones. On a cut keeping the selected sets whole, the rank of the side
containing a selected set and the total rank both grow by one, by the vertex count, so orders of such cuts are unchanged. In
the cographic case the selected sets are already stars. In both cases the selected sets are now stars of degree-three vertices, the
\emph{centers}, with three distinct neighbors, and no two centers are adjacent. For an edge set $X$ let $\partial X$ be
the set of vertices incident with edges in $X$ and in its complement. The graphic space is the row space of the
vertex-edge incidence matrix. So the computation behind \eqref{eq:app:boundary}, done with its columns, shows that
$\conn(X)$ is the dimension of the intersection of the spans of the incidence vectors of $X$ and of its complement.
These vectors have even weight and the intersection is supported on $\partial X$, so $\conn(X)\le\abs{\partial X}-1$ if
$\partial X\ne\emptyset$ and $\conn(X)=0$ otherwise. Orders agree in $V$ and $V^\perp$ by \cref{lem:arith:basic}. Hence a
side $X$ with $m(X)$ selected sets, where $0<m(X)\le m(E\setminus X)$, satisfies
\begin{equation}\label{eq:app:bd}
  \abs{\partial X}\ge2m(X)+1 .
\end{equation}
The function $X\mapsto\abs{\partial X}$ is submodular, as a sum over vertices of the submodular indicators of being met
by $X$ and by its complement, and it is subadditive. If $X$ splits a star, moving the spokes of the minority to the other
side removes the center from $\partial X$ and adds at most one neighbor; we call this \emph{rounding}. A set $X$ with
$m(X)\le n/2$ is a \emph{minority set}; it has $m(X)\le m(E\setminus X)$, so \eqref{eq:app:bd} applies to it when
$m(X)>0$.

Let $s_0\ge3$ be a sample size fixed at the end in terms of $n_p$. All further bounds depend only on $s_0$, and $n$ is
assumed larger than twice each of them. In particular every set below that is called a minority set has a number of
selected sets bounded in terms of $s_0$, hence at most $n/2$ selected sets.

\emph{A spread family and a core.} Call a family $\mathcal Q$ of selected sets \emph{spread} if every minority set containing
$j$ stars of $\mathcal Q$ has $\abs{\partial X}\ge3j$, and choose a maximal spread family.

Case A: $\abs{\mathcal Q}\ge s_0$. Take $s_0$ stars of $\mathcal Q$ as \emph{pieces} $A_i$, put $Y=\emptyset$, $t=0$,
$d_0=3$, and let the \emph{exits} of a piece be the three neighbors of its center.

Case B: $\abs{\mathcal Q}<s_0$. Start with $Y$ the union of the stars of $\mathcal Q$; then $\abs{\partial Y}=3\abs{\mathcal
Q}$, since $\partial Y$ lies among the neighbors and spreadness gives the reverse bound. While some minority set $Y'\supseteq
Y$ gains $j\le4s_0$ selected sets and has $\abs{\partial Y'}<\abs{\partial Y}+2j$, replace $Y$ by $Y'$. The \emph{slack}
$\abs{\partial Y}-2m(Y)$ is nonnegative by \eqref{eq:app:bd} and strictly decreases, and it starts below $s_0$; so this
stops after fewer than $s_0$ steps. Then replace $Y$ by an inclusion-maximal superset with the same selected sets and the same
boundary size. The resulting $Y$ satisfies the \emph{stopping rule}: every minority set $Y'\supseteq Y$ gaining $j\le4s_0$
selected sets has $\abs{\partial Y'}\ge\abs{\partial Y}+2j$, since a violation would have violated it before the last step. By
maximality, a proper superset with the same selected sets has larger boundary. Put $t=\abs{\partial Y}$, which is bounded, and
$B=\partial Y$.

For a selected set $i$ outside $Y$, the family $\mathcal Q\cup\set i$ is not spread, so a minority set $X$ contains $i$ and some
$l$ stars of $\mathcal Q$ and has $\abs{\partial X}\le3l+2$. Then $X\cap Y$ contains those $l$ stars, so
$\abs{\partial(X\cap Y)}\ge3l$, and submodularity gives $\abs{\partial(X\cup Y)}\le t+2$. Also $m(X)\le2s_0$ by
\eqref{eq:app:bd}, so the stopping rule applies to $X\cup Y$: it gains exactly one selected set and $\abs{\partial(X\cup Y)}=t+2$.
Choose an inclusion-minimal set $Y\cup A_i$ with these properties, $A_i\cap Y=\emptyset$. For two selected sets $i\ne i'$ the union
$Y\cup A_i\cup A_{i'}$ gains two selected sets, so its boundary is at least $t+4$; submodularity bounds the boundary of
$(Y\cup A_i)\cap(Y\cup A_{i'})$ by $t$, and this set has the selected sets of $Y$, so it equals $Y$. Thus the pieces $A_i$ are
pairwise disjoint. A vertex of $B$ has an edge outside $Y$, so it loses all such edges to at most one piece; discard
the at most $t$ pieces that do so. Each remaining piece has exactly two vertices of $\partial(Y\cup A_i)$ outside $B$,
its \emph{exits}. Put $d_0=2$.

\emph{Samples.} In both cases, for every family $\mathcal S$ of $s_0$ remaining pieces the set $Y\cup\bigcup\mathcal S$
has boundary at least $t+d_0s_0$, by the stopping rule or by spreadness. Its boundary consists of vertices of $B$ and
exits, of which there are at most $t+d_0s_0$. So the exits of the pieces in $\mathcal S$ are pairwise distinct and all
have edges outside $Y\cup\bigcup\mathcal S$. Two pieces of $\mathcal S$ share no vertex outside $B$: such a vertex would
have an edge of each piece outside the union of $Y$ with the other piece, so it would be an exit of both. A vertex
incident with $Y$ and not in $B$ has all its edges in $Y$, and a vertex of a piece outside $B$ that is not an exit has
all its edges in $Y\cup A_i$.

\emph{Arms inside a piece.} In Case B we find, inside each remaining piece minus its center, three disjoint paths from
the three neighbors of the center to the two exits and to one vertex of $B$, meeting $B$ only at their ends. Merge the
vertices of $B$ met by the piece into one vertex $v_0$ (an isolated new vertex if there are none), attach a new leaf
to each neighbor, and apply Menger's theorem \cite[Theorem~3.3.1]{Diestel} to the leaves and the set of the exits and
$v_0$. If there is no linkage, a set $S$ of at most two vertices separates them; replace a leaf in $S$ by its
neighbor. Let $X$ be the star together with the edges of the piece at the vertices reachable from the neighbors
avoiding $S$. Reachable vertices are neither exits nor in $B$, so all their edges lie in the piece and in $X$. If
$v_0\notin S$ then $\partial X\subseteq S$, which contradicts \eqref{eq:app:bd} for $m(X)=1$. If $v_0\in S$ then
$\partial(Y\cup X)\subseteq B\cup(S\setminus\set{v_0})$ has at most $t+1$ vertices while $Y\cup X$ gains one selected set, against
the stopping rule. So the linkage exists, and it lifts through the merge. By pigeonhole over the $t$ vertices of $B$,
keep $s_0$ pieces whose third path ends at the same vertex $h\in B$, the \emph{hub}.

\emph{A common path.} Fix $s_0$ pieces and let $H_{\rm ext}$ be the graph of the edges outside $Y$ and these pieces,
with the vertices of $B$ removed. For every set $T$ of at most $r$ vertices of $H$, some component of
$H-T$ contains all but at most $r$ of the centers outside $T$. For a set $\mathcal A$ of components let $X$ be
the edges with an end in them. Then $\partial X\subseteq T$, rounding the stars centered in $T$ keeps at most $r$ boundary vertices, and \eqref{eq:app:bd} shows that $\mathcal A$ or its complement has at most $(r-1)/2$ centers. If some component has
more than $r$ centers, the rest has at most $r$; otherwise adding components one at a time to $\mathcal A$ until it has
more than $r$ centers leaves a set $\mathcal A$ and a complement both with more than $r$ centers, for $n$ large.

Apply this with $T$ consisting of $B$, the exits and a set $T'$ of at most $d_0s_0$ further vertices. The vertices of
$Y$ and of the pieces outside $B$ and the exits have all their edges in $Y$ and the pieces, which contain boundedly many
selected sets. So the large component is a connected subgraph $C_{T'}$ of $H_{\rm ext}$ minus the exits and $T'$, containing all but
boundedly many centers. Any two such subgraphs meet, because they share centers. We build a path $P^*$ in $H_{\rm
ext}$ minus the exits meeting every $C_{T'}$: keep a path whose last vertex lies in a subgraph $C_{T'}$ meeting the path
only there; if some $C_{T''}$ is missed, walk inside the current subgraph to its first vertex in $C_{T''}$. The current
subgraph avoids the earlier path, and $C_{T''}$ is first met at the new end.

We claim that $H_{\rm ext}$ contains $d_0s_0$ disjoint paths from the exits to $P^*$. Otherwise Menger's theorem gives a
separating set $T'$ of fewer than $d_0s_0$ vertices. Let $Z$ consist of $Y$, the pieces, and all edges of $H$ at the
vertices reachable in $H_{\rm ext}-T'$ from the exits outside $T'$. Its boundary lies in $B\cup T'$, so
$\abs{\partial Z}<t+d_0s_0$. The vertices of $P^*$ are not reachable, so $C_{T'}$, which meets $P^*$ and avoids $T'$ and
the exits, contains no reachable vertex. A star centered in $C_{T'}$ therefore has all its spokes outside $Z$. After
rounding the split stars, $Z$ is a minority set containing $Y$ and the $s_0$ sampled selected sets. In Case A this contradicts
spreadness. In Case B it gains $j\ge s_0$ selected sets, and \eqref{eq:app:bd} gives
$j\le(\abs{\partial Z}-1)/2-m(Y)<(t-2m(Y)+2s_0)/2<4s_0$, as the slack $t-2m(Y)$ is below $s_0$; so the stopping rule
gives $\abs{\partial Z}\ge t+2s_0$, a contradiction. Truncate the paths at their first vertex of~$P^*$.

\emph{Arms and feet.} Each sampled center now has three disjoint \emph{arms}: a spoke, a path in its piece and a path
in $H_{\rm ext}$, from the center to $P^*$; in Case B one arm instead ends at the hub $h$, which is not on $P^*$. The ends
on $P^*$ are the \emph{feet}; they are distinct. Arms of different centers are disjoint except at the hub, and they meet
$P^*$ only at their feet. The part of an arm from the neighbor to a foot on $P^*$ has positive length, because $P^*$ avoids the exits. For a selected set $i$ list its feet along $P^*$ as $f_{i,1}<\dots<f_{i,d}$, $d=d_0$. For two selected sets $i<i'$ the
relative order of their $2d$ feet is one of at most $6!$ patterns. Choosing a selected set, keeping the largest class of later
selected sets by pattern, and repeating, and then keeping the most frequent pattern among the chosen selected sets, we obtain $M=3n_p$
selected sets, renumbered $1,\dots,M$, such that the pattern of every pair $i<i'$ is the same, provided $s_0$ is large enough
in terms of $n_p$. This fixes $s_0$.

Slot $j$ \emph{precedes} slot $j'$ if $f_{i,j}<f_{i',j'}$ for all $i,i'$; otherwise slots $j<j'$ are \emph{together},
and then by homogeneity $f_{i',j'}<f_{i,j}$ for all pairs $i,i'$ in one fixed index order, which makes the slot-$j$ and
slot-$j'$ feet of $i'$ both precede those of $i$. If slots $1,2$ and slots $2,3$ are together, the monotone order of the
slot-$2$ feet forces the same index order for both, and three selected sets $i<_*i'<_*i''$ in that order give
$f_{i'',3}<f_{i',2}<f_{i,1}$, so slots $1,3$ are together. Conversely, if slots $1,3$ are together then
$f_{i',2}<f_{i',3}<f_{i,1}<f_{i,2}$ shows that slots $1,2$ and slots $2,3$ are together. So the slots split into runs of
consecutive slots: within a run the feet of whole tuples follow each other monotonically in the index, and different
runs occupy disjoint intervals of~$P^*$.

\emph{Parcels.} We build $n_p$ disjoint parcels, each consisting of a \emph{target} selected set and an \emph{exterior}.
\begin{enumerate}
  \item There is no hub and the three slots form one run. For each of $n_p$ selected sets take its three arms and the segment of $P^*$ from its
  first to its third foot. The exterior is a subdivided star centered at the middle foot, with branches from the three
  neighbors; each branch has positive length.
  \item All runs are singletons. Pair consecutive selected sets $i,i'$, with target $i$. Join corresponding feet along $P^*$ and
  use all arms of $i'$ as a \emph{helper}; with a hub the third arms of both meet there. The exterior is a subdivided star
  centered at the helper center, and each branch contains a helper spoke.
  \item One run consists of two slots, and the other slot or the hub forms the rest. Take consecutive selected sets $i,i',i''$ with
  target $i'$. Join the two paired feet of $i'$ along $P^*$, continue from them outward to the nearest feet of $i$ and of
  $i''$, through the arms of the helpers $i$ and $i''$ to their remaining foot or the hub, and along the other run to the
  remaining foot of $i'$ if there is one. This is a cycle through the three feet of $i'$ (one of them the hub), and the
  exterior is this cycle with the arms of $i'$.
\end{enumerate}
The segments used by different parcels are disjoint by monotonicity, and parcels meet at most at the hub. Delete all
other edges.

\emph{Back to the given graph.} In the graphic case the stars are new vertices standing for $3$-cycles. A path through
such a center uses two of its spokes; replace them by the corresponding edge of the $3$-cycle. A center using all
three spokes is a branch vertex of the exterior. In a subdivided star it is the helper center or the middle foot;
restore its $3$-cycle and contract the three disjoint branches from the target's neighbors to its corners, which gives a
$3$-cycle on the target's vertices. On a cycle it is a foot; keep the two edges of its $3$-cycle from the arm-side corner to
the cycle-side corners, which moves the foot to the arm-side corner and shortens the arm. The hub is not a center,
since $Y$ keeps stars whole. Then contract every remaining branch of a subdivided star to one edge, keeping its center
distinct from the neighbors, and in a cycle contract the parts of the target's arms from its neighbors to the feet and shorten each of the three arcs to
one edge. No target edge is deleted or contracted.

In the graphic case each target $3$-cycle on $x,y,z$ reads $a=\varphi_x+\varphi_y$, $b=\varphi_y+\varphi_z$ and $a+b$, and the exterior is a
$3$-cycle on $x,y,z$, giving copies, or a star from a new vertex $w$, reading $\varphi_w+\varphi_x=\zeta+a$, $\varphi_w+\varphi_y=\zeta$ and $\varphi_w+\varphi_z=\zeta+b$
with $\zeta=\varphi_w+\varphi_y$. In the cographic case the target is the star of a vertex $v$ with neighbors $x,y,z$. An exterior star
at $w$ forces each spoke at $v$ to equal the parallel spoke at $w$, and parity at $v$ gives readings $a,b,a+b$ twice. An
exterior $3$-cycle has three free edge bits, and parity at $x,y,z$ makes the spokes the pairwise sums; with
$\zeta$ the bit of the exterior edge $xy$, the exterior reads $\zeta,\zeta+a,\zeta+b$. Parcels sharing the hub are independent: graphically the potentials
can be shifted on each parcel separately, and cographically the parity at the hub follows from the parity at the other
vertices of each parcel. So the minor is the direct sum of $n_p$ such parcels.
\end{proof}

\subsubsection{Bad blocks of order two}

\begin{lemma}[Selected bad blocks]\label{lem:app:marked}
Fix $k,a\ge0$ and let $\layers(V)\le k$. Partition $E$ into blocks of order at most two with private bases, and
suppose every internally four-connected minor of the center has distance to regularity at most $a$, and every direction of every
order-two block has a representative in the center. Select a family of bad order-two blocks such that every cut
respecting the partition has order at least twice the smaller number of selected blocks on a side. Then the number of selected blocks is
bounded in terms of $k$ and $a$.
\end{lemma}

\begin{proof}
We pass from the selected blocks to disjoint triangles of the simplified center, reduce to an internally
four-connected minor, compare it with a regular space, extract graphic or cographic six-element parcels, and restore the
bad blocks inside them to obtain many nonregular layers.

\emph{A reduction.} Consider a binary space with at least six disjoint selected triples whose columns sum to zero, such
that every cut keeping the triples whole satisfies
\begin{equation}\label{eq:app:cut}
  \conn(X)\ge2\min(m(X),m(\bar X)),
\end{equation}
where $m$ counts selected sets. Moving an element of a split triple to the side of the other two does not increase the order,
because its column lies in the span of that side.

\begin{stepclaim}\label{claim:app:reduce}
A minor with the fewest elements among those obtained by deleting and contracting unselected elements and satisfying
\eqref{eq:app:cut} is internally four-connected and simple, and its selected sets are triangles with pairwise independent
spans.
\end{stepclaim}

\begin{proof}
Let $\tilde V$ be such a minor, with columns $x_e$. The cut isolating one selected set has order at least two, so the three columns
span a plane and are $a,b,a+b$; the cut isolating two selected sets has order at least four, so their planes are independent.
An unselected element with zero column, or with the column of another element, can be deleted: a cut of the smaller space
lifts with the same order by placing the element beside its twin. So $\tilde V$ is simple.

\emph{Shrinking a side.} Let $(X,Z)$ be a cut, $\operatorname{bd}(X)=\langle X\rangle\cap\langle Z\rangle$. Suppose we contract a set
$C\subseteq X$ and delete a set $D\subseteq X$ of unselected elements, with $\langle C\rangle\cap \operatorname{bd}(X)=0$ and $\operatorname{bd}(X)\subseteq\langle
X'\rangle+\langle C\rangle$ for the remainder $X'=X\setminus(C\cup D)$. Write $r''$ for ranks in the new space, which are ranks
modulo $\langle C\rangle$. For $A\subseteq Z$ we have $\langle A\rangle\cap\langle C\rangle=0$, so $r''(A)=r(A)$, and
$(\langle X'\rangle+\langle C\rangle)\cap(\langle A\rangle+\langle C\rangle)=(\langle X\rangle\cap\langle A\rangle)+\langle C\rangle$. Indeed, an
element of the left side is $a+c$ with $a\in\langle A\rangle$, $c\in\langle C\rangle$ and then $a\in\langle X\rangle$, while
conversely $\langle X\rangle\cap\langle A\rangle\subseteq \operatorname{bd}(X)\subseteq\langle X'\rangle+\langle C\rangle$. Moreover
$\langle X\rangle\cap\langle A\rangle\subseteq \operatorname{bd}(X)$ meets $\langle C\rangle$ only in zero. Hence $r(X\cup A)-r''(X'\cup A)=r(X)-r''(X')$ for all $A\subseteq Z$, and
for a partition $Z=A\sqcup A'$,
\[
  \conn''(X'\cup A)=\conn(X\cup A).
\]
So a cut of the new space keeping $X'$ together lifts to a cut of $\tilde V$ with the same order and the same counts of selected sets.
To show that the new space still satisfies \eqref{eq:app:cut}, it suffices to move each tested cut, without increasing
its order or changing its counts of selected sets, to one keeping $X'$ together. The new space has fewer elements when
$\abs{X'}<\abs X$; we produce such a shrinking for every violating cut, which proves the claim.

Take a cut violating internal four-connectivity, of least order $t\le2$, with sides of size at least one, two or four
for $t=0,1,2$. Both ranks exceed $t$ by simplicity. Round the split selected sets one element at a time. If some move lowered the
rank of the side losing the element for the first time, the new cut would have order $t-1$ and both ranks at least $t$, so
it would violate the condition at a smaller order. So both spans are unchanged by the rounding. Call the rounded sides
$X$ and $Z$, with $X$ having fewer selected sets; then $X$ has at most one selected set by \eqref{eq:app:cut}, and none if $t\le1$.

If $t\le1$, contract elements $C\subseteq X$ whose columns form a basis of $\langle X\rangle$ modulo $\operatorname{bd}(X)$, keep a set $X'$ of
$t$ elements of $X$ whose images span the image of $\operatorname{bd}(X)$, and delete the rest of~$X$. Then $\abs{X'}=t<r(X)\le\abs X$, and
every cut keeps $X'$ together because $\abs{X'}\le1$.

If $t=2$ and $X$ contains a selected set $T$, then every cut whose side contains $T$ and is contained in $X$ has order at least two
by \eqref{eq:app:cut}. We remove the elements of $X\setminus T$ one at a time by deletion or contraction keeping this
property. If both fail for an element $e$, there are sides $A$ and $B$ containing $T$ inside $X\setminus\set e$ with
$\conn_{\setminus e}(A)\le1$ and $\conn_{/e}(B)\le1$. Two applications of submodularity of $r$ give, for the current
ground set $F$,
\[
  \conn_{\setminus e}(A)+\conn_{/e}(B)\ge\conn(A\cap B)+\conn(A\cup B\cup\set e)+r(F)-r(F\setminus e)-r(\set e)
  \ge2+2-1,
\]
a contradiction. At the end only $T$ remains, and the cut $(T,Z)$ has order two. Its boundary space in the new space is
the image of $\operatorname{bd}(X)\cap(\langle T\rangle+\langle C\rangle)$, where $C$ is the contracted set. As this image has dimension two,
$\operatorname{bd}(X)\cap\langle C\rangle=0$ and $\operatorname{bd}(X)\subseteq\langle T\rangle+\langle C\rangle$. Cuts keep $T$ whole, and $\abs X>3$ because $r(X)\ge3$.

If $t=2$, $X$ is unselected and $\abs X\ge4$, choose a column basis $\mathcal B\subseteq X$ of $\langle X\rangle$. The coordinate
of $b\in\mathcal B$ restricted to $\operatorname{bd}(X)$ is a linear form, its \emph{type}; the types span the dual of $\operatorname{bd}(X)$, so at least
two nonzero types occur. If all three occur, keep one basis element $b_1,b_2,b_3$ of each nonzero type, contract the
other basis elements and delete the other elements of~$X$. The image of $\operatorname{bd}(X)$ is the even-weight plane on $b_1,b_2,b_3$. The
functional equal to parity on $\langle b_1,b_2,b_3\rangle$ and zero on $\langle Z\rangle$ is well defined, so the new space has a
vector equal to $1$ on $b_1,b_2,b_3$ and $0$ elsewhere. In the orthogonal complement these three columns sum to zero, so
rounding there keeps them together without changing orders. If only two nonzero types $\alpha,\alpha'$ occur, join two
basis elements when some column of $X$ has nonzero coordinates on both. If no path joins an element of type $\alpha$ to one
of type $\alpha'$, split $X$ by the components (zero-type components anywhere) into $X_1,X_2$ with spans $L_1\oplus L_2$;
then $\langle X_1\rangle\cap(\langle X_2\rangle+\langle Z\rangle)$ is the projection of $\operatorname{bd}(X)$ to $L_1$ along $L_2$, which depends
only on $\alpha$, so $\conn(X_1)\le1$ and likewise $\conn(X_2)\le1$. By the minimality of $t$ each $X_i$ has at most one
element, against $\abs X\ge4$. Otherwise take a shortest path $b_0,\dots,b_l$ from type $\alpha$ to type $\alpha'$; its inner
elements have type zero. Contract the basis elements off the path; the image of $\operatorname{bd}(X)$ is spanned by $b_0$ and $b_l$. The
column $w_i$ joining $b_{i-1}$ and $b_i$ now equals $b_{i-1}+b_i$, since a third path coordinate would give a shorter path.
Contract $w_1,\dots,w_{l-1}$, which identifies $b_0,\dots,b_{l-1}$ and keeps $\operatorname{bd}(X)$ injective, keep $b_0,b_l,w_l$ and delete
the rest of~$X$. These three columns sum to zero, so cuts can be rounded to keep them together.

If $t=2$, $X$ is unselected and $\abs X=3$, then $X$ is independent and $\sect{\tilde V}X$ is spanned by one vector; a vector with at
most two nonzero entries would give a violating cut of order at most one, so the vector is $111$ and $\operatorname{bd}(X)$ is the
even-weight plane of $\langle X\rangle$. Before rounding this side had at least four elements, so some selected element $e$ moved
from it to $Z$. Its column is the sum of two columns in $Z$, and it lies in the unchanged span of $X$, so $x_e\in \operatorname{bd}(X)$
is the sum of two columns of $X$, say $x_{e_1}+x_{e_2}$. Contract $e_3$; then $\operatorname{bd}(X)\subseteq\langle e_1,e_2\rangle+\langle
e_3\rangle$. A cut separating $e_1$ and $e_2$ can move the one separated from $e$ to the side of the other two without
increasing its order, since $e_1,e_2,e$ now sum to zero.
\end{proof}

\emph{Triangles in the center.} Suppose there are many selected blocks. By (C3), every cut respecting the partition has the same
order in $V$ and in $C$; in particular the boundary planes of two selected blocks are independent in $C^*$, since by the
hypothesis the cut isolating the two blocks has order at least four, and by (C3) this order is at most the rank in $C$
of their elements outside $J$, whose columns span the sum of the two planes by (C2). Let $K$ be the
simplification of $C$. The three directions of a selected block are represented in $C$ by hypothesis, so they are the
columns of three elements of $K$, a triangle $T_D$; distinct selected blocks give disjoint triangles. These triangles
$T_D$, one for each selected block, are the selected triples of the reduction above, so $m$ counts them. A cut of $K$ keeping these
triangles whole lifts, by the assignment in the proof of \cref{lem:app:blocks}, to a cut respecting the partition with
the same counts of selected blocks and no larger order, by \eqref{eq:app:lift}. So $K$ satisfies \eqref{eq:app:cut}, and
\cref{claim:app:reduce} gives an internally four-connected minor $\tilde V$ of $K$, hence of $C$, keeping all triangles and
satisfying \eqref{eq:app:cut}.

\emph{A regular comparison.} Choose a regular $V'_0$ with $\dist(\tilde V,V'_0)\le a$. Each triangle sum, $x\mapsto
x_{r_1}+x_{r_2}+x_{r_3}$, vanishes on $\tilde V$ and hence on $\tilde V\cap V'_0$; restricted to $V'_0$ these sums lie in the annihilator of
$\tilde V\cap V'_0$, of dimension at most $a$. Choose at most $a$ triangles whose sums span them, and let $V'$ consist of the
vectors of $V'_0$ vanishing on their at most $3a$ elements. Then all triangle sums vanish on $V'$, the space $V'$ is regular as a
section padded by zero columns, and $\dim(\tilde V\cap V')\ge\dim(\tilde V\cap V'_0)-3a$, so $\dist(\tilde V,V')\le4a$. For spaces $\tilde V,V'$ with
$i=\dim \tilde V-\dim(\tilde V\cap V')$ and $j=\dim V'-\dim(\tilde V\cap V')$, a rank in $\tilde V$ exceeds the corresponding rank in $\tilde V\cap V'$ by at most $i$, and $\dim \tilde V=\dim(\tilde V\cap V')+i$, so orders in
$\tilde V$ and in $\tilde V\cap V'$ differ by at most $i$. Likewise for $V'$ with $j$, and $i+j\le2\dist(\tilde V,V')$. Hence $\abs{\conn_{\tilde V}-\conn_{V'}}\le u=8a$.

Let $\ell\ge6$ and suppose there are at least $2(u+1)(\ell+u)$ selected sets. Then some $\ell$ selected sets, counted alone, satisfy
\eqref{eq:app:cut} in $V'$. Otherwise take $u+1$ disjoint families of $\ell$ selected sets and for each family $\mathcal M_i$ a violating
cut, rounded at all other selected triples, whose columns sum to zero in $V'$. Let $X_i$ be its side with fewer selected sets in total
and $j_i\ge1$ the smaller number of selected sets of $\mathcal M_i$ on a side. Then $\conn_{V'}(X_i)\le2j_i-1$, $X_i$ contains at least
$j_i$ selected sets of $\mathcal M_i$, and by \eqref{eq:app:cut} in $\tilde V$ it contains at most $j_i+u/2\le\ell+u$ selected sets in all. The
union $X$ of the $X_i$ has at most half of all selected sets, at least $\sum_ij_i$ selected sets, and
$\conn_{\tilde V}(X)\le\conn_{V'}(X)+u\le\sum_i(2j_i-1)+u<2\sum_ij_i$, against \eqref{eq:app:cut} in~$\tilde V$.

\emph{Extraction.} Put $n_p=k+8a+1$ and choose $\ell\ge\max(6,n_0)$, where $n_0$ is the threshold of \cref{lem:app:sixlabel} for this $n_p$. The $\ell$
selected sets satisfying \eqref{eq:app:cut} in $V'$ are triangles there, so none was pinned. Apply \cref{claim:app:reduce} to $V'$
and these selected sets; it gives an internally four-connected regular minor $N$. Let $[\Id\mid M]$ be a TU chart of $N$, obtained as in the proof of \cref{lem:prelim:regular} by normalizing a
full-row-rank TU matrix of $N$ on a column basis. Normalizing divides all maximal minors by the same $\pm1$, and a
full-row-rank matrix containing an identity whose maximal minors lie in $\set{0,\pm1}$ is TU: a square submatrix that
contains a unit column of the identity but omits its row has a zero column, and every other square submatrix extends,
by the unit columns of its omitted rows, to a maximal minor equal to it up to sign. By
Seymour's decomposition theorem in the form of \cite[Corollary~19.6b]{Schrijver}, at least one of the following holds.
The matrix $M$ is one of two $5\times5$ matrices up to signs and permutations, which is impossible as $N$ has at least
eighteen elements. A row or column of $M$ has at most one nonzero entry, or two rows or two columns are linearly dependent;
for columns this gives a zero or repeated column of $N$, and for rows the same in the chart $[M\T\mid I]$ of $N^\perp$,
which is simple because $N^\perp$ has the same connectivity. Next, the rows and columns of $M$ may split as
$\left(\begin{smallmatrix}M_1&M_2\\M_3&M_4\end{smallmatrix}\right)$ with $\rank M_2+\rank M_3\le2$ and at least four rows plus
columns in each diagonal block. Parcel each basis element with the rows and each other element with the columns of its
block. The two sides of this cut have ranks equal to their numbers of basis elements plus $\rank M_3$, respectively
$\rank M_2$. So the cut has order at most two and both sides have at least four elements, which is impossible. Here ranks of a TU matrix are the same over $\Q$ and over $\F_2$, since its square submatrices have determinants in
$\set{0,\pm1}$. The remaining case is that $M$ or
$M\T$ is a network matrix \cite[Section~19.3, (31)]{Schrijver}: its columns are the paths in a directed tree joining
the ends of the other arcs. Then $N$, respectively $N^\perp$, is the cut space of the graph formed by the tree and these
arcs. So $N$ is graphic or cographic.

In the cographic case the graph is simple, since $N^\perp$ is simple, and connected. A selected triangle of $N$ is an
edge cut of three edges, as its indicator lies in $N^\perp$. Suppose both vertex shores of this cut had inner edges. The three
edges together with the smaller set of inner edges form a side of size at least four. Its complement, the larger set of
inner edges, also has at least four edges because $N$ has at least eighteen elements. Both sides share at most three
vertices, so the order is at most two, which is impossible. So one shore has no inner edge. Every vertex star lies in $N^\perp$ and so has at least three
edges, and the shore meets only the three cut edges; hence it is one vertex of degree three. \Cref{lem:app:sixlabel}
applies and gives a minor $N_p$ of $N$, obtained by operations on elements outside $n_p$ target triangles, that is a direct
sum of $n_p$ six-element parcels. Applying to $\tilde V$ the operations that lead from $V'$ to $N$ and then to $N_p$ gives a minor $\tilde V_p$ with $\dist(\tilde V_p,N_p)\le\dist(\tilde V,V')\le4a$, by
\cref{lem:arith:basic}.

\emph{Restoration.} For each target triangle $T_D$ we replace its elements by the block $D$. By (C2), each element of
$D\setminus J_D$ reads on the center one of the three directions or zero, which are the coordinates of $T_D$ or zero.
We let the elements of $D$ read these coordinates, add the private rows $\Pi_D$ as a free summand and drop $T_D$. The three coordinates of $T_D$ sum to zero on both spaces and two independent directions are read inside $D$ by
(C2), so the map is injective. Its image vanishes on $J_D$, so it meets $\Pi_D$ only in zero. An injective linear map
followed by adding such a subspace preserves distances, and the
restored spaces $\hat{\tilde V}_p$ and $\hat N_p$ satisfy $\dist(\hat{\tilde V}_p,\hat N_p)\le4a$.

The space $\hat{\tilde V}_p$ is a minor of $V$. In $K$, the surviving elements of a target block $D$ lie in $T_D$, because every
element of $D$ reads a direction or zero and $K$ keeps one element per column. Perform on $V$ all operations leading to
$\tilde V_p$ except those on elements of the target blocks: pin the private bases of the other blocks, then delete and contract
as before, then delete the elements of the $T_D$ outside $D$; none of them lies in another target block $D'$, whose elements
read directions of $D'$ or zero, as the planes of $D$ and $D'$ are independent. Pins outside the target blocks constrain only the part in
$V_0$, since the private rows of the targets vanish there, so the result is $\hat{\tilde V}_p$. Hence $\layers(\hat{\tilde V}_p)\le k$.

In $\hat N_p$ each parcel becomes nonregular. If the exterior reads copies of $a,b,a+b$, the two free bits and the
private rows give all of $P_D$, and the copies are its three directions, so the parcel is the augmentation of $P_D$,
nonregular as $D$ is bad. Suppose the exterior reads $z,z+a,z+b$ on elements $s_1,s_2,s_3$ and the parcel is regular.
Normalize a TU matrix of it on a column basis of $P_D$ and the element $s_1$. The columns of $D$ have last entry zero, since
their readings do not involve $z$, and after signing, the columns of $s_1,s_2,s_3$ are $(w_l;1)$ with $w_1=0$. Replace
them by the differences $s_1-s_2$, $s_2-s_3$, $s_3-s_1$ and drop the last row. Modulo two the result represents the
augmentation of $P_D$. A maximal minor using no difference equals, after adjoining $s_1$, a maximal minor of the TU
matrix. One using one difference $s_i-s_j$ equals, up to sign, the maximal minor of the TU matrix on the same columns with
$s_i,s_j$, after subtracting $s_j$ and expanding along the last row; one using two differences equals the minor with
$s_1,s_2,s_3$ in the same way; three differences are dependent. So all maximal minors are $0$ or $\pm1$, the matrix
contains an identity and is therefore TU by the criterion above, and the augmentation is regular, a contradiction.

So $\hat N_p$ is a direct sum of $n_p$ nonregular spaces and has $\layers(\hat N_p)\ge n_p$, along the parcels. By
\cref{lem:arith:lipschitz}, $\layers(\hat{\tilde V}_p)\ge n_p-8a=k+1$, a contradiction. Hence there are fewer than
$2(8a+1)(\ell+8a)$ triangles $T_D$, and so fewer than $2(8a+1)(\ell+8a)$ selected blocks.
\end{proof}

\subsubsection{Triangle cells}

The triangle-cell decomposition turns pair-generated traces into a graphic frame. For a finite set $T$, $\ev(T)$ is the
even-weight space on $T$, and $\langle S\rangle$ is the span of the columns indexed by~$S$.

\begin{lemma}[Triangle cells]\label{lem:app:cells}
Let a binary column list $(x_e)_{e\in I}$ be partitioned into parents, and fix a public subspace identified with
$\ev(T)$, $\abs{T}\ge4$. Assume the spaces $(\ev(T)+\langle P\rangle)/\ev(T)$ over the parents $P$ form a direct sum, and
for each parent $P$ and each $S\subseteq P$ the intersection $\langle S\rangle\cap\ev(T)$ is generated by pairs. Then there
are a partition $\mathcal C$ of $I$ into cells refining the parents, a set $\Theta\supseteq T$, private spaces $\Pi_C$ and an
injective linear map $\Upsilon:\ev(T)+\langle I\rangle\to\ev(\Theta)\oplus\bigoplus_C\Pi_C$, extending the identification of
$\ev(T)$ into the public summand, with $\Upsilon(x_e)\in\ev(\Theta)\oplus \Pi_C$ for $e\in C$, such that for every cell $C$ some
$T_C\subseteq\Theta$ of at most three vertices contains the support of the public part of $\Upsilon(\sum_{e\in S}x_e)$ whenever $S\subseteq C$ and
this sum has zero private part.
\end{lemma}

The proof is in \cref{app:cliques:cells}. Within each parent it replaces one side of a nonspanning cut of order at
most two by marker columns for its attachment, using \cref{lem:cliques:exact}, until no such cut remains. It then
applies \cref{lem:cliques:modular} to the final list.

\subsection{Proof of the reduction theorem}\label{sec:app:redproof}

This subsection proves \cref{thm:dist:reduction}. Part~(2) is immediate from \cref{thm:dist:bw}. Part~(1) is the core;
part~(3) uses part~(1) through \cref{thm:dist:compress}(1), and part~(4) reduces to
part~(3).

\begin{lemma}[Elementary estimates]\label{lem:app:estimates}
Let $V,V'$ be binary spaces on $E$, let $X\subseteq E$ and $\bar X=E\setminus X$.
\begin{enumerate}
  \item If $M'$ is a minor of $V$ on $F\subseteq E$, then $\conn_{M'}(Y)\le\conn_V(Y\cup Y')$ for all $Y\subseteq F$ and
  $Y'\subseteq E\setminus F$.
  \item The connectivities satisfy $\abs{\conn_V(X)-\conn_{V'}(X)}\le2\dist(V,V')$.
  \item Both inclusions $\sect{V}{X}\oplus\sect{V}{\bar X}\le V\le\proj{V}{X}\oplus\proj{V}{\bar X}$ have codimension
  $\conn_V(X)$. Hence $\dreg(V)\le\conn_V(X)+\dreg(\sect{V}{X})+\dreg(\sect{V}{\bar X})$, and the same holds with
  projections in place of sections.
  \item The distance is subadditive over direct sums, $\dreg(V_1\oplus V_2)\le\dreg(V_1)+\dreg(V_2)$, adding zero elements
  or parallel copies of elements does not change $\dreg$, and every binary space on at most six elements is regular.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $r(S)=\dim\proj{V}{S}$, the rank function of $M(V)$.

(1) Every minor arises by removing one element at a time, each time by a projection or by a section, so by induction it
suffices to treat $F=E\setminus\set{e}$ and $Y'\subseteq\set{e}$. For the projection $M'=\proj{V}{F}$ we have
$\conn_{M'}(Y)=r(Y)+r(F\setminus Y)-r(F)$. Submodularity gives $r((F\setminus Y)\cup e)-r(F\setminus Y)\ge r(E)-r(F)$ and
$r(Y\cup e)-r(Y)\ge r(E)-r(F)$, which are $\conn_V(Y)\ge\conn_{M'}(Y)$ and $\conn_V(Y\cup e)\ge\conn_{M'}(Y)$. For the section
$M'=\sect{V}{F}$ we use $(\sect{V}{F})^\perp=\proj{(V^\perp)}{F}$ and $\conn_{V'^\perp}=\conn_{V'}$
(\cref{lem:arith:basic}(4)) to reduce to the projection case.

(2) Put $c=\dim V-\dim(V\cap V')\le\dist(V,V')$. Passing from $V$ to $V\cap V'$ lowers $\dim\proj{V}{X}$ and
$\dim\sect{V}{X}$ each by an amount in $[0,c]$, so it changes $\conn(X)$ by at most $c$. The same holds from $V'$ to
$V\cap V'$.

(3) Restriction to $X$ maps $V$ onto $\proj{V}{X}$ with kernel $\sect{V}{\bar X}$, extended by zeros, so
$\dim V=\dim\proj{V}{X}+\dim\sect{V}{\bar X}$. With $\conn_V(X)=\dim\proj{V}{X}-\dim\sect{V}{X}$ and the symmetric
identity this gives both codimensions. The distance from $V$ to either sandwiching space is therefore $\conn_V(X)$, and
the triangle inequality with the next part gives the two bounds.

(4) Intersections of direct sums are direct sums of intersections, and
$\max(a_1+a_2,b_1+b_2)\le\max(a_1,b_1)+\max(a_2,b_2)$; regular spaces are closed under direct sums
(\cref{lem:arith:basic}(1)). If $V''$ arises from $V'$ by adding zero elements and parallel copies, the corresponding map
$\iota$ is linear and injective, it carries a regular space to a regular space by repeating columns and adding zero
columns of a TU matrix, and it preserves distances; so $\dreg(V'')\le\dreg(V')$, and $\dreg(V')\le\dreg(V'')$ because $V'$ is
a projection of $V''$. A space on at most six elements has no minor $F_7$ or $F_7^*$, hence is regular
\cite[Theorem~10.1.2]{Oxley}.
\end{proof}

\paragraph{Part~(2).} By \cref{thm:dist:bw}, $\dreg(V)\le2\layers(V)\bw(M(V))\le2ka$.

\subsubsection{Part~(1)}

Fix $a\ge0$ and let $\mathcal K_a$ be the class of binary spaces all of whose internally four-connected minors $\tilde V$ satisfy
$\dreg(\tilde V)\le a$. It is closed under minors. We prove by induction on $k$ that there is $\alpha_k$, depending only on $k$
and $a$, with $\dreg(V)\le\alpha_k$ for all $V\in\mathcal K_a$ with $\layers(V)\le k$. For $k=0$ the space is regular,
and we put $\alpha_0=a$. Let $k\ge1$, put $\alpha=\alpha_{k-1}$, and let $V\in\mathcal K_a$ have $\layers(V)=k$.
Every minor of $V$ lies in $\mathcal K_a$ and has layer number at most $k$ by \cref{lem:arith:basic}(5); those of layer
number below $k$ have distance at most $\alpha$.

\begin{stepclaim}[Small sides]\label{claim:app:small}
Let $b\ge1$ and suppose $\dreg(V)>\max(2\alpha+b,3b)$. For every $X$ with $\conn_V(X)\le b$, exactly
one of $X$ and $\bar X$, called \emph{small}, has regular projection and regular section. The empty set and all
singletons are small, and no three small sets, repetitions allowed, cover $E$. If a subset of a small set, or the union
of two small sets, has order at most $b$, then it is small.
\end{stepclaim}

\begin{proof}
Let $\conn_V(X)\le b$. If both sections $\sect{V}{X}$ and $\sect{V}{\bar X}$ had layer number below $k$,
\cref{lem:app:estimates}(3) would give $\dreg(V)\le b+2\alpha$. So some section has layer number $k$, and likewise
some projection. Suppose $\layers(\sect{V}{\bar X})=k$, the other case being symmetric. By
\cref{lem:arith:basic}(5), $\layers(\proj{V}{X})=0$, so the projection of layer number $k$ is $\proj{V}{\bar X}$, and
then $\layers(\sect{V}{X})=0$ by the same inequality for $\bar X$. Layer number zero means regularity, so $X$ has
regular projection and section, while $\proj{V}{\bar X}$ is not regular. This proves that exactly one side is small. The
empty set and singletons have projections and sections on at most one element, which are regular, so they are small.

Suppose small sets $X_1,X_2,X_3$ cover $E$. Put $V'=\sect{V}{\bar X_1}$ and $Y_2=X_2\setminus X_1$. Then
$\conn_{V'}(Y_2)\le\conn_V(X_2)\le b$ by \cref{lem:app:estimates}(1) with $Y'=X_1\cap X_2$. The section $\sect{V}{X_1}$
is regular, $\sect{V'}{Y_2}=\sect{V}{Y_2}$ is a section of $\sect{V}{X_2}$, and $\sect{V'}{\bar X_1\setminus Y_2}$ is a
section of $\sect{V}{X_3}$ because $\bar X_1\setminus Y_2\subseteq X_3$; all three are regular. Applying
\cref{lem:app:estimates}(3) at $X_1$ in $V$ and at $Y_2$ in $V'$ gives $\dreg(V)\le2b$, a contradiction.

If $Y\subseteq X$ with $X$ small and $\conn_V(Y)\le b$ were not small, then $\bar Y$ would be small and $X,\bar
Y,\bar Y$ would cover $E$. If $X,Y$ are small and $X\cup Y$ is not small but has order at most $b$, then
$X,Y,E\setminus(X\cup Y)$ cover $E$.
\end{proof}

The singletons and the covering condition are exactly the hypotheses of \cref{lem:app:blocks} on the restriction of
this designation to cuts of order at most two. We use two stages: first three-connected $V$ with $\nu=2$, then arbitrary
$V$ with $\nu=1$.

\paragraph{Notation for both stages.} Let $\mathcal D$ be the partition into small blocks given by \cref{lem:app:blocks},
with private bases $J_D$, and put $J=\bigcup_DJ_D$. The center is $C=\sect{V}{E\setminus J}$.  The simplification $K$ of $C$ is a minor of $V$, and $C$ arises from $K$ by adding zero elements
and parallel copies, so $\dreg(C)=\dreg(K)$ by \cref{lem:app:estimates}(4).

\paragraph{Stage one.} Assume in addition that $V$ is three-connected, and let $m=m(k,a)$ be the bound on the number of
selected blocks in \cref{lem:app:marked} for the parameters $k$ and $a$. Put $b=4m+2$. If
$\dreg(V)\le\max(2\alpha+b,3b)$ there is nothing to prove; otherwise \cref{claim:app:small} applies. Take
\cref{lem:app:blocks} with $\nu=2$. If $K$ has more than three elements it is internally four-connected, so
$\dreg(C)=\dreg(K)\le a$; otherwise $K$ is regular. Every singleton $\set{e}$ has order one, since three-connectivity
forbids order zero, and is good: its projection with the boundary form adjoined is $\set{(x,x)}$. So the bad blocks are
blocks of order two. Every internally four-connected minor of $C$ is a minor of $V$ and has distance at most $a$, and all
directions of every block have representatives.

All sets in the next three steps are unions of blocks. For a family $\mathcal F$ of bad blocks and a set $X$ let
$\#_{\mathcal F}(X)$ be the number of members of $\mathcal F$ contained in~$X$.

\emph{Step 1: a bounded family.} Choose an inclusion-maximal family $\mathcal F$ of bad blocks such that
\begin{equation}\label{eq:app:minority}
  2\#_{\mathcal F}(X)\le\conn_V(X)\qquad\text{for every small union }X.
\end{equation}
Then $\abs{\mathcal F}\le m$. Indeed, if $\mathcal F$ had more than $m$ members, choose $m+1$ of them as the selected blocks of \cref{lem:app:marked}; \eqref{eq:app:minority} still holds for them. Let $X$ be
a union of blocks. If $\conn_V(X)\le b$, one of $X$, $\bar X$ is small, and \eqref{eq:app:minority} for it shows that
the order is at least twice the smaller number of selected blocks on a side. If $\conn_V(X)>b$, the order exceeds
$2(m+1)$. So \cref{lem:app:marked} applies and bounds the number of selected blocks by $m$, a contradiction.

\emph{Step 2: the set $Y$ and the sets $A_i$.} Put $t=2\abs{\mathcal F}\le2m$. Adding the members $D_1,D_2,\dots$ of
$\mathcal F$ one at a time, submodularity gives $\conn_V(D_1\cup\dots\cup D_j)\le2j\le b$, each union is small by
\cref{claim:app:small}, and \eqref{eq:app:minority} gives equality. So $\bigcup\mathcal F$ is small of order $t$. Let
$Y\supseteq\bigcup\mathcal F$ be an inclusion-maximal small union of order exactly $t$.

Every small union $Z\supsetneq Y$ has $\conn_V(Z)\ge t+1$: if $\conn_V(Z)\le t$, then \eqref{eq:app:minority} with
$\#_{\mathcal F}(Z)=\abs{\mathcal F}$ gives $\conn_V(Z)\ge t$, and equality contradicts the maximality of $Y$. Let $Z_i=Y\cup A_i$, with
$A_i\cap Y=\emptyset$, be the inclusion-maximal small unions strictly containing $Y$ with order at most $t+1$; their orders
are exactly $t+1$. The sets $A_i$ are pairwise disjoint. Otherwise $Z_i\cap Z_j\supsetneq Y$ has order at least $t+1$
(directly if it exceeds $b$, and otherwise because it is small by \cref{claim:app:small}). Submodularity then gives
$\conn_V(Z_i\cup Z_j)\le t+1$, so $Z_i\cup Z_j$ is small and contradicts maximality.

Every bad block $D\not\subseteq Y$ lies in some $A_i$. Indeed, $D\notin\mathcal F$, so by maximality of $\mathcal F$ some
small union $X\supseteq D$ has $\conn_V(X)\le2\#_{\mathcal F}(X)+1$. The set $X\cap Y$ contains every member of $\mathcal F$ contained in
$X$, so $\conn_V(X\cap Y)\ge2\#_{\mathcal F}(X)$, by \eqref{eq:app:minority} if $X\cap Y$ is small and trivially if its order exceeds
$b\ge2m$. Submodularity gives $\conn_V(X\cup Y)\le t+1$, so $X\cup Y$ is a small union strictly containing $Y$ and
lies in some $Z_i$.

\emph{Step 3: projecting $Y$ and contracting a selection.} Write $\langle S\rangle$ for the span of the columns of a basis
matrix of $V$ indexed by $S$, so $r(S)=\dim\langle S\rangle$, and put $T_i=\langle A_i\rangle\cap\langle Y\rangle$. Let
$V_1=\proj{V}{\bar Y}$. Subtracting the rank formulas for $\conn_V(Y\cup A_i)=t+1$ and $\conn_V(Y)=t$ gives
\[
  \conn_{V_1}(A_i)=r(A_i)+r(\bar Y\setminus A_i)-r(\bar Y)=1+\dim T_i .
\]
The spaces $T_i$ lie in $\langle Y\rangle\cap\langle\bar Y\rangle$, of dimension $\conn_V(Y)=t$. Choose a set $I$ of at
most $t$ indices with $\sum_{i\in I}T_i=\sum_iT_i$ and put $B=\bigcup_{i\in I}A_i$. Since $Z_i\cap Z_j=Y$ for $i\ne j$,
uniting the $Z_i$ one at a time raises the order by at most one each time, so $Y\cup B$ and $Y\cup B\cup A_j$ are small,
of orders at most $2t$ and $2t+1$, both at most $b$.

Put $V_2=\sect{V_1}{\bar Y\setminus B}$, the vectors of $V$ vanishing on $B$, restricted to $\bar Y\setminus B$. By
\cref{lem:app:estimates}(3), applied at $Y$ in $V$ and at $B$ in $V_1$,
\[
  \dreg(V)\le t+\dreg(V_1),\qquad \dreg(V_1)\le\conn_{V_1}(B)+\dreg(V_2)\le t(t+1)+\dreg(V_2),
\]
because $\proj{V}{Y}$ is regular, $\conn_{V_1}(B)\le\sum_{i\in I}(1+\dim T_i)$ by subadditivity, and
$\sect{V_1}{B}=\proj{(\sect{V}{Y\cup B})}{B}$ is regular.

For $j\notin I$ the contraction of $B$ lowers the order of $A_j$ by
$\dim(\langle A_j\rangle\cap\langle B\rangle)$. Indeed $V_2$ has rank function $r_{V_2}(S)=r(S\cup B)-r(B)$, so with
$F=\bar Y\setminus(B\cup A_j)$ we get $\conn_{V_2}(A_j)=r(A_j\cup B)+r(F\cup B)-r(\bar Y)-r(B)$, while
$\conn_{V_1}(A_j)=r(A_j)+r(F\cup B)-r(\bar Y)$; the difference is $r(A_j)+r(B)-r(A_j\cup B)$. This intersection contains $T_j\subseteq\sum_{i\in I}T_i\subseteq\langle B\rangle$,
so $\conn_{V_2}(A_j)\le1$. Moreover $\proj{V_2}{A_j}$ is a minor of the regular space $\proj{V}{Y\cup B\cup A_j}$, and
$\sect{V_2}{A_j}=\proj{(\sect{V}{Y\cup A_j})}{A_j}$; both are regular. We call the sets $A_j$ with $j\notin I$ the
\emph{parts} of $V_2$, and the blocks of $\mathcal D$ inside $\bar Y\setminus B$ that lie in no $A_i$ the \emph{untouched
blocks}. Every untouched block is good, by Step~2 and because singletons are good.

\paragraph{Stage two.} Now $V\in\mathcal K_a$ is arbitrary with $\layers(V)=k$. Let $\xi_1$ be the bound obtained in
stage one for three-connected spaces in $\mathcal K_a$ of layer number $k$, so that $\xi_1\ge\alpha$ bounds every
three-connected member of $\mathcal K_a$ of layer number at most $k$. Put $b=1$; if $\dreg(V)\le\max(2\alpha+1,3)$
we are done, and otherwise \cref{claim:app:small} applies. Take \cref{lem:app:blocks} with $\nu=1$. The simplification $K$
is three-connected or has at most three elements, and it lies in $\mathcal K_a$, so $\dreg(C)=\dreg(K)\le\xi_1$. Put
$V_2=V$ and $Y=B=\emptyset$; the parts are all blocks of $\mathcal D$, and there are no untouched blocks.

\paragraph{Detaching and reading, in both stages.} Let $\xi$ be the center bound, $\xi=a$ in stage one and
$\xi=\xi_1$ in stage two, so $\dreg(C)\le\xi$. Each part $A$ has $\conn_{V_2}(A)\le1$ with $\proj{V_2}{A}$ and $\sect{V_2}{A}$
regular. Call $A$ \emph{bad} if $\conn_{V_2}(A)=1$ and $\proj{V_2}{A}$ with the nonzero form on $\proj{V_2}{A}/\sect{V_2}{A}$
adjoined as an element is not regular, and \emph{retained} otherwise. Since $\layers(V_2)\le k$, \cref{lem:app:detach}
applied in $V_2$ to the bad parts gives a set $X$, the union of the retained parts and untouched blocks, with
\[
  \dreg(V_2)\le c_k+\dreg(\proj{V_2}{X}),
\]
where $c_k$ is the bound of \cref{lem:app:detach}, because all $\proj{V_2}{A}$ and $\sect{V_2}{A}$ are regular. A retained
part $A$ of order zero in $V_2$ has order zero in $\proj{V_2}{X}$ by \cref{lem:app:estimates}(1), so it splits off as the
regular direct summand $\proj{V_2}{A}$. Removing these parts we may assume that every retained part has order one and
is good. It remains to prove $\dreg(\proj{V_2}{X})\le3\xi$.

\begin{stepclaim}[Joint readings]\label{claim:app:readings}
For each retained part $A$ let $\phi_A$ be the nonzero form on $\proj{V_2}{A}/\sect{V_2}{A}$, and for each untouched block
$D$ let $\mathcal L_D$ be the list of the nonzero forms on $\proj{V}{D}/\sect{V}{D}$. The space $\mathfrak R$ of all tuples
$((\phi_A(w|_A))_A,(\mathcal L_D(w|_D))_D)$ with $w\in\proj{V_2}{X}$ satisfies $\dreg(\mathfrak R)\le\xi$.
\end{stepclaim}

The forms $\mathcal L_D$ are defined on $\proj{V_2}{X}$, since
$\sect{V}{D}\le\sect{(\proj{V_2}{X})}{D}\le\proj{(\proj{V_2}{X})}{D}\le\proj{V}{D}$: a vector of $V$ supported in $D$ vanishes on
$B$, so it lies in $V_2$ and restricts to a vector of $\proj{V_2}{X}$ supported in $D$.

\begin{proof}
For each retained $A$ the private bases $J_D$ of the blocks $D\subseteq A$ are coordinate bases of the spaces
$\sect{V}{D}\le\sect{V_2}{A}$, on disjoint supports, so their union extends to a coordinate basis $J_A\subseteq A$ of
$\sect{V_2}{A}$. Every class of $\proj{V_2}{A}$ modulo $\sect{V_2}{A}$ has exactly one member vanishing on $J_A$; as the
quotient has dimension one, these members are $0$ and one vector $v_A\ne0$. Choose $e_A\in A\setminus J_A$ with
$v_A(e_A)=1$. Then every $w\in V_2$ with $w|_{J_A}=0$ has $\phi_A(w|_A)=w(e_A)$. Put $J'=\bigcup_AJ_A$.

Let $\mathfrak R_1$ be the set of tuples in the claim; it consists of the readings of all $u\in V$ with $u|_B=0$. Given such $u$,
first add, for each retained $A$, the vector of $V$ lifting an element of $\sect{V_2}{A}$ that clears $u$ on $J_A$; this vector
vanishes on $\bar Y\setminus A$, so it changes no reading. Then add, for each block $D$ that lies neither in $B$ nor in a
retained part, the element of $\sect{V}{D}$ that clears $u$ on $J_D$; this changes no reading either. The result
vanishes on $J\cup J'\cup B$. So $\mathfrak R_1$ is the set of readings of the vectors $u\in V$ vanishing on $J\cup J'\cup B$, which
are the extensions by zero of the vectors of $C'=\set{c\in C:c|_{(J'\cup B)\setminus J}=0}$.

On these vectors every reading is a coordinate. For a retained part it is $u(e_A)$, and $e_A\notin J$. For an untouched
block $D$ and a form $\phi$ in $\mathcal L_D$, \cref{lem:app:blocks} gives a representative element $e\notin J$ with
$c(e)=\phi(u|_D)$ for all $c\in C$ and their extensions $u$ by zero; in stage one every block is a singleton, read by its
own element, or has order two with all three directions represented. If such an element lies in $J'\cup B$, both sides are zero
on $C'$. Hence $\mathfrak R=\mathfrak R_1$ is the image of $C'$ under a list of coordinate evaluations, possibly repeated. The space $C'$
is a section of $C$ with zero elements added, so $\dreg(C')\le\dreg(C)$, and repeating and dropping elements does not
increase $\dreg$ (\cref{lem:app:estimates}(4) and \cref{lem:arith:basic}(3)). So $\dreg(\mathfrak R)\le\xi$.
\end{proof}

We now attach the regular pieces with \cref{lem:dist:attach}. In $\mathfrak R$ duplicate the reading $\phi_A$ of each retained
part, and the single form of each untouched block of order one, so that every interface, a set of two or three
elements, carries only even vectors; this does not change $\dreg(\mathfrak R)$. For a part $A$ attach on the new elements $A$ the
space $V_A=\set{(\phi_A(p),\phi_A(p),p):p\in\proj{V_2}{A}}$, regular because $A$ is good and by parallel extension
(\cref{prop:dist:sums}). For an untouched block $D$ attach on the new elements $D$ the space
$V_D=\set{(\mathcal L_D(p),p):p\in\proj{V}{D}}$ (with the form duplicated if $D$ has order one), regular because $D$ is good.
Each $V_A$ and $V_D$ projects onto the even-weight space of its interface, since the forms are nonzero on a quotient
of dimension one or two. Let $\mathfrak R^+$ be the attached space. By \cref{lem:dist:attach},
$\dreg(\mathfrak R^+)\le3\dreg(\mathfrak R)\le3\xi$.

The projection of $\mathfrak R^+$ onto $X$ is $\proj{V_2}{X}$. Every $w\in\proj{V_2}{X}$ lies in it, together with its readings.
Conversely, let $x$ on $X$ be compatible with readings $\theta=\theta(w)$ for some $w\in\proj{V_2}{X}$. For a part $A$,
$x|_A-w|_A\in\proj{V_2}{A}$ has $\phi_A=0$, so it lies in $\sect{V_2}{A}$; for an untouched block $D$, $x|_D-w|_D$ lies in
$\proj{V}{D}$ and all forms of $\mathcal L_D$ vanish on it, so it lies in $\sect{V}{D}$. Both kinds of correction are vectors of
$\proj{V_2}{X}$ supported in $A$ or in $D$, by the inclusions displayed before the proof of \cref{claim:app:readings}. So
$x=w+\sum(\text{corrections})\in\proj{V_2}{X}$. Since $\dreg$ does not increase under projection,
$\dreg(\proj{V_2}{X})\le3\xi$.

\paragraph{The bounds.} In stage one, with $t\le2m$ and $\xi=a$,
\[
  \dreg(V)\le\xi_1:=\max\bigl(2\alpha+b,\ 3b,\ 2m+2m(2m+1)+c_k+3a\bigr),\qquad b=4m+2,
\]
and $\xi_1\ge\alpha$. In stage two $\dreg(V)\le\max(2\alpha+1,3,c_k+3\xi_1)$. Putting
$\alpha_k=\max(2\alpha+1,3,c_k+3\xi_1)$, which is at least $\alpha\ge a$, completes the induction; $\alpha_k$ depends
only on $k$ and $a$, since $m=m(k,a)$ and $c_k$ do.

\subsubsection{Part~(3)}

We need the normal form of a single device. Fix one device $\mathfrak D\le\F_2^2\times\F_2^{E_{\mathfrak D}}$, projecting onto $\F_2^2$, with marks $J$. Its \emph{private space}
$\mathfrak D^0=\set{x:(0,x)\in \mathfrak D}$ has a coordinate basis $P\subseteq E_{\mathfrak D}$, a set on which projection $\mathfrak D^0\to\F_2^P$ is bijective; let
$\varsigma:\F_2^P\to \mathfrak D^0$ be the inverse. Choose a linear map $\alpha:\F_2^2\to\F_2^{E_{\mathfrak D}}$ with $(z,\alpha(z))\in \mathfrak D$, and subtract
$\varsigma(\alpha(z)|_P)$ so that $\alpha(z)$ vanishes on $P$. Then
\[
  \mathfrak D=\set{(z,\ \alpha(z)+\varsigma(t)):z\in\F_2^2,\ t\in\F_2^P},
\]
and the element $e\in E_{\mathfrak D}$ reads $\alpha_e(z)+\varsigma_e(t)$ for linear forms $\alpha_e$ on $\F_2^2$ and $\varsigma_e$ on $\F_2^P$. We
call $\alpha_e$ the \emph{input part} of $e$ and the bits $t_p$ the \emph{private bits}. An element $p\in P$ has input part
zero and reads $t_p$. For $Q\subseteq E_{\mathfrak D}$ put
\[
  \Sigma_Q=\Bigl\{\textstyle\sum_{e\in Y}\alpha_e:\ Y\subseteq Q,\ \sum_{e\in Y}\varsigma_e=0\Bigr\}\le(\F_2^2)^* .
\]

\begin{stepclaim}[Pins impose marks]\label{claim:app:pins}
After pinning $Q\subseteq E_{\mathfrak D}$, the attainable inputs are the common kernel of $\Sigma_Q$, and $\Sigma_Q$ is spanned by
$\Sigma_Q\cap J$. Every nonzero input part is a mark, and every mark is a sum of input parts. If $j(z)=j(z')$ for all
$j\in J$, then for every $Q$ the sets $\set{x:(z,x)\in \mathfrak D,\ x|_Q=0}$ and $\set{x:(z',x)\in \mathfrak D,\ x|_Q=0}$ coincide.
\end{stepclaim}

\begin{proof}
An input $z$ is attainable when the linear system $\varsigma_e(t)=\alpha_e(z)$, $e\in Q$, has a solution $t$. Over a field
this holds exactly when every combination of the equations with vanishing left side has vanishing right side, which
says that $z$ annihilates $\Sigma_Q$. A set $Y\subseteq Q$ with $\sum_Y\varsigma_e=0$ is a disjoint union of inclusion-minimal
nonempty such sets: remove a minimal one and repeat. If $Y_1$ is minimal, the only subsets of $Y_1$ with vanishing
$\varsigma$-sum are $\emptyset$ and $Y_1$, so $\Sigma_{Y_1}=\set{0,\eta}$ with $\eta=\sum_{Y_1}\alpha_e$. If
$\eta\ne0$, pinning $Y_1$ leaves exactly $\ker\eta$, so $\eta\in J$. Hence $\Sigma_Q$ is spanned by marks.

For $e\notin P$ write $\varsigma_e=\sum_{p\in P_e}\varsigma_p$ with $P_e\subseteq P$; the forms $\varsigma_p$ are the coordinate forms.
The only nonempty subset of $P\cup\set e$ with vanishing $\varsigma$-sum is $P_e\cup\set e$, so $\Sigma_{P\cup\set
e}=\set{0,\alpha_e}$, and $\alpha_e$ is a mark if it is nonzero. Conversely, if pins $Q$ leave $\ker j$, then
$\Sigma_Q=\set{0,j}$, so $j$ is a sum of input parts. For the last claim, $z+z'$ is annihilated by every mark, hence
by every input part, so $\alpha(z)=\alpha(z')$, and both sets equal $\set{\alpha(z)+\varsigma(t):\varsigma_e(t)=\alpha_e(z)
\text{ for }e\in Q}$.
\end{proof}

\paragraph{Proof of part~(3).} Let $V'$ be a graphic frame with vertex set $\Theta$, columns $x_e=(p_e,d_e)\in\ev(\Theta)\oplus \Pi_C$
for $e\in C$, and sets $T_C$, with $\dist(V,V')\le a$ and every cell satisfying $\dreg(\proj{V'}{C})\le a$ or
$\bw(M(\proj{V'}{C}))\le a$. Recall that $V'$ is the space of all value vectors $(\psi(x_e))_{e\in E}$ of linear forms
$\psi$ on the ambient space $\ev(\Theta)\oplus\bigoplus_C\Pi_C$.

\emph{Layer number and cell bounds.} By \cref{lem:arith:lipschitz}, $\layers(V')\le k+\dsym(V,V')\le k+2a$, and every cell
projection has layer number at most $k+2a$. In the width case part~(2) gives
$\dreg(\proj{V'}{C})\le a'=2(k+2a)a$. So every cell has $\dreg(\proj{V'}{C})\le a'$, and $a'\ge a$ because $a$ is an integer.

\emph{Normal form.} Adding new vertices to $\Theta$ and to the sets $T_C$ does not change $V'$ or the frame conditions, since
forms on $\ev(\Theta)$ extend to the larger even-weight space; so we may assume $\abs{T_C}=3$ for every cell. We may also
replace $\Pi_C$ by the span of the private parts $d_e$, $e\in C$. Choose $B_C\subseteq C$ such that $(d_b)_{b\in B_C}$ is a
basis of $\Pi_C$, and let $\eta_C:\Pi_C\to\ev(\Theta)$ be the linear map with $\eta_C(d_b)=p_b$ for $b\in B_C$. The invertible
map $(p,(d_C)_C)\mapsto(p-\sum_C\eta_C(d_C),(d_C)_C)$ of the ambient space carries the columns to new columns with the
same row space $V'$ and the same private parts, and the public part of a sum with zero private part does not change. Now
every column $b\in B_C$ has public part zero. For any $e\in C$ write $d_e=\sum_{b\in S}d_b$ with $S\subseteq B_C$; the sum
$x_e+\sum_{b\in S}x_b$ has zero private part, so its public part, which is the new public part of $x_e$, is an even
vector supported in $T_C$. Hence after the change $p_e\in\ev(T_C)$ for every $e\in C$.

\emph{The compression.} Identify $I_C=\ev(T_C)^*$ with $\F_2^2$. The cell $C$ gives the device
\[
  \mathfrak D_C=\set{\bigl(\psi|_{\ev(T_C)},\ (\psi(p_e)+\chi(d_e))_{e\in C}\bigr):\psi\in\ev(\Theta)^*,\ \chi\in \Pi_C^*},
\]
which projects onto $I_C$. Its marks are nonzero forms on $I_C$, that is, nonzero vectors of $\ev(T_C)$, which are the
three pairs of $T_C$; let $J_C$ be the set of marks of $\mathfrak D_C$, so $m_C(\zeta)=(\zeta(\pi))_{\pi\in J_C}$. Let
$\Xi$ be the space on $\bigsqcup_CJ_C$ of all vectors $((\psi(\pi))_{\pi\in J_C})_C$ with $\psi\in\ev(\Theta)^*$. Then
$\proj{\Xi}{J_C}=m_C(I_C)$, with $E_0=\emptyset$ and the cells as the sets $E_C$. We claim that $V'$ is the expansion of
$\Xi$ in the sense of \cref{def:dist:amalgam}(3). Every $x\in V'$ has the form $x_e=\psi(p_e)+\chi_C(d_e)$, and taking
$\zeta_C=\psi|_{\ev(T_C)}$ shows that $x$ lies in the expansion. Conversely, let $x$ lie in the expansion, with inputs
$\zeta_C$ and a form $\psi$ such that $m_C(\zeta_C)=m_C(\psi|_{\ev(T_C)})$ for every $C$. By the last assertion of \cref{claim:app:pins} with $Q=\emptyset$, $x|_C$
lies in the fiber of $\psi|_{\ev(T_C)}$, so $x_e=\psi_C(p_e)+\chi_C(d_e)$ for some $\psi_C$ agreeing with $\psi$ on
$\ev(T_C)$ and some $\chi_C$. Since $p_e\in\ev(T_C)$, this is $x_e=\psi(p_e)+\chi_C(d_e)$, and the forms $\chi_C$ on the
separate summands $\Pi_C$ combine with $\psi$ into one form on the ambient space; so $x\in V'$.

\emph{The center is regular.} Every form $\psi$ on $\ev(\Theta)$ is the restriction of a form on $\F_2^\Theta$, a vertex potential
$y$, and then $\psi(\set{u,v})=y_u+y_v$. So $\Xi$ is the space of edge differences of vertex potentials of the graph on
$\Theta$ with one edge $uv$ for each mark $\set{u,v}$. It is the binary row space of the incidence matrix of any orientation
of this graph, which is TU \cite[Section~19.3, Example~2]{Schrijver}, so $\dreg(\Xi)=0$.

\emph{Conclusion.} By \cref{thm:dist:compress}(1) there is a function $\Psi$ of three integers with
\[
  \dreg(V')\le\Psi\bigl(\layers(V'),\dreg(\Xi),\max_C\dreg(\proj{V'}{C})\bigr).
\]
Hence
\[
  \dreg(V)\le a+\dreg(V')\le a+\Psi(k+2a,0,a'),
\]
where we replace $\Psi$ by its running maximum over smaller arguments, so that it is nondecreasing in each argument.
This depends only on $k$ and $a$. The proof of \cref{thm:dist:compress}(1) uses part~(1) of the present theorem and no
other part, so the argument is not circular.

\subsubsection{Part~(4)}

Let $V=\row\binom{M}{P}$ with $\dreg(\row M)\le a$ and $\abs{Pz}\le2$ for every elementary $z\in\ker M$. Append to $P$
the sum of its rows and then zero rows, to obtain a matrix $P'$ with row set $T$, $\abs{T}\ge4$, whose columns have
even weight. The row space is unchanged, $V=\row\binom{M}{P'}$. Consider the columns $x_e=(M_e,P'_e)$ in
$\F_2^{\mathrm{rows}(M)}\oplus\F_2^T$, the public space $0\oplus\ev(T)$, and one parent $E$.

\emph{Hypotheses of \cref{lem:app:cells}.} The direct-sum condition is empty for one parent. Let $S\subseteq E$ and let $v$
lie in the span of $(x_e)_{e\in S}$ and in the public space. Then $v=\sum_ez_ex_e$ with $z\in\ker M$ supported in $S$, and
$v=(0,P'z)$. By \ref{item:app:decomp}, $z$ is a sum of elementary vectors $z_i$ of $\ker M$ supported in $S$. Each $P'z_i=(Pz_i,\ones\T Pz_i)$ is zero or a pair,
because $\abs{Pz_i}\le2$, and $(0,P'z_i)$ lies in the span of $(x_e)_{e\in S}$. So the intersection is generated by pairs.

\emph{The frame.} \Cref{lem:app:cells} gives cells $\mathcal C$, a vertex set $\Theta\supseteq T$, private spaces $\Pi_C$, an
injective map $\Upsilon$ and sets $T_C$. Every linear form on the image of $\Upsilon$ extends to the ambient space, and composing
with $\Upsilon$ gives every linear form on the domain; hence the columns $\Upsilon(x_e)$ have the same row space $V$. So $V$
itself is a graphic frame with small cells $\mathcal C$, at distance zero from itself.

\emph{The cell bounds.} Fix a cell $C$. A form $\chi$ on $\Pi_C$, composed with the projection to $\Pi_C$ and with $\Upsilon$,
gives a form $\omega$ on the domain that vanishes on the public space and on the columns of the other cells. The domain
lies in $\F_2^{\mathrm{rows}(M)}\oplus\ev(T)$, so it meets $0\oplus\F_2^T$ only in the public space, and $\omega$ extends to a
form that vanishes on $0\oplus\F_2^T$. So the extension has the form $(m,q)\mapsto\psi(m)$ for a form $\psi$, its row
$(\omega(x_e))_e=(\psi(M_e))_e$ lies in $\row M$, and it vanishes outside $C$. These private rows thus span a space $B_C\le\sect{(\row M)}{C}\le\proj{V}{C}$. Further, $\dim
\proj{V}{C}$ is the rank of $(\Upsilon(x_e))_{e\in C}$ and $\dim B_C$ is the rank of their private parts, so
$\dim\proj{V}{C}-\dim B_C$ is the dimension of the space of sums $\Upsilon(\sum_{e\in S}x_e)$, $S\subseteq C$, with zero
private part. Their public parts lie in $\ev(T_C)$, of dimension at most two. Hence
\[
  \dreg(\proj{V}{C})\le\dist\bigl(\proj{V}{C},\sect{(\row M)}{C}\bigr)+\dreg(\sect{(\row M)}{C})\le2+a,
\]
using that $\dreg$ does not increase on minors. Part~(3), applied with $a+2$ in place of $a$ and $V'=V$, bounds $\dreg(V)$
in terms of $k$ and $a$. This completes the proof of \cref{thm:dist:reduction}.

\subsection{Proof of compression stability}\label{sec:app:compress}

This subsection proves \cref{thm:dist:compress}. Part~(1) analyzes a single device and shows that a device compression
is a minor followed by disjoint star conversions; parts~(2) and~(3) follow the sequences of edits and compressions
used in \cref{sec:amalgam}. The notation is that of \cref{def:dist:amalgam}, and $\bw$ abbreviates $\bw(M(\cdot))$.

\paragraph{Estimates used throughout.}
All spaces are binary.
\begin{enumerate}
  \item If $\dist(X,Y)\le t$ on common elements, then $\abs{\dim\proj XA-\dim\proj YA}\le t$,
  $\abs{\conn_X(A)-\conn_Y(A)}\le2t$ for every $A$, and $\abs{\bw(X)-\bw(Y)}\le2t$. The first two follow as in the proof of
  \cref{lem:app:estimates}(2), applied to $X\cap Y$ inside $X$ and inside $Y$; for the third, evaluate a fixed tree.
  \item For the columns $(c_e)_{e\in E}$ of a row basis of $X$, $\conn_X(A)=\dim(\operatorname{span}c_A\cap
  \operatorname{span}c_{E\setminus A})$, by \eqref{eq:app:boundary}.
  \item Comparison with the zero space and with the full space gives $\dreg(X)\le\min(\dim X,\abs E-\dim X)$, and every
  cut order is at most both numbers, so $\bw(X)\le\min(\dim X,\abs E-\dim X)$ as well.
\end{enumerate}
Every coordinate minor of $X$ has the form $\proj{(\sect X{E\setminus Q})}K$ with $Q\cap K=\emptyset$; we call $Q$ the
\emph{pins} and $E\setminus(Q\cup K)$ the \emph{deletions}. By the duality identities of \cref{sec:prelim}, the
orthogonal complement of a minor of $X$ is the minor of $X^\perp$ with pins and deletions exchanged (\emph{minor
duality}), and the layer number does not increase on minors and is invariant under orthogonal complements
(\cref{lem:arith:basic}(5)).
The cut space $\cut(H)\le\F_2^{E(H)}$ of a graph $H$ consists of the vectors $(u_x+u_y)_{xy\in E(H)}$ with
$u\in\F_2^{V(H)}$. It is regular, since the vertex-arc incidence matrix of a directed graph is TU
\cite[Section~19.3, Example~2]{Schrijver}.

\paragraph{Stars.}
A \emph{star} of a space $X$ on $F\sqcup\set{s_1,s_2,s_3}$ is the triple $s=(s_1,s_2,s_3)$ when $X$ contains the vector
that is $1$ on $s$ and $0$ elsewhere. The \emph{pair-sum map} is $\pi(s)=(s_1+s_3,\,s_2+s_3,\,s_1+s_2)$, and the
\emph{star conversion} of $X$ is $X'=\set{(x,\pi s):(x,s)\in X}$ on $F\sqcup\set{m_1,m_2,m_3}$. The matrix of $\pi$ is
symmetric, its image is $\ev(\set{m_1,m_2,m_3})$ and its kernel is spanned by $(1,1,1)$. Since $X$ contains this kernel,
$X=\set{(x,s):(x,\pi s)\in X'}$. Each two of the pairs $\set{1,3},\set{2,3},\set{1,2}$ meet in exactly one index, and
$m_1,m_2,m_3$ are the sums over these pairs. The space $\set{(\pi y,y):y\in\F_2^3}$ on six elements is the cut space
$\cut(K_4)$: with potentials $0,y_1,y_2,y_3$ on vertices $v_0,\dots,v_3$, the coordinates $y_k$ are the edges $v_0v_k$ and
the coordinates of $\pi y$ are the edges $v_1v_3$, $v_2v_3$ and $v_1v_2$. So $\cut(K_4)$ is regular, and its projection
onto the three coordinates $\pi y$ is $\ev(3)$.

\paragraph{Devices.}
We use the normal form of a single device and \cref{claim:app:pins}, both given at the start of the proof of
\cref{thm:dist:reduction}(3).

\begin{stepclaim}[Extraction]\label{claim:app:extract}
Every device has one of the following minors, obtained by pinning private bits and elements of input part zero and
deleting the other elements; the pins are satisfiable by private bits for every input $z$.
\begin{enumerate}
  \item A \emph{direct} minor: one surviving element for each mark $j\in J$, reading $j(z)$.
  \item A \emph{star} minor, when $J=\set{a,b,a+b}$: three surviving elements reading $(a(z)+t,\ b(z)+t,\ t)$, with $t$
  a free private bit.
\end{enumerate}
If $J=\set{a,b}$ with $a\ne b$, then moreover $E_{\mathfrak D}=E_a\sqcup E_b$ and $\mathfrak D$ is the product of a space on $E_a$ depending on
the input through $a(z)$ and a space on $E_b$ depending on it through $b(z)$, with disjoint private bits.
\end{stepclaim}

\begin{proof}
Let $A$ be the set of distinct nonzero input parts. By \cref{claim:app:pins}, $A\subseteq J$ and $J$ consists of nonzero
sums of elements of $A$. If $\abs A\ne2$, the nonzero sums of elements of $A$ are the elements of $A$, so $J=A$.
Whenever $J=A$, pin $P$, keep one element of each input part in $A$ and delete the rest; the pins only force $t=0$, and
the survivors form the direct minor.

It remains to treat $\abs A=2$. Write $A=\set{a,b}$; then $J=A$ or $J=\set{a,b,a+b}$. Form the graph $H$ on $P$ in which $p\ne p'$ are adjacent when
some element of input part zero has both in the support of its $\varsigma$. Color $p$ by $a$ (respectively $b$) when $p$ lies in
the support of $\varsigma_e$ for some $e$ with $\alpha_e=a$ (respectively $b$).

Suppose some component of $H$ contains bits of both colors. Take a shortest path $p_1,\dots,p_r$, $r\ge1$, from an
$a$-colored to a $b$-colored bit, with linking elements $e_1,\dots,e_{r-1}$ of input part zero, and elements $e_a,e_b$ of
input parts $a,b$ whose supports contain $p_1$ and $p_r$. By minimality, the support of $\varsigma_{e_i}$ meets the path
exactly in $\set{p_i,p_{i+1}}$, and the support of $\varsigma_{e_a}$ (respectively $\varsigma_{e_b}$) meets it only in $p_1$
(respectively $p_r$): another path bit in it would carry the same color and give a shorter path. Pin the bits of $P$
off the path and the elements $e_1,\dots,e_{r-1}$, keep $e_a,e_b,p_1$, and delete the rest. The pins say $t_p=0$ off the
path and $t_{p_i}=t_{p_{i+1}}$, which leaves one free bit $t$ and every input; the survivors read $a(z)+t$, $b(z)+t$
and $t$. Pinning $e_a$ and $e_b$ in this minor leaves the inputs with $a(z)=b(z)$, so $a+b\in J$.

Suppose no component has both colors. Put into $E_b$ the elements of input part $b$ and the elements of input part zero
whose $\varsigma$-support lies in a component containing a $b$-colored bit, and put all other elements into $E_a$. The
support of an element of input part zero is a clique of $H$, hence lies in one component, and the supports of elements of
input part $a$ consist of $a$-colored bits. So the elements of $E_a$ and $E_b$ read disjoint sets of private bits, and
those of $E_a$ depend on $z$ through $a(z)$ only. Since $a$ and $b$ are distinct nonzero forms on $\F_2^2$, the pair
$(a(z),b(z))$ takes all four values, so $\mathfrak D$ is the stated product. A set $Y$ with vanishing $\varsigma$-sum then splits into
its parts in $E_a$ and $E_b$, each with vanishing $\varsigma$-sum, so $\Sigma_Q=\Sigma_{Q\cap E_a}+\Sigma_{Q\cap E_b}$ with
$\Sigma_{Q\cap E_a}\le\set{0,a}$ and $\Sigma_{Q\cap E_b}\le\set{0,b}$. Hence $\Sigma_Q\ne\set{0,a+b}$ for every $Q$,
and $a+b\notin J$ by \cref{claim:app:pins}.

So $J=\set{a,b,a+b}$ forces the first case, which gives the star minor, and $J=\set{a,b}$ forces the second case, which
gives the product; there the direct minor is the one described first.
\end{proof}

Perform in every device of $V\to \bar V$ the minor of \cref{claim:app:extract} simultaneously, and nothing on $E_0$. Call
the result $\hat V$. Since the pins of each device are satisfiable for every input,
\[
  \hat V=\set{(x,(r_i)_i):\exists(x,y)\in \bar V\ \text{with}\ r_i=y_i\ \text{for direct devices and}\ \pi(r_i)=y_i\
  \text{for star devices}},
\]
where we identify each direct survivor with the mark it reads and use $\proj{\bar V}{J_i}\subseteq m_i(\F_2^2)$. Each star
device gives a star of $\hat V$, taking $y=0$ and $t=1$. Hence $\bar V$ is obtained from the minor $\hat V$ of $V$ by star conversion
at pairwise disjoint stars.

\begin{stepclaim}[Star conversion keeps nonregular layers]\label{claim:app:layers}
If $X'$ is the star conversion of $X$ at a star, then $\layers(X')\le\layers(X)$.
\end{stepclaim}

\begin{proof}
Fix an ordered partition of the elements of $X'$, and let $\ell(m)$ denote the index of the part containing the mark $m$.
Name the marks $m,m',m''$ with $\ell(m)\le\ell(m')\le\ell(m'')$, and let $s_0$ be the common index of the pairs of $m$ and
$m'$ and $s_m$, $s_{m'}$ their other indices, so that $m=s_m+s_0$, $m'=s_{m'}+s_0$ and $m''=s_m+s_{m'}$. Parts not
containing marks carry the same elements in $X$ and in $X'$.

\emph{Case $\ell(m)<\ell(m'')$.} Partition the elements of $X$ by replacing $m$ by $s_m$ and $m'$ by $s_{m'}$, dropping
$m''$, and inserting the part $\set{s_0}$ just before the part of $m$. Vectors of $X$ and $X'$ agree on $F$, so layers
before $\set{s_0}$ coincide, and the singleton layer is regular. Let $X_0$ be the vectors of $X$ with $s_0=0$. The map
$(x,s)\mapsto(x,\pi s)$ is injective on $X_0$, since its kernel is spanned by the all-ones vector on the star, and maps
$X_0$ onto $X'$, since of the two preimages $s$ and $s+(1,1,1)$ one has $s_0=0$. On $X_0$ the mark $m$ reads $s_m$, $m'$
reads $s_{m'}$, and $m''$ reads $s_m+s_{m'}$. Hence every later layer of $X'$ is the corresponding layer of $X$ with the
column $m''$ adjoined if $m''$ lies in that part. Pinning $m''$ adds no condition, as $m$ and $m'$ are pinned no later.
In the part of $m''$ the mark $m$ is already pinned, so $m''$ reads the same as $m'$ and is a parallel copy of $m'$ or
a zero column. Adjoining such a column preserves regularity and nonregularity (\cref{prop:dist:sums} and
\cref{lem:arith:basic}).

\emph{Case $\ell(m)=\ell(m'')$.} Partition $X$ by replacing the three marks by $s_1,s_2,s_3$. Earlier layers coincide,
and so do later ones: a vector of $X$ with $\pi s=0$ has $s\in\set{0,(1,1,1)}$, and adding the star vector makes $s=0$. Let
$N$ and $N'$ be the layers of $X$ and $X'$ on the part of the marks, so $N'=\set{(x,\pi s):(x,s)\in N}$. The star vector
vanishes on the earlier parts, so it lies in $N$, and every vector of $N^\perp$ has even weight on the star. As $\pi$ is
symmetric,
\[
  (N')^\perp=\set{(x,y):(x,\pi y)\in N^\perp}.
\]
Suppose $N$ is regular. Attach $\cut(K_4)$ to $N^\perp$ along the star, with new elements $y$: by \cref{lem:dist:attach},
applied with interface the star and $\proj{\cut(K_4)}{\text{star}}=\ev(3)$, the space $\set{(w,y):w\in N^\perp,\ w|_{\text{star}}
=\pi y}$ is regular, and its projection forgetting the star is $(N')^\perp$. So $N'$ is regular by \cref{lem:arith:basic}.

In both cases every nonregular layer of $X'$ corresponds to a nonregular layer of $X$ along one ordered partition, and
$\layers(X')\le\layers(X)$.
\end{proof}

\begin{proof}[Proof of \cref{thm:dist:compress}(1)]
By \cref{claim:app:layers}, applied once per star, and by minor monotonicity of $\layers$,
$\layers(\bar V)\le\layers(\hat V)\le\layers(V)$.

For the bound put $a=\max_i\dreg(\proj{V}{E_i})$, with $a=0$ if there are no devices, and $h=\dreg(\bar V)$. Let $V^+$ be the space of tuples
$(x,(x_i)_i,(z_i)_i)$ with $(x,(m_i(z_i))_i)\in \bar V$ and $(z_i,x_i)\in \mathfrak D_i$; then $V$ is its projection forgetting the
inputs. Fix a device $i$, and let $V_0\le V$ be the image of the tuples with $z_i=0$, of codimension at most two. If two
vectors of $V_0$ have parts $(u,v)$ and $(u',v')$ on $(E\setminus E_i,E_i)$, then $(u,v')\in V_0$, because $(0,v')\in \mathfrak D_i$
and the other coordinates of a witness of $(u,v)$ remain valid. So $V_0$ is the product of its two projections, each
contained in the corresponding section of $V$, and
\begin{equation}\label{eq:app:devicecut}
  \conn_V(E_i)=\dim V-\dim\sect{V}{E_i}-\dim\sect{V}{E\setminus E_i}\le2 .
\end{equation}

Let $\tilde V$ be an internally four-connected minor of $V$, with pins $Q$ and survivors $K$. If $\tilde V$ has at most six elements,
then $\dreg(\tilde V)\le3$ by estimate~(3). Assume $\tilde V$ has at least seven elements and write $K_i=K\cap E_i$.

\emph{Some $K_i$ has at least four elements.} By \eqref{eq:app:devicecut} and minor monotonicity,
$\conn_{\tilde V}(K_i)\le2$, so internal four-connectivity leaves at most three survivors $O$ outside $E_i$. The vectors of $V$
vanishing on $Q\setminus E_i$, restricted to $E_i$, form a space between $\sect{V}{E_i}$ and $\proj{V}{E_i}$, hence within
distance $\conn_V(E_i)\le2$ of $\proj{V}{E_i}$. The space $\proj{\tilde V}K_i$ is a minor of it, so
$\dreg(\proj{\tilde V}{K_i})\le a+2$ by \cref{lem:arith:basic}. Finally $\dist(\tilde V,\proj{\tilde V}{K_i}\oplus0_O)\le\abs O\le3$: the two
spaces meet in $\sect{\tilde V}{K_i}\oplus0_O$, and both $\dim \tilde V-\dim\sect{\tilde V}{K_i}=\dim\proj{\tilde V}O$ and $\conn_{\tilde V}(K_i)$ are at most
$\abs O$. Zero columns do not change the distance to regularity, so $\dreg(\tilde V)\le a+5$.

\emph{Every $K_i$ has at most three elements.} For each device let $Q_i=Q\cap E_i$, let $A_i\le\F_2^2$ be the inputs left
by these pins, the common kernel of the marks they impose (\cref{claim:app:pins}), and let
$F_i(z)=\set{x|_{K_i}:(z,x)\in \mathfrak D_i,\ x|_{Q_i}=0}$ for $z\in A_i$. This is a coset of $F_i(0)$, and it depends on $z$
only through $m_i(z)$ by \cref{claim:app:pins}; write $F'_i(m_i(z))=F_i(z)$. Unwinding the definitions, with $Q_0=Q\cap E_0$ and $K_0=K\cap E_0$,
\begin{equation}\label{eq:app:Vform}
  \tilde V=\set{(x|_{K_0},(r_i)_i):(x,y)\in \bar V,\ x|_{Q_0}=0,\ y_i\in m_i(A_i),\ r_i\in F'_i(y_i)} .
\end{equation}
Taking all other inputs zero shows $F_i(0)\subseteq\sect{\tilde V}{K_i}$. The vectors of $\tilde V$ with a witness $z_i=0$ have
codimension at most $\dim A_i$ and form a product across $(K_i,K\setminus K_i)$, so $\conn_{\tilde V}(K_i)\le\dim A_i$ as in
\eqref{eq:app:devicecut}. Since $\tilde V$ is three-connected and $K\setminus K_i$ has at least four elements,
$\min(2,\abs{K_i})\le\conn_{\tilde V}(K_i)\le\dim A_i$.

If $\abs{K_i}\le2$, then $\conn_{\tilde V}(K_i)\ge\abs{K_i}$ forces $\sect{\tilde V}{K_i}=0$ and $\proj{\tilde V}{K_i}=\F_2^{K_i}$. So
$F_i(0)=0$, and each survivor $e$ reads a linear form $\ell_e$ on $A_i$, nonzero and, for two survivors, independent.
Pinning $e$ as well leaves $A_i\cap\ker\ell_e$, so the marks imposed by $Q_i\cup\set e$ include one, $j_e$, with
$j_e|_{A_i}=\ell_e$; for two survivors these marks differ.

If $\abs{K_i}=3$, then $\dim A_i=2$, so $A_i=\F_2^2$, and $\conn_{\tilde V}(K_i)=2$. Every pair of survivors has
$\conn_{\tilde V}\ge2$, so $\tilde V$ has no nonzero vector supported on two of them. If $\dim\proj{\tilde V}{K_i}=2$, then $\sect{\tilde V}{K_i}=0$,
$F_i(0)=0$, and the survivors read three pairwise independent forms, which are the three nonzero forms on $\F_2^2$; by
the argument just given each is a mark. If $\dim\proj{\tilde V}{K_i}=3$, then $F_i(0)\ne0$, as the image of a two-dimensional
input space has dimension at most $2+\dim F_i(0)$. Then $\sect{\tilde V}{K_i}$ has dimension one, so it equals $F_i(0)$, and it
is spanned by $(1,1,1)$, the only vector not supported on a pair. So $F_i(z)$ is a coset of $\set{0,(1,1,1)}$, and the three pair sums of the
survivors are linear forms of $z$. They are nonzero, as every pair projects onto $\F_2^2$, and distinct, since two equal pair sums would make two
survivors agree on every vector of $\tilde V$; so they are the three nonzero forms. Pinning a pair leaves exactly the kernel of its pair sum, so each is
a mark, and the survivors form a star of $\tilde V$ whose pair sums read the three marks.

Now pin in $\bar V$ the elements $Q_0$ and, in each device, the marks imposed by $Q_i$; call the result $\bar V^\circ$, so
$\dreg(\bar V^\circ)\le h$. Every vector of $\bar V^\circ$ has even weight on the three marks of each device of the last kind. Attach
a copy of $\cut(K_4)$ there and project onto $K_0$, the marks $j_e$, and the new elements. By \eqref{eq:app:Vform} and the
description of the fibers, the result is $\tilde V$ after relabeling. \Cref{lem:dist:attach} gives $\dreg(\tilde V)\le3h$.

Thus every internally four-connected minor of $V$ has distance at most $\max(a+5,3h)$, and
\cref{thm:dist:reduction}(1), applied with $k=\layers(V)$, bounds $\dreg(V)$ in terms of $\layers(V)$, $a$ and $h$.
\end{proof}

\paragraph{Graphic amalgams as frames.}
Part~(2) excludes graphic amalgams through the following lemma.

\begin{lemma}[Amalgams are dual frames]\label{lem:app:amalgamframe}
Let $V$ be a graphic amalgam across a partition $E=A\sqcup B$. Then $V^\perp$ is a graphic frame with small cells on a
partition $\mathcal C$ of $E$ that refines $\set{A,B}$, and $\conn_V(X)\le2$ for every cell $X\in\mathcal C$.
\end{lemma}

\begin{proof}
Let $V=\set{(x,y)\in S_A\times S_B:p_A(x)=p_B(y)}$ with $p_A,p_B$ into $\ev(T)$. Enlarging $T$ by isolated vertices we
may assume $\abs T\ge4$, since $\ev(T)$ embeds in $\ev(T')$ for $T\subseteq T'$. Extend $p_A$ linearly to
$\tilde p_A:\F_2^A\to\ev(T)$, and choose a matrix $M_A$ with $\ker M_A=S_A$; similarly for $B$. In the space
$\ev(T)\oplus\F_2^{r_A}\oplus\F_2^{r_B}$, where $r_A,r_B$ are the numbers of rows of $M_A,M_B$, put
$x_e=(\tilde p_A(1_e),M_A1_e,0)$ for $e\in A$ and $x_e=(\tilde p_B(1_e),0,M_B1_e)$ for $e\in B$. A vector $c\in\F_2^E$
satisfies $\sum_ec_ex_e=0$ exactly when $c_A\in S_A$, $c_B\in S_B$ and $p_A(c_A)=p_B(c_B)$, that is, when $c\in V$. So
the columns $x_e$ represent $V^\perp$.

Apply \cref{lem:app:cells} with the parents $A$ and $B$ and public space $\ev(T)\oplus0$. The spaces spanned by the two
parents modulo the public space lie in $\F_2^{r_A}$ and $\F_2^{r_B}$, so they form a direct sum. For $Y\subseteq A$,
the intersection of $\operatorname{span}\set{x_e:e\in Y}$ with the public space consists of the vectors $p_A(c)$ for the
vectors $c\in S_A$ supported in $Y$. By \ref{item:app:decomp}, every such vector is a sum of elementary vectors of $S_A$ with pairwise disjoint supports in $Y$. Their
images have weight at most two and even weight, so they are zero or pairs, and the intersection is generated by pairs.
The same holds for $B$.

\Cref{lem:app:cells} gives cells $\mathcal C$ refining $\set{A,B}$, a vertex set $T'\supseteq T$, private spaces
$\Pi_X$ and an injective linear map $\Upsilon$ on the span of the $x_e$ with the properties listed there. The columns
$\Upsilon(x_e)$ have the same linear dependences as the $x_e$, so they represent $V^\perp$, and they form a graphic frame
with small cells on $\mathcal C$ in the sense of \cref{def:dist:amalgam}. For a cell $X$, estimate~(2) gives
$\conn_{V^\perp}(X)=\dim(\operatorname{span}\Upsilon(x_X)\cap\operatorname{span}\Upsilon(x_{E\setminus X}))$. A vector in both
spans has zero part in $\Pi_X$, by the second span, and in every other private space, by the first, so it is the public
part of a sum $\sum_{e\in Y}\Upsilon(x_e)$ with $Y\subseteq X$ and zero private part. Its support lies in a set $T_X$ of at
most three vertices, so it lies in $\ev(T_X)$, of dimension at most two. Hence $\conn_V(X)=\conn_{V^\perp}(X)\le2$.
\end{proof}

\paragraph{Proof of part~(2).}
Along the sequence, \emph{bounded} means bounded by a constant independent of the term, and assertions are claimed for
all but finitely many terms. Let $b_1,b_2$ bound the two edits, $\dist(V,V_1)\le b_1$ and $\dist(Y_1,V_2)\le b_2$, where
$Y_1\in\set{\bar V_1,\bar V_1^\perp}$ is the choice made in round two. Let $E'_j$ be the element set of $V_j$ (so $E'_1=E$
and $E'_2=E'$), write $E^{(j)}_i$ for the device sets of round $j$, and let $\omega_j$ be the least width
$\bw(\proj{V_j}{E'_j\setminus E^{(j)}_i})$ over the devices of round $j$, with $\omega_j=\infty$ if round $j$ has no
devices, so $\omega_j\to\infty$.

\emph{Majority assignment.} Let $V_j\to \bar V_j$ be either compression. Split every device with two marks into the two factors
of \cref{claim:app:extract}, and regard each element of $E_0$ as a factor whose only mark is itself. Every factor now has
zero, one or three marks, and its outputs depend on the inputs only through its marks. Let $(I,\bar I)$ be a cut of $\bar V_j$
of order $c$. Assign each factor to the shore containing the majority of its marks, arbitrarily if it has none, and let
$S$ be the union of the physical elements of the factors assigned to $I$. Write $M_I$ for the marks in $I$ of factors
assigned to $\bar I$.
\begin{enumerate}
  \item[(a)] The physical cut has order $\conn_{V_j}(S)\le c$. Indeed, let $\bar V_j^\sharp=\sect{\bar V_j}I\oplus\sect{\bar V_j}{\bar I}$, of codimension $c$ in $\bar V_j$, and let
  $V_j^\sharp$ be the set of vectors of $V_j$ with a witness in $\bar V_j^\sharp$. The map $V_j^+\to \bar V_j$,
  $(x,(x_i),(z_i))\mapsto(x,(m_i(z_i)))$, is onto, since $\proj{\bar V_j}{J_i}\subseteq m_i(\F_2^2)$ and each $\mathfrak D_i$ projects onto
  $\F_2^2$; so the preimage of $\bar V_j^\sharp$ has codimension $c$, and $V_j^\sharp$ has codimension at most $c$ in $V_j$. Write a witness as $y_I+y_{\bar I}$. On a factor with three marks assigned to $I$, the vector
  $y_{\bar I}$ vanishes on two marks, hence on all three, since the marks sum to zero. So the outputs on $S$ depend on
  $y_I$ only, those on $E\setminus S$ on $y_{\bar I}$ only, and $V_j^\sharp$ is a product across $(S,E\setminus S)$.
  As in \eqref{eq:app:devicecut}, $\conn_{V_j}(S)\le c$.
  \item[(b)] The marks $M_I$ satisfy $\dim\proj{\bar V_j}{M_I}\le c$. Each mark in $M_I$ is the sum of the two other marks of its factor, which lie in
  $\bar I$. So in a row basis the columns of $M_I$ lie in the spans of the columns of $I$ and of $\bar I$, whose
  intersection has dimension $c$ by estimate~(2).
\end{enumerate}

\emph{Round one.} Since $\dist(V,V_1)\le b_1$, we have $\layers(V_1)\le k+2b_1$ by \cref{lem:arith:lipschitz} and
$\dreg(V_1)\ge\dreg(V)-b_1$ by \cref{lem:prelim:regular}, and
$\conn_V(E^{(1)}_i)\le2+2b_1$ by \eqref{eq:app:devicecut} and estimate~(1). Since $\abs{E\setminus E^{(1)}_i}\ge\omega_1>s(2+2b_1)$ eventually, the
smaller-shore bound gives $\abs{E^{(1)}_i}\le s(2+2b_1)$ and hence $\dreg(\proj{V_1}{E^{(1)}_i})\le s(2+2b_1)$. Part~(1) gives
$\layers(\bar V_1)\le k+2b_1$, and if $\dreg(\bar V_1)$ were bounded along a subsequence, part~(1) would bound $\dreg(V_1)$ there.
So $\dreg(\bar V_1)\to\infty$. For a cut $(I,\bar I)$ of $\bar V_1$ of order $c$, (a) and estimate~(1) give
$\conn_V(S)\le c+2b_1$, so $S$ or $E\setminus S$ has at most $s(c+2b_1)$ elements. If $S$ does, then $I$ consists of at
most $\abs S$ elements of $E_0$, at most three marks for each factor assigned to $I$, each of which has a physical element in
$S$, and the marks $M_I$; by (b), $\dim\proj{\bar V_1}I\le3s(c+2b_1)+c$. The other case is symmetric. So every cut of $\bar V_1$
of bounded order has a shore of bounded projection rank.

\emph{Round two.} Layer number and distance to regularity are invariant under complements (\cref{lem:arith:basic}(5) and
\cref{lem:arith:basic}), so $\layers(Y_1)$ is bounded and $\dreg(Y_1)\to\infty$, and the same holds for $V_2$ by
\cref{lem:arith:lipschitz} and \cref{lem:prelim:regular}, since $\dist(Y_1,V_2)\le b_2$. For a cut $X$ of $\bar V_1^\perp$ the \emph{corank} $\abs X-\dim\proj{\bar V_1^\perp}X=\dim\sect{\bar V_1}X$ is at most
$\dim\proj{\bar V_1}X$. So every cut of $Y_1$, and by estimate~(1) every cut of $V_2$, of order at most $c$ has a shore whose
projection has rank or corank at most a bound $\rho_c$; by estimate~(3) its width and its distance to regularity are at
most $\rho_c$. Each device cut of $V_2$ has order at most two by \eqref{eq:app:devicecut}, and its complement has width
$\omega_2>\rho_2$ eventually, so $\dreg(\proj{V_2}{E^{(2)}_i})\le\rho_2$. As in round one, part~(1) shows that
$\layers(\bar V_2)$ is bounded and $\dreg(\bar V_2)\to\infty$.

Let $(I,\bar I)$ be a cut of $\bar V_2$ of order $c$. By (a), $\conn_{V_2}(S)\le c$, so after exchanging the shores we may
assume that $\proj{V_2}S$ is within distance $\rho_c$ of the zero space or the full space $Z$ on $S$. Let $M_S$ be the
elements of $E_0$ in $S$ together with all marks of the factors assigned to $I$. The extraction pins of a device are
satisfiable for every input by private bits of that device, so pins outside $S$ do not affect projections to $S$.
Hence $\proj{\bar V_2}{M_S}$ is obtained from $\proj{V_2}S$ by the minor operations inside $S$ followed by the star conversions at
the stars in $S$. The same operations turn $Z$ into a direct sum of zero elements, free elements and copies of $\ev(3)$, whose
width is at most one. Minors and star conversions are linear maps and sections, which do not increase distance
(\cref{lem:arith:basic}), so $\bw(\proj{\bar V_2}{M_S})\le1+2\rho_c$ by estimate~(1). Projecting to $M_S\cap I=I\setminus M_I$
does not increase width. Finally let $\phi$ zero the coordinates $M_I$. The spaces $\proj{\bar V_2}I$ and
$\phi(\proj{\bar V_2}I)$ both contain the vectors of $\proj{\bar V_2}I$ vanishing on $M_I$, of codimension at most $c$ by (b), so
their distance is at most $c$. The second is $\proj{\bar V_2}{(I\setminus M_I)}$ with zero columns adjoined, of the same width.
Hence $\bw(\proj{\bar V_2}I)\le1+2\rho_c+2c$, and every cut of $\bar V_2$ of bounded order has a shore of bounded projection
width.

\emph{Excluding amalgams.} Fix $j\in\set{1,2}$ and suppose, along a subsequence, that $\bar V_j$ or $\bar V_j^\perp$ lies within
distance $a$ of a graphic amalgam $V'$ across a cut $(A,B)$ such that $\bw(\proj{\bar V_j}A)$ and $\bw(\proj{\bar V_j}B)$ tend to
infinity. Let $\mathcal C$ be the cells of \cref{lem:app:amalgamframe}, and put $V''=V'^\perp$. For a cell $X$ we have
$\conn_{V'}(X)\le2$, so $\conn_{\bar V_j}(X)\le2+2a$ in either case, by estimate~(1) and $\conn_{\bar V_j^\perp}=\conn_{\bar V_j}$. The
complement of $X$ contains $A$ or $B$, whose projection has width tending to infinity, so by what we proved $\proj{\bar V_j}X$
has width at most a bound $\vartheta$ for all cells, for all late terms. Also $\sect{\bar V_j}X$ lies within distance
$\conn_{\bar V_j}(X)\le2+2a$ of $\proj{\bar V_j}X$, so $\bw(\proj{\bar V_j^\perp}X)=\bw(\sect{\bar V_j}X)\le\vartheta+4+4a$, using that width is
invariant under complements. If $\dist(\bar V_j^\perp,V')\le a$, then $\dist(\bar V_j,V'')\le a$ and $\bw(\proj{V''}X)\le\vartheta+2a$;
otherwise $\dist(\bar V_j^\perp,V'')\le a$ and $\bw(\proj{V''}X)\le\vartheta+4+6a$. In both cases \cref{thm:dist:reduction}(3),
applied to $\bar V_j$ or $\bar V_j^\perp$, whose layer numbers are bounded, bounds the distance to regularity of $\bar V_j$. This
contradicts $\dreg(\bar V_j)\to\infty$ and proves part~(2).

\paragraph{Proof of part~(3).}
We prove the following precise form. For all $b\ge0$ and $n\ge3$ there is $m$ such that the following holds, where an
$M(K_j)$-minor of a space is a minor equal to $\cut(K_j)$ up to relabeling.
\begin{enumerate}
  \item[(i)] If $\dist(V,V')\le b$ and $V$ has an $M(K_m)$-minor, then $V'$ has an $M(K_n)$-minor.
  \item[(ii)] If $V\to \bar V$ is a device compression and $\bar V$ or $\bar V^\perp$ has an $M(K_m)$-minor, then $V$, respectively
  $V^\perp$, has an $M(K_n)$-minor.
\end{enumerate}
Since $\dist(V^\perp,V'^\perp)=\dist(V,V')$, part~(i) covers both polarities, and the two statements together give
part~(3).

\emph{Edits.} Apply to $V'$ the pins and deletions that give the minor $N=\cut(K_m)$ of $V$, and call the result $X$;
then $\dist(N,X)\le b$. Let $\partial:\F_2^{V(K_m)}\to N$ send a potential to its edge differences; its kernel consists of
the two constant potentials. The preimage of $N\cap X$ contains the constants and has codimension at most $b$, so it is
cut out by at most $b$ linear equations $\langle q_k,u\rangle=0$. Some set $Y$ of at least $m/2^b$ vertices has equal
columns $(q_k(v))_k$, and every potential of even weight supported in $Y$ satisfies all equations. Choose vectors
$w_1,\dots,w_{b'}$, $b'\le b$, spanning $X$ modulo $N\cap X$, and color each edge $e$ by $(w_k(e))_k\in\F_2^{b'}$.

Put $B=2^b$ and $q=B(n+4)+1$, and assume $m\ge2^b(B+1)^q$. Starting from $X_0=Y$, pick $v_i\in X_{i-1}$ and let
$X_i$ be a largest class of the other vertices of $X_{i-1}$ by the color of their edge to $v_i$; there are at most $B$
classes. Since
$((B+1)^j-1)/B\ge(B+1)^{j-1}$, we have $\abs{X_i}\ge(B+1)^{q-i}$, so $q$ picks are possible. The edge $v_iv_j$ with
$i<j$ has the color of the class chosen at step $i$, so some $n+4$ of the first $q-1$ picks with the same chosen color span a clique $K$
whose edges all have one color $c$. Reserve a vertex $v_0\in K$ and let $K'=K\setminus\set{v_0}$. For every
potential $u$ on $K'$, extend it to $K$ by giving $v_0$ the parity of $u$; this even potential lies in the preimage of
$N\cap X$, so $\proj X{E(K')}$ contains $\cut(K')$. Each $w_k$ is constant on $E(K')$, so $\proj X{E(K')}$ is
$\cut(K')$ or $\cut(K')$ plus the all-ones vector. Pin the edges of a triangle $xyz$ of $K'$ and delete the other edges at
$x,y,z$. The all-ones vector plus a cut is never zero on a triangle, as the cut has even weight there, and a cut vanishes on
it exactly when $u_x=u_y=u_z$, which allows every potential on $K'\setminus\set{x,y,z}$. So $V'$ has an
$M(K_n)$-minor.

\emph{Compressions.} By minor duality, if $\bar V^\perp$ has an $M(K_m)$-minor then $\bar V$ has a minor equal to the cycle space
$\cut(K_m)^\perp$. So $\bar V$ has a minor $Z$ equal to $\cut(K_m)$ or $\cut(K_m)^\perp$ on the edges of $K_m$. Two edges are in
\emph{conflict} if they are marks of the same star device. Each star device has three marks, so at most $3\binom m2$
pairs of edges are in conflict, and each such pair covers at least three vertices. Let $m'\ge n$ with
$9\binom{m'}3<m-2$. Counting pairs of a conflict and an $m'$-set of vertices containing its ends, at most
$3\binom m2\binom{m-3}{m'-3}=\frac{9\binom{m'}3}{m-2}\binom m{m'}<\binom m{m'}$ sets contain a conflict. So some
$m'$-set $S$ contains none. Projecting $\cut(K_m)$ onto $E(K_S)$ gives $\cut(K_S)$, and the section of
$\cut(K_m)^\perp$ on $E(K_S)$ is $\cut(K_S)^\perp$. So $\bar V$ has a minor $Z'$ of the same kind on $E(K_S)$ in which every
star keeps at most one surviving mark.

We lift the pins and deletions of $Z'$ to $\hat V$, so that $\hat V$, and hence $V$, has a minor equal to $Z'$ up to relabeling.
On $E_0$ and on direct devices use the same operations. For a star with marks $m_1,m_2,m_3$ on the pairs of
$s_1,s_2,s_3$, recall that every $(x,y)\in \bar V$ has exactly the two preimages $(x,s)$ and $(x,s+(1,1,1))$ in $\hat V$.
\begin{itemize}
  \item Without survivors and pins, delete $s_1,s_2,s_3$. With one pinned mark, pin both elements of its pair and
  delete the third; with two or three pinned marks, pin all three elements. In each case a preimage satisfying the pins
  exists exactly when the pinned marks vanish, by the choice of preimage.
  \item With one surviving mark $m_k$ and no pinned mark, pin one element of its pair, keep the other, and delete the third;
  the kept element then reads $m_k$. If another mark $m_l$ is pinned, keep the element of the pair of $m_k$ that is not
  shared with the pair of $m_l$, and pin the other two elements; then the pinned mark vanishes and the kept element reads
  $m_k$. If both other marks were pinned, $m_k$ would vanish on $Z'$, which is impossible: every edge of a complete graph
  on at least three vertices lies in a cut and in a triangle.
\end{itemize}
Since the conditions are imposed star by star, the minor of $\hat V$ so obtained is the minor $Z'$ of $\bar V$ after relabeling.
If $Z'=\cut(K_S)$ this is an $M(K_{m'})$-minor of $V$; otherwise, by minor duality, $V^\perp$ has an $M(K_{m'})$-minor.
Since $m'\ge n$, projecting onto a subclique gives an $M(K_n)$-minor. \qed

\subsection{Signed sum trees}\label{sec:app:sumtree}

This subsection proves \cref{thm:dist:sumtree}. The decomposition is Seymour's \cite{Seymour}; the signed tree with
graphic, cographic and small nodes is \cite[Theorem~5.1]{GroupIP}. What we add is a factorization that fixes the signs
at every split (\cref{lem:app:factor}), a search that makes every sum proper, a refinement that turns cographic
triangles into stars (\cref{lem:app:stars}), and the count of bags.

\paragraph{Conventions.}
A square submatrix of a totally unimodular (TU) matrix is nonsingular over $\Q$ exactly when its determinant is $\pm1$,
that is, exactly when it is nonsingular modulo two. So the column matroid of a TU matrix $A$ over $\Q$ is the binary
matroid of $A\bmod2$, and its cycle space is the binary kernel. We write $r$ for its rank function and
$\conn(X)=r(X)+r(E\setminus X)-r(E)$ for its connectivity, the function $\conn_V$ of the binary row space $V$. Pivoting,
permuting, signing rows and columns, deleting columns and adjoining unit columns preserve total unimodularity
\cite[Section~19.4, (43)]{Schrijver}, and pivoting on a nonzero entry preserves the integer kernel in the labeled
coordinates. Let $A$ carry pairwise disjoint \emph{separators}, each a single element or an ordered triangle. A
partition $(X,Y)$ is \emph{unsplit} if every separator triangle lies in $X$ or in~$Y$. The \emph{atoms} are the
separator triangles and the single other elements. A matroid is \emph{reduced} if it is connected and has no partition
$(X,Y)$ with $\conn(X)=1$ and $r(X),r(Y)\ge2$.

We use two properties of cycles. For $S\subseteq E$, the cycle space projects onto $\F_2^S$ unless $S$ contains a
cocircuit, since a vector orthogonal to all traces on $S$ is, extended by zeros, a cocycle. A triangle $S$ whose
first two elements are independent and whose three columns sum to zero carries the \emph{signed circuit} $(1,1,1)$,
meaning that the vector equal to $1$ on $S$ and $0$ elsewhere is an integer kernel vector.

\begin{lemma}[Signed factorization]\label{lem:app:factor}
Let $A\in\set{0,\pm1}^{k\times n}$ be a TU matrix of full row rank representing $M$ on a partition $E=X\sqcup Y$, with
pairwise disjoint separators, each a single element or a triangle of $M$.
\begin{enumerate}
  \item If $\conn(X)=1$ and $r(X),r(Y)\ge2$, one constructs TU matrices $A_X$ and $A_Y$ of full row rank on $X\cup\set f$
  and $Y\cup\set f$, for a new element $f$, with $M=M(A_X)\oplus_2M(A_Y)$. The integer kernel of $A$ consists exactly of
  the vectors $(a|_X,b|_Y)$ with $a\in\Z^{X\cup\set f}$, $b\in\Z^{Y\cup\set f}$, $A_Xa=0$, $A_Yb=0$ and $a_f+b_f=0$.
  \item Suppose $M$ is connected and has no unsplit partition of connectivity one with both ranks at least two. If $(X,Y)$ is unsplit with $\conn(X)=2$, $\abs X,\abs Y\ge4$ and $r(X),r(Y)\ge3$, one
  constructs TU matrices $A_X$ and $A_Y$ of full row rank on $X\cup T$ and $Y\cup T$, for a new ordered triple
  $T=(t_1,t_2,t_3)$ that is a triangle with signed circuit $(1,1,1)$ in both, with $M=M(A_X)\oplus_3M(A_Y)$. The integer
  kernel of $A$ consists exactly of the vectors $(a|_X,b|_Y)$ with $a\in\Z^{X\cup T}$, $b\in\Z^{Y\cup T}$, $A_Xa=0$, $A_Yb=0$ and
  $\cycd(a|_T)+\cycd(b|_T)=0$, where $\cycd(z)=(z_3-z_1,z_1-z_2,z_2-z_3)$.
\end{enumerate}
In both cases the new element, respectively triangle, is neither a loop nor a coloop, respectively contains no cocircuit,
in either factor, and both constructions use $O(kn^2)$ arithmetic operations on entries in $\set{0,\pm1}$.
\end{lemma}

\begin{proof}
\emph{Standard form.} Starting from $[\,\Id_k\mid A\,]$, scan the columns of $X$ and then those of $Y$ in input order,
and pivot each at its first nonzero entry in a row whose basic column is still artificial, if there is one. This
selects a column basis $I_1$ of $X$ and completes it by $I_2\subseteq Y$. Dropping the artificial columns and writing
$N_1=X\setminus I_1$ and $N_2=Y\setminus I_2$, the matrix becomes the TU tableau
\[
  B=\begin{pmatrix}I&Q_1&0&C\\0&0&I&Q_2\end{pmatrix}\qquad\text{on the columns }(I_1,N_1,I_2,N_2),
\]
with the same integer kernel as $A$. We call the rows of $I_1$ \emph{upper} and those of $I_2$ \emph{lower}. The lower
unit columns lie in $Y$, so $r(Y)=\abs{I_2}+\rank C$ and $\conn(X)=\rank C$.

\emph{Rank one.} Take a nonzero column $u$ of $C$ and a row $p$ with $u_p\ne0$, and put $v=u_pC_{p,*}$, so that
$C=uv$. Let
\[
  A_X=[\,I\ \ Q_1\ \ u\,],\qquad A_Y=\begin{pmatrix}0&v&1\\I&Q_2&0\end{pmatrix},
\]
with the last column labeled $f$ in both. The first is a submatrix of $B$. The second is the submatrix of $B$ on the
rows $p$ and $I_2$ and the columns $I_2$, $N_2$ and the unit column of row~$p$, with row $p$ and the last column
multiplied by $u_p$. Both are TU.

\emph{Rank two: the reference pair.} Choose two independent columns $u_1,u_2$ of $C$, put $S=[\,u_1\ u_2\,]$, choose two
rows $P$ with $\det S_P=\pm1$, and put $J=S_P^{-1}C_{P,*}$, so that $C=SJ$ since every column of $C$ lies in the column
space of $S$. By Cramer's rule each entry of $J$ is a signed $2\times2$ minor of $C$, so $J$ has entries $0,\pm1$. A
\emph{direction} is a nonzero vector up to sign. The columns of $J$ cannot contain both mixed directions $(1,1)$ and
$(1,-1)$: the $2\times2$ minor of $C$ on the rows $P$ and two such columns would be $\det S_P$ times $\pm2$.

\begin{stepclaim}\label{claim:app:sigma}
There is a sign $\eta$ such that $u_1+\eta u_2$ is, up to sign, the upper part of a column in a TU tableau
obtained from $B$ by pivots in lower rows, in which the block $[\,I\ Q_1\,]$ is unchanged.
\end{stepclaim}

\begin{proof}
If $J$ has a mixed column $(v_1,v_2)\T$, then $\eta=v_1v_2$ works with $B$ itself. Otherwise every column of $N_2$
has upper part zero or a multiple of $u_1$ or of $u_2$, and both kinds occur. Consider the bipartite support graph of
$Q_2$ on $I_2\cup N_2$. We claim that it has a path from a column of the first kind to a column of the second kind.
Otherwise split its components into two classes $Y_1,Y_2$, the first containing all columns of the first kind and the
second all columns of the second kind. Each $Y_i$ spans the coordinate space of its lower rows plus the line of $u_i$,
these spans form a direct sum, and so $r(Y_1)+r(Y_2)=r(Y)\ge3$. The complement of $Y_i$ contains $X$, which spans the
upper coordinate space, and vanishes on the lower rows of $Y_i$; so the two spans meet exactly in the line of $u_i$ and
$\conn(Y_i)=1$. Choosing $i$ with $r(Y_i)\ge2$, and noting $r(E\setminus Y_i)\ge r(X)\ge3$, we get a partition of
connectivity one with both ranks at least two. It is unsplit: a triangle inside $Y$ cannot meet both $Y_1$ and $Y_2$,
since their spans form a direct sum, and the other triangles lie in $X$. This contradicts the hypothesis.

Take a shortest such path $c_0,s_1,c_1,\dots,s_t,c_t$, from a column $c_0$ of the first kind to a column $c_t$ of the
second kind. By minimality it has no chords and its inner columns have upper part zero. Write $q_{sc}=(Q_2)_{sc}$ and
pivot $c_{i-1}$ into the basis in place of $s_i$, for $i=1,\dots,t$. Row $s_i$ is untouched by the earlier pivots, since
it is not adjacent to $c_0,\dots,c_{i-2}$, and the pivot on $(s_i,c_{i-1})$ changes the later path columns only in
$c_i$. Hence the upper part of $c_i$ after the $i$-th pivot is
\[
  w_0=C_{*,c_0},\qquad w_i=C_{*,c_i}-\frac{q_{s_ic_i}}{q_{s_ic_{i-1}}}\,w_{i-1}.
\]
With $C_{*,c_0}=\alpha u_1$, $C_{*,c_t}=\alpha' u_2$ and $\rho$ the product of the $t$ signs
$-q_{s_ic_i}/q_{s_ic_{i-1}}$, this gives $w_t=\rho\alpha u_1+\alpha' u_2$, which is $\pm(u_1+\eta u_2)$ for
$\eta=\rho\alpha\alpha'$. All pivots are in lower rows, and the lower block is zero on $X$, so $[\,I\ Q_1\,]$ is
unchanged.
\end{proof}

Replace $u_2$ by $\eta u_2$ and the second row of $J$ by $\eta$ times itself; then still $C=SJ$. Put
\[
  F=\begin{pmatrix}1&0&-1\\0&1&-1\end{pmatrix},\qquad A_X=[\,I\ \ Q_1\ \ SF\,],\qquad
  A_Y=\begin{pmatrix}0&J&F\\I&Q_2&0\end{pmatrix},
\]
with the columns of $F$ labeled $t_1,t_2,t_3$ in both. The columns of $SF$ are $u_1$, $\eta u_2$ and
$-(u_1+\eta u_2)$.

\emph{The matrix $A_X$ is TU.} A square submatrix using no triangle column is a submatrix of $B$. With one triangle
column it is, up to sign, a submatrix of $B$ or of the tableau of \cref{claim:app:sigma}. With two triangle columns,
multilinearity and $\det[\dots,a,-a-b]=-\det[\dots,a,b]$ reduce it to the case of the columns $u_1,\eta u_2$,
which are columns of $C$ up to sign. With all three it is singular, since the three columns sum to zero.

\emph{The matrix $A_Y$ is TU.} Pivot $B$ on entries in the columns of $X$. Such a pivot applies one invertible
operation to the upper rows of $B$ and of $A_X$ alike, since both contain the block $[\,I\ Q_1\,]$, and leaves the
lower rows fixed, since $B$ is zero on the lower rows of $X$. If the upper rows are multiplied by $\Xi$, the new tableaux
contain $S'J$ above $Q_2$ and $S'F$, with $S'=\Xi S$, and both are TU. So every row $h$ of $S'$ has $h_1$, $h_2$ and
$h_1+h_2$ in $\set{0,\pm1}$, and its direction, if $h\ne0$, is $(1,0)$, $(0,1)$ or $(1,-1)$. We show that each of the three
occurs for some choice of pivots. Initially two of them occur, as $S$ has rank two. Suppose exactly two occur, and flag
each row of $I_1$ by the direction of its row of $S$. The bipartite support graph of $Q_1$ on $I_1\cup N_1$ has a path
between rows flagged differently. Otherwise group its components into $X_1,X_2$, the first containing the rows of one
flag and the second those of the other. Each $X_i$ spans the coordinate space $\Pi_i$ of its rows, and
$\Pi_1\oplus\Pi_2$ is the upper space. The vectors of the span of $Y$ that vanish on the lower rows form the column space
of $C$, which is that of $S$, because the lower unit columns lie in $Y$. Hence $\Pi_i$ meets the span of
$X_{3-i}\cup Y$ in the projection of the column space of $S$ to $\Pi_i$, which is a line since the rows of $S$ in $X_i$
have one direction. So $\conn(X_i)=1$, the class of larger rank has rank at least two since $r(X_1)+r(X_2)=r(X)\ge3$,
its complement contains $Y$, and the partition is unsplit because triangles inside $X$ cannot cross $X_1,X_2$ and the
others lie in $Y$. This contradicts the hypothesis. Take a shortest such path $p_0,j_1,p_1,\dots,j_t,p_t$, with rows
$p_i\in I_1$, columns $j_i\in N_1$ and inner rows of $S$ zero, and pivot $j_i$ into row $p_{i-1}$ in order. As in
\cref{claim:app:sigma}, the row carried to $p_i$ is $h_i=S_{p_i,*}-(b_{p_ij_i}/b_{p_{i-1}j_i})h_{i-1}$ with
$b=Q_1$ and $h_0=S_{p_0,*}$, so $h_t$ is the sum of the two endpoint rows with unit coefficients. It is parallel to
neither of them, so its direction is the missing one. Thus each of $J_{1,*}$, $J_{2,*}$ and $J_{1,*}-J_{2,*}$ occurs, up
to sign, as an upper row above the same block $[\,I\ Q_2\,]$ in some TU tableau.

Now let $A'$ be a square submatrix of $A_Y$. Expanding along unit columns, we may assume that $A'$ uses no column of the
lower identity. If $A'$ uses no upper row, it is a submatrix of $Q_2$ or has a zero column. If it uses one upper row, a
triangle column in $A'$ has at most one nonzero entry there and expanding along it leaves a submatrix of $Q_2$; without triangle columns $A'$ is
a submatrix of a tableau found above. If $A'$ uses both upper rows, a column $t_1$ or $t_2$ in $A'$ has a single nonzero
entry and reduces to the previous case. If $t_3$ is the only triangle column, subtract the second upper row from the
first and expand along $t_3$; this leaves the row $J_{1,*}-J_{2,*}$ above rows of $Q_2$, handled above. Without triangle
columns, multiplying the upper rows by $S_P$ changes the determinant by $\det S_P=\pm1$ and turns $A'$ into a submatrix
of $B$ with upper rows $C_{P,*}$.

\emph{Kernels.} In rank one, $A_Yb=0$ says $b_f=-vb_{N_2}$ together with the lower equations of $B$. With $a_f=-b_f$,
the equation $A_Xa=0$ becomes the upper equations of $B$, since $ua_f=uvb_{N_2}=Cb_{N_2}$. Conversely an integer
$z\in\ker B$ lifts to $a=(z_X,vz_{N_2})$ and $b=(z_Y,-vz_{N_2})$. In rank two, $\cycd(a_T)+\cycd(b_T)=0$ says that
$a_T+b_T$ is constant, which is the integer kernel of $F$; so it is equivalent to $F(a_T+b_T)=0$. The equation $A_Yb=0$
says $Fb_T=-Jb_{N_2}$ and the lower equations, and then $A_Xa=0$ becomes the upper equations because $SFa_T=SJb_{N_2}=
Cb_{N_2}$. Conversely $z$ lifts to $a=(z_X,(Jz_{N_2},0))$ and $b=(z_Y,-(Jz_{N_2},0))$, which are integral.

\emph{The new elements.} Deleting $f$ or $T$ leaves $[\,I\ Q_1\,]$, of full row rank, and the matrix of $A_Y$ without the
new columns, whose rank is $\abs{I_2}+\rank v$ or $\abs{I_2}+\rank J$, which is again full. So the new elements contain no
cocircuit, and $f$ is not a coloop. It is not a loop since its columns are nonzero. In rank two the first two columns
of $F$, and of $SF$, are independent and the three sum to zero, so $T$ is a triangle with signed circuit $(1,1,1)$. The
same identities hold modulo two, and the lifts work there as well since $-a=a$. So the binary kernel of $A$ consists
of the restrictions of factor kernel pairs agreeing on the new elements, which are Seymour's $2$- and $3$-sums
\cite[Section~1, p.~305]{Seymour}. The factors have $\abs X+1\ge3$ and $\abs X+3\ge7$ elements and likewise for~$Y$.

\emph{Cost.} The standard form takes $k$ pivots of $O(kn)$ operations. The second reference column and the rows $P$ are
found in $O(kn)$ comparisons: take the first nonzero column of $C$ and a row where it is nonzero, and scan for a column
that is not the multiple predicted by that row; the row witnessing the mismatch completes $P$. Each column of $J$ costs
two $2\times2$ minors. The shortest paths are found by breadth-first search in $O(kn)$ time \cite[Property~3.3]{AMO},
and each path costs at most $k$ pivots of $O(kn)$ operations. The pivots in the proof of total unimodularity of $A_Y$
are not performed. In all, $O(k^2n)\subseteq O(kn^2)$ operations, all on TU tableaux.
\end{proof}

\begin{lemma}[Proper sums and unsplitting]\label{lem:app:propersum}
\begin{enumerate}
  \item Let $M$ on $X\cup Y$ be represented by a tree of two bags $M_X$ on $X\cup S$ and $M_Y$ on $Y\cup S$ satisfying the
  separator conditions of \cref{cor:dist:sumtree}, and put $k=\abs S-\dim \langle\ones_S\rangle$. Then for every $F\subseteq X$,
  \[
    r_M(F)=r_{M_X}(F),\qquad r_M((X\setminus F)\cup Y)=r_{M_X}((X\setminus F)\cup S)+r(M_Y)-k,
  \]
  so $\conn_M(F)=\conn_{M_X}(F)$. If $M$ is connected and $\abs S\ge1$, then $M_X$ is connected. If moreover $\abs S=3$
  and $M$ is reduced, then $M_X$ is reduced.
  \item Let $M$ carry disjoint separator triangles, and let $(X,Y)$ be a partition. If $\conn(X)=0$ it is unsplit. If $M$
  is connected, $\conn(X)=1$ and $r(X),r(Y)\ge2$, or if $M$ is reduced, $\conn(X)=2$ and $r(X),r(Y)\ge4$, then moving
  the single element of every split triangle to the side holding its other two elements gives an unsplit partition with the
  same connectivity and with both ranks still at least two, respectively at least four.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $V=\cyc(M_X)$ and $V'=\cyc(M_Y)$; by \cref{cor:dist:sumtree}(2) the traces of $V'$ cover $\F_2^S$, and the cycles
of either bag supported on $S$ restrict to $\langle\ones_S\rangle$. A cycle of $M$ inside $F$ is a gluing $(x|_X,x'|_Y)$ with $x'$ supported on
$S$, so $x|_S=x'|_S\in \langle\ones_S\rangle$; subtracting from $x$ the cycle of $M_X$ supported on $S$ with the same restriction gives a
cycle of $M_X$ inside $F$ with the same restriction to $X$. So $M$ and $M_X$ have the same cycles inside $F$, and the
same rank there. For the second identity, the gluings with $x|_F=0$ form a space of dimension
$\dim\cyc(M_X\setminus F)+\dim V'-\abs S$, and the kernel of the restriction to $(X\setminus F)\cup Y$ has dimension
$\dim \langle\ones_S\rangle$, as in the proof of \cref{cor:dist:sumtree}(3). Subtracting from the size gives
\[
  r_M((X\setminus F)\cup Y)=(\abs{X\setminus F}+\abs S-\dim\cyc(M_X\setminus F))+(\abs Y+\abs S-\dim V')-(\abs S-\dim \langle\ones_S\rangle),
\]
which is the identity. With $F=\emptyset$ it gives $r(M)=r(M_X)+r(M_Y)-k$, and then $\conn_M(F)=\conn_{M_X}(F)$.

Suppose $M$ is connected and $M_X$ has a partition $(F,F')$ of connectivity zero with both sides nonempty. If
$\abs S=1$, let $F$ be the side avoiding $S$. If $\abs S=3$, the triangle $S$ lies on one side: an element separated from
the other two would lie in the span of both sides, which meet only in zero, and it is not a loop. Taking $F$ to avoid
$S$, the identities give $\conn_M(F)=0$ with $F\ne\emptyset\ne(X\setminus F)\cup Y$, a contradiction. Here $Y\ne\emptyset$,
since on $S$ alone a single element is a loop or a coloop, and a triangle is $U_{2,3}$, whose pairs are cocircuits. Now let $\abs S=3$ and let $M$
be reduced. If the connected matroid $M_X$ has a partition of connectivity one with both ranks at least two, part~(2) with
$S$ as the only triangle puts $S$ on one side. With $F\subseteq X$ the other side, the identities give a partition of $M$
of connectivity one with $r_M(F)=r_{M_X}(F)\ge2$ and $r_M((X\setminus F)\cup Y)\ge r_{M_X}((X\setminus F)\cup S)\ge2$,
since $r(M_Y)\ge k$, a contradiction.

(2) A triangle split by a partition of connectivity zero would put its single element in the span of both sides, which
meet only in zero; it is not a loop. In the other cases, a move keeps the rank of the receiving side, since the moved
element is spanned by the other two elements of its triangle, and lowers the rank of the giving side by at most one. Since the
total rank is fixed, the connectivity drops exactly when the giving rank drops. In the first case the giving side has
rank at least two before the move, hence at least two elements, so it stays nonempty; connectivity zero is impossible
because $M$ is connected, so nothing drops, and the giving side keeps rank at least two. In the second case a drop would
give connectivity one with ranks at least three, which a reduced matroid does not have. The triangles are disjoint, so a move splits no other triangle, and the process ends after at most one move
per triangle. This is the move of \cite[proof of Lemma~A.1]{GroupIP}.
\end{proof}

\begin{lemma}[Star refinement]\label{lem:app:stars}
Let a signed tree of proper sums with disjoint separators represent $M(T)$, with matched integer families recovering
$\ker_\Z T$, and with every bag of one of the three kinds of \cref{thm:dist:sumtree}, except that a virtual triangle of a
cographic bag need only be a set of three arcs with signed circuit $(1,1,1)$. Suppose that every bag has at least $2\abs{D}+1$ elements for every
separator $D$ at it, that every cographic bag carrying a virtual triangle has a simplification of its matroid that is
$3$-connected with at least four elements, and let $t_0$ be the number of virtual triangles in cographic bags. Then a polynomial-time refinement replaces each such bag by a
small tree, giving a signed tree with all these properties in which, in addition, every virtual triangle of a cographic
bag is as in \cref{thm:dist:sumtree}(2). Each processed bag is replaced by cographic bags realized from its refined
cores and by new middle bags, which are graphic as in \cref{thm:dist:sumtree}(1); the unprocessed bags and their
matrices are unchanged, and at most $2t_0$ bags and $12t_0$ element occurrences are added.
\end{lemma}

\begin{proof}
The idea is to cut a cographic bag along each $3$-edge bond that carries a virtual triangle but is not the star of a
vertex, collecting the triangles of that bond in a new graphic bag with three vertices. The shores of distinct $3$-edge
bonds are nested, which keeps the cuts compatible.

\emph{Crossing.} In a graph without cuts of fewer than three edges, two $3$-edge cuts, one with a shore $A$ and one with a shore $B$, have
an empty quadrant among $A\cap B$, $A\setminus B$, $B\setminus A$ and the rest. Otherwise let $a,b,c,d$ count the edges
between cyclically consecutive quadrants in the order $A\cap B$, $A\setminus B$, the rest, $B\setminus A$, and $q$ those
between opposite quadrants. Then $a+c=b+d=3-q$, the four quadrant cuts have total size $2(a+b+c+d+q)=12-2q$ and each has
at least three edges, so $q=0$ and each has exactly three. Then $a+b=a+d=3$ and $b=d$, so $2b=3$, which is impossible.

\emph{The core.} Fix a cographic bag with digraph $H$. Elements whose columns are zero are free coordinates of the
integer kernel. They are the bridges of $H$ and the loops of the cographic matroid; no separator contains them, since singleton
copies are not loops and triangles are circuits. We contract them in $H$ (deleting them from the cographic matroid) before forming the core, so $H$ stays connected, and reattach them at the end
(see \emph{Placing the stars}). Its matroid has cycles the bonds of $H$, so two elements are
parallel exactly when they are in series in $H$, lying on the same cycles. Choose a spanning tree of $H$ and the rows
of the fundamental cycles, oriented along their chords. A vector is an integer tension exactly when it is orthogonal to
these rows, since integrating along the tree gives integer potentials. Parallel elements have equal columns up to sign.
Keep one element of each class, preferring chords, and contract the others, which form a forest. The result is a graph
$K$, the \emph{core}, whose cographic matroid is the simplification. Each core edge carries the list of elements of its
class, with signs comparing their columns with its own, and the integer kernel of the bag consists of the vectors whose
signed list sums form a tension of $K$. Subdividing a core edge into a directed path through the elements of its list, in
any order and each oriented by its sign, realizes the same integer kernel, since the inner potentials are free.

The cographic matroid of $K$ is $3$-connected with at least four elements, and so is its dual $M(K)$, since connectivity
is invariant under duality. Hence $K$ has no loops, parallel edges or vertices of degree at most two, as these give
circuits or cocircuits of size at most two. It has no cut of fewer than three edges with two nonempty shores. It has no
separating set of at most two vertices either, since such a set would split the edges into two parts, each with at least two edges
by the degree bound, meeting in at most two vertices, and their graphic ranks would give connectivity at most one. A
virtual triangle has its three elements in different classes, and it is a circuit of the cographic matroid, so its three
core edges form a bond of $K$, its \emph{projection}. Simplicity of $K$ gives at least three vertices on every shore of a
$3$-edge cut with at least two vertices.

\emph{Splitting a projected bond.} Suppose a projection $E(A,B)$, the set of edges between $A$ and $B=V(K)\setminus A$, has $\abs A,\abs B\ge2$; let its edges be $a_ib_i$ with $a_i\in A$, $b_i\in B$, oriented from $A$ to $B$ for
reference. The ends $a_1,a_2,a_3$ are distinct, since otherwise at most two vertices would separate $A$ from $B$, and
likewise $b_1,b_2,b_3$. Let $K_A$ be $K$ with $B$ contracted to a vertex $u$, and $K_B$ be $K$ with $A$ contracted to a
vertex $w$. Both are simple, since the ends are distinct and the edges inside the
contracted shore are discarded, and both are $3$-connected. For $K_A$: deleting at most two vertices of $A$ leaves a graph
obtained by contraction from a connected graph, hence connected. Deleting $u$ and one vertex $x\in A$ leaves $K[A]-x$.
Here $K[A]$ is connected because $E(A,B)$ is a bond. A component of $K[A]-x$ joined to $B$ by at most one edge would
be separated in $K$ by $x$ and the end of that edge in $B$; so every component uses two of the three edges, and there is
only one. Every other projection $E(A',V(K)\setminus A')$ has, by crossing, a shore strictly inside $A$
or strictly inside $B$, and stays a bond in the corresponding contracted graph. Assign each virtual triangle with
projection $E(A,B)$ to a new \emph{middle} bag, each other virtual triangle to the side containing a shore of its
projection, every other element to the side containing its core edge, and the remaining elements on the edges $a_ib_i$ to
either side. The middle bag is a graph on three vertices $v_1,v_2,v_3$ with a bundle of parallel arcs from $v_i$ to
$v_{i+1}$ (indices modulo three) for each $i$; bundle $i$ holds the assigned elements on the edge $a_ib_i$, oriented by
their list signs. Every assigned virtual triangle becomes a directed cycle: its signed circuit $(1,1,1)$ is a tension
whose signed list sums form a tension of $K$ supported on $E(A,B)$, so its potential is constant on the connected
shores $K[A]$ and $K[B]$, and its three elements have equal list signs. Add fresh elements $s_i$ to the list
of the cap edge $a_iu$ of $K_A$, oriented from $a_i$ to $u$, fresh elements $t_i$ to the list of $wb_i$ in $K_B$, oriented
from $w$ to $b_i$, and copies of both to bundle $i$, directed from $v_i$ to $v_{i+1}$ like the bundle and identified
with sign $-1$, so that their coordinates in the middle are $-s_i$ and $-t_i$. The triples $(s_i)$ and $(t_i)$ are the separators
of the two new edges.

Let $A_i$, $M_i$, $B_i$ be the signed sums of the old elements of edge $i$ placed in $K_A$, the middle and $K_B$. The
equations of the three bags are
\[
  A_i+s_i=\varphi_A(u)-\varphi_A(a_i),\qquad B_i+t_i=\varphi_B(b_i)-\varphi_B(w),\qquad M_i-s_i-t_i=c\ \text{ for } i=1,2,3,
\]
with potentials $\varphi_A$, $\varphi_B$ and a circulation value $c$. Adding them, $A_i+M_i+B_i$ is the potential difference of
$\varphi_A$ on $A$ and $\varphi_B+\varphi_A(u)-\varphi_B(w)+c$ on $B$, the old equation, and all equations inside $A$ or $B$ are unchanged.
Conversely an old integer potential $\varphi$ gives integer solutions with $\varphi_A=\varphi$ on $A$, $\varphi_B=\varphi$ on $B$, $\varphi_A(u)=\varphi_B(w)=0$,
$s_i=-\varphi(a_i)-A_i$, $t_i=\varphi(b_i)-B_i$ and $c=0$. So the three bags with these identifications have the matched integer
vectors of the old bag, and the same holds modulo two. The new triples project in $K_A$ and $K_B$ to the stars of $u$
and $w$, and in the middle they are directed cycles with signed circuit $(1,1,1)$.

Repeat in the new cores while some projection of an old virtual triangle has two shores of at least two vertices. A
fresh triple projects to the star of its cap vertex and is never split; distinct projections stay distinct, since all
old triangles of the split projection went to the middle. Each split moves at least one virtual triangle out of the
cographic bags for good, so there are at most $t_0$ splits.

\emph{Equal stars.} If $k\ge2$ old triangles project to the star of one vertex $v$, of degree three, move them to a new
middle bag as above with a single new edge to the core, orienting the reference directions away from $v$. The core
equations $B_i+t_i=\varphi(b_i)-\varphi(v)$ and the middle equations $M_i-t_i=c$ give the old ones with the potential $\varphi(v)-c$ at
$v$, and conversely $t_i=M_i$ with $c=0$. This leaves one designated star at $v$.

\emph{Placing the stars.} Now every virtual triangle of a core projects to the star of a vertex of degree three, with
distinct triangles at distinct vertices. In each list put the elements of the triangle centered at an end first from that
end, oriented towards it; two requests on one edge come from different triangles and use different elements. The three
arcs at a center then form its whole star, all directed into it. The star is a bond since the graph minus its center is
connected, and its other ends are distinct, so it contains no cycle and hence no cocircuit of the cographic matroid. The
indicator potential of the center gives the signed circuit $(1,1,1)$. Reorienting an element multiplies its coordinate by
$-1$, and we change the sign of its identification accordingly. The three elements of a triangle are
reoriented together or not at all: the signed circuit $(1,1,1)$ was a kernel vector before, its image is an integer
tension supported on the star, and since the graph minus the center is connected that tension is a multiple of the
indicator tension $(1,1,1)$ of the center. So the three signs of the identification of a triangle stay equal. Finally we attach each removed element
with zero column as a pendant arc to a new leaf at a vertex that is not a center. Such a vertex exists: if every core
vertex is a center, an edge joining two centers carries two requests, hence at least two elements, and its path has an
inner vertex. A pendant arc is a bridge, so its coordinate is a free integer, as before, and it lies in no star.

\emph{Proper sizes.} A middle bag holds at least three triangles, one arc of each bundle in each, so it has at least nine
elements, and deleting any one of its triangles leaves it connected, so no triangle contains a cocircuit. A core has at
least six edges. A cographic bag with fewer than seven elements is therefore a bare $K_4$, one element per edge. Every input
cographic bag with a virtual triangle has at least seven elements by hypothesis, so such a $K_4$ was produced by a split
or an equal-star step and carries the fresh triple of that step in the star of a vertex $x_0$, the cap, respectively
the vertex $v$. That star meets every other $3$-edge bond of $K_4$, so it is the only virtual triangle there. Absorb the
$K_4$ into the middle bag across that triple. Call $x_0$ the cap, let $x_1,x_2,x_3$ be the other vertices, with potentials $\varphi_0,\dots,\varphi_3$,
indexed so that the cap arc to $x_i$ is matched with the arc $z_i$ of the middle from $v_i$ to $v_{i+1}$. The cap arcs are
coherently oriented and identified with equal signs, so $z_i=\epsilon(\varphi_i-\varphi_0)$ for one sign $\epsilon$. Remove the arcs
$z_1,z_2,z_3$ from the middle, add a new vertex joined to $v_1,v_2,v_3$, and put on the spoke at $v_i$ the element of the
edge $x_{i-1}x_i$ of the $K_4$, oriented so that its coordinate $\epsilon(\varphi_{i-1}-\varphi_i)$ is the inflow $z_{i-1}-z_i$ that
the removed arcs brought to $v_i$. The new vertex says that the three spoke values sum to zero; conversely three integer
values summing to zero integrate around the cycle to integer $\varphi_1,\varphi_2,\varphi_3$ with these differences, and $\varphi_0=0$, $z_i=
\epsilon \varphi_i$ restore the removed arcs. The middle keeps its size, its other triangles stay directed cycles, and deleting any
of them leaves the graph connected because every other layer joins $v_1,v_2,v_3$. Old singleton separators in a core are
arcs that are neither bridges nor loops, as required. A singleton separator on a spoke of a middle bag is not a bridge or a
loop either: the spokes at $v_i$ and $v_{i+1}$ and an arc of another layer joining $v_i$ and $v_{i+1}$ form a cycle. So every bag of the result has at least $2\abs D+1$ elements for every
separator $D$ at it, and every side then has more than $\abs D$ real elements, by the induction in the proof of
\cref{thm:dist:sumtree}.

\emph{Composition.} Replace each processed bag by its tree, reattach every old edge to the bag holding its elements, and
compose the sign changes at its ends. Every replacement preserves the matched integer vectors of the bag, hence the
global ones, and the binary cycles likewise. Each split adds two bags and two new edges with six occurrences each, the
equal-star step adds one bag and six occurrences, and absorption only removes bags and elements; at most $t_0$ steps
occur. All steps are scans of lists and graphs with breadth-first searches for shores.
\end{proof}

\begin{lemma}[A rank witness]\label{lem:app:rankwitness}
Every simple three-connected regular matroid that is neither graphic, nor cographic, nor isomorphic to $R_{10}$ has a
partition $(X,Y)$ with $\conn(X)=2$ and $r(X),r(Y)\ge4$.
\end{lemma}

The form with both sides of at least four elements is Seymour's \cite[(14.2), (7.4) and (9.2)]{Seymour}; we need
ranks at least four and include a proof.

\begin{proof}
We use induction on the number of elements. Let $M$ be such a matroid with TU representation $[\,\Id\mid B\,]$ and apply
\cite[Corollary~19.6b]{Schrijver} to $B$. If $B$ or $B\T$ is a network matrix, $M$ is graphic or cographic
\cite[Section~19.3]{Schrijver}. If $B$ is one of the two $5\times5$ matrices (42) of \cite[Section~19.4]{Schrijver}, up to permutations and signs,
then $M$ is $R_{10}$. Indeed, modulo two the first matrix gives, beside $I_5$, the five vectors
$e_{i-1}+e_i+e_{i+1}$ with indices modulo five. The linear map sending $e_1,\dots,e_5$ to $e_1+e_2+e_3$, $e_1+e_2+e_4$,
$e_1+e_3+e_5$, $e_1+e_3+e_4$, $e_2+e_3+e_5$ carries these ten columns onto the ten vectors of weight three, which
represent $R_{10}$ \cite[p.~328]{Seymour}. The map fixing $e_1,e_2,e_3,e_5$ and sending $e_4$ to $e_1+e_4+e_5$
carries the ten columns of the second matrix beside $I_5$ onto those of the first. A row or column of $B$ with at most one nonzero, or two dependent
rows or columns, gives a loop, a coloop or a circuit or cocircuit of size two, which $3$-connectivity excludes. So the
rows and columns of $B$ split as $\begin{psmallmatrix}B_{11}&B_{12}\\B_{21}&B_{22}\end{psmallmatrix}$ with
$\rank B_{12}+\rank B_{21}\le2$, where $B_{11}$ and $B_{22}$ each have at least four rows plus columns. Let $X$ be the
elements of the rows and columns of $B_{11}$ and $Y$ the others. Then $r(X)$ is the number of rows of $B_{11}$ plus
$\rank B_{21}$, and similarly for $Y$, so $\conn(X)=\rank B_{12}+\rank B_{21}\le2$. Both sides have at least four
elements, so $\conn(X)=2$ by $3$-connectivity, and both ranks are at least three because three distinct nonzero binary
vectors spanning a plane are all of its nonzero vectors.

Apply \cref{lem:app:factor}(2) without separators: $M=M_X\oplus_3M_Y$ along a new triangle $T$. Both factors have fewer
elements than $M$, and both are reduced by \cref{lem:app:propersum}(1), since $M$ is.

\emph{Some factor is not graphic, cographic or a parallel extension of $R_{10}$.} Say $M_X$. Its simplification $M'$ is
neither: parallel edges and subdivisions keep graphs, and parallel extensions of $R_{10}$ are excluded by definition. A
connected simple binary matroid on at most three elements is graphic, so $M'$ has at least four elements. It is
$3$-connected: a partition of $M'$ of connectivity at most one with two sides of size at least two lifts, by whole
parallel classes, to a partition of $M_X$ with the same ranks, and two elements of a simple matroid have rank two. By
induction $M'$ has a partition with connectivity two and both ranks at least four. Lift it by parallel classes and make
it unsplit with respect to $T$ by \cref{lem:app:propersum}(2). With $F\subseteq X$ the side avoiding $T$,
\cref{lem:app:propersum}(1) gives $\conn_M(F)=2$, $r_M(F)\ge4$ and $r_M((X\setminus F)\cup Y)\ge
r_{M_X}((X\setminus F)\cup T)\ge4$.

\emph{Both factors are graphic or cographic.} They contain the triangle $T$, which a parallel extension of $R_{10}$ does
not have. Represent each as a digraph, preferring graphic, by the signed
realization described under \emph{Correctness of the steps} in the proof of \cref{thm:dist:sumtree} below; a cographic factor then has a simplification on at least four
elements, which is $3$-connected as above. Refine the two-bag tree by \cref{lem:app:stars}. Every bag of the result is
graphic or cographic, every edge has a triangle as separator, and every virtual triangle of a cographic bag is the star of
a vertex of degree three. Give a bag of rank $r_{\mathfrak b}$ the weight $r_{\mathfrak b}-2\ge0$. For a tree edge, iterating the rank
formula $r(M)=r(M_X)+r(M_Y)-2$ of \cref{lem:app:propersum}(1) shows that each side has rank $2$ plus the total weight of
its bags. Since the separator contains no cocircuit of the side by \cref{cor:dist:sumtree}(2), the real elements of the
side have the same rank in the side, and by \cref{lem:app:propersum}(1) the same rank in $M$. The edge has connectivity
two in $M$ by \cref{cor:dist:sumtree}(3). So if both sides of some edge have weight at least two, we are done.

Otherwise orient each edge towards a side of larger weight, breaking ties arbitrarily, and take a sink $\mathfrak b$. Every
branch at $\mathfrak b$ has weight at most one, since otherwise both sides of its edge would have weight at least two, so each
of its bags has rank at most three. A regular matroid of rank at most three is graphic: its
simplification is a restriction of the Fano plane, not the whole of it since $F_7$ is not regular
\cite[Proposition~6.4.8]{Oxley}, hence a restriction of $F_7$ minus a point, which is $M(K_4)$
\cite[Example~1.5.7]{Oxley}. Gluing two graphs along triangles realizes the $3$-sum: identify their
vertices according to the matched edges and delete both triangles. An edge set of the glued graph has even degrees
exactly when its two parts have even degrees off the triangle and the same odd-degree set on it, and every set of two or
zero triangle vertices bounds a set of triangle edges. Hence each branch is graphic, of rank at most three, and has a
connected realization on at most four vertices. Draw it in the plane with its attachment triangle bounding a face, with the
fourth vertex and any parallel edges and loops outside. Its planar dual realizes the dual matroid
\cite[Theorem~13.16]{KorteVygen}, so the branch is also cographic, with its attachment triangle the star of a vertex of
degree three.

If $\mathfrak b$ is graphic, glue the graphic realizations of its branches along their triangles; $M$ is graphic. If $\mathfrak b$ is
cographic, glue the cographic realizations: at each attachment star delete the two centers and identify the matched
neighbors. Binary tensions are potential differences, and two matched star traces agree exactly when the neighbor
potentials agree after one common shift on the branch; so the cut space of the glued graph, the space of its binary
tensions, is the cycle space of the $3$-sum, and $M$ is cographic. Both contradict the hypothesis.
\end{proof}

\begin{proof}[Proof of \cref{thm:dist:sumtree}]
Normalize $T$ to full row rank by deleting rows: Gaussian elimination \cite[Theorem~3.3]{Schrijver} finds a set of rows
forming a basis of the row space, and we keep exactly these rows of $T$. The result is a submatrix of $T$, hence TU, and
it has the same row space, hence the same integer kernel. Start with one bag. Every bag $\mathfrak b$ carries a TU matrix $A_{\mathfrak b}$ of full row rank on its real and
virtual elements, its separator copies are disjoint, every copy of size one is neither a loop nor a coloop, and every copy
of size three is a triangle with signed circuit $(1,1,1)$ that contains no cocircuit. Process the bags as follows, using
the first step that applies.

\begin{enumerate}
  \item \emph{One element.} A loop is the one-arc tree, cographic; a coloop is the one-arc tree, graphic.
  \item \emph{Connectivity zero.} For each pair of atoms, minimize $\conn$ over the unions of atoms containing the first
  and avoiding the second. If some minimum is zero, split into the two restrictions with an empty separator, deleting dependent rows of each
restricted matrix; the result is a submatrix of a TU matrix, hence TU, of full row rank.
  \item \emph{Connectivity one.} For each pair of disjoint sets of at most two atoms, each spanning rank at least two,
  minimize $\conn$ over the unions of atoms containing the first and avoiding the second. If some minimum is one, split
  by \cref{lem:app:factor}(1).
  \item \emph{Basic bags.} Normalize $A_{\mathfrak b}$ to $[\,\Id\mid B\,]$. If $B$ is a network matrix, which is tested by
  \cite[Theorem~20.1]{Schrijver} with an explicit tree and digraph, the bag is directed graphic. Otherwise, if $-B\T$ is
  a network matrix, it is directed cographic. Otherwise, if its simplification has ten elements and rank five and equals
  $R_{10}$ under one of the $10!$ bijections with the ten weight-three vectors of $\F_2^5$ \cite[p.~328]{Seymour}, it is
  a parallel extension of $R_{10}$.
  \item \emph{Connectivity two.} For each pair of disjoint sets of at most four atoms, each spanning rank at least four,
  minimize $\conn$ over the unions of atoms containing the first and avoiding the second. Split at a minimum of value
  two by \cref{lem:app:factor}(2).
\end{enumerate}

\emph{Searches.} The connectivity is submodular, since the rank is, and so is its restriction to unions of atoms
containing a fixed set and avoiding another. We minimize it by a strongly polynomial algorithm for submodular function
minimization \cite[Theorem~14.23]{KorteVygen}, as in \cite[proof of Lemma~A.1]{GroupIP}, evaluating ranks by Gaussian
elimination. Let $m$ be the number of coordinates of the current bag; the values are integers in $[0,m]$. There are $O(m^8)$ pairs of anchor sets. A minimizer is a union of atoms
and hence unsplit.

\emph{Bit lengths in the searches.} We use Schrijver's algorithm as presented in \cite[Section~14.4]{KorteVygen}. The
function minimized has a ground set $\Upsilon$ of $q\le m$ atoms; after subtracting its value at the empty set its values are
integers in $[-m,m]$, so every greedy vector $b^{\prec}$ is integral with entries in $[-2m,2m]$. The algorithm keeps
a point $x$ as a convex combination $\sum_j\alpha_jb^{\prec_j}$ of at most $q$ greedy vectors. We store the weights
as $\alpha_j=N_j/D$ with one positive integer $D$; since $0\le\alpha_j\le1$ we have $0\le N_j\le D$, and $Dx$ is
integral with entries of absolute value at most $2mD$. All other quantities are integers in $[0,q]$ or orders, so it
suffices to bound the length of $D$. In step~5 of Schrijver's algorithm \cite[Section~14.4]{KorteVygen}, the coefficients
$\omega_v$ solve a triangular linear system of order at most $q$ whose diagonal entries are positive integers and whose
entries all lie in $[-4m,4m]$. By Cramer's rule and Hadamard's inequality, $\omega_v=K_v/P$ with $P$ the product of the
diagonal entries and integers $K_v\ge0$ of absolute value at most $q^{q}(4m)^q$, so $\zeta\omega_v=K_v/\sum_uK_u$ is
a ratio of integers with $O(q\log(qm))$ bits. The step length is $\min\set{\alpha_i\zeta,-x(t)}$, and the new
weights are old weights, $\alpha_i\zeta\omega_v$, or $\xi\omega_v$ and $\alpha_i-\xi/\zeta$ with
$\xi=-x(t)$. Each has the common denominator $D\sum_uK_u$ or $DP$, so this step multiplies $D$ by an integer with
$O(q\log(qm))$ bits. The step ends by reducing the combination to at most $q$ vectors. While more than $q$ vectors
remain, they are affinely dependent, since every greedy vector lies in the hyperplane $x(\Upsilon)=f(\Upsilon)$ of $\Q^q$; we take an integral affine dependence $\sum_j\nu_jb^{\prec_j}=0$,
$\sum_j\nu_j=0$, whose entries are minors of order at most $q+1$ of the matrix with columns $(b^{\prec_j},1)$, hence of
absolute value at most $(q+1)^{q+1}(2m)^{q+1}$. With $\theta=\min\set{\alpha_j/\nu_j:\nu_j>0}$ attained at $i$, the
new weights $\alpha_j-\theta\nu_j=(N_j\nu_i-N_i\nu_j)/(D\nu_i)$ are nonnegative, sum to one and vanish at $i$. So each
elimination multiplies $D$ by $\nu_i$, which has $O(q\log(qm))$ bits. An iteration adds at most $q$ vectors and so needs
at most $q$ eliminations. By \cite[Lemma~14.22]{KorteVygen} there are $O(q^5)$ iterations. Starting from $D=1$, the
length of $D$ therefore stays $O(q^7\log(qm))$, and every number in a search has polynomial bit length.

\emph{Correctness of the steps.} If a bag has a partition of connectivity zero into nonempty sides, it is unsplit by
\cref{lem:app:propersum}(2), and Step~2 finds one by anchoring an atom of each side. If Step~2 fails, the bag is
connected. If it has a partition of connectivity one with both ranks at least two, \cref{lem:app:propersum}(2) makes it
unsplit, two independent elements of each side lie in at most two atoms of that side, and Step~3 finds a partition of
connectivity at most one with both ranks at least two, hence exactly one. If Step~3 fails, the bag is reduced. Network
matrices are TU \cite[Section~19.3]{Schrijver}. If the bag's matroid is graphic, a connected realization has the basis $I$ as a spanning tree. Its network matrix and $B$ are TU with the same support, so they agree up to signs of rows and
columns \cite[Section~21.1, (7)]{Schrijver}, which are arc reversals, and the test succeeds. The integer kernel of
$[\,\Id\mid B\,]$ is then the set of integer circulations, since $[\,\Id\mid B\,]$ is the incidence matrix of the digraph,
without one row, multiplied on the left by the inverse of the tree block. Dually, the integer kernel is
the set of vectors $(-Bz,z)$ with $z$ integral, and when $-B\T$ is a network matrix these are the integer tensions of its digraph, which is
connected. A loop arc would be a loop or a coloop of the bag, which a connected bag with two or more elements does not have.
A triangle with signed circuit $(1,1,1)$ is a directed cycle in a graphic bag and a set of three arcs in a cographic bag.
The matroid $R_{10}$ has no triangle, since a sum of two weight-three vectors of $\F_2^5$ has even weight, so a
parallel extension of $R_{10}$ has no triangle and its separators are singletons. If a cographic bag carries a triangle,
its simplification has at least four elements, since otherwise it is graphic and Step~4 chooses graphic; it is then
$3$-connected, as in the proof of \cref{lem:app:rankwitness}. If Step~4 fails, the simplification of the reduced bag is
simple, $3$-connected, regular, and not graphic, cographic or $R_{10}$, so \cref{lem:app:rankwitness} gives a partition with
connectivity two and both ranks at least four. Lifted by parallel classes and made unsplit by
\cref{lem:app:propersum}(2), it has four independent elements on each side, in at most four atoms each, so Step~5 finds a
partition of connectivity at most two with both ranks at least four. Its connectivity is two, since the bag is reduced,
and both sides have at least four elements; so \cref{lem:app:factor}(2) applies.

\emph{Invariants.} At a split of a bag along $(X,Y)$, let $S$ be the new separator: empty at connectivity zero, the
new element $f$ of \cref{lem:app:factor}(1) at connectivity one, and the new triangle of \cref{lem:app:factor}(2) at
connectivity two. Its two copies are identified with sign $-1$. Let $a$ and $b$ be integer kernel vectors of the
factors on $X\cup S$ and $Y\cup S$. At connectivity zero the integer kernel of the parent is the product of those of the
factors, since the spans of $X$ and $Y$ meet only in zero. At connectivity one, \cref{lem:app:factor}(1) pairs $a$ and $b$
when $a|_S+b|_S=0$. At connectivity two, \cref{lem:app:factor}(2) pairs them when $\cycd(a|_S)+\cycd(b|_S)=0$, that is,
when $a|_S+b|_S\in\Z(1,1,1)$. Subtracting that integer multiple of the signed circuit $(1,1,1)$ of $S$ from $b$ keeps $b$
in the integer kernel of its factor, leaves $b|_Y$ unchanged and gives $a|_S+b|_S=0$. So in every case the integer
kernel of the parent consists of the restrictions $(a|_X,b|_Y)$ of the pairs of factor kernel vectors with
$b|_S=-a|_S$. Old separators lie in
one factor, in their original coordinates, and keep their identifications. So the matched integer families of the new
tree restrict to those of the old one, and the same holds modulo two; the tree keeps representing $M(T)$ and recovering
$\ker_\Z T$. An old separator copy keeps its conditions in the factor holding it: every parent cycle lifts to a matched
pair, so the traces on the copy still cover all patterns, and a factor cycle supported on the copy glues with the zero
cycle to a parent cycle, so the supported cycles are unchanged. The signed circuit $z$ of an old triangle lifts with zero
on $S$. At connectivity zero $S$ is empty, the lift is the product lift and there is nothing to show. Otherwise we use the standard form in the proof of \cref{lem:app:factor}: the tableau $B$ on the columns
$(I_1,N_1,I_2,N_2)$, with $N_2\subseteq Y$ and the block $C$ in the upper rows and the columns $N_2$, and the
factorization $C=uv$ with $u\ne0$ at connectivity one, respectively $C=[\,u_1\ u_2\,]J$ with $u_1,u_2$ independent at
connectivity two. By the lifts constructed there, $z$ lifts with zero on $S$ if $vz_{N_2}=0$, respectively $Jz_{N_2}=0$.
If the triangle lies in $X$, then $z_{N_2}=0$. If it lies in $Y$, then $z_X=0$, so the upper equations of $B$ give
$Cz_{N_2}=0$, hence $vz_{N_2}=0$, respectively $Jz_{N_2}=0$. A nonempty new separator has its conditions by
\cref{lem:app:factor}.

\emph{Orders along a lineage.} The factors of a split at connectivity one or two are connected, and those of a split at
connectivity two are reduced, by \cref{lem:app:propersum}(1). So the connectivities of the splits along a chain of
descendants never decrease, and neither do the sizes $0,1,3$ of the separators created. Every factor is smaller than its
parent: the retained side of each factor has more elements than the new separator, by the size conditions of
\cref{lem:app:factor} and since sides are nonempty at connectivity zero. So the process ends.

\emph{Properness and size.} At its creation a bag has, besides the copy of the new separator $S$, more than $\abs S$
elements, and its inherited edges have separators no larger than $S$ by the previous paragraph. So every bag has at least
$2\abs D+1$ elements for every separator $D$ at it. This implies that every side of every edge with separator $D$ has more
than $\abs D$ real elements. We use induction on the number of bags of the side. Let $\mathfrak b$ be its bag at the edge. Each
element of $\mathfrak b$ outside the copy of $D$ is real or a virtual element of another edge $f'$, and by induction the
far side of $f'$ has more real elements than $f'$ has virtual elements in $\mathfrak b$. So the side has at
least $\abs{\mathfrak b}-\abs D\ge\abs D+1$ real elements. With the separator conditions, every edge is proper. A bag of degree at most two
other than the initial unsplit bag has at most one inherited edge, whose separator is no larger than its new one, so its elements outside
the new copy include a real element. There are therefore at most $n$ bags of degree at most two. A tree has fewer bags of
degree at least three than leaves, so there are at most $2n$ bags and fewer than $2n$ edges, and at most $n+6\cdot2n=13n$
occurrences. Cographic bags carry fewer than $4n$ virtual triangles, at most two per edge.

\emph{Stars and matrices.} Apply \cref{lem:app:stars}; its hypotheses were checked above. It adds fewer than $8n$ bags and
$48n$ occurrences, which gives at most $10n$ bags and $61n$ occurrences. Finally give every graphic bag the
matrix $[\,\Id\mid P\,]$ of a spanning tree of its digraph, with $P$ the network matrix, and every cographic bag the matrix
$[\,-P\T\mid I\,]$; these are TU and their integer kernels are the integer circulations and tensions in the given
orientations, so all identifications stay valid.

\emph{Running time.} There are at most $2n$ splits and polynomially many searches, each a strongly polynomial submodular
minimization with rank evaluations on TU matrices. Recognition, factorization and refinement are polynomial, and all
matrices stored are TU with elements indexed by $O(\log(n+k))$ bits. The numbers inside the minimizations have polynomial
bit length, as shown under \emph{Bit lengths in the searches}.
\end{proof}

\subsection{Regular recovery}\label{sec:app:recovery}

This subsection proves \cref{thm:dist:recovery}. We first approximate a binary space by a cut space when some cut
space is near it (\cref{thm:app:graphic}), and then find a regular space near a binary space by induction on the
error. Throughout, $\dsym$ is the symmetric distance. Recall that $\dist\le\dsym\le2\dist$, and that $\dsym$
satisfies the triangle inequality, is invariant under orthogonal complements and does not increase under projections and
sections (\cref{lem:prelim:dist}).

\paragraph{Graphs, charts and paths.}
Graphs have finite vertex sets and may have loops and parallel edges. The \emph{cut space} of a graph with edge set
$E$ is the binary row space of its vertex-edge incidence matrix, in which a loop has a zero column; a binary space is
\emph{graphic} if it is a cut space. For a vertex set $Q$ the sum of the incidence rows over $Q$ is the \emph{cut}
$E(Q,\bar Q)$, the set of edges with exactly one end in $Q$, where $\bar Q$ is the complement of~$Q$. Identifying a vertex of one component with a vertex of
another component does not change the cut space: the new row is the sum of the two old rows, and both spaces have
dimension equal to the number of vertices minus the number of components. So we may take graphs connected. The \emph{chart} of a binary space on a coordinate basis $C$ is its unique basis matrix that is the
identity on~$C$. In a connected graph the edges of a spanning tree $T$ form a coordinate basis of the cut space. The row of the chart at a tree edge $x$ is the cut of the vertex set of one
component of $T-x$, so the column of an edge $c$ is the set of edges of the path of $T$ between the ends of~$c$. We
call this chart the \emph{path chart} on~$T$.

Two properties of a tree $T$ are used repeatedly. The map sending an edge set $F\subseteq E(T)$ to its set of vertices
of odd degree is linear over $\F_2$ and injective, because a nonempty forest has a leaf; for the edge set of a path
the image is the pair of its ends. If $X$ is a subtree and $\pi_X(v)$ denotes the vertex of $X$ nearest to $v$, then
the path between two vertices $u,v$ meets $E(X)$ exactly in the path of $X$ between $\pi_X(u)$ and $\pi_X(v)$.

\paragraph{Two tests.}
The \emph{path test} receives a finite set and a list of subsets, and either constructs a tree with this edge set in
which every listed subset is the edge set of a path, or certifies that none exists. It runs in polynomial time by
\cite[Lemma~B.1]{GroupIP}.

The \emph{regularity test} receives a chart $[\,\Id\mid A\,]$ of a binary space $V$. If $V$ is regular, it has a TU
chart $[\,I\mid\tilde A\,]$ on the same coordinate basis with $\tilde A\equiv A\pmod2$, obtained by normalizing a TU
matrix representing $V$ on these columns. On a chordless cycle of length $2t$ in the bipartite support graph of $A$,
the corresponding $t\times t$ submatrix of $\tilde A$ has exactly two nonzero terms in its determinant, one for each
perfect matching of the cycle. Their ratio is the sign $(-1)^{t-1}$ of a cyclic permutation of $t$ elements times the
product of the $2t$ entries. The determinant lies in $\set{0,\pm1}$ only if the two terms cancel, so the product of
the entries is $(-1)^t$: the number of negative entries on the cycle is congruent to $t$ modulo two. 
The test grows a spanning forest of the support graph and splits each fundamental cycle at chords until the pieces
are chordless. A cycle of length $\ell$ splits into two cycles whose lengths sum to $\ell+2$, so a fundamental cycle
of length $\ell$ gives at most $(\ell-2)/2$ chordless pieces. The test solves the resulting linear equations over
$\F_2$ for the signs. Two solutions differ by multiplying rows and columns by $-1$: their entrywise ratio has product
one on every chordless piece, hence on every fundamental cycle, because each splitting chord is counted twice, and
propagating along the forest writes the ratio as a row sign times a column sign. Rescaling the identity columns
restores the chart. This is the uniqueness of TU signings \cite[Section~21.1, (7)]{Schrijver}; see also
\cite[Claim~B.C]{GroupIP}. Hence $V$ is regular if and only if the equations are solvable and the signed chart passes
the test for total unimodularity of \cite[Corollary~B.2]{GroupIP}, and then the signed chart is a TU matrix
representing~$V$. The test runs in polynomial time.

\begin{theorem}[Graphic approximation]\label{thm:app:graphic}
For each fixed integer $b\ge0$ put $z=b+12\cdot2^b+2$, $\bar c_z=2^z(1+(4\cdot2^z+1)^2)$ and $c_b=2b+z+2\bar c_z$. There is an
algorithm that receives a binary basis of a space $V\le\F_2^E$ with $\abs E=N$, runs in time polynomial in $N+1$, and
either returns a graph with edge set $E$ whose cut space $V''$ satisfies $\dsym(V,V'')\le c_b$, or reports failure. It
does not fail if $\dsym(V,V')\le b$ for the cut space $V'$ of some graph with edge set $E$, which is not supplied.
\end{theorem}

\begin{proof}
The algorithm \emph{guesses} by trying every choice of a number of elements, vertices or bits bounded in terms of $b$,
so it tries polynomially many combinations. Each combination is either rejected by a test or produces a graph. The
algorithm returns the first produced graph whose cut space $V''$ satisfies $\dsym(V,V'')\le c_b$, which it checks by
elimination, and reports failure if there is none. It remains to show that some combination produces such a graph
when the promise holds. We fix a connected graph $H$ with cut space $V'$ and $\dsym(V,V')\le b$, and describe a combination,
called \emph{correct}, that does. The idea is to find a space $\hat V$ that contains a cut space $V_1$ with bounded
codimension. The tree paths of $V_1$ then differ from the chart of $\hat V$ by one unknown correction per class of
columns, and we rebuild the tree from pieces whose places are decided by a $2$-satisfiability problem.

\emph{Step 1: a containing space.} Let $C_V$ be a coordinate basis of $V$. The space $V\cap V'$ projects injectively
into $\F_2^{C_V}$; guess a set $J\subseteq C_V$ onto which it projects bijectively. Then
$\abs{C_V\setminus J}=\dim V-\dim(V\cap V')\le b$, so $J$ is found by guessing its complement. Let $m_x$, for $x\in J$,
be the rows of the chart of $V$ on $C_V$ indexed by $J$, and let $M$ be their span. Since $V'$ projects onto $\F_2^J$,
the edges $J$ form a forest of $H$. Extend it to a spanning tree and contract the tree edges outside $J$, which
become loops. The resulting graph $H_J$ has $J$ as a spanning tree, and its cut space is contained in~$V'$. Let $p_x$,
for $x\in J$, be the rows of its path chart on $J$, and put $d_x=m_x+p_x$. These vectors lie in $V+V'$ and vanish on
$J$. Since $\dim(V+V')=\dim(V\cap V')+\dsym(V,V')\le\abs J+b$ and $V+V'$ projects onto $\F_2^J$, the vectors $d_x$ span a
space of dimension at most~$b$.

Root the tree $J$ at a vertex $o$. For $x\in J$ let $Q_x$ be the vertex set of the component of $J-x$ avoiding $o$.
A vertex set is \emph{admissible} if it is some $Q_x$, or $Q_x\setminus Q_y$ for tree edges with $Q_y\subsetneq Q_x$.
The cut of an admissible set in $H_J$ is $p_x$, respectively $p_x+p_y$, and its \emph{discrepancy} is the same
combination $d_x$, respectively $d_x+d_y$. Discrepancies take at most $2^b$ values. Let $\mathfrak N$ be the span of the
values attained as discrepancies of five pairwise disjoint admissible sets; then $\dim\mathfrak N\le b$. For five such sets
$Q^1,\dots,Q^5$ with common discrepancy $\theta$, the same combinations of the rows $m_x$ are the vectors
$E(Q^i,\bar Q^i)+\theta$. An edge has two ends, so it lies in at most two of the cuts $E(Q^i,\bar Q^i)$, and the coordinatewise
majority of the five vectors is~$\theta$. The algorithm therefore finds a basis of $\mathfrak N$ by guessing, for each
basis vector, five combinations of at most two rows $m_x$ each and taking their majority. Put $\hat V=M+\mathfrak N$, which the
algorithm computes. Both $V$ and $\hat V$ contain $M$ with codimension at most $b$, so $\dsym(V,\hat V)\le2b$.

\emph{Step 2: special vertices.} A tree edge $x$ is \emph{bad} if $d_x\notin\mathfrak N$. A vertex $v$ is
\emph{special} if the sum of $d_x$ over the tree edges $x$ at $v$ is not in $\mathfrak N$; it is then an end of a bad
edge. Let $J_0$ be the union of the paths of $J$ from $o$ to and including the
bad edges, so every special vertex lies in~$J_0$.
By the definition of $\mathfrak N$, each value outside $\mathfrak N$ is the discrepancy of at most four pairwise disjoint
admissible sets, and fewer than $2^b$ values lie outside~$\mathfrak N$. We count special vertices by their children in
the rooted tree~$J_0$.
\begin{enumerate}
  \item The root $o$ is one vertex.
  \item A leaf $\ell\ne o$ of $J_0$ is the lower end of a bad edge $x_\ell$. The sets $Q_{x_\ell}$ are pairwise disjoint,
  so there are at most $4\cdot2^b$ such leaves.
  \item A rooted tree has fewer vertices with at least two children than leaves, so there are at most $4\cdot2^b$ such
  vertices in~$J_0$.
  \item Let $v\ne o$ be special with exactly one child in $J_0$, entering edge $x$ and edge $y$ to that child. The
  other tree edges at $v$ are not bad, so the discrepancy $d_x+d_y$ of $Q_x\setminus Q_y$ is not in $\mathfrak N$. This set
  consists of $v$ and the vertices below its children outside $J_0$, so $v$ is the first vertex of $J_0$ on the path
  from any of its elements to $o$. Hence these sets are pairwise disjoint, and there are at most $4\cdot2^b$ such
  vertices.
\end{enumerate}
So at most $12\cdot2^b+1$ vertices are special. Identify all of them into one vertex, and put $H_1=H_J$ if there are
none. The resulting graph $H_1$ is
connected, and its cut space $V_1$ is spanned by the rows of the vertices that are not special, because the rows
of all vertices of a connected graph sum to zero. For $v\ne o$ with entering edge $x$ we have
$\set v=Q_x\setminus\bigcup_yQ_y$ over the edges $y$ from $v$ to its children, so the row of $v$ is
$p_x+\sum_yp_y$, the sum of $p$ over the tree edges at $v$; the same holds at $o$. Writing $p_x=m_x+d_x$, the row of a
vertex that is not special lies in $M+\mathfrak N=\hat V$. Hence $V_1\subseteq \hat V$. Identifying $k$ vertices of a connected
graph lowers the dimension of its cut space by $\max(0,k-1)$, so $\dim V_1\ge\abs J-12\cdot2^b$, while
$\dim \hat V\le\abs J+b$. Thus $V_1$ has codimension at most $z$ in~$\hat V$.

\emph{Step 3: classes and corrections.} Let $C'$ be a coordinate basis of $\hat V$. Since $V_1$ projects injectively into
$\F_2^{C'}$ with image of codimension at most $z$, we can guess $Z\subseteq C'$ with $\abs Z\le z$ such that
$T=C'\setminus Z$ is a coordinate basis of $V_1$, that is, a spanning tree of $H_1$. Let $F$ and $F'$ be the rows of the
chart of $\hat V$ indexed by $T$ and by $Z$, and let $Y$ be the path chart of $V_1$ on $T$. Every row of $Y$ lies in $\hat V$
and is the identity on $T$, so
\[
  Y=F+Y_ZF',
\]
where $Y_Z$ denotes the columns of $Y$ indexed by $Z$. For an element $c$ write $\pi(c)=Y_c$, the edge set of the path of
$T$ between the ends of~$c$. The elements fall into at most $2^z$ \emph{classes} according to their columns of $F'$, and
within a class $\gamma$ we have $\pi(c)=F_c+\omega_\gamma$ for one \emph{correction} $\omega_\gamma=Y_ZF'_c$. The
correction is known in three cases, which the algorithm guesses: it is zero when the column of $F'$ is zero; it is
$F_c$ for an element $c$ of $\gamma$ with $\pi(c)=\emptyset$; and it is the coordinatewise majority of $F_c,F_{c'},
F_{c''}$ for three elements of $\gamma$ whose paths are pairwise edge-disjoint, since every tree edge lies on at most
one of the three paths. Classes in these cases are \emph{corrected}.

\emph{Step 4: parts and parcels.} In a class that is not corrected, all paths are nonempty and no three are pairwise
edge-disjoint. Root $T$ and call the vertex of a path nearest to the root its \emph{top}. Choose a path of the class
with a deepest top $t$, flag its at most two edges at $t$, discard every path of the class through a flagged edge, and
repeat. A path that shares an edge $f$ with the chosen one has its top at or above $t$, so it contains the path from
$f$ up to $t$, whose last edge is flagged; hence it is discarded. So the chosen paths are pairwise edge-disjoint, at
most two are chosen, and at most four flagged edges meet every path of the class. Guess the union $B\subseteq T$ of the
flagged edges over all classes that are not corrected, so $\abs B\le4\cdot2^z$. Guess also the tree $T_B$ with edge set
$B$ obtained from $T$ by contracting the edges outside $B$, and the rows of $Y_Z$ indexed by $B$, which determine the
rows $Y_B=F_B+(Y_Z)_BF'$ of $Y$. The vertices of $T_B$ are the components of $T$ minus the edges in $B$, which we call
\emph{parts}; there are at most $4\cdot2^z+1$ of them.

The algorithm rejects unless every column of $Y_B$ is the edge set of a path of $T_B$, every element of a class that is
not corrected has a nonzero column in $Y_B$, and $(F_c+\omega_\gamma)|_B=Y_{B,c}$ for every element $c$ of a corrected
class $\gamma$; correct guesses pass, since then $F_c+\omega_\gamma=\pi(c)$. An element $c$ with $Y_{B,c}=0$ is
\emph{internal}. Its class is corrected, so $\pi(c)=F_c+\omega_\gamma$ is known and avoids $B$, and in $T$ this path
lies in one part. Every other element $c$ is
\emph{crossing}: the path $Y_{B,c}$ of $T_B$ joins two distinct parts, the \emph{end parts} of $c$, which contain the
ends of~$c$. The edges of $B$ are crossing elements of the class with zero column of~$F'$. A \emph{parcel} is either the
set of internal elements of one class, or the set of crossing elements of one class with one pair of end parts, so there
are at most $2^z(1+(4\cdot2^z+1)^2)=\bar c_z$ parcels. For each crossing element $c$ and each end part $O$ of $c$ we introduce a
\emph{flag} $(c,O)$, which stands for the end of $c$ in~$O$. For crossing elements $c,c'$ of one parcel put
\[
  \Pi(c,c')=(F_c+F_{c'})\setminus B .
\]
In $T$ their paths agree on $B$ and leave the two end parts $O,O'$ at the same vertices, and the corrections cancel.
So $\Pi(c,c')$ is the union of the path in $O$ between the ends of $c$ and $c'$ in $O$ and the corresponding path
in~$O'$.

\emph{Step 5: what suffices.} Call two edges of $T\setminus B$ joined if they lie on a common known path $\pi(c)$ of an
internal element; the classes of the equivalence relation generated by this are the \emph{blocks}. In $T$ every block is
a subtree inside one part, being a union of overlapping paths inside parts. A crossing parcel $\mathfrak p$ is
\emph{active} at a block $X$ if $\Pi(c,c')$ meets $X$ for some $c,c'\in\mathfrak p$. In $T$ such a block lies in an end part
of $\mathfrak p$. So the \emph{domain} of a block, the set of parts that are end parts of every parcel active at it, has at
most two elements when some parcel is active; the algorithm rejects if a domain is empty.

\begin{stepclaim}[Assembly]\label{claim:app:assembly}
Suppose that every block is assigned to a part of its domain. For every part $O$ let there be a tree $T_O$ whose
edges are those of the blocks assigned to $O$, a single vertex if there are none, and a vertex $v(c,O)$ of $T_O$ for
every flag $(c,O)$, such that:
\begin{enumerate}
  \item[(i)] the known path $\pi(c)$ of every internal element with $\pi(c)\ne\emptyset$ is the edge set of a path of
  $T_O$, for the part $O$ of the block containing it; and
  \item[(ii)] for every crossing parcel $\mathfrak p$, each end part $O$ of $\mathfrak p$ and all $c,c'\in\mathfrak p$, the path of $T_O$
  between $v(c,O)$ and $v(c',O)$ has edge set $\Pi(c,c')\cap E(T_O)$.
\end{enumerate}
Then there is a graph, constructed in polynomial time from these data, whose cut space $V''$ satisfies
$\dsym(\hat V,V'')\le z+2\bar c_z$.
\end{stepclaim}

\begin{proof}
Take the disjoint union of the trees $T_O$ and add each edge of $B$ between the vertices $v(c,O)$ of its two flags;
since $T_B$ is a tree, this gives a tree $T'$ with edge set $T$. Every internal element not in $T$ joins the ends of the
path $\pi(c)$ of $T'$, as a loop if the path is empty, and every crossing element not in $T$ joins the vertices of its two
flags. Let $V''$ be the cut space of the resulting graph and $Y'$ its path chart on $T'$. Elements in $T$ are placed as
themselves, consistently with this rule, since an edge $x\in T\setminus B$ is internal with $\pi(x)=\set x$.

We show that $Y'_c+F_c$ depends only on the parcel of $c$. For an internal element $Y'_c=\pi(c)=F_c+\omega_\gamma$. Let
$c,c'$ be crossing elements of one parcel with end parts $O,O'$. Their paths in $T'$ use the same edges of $B$, namely the
path of $T_B$ between $O$ and $O'$, and leave $T_O$ and $T_{O'}$ at the same vertices. So $Y'_c+Y'_{c'}$ is the union
of the path of $T_O$ between $v(c,O)$ and $v(c',O)$ and the corresponding path of $T_{O'}$, which is
$\Pi(c,c')\cap(E(T_O)\cup E(T_{O'}))$ by (ii). Every block meeting $\Pi(c,c')$ is active for the parcel and therefore
assigned to $O$ or $O'$, so this set is $\Pi(c,c')$. On $B$ we have $F_{B,c}+F_{B,c'}=Y_{B,c}+Y_{B,c'}=0$, since the
elements have the same column of $F'$ and the same path in $T_B$. Hence $Y'_c+Y'_{c'}=F_c+F_{c'}$.

So $Y'-F$ has rank at most $\bar c_z$. The rows $u\T F$ with $u\T(Y'-F)=0$ equal $u\T Y'$ and form a subspace of
$\row F\cap V''$ of dimension at least $\abs T-\bar c_z$, while both $\row F$ and $V''$ have dimension $\abs T$; so
$\dsym(\row F,V'')\le2\bar c_z$. Finally $\row F\le \hat V$ has codimension $\abs Z\le z$.
\end{proof}

With $\dsym(V,\hat V)\le2b$ from Step 1 this gives $\dsym(V,V'')\le c_b$. In $H_1$ the tree $T$, its parts, the true parts of the
blocks and the true ends of the crossing elements satisfy the hypotheses of \cref{claim:app:assembly}. It remains to find
such data. A block at which no parcel is active is called \emph{inactive}. The algorithm assigns every inactive block to
an arbitrary part, applies the path test to its internal paths, rejecting on failure, and attaches the
resulting tree at one vertex of the tree of that part at the end. Condition (ii) is not affected, since no flag is
placed inside and no set $\Pi(c,c')$ meets an inactive block.

\emph{Step 6: families.} Fix a part $O$ and let $\mathcal G_O$ be the set of crossing parcels with end part $O$. The
algorithm guesses the set $\mathcal A_O\subseteq\mathcal G_O$ of parcels active at some block assigned to $O$, and the
graph on $\mathcal A_O$ in which two parcels are adjacent if both are active at a common block assigned to $O$. For each
parcel of $\mathcal A_O$ and each edge of this graph it guesses a \emph{witness} block, which is \emph{pinned} to $O$, that
is, forced to be assigned to $O$. A block $X$ may be assigned to $O$ only if the set $\mathrm{act}(X)$ of parcels active
at $X$ is contained in $\mathcal A_O$ and pairwise adjacent. The components of the graph are the \emph{families} of $O$,
so the active set of a block assigned to $O$ lies in one family. A parcel of $\mathcal G_O\setminus\mathcal A_O$ has all its
flags in $O$ placed at one common vertex, which satisfies (ii) for it. For a family $\mathcal K$ let $\mathcal X_{\mathcal K}$
be the set of blocks assigned to $O$ with active set in $\mathcal K$, and $M_{\mathcal K}$ the set of flags $(c,O)$ with
$c$ in a parcel of~$\mathcal K$. Suppose that for each family we build a tree $T_{\mathcal K}$ from the blocks of $\mathcal X_{\mathcal K}$, with
vertices for the flags of $M_{\mathcal K}$, satisfying (i) and (ii) for these blocks and parcels. Then gluing the
family trees, the common vertices of the other parcels and the inactive blocks of $O$ at one vertex gives $T_O$. Indeed,
for a parcel of $\mathcal K$ every block meeting some $\Pi(c,c')$ lies in $\mathcal X_{\mathcal K}$, and paths between vertices
of $T_{\mathcal K}$ stay in $T_{\mathcal K}$.

Fix a family $\mathcal K$ of $O$. For a block $X\in\mathcal X_{\mathcal K}$ with a tree structure, a \emph{position system}
on $X$ is a map $\varpi_X:M_{\mathcal K}\to V(X)$. For two blocks $X\ne X'$, the position systems admit a \emph{cover} if
there are vertices $p$ of $X$ and $p'$ of $X'$ such that every flag $m$ has $\varpi_X(m)=p$ or $\varpi_{X'}(m)=p'$.

\begin{stepclaim}[Gluing along covers]\label{claim:app:covers}
Let $\mathcal X$ be a finite set of trees with pairwise disjoint edge sets, let $M$ be a finite set of flags, and let each
$X\in\mathcal X$ carry a position system $\varpi_X:M\to V(X)$ such that any two of them admit a cover. Then the trees can be
glued at vertices into one tree $T_*$, and the flags placed at vertices $v(m)$ of $T_*$, so that the vertex of $X$
nearest to $v(m)$ is $\varpi_X(m)$ for every $X$ and~$m$.
\end{stepclaim}

\begin{proof}
If $M$ is empty, glue the trees at one vertex. Otherwise fix $m_0\in M$, put $o_X=\varpi_X(m_0)$, and let $S_X$ be the set
of flags $m$ with $\varpi_X(m)\ne o_X$. Let $X\ne X'$ with a cover $(p,p')$ and $S_X\cap S_{X'}\ne\emptyset$. The flag
$m_0$ gives $o_X=p$ or $o_{X'}=p'$, and a flag in $S_X\cap S_{X'}$ excludes both at once. If $o_X=p$, every
$m\in S_X$ has $\varpi_X(m)\ne p$, hence $\varpi_{X'}(m)=p'\ne o_{X'}$. So $S_X\subseteq S_{X'}$, and all flags of $S_X$
have the single position $p'$ on $X'$. If $o_{X'}=p'$, the same holds with $X$ and $X'$ exchanged. Consequently two sets
$S_X$ are disjoint or nested, the smaller is concentrated at one position of the block of the larger, and among
blocks with one common set $S$ at most one has the flags of $S$ at two or more positions.

Order $\mathcal X$ by decreasing $\abs{S_X}$, and among blocks with equal sets put the one whose flags occupy several
positions, if any, last. Start with one vertex carrying all flags. Process the blocks in order. When $X$ is
processed, all flags of $S_X$ sit at one vertex $u$: an earlier block $X'$ meeting $S_X$ has $S_{X'}\supseteq S_X$ by the
ordering, and by the previous paragraph and the tie rule it placed all of $S_X$ at one vertex, while blocks not
meeting $S_X$ did not move these flags. Attach $X$ by identifying $o_X$ with $u$ (with the vertex of $m_0$ if $S_X$ is
empty) and move every $m\in S_X$ to $\varpi_X(m)$. Flags outside $S_X$ lie outside $X$, so their nearest vertex of $X$ is
$o_X=\varpi_X(m)$. A later block meeting $S_X$ has its set inside $S_X$ and hangs at a vertex of $X$ or beyond, and a
later block meeting a flag outside $S_X$ has its set disjoint from $S_X$ and hangs outside $X\setminus\set{o_X}$. So the
nearest vertices of $X$ never change again. Each step glues a tree at one vertex, so the result is a tree.
\end{proof}

By the two properties of trees recalled above, if the position systems on the blocks of $\mathcal X_{\mathcal K}$ satisfy
\begin{enumerate}
  \item[(a)] the internal paths of each block are paths of its tree,
  \item[(b)] for every parcel $\mathfrak p\in\mathcal K$ and $c,c'\in\mathfrak p$ the path of $X$ between the positions of their flags
  has edge set $\Pi(c,c')\cap E(X)$, and
  \item[(c)] any two admit a cover,
\end{enumerate}
then \cref{claim:app:covers} gives $T_{\mathcal K}$ with (i) and (ii). Indeed the path of $T_{\mathcal K}$ between the vertices of
two flags meets each block in the path between their positions, and these pieces add up to $\Pi(c,c')\cap
E(T_{\mathcal K})$. Conversely, in $T$ the blocks of $\mathcal X_{\mathcal K}$ with their true positions, the nearest vertices
to the true ends, satisfy (a), (b) and (c). For (c), let $p\in V(X)$ and $p'\in V(X')$ be the ends of a shortest path
between $X$ and $X'$. Removing the edges of $X$ leaves one component through each vertex of $X$, and $X'$ lies in the
component through $p$. A vertex whose nearest vertex of $X$ is not $p$ reaches $X'$ only through $p$, so its nearest
vertex of $X'$ is the vertex of $X'$ nearest to $p$, which is $p'$. We write $p_{X,X'}=p$ for this vertex of $X$ facing $X'$.

\emph{Step 7: computing positions.} The algorithm cannot compute the true positions, but it can compute, from bounded
guesses and from the block alone, positions that are a coarsening of a valid system. We first note two properties of
the true positions; $X,X'$ are blocks of $\mathcal X_{\mathcal K}$ in $T$.
\begin{enumerate}
  \item[(P1)] If $\mathfrak p$ is active at $X'\ne X$, some flag of $\mathfrak p$ has position $p_{X,X'}$ on $X$. Indeed two flags of
  $\mathfrak p$ have different positions on $X'$, so one of them is not at $p_{X',X}$ and, by the cover, is at $p_{X,X'}$.
  \item[(P2)] If $\Psi\in\mathcal K$ is not active at $X$, all its flags have one position on $X$, by (b), and this
  position is that of a flag of a parcel active at $X$. To see this, take a shortest sequence
  $\Psi=\mathfrak p_0,\mathfrak p_1,\dots,\mathfrak p_k$ with $\mathfrak p_k\in\mathrm{act}(X)$ and $\mathfrak p_{i-1},\mathfrak p_i$ active at a common
  block $X_i$, which exists since $\mathcal K$ is connected. Then $X_i\ne X$, and $\mathfrak p_0,\dots,\mathfrak p_{k-1}$ are not active
  at $X$ and have single positions there. By (P1) both $\mathfrak p_{i-1}$ and $\mathfrak p_i$ have a flag at $p_{X,X_i}$, so all
  these single positions coincide with the position of a flag of~$\mathfrak p_k$.
\end{enumerate}

The \emph{pattern} of a block is its active set; it depends only on the block. For each pattern
$\mathcal P\subseteq\mathcal K$ the algorithm guesses whether no block, exactly one block or at least two blocks of
$\mathcal X_{\mathcal K}$ have pattern $\mathcal P$. Blocks that it names below are pinned to~$O$; it rejects if a named
block does not have pattern $\mathcal P$ or does not have $O$ in its domain, if a block is pinned to two parts, or if the
two occurrences named for a multiple pattern coincide. If it guessed that no block has pattern $\mathcal P$, assigning to
$O$ any block with pattern $\mathcal P$ is forbidden; if it guessed exactly one, this is forbidden for every block with
pattern $\mathcal P$ other than the named one.

\emph{Single patterns.} If exactly one block has pattern $\mathcal P$, the algorithm guesses it. For every two parcels
of $\mathcal P$ it guesses either a pair of their flags with a common position on it, or that there is none. For every
$\Psi\in\mathcal K\setminus\mathcal P$ it guesses a flag of $\mathcal P$ whose position $\Psi$ copies, which
exists by (P2).

\emph{Multiple patterns.} If at least two blocks have pattern $\mathcal P$, consider the tree $\mathcal N_O$ whose nodes are the
vertices of $O$ and the blocks of $O$, each block adjacent to its vertices. The smallest subtree of $\mathcal N_O$ containing
the blocks with pattern $\mathcal P$, the \emph{occurrences}, has at least two leaves, and they are occurrences $X^1,X^2$,
which the algorithm guesses. For $i=1,2$ all other occurrences lie beyond one vertex $p^i$ of $X^i$, so
$p_{X^i,X}=p^i$ for every occurrence $X\ne X^i$. Every $\mathfrak p\in\mathcal P$ is active at $X^i$, so the algorithm can guess
a flag $m^i_{\mathfrak p}$ of $\mathfrak p$ whose position on $X^i$ is not $p^i$. By the cover with $X^i$, the flags $m^i_{\mathfrak p}$,
$\mathfrak p\in\mathcal P$, have a common position on every occurrence other than~$X^i$. For each $\Psi\in\mathcal K\setminus
\mathcal P$ the algorithm guesses a block $X^*_\Psi$ at which $\Psi$ is active and an occurrence $X^0_\Psi$ nearest
to $X^*_\Psi$ in $\mathcal N_O$. The occurrences $X^1,X^2,X^0_\Psi$ are \emph{designated}; at each of them and for each
$\Psi$ the algorithm guesses a flag of $\mathcal P$ whose position $\Psi$ copies, by (P2). Let $X$ be an occurrence
that is not designated. Then $\Psi$ has a single position on $X$, which is $p_{X,X^*_\Psi}$ by (P1). Since
$X^0_\Psi$ is nearest to $X^*_\Psi$, the block $X$ does not lie on the path of $\mathcal N_O$ between them, so
$p_{X,X^*_\Psi}=p_{X,X^0_\Psi}$: the position of $\Psi$ is the first vertex of the cover of $X$ and
$X^0_\Psi$ given by the tree.

\emph{Computing the positions of one block.} Let a block $X$ with pattern $\mathcal P$ be considered for $O$. The algorithm
\emph{links} the guessed pairs of flags for a single pattern, and the flags $m^1_{\mathfrak p}$ (at $X\ne X^1$) or
$m^2_{\mathfrak p}$ (at $X=X^1$) for a multiple pattern. Two parcels of $\mathcal P$ are in one \emph{linked class} if a chain of
links joins them; for a multiple pattern there is one class. Choose a base flag in each class and assign to every flag
$m$ of the class a set $\eta(m)\subseteq E(X)$: zero at the base, $\eta(m')=\eta(m)+(\Pi(c,c')\cap E(X))$ for flags
of members $c,c'$ of one parcel, and $\eta(m)=\eta(m')$ for linked flags. The algorithm rejects if these rules are
inconsistent. It applies the path test to the internal paths of $X$ together with the sets $\eta(m)+\eta(m')$ for
flags of one class, rejecting on failure, and obtains a tree on $E(X)$. It rejects unless, in each class, the distinct
nonempty sets $\eta(m)$ are linearly independent over $\F_2$. Then they are paths from a common vertex: two of them
and their sum are paths, so by the injectivity of the odd-degree map their end pairs meet in one vertex, and three
pairs meeting pairwise without a common vertex would form a triangle and sum to zero. Put the base at that common
vertex, at either end if there is one such path, and anywhere if there is none; let $\varpi_X(m)$ be the base vertex if
$\eta(m)=\emptyset$, and the other end of $\eta(m)$ otherwise. Flags of a parcel $\Psi\notin\mathcal P$ are placed at the position of the guessed flag they copy, except
at an occurrence $X$ of a multiple pattern that is not designated. There the algorithm lists the covers $(p,p')$ of $X$
and $X^0_\Psi$ for the flags of $\mathcal P$ with $p,p'$ occupied by such flags. Two different covers differ in both
vertices, because both blocks carry at least two positions of these flags. Three covers are impossible: a flag has
one position on each block, so it meets at most one first vertex and one second vertex, and satisfies at most two of
the three cover conditions. If there is no cover, the computation for $X$ rejects. If there is one cover, $\Psi$ is placed at its first vertex. If
there are two, the flags of $\mathcal P$ occupy exactly two positions on $X$ and on $X^0_\Psi$, splitting them the same
way, and $\Psi$ is placed at the position of a flag $n_\Psi$ guessed once for all such blocks.

The positions computed for $X$ depend only on $X$, the part $O$ and the guesses, since the designated blocks are
pinned. The algorithm now forms a $2$-satisfiability instance. Every block with two parts in its domain that is not
pinned gets a Boolean variable for its choice; the other blocks have fixed choices, and the combination is rejected if
a fixed choice is forbidden below. For every block and every part of its domain, the choice is forbidden by a unit
clause if it contradicts a guess or if the computation for it rejects. For every two blocks and a common part
$O$ in which their patterns lie in one family, if the computed position systems admit no cover, the clause forbidding
both choices is added. In the implication digraph of the clauses, with arcs $\neg\ell\to\ell'$ and $\neg\ell'\to\ell$
for a clause $\ell\lor\ell'$, the instance is satisfiable if and only if no variable lies in one strongly connected
component with its negation; in that case, setting a literal true when its component comes after the component of its
negation in a topological order of the acyclic digraph of components gives a satisfying assignment. Indeed every arc
$\ell\to\ell'$ comes with the arc $\neg\ell'\to\neg\ell$, so if $\ell$ is true the positions in the order satisfy
$i(\neg\ell')\le i(\neg\ell)<i(\ell)\le i(\ell')$ and $\ell'$ is true; a unit clause $\ell$ is the clause
$\ell\lor\ell$. The components are
found in linear time \cite[Theorem~2.19]{KorteVygen}, and a topological order of an acyclic digraph exists
\cite[Proposition~2.9]{KorteVygen} and is found by repeatedly removing a vertex without entering arcs.

Every satisfying assignment satisfies the hypotheses of \cref{claim:app:assembly}. Indeed the computed positions
satisfy (a) by the path test, (b) because the flags of a parcel active at $X$ lie in one linked class and those of an
inactive parcel share one position, and (c) by the clauses; Step 6 then gives the trees $T_O$.

\emph{Step 8: the correct guesses give a satisfiable instance.} It remains to show that for correct guesses the true
assignment of blocks to parts satisfies every clause. For the cover clauses we first change the true position systems
without losing (a), (b), (c). Call an occurrence of a multiple pattern that is not designated \emph{two-sided} if the
flags of its pattern occupy exactly two positions on it, and sort the two-sided occurrences of a pattern into classes by the
partition of these flags. In each class fix one occurrence $X_0$. At every other occurrence $X$ of the class we move the flags of all parcels outside the pattern to the side corresponding to their side on $X_0$. This is possible because, by (P2), they sit at one of the two positions on $X_0$. Now any two blocks $X,X'$ again admit a cover. Replace each changed block by the fixed occurrence of its
class; the flags are distributed over the two positions of the changed block exactly as over those of the fixed one.
If the two replacements are different blocks, their cover in the tree gives a cover of $X$ and $X'$. Otherwise all
flags lie on two positions of $X$ and on two positions of $X'$ with the same partition into sides, and the position of
one side on $X$ together with the position of the other side on $X'$ is a cover. Conditions
(a) and (b) are unchanged.

For correct guesses the computed positions on $X$ are obtained from the changed system by a map on positions. Within a
linked class they correspond bijectively, since both coincide exactly when $\eta(m)=\eta(m')$; flags of different
classes share no position in $T$, since parcels sharing a position were linked; and the copied positions are correct by
(P2) and by the choice of the designated guesses. At an occurrence that is not designated, the covers listed for $X$
and $X^0_\Psi$ are computed from a bijective image of the true positions of the flags of the pattern. If there is one cover, its first vertex is the true position of $\Psi$. If $X$ was changed, the
fixed occurrence $X_0$ of its class has the corresponding unique cover with $X^0_\Psi$ and $\Psi$ at its first
vertex, so the change did not move~$\Psi$. If there are two, $X$ is two-sided
with the partition of $X^0_\Psi$, so it lies in the class of that partition, and after the change $\Psi$ is on the side it has on
$X_0$; the correct $n_\Psi$ is a flag of that side. A map on positions preserves covers, since a cover $(p,p')$
becomes the cover of the images. So every cover clause holds, and the computations of the local tests succeed because
the true block trees pass them. 

All guesses involve a number of elements, vertices, blocks and bits bounded in terms of $b$, because there are at most
$4\cdot2^z+1$ parts, $\bar c_z$ parcels and $2^{\bar c_z}$ patterns. Each combination needs polynomially many path tests, cover tests and
one $2$-satisfiability instance with polynomially many clauses. Hence the running time is polynomial in $N+1$ for
fixed~$b$.
\end{proof}

\begin{proof}[Proof of \cref{thm:dist:recovery}]
The idea is an induction on the error budget $b$. Either the space is close to a graphic space or its complement is,
or a search for cuts of order at most $2+2b$ splits the problem into a bounded number of pieces of smaller budget, or the search fails. In the last case Seymour's decomposition gives a cut of order at most two with one side known exactly, and we
compress that side to at most three elements.

We use the following splitting inequality for subspaces $A,A'$ of $\F_2^E$ and $X\subseteq E$ with complement $\bar X$:
\[
  \dsym(\proj AX,\proj{A'}X)+\dsym(\sect A{\bar X},\sect{A'}{\bar X})\le \dsym(A,A').
\]
Indeed $\dim A=\dim\proj AX+\dim\sect A{\bar X}$ for every space, $\proj{(A\cap A')}X\subseteq\proj AX\cap\proj{A'}X$ and
$\sect{(A\cap A')}{\bar X}=\sect A{\bar X}\cap\sect{A'}{\bar X}$, so
$\dim(\proj AX\cap\proj{A'}X)+\dim(\sect A{\bar X}\cap\sect{A'}{\bar X})\ge\dim(A\cap A')$. 

\emph{The induction.} For $b\ge0$ we construct an algorithm that receives a binary space $V$ on $N$ elements, runs in time
polynomial in $N+1$, and returns a regular space $V^\circ$, as a TU matrix, with $\dsym(V,V^\circ)\le C^{\mathrm{rec}}_b$ whenever some
regular space $V'$ satisfies $\dsym(V,V')\le b$. Here $C^{\mathrm{rec}}_0=0$ and, with $m=2+2b$ and $c_b$ from \cref{thm:app:graphic},
\[
  C^{\mathrm{rec}}_b=4\max\bigl(c_b,\,10,\,4C^{\mathrm{rec}}_{b-1}+100m\bigr)\qquad(b\ge1).
\]
The algorithm may fail when the promise does not hold: it reports failure whenever a step below cannot be carried out,
namely when at a tree edge with two failing sides some side has no run with budget $b-1$ returning a regular space
within error $C^{\mathrm{rec}}_{b-1}$ of its input, when the search of Step~3 finds no small cut, or when neither side of the cut found
there has a regular projection. Every space it returns is tested for regularity by the
regularity test and has its error computed. Since $\dsym\le2\dist$, the theorem follows with $b=2a$ and $K_1(a)=C^{\mathrm{rec}}_{2a}$.
For $b=0$ the algorithm applies the regularity test to $V$. Let $b\ge1$, and fix a regular $V'$ with $\dsym(V,V')\le b$. The
algorithm repeats Steps 1 to 3 below; each round either returns a regular answer within error $C^{\mathrm{rec}}_b/4$ of the current
space or compresses the current space, keeping the budget $b$. Step 4 then undoes the compressions.

Throughout we use the following notions. A \emph{small cut} is a partition $(S,\bar S)$ of the current elements with
$\conn_V(S)=t\le2$ and both sides of size at least $1$, $2$ or $4$ for $t=0,1,2$. A side $S$ \emph{matches} if
$\proj VS=\proj{V'}S$ and $\sect VS=\sect{V'}S$. Adding a vector to a space changes $\conn$ by at most one, so passing
through $V\cap V'$ gives $\abs{\conn_V-\conn_{V'}}\le b$. Suppose neither side of a cut $(S,\bar S)$ matches. If the
sections on $\bar S$ differ, the splitting inequality with $X=S$ gives $\dsym(\proj VS,\proj{V'}S)\le b-1$; if the
projections on $\bar S$ differ, the inequality with $X=\bar S$ gives $\dsym(\sect VS,\sect{V'}S)\le b-1$. The same then holds for every
subset of $S$ with projections, respectively sections, of the same kind, and the spaces $\proj{V'}S$ and $\sect{V'}S$ are
regular by \cref{lem:arith:basic}.

\emph{Step 1: small or graphic.} If $N\le10$, return the zero space, at error $\dim V\le10\le C^{\mathrm{rec}}_b/4$. Otherwise apply
\cref{thm:app:graphic} with budget $b$ to $V$ and to $V^\perp$, complementing the second answer. A graph returned
gives a regular answer at error at most $c_b\le C^{\mathrm{rec}}_b/4$: the cut space is the binary row space of a directed incidence
matrix, which is TU because every square submatrix has a column with at most one nonzero entry or rows summing to
zero, and complements of regular spaces are regular (\cref{lem:arith:basic}).

\emph{Step 2: searching for a partition.} Let $[\,\Id\mid A\,]$ be a chart of $V$ with rows indexed by a coordinate basis
$C$, and let $\Gamma$ be the symmetric matrix indexed by the elements with $\Gamma[C,\bar C]=A$, $\Gamma[\bar C,C]=A\T$ and
zeros elsewhere. Then $\conn_V(X)=\rank\Gamma[X,\bar X]$: the rank of the columns $X$ of the chart is
$\abs{C\cap X}+\rank A[C\setminus X,X\setminus C]$, and inserting this in $\conn_V(X)=r_V(X)+r_V(\bar X)-\abs C$ leaves the
ranks of the two blocks of $\Gamma[X,\bar X]$. For an invertible submatrix $\Gamma[I',J']$ of order at most $m$, the
empty submatrix of order zero included, and a set
of inside pins containing $I'$ and outside pins containing $J'$, let $\mathcal U$ be the closure of the inside pins under
the relation $i\to j$, defined by
$\Gamma_{ij}\ne\Gamma[i,J']\,\Gamma[I',J']^{-1}\,\Gamma[I',j]$, whose right side is $0$ when $I'=J'=\emptyset$. If no outside pin lies in $\mathcal U$, then all entries
of $\Gamma[\mathcal U,\bar{\mathcal U}]$ satisfy the equality, so $\Gamma[\mathcal U,\bar{\mathcal U}]=
\Gamma[\mathcal U,J']\,\Gamma[I',J']^{-1}\,\Gamma[I',\bar{\mathcal U}]$ and $\conn_V(\mathcal U)\le\abs{I'}$. Conversely,
if $(X,\bar X)$ is a cut containing the inside pins in $X$ and the outside pins in $\bar X$, and $\Gamma[I',J']$ is an
invertible submatrix of $\Gamma[X,\bar X]$ of order $\rank\Gamma[X,\bar X]$, then the rank factorization of
$\Gamma[X,\bar X]$ shows that no arrow leaves $X$, so $\mathcal U\subseteq X$.

The algorithm grows a tree of element sets, starting from the root $E$. At a node $Y$ with $\conn_V(Y)\le6m$ and
$\abs Y\le6m$ it makes a leaf with the zero answer. If $\abs Y>6m$, it flags $6m$ elements of $Y$, including rows that
span the rows of $\Gamma[Y,\bar Y]$, and tries every division of the flags into inside and outside pins together with
every invertible submatrix $\Gamma[I',J']$ of order at most $m$, adding $I'$ to the inside and $J'$ to the outside pins;
a trial is discarded if an outside pin lies in $\mathcal U$. There are at most $2^{6m}N^{2m}$ trials. Suppose
$\mathcal U$ contains $j$ flags. The columns outside $\mathcal U$ contribute rank at most $m$ to
$\Gamma[Y\cap\mathcal U,\,\cdot\,]$. The columns of $\mathcal U\setminus Y$ contribute at most $6m$, since the flagged rows
span $\Gamma[Y,\bar Y]$, and at most $j+m$, since the flagged rows outside $\mathcal U$ restricted to columns in $\mathcal U$
have rank at most $m$ by symmetry. The same count applies to $Y\setminus\mathcal U$ with $6m-j$ flags, so
\[
  \conn_V(Y\cap\mathcal U)\le m+\min(6m,j+m),\qquad \conn_V(Y\setminus\mathcal U)\le m+\min(6m,7m-j).
\]
If $2m\le j\le4m$, the algorithm splits $Y$ into the two nonempty children $Y\cap\mathcal U$ and $Y\setminus\mathcal U$,
both of order at most $6m$. If $j>4m$, it runs the algorithm with budget $b-1$ on $\proj V{(Y\cap\mathcal U)}$ and on $\sect V{(Y\cap\mathcal U)}$. If one run returns a regular space within error $C^{\mathrm{rec}}_{b-1}$ of its input, it stores this answer at the leaf $Y\cap\mathcal U$, of order at most $7m$, and continues with $Y\setminus\mathcal U$, of order below
$4m$, if it is nonempty. The search \emph{gets stuck} if a node admits none of these moves.

Suppose some cut $(X,\bar X)$ with $\conn_V(X)\le m$ has neither side matching. At a node $Y$ that needs a move, let
$X^*\in\set{X,\bar X}$ contain at least $3m$ of the flags, pin the flags by their side, and take as $\Gamma[I',J']$ a pivot of maximal order
in $\Gamma[X^*,\bar X^*]$. Then $\mathcal U\subseteq X^*$ and $j\ge3m$. If $j\le4m$ the split is available. Otherwise
$Y\cap\mathcal U$ is a subset of the side $X^*$, which does not match while the other side does not match either, so the
run with budget $b-1$ succeeds on its projection or its section. Hence the search never gets stuck in this case. Each
move creates a leaf or splits a node into two nonempty parts, so the tree has at most $2N$ nodes and the search takes
polynomial time.

\emph{Using a completed tree.} Every node has order at most $7m$. Call a side of a tree edge \emph{failing} if its
projection or its section is not regular; a failing side does not match. If some tree edge has two failing sides,
neither side matches, so the runs with budget $b-1$ succeed on the projection or the section of each side, and the
algorithm returns the direct sum of the two answers; if some side has no such answer, it reports failure, which by
the above happens only off the promise. Otherwise it orients every edge toward its failing side, if any,
and arbitrarily otherwise, and follows the arrows to a sink. The branches at the sink do not fail, and the algorithm
returns the direct sum of the regular sections of $V$ on the branches with the answer stored at the sink, if the sink
is a leaf. In both cases the elements are partitioned into at most four parts $S_i$ with $\conn_V(S_i)\le7m$, each with a
regular space $V_i$ satisfying $\dsym(V_i,\sect V{S_i})\le C^{\mathrm{rec}}_{b-1}+7m$; for a leaf with the zero answer the error is at most
$\abs{S_i}\le6m$. The map from $V$ to $\bigoplus_i\proj V{S_i}/\sect V{S_i}$ has kernel $\bigoplus_i\sect V{S_i}$, so
this space has codimension at most $\sum_i\conn_V(S_i)\le28m$ in $V$. Hence the error of the direct sum is at most
$28m+4(C^{\mathrm{rec}}_{b-1}+7m)=4C^{\mathrm{rec}}_{b-1}+56m\le C^{\mathrm{rec}}_b/4$.

\emph{Step 3: compressing a matching side.} Suppose the search gets stuck. Then every cut of order at most $m$ has a
matching side, and the two spaces have the same connectivity on it. A small cut of $V'$ has order at most $2+b\le m$ in
$V$, so it is a small cut of $V$ of the same order, and conversely. Under the promise a small cut exists. If $V'$ is zero or $\F_2^E$, every cut has order zero. Otherwise let $[\,\Id\mid B\,]$ be a TU chart of $V'$, which
exists because pivoting a TU matrix keeps it TU, and apply Seymour's decomposition in the form of \cite[Corollary~19.6b]{Schrijver}
to $B$; we use it only for existence.
\begin{enumerate}
  \item If $B$ or $B\T$ is a network matrix, then $V'$ or ${V'}^\perp$ is graphic, since the binary columns of a network
  matrix are tree paths, and Step 1 has returned.
  \item If $B$ is one of the two special $5\times5$ matrices, then $N=10$, which Step 1 excludes.
  \item If $B$ has a zero column, or a column with one nonzero entry, or two dependent columns, then $V'$ has a loop, which
  is a cut of order zero, or a parallel pair, which is a cut of order at most one. Rows of $B$ are columns of the chart
  $[\,B\T\mid I\,]$ of ${V'}^\perp$, and $\conn_{{V'}^\perp}=\conn_{V'}$.
  \item Suppose the rows and columns of $B$ split into two blocks with off-diagonal ranks summing to at most two and at
  least four rows plus columns in each diagonal block. Then the corresponding elements form a cut of $V'$ of order at most two with
  both sides of size at least four, because binary ranks are at most rational ranks.
\end{enumerate}
The algorithm finds a small cut of $V$ of minimum order $t$ by trying $t=0,1,2$ in turn, guessing $1$, $2$ or $4$
elements for each side as pins and an invertible $\Gamma[I',J']$ of order at most $t$, whose rows and columns are added
to the inside and outside pins; the closure of such pins inside a small cut of order $t$
lies inside its side, so the first success has the minimum order.

If the projections of $V$ on both sides are regular, the algorithm returns their direct sum, which contains $V$ with
codimension $t\le2$. If neither projection is regular, it reports failure. Otherwise exactly one side $S$ has a regular
projection. Under the promise the cut has a matching side, whose projection is that of $V'$ and hence regular, so the
side $S$ matches. Put $P_S=\proj VS=\proj{V'}S$ and $Q_S=\sect VS=\sect{V'}S$, so
$\dim P_S/Q_S=t$. The algorithm replaces the elements of $S$ by \emph{ports}, the $2^t-1$ nonzero linear forms on
$P_S/Q_S$, which are $0$, $1$ or $3$ new elements. The compression map $\rho$ on $P_S\oplus\F_2^{\bar S}$ keeps the elements
of $\bar S$ and reads the ports on the first summand. Its kernel is $Q_S$, extended by zeros, which lies in $V$ and in
$V'$. For any two spaces containing $\ker\rho$, the image of their intersection is the intersection of their images and
all dimensions drop by $\dim Q_S$; so $\dsym(\rho V,\rho V')=\dsym(V,V')\le b$. For $t=2$ the readings of the three ports sum to
zero on every vector. Let $P_S^+=\set{(p,\phi(p)):p\in P_S}$ be the space $P_S$ with the readings $\phi$ of its ports
appended. We show that $\rho V'$ and $P_S^+$ are regular, so that the promise persists and the algorithm can test
$P_S^+$, rejecting if it is not regular.

For $t=0$ there are no ports, $\rho V'=\proj{V'}{\bar S}$ and $P_S^+=P_S$. For $t=1$, let $K$ be a coordinate basis of
$\sect{V'}{\bar S}$ and $V'_0$ the space of vectors of $V'$ vanishing on $K$. Restriction to $S$ maps $V'_0$ onto $P_S$,
since every vector of $V'$ can be corrected on $K$ by a vector of $\sect{V'}{\bar S}$, and injectively, since a vector of
$V'_0$ vanishing on $S$ lies in $\sect{V'}{\bar S}$ and vanishes on its coordinate basis~$K$. So every element $f\in\bar S\setminus
K$ defines a linear form on $P_S$, which vanishes on $Q_S$ because vectors of $Q_S$ extended by zeros lie in $V'_0$. These
forms have joint kernel $Q_S$, because a vector of $P_S$ on which all vanish has a lift in $V'$ that is zero on $\bar S$.
So some element $f$ reads the unique port, and $P_S^+$ is the projection of $V'_0$ onto $S\cup\set f$, a minor of $V'$.
Exchanging the two sides, let $V'_1$ be the space of vectors of $V'$ vanishing on a coordinate basis of $Q_S$;
restriction to $\bar S$ maps it bijectively onto $\proj{V'}{\bar S}$, and some element $f'\in S$ reads a nonzero form on
$\proj{V'}{\bar S}/\sect{V'}{\bar S}$. On $V'_1$ both this reading and the port reading are linear forms that vanish on
$\sect{V'}{\bar S}$ and are not zero, and the quotient has dimension one, so they agree. Every vector of $V'$ differs from
the vector of $V'_1$ with the same restriction to $\bar S$ by a vector of $Q_S$, on which the port reading vanishes.
Hence $\rho V'$ is the projection of $V'_1$ onto $\bar S\cup\set{f'}$, again a minor of~$V'$.

For $t=2$ we use \cref{lem:app:factor}(2), for existence only, with a full-row-rank TU matrix representing $V'$, the
partition $(S,\bar S)$ and no virtual separators, so that every cut is unsplit. Its hypotheses hold. The cut has order
$\conn_{V'}(S)=\conn_V(S)=2$ because $S$ matches. Since every small cut of $V'$ is a small cut of $V$ of the same order and
$t=2$ is the minimum order, $V'$ has no small cut of order $0$ or $1$. So its matroid is connected, has no cut of order
one with both sides of size at least two, in particular none with both side ranks at least two, and has no loops or
parallel pairs. Both sides have at least four elements, and a set of at least four elements of a binary matroid without
loops and parallel pairs has rank at least three, since a binary space of dimension two has only three nonzero
vectors. The lemma gives TU matrices $A_S$ and $A_{\bar S}$ on $S\cup\mathfrak P$ and $\bar S\cup\mathfrak P$, for a new ordered triple
$\mathfrak P$, such that the matroid of $V'$ is the $3$-sum of their matroids. By definition \cite[Section~1, p.~305]{Seymour}, the
cycles of the $3$-sum are the sets $C_1\triangle C_2$ with $C_i$ a cycle of the $i$-th factor and $C_1\cap\mathfrak P=
C_2\cap\mathfrak P$, and $\mathfrak P$ is a circuit of both factors. Let $V'_S$ and $V'_{\bar S}$ be the binary row spaces of $A_S$
and $A_{\bar S}$, whose orthogonal complements are the cycle spaces. Take a second copy $\mathfrak P'$ of $\mathfrak P$ for the
second factor and let $\tilde V$ be the space of pairs $(c_1,c_2)\in {V'_S}^\perp\times {V'_{\bar S}}^\perp$ that agree on $\mathfrak P$ and
$\mathfrak P'$. Then ${V'}^\perp=\proj{\tilde V}{(S\cup\bar S)}$, so $V'=\sect{\tilde V^\perp}{(S\cup\bar S)}$ by the identity $(\proj{V}{S})^\perp=\sect{(V^\perp)}{S}$ of \cref{sec:arith:prelim}. The space $\tilde V^\perp$ is $V'_S\times V'_{\bar S}$ plus the vectors equal to one $\tau$ on $\mathfrak P$ and on $\mathfrak P'$ and
zero elsewhere. Its vectors vanishing on $\mathfrak P\cup\mathfrak P'$ give
\[
  V'=\set{(x,y):(x,\tau)\in V'_S\text{ and }(y,\tau)\in V'_{\bar S}\text{ for some }\tau\in\F_2^{\mathfrak P}} .
\]
Since $\mathfrak P$ is a circuit, all vectors of either factor have even weight on $\mathfrak P$ and its rank is two, so both
factors project onto the even-weight space $\ev(\mathfrak P)$. With the displayed equation this gives $\proj{V'_S}S=P_S$. Let $\Sigma_1$
and $\Sigma_2$ be the subspaces of $\ev(\mathfrak P)$ read by the vectors of $V'_S$ vanishing on $S$, respectively of
$V'_{\bar S}$ vanishing on $\bar S$. A vector $p\in P_S$ determines its reading $\tau(p)$ on $\mathfrak P$ modulo $\Sigma_1$.
By the displayed equation, $p\in Q_S$ exactly when some reading of $p$ lies in $\Sigma_2$, that is, when
$\tau(p)\in\Sigma_1+\Sigma_2$. So $P_S/Q_S\cong\ev(\mathfrak P)/(\Sigma_1+\Sigma_2)$, and $t=2=\dim\ev(\mathfrak P)$ forces
$\Sigma_1=\Sigma_2=0$. Then $\tau:P_S\to\ev(\mathfrak P)$ is linear and onto with kernel $Q_S$, and its three coordinates are
the three nonzero forms on $P_S/Q_S$. We identify the ports with $\mathfrak P$ accordingly. Hence $V'_S=P_S^+$. By the
displayed equation, a vector $(y,\tau)$ of $V'_{\bar S}$ has $\tau=\tau(x)$ for some $(x,y)\in V'$, and a vector $(x,y)\in V'$ gives
$(y,\tau(x))\in V'_{\bar S}$; so $V'_{\bar S}=\rho V'$. Both are regular.

The algorithm keeps the \emph{pending equation} $z_1+z_2+z_3=0$ on the ports $\mathfrak P=(z_1,z_2,z_3)$ if $t=2$, and continues with $\rho V$ at
budget $b$. Every older pending equation is a vector $h$ of support at most three that vanishes on the current space.
Its part on $S$ vanishes on $Q_S$, so it is zero or the reading of one port, and $h$ becomes an equation of support at
most three on the ports and $\bar S$ that vanishes on $\rho V$.

\emph{Step 4: enforcing and expanding.} Each compression replaces at least $1$, $2$ or $4$ elements by $0$, $1$ or $3$
ports, so after at most $N$ compressions Step 1, 2 or 3 returns a regular answer $V^\circ_0$ within error $C^{\mathrm{rec}}_b/4$ of the final
space $V_k$. The pending equations vanish on $V_k$, so their restrictions to $V^\circ_0$ vanish on $V^\circ_0\cap V_k$, which has
codimension at most $C^{\mathrm{rec}}_b/4$ in $V^\circ_0$; hence these restrictions span at most $C^{\mathrm{rec}}_b/4$ dimensions. Choose pending equations
whose restrictions form a basis of this span, let $Z_0$ be the union of their supports, and replace $V^\circ_0$ by its
subspace of vectors vanishing on $Z_0$. This subspace is regular, being a section padded by zero columns, satisfies all
pending equations, and lies within $\abs{Z_0}\le3C^{\mathrm{rec}}_b/4$ of $V^\circ_0$, so within $C^{\mathrm{rec}}_b$ of $V_k$.

The algorithm undoes the compressions in reverse order, replacing the current answer $V^\circ$ by its full preimage
$\rho^{-1}(V^\circ)\subseteq P_S\oplus\F_2^{\bar S}$. The answer satisfies the pending equations of its stage, and these include
the even equation of the ports of the last compression, so $V^\circ$ lies in the image of $\rho$. Both the preimage and the
previous space contain $\ker\rho$, so the error is unchanged by the argument of Step 3. The preimage satisfies the
pending equations of the previous stage, since each of them is the composition of an equation of the current stage with
$\rho$. The preimage is the set of pairs $(p,y)$ with $(p,\tau)\in P_S^+$ and $(\tau,y)\in V^\circ$ for some port vector $\tau$,
so it is a gluing of the regular spaces $P_S^+$ and $V^\circ$ along the ports. For $t=0$ it is the direct sum $P_S\oplus V^\circ$. For
$t=1$ the port is a non-loop of $P_S^+$; if it is a non-loop of $V^\circ$, the preimage is their $2$-gluing, and otherwise it
is $Q_S\oplus\proj{V^\circ}{\bar S}$. For $t=2$ the ports $\mathfrak P$ form a triangle of $P_S^+$, and $\proj{V^\circ}\mathfrak P$ is a subspace of
$\ev(\mathfrak P)$. If it is all of $\ev(\mathfrak P)$, the preimage is the triangle gluing. If it is spanned by one vector of
weight two, say with support $\set{z_1,z_2}$, then $V^\circ$ vanishes on $z_3$ and agrees on $z_1,z_2$. The preimage is then the
$2$-gluing along $z_1$ of the section of $P_S^+$ on which $z_3$ vanishes, projected away from $z_2$, with the projection
of $V^\circ$ away from $z_2,z_3$; the port $z_1$ is a non-loop of both. If it is zero, the preimage is
$Q_S\oplus\proj{V^\circ}{\bar S}$. In all
cases the preimage is regular by \cref{prop:dist:sums} and \cref{lem:arith:basic}, and the regularity test produces a TU matrix for it. The algorithm outputs this matrix for the fully expanded
answer.

The final answer $V^\circ$ satisfies $\dsym(V,V^\circ)\le C^{\mathrm{rec}}_b$. The search, the pins and pivots, and the calls at budget
$b-1$ are polynomial in number for fixed $b$, each call runs in polynomial time by induction, and there are at most $N$
compressions. Hence the algorithm runs in time polynomial in $N+1$.
\end{proof}

\section{Proofs for Section~\ref{sec:cliques}}\label{app:cliques}

This appendix proves the results of \cref{sec:cliques} whose proofs were deferred, and the triangle-cell lemma
\cref{lem:app:cells} of \cref{sec:dist}.

\subsection{Bounded replacement of a shore}\label{app:cliques:replace}

\begin{proof}[Proof of \cref{prop:cliques:replace}]
Write $V=\bin L$, $q=\conn_L(S)=\conn_V(S)$ and $\bar S=E\setminus S$. By \cref{lem:prelim:minors} the
rank of a set over $\Q$ is at least its rank over $\F_2$, and $\conn_L(S)-\conn_V(S)$ is the sum of the rank losses of
$S$ and $\bar S$. So neither loses rank, and by \cref{lem:prelim:minors} the binary reductions of the sections $\sect LS$ and
$\sect L{\bar S}$ are $\sect VS$ and $\sect V{\bar S}$.

\emph{A block form.} Choose $I\subseteq S$ indexing a basis of $\sect VS$, choose $K\subseteq\bar S$ indexing a basis of
$\sect V{\bar S}$, and extend $K$ by $J\subseteq\bar S$ to a basis of $\proj V{\bar S}$. Then $\abs J=q$ and $I\cup
K\cup J$ indexes a basis of $V$, hence of $L$. Normalize a basis of $L$ to the identity on these columns. A lattice basis of $\sect L{\bar S}\cap\Z^{\bar S}$
reduces to a basis of $\bin{(\sect L{\bar S})}=\sect V{\bar S}$ (\cref{thm:arith:reduction}), so its columns on $K$
form a matrix that
is invertible modulo two, and $\sect L{\bar S}$ has a basis normalized on $K$ with odd denominators. Replacing the rows
indexed by $K$ by this basis then gives a basis matrix
\[
  \begin{pmatrix}\check\Psi_0&0\\ \check\Psi_1&\Psi_1\\ 0&\Psi_0\end{pmatrix}
  \qquad(\text{columns }S\mid\bar S).
\]
Here $\check\Psi_0$ is the identity on $I$ and $\check\Psi_1$ vanishes on $I$. Likewise $\Psi_0$ is the identity on $K$, and
$\Psi_1$ vanishes on $K$ and is the identity $\Id_q$ on $J$. The rows of $\check\Psi_0$ vanish on $\bar S$ because $K\cup J$ is a basis of
$\proj L{\bar S}$. All entries have odd denominators, since the inverse of a matrix that is invertible modulo two has
odd denominators, so the block form reduces modulo two to a basis of $V$.

\emph{Determinant profiles.} For $0\le j\le q$, a set $X\subseteq S$ of $\dim\sect LS+j$ columns and a $j$-subset
$P$ of the $q$ shared rows, let $a_P(X)$ be the determinant of the rows of $\check\Psi_0$ and the rows $P$ of
$\check\Psi_1$ on $X$. Each $a_P(X)$ is, up to sign, a maximal minor of the block form (complete $X$ by $K$ and the columns
of $J$ belonging to the shared rows not in $P$). So it is a ratio of two maximal minors of an integral basis of $L$,
and after dividing both by their gcd it is a ratio of integers of absolute value at most $D$. The \emph{left profile} of
the block form is the family, over $j$, of the sets $\{(a_P(X))_P:X\}$. It takes boundedly many values in terms
of $D$ and $q$. By the Laplace expansion along the columns in $S$, a maximal minor on $X\sqcup Y$ ($Y\subseteq\bar S$)
equals $\sum_P\pm a_P(X)\,b_{P}(Y)$. Here $b_P(Y)$ is the determinant of the shared rows not in
$P$ and the rows of $\Psi_0$ on $Y$, and the sign depends only on the position of $P$ among the shared rows.
Hence the left profile and the right blocks determine the set of nonzero absolute maximal minors up to a common factor,
and therefore $\mur(L)$.

\emph{Comparison profiles.} By \cref{lem:cliques:localcost} every regular $V'$ with $\dsym(V,V')=\sdreg(V)$ has
$\dsym(\sect VS,\sect{V'}S)\le2q$ and $\conn_{V'}(S)\le5q$. A regular space is the reduction of a space with $\mur=1$, and with
$\mur=1$ no rank is lost. So $V'$ has a block form of the same shape with blocks $\check\Xi_0,\check\Xi_1$ on $S$ and $\Xi_1,\Xi_0$ on $\bar
S$, $t=\conn_{V'}(S)$ shared rows, and a left profile with entries in $\{0,\pm1\}$. Bars denote binary reduction. Put
$m_S=\dsym(\row\bar{\check\Psi}_0,\row\bar{\check\Xi}_0)$ and
\[
  \mathcal I_S=\{(z,w)\in\F_2^q\times\F_2^t:\ z\bar{\check\Psi}_1+w\bar{\check\Xi}_1\in\row\bar{\check\Psi}_0+\row\bar{\check\Xi}_0\},
\]
and define $m_{\bar S}$ and $\mathcal I_{\bar S}$ in the same way with $\Psi$ and $\Xi$. Then
\begin{equation}\label{eq:cliques:cost}
  \dsym(V,V')=m_S+m_{\bar S}+q+t-2\dim(\mathcal I_S\cap\mathcal I_{\bar S}).
\end{equation}
Indeed, a common vector of $V$ and $V'$ determines its coefficients $z$ on the shared rows of $V$ and $w$ on those of
$V'$. A pair $(z,w)$ occurs exactly when it lies in $\mathcal I_S\cap\mathcal I_{\bar S}$, because the private coefficients
can be chosen separately on the two shores. And the vectors with $z=0$ and $w=0$ form $(\sect VS\cap\sect{V'}S)\oplus(\sect
V{\bar S}\cap\sect{V'}{\bar S})$. Substituting the dimensions gives \eqref{eq:cliques:cost}. Consider all tuples $(t,\text{left profile of }(\check\Xi_0,\check\Xi_1),m_S,\mathcal I_S)$ with $t\le5q$, $m_S\le2q$ and
$\{0,\pm1\}$-valued left profile, over all left blocks $(\check\Xi_0,\check\Xi_1)$ with odd denominators, of full row rank modulo two and normalized on some
private columns. Add the set of these tuples to the left profile of $L$. This is again finite data, bounded in terms of $D$ and $b$.

\emph{Replacement.} Consider the left blocks $(\check\Psi'_0,\check\Psi'_1)$, on any finite set $S'$, with odd denominators, the same
normalization on some private columns and full row rank modulo two. Among those with regular binary row spaces of
$\bar{\check\Psi}'_0$ and of the two blocks together, and with the same augmented profile as $(\check\Psi_0,\check\Psi_1)$, choose one with $\abs{S'}$ least. The original block
qualifies, and as there are boundedly many profiles, $\abs{S'}\le M(D,b)$. Gluing it to the unchanged right blocks gives
$L'$. Its block form has determinant $\pm1$ on the identity columns with an inverse of odd denominators, so it reduces to
a basis of $\bin{L'}$. The statements about $\bar S$, about the order of the cut $(S',\bar S)$ and about
$\sect{\bin{L'}}{S'}$ and
$\proj{\bin{L'}}{S'}$ follow from the block form. The determinant profiles give $\mur(L')=\mur(L)$. If $V'$ is optimal for
$V$, its left tuple belongs to the common profile, so some left comparison block for $L'$ has the same tuple. Gluing
it to the right blocks of $V'$ gives a space of $\mur=1$ (same determinant profile), hence a regular reduction, with the
same cost by \eqref{eq:cliques:cost}. So $\sdreg(\bin{L'})\le\sdreg(V)$, and the argument is symmetric.
\end{proof}

\subsection{Spanning cliques}\label{app:cliques:spanning}

\begin{proof}[Proof of \cref{thm:cliques:spanning}]
Identify sets with their indicator vectors. For $C\subseteq E$, if $\proj VC$ is not regular then
$\layers(\sect V{E\setminus C})\le\layers(V)-1$, because $C$ can be put in front of any ordered partition of
$E\setminus C$ as a first, nonregular layer. Write $K(Y)$ for the clique edges on $Y\subseteq\Theta$. Contracting the
edges of a connected graph on $Y$ merges $Y$ into one vertex whose coordinate is the sum over $Y$. The other columns
stay even and the rest of the clique stays a spanning clique.

\emph{Fano test.} A column with even support $Y$, $\abs Y\ge4$, together with $K(Y)$, has a nonregular restriction. Contracting a perfect matching of all but four vertices of $Y$ leaves the column equal to one on those four, and with
the six remaining edges it represents $F_7$, which is not regular \cite[Theorem~10.1.2]{Oxley}.

We prove the first assertion by induction on $k$. Only the set $F$ of columns $e$ with $\abs{S_e}\ge4$ needs
attention, since $u_e=0$ works for the others. If $F=\emptyset$, take $\mathcal Y=0$; by the Fano test this is the
case when $k=0$. Otherwise $k\ge1$; fix $e^*\in F$ and put $S^*=S_{e^*}$.

\emph{The case $k=1$.} For $a,b\in F$, the restriction to $K(S_a)\cup\{a\}$ is nonregular, so contracting it
leaves a regular space. The contraction merges $S_a$ into one vertex, and if $\abs{S_b\setminus S_a}\ge3$ then $b$
acquires an even support of size at least four, contradicting the Fano test. By symmetry $\abs{S_a\oplus S_b}\le4$.
The sets $T_e=S_e\oplus S^*$ thus have sizes $0,2,4$ and pairwise distances at most four. If one of them is a four-set
$Y$, put $\mathcal Y=\langle S^*\rangle+\ev(Y)$. Any other four-set $T_e$ meets $Y$ in at least two points, and
removing a pair $P\subseteq T_e\cap Y$ gives $S_e=(S^*\oplus P)\oplus(T_e\setminus P)$. Otherwise
$\mathcal Y=\langle S^*\rangle$ works. In both cases $\dim\mathcal Y\le6$.

\emph{The case $k\ge2$: outside $S^*$.} Each contraction below removes a nonregular restriction, so
the induction hypothesis applies to it with $k-1$. Contracting $K(S^*)\cup\{e^*\}$ merges $S^*$ to one vertex and
leaves the coordinates outside $S^*$ unchanged. The induction hypothesis gives $\mathcal Y_0$ of dimension at most
$f(k-1)$ with $S_e\setminus S^*=u^0_e\oplus p^0_e$, $u^0_e\in\mathcal Y_0$, $\abs{p^0_e}\le2$. If $\abs{S^*}\le503$, then
$\mathcal Y=\mathcal Y_0+\F_2^{S^*}$ works, adding one vertex of $S^*$ to $p^0_e$ when it is a singleton.

\emph{Matching contractions.} Otherwise write $S^*=A_0\sqcup M$ with $\abs{A_0}=4$ and $\abs M=m=2n\ge500$. For a
perfect matching $\mathcal M$ of $M$ and $X\subseteq M$ let $\partial_{\mathcal M}X$ be the set of pairs of $\mathcal M$ meeting $X$ exactly once. We
claim that there are perfect matchings $\mathcal M_1,\dots,\mathcal M_{36}$ of $M$ such that
\begin{equation}\label{eq:cliques:expand}
  5\le\abs X\le m-5\quad\Longrightarrow\quad\sum_{j=1}^{36}\abs{\partial_{\mathcal M_j}X}\ge168.
\end{equation}
Identify $M$ with two copies (left and right) of $\Z/n\Z$, and let $\mathcal M_j$ match right $y$ to left $y+j-1$. Write
$I$ and $J$ for the left and right parts of $X$, $x=\abs I$, and $c_y=\abs{I\cap\set{y,\dots,y+35}}$ (indices
modulo $n$). The pairs at right $y$ contribute $c_y$ if $y\notin J$ and $36-c_y$ if $y\in J$, so the sum in
\eqref{eq:cliques:expand} is $\sum_{y\notin J}c_y+\sum_{y\in J}(36-c_y)$. Consecutive values $c_y,c_{y+1}$ differ by at
most one. If some $c_y=18$, then $c_{y+t}$ and $36-c_{y+t}$ are both at least $18-\abs t$, and the $35$ positions
$y+t$, $\abs t\le17$, are distinct because $n\ge250$; they contribute at least $\sum_{t=-17}^{17}(18-\abs t)=324$.
Otherwise all $c_y$ lie on one side of $18$. Replacing $X$ by $M\setminus X$ keeps the sum and the size condition and
replaces $c_y$ by $36-c_y$, so we may assume $c_y<18$ for all $y$. Since every left vertex lies in $36$ windows,
$\sum_yc_y=36x$ and the sum equals
\[
  36x+\sum_{y\in J}(36-2c_y).
\]
For $x\ge5$ this is at least $180$. For $x\le4$ we have $c_y\le x$ and $\abs J\ge5-x$, so it is at least
$36x+(36-2x)(5-x)=180-2x(5-x)\ge168$. This proves \eqref{eq:cliques:expand}.

For each $j$ the restriction to $\mathcal M_j\cup K(A_0)\cup\set{e^*}$ is nonregular: contract the pairs of $\mathcal M_j$ and apply
the Fano test to $A_0$. Contracting this restriction merges each pair of $\mathcal M_j$ into one vertex and $A_0$ into one vertex. The
coordinate of a merged pair is the parity of its two vertices. So the induction hypothesis gives spaces $\mathcal Y_j$
of dimension at most $f(k-1)$ with
\[
  \partial_{\mathcal M_j}(S_e\cap M)=u^j_e\oplus p^j_e,\qquad u^j_e\in\mathcal Y_j,\quad\abs{p^j_e}\le2,
\]
where we view $\partial_{\mathcal M_j}$ as the linear map from $\F_2^M$ to $\F_2^{\mathcal M_j}$ recording parities of pairs.

\emph{Partition.} Fix one such decomposition for each $j$ and each column, and group the columns $e\in F$ by
$(S_e\cap A_0,u^0_e,\dots,u^{36}_e)$; there are at most $2^{4+37f(k-1)}$ groups. Within a group, $T_{ee'}=S_e\oplus S_{e'}$ avoids
$A_0$, has at most four points outside $S^*$, and has $\partial_{\mathcal M_j}(T_{ee'}\cap M)=p^j_e\oplus p^j_{e'}$ of size at most four
for each $j$, at most $144$ in total. By \eqref{eq:cliques:expand}, $\abs{T_{ee'}\cap M}\le4$ or $\abs{T_{ee'}\cap M}\ge m-4$.
Split each group according to these alternatives relative to one member. This gives at most $2^{5+37f(k-1)}$ parts.
Within a part two supports differ in at most eight points of $M$, and as $8<m-4$, in at most four. So within a part any
two supports differ in at most eight points.

\emph{Six rounds in a part.} Fix a part $\mathcal C$ and $a\in\mathcal C$. If $\abs{S_a}>33k+8$ (the \emph{large
case}), put $H_0=\emptyset$ and $S'_e=S_e\oplus S_a$; otherwise put $H_0=S_a$ and $S'_e=S_e$. Then $\abs{S'_e\setminus
H_0}\le8$ for $e\in\mathcal C$. We enlarge $H=H_0$ in rounds $\rho=8,7,\dots,3$, keeping $\abs{S'_e\setminus H}\le\rho$
at the start of round $\rho$. In round $\rho$ choose a maximal family of pairwise disjoint remainders
$B_i=S'_{e_i}\setminus H$ of size at least three. Suppose there are $k+1$ of them. Form the disjoint pieces
$Y_1=K(H\cup B_1)\cup\set{e_1}$ and $Y_i=K(B_i)\cup\set{e_i}\cup E'_i$ for $i\ge2$, where $E'_i$ joins a fixed vertex
$h\in H$ to $B_i$ (empty if $H=\emptyset$); in the large case, add $a$ to $Y_1$. In the ordered partition $Y_1,\dots,
Y_{k+1}$, followed by the rest, the $i$-th layer contracts the earlier pieces. In the large case $H_0=\emptyset$ and
$\abs{H\cup\bigcup B_i}\le k\sum_{t=\rho+1}^8t+(k+1)\rho\le k\sum_{t=3}^8t+8=33k+8<\abs{S_a}$, so some $w\in S_a$ lies outside, every $S_{e_i}$ contains $w$, and
contracting $a$ replaces each $S_{e_i}$ by $S'_{e_i}$ without touching the chosen clique edges. In every case $S'_{e_i}\subseteq H\cup B_i$. For $i=1$ the layer $Y_1$ contains $e_1$, whose support $S'_{e_1}$ is even
with at least three points, hence at least four, and the clique on $H\cup B_1$. For $i\ge2$ the earlier pieces merge
$H\cup B_1\cup\dots\cup B_{i-1}$ into one vertex (or, if $H=\emptyset$, merge each earlier $B_j$ separately). So in the
$i$-th layer the column $e_i$ has even support of size at least four on $B_i$ plus possibly the merged vertex, and the
clique on this support is present, using $E'_i$. The Fano test makes all $k+1$ layers nonregular, contradicting
$\layers(V)\le k$. So at most $k$ remainders are chosen, at most $k\rho$ points are added to $H$, and by maximality
every remainder of size at least three loses a point. After six rounds $\abs{S'_e\setminus H}\le2$ and
$\abs{H\setminus H_0}\le k(8+7+\dots+3)=33k$. The space $\mathcal Y_{\mathcal C}=\langle S_a\rangle+\F_2^H$ has
dimension at most $66k+8$, and $S'_e\setminus H$, with one point of $H$ added when it is a singleton, is the error
$p_e$. Summing over the parts gives dimension at most $(66k+8)2^{5+37f(k-1)}\le f(k)$.
\end{proof}

\subsection{Elementary vectors, traces and enclosures}\label{app:cliques:tools}

Let $T\le\F_2^C$ be a binary space. Its vectors are identified with their supports when convenient, and a nonzero
vector is \emph{elementary} if no other nonzero vector has support strictly inside its support. A
\emph{coordinate basis} is a set $J\subseteq C$ on which the projection of $T$ is bijective; its \emph{rows} are the
preimages of the unit vectors, the row of $i\in J$ having \emph{slot} $i$. The \emph{overlap graph} of a coordinate
basis joins two rows whose supports meet.

\begin{lemma}[Elementary vectors]\label{lem:cliques:words}
Let $T\le\F_2^C$ and fix a coordinate basis.
\begin{enumerate}[label=(\roman*)]
  \item The rows are elementary, and the elementary vectors span $T$.
  \item The components of the overlap graph have pairwise disjoint supports, and $T$ is the direct sum of the spans
  of their rows. Every elementary vector lies in the span of one component. The partition of $C$ into the supports of
  the components and the singletons of the unused coordinates does not depend on the coordinate basis. We call $T$
  \emph{connected} if this partition has only one part, equivalently if $T$ has no direct splitting along a
  nontrivial partition of $C$.
  \item If $r_1,\dots,r_l$ is an induced path of the overlap graph, the only nonzero vector supported in the support of
  $r_1+\dots+r_l$ is this sum. In particular the sum is elementary.
  \item If $T$ is connected and $\alpha,\alpha'$ are nonzero linear functionals on $T$, some elementary vector $w$ has
  $\alpha(w)=\alpha'(w)=1$.
  \item Every elementary vector is a row of some coordinate basis.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) A nonzero vector supported in the support of the row with slot $i$ vanishes on all other slots, so it is that row. If $w$
is a vector and $z$ an elementary vector with support inside that of $w$, then $w+z$ has smaller support. Induction on
the support size shows that elementary vectors span. (ii) A vector is the sum of the rows at its slots. Its restriction
to the support of one component is the sum of that component's rows in it, which gives the direct sum. An
elementary vector with nonzero parts in two components would contain a smaller nonzero vector. Two coordinates lie in the same
part if and only if they are joined by a chain of elementary vectors meeting consecutively, which does not mention the
basis. (iii) A vector $w$ supported there vanishes on the slots of rows off the path, so $w=\sum_ic_ir_i$. A coordinate
in $r_i\cap r_{i+1}$ lies in no other path row, because nonconsecutive rows are disjoint; it is therefore outside the
support of the sum, so $c_i+c_{i+1}=0$. Hence all $c_i$ are equal. (iv) Take a shortest path in the overlap graph from
the rows with $\alpha=1$ to the rows with $\alpha'=1$; both sets are nonempty because the rows span. Only its first row
has $\alpha=1$ and only its last row has $\alpha'=1$. So the sum, elementary by (iii), has both values one. (v) For an
elementary vector $w$, the vectors supported in its support are $0$ and $w$, so the projection of $T$ to
$C\setminus\supp w$ has kernel $\langle w\rangle$. Choose $J'\subseteq C\setminus\supp w$ such that the projection of $T$ to
$\F_2^{J'}$ is surjective with kernel $\langle w\rangle$, and add one coordinate of $\supp w$; the row of the added slot
is $w$.
\end{proof}

For columns $(x_e)_{e\in X}$ and a subspace $\mathcal H$, the \emph{relations} modulo $\mathcal H$ form the space
$\set{w\in\F_2^X:\sum_ew_ex_e\in\mathcal H}$, and the \emph{trace} of a relation is its column sum. The parts of
\cref{lem:cliques:words}(ii) for this space are the \emph{components} of $X$ modulo $\mathcal H$. Since every relation
splits over components, the spans of the components modulo $\mathcal H$ are in direct sum. For a component $F$ put
$B_F=\langle F\rangle\cap\mathcal H$, the set of traces of relations supported in $F$; then $\langle
F\rangle\cap(\mathcal H+\langle X\setminus F\rangle)=B_F$, by splitting the corresponding relation.

\begin{lemma}[Exact traces]\label{lem:cliques:exact}
Let $F$ be a component of $X$ modulo $\mathcal H$ and let $\alpha,\alpha'$ be nonzero linear forms on $B_F$. Then some
$S\subseteq F$ has $\langle S\rangle\cap\mathcal H=\langle v\rangle$ with $\alpha(v)=\alpha'(v)=1$.
\end{lemma}

\begin{proof}
Apply \cref{lem:cliques:words}(iv) to the relations supported in $F$, which form a connected space, with the forms
$\alpha$ and $\alpha'$ composed with the trace. The resulting elementary relation $z$ has trace $v$ with
$\alpha(v)=\alpha'(v)=1$, and the relations supported in $S=\supp z$ are $0$ and $z$. So $\langle S\rangle\cap\mathcal
H=\langle v\rangle$.
\end{proof}

The next lemma describes the private dependencies of a star cell. Let $Y$ be a frame (\cref{sec:cliques:labelled}), possibly
with a gained presentation, and let $C$ be a connected cell whose private dependencies read the plane $\ev(T_C)$,
$\abs{T_C}=3$. A position $e$ of a two-dimensional space $\langle x,y\rangle$ of private dependencies has \emph{type}
$(x_e,y_e)\in\F_2^2$.

\begin{lemma}[Star planes]\label{lem:cliques:plane}
Every elementary private dependency $x$ of $C$ that reads a pair lies in a two-dimensional space $\langle x,y\rangle$ of private dependencies whose
three nonzero vectors are elementary, read the three pairs of $T_C$, and are the only nonzero private dependencies supported in $\supp x\cup\supp y$. All three nonzero types occur. If all positions of $\supp x\cup\supp y$ except one of each nonzero
type are contracted, the contracted columns have independent private parts. Modulo their span the three retained columns $c_{10},c_{01},c_{11}$ satisfy $c_{10}+c_{11}=\hat x$, $c_{01}+c_{11}=\hat y$ and $c_{10}+c_{01}=\hat x+\hat y$. Here $\hat w$ is the column sum of $w$ (reading plus gain).
\end{lemma}

\begin{proof}
Let $T$ be the space of private dependencies. The restriction $\pi$ of $T$ to $C\setminus\supp x$ has kernel $\langle
x\rangle$. On $\pi(T)$ the trace on $\supp x$ modulo the restriction of $x$, and the reading modulo the pair of $x$, are
well defined. Every nonzero component $K$ of $\pi(T)$ has nonzero trace: otherwise each vector of $K$ lifts to a vector
supported in $\supp K$, and $T$ would split off these lifts on a nontrivial partition of $C$. Some component has
nonzero reading modulo the pair of $x$, because $T$ reads all of $\ev(T_C)$. Applying
\cref{lem:cliques:words}(iv) in that component to a nonzero coordinate of the trace and a nonzero coordinate of the
reading gives an elementary $z\in\pi(T)$ seeing both. Let $y$ be a lift of $z$. Vectors supported in $\supp x\cup\supp
y$ project to $0$ or $z$, so they form $\langle x,y\rangle$. As the trace of $z$ is nonzero, both $y$ and $x+y$ meet
$\supp x$ and miss part of it, so none of the three supports contains another. As they are the only nonzero vectors
supported in $\supp x\cup\supp y$, all three are elementary. Their readings are three distinct pairs of $T_C$. The types $10$, $11$ and $01$ occur in $x\setminus y$,
$x\cap y$ and $y\setminus x$. A private relation among the contracted columns is a nonzero vector of $\langle x,y\rangle$
avoiding the retained positions, but every nonzero vector contains two types. Finally the column sums of $x$, $y$ and
$x+y$ reduce to the stated sums of retained columns.
\end{proof}

In particular the three retained columns are the arms of a star at a fresh cell vertex. Let $v_\tau$ be the vertex
common to the pairs read by the two vectors containing type $\tau$, and put $z=c_{10}+e_{v_{10}}$. Then each $c_\tau$
is $e_{v_\tau}+z$ plus a gain.
Retaining one position of an elementary vector $x$ and contracting the rest of its support likewise leaves one column
equal to $\hat x$, the contracted columns having independent private parts.

\emph{Separations in a clique model.} Let a graph $H$ have a clique model with $p$ branches. A separation $(I,B)$
(\cref{sec:cliques:labelled}) is an \emph{enclosure} if $I$ misses some branch. For a vertex set $S$, let $\rho(S)$ be the least order of an
enclosure with $S\subseteq I$ (infinite if there is none); $S$ is \emph{free} if $\rho(S)=\abs S$.

\begin{lemma}[Enclosures]\label{lem:cliques:enclosure}
\begin{enumerate}[label=(\roman*)]
  \item An enclosure of order $j$ meets at most $j$ branches with its first side.
  \item For enclosures $(I_1,B_1)$, $(I_2,B_2)$ of orders $j_1,j_2$ with $j_1+j_2<p$, the \emph{join} $(I_1\cup
  I_2,B_1\cap B_2)$ and the \emph{meet} $(I_1\cap I_2,B_1\cup B_2)$ are enclosures whose orders add up to $j_1+j_2$.
  Hence $\rho(S_1\cup S_2)\le\rho(S_1)+\rho(S_2)$ when the right side is below $p$.
  \item If $\rho(S)<p/2$, the minimum enclosures of $S$ have a \emph{greatest} one, whose first side contains the first
  sides of all others. If $S$ is free, $\abs S+1<p$, and $v$ lies outside the first side of the greatest minimum
  enclosure of $S$, then $S\cup\set v$ is free.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) A branch meeting $I$ is connected and adjacent to a branch inside $B\setminus I$, so it meets $I\cap B$. Branches are
disjoint. (ii) Both are separations, since each edge lies within a side of each given separation. Checking the nine
possible positions of a vertex shows that the orders add up. By (i) the first side of the join meets at most
$j_1+j_2<p$ branches. So both are enclosures. (iii) For two minimum enclosures of $S$ the meet encloses $S$, so its
order is at least $\rho(S)$ and the join has order at most $\rho(S)$; repeated joins give the greatest one. If
$\rho(S\cup\set v)\le\abs S$, a minimum enclosure of $S\cup\set v$ is a minimum enclosure of $S$ containing $v$, and its
join with the greatest one contradicts maximality. Conversely $(S\cup\set v,V(H))$ is an enclosure of order $\abs S+1$,
since its first side meets at most $\abs S+1<p$ branches.
\end{proof}

A free set $S$ satisfies the hypothesis of \cref{lem:cliques:rooted}. Indeed, a separation of order less than $\abs S$
with $S$ on its first side and missing a branch there would be an enclosure of order less than $\rho(S)$.

\subsection{Modular cliques}\label{app:cliques:modular}

Call the hypothesis of \cref{lem:cliques:modular} on cuts \emph{(V)}, and the hypothesis that $\langle
S\rangle\cap\mathcal Q$ is spanned by pairs for all $S$ \emph{modularity}. The order of a cut equals the dimension of
the intersection of the spans of its sides. Regard pairs as edges: the span of the edges of a graph is the set of
even sets on each of its components. In a representing graph we may therefore delete unused vertices and identify
one vertex of each component other than the terminal one with a terminal. Parity on each component recovers the
identified coordinate, so injectivity is kept. Under (V), with all pairs of $\mathcal Q$ adjoined, every nonempty set
$\Sigma$ of nonterminals has at least four neighbors outside $\Sigma$. Otherwise the edges at $\Sigma$ and the other
edges form a cut whose sides meet in even sets on at most three vertices, hence of order at most two. Neither side spans (one misses a terminal, the other misses $\Sigma$). We call this the \emph{four-neighbor bound}. By Menger's
theorem \cite[Theorem~3.3.1]{Diestel}, for a four-set $Y$ of vertices either there are four disjoint paths from
$Y$ to $T$, or at most three vertices separate $Y$ from $T$.

\begin{lemma}[Parity cells]\label{lem:cliques:parity}
Let $H$ be a connected graph with terminal set $T$, $\abs T\ge4$, in which every nonempty set of nonterminals has at
least four neighbors outside it. For every even vertex set $Y$ with $\abs Y\ge4$ there is a partition of
$V(H)$ into connected cells, each containing exactly one terminal, such that at least four cells meet $Y$ in an
odd number of vertices. Consequently, if the edges of $H$ and a vector reading $Y$ are columns of a list that is
modular at $\ev(T)$, then $\abs Y\le2$.
\end{lemma}

\begin{proof}
Fix a set $J\subseteq Y$ of three vertices. For a nonempty set $S$ of nonterminals let $N[S]$ be its closed neighborhood
and $h(S)=\abs{N[S]\setminus J}-\abs S$; initially
$h(S)\ge\abs{N[S]\setminus S}-\abs{J\cap N[S]}\ge4-3=1$. The function $h$
satisfies $h(S\cup S')+h(S\cap S')\le h(S)+h(S')$ when $S\cap S'\ne\emptyset$, since $N[S\cup S']=N[S]\cup N[S']$ and
$N[S\cap S']\subseteq N[S]\cap N[S']$.

While some edge $uv$ avoids $J$ and does not join two terminals, delete or contract it so that $h\ge1$ persists. On
contraction the new vertex is a terminal if an end was, and its membership in $Y$ is the sum of those of $u$ and
$v$ (loops are discarded). One of the two operations works. If contraction fails, some \emph{tight} set $S$
($h(S)=1$) avoids $u,v$ and is adjacent to both. If deletion fails, some tight $S'$ contains $u$, say, misses $v$, and
$v$ has no neighbor in $S'$ other than $u$. If $S\cap S'=\emptyset$, then $N[S\cup S']\setminus J$ counts $u$ and $v$
twice in $h(S)+h(S')$, so $h(S\cup S')\le0$. Otherwise $h(S\cup S')+h(S\cap S')\le2$ forces equality, and then
$N[S\cap S']$ and $N[S]\cap N[S']$ agree outside $J$; but $v$ lies in the latter and not in the former, as its only
neighbor in $S'$ is $u\notin S$.

When this stops, every nonterminal lies in $J$, since a nonterminal $w\notin J$ would have all neighbors in $J$ and
$h(\set w)\le0$. So the remaining nonterminals are among the three vertices of $J$, which are still odd, and for every set $S$ of
nonterminals $N[S]\setminus J$ is the set of neighbors of $S$ in $T\setminus J$. Discard all edges other than
those between nonterminals and $T\setminus J$, which does not change $h$, and then delete such edges as long as
$h\ge1$ persists. Each remaining nonterminal $w$ then has exactly two neighbors. The tight sets that block the deletion of its edges have a tight intersection
containing $w$, and removing $w$ from this intersection loses at least two neighbors. So the intersection is $\set w$ and $h(\set w)=1$. Regard each nonterminal as an edge between its two neighbors. This is a forest on
$T\setminus J$, because a cycle would have as many nonterminals as neighbors. Root each tree and process the non-root vertices from the leaves upwards. Give the nonterminal on the edge to the parent to the child if the
child's current parity is even and to the parent otherwise. Every non-root cell then becomes odd. There is one non-root vertex for each nonterminal, and each terminal in $J$
is an odd singleton cell, so there are at least $\abs J=3$ odd cells, hence at least four because
$\abs Y$ is even.
The cells lift through the deletions and contractions to connected cells of $H$ with the same parities.

For the consequence, the edges inside the cells span the even sets on each cell, which meet $\ev(T)$ only in zero
because each cell has one terminal. Together with the vector reading $Y$ they trace on $\ev(T)$ exactly the line
spanned by the set of terminals of the odd cells, which has at least four elements, contrary to modularity.

The same contradiction arises if $\abs Y=4$ and four disjoint paths join $Y$ to $T$ inside the graph, each
truncated at its first terminal. Indeed, the edges of each path span the even sets on its vertices, which meet
$\ev(T)$ only in zero, since each path has one terminal. Adding the vector reading $Y$ gives the line spanned by the
four end terminals. We refer to this as the \emph{path version} of the lemma.
\end{proof}

\emph{Reductions.} Adjoining pairs of $\mathcal Q$ keeps modularity, because $(\mathcal S+P)\cap\mathcal Q=(\mathcal
S\cap\mathcal Q)+P$ for subspaces $P\le\mathcal Q$. In any cut, the pairs of $\mathcal Q$ on one side connect $T$,
since otherwise all pairs between two parts of $T$ lie on the other side. Moving all pairs to that side keeps its span
and does not increase the order. So we test (V) on cuts with all pairs of $\mathcal Q$ on one side, the \emph{clique
side}. Deleting zero columns and parallel copies, while keeping the pairs of $\mathcal Q$, preserves modularity and
(V), and a representation of the reduced list extends to the original one. We call such a list \emph{simple}.

\begin{lemma}[Triple reduction]\label{lem:cliques:triple}
Assume \cref{lem:cliques:modular} for spans of dimension less than $r$. Let a modular list of rank $r$ violate (V),
and suppose that every violating cut $(A,A')$ with clique side $A'$ has order two, $\dim\langle A\rangle=3$, and exactly
three distinct columns outside $\langle A'\rangle$. Then the conclusion of \cref{lem:cliques:modular} holds for the
list.
\end{lemma}

\begin{proof}
Make the list simple. In a violating cut $(A,A')$ as stated, $\langle A'\rangle$ is a hyperplane, and the three distinct
columns $a,b,c$ outside it are independent, since their sum is also outside it. Replace them by $a+b$, $b+c$, $c+a$,
which lie in $\langle A'\rangle$. For every subset of the three sums, its span is the intersection with $\langle
A'\rangle$ of the span of $0$, $2$ or $3$ of $a,b,c$. So modularity is kept, and the rank drops by one.

Let $(A_1,A_1')$ be a later violation, with clique side $A_1'$, and track it back through the replacements. Restore each
replaced triple to the side that contains at least two of its sums. This raises the rank of that side by one, lowers
the rank of the other side by at most one, and raises the total rank by one. So both sides stay nonspanning, the order
stays at most two, and $\dim\langle A_1\rangle$ minus the order strictly increases if a triple goes to $A_1$. In the
original list every violation has this difference positive, and for the given violations it equals one. Hence every
triple goes to $A_1'$, the order stays two and $\dim\langle A_1\rangle=3$. The three columns outside $\langle A_1'\rangle$
are untouched original columns. Indeed, in a backward step into $A_1'$ the restored span meets the smaller ambient
space exactly in the previous $\langle A_1'\rangle$, and the third sum lies there too.

So every later violation has the stated form, and iterating reaches a list satisfying (V) of smaller rank. By
hypothesis it has a representation extending $\mathcal Q$. Undo each replacement by replacing the triangle on
$a+b$, $b+c$, $c+a$ with three spokes $a,b,c$ to a new vertex, and restore zero columns and copies.
\end{proof}

\begin{proof}[Proof of \cref{lem:cliques:modular}]
We use induction on $\dim\mathcal W$ and, for equal dimension, on the number of columns. Assume the list is simple.
Modularity on singletons makes every column in $\mathcal Q$ a pair, which settles the case $\mathcal W=\mathcal Q$, in
particular rank three.

\emph{Rank four.} If $\dim\mathcal W=4$ and $\mathcal W\ne\mathcal Q$, the columns outside $\mathcal Q$ lie in one
coset of $\mathcal Q$. Each difference of two of them traces a line on $\mathcal Q$, so it is a pair. By (V) applied to
the cut between these columns and the clique, the columns outside $\mathcal Q$ have rank four. Fix one of them. Its
differences to the others have rank three and are pairwise intersecting pairs. They form a star of three edges,
since a pairwise intersecting family of pairs without a common vertex lies in a triangle, of rank two. Mapping the fixed
column to an edge from a new vertex to the center of the star represents the columns outside $\mathcal Q$ as four
independent spokes from the new vertex to $T$.

Now let $\dim\mathcal W\ge5$. We first analyze a nonspanning cut $(X,Y)$ of order three with clique side $Y$, and put
$B=\langle X\rangle\cap\langle Y\rangle$, so $\dim B=3$.

\emph{Quotient onto $\mathcal Q$.} Let $I_0\subseteq Y$ be a largest set of columns that is independent both modulo $B$
and modulo $\mathcal Q$. Matroid intersection \cite[Theorem~13.31]{KorteVygen}, for the two lists of columns of $Y$
modulo $B$ and modulo $\mathcal Q$, gives
\[
  \abs{I_0}=\min_{Y=S\sqcup S'}\bigl(\dim(\langle S\rangle+B)+\dim(\langle S'\rangle+\mathcal Q)-3-\dim\mathcal Q\bigr).
\]
Moving the pairs of $\mathcal Q$ into $S'$ does not increase the sum. Then $(\langle S\rangle+B)\cap\langle
S'\rangle=\langle X\cup S\rangle\cap\langle S'\rangle$, because $\langle S\rangle$ and $\langle S'\rangle$ lie in
$\langle Y\rangle$. This intersection has dimension at least three: by (V) if $X\cup S$ does not span, since $S'\subseteq Y$
does not span either; and if $X\cup S$ spans, the intersection is $\langle S'\rangle$, which contains $\mathcal Q$. Hence
the minimum is at least $\dim\langle Y\rangle-\dim\mathcal Q$, which is attained at
$S=\emptyset$. Let $\pi$ be the quotient by $\langle I_0\rangle$. It maps $\langle Y\rangle$ onto $\pi(\mathcal Q)$, which we
identify with $\mathcal Q$. Independence modulo $B$ gives $\langle I_0\rangle\cap\langle X\rangle=0$, so $\pi$ is
injective on $\langle X\rangle$. For every $S\subseteq X$,
\begin{equation}\label{eq:cliques:quot}
  \pi(\langle S\rangle\cap\langle Y\rangle)=\pi(\langle S\rangle)\cap\mathcal Q=\langle S\cup I_0\rangle\cap\mathcal Q,
\end{equation}
which is spanned by pairs. Moreover $\pi$ maps every nonzero column $x_f$, $f\in Y$, lying in $B$ to a pair: as
$\langle I_0\rangle\cap B=0$, the space $\langle\set{x_f}\cup I_0\rangle\cap\mathcal Q$ is the line spanned by the
element of $\mathcal Q$ identified with $\pi(x_f)$, and it is spanned by pairs by modularity.

\emph{Boundary pairs.} Take a component $F$ of $X$ modulo $\langle Y\rangle$ of positive rank modulo $\langle Y\rangle$,
which exists since $\dim\langle X\rangle>3$. The cut $(F,I\setminus F)$ has order $\dim B_F$, its second side misses the
rank of $F$ modulo $\langle Y\rangle$, and $F\subseteq X$ does not span. So (V) forces $B_F=B$. Let $T_B$ be the set of
coordinates of $\ev(T)$ that are nonzero somewhere on $\pi(B)$. For two distinct coordinates in $T_B$, pulled back to
forms on $B$, \cref{lem:cliques:exact} gives $S\subseteq F$ with $\langle S\rangle\cap\langle Y\rangle$ a line on which both
are one. By \eqref{eq:cliques:quot} its image is a pair, necessarily these two coordinates. Hence $\pi(B)=\ev(T_B)$,
$\abs{T_B}=4$, and all six pairs of $\pi(B)$ are images of exact traces $\langle S\rangle\cap\langle Y\rangle$ with
$S\subseteq X$.

\emph{The side $X$ is graphic.} By \eqref{eq:cliques:quot} the columns of $X$ form a modular list at $B=\ev(T_B)$, and
this persists when the six pairs are adjoined. Take a violation of (V) for this list, with the six pairs on one side.
Replacing them by $Y$ raises the rank of that side and the total rank by $\dim\langle Y\rangle-3$, since $\langle
Y\rangle\cap\langle X\rangle=B$. This gives a violation for the original list, which is impossible. So induction gives a
representation of $X$ extending $B=\ev(T_B)$.

\emph{Case 1: some such cut has $\dim\langle X\rangle\ge5$.} Choose $X$ inclusion-maximal among these cuts. In the
graph representing $X$ there are at least two nonterminals, and by the four-neighbor bound every component of
nonterminals is adjacent to all four vertices of $T_B$. Take a split of $T_B$ into two pairs and delete one vertex. If
it is a terminal, a component of nonterminals joins the two parts of the split. If it is a nonterminal, some
nonterminals remain, and each remaining component of nonterminals is still adjacent to at least three terminals, so
it joins the two parts. By Menger's theorem there are two disjoint paths in $X$ linking the two parts. They end in all
four terminals, so their edges trace on $B$ exactly the plane spanned by their matching, which differs from the split.
Hence at least two of the three perfect matchings of $T_B$ are exact traces from $X$.

Adjoin to $Y$ five of the six pairs of $B$. Omit an edge of the matching that may not be realized (of any matching if
all are). If $B\not\subseteq\mathcal Q$, at most one triangle of $B$ lies in $\mathcal Q$, as two would span $B$; if
there is one, omit its edge in the chosen matching. By the component description, every subset of the five added
pairs spans zero, a line, a triangle plane, a matching plane, or $B$. All of these are exact traces on $\langle
Y\rangle$ from subsets of $X$. Zero comes from the empty set, $B$ from $X$, the lines from the boundary pairs, the matchings by the omission rule. A triangle plane comes from paths joining its three vertices through one component of
nonterminals avoiding the fourth vertex. Adding columns of $Y$ to a subset adds the same span on both sides, so the
augmented $Y$ is modular at $\mathcal Q$.

Suppose the augmented $Y$ has a violation $(A,A')$ with clique side $A'$. If one side spans $B$, move the added pairs
there and replace them by $X$; that side and the total rank gain $\dim\langle X\rangle-3$, so this is a violation for
the original list. Otherwise $B\not\subseteq\mathcal Q$ and the added pairs split as three and two. The three form a
triangle, and the two remaining edges meet at the fourth vertex, so they span the other triangle. Hence
$\dim(\langle A\rangle+B)=\dim\langle A\rangle+1$. This is less than $\dim\langle Y\rangle$: otherwise, with order at
most two, $\dim\langle A'\rangle\le3$, so the triangle plane spanned by the added pairs on the side $A'$ lies in
$\langle A'\rangle=\mathcal Q$. But both triangle planes met here have all three edges among the added pairs, the first
by definition and the second because its third edge lies in the first; by the omission rule neither lies in
$\mathcal Q$. Now $X'=X\cup(A\cap Y)$ strictly contains $X$, since $A'$ cannot contain all of $Y$. Since $\langle
A\rangle+B\subseteq\langle Y\rangle$, its rank is $\dim\langle X\rangle+\dim\langle A\rangle+1-3$, which is less than
$\dim\mathcal W$. Its complement $A'\cap Y$ does not span and contains the clique. The order of $(X',A'\cap Y)$ is at most
$\dim\langle A\rangle+\dim\langle A'\rangle-\dim\langle Y\rangle+1\le3$. This contradicts (V) or the maximality of $X$.

By induction the augmented $Y$ has a representation extending $\mathcal Q$. Its two triangles share an edge, so they
lie on four vertices. The sixth boundary vector is the remaining pair or the four-set on these vertices. In the second
case four disjoint paths join the four vertices to $T$: otherwise at most three vertices separate them, and a component
of nonterminals cut off would have at most three outside neighbors. These paths use no added pair, since each added
pair joins two of the four start vertices. The sixth boundary vector is the trace of a subset of $X$, so this
contradicts the path version of \cref{lem:cliques:parity}. Thus the six boundary vectors are pairs on both sides. Three
independent pairs through one vertex have pairwise sums that are pairs, so their images pairwise intersect and form a
star; this determines a bijection between the four boundary vertices of the two representations. Glue the two
representations along these four vertices only, keeping the names of the vertices from $Y$. They agree on $B$ and their
images meet exactly in the even sets on the four vertices, so the combined map $\psi$ is well defined and injective.

\emph{Case 2: every such cut has $\dim\langle X\rangle=4$.} For such a cut $\langle Y\rangle$ is a hyperplane. The rank-four case, applied to $X$ with the six boundary pairs adjoined, shows that the columns outside $\langle Y\rangle$
are four independent spokes whose six pairwise sums are the pairs of $B$. If all columns lie in $\mathcal Q$ we are
done. If deleting some column outside $\mathcal Q$ keeps the rank and (V), induction on the number of columns gives a
representation, and \cref{lem:cliques:parity} shows that the deleted column is a pair or zero in it. Otherwise take a
column outside $\mathcal Q$. Its deletion keeps the rank by (V), so the deletion has a violation, with clique side
together. Both sides cannot have rank $\dim\mathcal W-1$, since then the order would be $\dim\mathcal W-2>2$. Restoring the
column to the side of smaller rank keeps both sides nonspanning, so (V) forces order three. This gives a cut as in Case 2,
hence four spokes.

Choose one of the four spokes, $e$, such that if some two spokes sum to a column, two of the other three spokes
$a,b,c$ still do. Put $\mathcal H=\langle Y\rangle$. Contract $e$ and identify the quotient with $\mathcal H$ by the projection along $e$.
Modularity persists, since intersecting a projected span with $\mathcal Q$ amounts to adjoining $e$ before intersecting.
The projections of $a,b,c$ stay independent. A violation after the contraction, with clique side together, lifts with
$e$ placed on the clique side. Neither side spans, since their projections do not. The total rank and the rank of the
clique side each gain one, so by (V) the other side gains one too, and the order rises from two to three. So $e$ lies in
the new boundary, and the other side has rank four. As a column of the clique side lying in the boundary, $e$ is mapped
to a pair by the quotient step for this cut, so it is a boundary pair, hence the sum of two of the four new spokes.
Among the four new spokes only these two merge under the projection, which leaves three distinct
columns outside the projected span of the clique side, and the other side has rank three. Moreover, exactly one of the
two summands lies outside $\mathcal H$, so it is an old spoke other than $e$, and two old spokes sum to a column. Hence the
contraction satisfies (V) unless two old spokes sum to a column, and in that case its violations are as in
\cref{lem:cliques:triple}. In both cases induction or \cref{lem:cliques:triple} gives a representation $\psi_0$ of the
contraction extending $\mathcal Q$.

If the images of $a,b,c$ form a star, split its center. Send $e$ to an edge from the center to a new vertex, keep $\psi_0$
on $\mathcal H$, and move the ends of the three spokes to the new vertex. This is injective. Otherwise two of them, say $a$ and
$b$, have four distinct ends $P$, since independence excludes a triangle. In the graph of $\psi_0$ minus $c$ there are
no four disjoint paths from $P$ to $T$. Such paths could not use $a$ or $b$, as each joins two start vertices, so they
would use columns of $\mathcal H$ only, while the original spokes $a$ and $b$ trace exactly $\langle\psi_0(a)+\psi_0(b)\rangle$ on $\mathcal H$. This contradicts the path version of \cref{lem:cliques:parity}. By Menger's theorem a set $J$ of at most three
vertices separates $P$ from $T$ in the graph minus $c$. Let $S$ be the set of vertices of the components of the graph
minus $c$ and $J$ that miss $T$. Then $S\ne\emptyset$, $P\subseteq S\cup J$ and $S\cap T=\emptyset$.

At least one end of $c$ lies in $S\cup J$. Indeed, if two original spokes sum to a column, then by the choice of $e$ two
of $a,b,c$ sum to a column in $\mathcal H$, so their edges meet. As $a$ and $b$ are disjoint, $c$ meets $P$. Otherwise the
contraction satisfies (V), and only $c$ can give $S$ a fourth outside neighbor beyond $J$. Let $A$ consist of the four
original spokes and the columns of $\mathcal H$ whose edges meet $S$, and let $A'$ consist of the other columns, which include
the clique. In the graph of $\psi_0$ let $\Theta_A$ and $\Theta_{A'}$ be the vertex sets met by the edges of $A$ and of
$A'$ (ignoring $e$), and $k_A$, $k_{A'}$ the numbers of components they form. All of $S$ lies in
$\Theta_A\setminus\Theta_{A'}$, and every edge of $A$ other than $c$ lies within $S\cup J$, since edges from $S$ in the
graph minus $c$ stay in $S\cup J$. So $p=\abs{\Theta_A\cap\Theta_{A'}}\le4$, counting $J$ and at most one end of $c$. By the
component description of edge spans and the connectedness of the graph, the order of $(A,A')$ after the contraction is
\[
  (\abs{\Theta_A}-k_A)+(\abs{\Theta_{A'}}-k_{A'})-(\abs{\Theta_A\cup\Theta_{A'}}-1)=p+1-k_A-k_{A'}\le3 .
\]
Before the contraction it is the same, since $A$ and the total each gain one in rank and $\langle A'\rangle\subseteq \mathcal H$.
The side $A'$ does not span and has rank at least $\dim\mathcal Q\ge3$. So by (V) the order is at least three if $A$ does
not span, and it equals $\dim\langle A'\rangle\ge3$ otherwise. Hence $p=4$ and $k_A=k_{A'}=1$, and
$\dim\langle A\rangle=\abs{\Theta_A}-1+1\ge4+\abs S\ge5$. By the hypothesis of Case 2, $A$ spans. Thus
$\dim\langle A'\rangle=3$, so $\langle A'\rangle=\mathcal Q$ and $\abs T=4$, and by simplicity and modularity $A'$ is
exactly the clique. All four terminals are shared,
so $J$ consists of three terminals, and the fourth terminal $t^*$ is an end of $c$ outside $S\cup J$. Only $c$ and the
clique edges at $t^*$ meet $t^*$.

Pull the $t^*$-coordinate back, through the contraction of $e$ and $\psi_0$, to a linear form $\alpha$ on $\mathcal W$. On
the columns it is one exactly at $c$ and at the clique edges at $t^*$. Contract $c$ instead of $e$. The clique still
embeds and modularity persists, as $c\notin\mathcal Q$. A violation after this contraction, with clique side together,
would lift with $c$ on the clique side without raising the order. Indeed, $\alpha$ vanishes on the other side and $\alpha(c)=1$, so
the other side gains no rank. This contradicts (V). By induction let $\psi_0$ now represent the contraction of $c$
extending $\mathcal Q$, write $\bar x$ for $x$ modulo $c$, and let $\xi(x)$ be the $t^*$-coordinate of $\psi_0(\bar x)$. For a
new vertex $t'$ put
\[
  \psi(x)=\psi_0(\bar x)+(\alpha(x)+\xi(x))\set{t^*,t'}.
\]
It sends $c$ to the new edge. It is injective, since the new coordinate of a vector in its kernel forces
$\psi_0(\bar x)=0$, which leaves only multiples of $c$. On $\mathcal Q$ the correction vanishes. Every other column
outside $\mathcal Q$ has $\alpha=0$, so its image is unchanged or has its end $t^*$ replaced by $t'$.
\end{proof}

\subsection{Triangle cells}\label{app:cliques:cells}

\begin{proof}[Proof of \cref{lem:app:cells}]
Write $\mathcal P$ for the public subspace, identified with $\ev(T)$. First work in one parent $A$, with a copy of
every pair of $\mathcal P$ adjoined; this keeps modularity at $\mathcal P$ and gives a list spanning
$\mathcal W_A=\mathcal P+\langle A\rangle$. We maintain a current list with span $\mathcal H$ and disjoint \emph{aggregates} $C$ of original elements of $A$, with
private spaces $\Pi_C$. Every original element is current or in exactly one aggregate, and
\[
  \mathcal W_A=\mathcal H\oplus\bigoplus_C\Pi_C .
\]
Each aggregate has an \emph{attachment} $B_C\le\mathcal H$ of dimension at most two, and all original columns of $C$ lie
in $B_C\oplus \Pi_C$. The attachment is represented in the current list by one \emph{marker} column for each nonzero
vector of $B_C$.
The current list stays modular at $\mathcal P$. Initially $\mathcal H=\mathcal W_A$ and there are no aggregates.

While the current list has a nonspanning cut $(X,Y)$ of order at most two, move all copies of pairs to a side spanning $\mathcal P$, say $Y$. This is possible because the pairs on one side
connect $T$, and moving the others there keeps its span and does not increase the order. Likewise move the markers
of each aggregate to a side spanning its attachment. Take a component $F$ of
$X$ modulo $\langle Y\rangle$ with positive rank modulo $\langle Y\rangle$; it exists because $Y$ is nonspanning. Move
$X\setminus F$ to $Y$, obtaining $Y'$. Since the components are in direct sum modulo $\langle Y\rangle$,
$B=\langle F\rangle\cap\langle Y'\rangle=\langle F\rangle\cap\langle Y\rangle$, which has dimension at most two, and
$\langle Y'\rangle$ is still a proper subspace.

For each nonzero $v\in B$ choose two forms on $B$ whose common value one singles out $v$. \Cref{lem:cliques:exact} gives
$S\subseteq F$ with $\langle S\rangle\cap\langle Y'\rangle=\langle v\rangle$. Replace $F$ by one marker for each
nonzero vector of $B$. Every set of these markers spans $0$, a line of $B$ or $B$, and each of these is $\langle
S\rangle\cap\langle Y'\rangle$ for some $S\subseteq F$ ($\emptyset$, one of the sets above, or $F$). Adding columns of
$Y'$ adds the same span to both, so every sublist of the new list meets $\mathcal P$ as some sublist of the old list
does, and modularity is kept. The markers lie in $B\subseteq\langle Y'\rangle$, so the span
$\mathcal H$ drops to $\langle Y'\rangle$, strictly smaller.

Every aggregate with a marker in $F$ is absorbed. A marker in $F$ is nonzero modulo $\langle Y\rangle$, because
columns that vanish modulo $\langle Y\rangle$ form singleton components. For a plane attachment the three markers lie
in $X$ and sum to zero. So their part in $F$ sums to zero modulo $\langle Y\rangle$ and $F$ contains at least two of
them and spans the attachment. A third marker left in $Y'$ is kept as an auxiliary element. The new aggregate consists of
the original elements in $F$ and those of the absorbed aggregates, with attachment $B$ and private space $\Pi_F\oplus
\bigoplus \Pi_C$ over the absorbed $C$. Here $\Pi_F$ is a complement of $B$ in $\langle F\rangle$. It contains an original
element, since otherwise $\mathcal W_A$ would lie in $\langle Y'\rangle\oplus\bigoplus_C\Pi_C$, a proper subspace. The
direct-sum invariant persists.

The process stops with a modular current list that contains all pairs of $\mathcal P$ and satisfies (V). By
\cref{lem:cliques:modular} there is an injective $\psi_A:\mathcal H\to\ev(\Theta_A)$ extending $\mathcal P=\ev(T)$ with every
current column zero or a pair. The cells of $A$ are the final aggregates and the untouched original elements as
singletons (with zero private space), and $\hat\psi_A=\psi_A\oplus\bigoplus_C\Id_{\Pi_C}$. A combination of the
columns of an aggregate $C$ with zero private part lies in $B_C$. The nonzero markers of $B_C$ map to distinct pairs,
and three pairs summing to zero form a triangle, so $\psi_A(B_C)$ is supported on a set $T_C$ of at most three
vertices. Discard the auxiliary elements.

Do this for every parent, with the sets $\Theta_A\setminus T$ pairwise disjoint and all private spaces in direct sum. Write
$\mathcal W_A=\mathcal P\oplus\mathcal L_A$; by hypothesis $\mathcal P+\langle I\rangle=\mathcal P\oplus\bigoplus_A\mathcal L_A$. Put
$\Theta=T\cup\bigcup_A\Theta_A$ and $\Upsilon(u+\sum_A\ell_A)=u+\sum_A\hat\psi_A(\ell_A)$. If this is zero, disjointness forces every
$\hat\psi_A(\ell_A)$ to have zero private part and support in $T$, so $\ell_A\in\mathcal P\cap\mathcal L_A=0$ and $u=0$. Hence
$\Upsilon$ is injective, and it has all the stated properties.
\end{proof}

\subsection{Gain balancing}\label{app:cliques:balance}

\begin{proof}[Proof of \cref{prop:cliques:balance}]
Throughout we pass to subsequences freely, so that every integer parameter under consideration is bounded or tends to
infinity. A minor or quotient of both of two spaces does not increase their distance (\cref{lem:arith:basic}), and
minors do not increase $\layers$.

\emph{Presentation.} Work in the span of all frame columns $x_e$ of $Y$. Represent $V+Y$ by columns in its dual. Choose a basis of $V+Y$ that extends a basis of $Y$ by at most $t$ vectors. Then the column of $e$ is $x_e+\eta_e$ with $\eta_e$ in a space $\mathfrak G$ of dimension at most $t$, the annihilator of $Y$. The space
$V\le V+Y$ is represented by these columns modulo the annihilator $\mathfrak K=V^\circ$ of $V$, which has dimension
$\dim(V+Y)-\dim V\le t$ and meets $\mathfrak G$ only in the annihilator of $V+Y$, which is zero. This is (a) for $Y$.
Refining the cells: the private dependencies of a cell split, by \cref{lem:cliques:words}(ii), along a partition of the cell
into connected parts and singletons. The private spans of the parts are independent, because every private relation
splits, so the parts are the cells of a frame with the same columns. We fix $\mathfrak G$ along the sequence.

\emph{The clique in the frame.} The spaces $\proj{(\sect{V}{E\setminus P})}{Q}=\cut(K_n)$ and $\proj{(\sect{Y}{E\setminus P})}{Q}$
are within distance $t$. Their sum is represented by columns $(e_u+e_v,\varrho_e)$, where $uv$ is the edge of $e$ and
$\varrho_e\in\F_2^t$. Color the edges by $\varrho_e$. Choosing a vertex, keeping its largest color class of neighbors
and repeating gives, for every fixed $s$, a clique on $s$ vertices whose edges at each chosen vertex towards later ones
have one color. A second pigeonhole makes the clique monochromatic, so monochromatic cliques of diverging order
exist. Contract the three edges of a triangle on three reserved vertices of such a clique. This kills the common color
$\varrho$ and identifies the three vertices, and on the remaining vertices the sum becomes exactly a clique. The
corresponding minor of $Y$ has codimension at most $t$ in it. Fix a remaining vertex $v_0$. The edges at $v_0$ are a
basis of the clique, so in the minor of $Y$ they have rank at least their number minus $t$. Delete at most $t$ other
vertices, with their edges, so that the remaining edges at $v_0$ are independent in the minor of $Y$. On the $n'$
remaining vertices the minor of $Y$ lies in $\cut(K_{n'})$ and has dimension at least $n'-1$, so we obtain
a clique $\proj{(\sect{Y}{E\setminus P})}{Q}=\cut(K_{n'})$, $n'\to\infty$, with the three contracted elements moved from $Q$ to $P$;
the same holds for $V$. Next keep only edges in pairwise distinct cells. At most $c\binom{n'}{2}$ pairs of edges of
$K_{n'}$ share a cell, each involves at least three vertices, and a uniformly random $s$-subset of the vertices contains a
given such pair with probability at most $(s/n')^3$. So for fixed $s$ and large $n'$ some $s$-subset has none.

\emph{Pin classes.} For a retained clique element $e$, $x_e$ lies in the span of the other retained clique columns and
the columns of $P$, and all other retained clique elements lie in other cells. Comparing private parts in the cell of
$e$ shows that $e$, together with some pins of its cell, is a private dependency whose reading is the public part of $x_e$
modulo pins. Sums of columns of $P$ with zero private part split cell by cell into private dependencies of pins, each reading
$0$ or a pair. Hence the pin classes are the components of the graph on $\Theta$ whose edges are the pair readings of private dependencies of pins. Modulo the span of $P$ each retained clique element reads a pair of classes. For a vertex of
the clique, the elements of its star read pairwise intersecting pairs of classes, any two summing to a third element's
pair. Three such pairs cannot form a triangle by independence, so they share one class. This assigns distinct classes
to the clique vertices.

\emph{A clique model in the frame graph.} Join the vertices of each class by the traversals of pin dependencies: a link, or
two arms of a star. A star whose pin dependencies read its whole plane joins all three leaves. A cell that contains a retained
clique element $e$ reads a pair of distinct classes, so its pins do not read its whole plane. The traversal of the
private dependency formed by $e$ and pins of its cell joins the two classes. If this dependency lies in a star whose pins read no pair, add the cell vertex to the
class of one end of its traversal. If its pins read a pair, the dependency reads a pair of distinct classes of the
same star, so it shares a leaf with the pin pair, and the cell vertex serves the class of that leaf. Taking spanning trees
of the classes (a cell vertex joins the tree of the class it serves) gives disjoint connected branches, one for each
clique vertex. There is one representative traversal for each pair of branches, in distinct cells, and each is a
single edge of the frame graph between its two branches. Any two representatives lie on a cycle through at most four branches. So after deleting
fewer vertices than a quarter of the number of branches, all representatives between intact branches lie in one
block, the \emph{distinguished} block. Pruning each intact branch to the minimal subtree joining its representative ends
keeps it inside this block. Smaller deletions give nested distinguished blocks.

\emph{Labeled cliques.} Give every edge of the frame graph an arbitrary orientation; over $\F_2$ shifting at a vertex
adds the shift to all incident gains. Suppose every link and arm carries a set of gains in a binary space $A$, as
parallel edges. Call the original representatives \emph{original links}. We claim that, on a subsequence, there is a
subgroup $A_0\le A$ such that the distinguished block becomes $A_0$-balanced after deleting a bounded number of vertices. Moreover, there are labeled clique minors $K(A_0,m)$, $m\to\infty$, using original links as their edges. Start
with $A_0=0$. Shift the branches so that their tree edges have gain zero, keep a subclique of constant representative gain $\eta$ and split it into halves. Shift the second half by $\eta$ so that all links between the
halves have gain zero, and contract a perfect matching of such links. This gives $K(\set0,m)$, as in the proof of
\cite[Theorem~2.8]{GG}. Keep the condition that the representatives meeting any one original branch belong to
pairwise intersecting pairs of new branches, so at most $2\abs{A_0}(m-1)$ of them. If the least number of vertices
whose deletion balances the distinguished block over $A_0$ diverges, apply \cref{thm:cliques:gg}(a) with $\mathfrak G'=A_0$ to a $K(A_0,m)$-minor. Here $m=32\abs A^2n_1$, with $n_1\to\infty$ so slowly that no deletion of fewer than $m/4$ vertices
balances the distinguished block. A set $X$ of fewer than $m/4$ vertices meets fewer than $m/4$ original branches,
which carry fewer than $(m/4)\cdot2\abs{A_0}(m-1)$, that is, half, of the $\abs{A_0}m(m-1)$ representatives. So the
majority block of \cref{thm:cliques:gg}(a) shares a representative with the distinguished block of $H-X$ and equals
it. So the first outcome is excluded, and the second gives $K(A_1,n_1)$-minors for a larger subgroup $A_1$ on
representatives. Call two of these representatives a \emph{coincidence} if they meet a common original branch and
their pairs of new branches are disjoint. As there are $O(n_1^2)$ representatives and each original branch meets $O(n_1)$
of them, there are $O(n_1^3)$ coincidences, each involving four new branches. So a uniformly random set of $s$ new
branches, $s\to\infty$ slowly, contains a coincidence with probability $O(n_1^3(s/n_1)^4)\to0$, and the labeled clique on
such a set satisfies the incidence condition. As $A$ is finite, this stops.

\emph{One gain per cell.} For a scalar functional $\alpha$ on $\mathfrak G$, give each link all values of $\alpha$ on
its elementary traversals as parallel choices. At a star the values of $\alpha$ on the three traversals can also be
realized by parallel choices on the arms. Each plane of \cref{lem:cliques:plane} gives values on the three traversals
that sum to zero. If all three values are fixed, they are consistent, and we put zero on one arm and the forced values on
the other two. If the values on one traversal vary, two planes realizing its two values differ on a second traversal
too, so at least two traversals vary. If exactly two vary, double their common arm with both values and give the other
two arms values summing to the fixed value of the third traversal. If all three vary, double all arms. Call $\alpha$
\emph{resistant} if no bounded deletion balances the distinguished block for these choices; parallel copies do not
change which underlying edges lie in the block.

For a resistant $\alpha$ the claim gives signed cliques $K(\F_2,m)$ of diverging order, with the incidence condition.
Take a matching of branch pairs whose original branches are distinct between pairs; by the incidence condition a greedy
choice excludes $O(m)$ pairs at each step, so the matching can have diverging size. For each chosen pair, two
representatives with opposite values and the paths between them in their zero-gain trees form an odd cycle. These
cycles are vertex-disjoint, each uses at least two distinct original links, and each survives in the distinguished
block after any deletion that misses it and its original branches.

Now choose, independently in every cell, a uniformly random gain assignment among the distinct realizable ones. For a
link this is the gain of one elementary traversal; for a star, the three gains of a plane from
\cref{lem:cliques:plane}, realized on the arms with one arm set to zero. A cell has at most $\abs{\mathfrak G}^2$ realizable
choices. Every value of $\alpha$ on a traversal allowed above comes from an elementary vector and hence from a
choice, so it occurs with probability at least $\abs{\mathfrak G}^{-2}$. A cycle of the matching traverses each star at most
once, since it is a cycle of the frame graph. On a cycle, either the sum of $\alpha$ is odd for every choice, or some cell
on it has a variable value. In the second case, conditioned on the other cells the cycle is odd with probability at least
$\abs{\mathfrak G}^{-2}$. Disjoint cycles use disjoint cells, so these events are independent. For $l$ cycles the probability that
fewer than $j$ stay odd is at most $\sum_{i<j}\binom li(1-\abs{\mathfrak G}^{-2})^{l-i}$, which tends to zero for fixed $j$. So
some assignment keeps diverging numbers of disjoint odd cycles for every resistant $\alpha$ at once. Then no bounded
deletion balances $\alpha$ for it, since each deleted vertex meets at most one chosen cycle and at most one of the
disjoint sets of original branches of the matching.

\emph{Bounding the subgroup.} Apply the claim to this assignment with $A=\mathfrak G$, obtaining $\mathfrak G_0$. From the
diverging labeled clique take $t+1$ vertex-disjoint labeled cliques $K(\mathfrak G_0,m_0)$ of a fixed order. In each copy
keep the branch trees and representatives, choosing for every used cell the vector or plane of the assignment. The
private parts of different copies are independent and their private-zero sums have ordinary support on their own
vertices, so the spans of the copies modulo $\mathfrak G$ are in direct sum. Since $\mathfrak K\cap\mathfrak G=0$, if every copy met
$\mathfrak K$ we would get $t+1$ independent vectors of $\mathfrak K$; so some copy has span disjoint from $\mathfrak K$, and its
contractions are contractions in $V$. In it contract all but one position of each chosen vector and all but one of each
type of each chosen plane (\cref{lem:cliques:plane}), and then the zero-gain branch trees. This gives a minor of $V$
whose columns are $e_u+e_v+\eta$ for all pairs $uv$ of $m_0$ vertices and all $\eta\in\mathfrak G_0$. For a basis
$\eta_1,\dots,\eta_q$ of $\mathfrak G_0$ contract one column $e_u+e_v+\eta_i$ on its own pair $F_i$, so that
$\eta_i$ becomes $F_i$. Keep the zero-gain clique and, for each $i$, more than $2\cdot2^{f(k)}$ columns
$e_u+e_v+\eta_i$ on pairs $p$ disjoint from each other and from all $F_j$. This is a spanning clique with extra
columns $F_i+p$, so by \cref{thm:cliques:spanning} each $F_i+p$ is $u+z$ with $u$ in a space $\mathcal Y$ of dimension
at most $f(k)$ and $\abs z\le2$. We use the following count again below.
\begin{itemize}
  \item[$(*)$] If $\dim\mathcal Y\le d_0$ and $F+p\in\mathcal Y+\set{z:\abs z\le2}$ for more than $2\cdot2^{d_0}$
  pairwise disjoint pairs $p$, then $F\in\mathcal Y$.
\end{itemize}
Indeed, three of the pairs $p$ have the same $u\in\mathcal Y$. If $u\ne F$, the nonzero set $w=F+u$ satisfies
$\abs{w+p}\le2$, hence $\abs{w\cap p}\ge\abs w/2$, for three disjoint pairs $p$, which is impossible. So $F\in\mathcal
Y$. By $(*)$, $F_i\in\mathcal Y$ for every $i$, and as the $F_i$ are disjoint pairs, $q\le f(k)$.

\emph{Conclusion.} A scalar $\alpha$ vanishing on $\mathfrak G_0$ is not resistant, because the assignment is
$\mathfrak G_0$-balanced on the block after bounded deletion while resistant scalars keep diverging numbers of disjoint odd
cycles. So for a basis of the scalars vanishing on $\mathfrak G_0$ there are bounded deletions balancing the expanded
graphs; delete all of them (replacing a deleted cell vertex by its at most three neighbors). The new distinguished block
lies in the earlier ones, and the scalar potentials at its ordinary vertices combine into a map $\phi:\Theta\to\mathfrak G$
modulo $\mathfrak G_0$; cell-vertex potentials cancel along traversals. After the change of gains by $\phi$ every elementary
private dependency reading a pair whose traversal lies in the block has gain in $\mathfrak G_0$, since its values under all these
scalars vanish. Pruning the surviving branches, and discarding the
classes that meet a deleted vertex, gives (b); each branch keeps an ordinary vertex because a lone cell vertex is adjacent
to at most three branches.
\end{proof}

\subsection{Hub localization}\label{app:cliques:hub}

\Cref{lem:cliques:plane} was stated for the cells of a frame; its statement and proof apply verbatim to any component
of a presentation below whose private dependencies read the even sets on three contacts.

\begin{proof}[Proof of \cref{prop:cliques:hub}]
We pass to subsequences freely, so that every integer parameter under consideration is bounded or tends to infinity,
and we fix all bounded dimensions. A quotient by a space of dimension $r$ changes a presented space by distance at most
$r$, and $\layers$ by at most $2r$ (\cref{lem:arith:lipschitz}). Minors do not increase $\layers$. Write $l=\dim\mathfrak K$.

\emph{Shearing.} In each cell choose elements whose private parts form a basis of the cell's private span, and change
coordinates so that their full lifted columns become the private basis vectors. Every other column of the cell then
equals its private part plus the reading and gain of a private dependency. The same is done after every regrouping below.

\emph{Folding.} Let $O$ be the set of ordinary vertices of $J$, the \emph{visible} vertices, and let $X$ be the
set of deleted vertices. Put the coordinates of $X$ and the gain space into the \emph{hub}
$\mathcal A=\F_2^{X}\oplus\mathfrak G$, with parity counting the coordinates of $X$. Every component of the frame
graph minus $X$ and $V(J)$ is adjacent to at most one vertex of $J$. Otherwise a path through it between two distinct vertices of $J$ would be an ear and enlarge the $2$-connected block $J$. We group the cells as follows.
\begin{itemize}
  \item The cells of such a component, together with the cells joining it to $X$ or to its vertex of $J$, form
  one group. Its ordinary coordinates outside $O\cup X$ become private coordinates of the group. A star whose
  cell vertex lies outside $J$ belongs to the group of its component.
  \item A star with cell vertex in $J$ has two or three neighbors in $J$, since $J$ is $2$-connected. With three it is a
  \emph{full star} and stands alone. With two it forms one group, a \emph{mixed link}, with the group hanging at its
  third arm (if the third neighbor is not deleted).
  \item Links of $J$ stand alone. So do cells whose private dependencies read zero, and links outside $J$ between vertices of
  $O\cup X$.
\end{itemize}
An edge joining two vertices of $J$ lies in $J$. So every group other than the links of $J$, the full stars and the
mixed links has at most one contact in $O$. Indeed, a component group meets $O$ only at its vertex of $J$, and a link outside $J$ has an end in $X$. The folded private space of a group is the sum of the private spaces of its cells and of
its new private coordinates. These spaces are independent for different groups, because cells are distinct and every
folded ordinary coordinate belongs to exactly one component. Split each group into the components of its new private
dependencies (\cref{lem:cliques:words}(ii)), which have independent private spans because every private relation splits, and
shear again. Readings of private dependencies were even sets on $\Theta$, and folded coordinates vanish on the new private
dependencies. So every column has even ordinary weight plus hub parity, and the columns of a component use only its private
space, the hub and its contacts. Components without contacts are set aside as invisible.

\emph{Readings.} In a link of $J$ or a full star, an elementary private dependency $w$ with zero ordinary reading has zero
hub part. Indeed, it has no deleted coordinates. In a coordinate basis containing $w$ (\cref{lem:cliques:words}(v)), a
shortest path from $w$ to a row with nonzero ordinary reading gives, with and without $w$, two elementary vectors with
the same pair (\cref{lem:cliques:words}(iii)). Their traversals lie in $J$, so both have gain zero, and so does $w$.
Hence these groups read only ordinary pairs. Every pair of a full star is read on an elementary vector, by a shortest
path between rows that see its two ends.

Consider a mixed link with contacts $u,v$, cell vertex $y$ and third neighbor $z$. Only the original star supplies the pair
$\set{u,v}$. A folded elementary vector reading both $u$ and $v$ lies in this star, since its star part already has
$z$-coordinate zero. It reads $\set{u,v}$ plus an element of $\mathfrak G$, its \emph{through gain}. Some such vector reads
just $\set{u,v}$, by the shortest-path argument in the original star. Now let a folded elementary vector have the single
contact $u$, so it is a \emph{spoke} $e_u+h$. Its star part $x$ reads $\set{u,z}$ and is elementary in the original
star. A proper nonempty subvector with $z$-coordinate zero would be a folded subvector. A subvector with $z$-coordinate one
would leave one with $z$-coordinate zero after subtraction. Take a shortest path of rows from $x$ to a row seeing $v$.
Its sums with and without $x$ both see $v$, differ by $x$ and are elementary. One reads $\set{u,v}$, with zero gain since
its traversal lies in $J$; the other reads $\set{v,z}$ with the gain of $x$. Substituting the latter for $x$ gives a
spoke $e_v+h$ of the same type. It is folded elementary, since a proper folded subvector would use all or none of the new
star part (which is elementary) and so give a proper subvector before the substitution. The two spokes and their
difference, an elementary vector reading $\set{u,v}$, lie in one component, because elementary vectors of distinct
components have disjoint supports. All other elementary vectors read hub elements or spokes. This gives (b) except the
condition on links that read spokes, which follows, and the absence of through gains, which we arrange next.

\emph{The skeleton.} Discard the groups with at most one contact. The \emph{skeleton} is
$J$ with its mixed cell vertices, which have degree two in $J$, suppressed. It is $2$-connected. For vertex separations and
linkages we use the underlying simple graph. Before the suppression prune the branches to minimal trees joining chosen
representative ends, one representative for each pair of branches; their union with the representatives is
$2$-connected. A suppressed cell vertex in a branch is absorbed into a neighbor in the branch. A branch cannot consist of a
cell vertex alone, since a cell vertex has at most three neighbors. This gives a clique model of diverging order in the
skeleton, and any later submodel pruned on surviving branches still meets their images in ordinary vertices. We use
enclosures (\cref{lem:cliques:enclosure}) in this graph.

\emph{Removing the through gains.} Let $a$ be the number of nonzero through gains that occur. Suppose $a>0$. For a fixed
integer $n'\ge1$, ask for exactly $n'$ mixed links offering each through gain, with all $2an'$ endpoints distinct and jointly
free. Either for every fixed $n'$ this is possible in all late terms, or some fixed $n'$ fails on an infinite
subsequence.

In the second case fill the quotas greedily, one link at a time, keeping the endpoints distinct and free, until the
first failure. Pass to a subsequence on which the failure occurs at a fixed through gain $\eta$, with selected endpoints
$S$, $n=\abs S\le2an'-2$. Let the model order exceed $4an'$, so that any two enclosures of order at most $n+1$ miss a
common branch. Every link offering $\eta$ has both ends enclosed together with $S$ at order at most $n+1$. If it repeats
an endpoint, the union has at most $n+1$ elements, and otherwise adding both ends fails freeness.

Let $(I_0,B_0)$ be the greatest minimum enclosure of $S$, of order $n$, with separator $S_0$. Since $S$ is free, $n$ is
the least order of an enclosure of $S$, and the first side $I_0$ contains the first side of every minimum enclosure
(\cref{lem:cliques:enclosure}(iii)). Join each failure enclosure to
$(I_0,B_0)$. Since the meet encloses $S$, the join has order at most $n+1$. Call these the \emph{joined failure
enclosures}. They lie above $(I_0,B_0)$: first side containing $I_0$, second side contained in $B_0$. An enclosure above
$(I_0,B_0)$ in which some $v\in S_0$ lies only on the first side has order at least $n+1$. Indeed, such an enclosure $(I,B)$ of order $n$ would be minimum, so $I=I_0$, and its separator $I_0\cap B$ would lie in
$S_0\setminus\set v$, of order below $n$. For each $v\in S_0$ join all joined failure
enclosures in which $v$ lies only on the first side, if there are any. The meet of two such enclosures is again above
$(I_0,B_0)$ with $v$ only on the first side, so it has order at least $n+1$. Hence the join of two of them has order at most $n+1$. Inductively, the join over all of them has order exactly $n+1$; call it $(I_v,B_v)$.

Delete $S_0$ and the separators of the at most $n$ enclosures $(I_v,B_v)$, replacing a deleted cell vertex by its ordinary
neighbors. This deletes boundedly many ordinary vertices. Prune a submodel on the branches whose classes avoid these
deletions; it still has diverging order and the properties of \cref{prop:cliques:balance}(b). Let $J'$ be its block after
all deletions. Then $J'\subseteq J$ by $2$-connectivity, and the hypotheses of the proposition hold for $J'$. Suppress the
cell vertices of $J'$ that were mixed. The resulting $2$-connected graph lies in the old skeleton, avoids all the deleted
separators and meets diverging numbers of branches. As $I_v$ meets at most $n+1$ branches, this graph lies in
$B_v\setminus I_v$. Every other joined failure enclosure has $S_0$ in its separator, so its order on this graph is at most
one, and by $2$-connectivity its first side contains at most one vertex there. Every link offering $\eta$ has both ends
in the first side of a joined failure enclosure. So none survives with both ends in the new graph.

Refold from the original cells with $J'$. A cell vertex of $J'$ with two neighbors in $J'$ was a full star of $J$ or a mixed
cell vertex of $J$ with the same third neighbor, since the new deletions are visible vertices. In the first case its through
vectors have zero gain. In the second its through vectors and their elementarity are unchanged. So every new through gain
occurred before on the same pair, and $\eta$ no longer occurs. Each restart lowers $a$, so after boundedly many
restarts either $a=0$ or every fixed quota is attainable in all late terms.

\emph{Bounding the through gains.} Suppose $a>0$, so that every fixed quota is attainable in all late terms. Let
$m>2\cdot2^b+1$ and $n'=(l+1)m$, and select the quota. Apply
\cref{lem:cliques:rooted} with the $r=2an'$ selected endpoints as roots and $t=r$ spares. Freeness excludes the
forbidden separations, and the model order eventually exceeds $\lfloor3r/2\rfloor+r$. Join each rooted set to its own
spare by an edge and contract the trees; this gives a clique on the spares with the selected links as extra elements.
Realize the skeleton edges on elementary vectors reading their pairs with zero hub part, and the stars on planes
(\cref{lem:cliques:plane}), or on a single traversal when only two arms are needed. Split the selection into $l+1$
batches, each with $m$ links for each through gain and using only its own trees and spares, and prune dangling arms, so
that no star is used by two batches. Private coordinates separate the batches, and every sum with zero private part on
the supports of one batch has ordinary part on the vertices of that batch and hub part in $\mathfrak G$. So the spans of the
batches are in direct sum modulo $\mathfrak G$. As $\mathfrak K\cap\mathfrak G=0$, nonzero vectors of $\mathfrak K$ in $l+1$ batch spans would
be independent; so some batch span meets $\mathfrak K$ only in zero, and its contractions are valid in $V$.

In this batch contract all but one position of each chosen vector and of each type of each chosen plane, and then the
trees. Choose a basis of the span of the occurring through gains, and contract one selected link for each basis gain.
This substitutes the pair of that link for the gain and leaves the spanning clique intact. Each basis pair $F_i$ then
occurs with more than $2\cdot2^b$ columns $F_i+p$ on disjoint new pairs $p$. By \cref{thm:cliques:spanning}, as
$\layers\le K$, every such column lies in $\mathcal Y+\set{z:\abs z\le2}$ for a space $\mathcal Y$ of dimension at
most $f(K)=b$. By the count $(*)$ in the proof of \cref{prop:cliques:balance}, all $F_i$ lie in $\mathcal Y$, and as
they are disjoint pairs, the through gains span at most $b$ dimensions. This is also true when $a=0$. Quotient by their span, which lies in $\mathfrak G$ and so
keeps $\mathfrak K$ injective. The new list $\tilde V$ has $\dist(V,\tilde V)\le b$ and $\layers(\tilde V)\le K+2b$, and its readings have the
forms in (b). A link reading a spoke of type $h$ at one end reads one of the same type at the other end, by the
substitution above.

\emph{Tracking the elements.} Draw on the original ordinary vertices a pair whenever it is the ordinary reading of a
private dependency of pins in one original cell. The components of this graph are the pin classes. A path of pairs sums to the sum of its ends, and conversely a sum of pins with zero private part splits cell by cell into private dependencies, each
reading zero or a drawn pair. Between two ordinary vertices of the final block in one surviving branch class take a
shortest path of drawn pairs. Its vertices lie in that class, so they avoid all deletions. Lift each pair through the
link or the two arms of its cell. The ordinary vertices of the lift are distinct. If a cell vertex were used twice, the two
pairs read there would share a vertex, so they would be consecutive, and adding their pin dependencies in that cell would give a
shorter path. So the lift is a path. It stays in the block, because leaving and returning would give an ear between
two vertices of the block. Lifts for different classes share no cell vertex, as two pairs read at one cell vertex share a vertex.

Let $(I,B)$ be an enclosure of order $j$ in the graph of (b), and let $p$ be the number of surviving branches. At most $j$
branches meet $I$. For every other branch whose class meets $I$, take such a lifted path from an ordinary vertex of the
branch to a vertex of its class in $I$. These paths are disjoint and each meets $I\cap B$, so at most $j$ further classes
meet $I$, and at least $p-2j$ branch classes avoid $I$. For two such classes, the element $e\in Q$ that represents them lies
in a visible component whose contacts meet both classes. Indeed, write $x_e$ plus a sum of pins as the difference of
the two representatives, ignoring gains, as in \cref{prop:cliques:balance}(b). We may take representatives in the
surviving branches, since changing them adds a sum of pins. Restrict this sum to the component of $e$. It still has zero
folded private part, hence zero original private part, and its ordinary support uses only the contacts of the
component and deleted vertices. Its pins give a sum that is even on every class. So the contacts of the component of $e$
meet both classes. This component is not a single-contact group, and one link or star serves at most three pairs of
classes. Hence at least $\binom{p-2j}2/3$ distinct links and stars with two contacts outside $I$ contain elements of $Q$.
As $p\to\infty$ and $j\le\omega$, this is (c).

\emph{The hidden space.} For $x\in\mathfrak K$, call its ordinary support and the contacts of all visible groups on which $x$
has a nonzero private part (the \emph{active} groups of $x$) its \emph{flagged vertices}. On a subsequence, decide for every $x$ whether $\rho$ of
its ordinary support and $\rho$ of its active contacts are bounded or diverge. Let $\mathfrak K_0$ be the set of $x$ for which
both are bounded. By \cref{lem:cliques:enclosure}(ii) it is a subspace, and one enclosure of bounded order contains all
flagged vertices of all $x\in\mathfrak K_0$, which gives (d). We show $\dim\mathfrak K-\dim\mathfrak K_0\le f(K+2b)$.

\emph{Local contractions.} We contract in the lifted list of $\tilde V$, before the quotient by $\mathfrak K$, keeping every vertex of the graph. Then every $x\notin\mathfrak K_0$ becomes a set of \emph{charges} on the graph vertices whose support has
diverging $\rho$. In each star keep a plane, and in each link a vector reading its pair in one visible component. For a requested active component we use that component, since even a spoke component contains such a vector. In a
single-contact group we may similarly keep a spoke of a requested component. In every other component, including the
invisible ones, the kept support is empty. In every component contract a private basis outside the kept support modulo
its private span (a basis of the whole private span if nothing is kept), and then contract all but one position of the
kept vector, or all but one of each type
of the kept plane. This keeps the graph, including the cell vertices. Every remaining extra element then involves only the
graph vertices of its group and the hub, and changing coordinates at a cell vertex is also local.

\emph{Pivoting.} Let $y$ be the nonzero private part of $x$ in a requested component. We can arrange that its image in
the private span of the kept support is nonzero after the outside contractions. Choose a private basis that extends a
basis of the support's private span, and join basis and nonbasis columns when the expansion of the nonbasis column uses
the basis column. This graph is connected, since otherwise all private relations would split. If the expression of $y$
avoids the basis columns of the support, take a shortest path from a column of the expression to those columns. Pivot its first nonbasis column into the first basis position. That column lies outside the support, since columns of
the support use only its own basis. Update the expression by adding the expansion of the entering column. Then the next basis column of the path occurs in it, by shortestness, and the rest of the path survives, since later nonbasis
columns do not use the first pivot row. Iterating proves the claim.

For a kept vector, the expression of $y$ on its positions is not constant, since the all-ones vector on its support is a
private relation. Eliminating all positions but one leaves the retained column, which equals the reading of the vector. Changing the retained position between a coefficient zero and a coefficient one changes the public value of $y$ by
that reading. So either end of the vector can be made charged. For a kept plane, some choice of one retained position per
type gives odd parity of the three coefficients. Otherwise the expression is constant on each type with even sum over the types, hence a vector of the kept plane, which is a private relation, and $y$ would be zero. This charges the fresh cell vertex.

\emph{Free locations.} If the active contacts of $x$ have diverging $\rho$, so do the available charge locations, using cell vertices instead of star leaves. An enclosure of cell vertices extends to their neighbors by adding at most three vertices to
the first side for each boundary cell vertex. For each such $x$ choose arbitrarily many locations, jointly free over all requests and in distinct groups. At each step avoid the greatest minimum enclosure of the earlier choices and all
locations of groups already used, which together have bounded order (\cref{lem:cliques:enclosure}(iii)). Then remove
interference. Each chosen group affects at most four chosen locations, so if for each $x$ we choose $j$ of its $m'$
requests uniformly and independently, the expected number of conflicts between requests is $O(j^2/m')$. For fixed $j$
and large $m'$ there is a choice without conflict, and we let $j$ diverge slowly. Subsets of a free set are free, by
subadditivity with the remaining singletons. If instead the active contacts of $x$ have bounded $\rho$, its ordinary
support has diverging $\rho$, and the local operations change it only near the active contacts, so it keeps diverging
$\rho$.

Now the graph edges span the even sets on the graph vertices, by connectivity. Beyond the graph vertices only hub
coordinates remain, so boundedly many extra elements form a basis modulo this span; contract them. This keeps the graph and
changes charges at boundedly many vertices, by locality. Each $x$ is now an even set of graph vertices. Delete the other
elements. The resulting minor is exactly the graph list modulo the image of $\mathfrak K$, since the two quotients commute and
$\mathfrak K$ lies in the span of the lifted columns.

\emph{Territories.} If $\mathfrak K=\mathfrak K_0$ there is nothing to prove. Otherwise we claim that eventually the vertices can
be partitioned into a diverging number of connected, pairwise adjacent \emph{territories} such that, for every
$x\in\mathfrak K\setminus\mathfrak K_0$, more than $2l$ territories have odd total charge of $x$.

For each such $x$ choose many charged vertices as jointly free roots, and apply \cref{lem:cliques:rooted} with these $r$
roots and $t=r+2$ spares. Call the rooted sets \emph{donors}, and give each donor its own \emph{primary} spare. Extend the
donors and spares to a partition. While some vertex is uncovered, connectivity gives an edge from a covered vertex to an
uncovered one, and we add the latter to the set of the former. This keeps the sets connected and disjoint and keeps all
adjacencies.

Let $\mathcal D$ be a donor with root $\nu$ and primary spare $\mathcal U$. In the graph induced by $\mathcal D$ add two targets,
joined to the vertices of $\mathcal D$ with a neighbor in $\mathcal U$ and to those with a neighbor outside $\mathcal D\cup\mathcal U$,
respectively. Both targets have neighbors, as $\mathcal D$ is adjacent to every spare. Deleting one target leaves the
other reachable from $\nu$, since $\mathcal D$ is connected. If a vertex $v\in\mathcal D\setminus\set\nu$ is deleted,
$2$-connectivity of the whole graph gives a path from $\nu$ to $\mathcal U$ avoiding $v$; its first edge leaving $\mathcal D$ enters
another set, so its initial segment reaches a target. So no single vertex other than $\nu$ separates $\nu$ from the targets,
and by Menger's theorem \cite[Theorem~3.3.1]{Diestel} there are two paths from $\nu$ to the targets meeting only at $\nu$.
Replacing their last edges by the corresponding exit edges gives two paths from $\nu$, meeting only at $\nu$, with interiors
in $\mathcal D$, one ending in $\mathcal U$ and one in another set (the \emph{secondary} exit).

Thin the selection, by the same conflict count, so that no secondary exit of a selected donor enters another selected
donor. Attach all unselected donors to a spare reserved outside all primaries. In the graph minus the selected roots
there is one component containing all spares, as they are pairwise adjacent; it contains the attached donors and the
chosen path interiors, which reach their exits. Keep these interiors with the territories at their exits; this is
consistent, since they are disjoint within each selected donor and lie in different donors for different roots. Release
the other vertices of the selected donors, and finish partitioning this component into connected territories by growing
along edges. Every other component of the graph minus the selected roots meets at least two selected roots, by
$2$-connectivity. Assign each such component to one of its roots, and each selected root to its primary spare.

Each selected root offers one change of this assignment, in the coordinate of its designated $x$. If all components
assigned to it are even, move the root with these components to its secondary territory. Otherwise move one of its odd
components to a second root of that component, chosen with a different primary. The change toggles the parity at the
primary and at one other territory. Thin once more so that the second roots used in component moves are frozen, keeping
arbitrarily many moves for each $x$. The remaining binary choices are then independent: each moved component stays
attached, the path interiors stay in their territories, and all territories stay connected and pairwise adjacent.

Choose the moves by independent fair coins. Among $m''$ retained moves for one $x$, the charge changes have rank at least $m''/2$. Their supports contain $m''$ distinct primaries, and each change has support of size two, so a basis must cover
the union of the supports. Conditioned on all other moves, the charge vector of $x$ is uniform on an affine space of
dimension at least $m''/2$, so its coordinates on a coordinate basis are independent fair bits. The probability that at
most $2l$ territories are odd is at most $2^{-d}\sum_{i\le2l}\binom di$ for $d=\lceil m''/2\rceil$, which tends to zero.
So some choice works for all $x\notin\mathfrak K_0$ at once. This proves the claim.

\emph{The spanning clique.} Contract the territory trees and keep one edge between any two territories. Contraction adds
the charges in each territory, so we obtain a clique on the territories modulo the image $\mathcal F$ of $\mathfrak K$, an
even-set space of dimension at most $l$. Every $x\notin\mathfrak K_0$ has image of weight more than $2l$. Choose an affine
basis among the territory points, using one as origin; at most $\dim\mathcal F\le l$ points are left out. The clique on
the basis points is a spanning clique of a minor of $\tilde V$, and the other edges are extra columns. By
\cref{thm:cliques:spanning} with $\layers\le K+2b$ there is a space $\mathcal Y$ of dimension at most $f(K+2b)$ of even
errors correcting every extra column to weight at most two. Represent an omitted point $\theta$ in the even coordinates of
the basis by an odd vector $u_\theta$. For its links to basis vertices $v$ the vectors $u_\theta+e_v$ are corrected, and for
large order four distinct $v$ have the same error $w_\theta$. Then $u_\theta+w_\theta$ is odd and within two
of four distinct units, so it is a unit $e_{\theta'}$.

The vectors $e_\theta+u_\theta$, one for each omitted point, form a basis of $\mathcal F$. On the combinations whose errors
$w_\theta$ cancel, the image is $\sum c_\theta(e_\theta+e_{\theta'})$, a sum of at most $l$ pairs, of weight at most
$2l$. These combinations form a subspace of codimension at most $f(K+2b)$ in $\mathcal F$. Its preimage in $\mathfrak K$ has
codimension at most $f(K+2b)$ and lies in $\mathfrak K_0$, by the weight property. This proves the bound.

\emph{Conclusion.} Return to the folded list $\tilde V$ after removing the through gains and before the testing contractions,
and use $\mathfrak K_0$ in place of $\mathfrak K$. This gives $V'\ge \tilde V$ with $\dist(\tilde V,V')\le f(K+2b)$. By the triangle inequality
for $\dist$, $\dist(V,V')\le b+f(K+2b)$, and $V'$ has the properties (a)--(d).
\end{proof}

\subsection{Steps 3--5 of the proof of \texorpdfstring{\cref{thm:cliques:frame}}{the frame theorem}}\label{app:cliques:frame}

We continue with $V'_m$, the separation of \cref{prop:cliques:hub}(d), and the constants of the proof. Write $\mathcal A$
for the hub, $\mathfrak K_0$ for the hidden space and $H$ for the graph of links and stars. Let $n_{\rm sp}$ be the number of
spoke types, which is bounded.

\emph{Step 3: a clique with terminals.} Among the enclosures $(I,B)$ of $H$ that contain the vertex sets of
\cref{prop:cliques:hub}(d) in $I$, choose one minimizing
\[
  \abs{I\cap B}+(4n_{\rm sp}+1)\cdot\#\set{\text{spoke types offered at some vertex outside }I}.
\]
The minimum is bounded by the separation of \cref{prop:cliques:hub}(d). A cell vertex in $I\cap B$ has three
neighbors, so it has at most one neighbor in one of $I\setminus B$ and $B\setminus I$. Moving the cell vertex into the other of
these two sets, and that neighbor (if any) into $I\cap B$, does not increase the objective. So
we may assume that $S_0=I\cap B$ consists of ordinary vertices. A cell vertex in $B\setminus I$ with all its neighbors in
$S_0$ lies in no branch avoiding $I$, since such a branch would be a singleton adjacent to at most three others; so it
may be moved to $I\setminus B$ without changing the order or the penalty, and we do so. Let $X$ be the elements of the invisible
components and of the groups with all contacts in $I$; the other groups are \emph{exterior}, with contacts in $B$.
Then $X$ and $\mathfrak K_0$ use no exterior private coordinate and no ordinary vertex outside $I$. Let $T_{\rm sp}$ be the
spoke types offered by exterior groups.

Let $H_B$ be the graph with vertex set $B$ whose edges are the links and arms of the exterior groups; it may have
isolated vertices. Every other edge of $H$ has both ends in $I$, since exterior cell vertices lie in $B$ and all other
cell vertices in $I\setminus B$. The branches avoiding $I$ survive in $H_B$ with their
adjacencies, and an enclosure $(I',B')$ of them in $H_B$ with $S_0\subseteq I'$ gives the enclosure $(I\cup I',B')$
of $H$ of the same order. By the choice of $(I,B)$, $S_0$ is free in $H_B$. We add one root $v_h$ for
each $h\in T_{\rm sp}$, keeping the roots free and the witnessing groups distinct. Given the current roots $S$, the
greatest minimum enclosure of $S$, enlarged by the contacts of the witness groups already chosen (at most $2n_{\rm sp}$
vertices), has order at most $\abs{S_0}+3n_{\rm sp}$. If it contained every vertex offering $h$ outside $I$, joining it to $(I,B)$
would lower the penalty by at least $4n_{\rm sp}+1$ while raising the order by at most $3n_{\rm sp}$. So some vertex $v_h$ outside it
offers $h$ through a new group, and $S\cup\set{v_h}$ is free by \cref{lem:cliques:enclosure}(iii). Let $S'$ be the
final root set, $r'=\abs{S'}$.

Apply \cref{lem:cliques:rooted} in $H_B$ with the roots $S'$ and $t=r'+7\cdot2^{f(k_2)}+5$ spares, possible
because $S'$ is free and the model is eventually large. If $r'=0$, take $t$ branches of the model as the spares. Attach every root to its own spare by a path in its rooted set
and one edge, and choose one edge between any two spares. If the witness link of a spoke root is used as the first
edge of its path, drop this edge and the root from the path, and use instead the same spoke type at the other end of
that link, in the same group; so no witness group supplies a chosen edge. Each spare contains an ordinary
vertex, since a lone cell vertex is adjacent to at most three sets and $t-1>3$, and each cell vertex in a tree is absorbed into an ordinary neighbor.

Realize every chosen link on an elementary vector reading its pair with zero hub, and every witness spoke on an
elementary vector, and contract all but one position of the support. After the absorption, a chosen star supplies at
most two pairs $\set{u,v}$, $\set{u,w}$. For one pair use an elementary vector as for a link. For two, take the plane
$\langle x,y\rangle$ of \cref{lem:cliques:plane} with $x$ reading $\set{u,v}$ and $y$ reading $\set{u,w}$, retain one
position of type $10$ and one of type $01$, and contract the other positions of $\supp x\cup\supp y$. No nonzero vector
of $\langle x,y\rangle$ avoids both retained positions, so the contracted columns have independent private parts, and
modulo them the retained columns read $\set{u,v}$ and $\set{u,w}$. Delete all other exterior elements, then contract the
trees and one spoke in each spoke tree.
The point of a tree is $a_i=e_i$ for a separator tree ($i\in S_0$) or an unattached spare tree, and $a_{s_h}=h$ for the
spoke tree of type $h$. Let $F_1$ be the unattached spares and $F=S_0\sqcup\set{s_h:h\in T_{\rm sp}}\sqcup F_1$. The contracted columns are independent modulo the \emph{target span}
of $X$, $\mathfrak K_0$ and the differences $a_i+a_j$ ($i,j\in F$). Modulo the private eliminations every tree edge and
spoke equals its reading; the eliminations have independent exterior private parts, and the target span has none, so
they drop out of any combination lying in the target span. A spoke tree avoids $I$, so it has no ordinary coordinate in
the target span, and its spoke coefficient vanishes by parity. Each other tree has at most one ordinary coordinate in
the target span, which vanishes by parity of the tree edges; as the edges of a tree are independent, their
coefficients vanish. So we obtain a minor of $V'_m$, with $\layers\le k_2$, consisting of the columns of $X$
and one column $a_i+a_j$ for each pair $ij$ of $F$, all in the ambient space modulo $\mathfrak K_0$, and $\abs{F_1}>7\cdot
2^{f(k_2)}+4$.

\emph{Step 4: repairing the terminals.} Fix $z_*\in F_1$. The differences $e_v+e_{z_*}$, $v\in F_1\setminus\set{z_*}$,
are independent, since their coordinates are absent from $X$ and $\mathfrak K_0$. Extend $F_1$ to a maximal $F'\subseteq F$
whose differences $a_v+e_{z_*}$ are independent modulo $\mathfrak K_0$. This embeds $\ev(F')$, the pairs on $F'$ form a
spanning clique of the clique elements, and every $a_v+e_{z_*}$ is $u_v+e_{z_*}$ for an odd vector $u_v\in\F_2^{F'}$,
with $u_v=e_v$ for $v\in F'$. \Cref{thm:cliques:spanning}, applied to the clique elements, gives a space of dimension at most $f(k_2)$. All
errors below are even, so we may intersect it with $\ev(F')$ and obtain $\mathcal Y\le\ev(F')$
of dimension at most $f(k_2)$ such that for every terminal $v\in S_0\sqcup\set{s_h}$ and every $z\in F_1$,
\[
  u_v+e_z=w_{v,z}+p_{v,z},\qquad w_{v,z}\in\mathcal Y,\quad\abs{p_{v,z}}\in\set{0,2}.
\]
As $\abs{F_1}>7\cdot2^{f(k_2)}$, seven vertices $z_1,\dots,z_7\in F_1$ have the same values on a basis of $\mathcal Y$. Hence every vector of $\mathcal Y$ is constant on $\Theta_7=\set{z_1,\dots,z_7}$. For a terminal $v$ and $i\ne j$ the vector
$(p_{v,z_i}+e_{z_i})+(p_{v,z_j}+e_{z_j})=w_{v,z_i}+w_{v,z_j}$ lies in $\mathcal Y$ and has weight at most six, so it
vanishes on $\Theta_7$. Hence $\varsigma=(p_{v,z_i}+e_{z_i})|_{\Theta_7}$ does not depend on $i$. If $\varsigma$ had two ones, at $z_r$ and
$z_{r'}$, then for some $i$ with $\varsigma_i=0$ the pair $p_{v,z_i}$ would contain $z_r$, $z_{r'}$ and $z_i$. If $\varsigma$ has exactly
one one, at $z_r$, then $p_{v,z_i}=e_{z_r}+e_{z_i}$ for $i\ne r$, and $u_v+e_{z_r}\in\mathcal Y$. If $\varsigma=0$, then
$p_{v,z_1}=e_{y}+e_{z_1}$ for some $y\in F'$, and $u_v+e_y\in\mathcal Y$. In each case there is $\tau(v)\in F'$ with
$u_v+e_{\tau(v)}\in\mathcal Y$; put $\tau(v)=v$ for $v\in F'$.

For the elements of $X$ let $T_X$ be the space of vectors on $X$ whose column sum lies in $\ev(F')$, and $p:T_X\to\ev(F')$
the reading. For a coordinate basis $J$ of $T_X$, contracting $X\setminus J$ meets $\ev(F')$ trivially and leaves each
$e\in J$ equal to $p(w_e)$ for its row $w_e$. So we get a spanning clique on $F'$ with extra columns $p(w_e)$ and
$\layers\le k_2$. By \cref{thm:cliques:spanning} the array $(p(w_e))_{e\in J}$ can be changed by rank at most $f(k_2)$ to
rows of weight at most two. This holds for every coordinate basis, so \cref{thm:dist:readout}(3) gives an even display
$(T_*,P_*)$ with the pair bound whose readout is within distance $h_1=h_1(f(k_2))$ of the readout of $(T_X,p)$.

\emph{Step 5: assembly.} Extend $\ev(F')$ to the public space $\mathcal P=\ev(O_{\rm new})$ with
$O_{\rm new}=F'\sqcup((O\setminus I)\setminus F_1)$, using the actual differences $e_v+e_{z_*}$ for the added
vertices; they are independent modulo the span of $X$, $\ev(F')$ and $\mathfrak K_0$. Let $T_j$ be the private dependencies of the
exterior component $Y_j$. An elementary vector of $T_j$ reads, before the quotient by $\mathfrak K_0$, an ordinary pair, a
spoke, or a hub element. In the last case a shortest path to a row with nonzero ordinary reading shows that it is the
sum of two pairs or two spokes, hence zero or a difference of hub points. So, replacing terminal points by $u_i$ and
ordinary exterior points by their units, the readings modulo $\mathfrak K_0$ define linear maps $q_j:T_j\to\mathcal P$. With
$T_Y=\bigoplus_jT_j$ and $q_Y=\sum_jq_j$,
\[
  (V'_m)^\perp=\set{(x,y):x\in T_X,\ y\in T_Y,\ p(x)=q_Y(y)},
\]
because a dependence vanishes privately in every exterior component, which neither $X$ nor $\mathfrak K_0$ uses.

For an elementary vector $w$ of $T_j$ let $b_w$ be its reading with every terminal point $u_i$ replaced by
$e_{\tau(i)}$; then $q_j(w)+b_w\in\mathcal Y$ and $b_w$ is zero or a pair. Let $D_0$ be the union of the supports of the
vectors of $\mathcal Y$ of weight at most six; a basis of their span chosen among them covers $D_0$, so $\abs{D_0}\le
6f(k_2)$. Let $\pi_0$ send the units of $D_0$ to $e_{z_*}$ and fix the other units. If three elementary vectors satisfy
$w+w'=w''$, then $b_w+b_{w'}+b_{w''}$ lies in $\mathcal Y$ and has weight at most six, so $\pi_0$ kills it. Hence
$w\mapsto\pi_0b_w$ extends to a linear map $q'_j$ on $T_j$: prescribe it on one coordinate basis. Exchanging a slot
adds the pivot row to some rows, preserving elementarity, so the triple identity keeps agreement. And every elementary
vector is a row of some coordinate basis (\cref{lem:cliques:words}(v)). Then $\im(q'_Y-q_Y)\subseteq\mathcal
Y+\im(\pi_0-1)$, so $\rank(q'_Y-q_Y)\le7f(k_2)$. Every $\pi_0b_w$ is zero or a pair, since $\pi_0$ maps units to units.

Give each parent ($X$ with $(T_*,P_*)$, and each $Y_j$ with $(T_j,q'_j)$) columns in fresh direct summands. Their public part is a linear
extension of the reading map of the parent, and their private part is the quotient map to $\F_2^{\text{parent}}/T$. The dependences of the new space are given by the same test with $(T_*,P_*)$ and $q'_Y$. The readouts of $(T_Y,q'_Y)$ and
$(T_Y,q_Y)$ meet in a subspace of codimension at most $\rank(q'_Y-q_Y)\le7f(k_2)$ in each, and the readouts of
$(T_*,P_*)$ and $(T_X,p)$ are within $h_1$. We change one factor at a time. Applying \cref{lem:prelim:dist} (direct sums) and \cref{lem:arith:basic} to the
product of the two readouts, to its intersection with the matching condition and to the projection to the elements, the new
space is within $h_1+7f(k_2)$ of $V'_m$. The parents are in
direct sum modulo $\mathcal P$, and every sublist of a parent meets $\mathcal P$ in the readings of vectors supported there,
which are spanned by pairs. As $\abs{O_{\rm new}}\ge4$, \cref{lem:app:cells} gives a frame $Y'_m$ of this space whose
cells refine the parents, and
\[
  \dist(V_m,Y'_m)\le f(k)+c_1+h_1+7f(k_2)=b.
\]

\subsection{Walls from grids}\label{app:cliques:wall}

We write $\mathrm{cone}_n$ for the cone over $\grid_n$, the graph obtained by adding one vertex, the apex $o$,
adjacent to all vertices of $\grid_n$; its edges $ov$ are its \emph{spokes}. The cycle space $\cut(H)^\perp$ of a graph
$H$ consists of the edge sets that are even at every vertex. Contraction of an edge of $H$ is a section of
$\cut(H)$ and a projection of $\cut(H)^\perp$; deletion is the reverse. By Tutte's theorem
\cite[Theorem~10.1.2]{Oxley} a binary space is nonregular if and only if it has a minor equal to the space of $F_7$
or of $F_7^*$; these have dimension at most four. Put $a=2^{12}$, $F_0(x)=x$ and $F_{i+1}(x)=2x'a^{ax'}$ with
$x'=F_i(x)$, and let $b=2r+6$, $s_0=F_k(200+b)$, $c_R=2s_0b$ and $q=2s_0(3c_R+6)+6$. We show that
\cref{thm:cliques:wall} holds with $m_0(k,r)=F_k(q+10)$.

\begin{proof}[Proof of \cref{thm:cliques:wall}]
\emph{Step 1: a regular projection.} Let $\mathcal G_n$ stand for $\grid_n$ throughout, or for $\mathrm{cone}_n$ throughout. We claim: if $\layers(V)\le i$ and $V$ has
a minor $\cut(\mathcal G_{F_i(x)})$, then some projection $\proj VX$ is regular and has a minor $\cut(\mathcal G_x)$. For $i=0$,
$\layers(V)=0$ means that the one-layer partition is regular, so $V$ itself is regular. Let $i\ge1$, $x'=F_{i-1}(x)$,
and let the minor be obtained by contracting $C$. Represent $V$ by columns $x_e$. Modulo $\langle x_C\rangle$ the edge
columns are the incidence vectors of $\mathcal G_{F_i(x)}$. Take two disjoint square patches of side $x'a^{ax'}$, with their
spokes for cones. Modulo $\langle x_C\rangle$ their spans meet trivially, since they consist of vectors even on
two vertex sets that share at most the apex.

If $\proj V{C\cup P_1}$ is regular for the first patch $P_1$, we are done. Otherwise it has an $F_7$- or
$F_7^*$-minor on seven elements $Q$ after contracting some $C_0$. Enlarge $C_0$ by elements of $C\cup P_1$ to a set $C_1$
whose columns span $\langle x_{C\cup P_1}\rangle$ modulo $\langle x_{C_0}\rangle+\langle x_Q\rangle$. This does not change
the minor on $Q$, and modulo $\langle x_{C_1}\rangle$ the columns of $C\cup P_1$ span the space $\mathcal H$ spanned by $Q$, of
dimension at most four. Modulo $\langle x_{C_1}\rangle+\mathcal H=\langle x_{C\cup P_1}\rangle$ the second patch $P_2$ is still
exact. Fix a linear splitting of the ambient space modulo $\langle x_{C_1}\rangle$ onto $\mathcal H$, and write $h_e\in \mathcal H$ for the component of the
column of $e\in P_2$. Color each vertex of $P_2$ by three elements of $\mathcal H$. They are the sum of $h_e$ along its row from the left
end, the sum along its column from the lower end, and $h_e$ of its spoke (zero without a cone). There are at most
$16^3=a$ colors. Fix $ax'$ rows. Some $x'$ columns have the same string of colors on them, by pigeonhole over the
$x'a^{ax'}$ columns, and then $x'$ of the rows have a single color on these columns.

Keep the segments of the chosen rows and columns between consecutive chosen intersections, and the spokes at the
intersections; this is a subdivision of $\mathcal G_{x'}$, with set of elements $K$. A set of elements of $K$ whose columns sum into
$\mathcal H$ is even modulo $\mathcal H$, so it consists of whole segments (internal vertices have degree two) and evenly many spokes.
Along a segment the $\mathcal H$-sum is a difference of equal prefix sums, so it vanishes, and all spokes have the same $h_e$.
Hence $\langle x_K\rangle\cap \mathcal H=0$ modulo $\langle x_{C_1}\rangle$. So $\proj V{C_1\cup K}$, contracted at $C_1$ and at all but
one edge of each segment, is $\cut(\mathcal G_{x'})$. Moreover $\layers(\proj V{C_1\cup K})\le i-1$. Indeed, append the layer
$E\setminus(C_1\cup K)$ to an ordered partition of $C_1\cup K$. The earlier layers are tested as before, and the last one,
contracted at $C_1\cup K$, still has the minor on $Q$, because $\langle x_K\rangle$ meets $\mathcal H$ trivially modulo $\langle
x_{C_1}\rangle$. Induction applies to $\proj V{C_1\cup K}$.

\emph{Step 2: small shores.} Let $V_1$ be regular with elements $P\sqcup E(\mathcal G_n)$, $n\ge200$, where contracting $P$ gives
$\cut(\mathcal G_n)$. Orders of cuts do not increase under minors. Take a cut of $V_1$ of order $l\le10$ and color the edges of
$\grid_n$ by their side. If a unit square is mixed, the sum of its edges of either color is the same nonzero vector,
which lies in both spans. Squares whose lower left corners have the same parities are vertex-disjoint, so their vectors
are independent, and at most $4l$ squares are mixed. An unmixed row or column of squares has one color throughout,
and all unmixed rows and columns have the same color, the \emph{majority}, since rows meet columns. At most $(4l)^2$
squares lie in no unmixed row or column, so the other side has at most $64l^2$ edges of $\grid_n$. Designate it
small. Singletons are small, and three small sides do not cover the elements, since $2n(n-1)>3\cdot64\cdot10^2$.

Apply \cref{thm:dist:graphic} with $V_1$ in the role of both spaces, with $t=0$ and $w=11$. It gives $V_2\in\set{V_1,V_1^\perp}$ and disjoint small parts $S_i$ of order at most two. Put $A=\bigoplus_i\sect{V_2}{S_i}$
and let $\mathcal Z$ be the set of elementary vectors of $T=A^\perp$. Then
$x\mapsto(x\cdot z)_{z\in \mathcal Z}$ is a linear map of $V_2$ onto the cut space of a graph $\Gamma_{\mathcal Z}$ with edge set $\mathcal Z$, with kernel $A$. Write $\mathrm{inc}(z)$ for
the incidence vector of $z$ in $\Gamma_{\mathcal Z}$. Then $p(\sum c_zz)=\sum c_z\,\mathrm{inc}(z)$ is a well-defined linear map on $T$:
for a relation $\sum c_zz=0$ and every potential $u$, pick $x\in V_2$ realizing $u$, so that $\sum c_z\,u\cdot
\mathrm{inc}(z)=x\cdot\sum c_zz=0$. The elementary vectors span $T$ (\cref{lem:cliques:words}), and the same computation
gives $\ker p=V_2^\perp$, which lies in $T$ because $A\le V_2$. Complete the parts by singletons.

Let $X$ consist of a set of elements of $P$ whose columns form a basis of $\langle x_P\rangle$ and the edges of the inner
grid on $\set{2,\dots,n-1}^2$. For a cone, $X$ also contains the spokes at the center and at the three side midpoints of a $9\times9$
square deep inside. These four tips are pairwise nonadjacent. We claim that the columns of $X$ in each part are
independent. Let $S$ be a part of order at most two, so its edges of $\grid_n$ are the minority. Two interior vertices
$u,v$ are joined by four internally disjoint paths of $\grid_n$: if they differ in both coordinates, the two monotone
staircase paths around their rectangle and two detours outside it on opposite sides. If they share a row, the row
segment, the two neighboring rows, and a detour around one end. If no path of one color joins $u$ and $v$, every path
contains a color change at a private internal vertex. Let $m_j$ be the minority sum of the $j$-th path. The vectors $m_2+m_1,m_3+m_1,m_4+m_1$ are independent, since each
contains the private change vertices of its own path. They lie in both spans, since $m_j$ plus the majority sum is
$e_u+e_v$. This contradicts order two. As some interior vertex meets no
minority edge, all interior vertices are joined by majority paths. For a cone, four minority spokes at interior tips
would give three independent differences $e_{v_j}+e_{v_1}$ in both spans, so the apex has a majority spoke. Every
retained minority edge therefore has its column in the intersection of the spans, of dimension at most two. Modulo
$\langle x_P\rangle$ a dependent set of at most three retained edges contains a cycle of length at most three, and the
retained graph has no triangles or parallel edges. So at most two retained edges lie in $S$, and they are independent
modulo $\langle x_P\rangle$. With the basis of pins this proves the claim.

\emph{Step 3: the two polarities.} For $Y\subseteq E$ let $T[Y]$ be the vectors of $T$ supported in $Y$. As $A$ is a
direct sum over the parts, so is $T$. Elementary vectors of $T[Y]$ are elementary in $T$, so $p$ sends them to pairs or
zero.

Suppose first $V_2=V_1$. Then $(\proj{V_1}{X})^\perp=\ker p\cap T[X]$, and $T[X]=\bigoplus_iD_i$ with $D_i=T[X\cap S_i]$. By
Step~2 no nonzero vector of $V_1^\perp$ is supported in $X\cap S_i$, so $p$ is injective on $D_i$. Since the columns of
$X\cap S_i$ are independent and $\dim\proj{V_1}{S_i}-\dim\sect{V_1}{S_i}$ is the order, at most two,
the projection of $\sect{V_1}{S_i}$ to $X\cap S_i$ has dimension at least $\abs{X\cap S_i}-2$; $D_i$ annihilates it, so
$\dim D_i\le2$. Realize $D_i$ by a gadget on the positions $X\cap S_i$ with new private vertices, attached to the
vertices of $\Gamma_{\mathcal Z}$. Positions in no vector of $D_i$ are pendant edges. If $\dim D_i=1$, the support of its vector is a path
between the ends of its pair. If $D_i$ has two vectors with disjoint supports, they give two such paths. Otherwise no
support of a nonzero vector contains another (a containment gives disjoint supports by subtraction). So the three nonzero
vectors are elementary, and their pairs, which are distinct and sum to zero, form a triangle $\set{a,b,c}$. Each
position lies in exactly two of the three supports; group it at the common vertex of their two pairs. The three groups
become paths from $a$, $b$, $c$ to a new center, identified with that vertex when its group is empty (at most one is
empty). In every case the edge sets of the gadget that are even at its private vertices are the vectors of $D_i$, and
their odd public vertices form $p$ of the vector. So $(\proj{V_1}{X})^\perp$ is the cycle space of the union $\Gamma$ of the
gadgets, and $\proj{V_1}{X}=\cut(\Gamma)$.

Suppose now $V_2=V_1^\perp$, so $V_1=\ker p$. Then $\proj TX=\F_2^X$, since $T$ splits over the parts and contains $V_1$, whose
columns in each part are independent. Vectors supported outside $X$ are spanned by elementary ones, so $p$ maps them onto
the even sets on each component of a graph whose edges are pairs. Summing coordinates over these components gives a map
$\zeta$ whose kernel is this image. Then $\bar p(w|_X)=\zeta(p(w))$ is well defined on $\F_2^X$, and its kernel is
$\proj{V_1}{X}$: if $\zeta(p(w))=0$, then $p(w)=p(w')$ for a vector $w'$ supported outside $X$, and $w+w'\in V_1$ restricts to
$w|_X$. A lift of a unit vector $e_x$ of least support is elementary, since a smaller vector inside it would give a
smaller lift. So $\bar p(e_x)$ is a pair or zero, and $\proj{V_1}{X}$ is the cycle space of a graph.

For a cone the second case is impossible. The retained graph has a $K_5$ minor. Its branch sets are the apex, the center, and three sets. Each of these is an arc of the boundary of the $9\times9$
square through one tip, extended along the straight segment from
that tip towards the center until it is adjacent to the center. Contracting the pins of $X$ gives $\cut$ of the
retained graph, so $\cut(K_5)$ would be a minor of a cycle space, and the cycle space $\cut(K_5)^\perp$ of $K_5$ would
be a cut space $\cut(\Gamma')$. It has dimension six, and its smallest nonzero vector is a triangle, of weight three. We may take $\Gamma'$ connected without
isolated vertices, so it has seven vertices. As $\Gamma'$ is connected, every vertex star is a nonzero vector,
of weight at least three, and $\Gamma'$ would have at least eleven edges instead of ten.

\emph{Step 4: the grid in the graph.} In the first case contracting the pins of $\Gamma$ gives a graph whose cut space
is that of the inner grid, possibly with spokes, which we delete. In the second case deleting the pins gives a graph
$\Gamma_1$ whose cut space is the cycle space of the inner grid $\Sigma$, of side $n-2$. That cycle space is the cut space of the planar dual $\Sigma^*$. It has a vertex for each of the $(n-3)^2$ unit faces
and one outer vertex joined across each boundary edge.

Let $\Sigma_0$ be $\Sigma$ or $\Sigma^*$ and let $\Gamma_1$ be a graph on the same edges with the same cut space, without isolated
vertices. Its rank is the number of vertices minus the number of components. Let $v$ be an interior vertex of $\Sigma$,
or a face vertex of $\Sigma^*$. Then $\Sigma_0$ and $\Sigma_0-v$ are $2$-connected, so any two edges of either are joined by a chain of cycles in it,
consecutive ones sharing an edge. These cycles are circuits in $\Gamma_1$ too. Hence $\Gamma_1$ is connected, and the
edges of $\Sigma_0-v$ lie in one component of $\Gamma_1$ minus the star of $v$. Deleting the star of $v$ lowers the rank by one, and adding back any one of
its edges restores it. So in $\Gamma_1$ minus these edges there are two components, the second an isolated vertex, and
every edge of the star joins the two. Thus the star of $v$ is the star of a vertex of $\Gamma_1$, distinct stars giving
distinct vertices. So the subgraph of $\Sigma_0$ induced on the interior vertices of $\Sigma$, or on the face vertices
of $\Sigma^*$, is a subgraph of $\Gamma_1$.

In the first case undoing the contractions gives a model of $\grid_{n-4}$ in $\Gamma$ with connected branch sets. As
$n-4\ge2r$, it contains a model of $\wall_r$. In each branch set join the at most three ends of the wall edges at it by
paths of a spanning tree, through their median when there are three. This gives a subdivided wall $H\subseteq\Gamma$,
and $\proj V{E(H)}=\proj{\cut(\Gamma)}{E(H)}=\cut(H)$. For a minor $\cut(\mathrm{cone}_{s_0})$, $s_0=F_k(200+b)$, Step~1 gives $n=200+b$, Step~3 puts us in the first case,
and $n-4\ge2r$; so the theorem holds with $\mathrm{cone}_{s_0}$ in place of $\grid_m$. For $\grid_m$ we delete down to
$\grid_{m_0(k,r)}$, and Step~1 gives $n=q+10$.

In the second case, with $n=q+10$, the graph $\Gamma$ contains the face grid of side $q$ as a subgraph. Contract the
edges of a spanning forest of its component in which every tree has exactly one vertex of this grid, for instance by
breadth-first search from it, and discard the other components. Contraction projects cycle spaces, so a projection of
$V$ is the cycle space of a graph $\Gamma_2$ on $[q]^2$ containing $\grid_q$, with arbitrary further edges.

\emph{Step 5: a plane patch or crossings.} Ignore loops and parallel edges for the moment. The \emph{length} of an
edge is the maximum of its coordinate differences. Mark both ends of every edge of length at least two, and all four
corners of every unit square that carries both diagonals; give these marks length one. A square of vertices is
\emph{internal} if it avoids the boundary of $[q]^2$.

\emph{Case A: some internal $b\times b$ square is unmarked.} Contract its exterior, which is connected, to one vertex.
Up to loops and parallel edges there remain the grid edges of the square, at most one diagonal in each unit square, and
the exterior vertex adjacent to exactly the perimeter. Draw this graph in the plane with the spokes in perimeter order; its faces are squares, split squares and triangles at
the exterior vertex. Its cycle space is the cut space of the dual graph. A parallel edge subdivides its dual edge, as the two new differences sum to the old
one and take all values; a loop adds a pendant edge. The dual has the grid of unit faces, of side $b-1\ge2r$, as a
minor, obtained by contracting dual diagonals and subdividing edges. The construction above gives a subdivided wall $H$
in the dual graph with $\proj V{E(H)}=\cut(H)$.

\emph{Case B: every internal $b\times b$ square has a mark, and some internal $c_R\times c_R$ square has no mark of length
at most $c_R$.} Contract the exterior of the $c_R$-square to a vertex $o$. Inside it lies an $s_0\times s_0$ array of
adjacent disjoint $b\times b$ squares; each has a mark, which is the end of an edge longer than $c_R$, hence adjacent to
$o$. Contracting the $b$-squares gives $\mathrm{cone}_{s_0}$ as a graph minor of $\Gamma_2$.

\emph{Case C: every internal $c_R\times c_R$ square has a mark of length at most $c_R$.} Place $s_0$ rows and $2s_0$ columns of square tiles of side $3c_R+2$, separated by gaps of two lines. They lie below a
free top line and inside margins. This fits because
$2s_0(3c_R+2)+2(2s_0-1)<q-2$. In each tile of an odd column use the straight vertical and horizontal lines through its
central vertex. In each tile of an even column use a mark in its central $c_R$-square; it lies inside the tile, since its edge or square
has length at most $c_R$. Use it to build a north--south path and a
west--east path, disjoint, joined by an edge, inside the tile and with ends away from its corners. Let the mark be an edge $uv$ with $u$ at least two rows below $v$. The north--south path runs down the column of $v$
to $v$, along $uv$, and down the column of $u$. The west--east path is the full row just above $u$, which is adjacent to $u$. A long
edge spanning at least two columns is handled by transposition. For a unit square with both diagonals, the north--south path runs up its left column, along the rising diagonal and
up its right column. The west--east path runs along its upper row from the west, along the falling diagonal and along its lower row to the east. They are
disjoint, and the lower left corner is adjacent to the upper left corner. Link corresponding exits of neighboring tiles
across the gap by straight extensions and a shift along one gap line. These links stay within the rows or columns
spanned by the two tiles and are disjoint, the second gap line separating the shifts of different tiles.

The north--south paths of the even columns, linked vertically and extended along the free top line, form the branch set
of the apex. The crosses of the odd tiles are the branch vertices of a subdivided $\grid_{s_0}$, and the west--east path
through each even tile is added to the branch set immediately to its left. Splitting the remaining links between
neighbors gives connected branch sets, and every grid branch set is adjacent to the apex branch set by the edge inside
the even tile to its right. So $\mathrm{cone}_{s_0}$ is a graph minor of $\Gamma_2$.

In Cases B and C, contraction and deletion in $\Gamma_2$ are deletion and contraction in its cycle space. So a minor of
$V$ is the cycle space of $\mathrm{cone}_{s_0}$, and $V^\perp$ has $\cut(\mathrm{cone}_{s_0})$ as a minor. Since
$\layers(V^\perp)=\layers(V)\le k$, the cone case gives a subdivided wall $H$ with $\proj{V^\perp}{E(H)}=\cut(H)$.
\end{proof}

\section{Proofs for Sections~\ref*{sec:disk} and~\ref*{sec:amalgam}}\label{sec:diskapp}

This appendix contains the longer proofs of \cref{sec:disk,sec:amalgam}. Constants depend only on the parameters
named in each statement.

\subsection{Simultaneous block decompositions}\label{sec:diskapp:blocks}

This subsection proves \cref{lem:disk:blocks}. Throughout, $A$ is the given matrix over the field $\F$, with $n$ rows,
positions $F\supseteq I$ and marks; since $A[\,\cdot\,,I]$ is an identity matrix, $A$ has rank $n$, and a
\emph{basis} is a set of $n$ columns whose submatrix is nonsingular. For a basis $\mathcal B$ and a column $c$, the
\emph{coordinates} of $c$ in $\mathcal B$ are the entries of the unique vector $\alpha\in\F^{\mathcal B}$ with $A[\,\cdot\,,\mathcal B]\alpha=
A[\,\cdot\,,c]$. We use the exchange rule: if $\mathcal B$ is a basis, $P\subseteq \mathcal B$ and $Q$ is a set of $\abs P$ columns
outside $\mathcal B$, then $(\mathcal B\setminus P)\cup Q$ is a basis exactly when the matrix of coordinates in $\mathcal B$ of the columns of $Q$,
restricted to the rows indexed by $P$, is nonsingular.

\begin{proof}[Proof of \cref{lem:disk:blocks}]
The idea is to grow, in each batching, a witness along shortest exchange paths until no further growth is possible; the
columns reachable from each flexible batch then form sets of small connectivity, which bound the rank of the
entries between blocks, and a pivoting step clears those entries. The batchings are then handled one after another.

\emph{Growing a witness in one batching.} Fix a batching. A witness $(Y,\Pi_1,\Pi_2)$ of size $m$ uses $2m$ distinct batches,
which we call \emph{used}; put $\mathcal B_1=Y\cup\Pi_1$ and $\mathcal B_2=Y\cup\Pi_2$. Start with $Y=I$ and $\Pi_1=\Pi_2=\emptyset$.
Form a directed graph $\mathcal D$ whose vertices are the positions, a \emph{sink copy} $x^-$ of every mark $x$ of the
batching in an unused batch, and a \emph{source copy} $x^+$ of every such mark whose batch is flexible. For a position
$c\notin Y$, a mark $x$ as above and $y\in Y$, draw the arcs $c\to y$ and $x^+\to y$ if the coordinate of $c$,
respectively $x$, at $y$ in $\mathcal B_1$ is nonzero, and the arcs $y\to c$ and $y\to x^-$ if it is nonzero in $\mathcal B_2$.
Suppose there is a directed path from a source copy $x^+$ to a sink copy $z^-$ of a mark $z$ in a different batch,
and take a shortest one. Every arc joins $Y$ to a vertex outside $Y$, so the path reads
$x^+,y_1,c_1,y_2,\dots,c_{l-1},y_l,z^-$ with $l\ge1$, $y_j\in Y$ and $c_i\in F\setminus Y$, and it has no repeated
vertex. Put $Y'=(Y\setminus\set{y_1,\dots,y_l})\cup\set{c_1,\dots,c_{l-1}}$, $\Pi_1'=\Pi_1+x$ and $\Pi_2'=\Pi_2+z$.
Minimality of the path excludes shortcuts: the coordinate of $x$ at $y_j$ in $\mathcal B_1$ vanishes for $j\ge2$, that of $c_i$
at $y_j$ in $\mathcal B_1$ vanishes for $j\ge i+2$, that of $c_i$ at $y_j$ in $\mathcal B_2$ vanishes for $j<i$, and that of $z$ at
$y_j$ in $\mathcal B_2$ vanishes for $j<l$. Hence the $\mathcal B_1$-coordinates of $x,c_1,\dots,c_{l-1}$ on the rows $y_1,\dots,y_l$
form a triangular matrix with the nonzero diagonal entries $(y_1,x),(y_2,c_1),\dots,(y_l,c_{l-1})$, and the
$\mathcal B_2$-coordinates of $c_1,\dots,c_{l-1},z$ on these rows form a triangular matrix with the nonzero diagonal entries
$(y_1,c_1),\dots,(y_{l-1},c_{l-1}),(y_l,z)$. By the exchange rule $Y'\cup\Pi_1'$ and $Y'\cup\Pi_2'$ are bases. The
batches of $x$ and $z$ were unused and are distinct, and the batch of $x$ is flexible, so $(Y',\Pi_1',\Pi_2')$ is a
witness of size $m+1$. Since every witness has size at most $k$, after at most $k$ such steps no path of this kind
exists. Let $(Y,\Pi_1,\Pi_2)$ be the final witness, of size $m\le k$, and discard its $2m\le2k$ used batches for this
batching.

\emph{Closed sets.} Let $\mathcal M$ be the set of surviving marks of the batching and $\mathcal C=F\cup\mathcal M$. On
$\mathcal C$ form the directed graph $\mathcal D'$ with the arcs between positions as in $\mathcal D$ (for the final
witness), and, for $x\in\mathcal M$ and $y\in Y$, the arc $x\to y$ if the coordinate of $x$ at $y$ in $\mathcal B_1$ is nonzero
and $y\to x$ if it is nonzero in $\mathcal B_2$. Here every surviving mark receives arcs of both kinds, whether its batch is
flexible or not. A set $X\subseteq\mathcal C$ is \emph{closed} if no arc leaves $X$. Unions and intersections of closed
sets are closed. For a surviving flexible batch $K$ let $S_K$ consist of $K$ and of all positions reachable from $K$
by a directed path all of whose vertices after the first are positions.

\emph{Each $S_K$ is closed.} An arc leaving a position of $S_K$ towards a position, or leaving a mark of $K$, ends in
$S_K$ by definition. The only other possibility is an arc $y\to x$ from a position $y\in S_K$ to a surviving mark $x$
of another batch. The path from $K$ to $y$ followed by this arc corresponds to a path in $\mathcal D$ from a source
copy of a mark of $K$ to the sink copy $x^-$: the arcs at the first mark are those of its source copy, the arcs between
positions are the same in both graphs, and $x$ has a sink copy because its batch is unused. This contradicts the
termination of the growth.

\emph{Connectivity.} For $X\subseteq\mathcal C$ write $\bar X=\mathcal C\setminus X$, $r(X)=\rank A[\,\cdot\,,X]$ and
$\conn(X)=r(X)+r(\bar X)-n$. Then $\conn\ge0$ and $\conn(X)=\conn(\bar X)$, and $\conn$ is submodular, since rank is.
Every closed $X$ has $\conn(X)\le m$. Indeed, for a column $c\in X\setminus Y$, every element $y$ of
$Y$ at which $c$ has a nonzero coordinate in $\mathcal B_1$ carries an arc $c\to y$, so $y\in X$; thus $c$ lies in the span of
$\Pi_1\cup(Y\cap X)$, and $r(X)\le m+\abs{Y\cap X}$. For $c\in\bar X\setminus Y$, every $y\in Y$ at which $c$ has a
nonzero coordinate in $\mathcal B_2$ carries an arc $y\to c$, so $y\in\bar X$ since $X$ is closed; thus $r(\bar X)\le m+\abs{Y
\cap\bar X}$. Adding gives $r(X)+r(\bar X)\le2m+\abs Y=n+m$.

\emph{Blocks.} Let $\mathcal O$ be the union of the sets $S_K\cap S_{K'}$ over pairs of distinct surviving flexible batches.
It is closed and consists of positions, since $S_K$ contains no mark outside $K$. The block of $K$ is $S_K\setminus
\mathcal O$, and the residual block is the rest of $\mathcal C$. Each block of a flexible batch contains all marks of that
batch and no other surviving mark. Let $X$ be a union of blocks of flexible batches and $Z$ the union of the
corresponding sets $S_K$; then $Z$ is closed and $X=Z\cap\bar{\mathcal O}$. By submodularity and nonnegativity,
\[
  \conn(X)\le\conn(Z)+\conn(\bar{\mathcal O})-\conn(Z\cup\bar{\mathcal O})\le\conn(Z)+\conn(\mathcal O)\le2m\le2k .
\]
By symmetry of $\conn$ the same bound holds for a union of blocks containing the residual block.

\emph{Rank between blocks.} Label every column of $\mathcal C$ by its block and every row by the block of its identity
column. Let $X$ be a union of blocks and $\rho_X$ the set of rows labeled in $X$. The columns of $\bar X$ contain the unit
vectors of all rows outside $\rho_X$, which span the kernel of the restriction to $\rho_X$ on the span of $A[\,\cdot\,,\bar X]$; hence $\rank A[\rho_X,\bar X]=r(\bar X)-(n-\abs{\rho_X})$. Since $r(X)\ge\abs{I\cap X}=\abs{\rho_X}$, this is at most
$\conn(X)\le2k$. Every submatrix whose rows and columns carry disjoint sets of labels lies in such an $A[\rho_X,\bar X]$,
so it has rank at most $2k$.

\emph{One block pattern.} We use the following claim. Let $M$ be a matrix whose rows and columns are labeled from a
finite set, and suppose every submatrix whose row labels and column labels form disjoint sets has rank at most $q$.
Then there is a matrix $M_0$ of rank at most $q+4q^2$ such that $M-M_0$ vanishes at every entry whose row and
column carry different labels; moreover, if $M$ already vanishes at all entries whose row and column carry different
labels under a second labeling, then so does $M-M_0$.

To prove the claim, choose rows $\rho$ and columns $C$ with disjoint label sets such that $M[\rho,C]$ is square and
nonsingular, and maximal in the sense that no row and column can be added keeping both properties; then
$\abs C\le q$. Put $S=M[\,\cdot\,,C]M[\rho,C]^{-1}M[\rho,\,\cdot\,]$, of rank at most $q$, and $M'=M-S$; it vanishes on the
rows $\rho$ and the columns $C$. If $M'(i,j)\ne0$ for a row $i$ and a column $j$ with different labels, then the label of
$i$ is a label of $C$ or the label of $j$ is a label of $\rho$: otherwise $\rho+i$ and $C+j$ still have disjoint label sets
and $\det M[\rho+i,C+j]=\det M[\rho,C]\cdot M'(i,j)\ne0$, contradicting maximality. Now, for each of the at most $q$ labels
$\ell$ of $C$, erase the entries of $M'$ in the rows labeled $\ell$ and the columns labeled differently. That
submatrix of $M'$ is the difference of a submatrix of $M$ with disjoint label sets and a submatrix of $S$, so the
erasure has rank at most $2q$. Then, for each of the at most $q$ labels $\ell$ of $\rho$, erase the entries in the columns
labeled $\ell$ and the rows whose label differs from $\ell$ and is not a label of $C$; on these rows the first
erasures did nothing, so again the rank is at most $2q$. All entries with different labels are now zero, at a total
rank cost of at most $q+4q^2$. For the last assertion, group the rows and columns by the second labeling. Since $M$
vanishes between different groups, so does $M[\rho,C]$, and nonsingularity forces each group to contain equally many rows
of $\rho$ and columns of $C$, with a nonsingular diagonal block. Hence $M[\rho,C]^{-1}$ also vanishes between different
groups, and so do $S$ and $M'$; the erasures only create zeros.

\emph{Combining the batchings.} For each batching, fix its discards and blocks as above, computed in the original matrix $A$.
Group the columns of $A$ by the set of batchings in which they are a position or a surviving mark (positions belong to
every batching); there are at most $2^t$ groups. In a group with batchings $j_1<\dots<j_u$, apply the claim successively for
the labelings of the batchings $j_1,\dots,j_u$ to the current submatrix on the columns of the group. Before the $i$-th
application the group has been changed by a matrix of rank at most $h_{i-1}$, so every submatrix with disjoint label
sets has rank at most $q_{i-1}=2k+h_{i-1}$. The application costs at most $q_{i-1}+4q_{i-1}^2$, which gives the
recursion for $h_i$, and by the last assertion of the claim it keeps the zero patterns of the earlier batchings. The
changes of the different groups occupy disjoint columns, so their sum has rank at most $2^th_t$, since $h$ is
nondecreasing. Finally set the change to zero on the columns $I$. This does not increase its rank, and the columns of
$I$ satisfy every block pattern, because the only nonzero entry of an identity column lies in the row assigned to its
own block.
\end{proof}

\subsection{Connected sets at marked clusters}\label{sec:diskapp:clusters}

This subsection proves \cref{lem:disk:clusters}. The proof draws a planar picture in a square with integer points for
the clusters, approximates it in a fine square grid, and lifts the approximation to $\grid_n$ by contracting rectangular
cells. Only finitely many combinatorial configurations occur for a given $c_{\mathrm{num}}$, which is why $c_{\mathrm{gap}}$ and $c_{\mathrm{dep}}$ can be
chosen at the end.

\begin{proof}[Proof of \cref{lem:disk:clusters}]
Write the vertices of $\grid_n$ as $(x,y)\in[n]^2$; the depth of $(x,y)$ is $\min(x-1,y-1,n-x,n-y)$. Let $g_1,g_2\le
c_{\mathrm{num}}$ be the numbers of groups of first and second coordinates of $\Pi$, numbered increasingly, and call a pair $(i,j)$
\emph{occupied} if its cluster is nonempty. Each group consists of at most $c_{\mathrm{num}}$ values.

\emph{Cells.} For an integer $t\ge1$ let $\Gamma_t$ be the square grid with vertex set $\set{0,1,\dots,t(g_1+1)}\times
\set{0,1,\dots,t(g_2+1)}$, which we identify with the points $(a/t,b/t)$ of the square $Q=[0,g_1+1]\times[0,g_2+1]$.
A \emph{cell partition with factor $t$} consists of partitions of $[n]$ into consecutive nonempty intervals
$I_0,\dots,I_{t(g_1+1)}$ and $J_0,\dots,J_{t(g_2+1)}$; the \emph{cell} of a vertex $(a,b)$ of $\Gamma_t$ is the
rectangle $I_a\times J_b$ of $\grid_n$. Cells are connected, and the cells of adjacent vertices of $\Gamma_t$ are joined
by grid edges, so a connected set of vertices of $\Gamma_t$ lifts to a connected union of cells, disjoint sets lift to
disjoint sets, and an edge of $\Gamma_t$ between two sets lifts to a grid edge between their lifts. If the $i$-th group
of first coordinates lies in $I_{ti}$ and the $j$-th group of second coordinates lies in $J_{tj}$ for all $i,j$, then
every cluster lies in the cell of $(ti,tj)$, its \emph{site cell}, and no other cell contains a point of $\Pi$. Such a
partition exists if $c_{\mathrm{gap}}\ge t$ and $c_{\mathrm{dep}}\ge t$: between two consecutive groups there are at least $c_{\mathrm{gap}}$ integers, which
suffice for the $t-1$ intervals in between, and before the first and after the last group there are at least $c_{\mathrm{dep}}$
integers, since $\Pi$ has depth at least $c_{\mathrm{dep}}$.

\emph{The data.} The construction below depends only on the following data: $g_1$, $g_2$, the set of occupied
pairs, the graph $\Sigma$ up to isomorphism, the assignment, and for each cluster assigned to an edge $uw$ an axis on
which its two points differ together with the sign $d\in\set{\pm1}$ such that the point prescribed for $u$ has the
smaller coordinate times $d$. We write $d$ also for the corresponding signed unit vector. As $c_{\mathrm{num}}$ bounds all sizes, there
are finitely many data. For each of them we find a $t$ and a model in $\Gamma_t$; then any $c_{\mathrm{gap}},c_{\mathrm{dep}}\ge4$ larger than all these
$t$ work.

\emph{A drawing with prescribed sites.} The \emph{sites} are the vertices of $\Sigma$ with an assigned cluster, one
point on each edge with an assigned cluster, and one \emph{obstacle} point for each forbidden cluster; the
\emph{target} of a site is the integer point $(i,j)$ of its cluster. We claim that $\Sigma$ has a polygonal drawing in
the interior of $Q$ in which every vertex site and every edge site lies at its target, the edge through an edge site
is, near the target, a straight segment in the direction $d$ from the side of $u$ to the side of $w$, and no other point
of the drawing is an occupied integer point.

Start with a polygonal drawing of $\Sigma$, scaled into the square $(\frac14,\frac34)^2$, which contains no integer
point. Choose each edge site in the interior of a straight piece of its edge, and the obstacles off the drawing. First
fix the directions. Let $m$ be an edge site on an edge $uw$ whose straight piece through $m$ has direction $f$ from the
side of $u$ to the side of $w$, and take a disk of radius $\varepsilon_0$ about $m$ that meets the drawing only in a
diameter of that piece and contains no other site. If $d\ne-f$, replace the diameter by the polygonal arc through
$m-\varepsilon_0f$, $m-\varepsilon_1d$, $m+\varepsilon_1d$ and $m+\varepsilon_0f$, with $0<\varepsilon_1<\varepsilon_0$. Its two outer
segments are point reflections of each other through $m$ and neither contains $m$, so they are disjoint, and each meets the line through $m$ in direction $d$
only at its endpoint unless $f=d$, in which case nothing changes. If $d=-f$, do this first for a direction perpendicular
to $f$ and then, in a smaller disk, for $d$.

Next move the sites to their targets. For a point $z$, a real $\rho>0$ and a vector $v$ of length less than $\rho/10$,
let $S_{\mathrm{out}}=z+[-\rho,\rho]^2$ and $S_{\mathrm{in}}=z+[-\rho/2,\rho/2]^2$. Cut the region between them into
four trapezoids and each trapezoid into two triangles by a diagonal, and map each triangle affinely onto the
corresponding triangle with the inner vertices translated by $v$. For $\abs v<\rho/10$ the image triangles are
nondegenerate with the same orientation, so this defines a piecewise linear homeomorphism of the plane that is the
identity outside $S_{\mathrm{out}}$ and the translation by $v$ on $S_{\mathrm{in}}$. Such maps send polygonal drawings
to polygonal drawings and keep straight pieces straight, in the same direction, inside $S_{\mathrm{in}}$. Move the
sites one at a time. When a site is moved, the other sites lie at their targets or in $(\frac14,\frac34)^2$, so its
target is free. Join the site to its target by a path of two segments inside $Q$ avoiding the other sites (choose the
middle point off the finitely many lines through the site or the target and another site). Let $\rho$ be less than half
the distance of this path to the other sites and to $\partial Q$, and follow the path by finitely many steps of length
less than $\rho/10$, each realized by the map above centered at the current position of the site. Every step fixes the
other sites and a neighborhood of each of them, and translates a neighborhood of the moving site. After all moves the
drawing has the claimed properties: every occupied integer point is the target of a site, and a homeomorphism keeps a
site that was off the drawing, or on it only as a vertex or an interior point of one edge, in the same position
relative to the drawing.

\emph{Approximation.} Fix such a drawing. Choose a rational $\tau\in(0,\frac14)$ such that the closed squares $S_v$
of half-side $\tau$ about the vertices $v$ of $\Sigma$ and $S_m$ about the edge sites $m$ are pairwise disjoint, none
of them contains an occupied integer point other than the target of its own site, each $S_v$ meets the drawing only in initial straight segments of the edges at $v$, and each $S_m$ meets it only in a
straight segment through $m$ in direction $d$. Let $S'_v,S'_m$ be the concentric squares of half-side $\tau/2$. The
part of the drawing outside the open squares $S'_v,S'_m$ consists of finitely many arcs, the \emph{pieces}: one for
each edge without a site, and two, the $u$-piece and the $w$-piece, for each edge $uw$ with a site $m$, which end at
$m-\frac\tau2d$ and $m+\frac\tau2d$. Let $\eta>0$ be smaller than the distance between any two disjoint sets among
the pieces, the two halves $[m-\frac\tau2d,m]$ and $[m,m+\frac\tau2d]$ of the central segments, the squares $S_v$,
the occupied integer points and $\partial Q$. Take $t$ with $10/t<\eta$ and $10/t<\tau$, and with $t\tau/2$ an
integer.

Let $\mathcal S_v$ be the set of vertices of $\Gamma_t$ in $S_v$; it is connected, and it contains the target of $v$ if $v$
is a site, and no other occupied integer point. Approximate a piece from $a$ to $b$ by sampling it at consecutive
distances less than $1/t$, starting at $a$ and ending at $b$, rounding every sample to a nearest vertex of $\Gamma_t$,
and joining consecutive roundings, which differ by at most two steps in each coordinate, by monotone staircases. The
resulting walk stays within distance $3/t$ of the piece. For an edge $uw$ with a site $m$, the \emph{central run} is
the straight path of $\Gamma_t$ from $m-\frac\tau2d$ to $m+\frac\tau2d$; its ends are vertices of $\Gamma_t$
because $m$ is an integer point and $t\tau/2$ is an integer. For every edge $uw$ concatenate the walks of its pieces,
with the central run in the middle if there is a site. The walk starts within $3/t$ of $\partial S'_u$, hence in
$\mathcal S_u$, and ends in $\mathcal S_w$; keep the part from its last vertex in $\mathcal S_u$ to the next vertex in $\mathcal S_w$ and
erase its loops, obtaining a path $P_{uw}$ from $\mathcal S_u$ to $\mathcal S_w$ with no inner vertex in $\mathcal S_u\cup\mathcal S_w$.
Since $\eta>6/t$, walks of disjoint pieces are disjoint, and a walk meets $\mathcal S_x$ only if $x$ is an end of its edge.
For an edge with a site $m$, the vertices $m-d/t,m,m+d/t$ lie at distance more than $3/t$ from both pieces of the edge,
so no walk visits them, and no vertex is visited both before $m-d/t$ and after $m+d/t$, because the $u$-piece and the
$u$-half of the central run are far from the $w$-piece and the $w$-half. Hence loop erasure keeps $m-d/t,m,m+d/t$ as
consecutive vertices of $P_{uw}$. The paths of different edges are disjoint, and they avoid all occupied integer points
other than the sites of their own edges.

Add the inner vertices of $P_{uw}$ to $\mathcal S_u$ if $uw$ has no site; if it has a site $m$, add those before $m$ to
$\mathcal S_u$ and those after $m$ to $\mathcal S_w$. The sets $\mathcal S_v$ remain disjoint and connected; for an edge without a site
an edge of $\Gamma_t$ joins $\mathcal S_u$ and $\mathcal S_w$; for an edge with a site $m$ the vertex $m$ lies in no set, and
$m-d/t\in\mathcal S_u$, $m+d/t\in\mathcal S_w$.

\emph{Lifting.} Take a cell partition with factor $t$ and lift each $\mathcal S_v$ to the union $X_v$ of its cells. For an
edge $uw$ with a site $m$, the cell of $m$ is the site cell of its cluster, which contains exactly the two points of the
cluster. They differ in the coordinate of the axis of $d$, so a line perpendicular to $d$ between them cuts the cell
into two rectangles. By the choice of $d$, the rectangle on the side of $m-d/t$ contains the point prescribed for
$u$. Add that rectangle to $X_u$ and the other to $X_w$. The first rectangle contains the whole side of the cell facing
the cell of $m-d/t$, so $X_u$ stays connected, likewise $X_w$, and a grid edge crosses the cut. The sets $X_v$ are
disjoint and connected, joined by a grid edge for every edge of $\Sigma$. The only site cells they meet are those of
the assigned clusters, each in the prescribed way, and all other cells contain no point of $\Pi$; in particular the
forbidden points are avoided.
\end{proof}

\subsection{Sparse readings at separated vertices}\label{sec:diskapp:sparse}

This subsection proves \cref{lem:disk:sparse} in the general form stated there. Throughout, $\F$ is a field and
$\grid_n$ carries an arbitrary orientation; a \emph{minor} of a space $V\le\F^E$ is a space $\proj{(\sect V{E\setminus
P})}X$ with $P,X\subseteq E$ disjoint, and minors of minors are minors, because pinning elements after a projection
gives the same space as pinning them before it. For $\Pi\subseteq V(\grid_n)$ and a set $C\subseteq\Pi$, rows of $A$
are \emph{independent on $C$} if their restrictions to the columns $C$ are linearly independent. The ratio set
$\mathcal S$ of $X_A$ is the set of scalars $\pm x_i/x_j$ of hypothesis~(a); it is closed under negation, and the ratio set
of every minor of $X_A$ is contained in it. Write $t=p+4b$.

\emph{Distance under minors.} Over any field, if $V,V'\le\F^E$ and $V_P\le\F^E$ is the space of vectors vanishing on a
set $P$, then $\dim(V\cap V_P)-\dim(V\cap V'\cap V_P)\le\dim V-\dim(V\cap V')$, and for a coordinate projection $\pi$ the
image $\pi(V\cap V')\le\pi(V)\cap\pi(V')$ satisfies $\dim\pi(V)-\dim\pi(V\cap V')\le\dim V-\dim(V\cap V')$. Hence applying
the same pinnings and projections to two spaces does not increase their distance.

\begin{proof}[Proof of the last assertion of \cref{lem:disk:sparse}]
Let $X$ be within distance $b$ of a space $V$ that has no minor equal, up to relabeling, to the gradient space of
$K_p$ in any orientation, and suppose that some minor of $X$ equals, up to relabeling, the gradient space $\nabla_{K_t}\le
\F^{E(K_t)}$ of an orientation of $K_t$. Applying the same pinnings and projections to $V$ gives a space $Q$ on
$E(K_t)$ with $\dist(Q,\nabla_{K_t})\le b$. For a triangle $\tau$ of $K_t$ let $\tau^*$ be the functional on $\F^{E(K_t)}$
that adds the coordinates of the three edges of $\tau$ with the signs making it vanish on gradients. A vector $w$ is a
gradient exactly when $\tau^*(w)=0$ for every triangle $\tau$: fixing a vertex $o$, the potential with $a_o=0$ and
$a_x$ read from the edge $ox$ has gradient $w$ by the triangle equations through $o$. The common kernel of the
restrictions of all $\tau^*$ to $Q$ is $Q\cap \nabla_{K_t}$, of codimension at most $b$ in $Q$, so at most $b$ triangles
$\tau_1,\dots,\tau_r$ have restrictions spanning all of them. Let $Z$ be the set of their at most $3b$ vertices, pin
their edges in $Q$, and project onto the edges of $K_t-Z$. Every vector of $Q$ vanishing on these edges satisfies all
triangle equations, so it is a gradient, and the result $Q'$ lies in the gradient space $\nabla_{K_t-Z}$ of $K_t-Z$. Conversely,
$Q\cap \nabla_{K_t}$ has codimension at most $b$ in $\nabla_{K_t}$, so the potentials $a$ on $Y=V(K_t)\setminus Z$ whose extension by
zero has its gradient in $Q$ form a subspace $\mathcal P\le\F^Y$ of codimension at most $b$; that gradient vanishes on
the edges inside $Z$, so $\nabla a\in Q'$ for all $a\in\mathcal P$. Let $\mathcal K\le\F^Y$ be the annihilator of
$\mathcal P$, of dimension at most $b$, and choose $Z'\subseteq Y$ with $\abs{Z'}=\dim\mathcal K$ such that restriction
to the coordinates $Z'$ is injective on $\mathcal K$ (the pivot columns of a basis in echelon form). Put $Y'=Y\setminus
Z'$. The restriction of $\mathcal P$ to $Y'$ is all of $\F^{Y'}$, since a nonzero functional on $\F^{Y'}$ vanishing
on it would be a nonzero element of $\mathcal K$ vanishing on $Z'$. Hence projecting $Q'$ onto the edges of $K_{Y'}$
gives exactly the gradient space of the induced orientation of $K_{Y'}$, and $\abs{Y'}\ge t-4b=p$. Projecting onto the
edges of $p$ of these vertices gives a minor of $Q$, hence of $V$, equal to the gradient space of an orientation of
$K_p$, a contradiction.
\end{proof}

By this assertion, $X_A$ and all its minors have no minor equal to the gradient space of $K_t$ in any orientation;
only this and hypothesis~(a) are used below.

\begin{lemma}[Extraction]\label{lem:diskapp:extract}
For integers $\omega\ge2$ and $s\ge1$ there is $r_1=r_1(\omega,s)$ as follows. Let $M$ be a matrix over a field with
entries in a set of at most $\omega$ scalars and at least $r_1$ pairwise distinct rows. Then there are $s$ rows
$\rho_1,\dots,\rho_s$, disjoint pairs of columns $\set{c_1,c'_1},\dots,\set{c_s,c'_s}$ and a scalar $\eta\ne0$ such
that $M[\rho_l,c_j]-M[\rho_l,c'_j]$ equals $\eta$ for $l=j$ and $0$ for $l\ne j$.
\end{lemma}

\begin{proof}
Let $\mathcal S_0$ be the set of entries. Put $\mathcal R_0$ for the set of all rows. While $\abs{\mathcal R_{j-1}}\ge2$, choose a column
$e_j$ that is not constant on $\mathcal R_{j-1}$, let $\mathcal R_j$ be a largest set of rows of $\mathcal R_{j-1}$ with a common value $v_j$ at
$e_j$, and set aside a row $\sigma_j\in \mathcal R_{j-1}\setminus \mathcal R_j$, whose entry $w_j$ at $e_j$ differs from $v_j$. Then
$\abs{\mathcal R_j}\ge\abs{\mathcal R_{j-1}}/\omega$, so the process runs for at least $q$ steps if $r_1\ge2\omega^{q}$. The columns
$e_j$ are distinct, since the columns chosen earlier are constant on $\mathcal R_{j-1}$, and for $i>j$ the row $\sigma_i$ lies
in $\mathcal R_j$, so $M[\sigma_i,e_j]=v_j$. By the pigeonhole principle at least $q/\omega^2$ indices share one pair
$(w_j,v_j)=(w,v)$. Color each pair $j<i$ of these indices by $M[\sigma_j,e_i]\in\mathcal S_0$; by Ramsey's theorem
\cite[Theorem~B]{Ramsey}, for $q$ large there is a homogeneous set of $2s$ indices $j_1<\dots<j_{2s}$, with value $u$.
On the rows $\sigma_{j_1},\dots,\sigma_{j_{2s}}$ and columns $e_{j_1},\dots,e_{j_{2s}}$ the matrix has $w$ on the
diagonal, $u$ above it and $v$ below it. The difference of the columns $e_{j_{2l-1}}$ and $e_{j_{2l}}$ is zero on the
rows $\sigma_{j_i}$ with $i<2l-1$ or $i>2l$, and equals $v-w\ne0$ on the row $\sigma_{j_{2l}}$. Take
$\rho_l=\sigma_{j_{2l}}$, $c_l=e_{j_{2l-1}}$, $c'_l=e_{j_{2l}}$ and $\eta=v-w$.
\end{proof}

If at least $r_1(\omega,r_1(\omega,s))$ rows are independent on each of two disjoint column sets $C_1,C_2$ and all
entries lie in a set of $\omega$ scalars, then the conclusion holds simultaneously for $C_1$ and $C_2$ on the same $s$
rows: apply the lemma to $C_1$ with $r_1(\omega,s)$ in place of $s$, then to the selected rows on $C_2$ (independent
rows are distinct), and keep from the first application the pairs whose rows survive the second.

\begin{lemma}[Switching sites]\label{lem:diskapp:switch}
For every $h\ge1$ there is $c_{\mathrm{sw}}\ge1$ as follows. Let $\Sigma_0$ be a set of at most $h$ vertices of $\grid_n$ of depth
at least $c_{\mathrm{sw}}$ and at pairwise distance at least $c_{\mathrm{sw}}$, and $\vartheta\colon\Sigma_0\to[\ell]$ a surjective assignment of
the sites to \emph{branches}. Then $V(\grid_n)\setminus\Sigma_0$ has a partition into sets $B_0,B_1,\dots,B_\ell$ such
that for every $\Sigma\subseteq\Sigma_0$ the sets $B_0\cup\Sigma$ (the \emph{ground}) and $B_j\cup(\vartheta^{-1}(j)\setminus
\Sigma)$ for $j\in[\ell]$ are connected, and each of the latter is joined by a grid edge to the ground.
\end{lemma}

\begin{proof}
Let $c_{\mathrm{gap}},c_{\mathrm{dep}}$ be the constants of \cref{lem:disk:clusters} for $c_{\mathrm{num}}=4h+2$, choose $w\ge\max(4,c_{\mathrm{gap}}+2,
c_{\mathrm{dep}}+1)$, put $M=(h+2)w$ and $c_{\mathrm{sw}}=10(h+1)M$.

\emph{An auxiliary partition.} Let $\Gamma=\grid_M$, let $\Sigma_1$ be a set of at most $h$ points $(iw,jw)$ with
$i,j\in[h]$, and $\vartheta_1\colon\Sigma_1\to[\ell]$ surjective. In $\Gamma$ mark each point of $\Sigma_1$ together
with its right neighbor $(iw+1,jw)$. The marked points have depth at least $c_{\mathrm{dep}}$ and $M\ge2c_{\mathrm{dep}}+1$; the first
coordinates $iw,iw+1$ form one group for each $i$, and the second coordinates one group for each $j$, so the clusters
are exactly these pairs. Let $\Psi$ be the plane graph with a vertex $g$, vertices $\vartheta'_1,\dots,\vartheta'_\ell$, and
for each $\sigma\in\Sigma_1$ a path $g,m_\sigma,\vartheta'_{\vartheta_1(\sigma)}$ of two edges; it is simple and planar and has at most $c_{\mathrm{num}}$ vertices and
edges. Assign the pair of $\sigma$ to the edge $gm_\sigma$, with the right neighbor at $g$ and $\sigma$ at
$m_\sigma$. \Cref{lem:disk:clusters} gives disjoint connected sets for the vertices of $\Psi$. Merge the set of
each $m_\sigma$ into the set of $\vartheta'_{\vartheta_1(\sigma)}$ and then add the remaining vertices of $\Gamma$ one at a time
to an adjacent set. The result is a partition of $V(\Gamma)$ into connected sets, the ground and $\ell$ branches,
with every point of $\Sigma_1$ in its branch and its right neighbor in the ground.

\emph{Lifting.} Group the first coordinates of $\Sigma_0$ increasingly, starting a new group at every gap larger than
$2M$, and likewise the second coordinates. A group spans less than $2hM<c_{\mathrm{sw}}$, so distinct sites lie in distinct
products of groups; let $\Sigma_1$ consist of the points $(iw,jw)$ for the sites with first group $i$ and second
group $j$, with the induced assignment. Partition $[n]$ into $M$ consecutive nonempty intervals $I_1,\dots,I_M$ such
that $I_{iw}$ contains the $i$-th group of first coordinates and the two integers on each side of it; this is possible
because consecutive groups are more than $2M$ apart and there are at least $c_{\mathrm{sw}}$ integers before the first and after
the last group. Do the same for the second axis with intervals $J_1,\dots,J_M$. The \emph{cell} of $(x,y)\in
V(\Gamma)$ is $I_x\times J_y$; each site lies in the cell of its point and at distance at least two from the
sides of that cell, and no other cell contains a site. Lift each part of the auxiliary partition to the union of its
cells. For each site $\sigma=(x_\sigma,y_\sigma)$, move the \emph{slit} $\set{(x,y_\sigma):x_\sigma<x\le\max
I_{iw}}$ of its cell to the ground, and remove $\sigma$ from its branch. Let $B_0,\dots,B_\ell$ be the resulting
sets.

\emph{Switching.} Fix $\Sigma\subseteq\Sigma_0$. Each slit is joined to the cell of the right neighbor, which belongs
to the ground, and a site in $\Sigma$ is joined to its slit, so the ground is connected. The cell of a site minus its
slit, and minus the site if it lies in $\Sigma$, is connected around the left end of the slit. It keeps its
contacts with all four neighboring cells, because the slit leaves at least two rows on each side and the part of the
site's row left of the site, so the branches stay connected. A site outside $\Sigma$ is joined to its left neighbor
in its branch, and each branch contains a site, whose remaining cell is adjacent to its slit in the ground.
\end{proof}

\begin{proof}[Proof of \cref{lem:disk:sparse}]
The constants are chosen in this order. Let $\ell$ be so large that coloring the triples of an $\ell$-set with
$\omega^3$ colors and then the pairs of a homogeneous set with $\omega^2$ colors leaves a set of $2t$ elements
homogeneous for both \cite[Theorem~B]{Ramsey}. Put $s=\binom\ell2$, $r_0=r_1(\omega,r_1(\omega,s))$, $h=\max(\omega,
4s)$ and $c_{\mathrm{sw}}$ as in \cref{lem:diskapp:switch} for $h$. Put $k_0=3r_0$, $m=8k_0+2$, $c_{\mathrm{sep}}=4c_{\mathrm{sw}}+20$ and
$k=\max(\omega k_0,\,r_0+4c_{\mathrm{sw}}(m+10))$.

\emph{Every entry of $A$ lies in $\mathcal S$.} Fix a vertex $v$ and pin all edges not incident with $v$. The graph
$\grid_n-v$ is connected, so the remaining potentials are constant off $v$, and since the rows of $A$ sum to zero the
pinned space is spanned by the vector with entries $\pm1$ on the edges at $v$ and $A[\,\cdot\,,v]$ on the row elements.
This is a one-dimensional minor, so $\pm A[\rho,v]\in\mathcal S$ for every row $\rho$.

\emph{Branch potentials.} Given connected sets partitioning $V(\grid_n)$, a ground and branches, each branch joined
by an edge to the ground, pin every edge inside a part. The potentials become constant on parts; since the rows of $A$
sum to zero we may measure them from the ground, and the remaining space is parametrized by one potential $\phi_j$ per
branch $B_j$, reading $\rho$ having coefficient $\sum_{v\in B_j}A[\rho,v]$ on $\phi_j$. Every such coefficient lies in
$\mathcal S$: pin in addition one contact edge between the ground and each other branch, and the space becomes the
one-dimensional space of the vector with $\pm1$ on the edges leaving $B_j$ and these coefficients on the readings.

\emph{The interior bound.} Let $\Pi$ have depth at least $c_{\mathrm{sw}}$ and pairwise distances at least $c_{\mathrm{sw}}$, and let
$C_1,C_2\subseteq\Pi$ be disjoint. We claim that fewer than $r_0$ rows of $A$ are independent on both $C_1$ and $C_2$.
Suppose otherwise. By \cref{lem:diskapp:extract}, applied to both sets on the same rows, there are $s$ rows, indexed
as $\rho_{ij}$ by the pairs $i<j$ of $[\ell]$, pairs $\set{c_{ij},c'_{ij}}\subseteq C_1$ and $\set{d_{ij},
d'_{ij}}\subseteq C_2$, all disjoint, and scalars $\eta_1,\eta_2\ne0$ such that $A[\rho,c_{ij}]-A[\rho,c'_{ij}]$ is
$\eta_1$ for $\rho=\rho_{ij}$ and $0$ for the other selected rows, and likewise for $d_{ij},d'_{ij}$ with $\eta_2$.
Apply \cref{lem:diskapp:switch} to the $4s$ sites, assigning $c_{ij},c'_{ij}$ to branch $i$ and $d_{ij},d'_{ij}$ to
branch $j$, and consider only the choices $\Sigma$ containing exactly one site of each pair. By the extraction, the
choice in the pair of $\rho_{ij}$ changes no coefficient of the other selected readings. Hence the coefficient row of
$\rho_{ij}$ on $(\phi_1,\dots,\phi_\ell)$ is
\[
  z_{ij}+x_{ij}\eta_1e_i+y_{ij}\eta_2e_j,\qquad x_{ij},y_{ij}\in\set{0,1}\ \text{independent switches},
\]
with $z_{ij}$ independent of all choices, and all entries for all choices lie in $\mathcal S$. Color each triple $i<j<j'$
by $(z_{ij}(j'),z_{ij'}(j),z_{jj'}(i))$ and each pair $i<j$ by $(z_{ij}(i),z_{ij}(j))$, and take $2t$ indices homogeneous
for both colorings. On them $z_{ij}(j')$ is $\gamma_1$, $\gamma_2$ or $\gamma_3$ according as $j'>j$, $i<j'<j$ or $j'<i$,
and $z_{ij}(i)=\zeta_1$, $z_{ij}(j)=\zeta_2$. Pin a contact edge of every other branch, so that its potential vanishes,
let $l_1<\dots<l_t$ be the first $t$ and $l'_1<\dots<l'_t$ the last $t$ of these indices, and keep only the readings
$\rho_{l_al'_{a'}}$, choosing $x_{l_al'_{a'}}=x_a$ depending only on $a$ and $y_{l_al'_{a'}}=y_{a'}$ only on $a'$. The
coefficient row of $\rho_{l_al'_{a'}}$ is $(\alpha_a,\alpha'_{a'})$ on $(\phi_{l_1},\dots,\phi_{l_t};\phi_{l'_1},\dots,
\phi_{l'_t})$, where $\alpha_a$ has entries $\gamma_3$ before position $a$, $\zeta_1+x_a\eta_1$ at $a$ and $\gamma_2$
after it, and $\alpha'_{a'}$ has entries $\gamma_2$ before $a'$, $\zeta_2+y_{a'}\eta_2$ at $a'$ and $\gamma_1$ after it.
Choose $x_1,x_2,\dots$ in turn so that every leading principal minor of the matrix $\mathcal L$ with rows $\alpha_a$ is
nonzero: the $a$-th one is affine in $x_a$ with $\eta_1$ times the previous one as coefficient, which is nonzero since
$\eta_1\ne0$, so one of the two values works. Do the same, with $\eta_2$, for the matrix $\mathrm P$ with rows
$\alpha'_{a'}$. Projecting onto the $t^2$ kept readings gives the space of vectors $(\alpha_a\cdot u+\alpha'_{a'}\cdot
u')_{a,a'}$, and substituting the independent potentials $\mathcal Lu$ and $-\mathrm Pu'$ shows that it is the gradient
space of an orientation of $K_{t,t}$. Pinning the readings $\rho_{l_al'_a}$ identifies the $a$-th vertices of the two
sides, and projecting onto one reading of each remaining pair $\set{\rho_{l_al'_{a'}},\rho_{l_{a'}l'_a}}$ leaves the gradient
space of an orientation of $K_t$, a minor of $X_A$. This contradiction proves the claim.

\emph{Part (1).} Let $\Pi$ have depth at least $c_{\mathrm{sw}}$ and pairwise distances at least $c_{\mathrm{sw}}$; this covers the sets of
part~(1), since $c_{\mathrm{sep}}\ge c_{\mathrm{sw}}$. By the claim, the largest
row set $I$ with disjoint column sets $C_1,C_2\subseteq\Pi$ for which $A[I,C_1]$ and $A[I,C_2]$ are square and
nonsingular has fewer than $r_0$ rows, so \cref{lem:disk:witness} with $q=2$ gives a matrix $B$ with at most one
nonzero entry in each row and $\rank(A[\,\cdot\,,\Pi]-B)<3r_0=k_0$.

\emph{Characteristic zero.} Suppose $\F$ has characteristic zero. Then every row has fewer than $\omega$ nonzero
entries on $\Pi$. Indeed, if $A[\rho,\sigma_i]\ne0$ for $\omega$ sites $\sigma_1,\dots,\sigma_\omega$, apply
\cref{lem:diskapp:switch} to them with a single branch. The coefficient of $\rho$ on the branch potential ranges over
the sums $z+\sum_{i\in J}A[\rho,\sigma_i]$ for $J\subseteq[\omega]$, and the sets $S_j$ of these sums with $J\subseteq
[j]$ satisfy $S_j=S_{j-1}\cup(S_{j-1}+A[\rho,\sigma_j])$; in characteristic zero a finite nonempty set is not mapped
into itself by a nonzero translation, so $\abs{S_\omega}\ge\omega+1$, while all these sums lie in $\mathcal S$. Hence every
row of the difference $B-A[\,\cdot\,,\Pi]$ has at most $\omega$ nonzero entries. A row basis of this difference has at most $k_0$ rows,
whose supports cover a set $C^*$ of at most $\omega k_0\le k$ columns, and every row of the difference, a combination of
the rows of this basis, is supported in $C^*$.
So $B$ agrees with $A[\,\cdot\,,\Pi]$ outside $C^*$, and zeroing the columns $C^*$ leaves every row with at most one
nonzero entry.

\emph{Part (2).} Let $\Pi=S\sqcup S'$ with pairwise distances at least $c_{\mathrm{sep}}$ and $S$ of depth at least $c_{\mathrm{sep}}$, and let
$\mathcal R$ be a largest set of rows independent on both $S$ and $S'$. Choose $C\subseteq S$ and $C'\subseteq S'$
with $A[\mathcal R,C]$ and $A[\mathcal R,C']$ square and nonsingular. Fewer than $r_0$ sites of $C'$ have depth at least
$c_{\mathrm{sw}}$: otherwise choose $r_0$ of them and $r_0$ rows of $\mathcal R$ nonsingular on them, which are also independent on
$S$, contradicting the claim. Suppose $\abs{\mathcal R}>r_0+4c_{\mathrm{sw}}(m+10)$. There are $4c_{\mathrm{sw}}$ choices of a side and a
depth $d<c_{\mathrm{sw}}$, and along one side at most ten sites lie within five columns of either end, by separation. Hence some
$m$ sites $\sigma_1,\dots,\sigma_m$ of $C'$ lie at a common depth $d<c_{\mathrm{sw}}$ along one side, by symmetry the top, at
least five columns from both ends; order them from left to right, and let $c_i$ be the column of $\sigma_i$, so
$\sigma_i=(c_i,d+1)$ and $c_{i+1}-c_i\ge c_{\mathrm{sep}}$. Choose $m$ rows $\mathcal R_m\subseteq\mathcal R$ with
$\mathcal B=A[\mathcal R_m,\set{\sigma_1,\dots,\sigma_m}]$ nonsingular and $m$ columns $C_m\subseteq S$ with
$A_0=A[\mathcal R_m,C_m]$ nonsingular.

Let $Q_{\mathrm{in}}$ be the square of vertices of depth at least $d+3$ and $o$ its upper left corner. For $i\le m$
let strip $i$ consist of the vertices in rows $1,\dots,d+1$ and columns $c_i,\dots,c_{i+1}-1$, where $c_{m+1}=n-1$.
All other vertices, those of $Q_{\mathrm{in}}$ excepted, are ground. The ground is connected: it contains the rows $d+2$ and $d+3$, all vertices of depth at
most $d+2$ below them, which are joined to these rows, and the vertices of the top $d+1$ rows left of column $c_1$ or
in the last two columns, which are joined to row $d+2$ by their columns. Each strip is a rectangle of width at least
three touching the ground from below and touching the neighboring strips. A \emph{transfer} of $\sigma_i$ moves this
bottom left corner of strip $i$ to strip $i-1$, or to the ground if $i=1$. For any set of transfers, indicated by
$x\in\set{0,1}^m$, all parts stay connected, each strip still touches the ground from below, and consecutive strips
still touch, if $d=0$ through the transferred site.

Pin all edges inside strips and inside the ground, and one edge between the ground and $o$. Measuring potentials from
$o$, the strips carry potentials $\pi_1,\dots,\pi_m$ and the vertices of $Q_{\mathrm{in}}$ carry free potentials $a$.
On the strip potentials the readings $\mathcal R_m$ have the matrix
\[
  J=\mathrm H+\mathcal B\operatorname{diag}(x_1,\dots,x_m)\mathrm P,\qquad
  \mathrm P_{i,\cdot}=e_{i-1}^\top-e_i^\top,\quad e_0=0,
\]
where $\mathrm H$ is the matrix without transfers, because the transfer of $\sigma_i$ moves the column
$\mathcal B[\,\cdot\,,i]$ from $\pi_i$ to $\pi_{i-1}$. The matrix $\mathrm P$ is invertible and $\mathcal B^{-1}J
\mathrm P^{-1}=\mathcal B^{-1}\mathrm H\mathrm P^{-1}+\operatorname{diag}(x)$, so choosing $x_1,x_2,\dots$ in turn
to keep every leading principal minor nonzero makes $J$ nonsingular. Now pin the readings $\mathcal R_m$: the
potentials $a$ remain free and $\pi=-J^{-1}A[\mathcal R_m,Q_{\mathrm{in}}]a$. Project onto the edges of
$Q_{\mathrm{in}}$, one contact edge between each strip and the ground, one edge between each two consecutive strips,
and the remaining readings. This minor of $X_A$ is a space $X_{\tilde A}$ for the square grid $Q_{\mathrm{in}}$ with
the induced orientation, where $\tilde A$ has zero row sums because potentials are measured from $o$. Its rows for the
contact edges are, up to sign, the rows of $\mathcal C=-J^{-1}A[\mathcal R_m,Q_{\mathrm{in}}]$ (corrected in the
column $o$), and those for the edges between strips are, up to sign, the differences of consecutive rows. On $C_m$,
which avoids $o$, this gives $\pm$ the rows of $-J^{-1}A_0$ and $\pm$ their consecutive differences. The sites $C_m$
have depth at least $c_{\mathrm{sep}}-d-3\ge c_{\mathrm{sw}}$ in $Q_{\mathrm{in}}$ and pairwise distances at least $c_{\mathrm{sw}}$, and $X_{\tilde A}$
satisfies hypothesis~(a) and excludes the gradient spaces of $K_t$, so part~(1) applies: some $Y$ of rank at most
$k_0$ makes every row of $\tilde A[\,\cdot\,,C_m]+Y$ have at most one nonzero entry.

The corrected contact rows form a matrix of rank at least $m-k_0$, so at least $m-k_0$ of them, which we call
\emph{marked}, have distinct singleton supports. At most $k_0$ of the pairs $(1,2),(3,4),\dots$ contain an unmarked
row, so at least $\lfloor m/2\rfloor-k_0=3k_0+1$ pairs $(2l-1,2l)$ have both rows marked, with support positions
$p_l\ne p'_l$. For such a pair, the signed combination of the two corrected contact rows and the corrected difference
row in which the uncorrected parts cancel lies in the row space of $Y$. It is supported on $p_l$, $p'_l$ and the
at most one support position of the corrected difference row, and it is nonzero at whichever of $p_l,p'_l$ differs
from that position. The sets $\set{p_l,p'_l}$ are pairwise disjoint. A basis of the span of these $3k_0+1$ vectors has
at most $k_0$ elements, covering at most $3k_0$ columns, and every vector is supported there; but they meet $3k_0+1$
disjoint sets, a contradiction. Hence $\abs{\mathcal R}\le r_0+4c_{\mathrm{sw}}(m+10)\le k$.

Every row $\rho\notin\mathcal R$ has its restriction to $S$ in the span of the restrictions of $\mathcal R$, or
likewise on $S'$, since otherwise $\mathcal R+\rho$ would be a larger list. Subtract from $A[\rho,\Pi]$ the combination
of rows $A[\mathcal R,\Pi]$ that matches it on that side, and subtract every row of $\mathcal R$ from itself. The
change has rank at most $\abs{\mathcal R}\le k$, and afterwards no row meets both $S$ and $S'$.
\end{proof}

\subsection{Regular patches}\label{sec:diskapp:patch}

This subsection proves \cref{lem:disk:patch}. We first collect five tools: how spaces with attached readings behave
under pins and deletions, connectivity properties of walls, contractions of a wall to a square grid, the
arithmetic of the minors of $L$, and exposed vectors in a chart. All but the connectivity of walls and the exposed vectors are
also used in \cref{sec:diskapp:square}. Throughout, $H$ is a subdivided wall of order $r$ whose steps are oriented towards
increasing coordinates, and for a potential $a$ we also write $\nabla$ for the $E(H)\times V(H)$ matrix of the gradient
map, so that $x\cdot\nabla a=(\nabla\T x)\cdot a$.

\begin{lemma}[Readings under pins]\label{lem:diskapp:patch-tables}
Let $H$ be any connected oriented graph, $\F$ a field and $V=\Att_H(T,P)$ a space with attached readings over $\F$ on
$E(H)\sqcup F$.
\begin{enumerate}
  \item Let $B\subseteq F$ be a \emph{coordinate basis} of $T$, that is, restriction $z\mapsto z|_B$ is a bijection
  $T\to\F^B$, and let $z_i\in T$ be the \emph{unit preimages}, with $z_i|_B$ the unit vector of
  $i\in B$. Then $\sect V{(E(H)\sqcup B)}=\set{(\nabla a,(a\cdot Pz_i)_{i\in B}):a\in\F^{V(H)}}$.
  \item For $Y\subseteq F$ put $T_Y=\set{z\in T:z|_Y=0}$. Restriction to $F\setminus Y$ is injective on $T_Y$, and
  $\proj V{(E(H)\sqcup(F\setminus Y))}=\Att_H(T',P')$ with $T'=\set{z|_{F\setminus Y}:z\in T_Y}$ and
  $P'(z|_{F\setminus Y})=Pz$ for $z\in T_Y$.
  \item $V^\perp=\set{(x,z):z\in T,\ \nabla\T x=-Pz}$, and the image of $V^\perp$ under
  $\psi(x,z)=(z,-\nabla\T x)$ is the row space $V_{T,P}=\set{(z,Pz):z\in T}$ of the chart.
  \item If $T=\bigoplus_QT_Q$ for a part decomposition, then $(\nabla a,w)\in V$ exactly when $w|_Q\cdot z=a\cdot Pz$
  for every part $Q$ and every $z\in T_Q$; for every potential $a$ and every part $Q$ some $w_Q\in\F^Q$ satisfies
  these equations for $Q$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), a vector $w$ supported on $B$ has $w\cdot z=w|_B\cdot z|_B$, so $(\nabla a,w)\in V$ exactly when
$w|_B\cdot z|_B=a\cdot Pz$ for all $z\in T$. Since $z=\sum_i z(i)z_i$, this holds for all $z$ exactly when
it holds for the $z_i$, that is, when $w_i=a\cdot Pz_i$. For~(2), injectivity holds because elements of
$T_Y$ vanish on $Y$. If $(\nabla a,w)\in V$, then $w|_{F\setminus Y}\cdot z|_{F\setminus Y}=w\cdot z=a\cdot Pz$ for
$z\in T_Y$. Conversely, let $w'\in\F^{F\setminus Y}$ satisfy these equations. The functional $\chi(z)=a\cdot Pz-w'\cdot
z|_{F\setminus Y}$ on $T$ vanishes on $T_Y$, the kernel of $z\mapsto z|_Y$, so $\chi(z)=u\cdot z|_Y$ for some
$u\in\F^Y$, and $w=(w',u)$ gives $(\nabla a,w)\in V$. For~(3), the pairs $(0,w)$ in $V$ are those with $w\in T^\perp$,
so $(x,z)\perp V$ forces $z\in T$; then for every $(\nabla a,w)\in V$ we have $x\cdot\nabla a+z\cdot w=a\cdot(\nabla\T
x+Pz)$, which vanishes for all $a$ exactly when $\nabla\T x=-Pz$. The image under $\psi$ is the whole row space $V_{T,P}$
because $H$ is connected: the image of $\nabla\T$ is the annihilator of the kernel of $\nabla$, which consists of the
constant potentials, so every zero-sum vector, in particular every $Pz$, is a value of $\nabla\T$. For~(4), $w\cdot
z=w|_Q\cdot z$ for $z\in T_Q$, and the equations for all $z\in T$ follow from those on the summands by linearity. A
solution $w_Q$ exists because the functional $z\mapsto a\cdot Pz$ on $T_Q$ extends from the subspace $T_Q\le\F^Q$ to a
functional on $\F^Q$.
\end{proof}

The \emph{concentric half} of a square with columns $x_1,\dots,x_1+t-1$
and rows $y_1,\dots,y_1+t-1$ is the square of wall vertices $(x,y)$ with $x_1+\lceil t/4\rceil\le x\le
x_1+t-1-\lceil t/4\rceil$ and $y_1+\lceil t/4\rceil\le y\le y_1+t-1-\lceil t/4\rceil$; its side is at most $t/2$.

\begin{lemma}[Connectivity of walls]\label{lem:diskapp:patch-walls}
Let $r\ge2$. Every vertex of $\wall_r$ has degree at least two, and $\wall_r$ minus any one edge is connected.
\end{lemma}

\begin{proof}
Recall that $\wall_r$ has the rows of $[2r]\times[r]$ as horizontal paths (rows $1$ and $r$ each lack one end vertex)
and the vertical edges $(x,y)(x,y+1)$ with $x+y$ odd. Between two consecutive rows there is therefore a vertical edge
in every pair of consecutive columns. An inner vertex of a row has two horizontal edges. An end vertex of a row has
one, and a vertical edge, since the vertices of degree one were deleted and the new end vertices of rows $1$ and $r$
have a vertical edge; this gives the degree bound.

Deleting a vertical edge leaves all rows and, between its two rows, another vertical edge in a column of the
same parity. Deleting the edge between columns $x$ and $x+1$ of row $y$ splits row $y$ into two segments; all other
rows are intact and joined to their neighbors. Each segment has a vertical edge to an adjacent row: a segment with two
or more vertices has one to every adjacent row, and a segment with one vertex is an end vertex of the row, which has a
vertical edge. If $y$ is the first or the last row, this connects everything. Otherwise at least one segment has two
or more vertices, since rows have at least four vertices, and it joins rows $y-1$ and $y+1$.
\end{proof}

A family $(R_g)_{g\in V(\grid_\nu)}$ of pairwise disjoint nonempty sets of wall vertices is \emph{admissible} if every
$R_g$ induces a connected subgraph of $\wall_r$ and for every edge $gg'$ of $\grid_\nu$ some edge of $\wall_r$ joins
$R_g$ and $R_{g'}$. Choosing a \emph{kept step} on a subdivided path assigns its internal vertices to its two ends: the
vertices before the kept step go with the start, the others with the end.

\begin{lemma}[Contraction to a grid]\label{lem:diskapp:patch-contract}
Let $H$ be any connected oriented graph, $\F$ a field, $N$ a matrix over $\F$ with columns $V(H)$ and zero row sums,
and $X_N=\set{(\nabla a,Na):a\in\F^{V(H)}}$.
\begin{enumerate}
  \item Let $(B_g)_{g\in V(\grid_\nu)}$, $\nu\ge2$, be a partition of $V(H)$ into sets inducing connected subgraphs,
  with an edge of $H$ between $B_g$ and $B_{g'}$ for every edge $gg'$ of $\grid_\nu$. Then $X_{A}=\set{(\nabla
  b,Ab):b\in\F^{V(\grid_\nu)}}$, for some orientation of $\grid_\nu$ and $A[\,\cdot\,,g]=\sum_{v\in B_g}N[\,\cdot\,,v]$,
  is a minor of $X_N$; it is obtained by pinning the edges inside the sets $B_g$ and projecting onto the readings and
  one edge between $B_g$ and $B_{g'}$ for each edge $gg'$.
  \item Let $(R_g)$ be an admissible family whose union is a set $\mathcal W$ of wall vertices of the wall $H$, and choose a kept
  step on every path with both ends in $\mathcal W$. Let $B_g$ consist of $R_g$ and the internal vertices of these paths
  assigned to $R_g$. Then every $B_g$ induces a connected subgraph of $H$, and $B_g$ and $B_{g'}$ are joined by a step
  for every edge $gg'$ of $\grid_\nu$. If $\mathcal W$ is the set of all wall vertices, the sets $B_g$ partition
  $V(H)$ and satisfy the hypotheses of~(1).
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), after pinning the edges inside the sets $B_g$ the potentials are constant on each $B_g$, say equal to $b_g$,
because $B_g$ is connected, so $Na=Ab$. A kept edge from $B_g$ to $B_{g'}$ reads $b_{g'}-b_g$; orient $gg'$
accordingly. Projection onto the kept edges and the readings gives $X_A$, and the rows of $A$ sum to zero since those
of $N$ do. For~(2), if a wall edge $uu'$ has both ends in $R_g$, its whole path lies in $B_g$; so $B_g$ is connected,
because $R_g$ is connected in $\wall_r$ and every assigned internal vertex is joined to its end along the path. If $uu'$
joins $R_g$ and $R_{g'}$, its kept step joins $B_g$ and $B_{g'}$.
\end{proof}

The next lemma moves a single owned vertex between two blocks while everything else stays in place. Let $(R_g)$ be
admissible. A \emph{switch} at a wall vertex $\sigma$ is a pair $R^+,R^-$ of admissible families on the same set of
wall vertices that agree except that $\sigma\in R^+_{g^+}$ and $\sigma\in R^-_{g^-}$ with $g^+\ne g^-$; its
\emph{support} is the set of indices $g$ for which $R^+_g$ or $R^-_g$ differs from $R_g$.

\begin{lemma}[Switches]\label{lem:diskapp:patch-switch}
Let $R^+,R^-$ be a switch at $\sigma$ such that both families cover every wall vertex at distance one from $\sigma$,
let $v$ be an owned vertex of $\sigma$, and fix kept steps on all paths with both ends covered that are not incident
with $\sigma$. Then there are an index $g_*\in\set{g^+,g^-}$ and two choices, each consisting of $R^+$ or $R^-$ and
kept steps on the paths at $\sigma$, whose sets $B_g$ of \cref{lem:diskapp:patch-contract}(2) differ only in the set
containing $v$: in the first $v$ lies in the set of $g_*$, in the second it lies in the set of another index.
\end{lemma}

\begin{proof}
If $v=\sigma$, keep the step at $\sigma$ on every path at $\sigma$, so that all their internal vertices go with the
other ends, and compare $R^+$ with $R^-$; take $g_*=g^+$. Otherwise $v$ is an internal vertex of the path from $\sigma$
to an out-neighbor $\sigma'$. The vertex $\sigma'$ lies in the same set $R^\pm_h$ in both families, and $g^+\ne g^-$,
so in one of them, call it $R^*$, the vertices $\sigma$ and $\sigma'$ lie in different sets; let $g_*$ be the index of
the set of $\sigma$ in $R^*$. Use $R^*$ in both choices, keep the step just after $v$ in the first and the step just
before $v$ in the second, and fix the kept steps of the other paths at $\sigma$. Only $v$ changes sides.
\end{proof}

Switches at several wall vertices combine. Suppose switches at the wall vertices $\sigma\in\Sigma$, at pairwise distance
at least two, have pairwise disjoint supports $\Gamma_\sigma$ such that no edge of $\grid_\nu$ joins $\Gamma_\sigma$ and
$\Gamma_\tau$ for $\sigma\ne\tau$, and such that in both families of the switch at $\sigma$ every wall
vertex at distance one from $\sigma$ lies in a set indexed by $\Gamma_\sigma$ or by a neighbor of $\Gamma_\sigma$. Choose
an owned vertex $v_\sigma$ at each $\sigma$. For $\xi\in\set{0,1}^\Sigma$ take at each $\sigma$ the first choice of
\cref{lem:diskapp:patch-switch} if $\xi_\sigma=1$ and the second if $\xi_\sigma=0$, with fixed kept steps on all other
paths. The resulting family partitions the same wall vertices as $(R_g)$, since both families of a switch agree with $(R_g)$
outside its support and so cover, on the sets indexed by its support, the same wall vertices as $(R_g)$. It is
admissible: each set comes from one admissible family, and the ends of an edge $gg'$
of $\grid_\nu$ meet the support of at most one switch, whose families both contain the sets of $g$ and $g'$ as they are
in the combination. The paths at different $\sigma$ are different, so the kept steps are well defined. Let $g_\sigma$
be the index $g_*$ of the switch at $\sigma$. Its set contains $v_\sigma$ exactly when $\xi_\sigma=1$, and apart from
$v_\sigma$ it does not depend on $\xi$: it lies in no support $\Gamma_\tau$ with $\tau\ne\sigma$ and is no neighbor of
one, while the paths at $\tau$ and the vertex $v_\tau$ stay within the sets indexed by $\Gamma_\tau$ and its neighbors.
By \cref{lem:diskapp:patch-contract}, if these sets, possibly enlarged by vertices that do not depend on $\xi$, satisfy
the hypotheses of its part~(1) for a graph $\hat H$, then for a matrix $N$ with columns $V(\hat H)$ and zero row sums the
contracted readings satisfy
\begin{equation}\label{eq:diskapp:patch-move}
  A_\xi[\,\cdot\,,g_\sigma]=c_\sigma+\xi_\sigma N[\,\cdot\,,v_\sigma]\qquad(\sigma\in\Sigma)
\end{equation}
with columns $c_\sigma$ that do not depend on $\xi$.

\begin{lemma}[Rational minors]\label{lem:diskapp:patch-rational}
Let $D\ge2$ and $p\ge5$, put $c=\lfloor\log_2D\rfloor$, and let $L\le\Q^E$ have $\mur(L)\le D$ with $\bin L$ having
no $M(K_p)$-minor. For $Y\subseteq X\subseteq E$ let $L'=\sect{(\proj LX)}Y$ and $V'=\sect{(\proj{\bin L}X)}Y$.
\begin{enumerate}
  \item $\mur(L')\le D$ and $\dist(\bin{(L')},V')\le2c$.
  \item No minor of $L$ equals, up to relabeling, the rational gradient space of an orientation of $K_{p+8c}$.
  \item Over all one-dimensional minors of $L$ together, at most $2D^2+1$ distinct scalars occur as ratios
  $\pm x_i/x_j$, $x_j\ne0$, of coordinates of a spanning vector $x$.
\end{enumerate}
\end{lemma}

\begin{proof}
Every minor of $L$ has the form $L'$. By \cref{lem:prelim:minors}(i), $\mur(L')\le\mur(L)\le D$. By \cref{lem:prelim:minors}(iii), applied to
$L$ and $X$, the space $\bin{(\proj LX)}$ contains $\proj{\bin L}X$ with codimension at most $c$, so their distance is at
most $c$. Taking the section on $Y$ of both does not increase it (\cref{lem:arith:basic}(2)). By
\cref{lem:prelim:minors}(iii), applied to $\proj LX$ and the complement $X\setminus Y$ of $Y$, the space $\bin{(L')}$
lies in $\sect{\bin{(\proj LX)}}Y$ with codimension at most $\lfloor\log_2\mur(\proj LX)\rfloor\le c$. The triangle
inequality gives~(1).

For~(2), suppose $L'$ equals the gradient space of an orientation of $K_t$, $t=p+8c$. Its binary reduction is
$\cut(K_t)$ (\cref{sec:cliques:walls}): an integral gradient is the gradient of an integral potential, obtained by
summing it along the paths of a spanning tree from a root. So by~(1) the binary space $\cut(K_t)$ is within distance $2c$ of the minor
$V'$ of $\bin L$, which has no $M(K_p)$-minor, that is, no minor equal up to relabeling to $\cut(K_p)$. By the last
assertion of \cref{lem:disk:sparse}, $\cut(K_t)$ then has no minor equal to $\cut(K_{p+8c})$, which is absurd.

For~(3), a one-dimensional minor is spanned by a primitive integral vector $x$, which is a lattice basis of its
integral points; its maximal minors are its entries, so $\abs{x_i}\le D$ for all $i$. The ratios lie in $\set0\cup\set{\pm
i/j:1\le i,j\le D}$, a set of at most $2D^2+1$ scalars.
\end{proof}

A binary space $T$ with a basis of \emph{rows} $z_1,\dots,z_k$ that is the identity on positions $I_1,\dots,I_k$ has
a \emph{row graph} on the rows, with $z_i$ and $z_j$ adjacent when they are both nonzero at some position. Every
$z\in T$ equals $\sum_iz(I_i)z_i$.

\begin{lemma}[Exposed vectors]\label{lem:diskapp:patch-words}
Let $T$ be binary with rows as above and a connected row graph, and let $\theta,\theta'$ be nonzero linear functionals on
$T$. There is $z\in T$ with $\theta(z)=\theta'(z)=1$ such that $0$ and $z$ are the only elements of $T$ supported in
$\supp z$.
\end{lemma}

\begin{proof}
The sets $J_{\theta}=\set{i:\theta(z_i)=1}$ and $J_{\theta'}$ are nonempty. Take a shortest path $i_0,\dots,i_t$ in the row
graph from $J_{\theta}$ to $J_{\theta'}$ ($t=0$ if they meet); then $i_0$ is its only vertex in $J_{\theta}$ and $i_t$ its
only vertex in $J_{\theta'}$. Put $z=z_{i_0}+\dots+z_{i_t}$, so $\theta(z)=\theta'(z)=1$. Let $z'\in T$ be supported in $\supp
z$. For a row $i$ off the path, $z(I_i)=0$, so the coefficient $z'(I_i)$ of $z_i$ in $z'$ vanishes. Consecutive path
rows $i_j,i_{j+1}$ share a position $\pi_j$ at which both are nonzero. No other path row is nonzero at $\pi_j$, since
it would be adjacent to $i_j$ and $i_{j+1}$ and shorten the path; so $z(\pi_j)=0$, and $z'(\pi_j)=z'(I_{i_j})+
z'(I_{i_{j+1}})$ forces equal coefficients. Hence $z'\in\set{0,z}$.
\end{proof}

\begin{proof}[Proof of \cref{lem:disk:patch}, part~1]
\emph{Constants.} Put $c=\lfloor\log_2D\rfloor$ and $c_{\mathrm{loss}}=b+c$. Let $c_{\mathrm{sep}}$ and $c_{\mathrm{del}}$ be the constants $c_{\mathrm{sep}},k$ of
\cref{lem:disk:sparse} for clique size $p+8c$, distance $0$ and $\omega=2D^2+1$, so that its characteristic-zero form
of part~(1) applies with $c_{\mathrm{del}}$ columns. Put
\[
  c_0=400(c_{\mathrm{sep}}+5),\qquad h=(2c_0+1)^2(2+5c_{\mathrm{loss}}+2c_{\mathrm{del}}).
\]
Suppose that a square $Q$ of side $t$, a path $f$, $m>h$ wall vertices in the concentric half of $Q$ with chosen
owned vertices, and an $m$-dimensional space $T_0=\set{z\in T:z|_{Y_0}=0}$ are as in part~1. We derive a contradiction.

\emph{Separated wall vertices.} The concentric half has side at most $t/2$ and contains $m>(2c_0+1)^2$ wall vertices,
so $t>4c_0+2$. Choose greedily a subset of the $m$ wall vertices at pairwise distance at least $c_0$; each choice
excludes fewer than $(2c_0+1)^2$ others, so $m_1>2+5c_{\mathrm{loss}}+2c_{\mathrm{del}}$ of them remain. Let $\Pi$ be their chosen coordinates. The
map $z\mapsto(Pz)|_\Pi$ is onto $\F_2^\Pi$ on $T_0$. Let $B_0$ be a coordinate basis of $T_0$ with unit preimages
$u_i$; the vectors $(Pu_i)|_\Pi$ span $\F_2^\Pi$, so some $m_1$ of them, $i\in B_1$, are independent. Put
$Y=Y_0\cup(B_0\setminus B_1)$. Then $T_Y=\set{z\in T:z|_Y=0}$ is spanned by the $u_i$ with $i\in B_1$, has
dimension $m_1$, and $P$ maps it injectively to $\Pi$ and, as a subspace of $T_0$, to the internal vertices of $f$.

\emph{A rational space with attached readings.} Delete the elements $Y$, that is, project $L$ and $V$ onto
$E(H)\sqcup(F\setminus Y)$; we keep the names $L$, $V$ and $F$. By \cref{lem:diskapp:patch-tables}(2), $V$ is now a
space with attached readings whose domain $T$ has dimension $m_1$ and maps injectively to $\Pi$ and to the internal
vertices of $f$. The projection of $\bin L$ is within distance $b$ of $V$ (\cref{lem:arith:basic}(2)). The reduction of
the projected rational space contains the projection of $\bin L$ with codimension at most $c$
(\cref{lem:prelim:minors}(iii)), so their distance is at most $c$. Hence $\dist(\bin L,V)\le c_{\mathrm{loss}}$ now. The new $L$ is a minor of the old one, with $\mur(L)\le D$ and $\proj
L{E(H)}=\grad(\vec H)$. By the discussion after \cref{def:disk:readings}, which holds over every field, $L=\Att^{\Q}_H
(T^{\Q},P^{\Q})$ is a rational space with attached readings. Let $V_{T^{\Q},P^{\Q}}=\set{(z,P^{\Q}z):z\in T^{\Q}}$ and
$V_{T,P}=\set{(z,Pz):z\in T}$ be the row spaces of the two charts. By \cref{lem:diskapp:patch-tables}(3) they are the images
of $L^\perp$ and $V^\perp$ under $\psi(x,z)=(z,-\nabla\T x)$.

We claim $\bin{(V_{T^{\Q},P^{\Q}})}=\psi(\bin{(L^\perp)})$. The inclusion $\psi(L^\perp\cap\Z^{E(H)\sqcup F})
\subseteq V_{T^{\Q},P^{\Q}}\cap\Z^{F\sqcup V(H)}$ is clear. Conversely, if $(z,y)\in V_{T^{\Q},P^{\Q}}$ is integral, then
$y=P^{\Q}z$ is an integral zero-sum vector, and $y=-\nabla\T x$ for an integral $x$: fix a spanning tree of $H$ and a
root, and let $x$ be minus the sum, over the vertices $v$, of $y_v$ times the signed indicator vector of the tree path
from the root to $v$. The root coefficient cancels because $y$ has sum zero. So $(x,z)\in L^\perp$ is integral with
$\psi(x,z)=(z,y)$. Reducing modulo two gives the claim, since $\psi$ is integral. By \cref{thm:arith:reduction},
$\bin{(L^\perp)}=(\bin L)^\perp$, so
\[
  \dist\bigl(\bin{(V_{T^{\Q},P^{\Q}})},V_{T,P}\bigr)=\dist\bigl(\psi((\bin L)^\perp),\psi(V^\perp)\bigr)\le
  \dist(\bin L,V)\le c_{\mathrm{loss}}
\]
by \cref{lem:arith:basic}(2). The space $V_{T,P}$ has dimension $m_1$ and its projections onto $\Pi$ and onto the
internal vertices of $f$ have dimension $m_1$. Reduction keeps the dimension (\cref{thm:arith:reduction}) and does not
increase ranks of projections (\cref{lem:prelim:minors}(iii)), and projections do not increase distance. Hence
$m_1-c_{\mathrm{loss}}\le\dim T^{\Q}\le m_1+c_{\mathrm{loss}}$, and the rational readings $z\mapsto(P^{\Q}z)|_X$ have rank at least $m_1-c_{\mathrm{loss}}$ for
$X=\Pi$ and for $X$ the set of internal vertices of $f$.

Let $K_f\le T^{\Q}$ be the kernel of the readings on the internal vertices of $f$; its dimension is at most
$(m_1+c_{\mathrm{loss}})-(m_1-c_{\mathrm{loss}})=2c_{\mathrm{loss}}$. Choose a coordinate basis $Y'$ of $K_f$ and delete the elements $Y'$ from $L$. By
\cref{lem:diskapp:patch-tables}(2) the new domain is the restriction of $T^{\Q}_{Y'}$, a complement of $K_f$ in
$T^{\Q}$. Its dimension $n_1$ is the rank of the readings on the internal vertices of $f$, so $n_1\ge m_1-c_{\mathrm{loss}}$, these
readings are injective on it, and its readings on $\Pi$ have rank at least $(m_1-c_{\mathrm{loss}})-\dim K_f\ge n_1-2c_{\mathrm{loss}}$, since $\dim
K_f=\dim T^{\Q}-n_1\le m_1+c_{\mathrm{loss}}-n_1$. We keep the names $L=\Att^{\Q}_H(T^{\Q},P^{\Q})$ for the result, again a minor of
the original $L$.

\emph{The steps of $f$ as readings.} Let $f$ run from $u_0$ through its internal vertices $v_1,\dots,v_{l-1}$ to
$u_l$, with steps $s_i=v_{i-1}v_i$ ($v_0=u_0$, $v_l=u_l$), and let $H'$ be $H$ minus $v_1,\dots,v_{l-1}$; it is
connected by \cref{lem:diskapp:patch-walls}. Regard $L$ as a space on $E(H')\sqcup F^\sharp$ with
$F^\sharp=F\sqcup\set{s_1,\dots,s_l}$. A potential $a'$ on $H'$ and values $\gamma_i$ of the steps of $f$ come from a
potential on $H$ exactly when $\sum_i\gamma_i=a'_{u_l}-a'_{u_0}$, and then $a_{v_j}=a'_{u_0}+\gamma_1+\dots+\gamma_j$.
Writing $S_i(z)=\sum_{j=i}^{l-1}(P^{\Q}z)_{v_j}$ (so $S_l=0$), this gives
\[
  a\cdot P^{\Q}z=a'\cdot\Bigl((P^{\Q}z)|_{V(H')}+\bigl(\textstyle\sum_{j<l}(P^{\Q}z)_{v_j}\bigr)e_{u_0}\Bigr)
  +\sum_{i=1}^{l}\gamma_iS_i(z).
\]
Hence $L=\Att^{\Q}_{H'}(\tilde T,\tilde P)$, where $\tilde T$ is spanned by the vectors $\tilde z=(z,(-S_i(z))_i)$ for
$z\in T^{\Q}$ and the vector $z_0$ that is $0$ on $F$ and $1$ on every step of $f$, with $\tilde P\tilde z$ the
bracket above and $\tilde Pz_0=e_{u_l}-e_{u_0}$. These values have sum zero, $\dim\tilde T=n_1+1$, and $\tilde P\tilde z$
agrees with $P^{\Q}z$ on $\Pi$, because $u_0$ lies outside $Q$ and is not a chosen coordinate; for the same reason no
chosen coordinate is an internal vertex of $f$, as those are owned by $u_0$, so $\Pi\subseteq V(H')$.

The chart of $\tilde T$ on the step elements has rank $n_1+1$. Indeed, on a basis of $T^{\Q}$ the step columns
$s_1,\dots,s_{l-1}$ are, up to sign, the suffix sums of the columns of the readings at $v_1,\dots,v_{l-1}$, whose
successive differences recover those columns; these have rank $n_1$ by injectivity, the column $s_l$ is zero there, and
$z_0$ is $1$ at $s_l$. So there is a set $\Gamma$ of $n_1+1$ step elements containing $s_l$ that is a coordinate basis of
$\tilde T$. Pin all elements of $F^\sharp$ outside $\Gamma$. By \cref{lem:diskapp:patch-tables}(1) the result is
$X_{\tilde N}=\set{(\nabla a',\tilde Na'):a'\in\Q^{V(H')}}$, where the $n_1+1$ rows of $\tilde N$ are the values of
$\tilde P$ at the unit preimages $y_\gamma$, $\gamma\in\Gamma$. Since $z_0$ is $1$ on $\Gamma$, $z_0=\sum_\gamma
y_\gamma$, so the rows of $\tilde N$ sum to $e_{u_l}-e_{u_0}$. Their span is $\tilde P(\tilde T)$, so $\tilde
N[\,\cdot\,,\Pi]$ has rank at least $n_1-2c_{\mathrm{loss}}$. The space $X_{\tilde N}$ is a minor of $L$.

\emph{A square grid of blocks.} Let $Q$ have columns $x_1,\dots,x_1+t-1$ and rows $y_1,\dots,y_1+t-1$. Put
$\nu=\lfloor t/20\rfloor\ge2$, cut the columns after $x_1-1+20j$ and the rows after $y_1-1+20j$ for $1\le j<\nu$, and
let $(R_g)_{g\in V(\grid_\nu)}$ be the resulting rectangles of wall vertices of $Q$, of sides between $20$ and $39$.
They are admissible: in a rectangle the row segments are paths with consecutive rows joined, and adjacent rectangles
are joined by a horizontal or a vertical edge. On every path with both ends in $Q$ choose a kept step, giving connected and
suitably joined sets $B_g\supseteq R_g$ by \cref{lem:diskapp:patch-contract}(2). The other vertices of $H'$ form a set $O$, which
contains $u_0$ and $u_l$. Every component of $H'[O]$ is joined by an edge to some $B_g$, because $H'$ is connected.
Such an edge lies on a path between a wall vertex of $Q$ and one outside $Q$, since the internal vertices of the paths
inside $Q$ have all their neighbors on these paths; so the wall vertex lies on the boundary of $Q$ and $g$ on the
perimeter of $\grid_\nu$. Add
each component to one such perimeter block. The blocks then satisfy the hypotheses of
\cref{lem:diskapp:patch-contract}(1), and the ends of $f$ lie in perimeter blocks.

\emph{Switches.} Let $\sigma=(x,y)$ be one of the separated wall vertices. Since $t>4c_0+2$ and $\sigma$ lies in the
concentric half, $x$ is more than $t/4$ from both vertical sides of the square; so it lies between two consecutive cuts,
after columns $x'_1<x'_2$ with $x'_2-x'_1=20$, beside each of which both rectangles have width $20$, and some
$x'\in\set{x'_1,x'_2}$ satisfies $\abs{x-x'}\le10$. Let $R^+$ ($R^-$) be obtained by moving the cut after column $x'$
in row $y$ only to just after $x$ (just after $x-1$). Only the two rectangles $R_{\mathrm{left}}$, $R_{\mathrm{right}}$
beside this cut in the rows of $\sigma$ change, and $\sigma$ lies in $R_{\mathrm{left}}$ under $R^+$ and in $R_{\mathrm{right}}$ under $R^-$.
Both families are admissible: the shifted segment of row $y$ moves by at most eleven columns, so in each of the two
rectangles it has at least nine vertices and shares at least nine columns with the adjacent rows of the rectangle and
with the adjacent row of the neighboring rectangle above or below, and the unchanged rows keep all horizontal contacts.
This is a switch at $\sigma$ with support $\set{R_{\mathrm{left}},R_{\mathrm{right}}}$, and the wall vertices at
distance one from $\sigma$ lie in these two rectangles or in the rectangles above and below them. Two separated wall vertices
differ by at least $c_0$ in some coordinate, so their rectangles differ by at least $c_0/39-1$ in some index and the
supports are at grid distance at least $c_0/39-3\ge2$. By \cref{lem:diskapp:patch-switch} and
\eqref{eq:diskapp:patch-move} there are measured blocks $g_\sigma$, one per separated wall vertex, and for every
$\xi\in\set{0,1}^\Pi$, indexed by the chosen coordinates, contracted readings $A_\xi$ with $n_1+1$ rows, such that
$X_{A_\xi}$ is a minor of $X_{\tilde N}$ and $A_\xi[\,\cdot\,,g_\sigma]=c_\sigma+\xi_\sigma\tilde N[\,\cdot\,,v_\sigma]$. The measured blocks are within one index of
the rectangle of $\sigma$; so they are at pairwise distance at least $c_0/39-3\ge c_{\mathrm{sep}}$. Since $\sigma$ has more than
$t/4>c_0$ columns and rows of $Q$ on each side and the intervals have length at most $39$, its rectangle has depth at
least $c_0/39-2$, and the measured blocks have depth at least $c_0/39-3\ge c_{\mathrm{sep}}$. In particular the supports contain no
perimeter block, so the attached components of $O$ do not depend on $\xi$.

\emph{The count.} Choose rows $\mathcal R$ and columns $\Pi'\subseteq\Pi$ with $\tilde N[\mathcal R,\Pi']$ square and
nonsingular of order $\rho\ge n_1-2c_{\mathrm{loss}}$. On the measured blocks of $\Pi'$ we have $A_\xi[\mathcal R,\cdot]=\mathcal C+\tilde
N[\mathcal R,\Pi']\operatorname{diag}(\xi|_{\Pi'})$ for a matrix $\mathcal C$ independent of $\xi$. Choose
$\xi_\sigma\in\set{0,1}$ for the $\sigma\in\Pi'$ in turn so that every leading principal minor of $\tilde N[\mathcal
R,\Pi']^{-1}\mathcal C+\operatorname{diag}(\xi)$ is nonzero; the $j$-th one is affine in $\xi_j$ with the $(j-1)$-st as
coefficient, so at most one of the two values fails. Then $A_\xi[\mathcal R,\cdot]$ is nonsingular on these $\rho$
measured blocks. The space $X_{A_\xi}$ is a minor of $L$, so by \cref{lem:diskapp:patch-rational} it satisfies
hypothesis~(a) of \cref{lem:disk:sparse} with $\omega=2D^2+1$ and hypothesis~(b) with distance $0$ and clique size
$p+8c$. The measured blocks of $\Pi'$ are at pairwise distance and depth at least $c_{\mathrm{sep}}$. By the characteristic-zero
form of part~(1), after replacing at most $c_{\mathrm{del}}$ of their columns by zero every row has at most one nonzero entry on the
others. At least $\rho-c_{\mathrm{del}}\ge n_1-2c_{\mathrm{loss}}-c_{\mathrm{del}}$ of the remaining columns are nonzero, because they still have rank at least
$\rho-c_{\mathrm{del}}$ on $\mathcal R$. Every column of $A_\xi$ at a measured block has sum zero, since the rows of $\tilde N$ sum to
$e_{u_l}-e_{u_0}$ and both ends of $f$ lie in perimeter blocks; so a nonzero remaining column has at least two nonzero
entries, in rows that meet no other remaining column. Hence $2(n_1-2c_{\mathrm{loss}}-c_{\mathrm{del}})\le n_1+1$, that is, $n_1\le4c_{\mathrm{loss}}+2c_{\mathrm{del}}+1$. With $n_1\ge
m_1-c_{\mathrm{loss}}$ this gives $m_1\le5c_{\mathrm{loss}}+2c_{\mathrm{del}}+1$, contradicting $m_1>2+5c_{\mathrm{loss}}+2c_{\mathrm{del}}$. So $m\le h$.
\end{proof}

\begin{proof}[Proof of \cref{lem:disk:patch}, part~2]
All bounds below depend only on $D,p,b,a_0$, and $r$ is taken large in terms of them. Let $\mathcal X$ be the set
of exceptional wall vertices and call the vertices they own \emph{exceptional coordinates}; let $h$ be the constant of
part~1. Every square below lies within distance $r/1000$ of the center and is disjoint from $\mathcal X$; in
particular all its $t^2$ points are wall vertices, and the hypothesis on parts applies to every part active on it.

\emph{Refinement.} For each part choose a coordinate basis of its summand and the basis of rows that is the identity
there, and split the part along the components of its row graph: each component gets the positions at which its rows
are nonzero, and every position at which all rows are zero becomes a part with the zero summand. The new parts are
disjoint, and the summand of $T$ supported on a new part is spanned by the rows of its component, since the
coefficient of a row in an element $z$ is $z$ at its identity position; so this is a part decomposition. A new part is
active at a wall vertex only if the old one is, so the hypothesis holds for the new parts, which we call
\emph{components}. Each component $\mathcal K$ with summand $T_{\mathcal K}$ satisfies the hypothesis of
\cref{lem:diskapp:patch-words}. Distinct components use disjoint positions, so for vectors $z_j\in T_{\mathcal K_j}$
from distinct components as in that lemma, the elements of $T$ supported in $\bigcup_j\supp z_j$ are exactly the span of
the $z_j$, that is, $T_Y$ for $Y$ the set of all other positions, which deleting the elements $Y$ exposes
(\cref{lem:diskapp:patch-tables}(2)); its dimension is the number of vectors.

\emph{The first square and the lists.} The \emph{box}, the set of wall vertices within distance $r/1000$ of the
center, contains $a_0+1$ squares of side $\lfloor
r/(1000(a_0+1))\rfloor$ at pairwise distance more than $20a_0+21$; an exceptional wall vertex within distance
$10a_0+10$ of two of them would bring them within $20a_0+20$ of each other. Let $Q_1$ be one with all of $\mathcal X$
at distance more than $10a_0+10$, and $Q_1^\circ$ its concentric half. Let $f$ be one of the at most $2a_0$ paths that
leave an exceptional wall vertex; both its ends lie outside $Q_1$. Build a list greedily. At step $j$, look for a
component $\mathcal K$ active, at a coordinate $v$ owned by a wall vertex $\sigma\in Q_1^\circ$ at distance more than
$2a_0+2$ from the earlier $\sigma_1,\dots,\sigma_{j-1}$, such that $P(T_{\mathcal K})$ restricted to the internal
vertices of $f$ is not contained in the span $\Sigma_{j-1}$ of the restrictions of $Pz_1,\dots,Pz_{j-1}$. If there is
one, let $\varphi$ be a functional on the internal vertices of $f$ vanishing on $\Sigma_{j-1}$ and not on
$P(T_{\mathcal K})$, and apply \cref{lem:diskapp:patch-words} to $\theta(z)=(Pz)_v$ and $\theta'(z)=\varphi(Pz)$ to get a
vector $z_j\in T_{\mathcal K}$; put $\sigma_j=\sigma$ and $v_j=v$. The components of the list are distinct: one
component active at $\sigma_l$ and $\sigma_j$, both nonexceptional and within the box, would have active wall vertices
more than $a_0$ apart. For the same reason $(Pz_l)_{v_j}=0$ for $l\ne j$, while $(Pz_j)_{v_j}=1$; and the restrictions
of $Pz_1,Pz_2,\dots$ to the internal vertices of $f$ are independent, because $\theta'$ for step $j$ is $1$ on $z_j$ and
$0$ on the earlier ones. So the span of the vectors $z_j$ is an exposed subspace of $T$ that $P$ maps injectively to the chosen
coordinates and to the internal vertices of $f$, and part~1, applied to $Q_1$, $f$ and the $\sigma_j$, shows that the
list has at most $h$ entries. When the process stops, every component active at a wall vertex of $Q_1^\circ$ at
distance more than $2a_0+2$ from all $\sigma_j$ has its readings on the internal vertices of $f$ in the final span,
of dimension at most $h$.

\emph{The second square.} At most $n_0=2a_0h$ wall vertices were selected over all paths $f$. The square
$Q_1^\circ$ contains $n_0+1$ squares of proportional side at pairwise distance more than $4a_0+4$, and each selected
wall vertex is within distance $2a_0+2$ of at most one of them; let $Q_2$ be one with no selected wall vertex within
distance $2a_0+2$. Let $\mathcal A$ be the set of components active on $Q_2$, and $T_{\mathcal A}$ the sum of their
summands. The readings of $T_{\mathcal A}$ at exceptional coordinates have rank at most $h_2=a_0+2a_0h$: on the
internal vertices of each of the at most $2a_0$ paths $f$ their span lies in the final span of the list of $f$, and
there are at most $a_0$ exceptional wall vertices themselves.

\emph{Erasing.} Let $o$ be a wall vertex within distance five of a corner, say the first wall vertex of the top row.
For $\mathcal K\in\mathcal A$ and $z\in T_{\mathcal K}$ let $P'z$ be $Pz$ with all exceptional coordinates other than
$o$ set to zero and the vertex $o$ given the value that makes the sum zero; on the other components $P'=P$. The
change $P'-P$ is linear, its values have sum zero, it is a function of the readings of $T_{\mathcal A}$ at exceptional
coordinates other than $o$, so its rank is at most $h_2$, and it touches only exceptional coordinates and $o$. By the
discussion after \cref{def:disk:readings}, $V'=\Att_H(T,P')$ satisfies $\dist(V,V')\le h_2$, so $\dist(\bin
L,V')\le b+h_2$. Activity is counted in $V'$ from now on. Activity at nonexceptional coordinates other than the vertex
$o$ is unchanged, so every component active at a nonexceptional wall vertex in the box has its nonexceptional active
wall vertices within diameter $a_0$ after ignoring the vertex $o$. A component active on $Q_2$ lies in $\mathcal A$ and
has no active exceptional coordinate except possibly the vertex $o$.

\emph{Many small squares.} By \cref{thm:arith:layers} and \cref{lem:arith:lipschitz},
\[
  \layers(V')\le\layers(\bin L)+2\dist(\bin L,V')\le2c+2(b+h_2)=c_{\mathrm{lay}},\qquad c=\lfloor\log_2D\rfloor.
\]
Put $n_2=c_{\mathrm{lay}}+1$ and choose $n_2$ squares $S^{(1)},\dots,S^{(n_2)}\subseteq Q_2$ of proportional side with a
common range of rows and disjoint ranges of columns, any two separated by more than $10a_0+10$ columns. Let $J_i$
consist of the steps of the subdivided paths that leave wall vertices of $S^{(i)}$ towards increasing coordinates and
all components active on $S^{(i)}$, and let $N_i$ be the set of vertices owned by wall vertices within distance $a_0+1$ of $S^{(i)}$. A component
in $J_i$ has its active wall vertices, ignoring the vertex $o$, within distance $a_0$ of $S^{(i)}$, so its values lie
in $N_i\cup\set o$. The sets $N_i$ are pairwise disjoint and avoid $o$, so no component lies in two sets $J_i$, and
the steps in $J_i$ have both ends in $N_i$. Ground $o$: since the values of $P'$ have sum zero, every element of $V'$
has a potential with $a_o=0$, and we use only such potentials.

\emph{The projection splits.} We claim that the projection of $V'$ onto $J_\ast=J_1\cup\dots\cup J_{n_2}$ is the direct
sum of its projections onto the $J_i$. Given elements $(\nabla a^{(i)},w^{(i)})\in V'$, $a^{(i)}_o=0$, let $a$ agree
with $a^{(i)}$ on $N_i$ and vanish elsewhere. Then $\nabla a$ agrees with $\nabla a^{(i)}$ on the steps in $J_i$, and
$a\cdot P'z=a^{(i)}\cdot P'z$ for $z$ in the summand of a component in $J_i$. By
\cref{lem:diskapp:patch-tables}(4), the outputs $w^{(i)}$ on the components in $J_i$, together with any solutions on the
remaining parts, give an element of $V'$ with the prescribed projections.

\emph{Choosing $S$.} Consider the ordered partition $(J_1,\dots,J_{n_2},E\setminus J_\ast)$, where $E=E(H)\sqcup F$.
Its layer at $J_i$ is the section on $J_i$ of the projection onto $J_1\cup\dots\cup J_i$, which by the claim is the
projection onto $J_i$. The ordered partition has at most $c_{\mathrm{lay}}<n_2$ nonregular layers, so some $S=S^{(i)}$ has
a regular projection. This square has side at least $\eta_0 r$ for a constant $\eta_0>0$ obtained from the three
choices of proportional squares, lies within distance $r/1000$ of the center and avoids $\mathcal X$. Every component
active on $S$ has, ignoring the vertex $o$, no active exceptional coordinate and its nonexceptional active wall
vertices within diameter $a_0$. The change has rank at most $h_2$, and $V'$ is within distance $b+h_2$ of $\bin L$, so the lemma holds with
$B_1=b+h_2$.
\end{proof}

\subsection{The regular square}\label{sec:diskapp:square}

This subsection proves \cref{thm:disk:square}. All constants depend only on $D$ and $p$, and $r$ is taken large; the threshold $r_0$
is the largest of the thresholds used. Distances are in the maximum norm, the \emph{box} is the set of wall vertices
within distance $r/1000$ of the center, and potentials are denoted $\phi$, since $a$ is a constant of the theorem. We
first fix the setting and prove a lemma on contractions of the whole wall.

\emph{Orientation.} Multiplying the coordinates of the steps oriented against increasing coordinates by $-1$ maps $L$
to a rational space with the same absolute maximal minors of integral bases, the same integral points up to these
signs, and the same binary reduction; its projection onto $E(H)$ is the gradient space of the wall oriented towards
increasing coordinates. The statement concerns only $\bin L$, and binary gradients do not depend on the
orientation, so we assume this orientation.

\emph{The chart.} Put $c=\lfloor\log_2D\rfloor$. The binary reduction of $\proj L{E(H)}=\grad(\vec H)$ is $\cut(H)$
(\cref{sec:cliques:walls} and the proof of \cref{lem:diskapp:patch-rational}(2)). By \cref{lem:prelim:minors}(iii), $\cut(H)$ contains $\proj{\bin L}{E(H)}$ with codimension at most
$c$. Adjoining the missing gradients with zero entries on $F$ gives a binary space $V'\supseteq\bin L$ with
$\dist(\bin L,V')\le c$ and $\proj{V'}{E(H)}=\cut(H)$, the binary gradient space of $H$. By the discussion after
\cref{def:disk:readings}, $V'=\Att_H(T,P)$. Let $n=\dim T$, and take the chart on the basis of $T$ that is the identity
on a set $I$ of positions.

\emph{Colors and exemptions.} Let $c_{\mathrm{sep}},k$ be the constants of \cref{lem:disk:sparse} over $\F_2$ for clique
size $p$, distance $c$ and $\omega=2$, and put $c_{\mathrm{far}}=2000(c_{\mathrm{sep}}+2)$. Give each wall vertex $(x,y)$ the \emph{color}
$(x\bmod4c_{\mathrm{far}},\,y\bmod4c_{\mathrm{far}})$, and call it \emph{exempt} if it lies within distance $20$ of one of the four corners of
$[2r]\times[r]$. Two distinct wall vertices of one color are at distance at least $4c_{\mathrm{far}}$.

\begin{lemma}[Moving one wall vertex]\label{lem:diskapp:square-move}
Let $\Sigma$ be a set of nonexempt wall vertices of at most two colors at pairwise distance at least $c_{\mathrm{far}}$, with an
owned vertex $v_\sigma$ chosen at each $\sigma\in\Sigma$, and put $\nu=\lfloor r/100\rfloor$. There are vertices
$g_\sigma$ of $\grid_\nu$ at pairwise distance at least $c_{\mathrm{sep}}$, of depth at least $c_{\mathrm{sep}}$ whenever $\sigma$ lies within
distance $r/500$ of the center, with the following property. For every binary matrix $N$ with columns $V(H)$ and even
rows and every $\xi\in\set{0,1}^\Sigma$ there is a binary matrix $A_\xi$ with columns $V(\grid_\nu)$ such that, for some
orientation of $\grid_\nu$, the space $X_{A_\xi}$ is a minor of $X_N=\set{(\nabla\phi,N\phi):\phi\in\F_2^{V(H)}}$, and
$A_\xi[\,\cdot\,,g_\sigma]=c_\sigma+\xi_\sigma N[\,\cdot\,,v_\sigma]$ with columns $c_\sigma$ that do not depend on
$\xi$.
\end{lemma}

\begin{proof}
\emph{The blocks.} Cut the columns after $200j+s$ and the rows after $100j+s'$ for $1\le j<\nu$, with $s,s'\in
\set{0,20,40}$ to be chosen. The resulting rectangles of wall vertices have sides between $60$ and $400$, form a
$\nu\times\nu$ array, and are admissible: row segments are paths, consecutive rows are joined in every two consecutive
columns, and adjacent rectangles are joined. Since $200$ and $100$ divide $4c_{\mathrm{far}}$, all wall vertices of one color have
the same residue of $x$ modulo $200$ and of $y$ modulo $100$. The three choices of $s$ put the cut indices $200j+s$
into residues modulo $200$ that are at least $20$ apart, so for a given residue of $x$ at most one choice puts a cut
index within distance seven of $x$. With two colors, some $s$ keeps every $\sigma\in\Sigma$ at distance at least eight
from every cut index in the first coordinate, and likewise some $s'$ in the second.

\emph{Switches.} Let $\sigma=(x,y)\in\Sigma$ lie in the rectangle $R$. First suppose $8<x\le2r-8$. Some vertical border
of $R$ is a cut, say the cut after column $c_2$ on the right of $R$, with right neighbor $R'$; the left case is
symmetric. Let $R^+$ ($R^-$) move this cut in row $y$ only to just after $x$ (just after $x-1$). Under both, the segment
of row $y$ in $R$ has at least seven vertices, because $x$ is at distance at least eight from the cut on the left of $R$,
or $x>8$ if there is none, and it shares at least two columns with each of the rows $y\pm1$ that exists, which belong to $R$ because $y$ is at
distance at least eight from the horizontal cuts. The segment of row $y$ in $R'$ contains its old segment, and the
other rows are unchanged, so both families are admissible.

Now suppose $x\le8$; the case $x>2r-8$ is symmetric. As $\sigma$ is not exempt, $y$ is more than $20$ from the first
and the last row, and some horizontal border of $R$ is a cut; say the cut below $R$, with lower neighbor $R'$ in the same
column interval $[1,c_1]$, the other case being symmetric. The vertex $(1,y)$ has exactly one vertical edge, to
$(1,y')$ with $y'\in\set{y-1,y+1}$. Inside the columns $[1,c_1]$ move the cut next to row $y$, with row
$y$ on the side of $(1,y')$, and then give the \emph{prefix} $[1,q]\times\set y$ to that side and the rest
of row $y$ to the other side, with $q=x$ for $R^+$ and $q=x-1$ for $R^-$. A nonempty prefix is joined to its side by
the edge at $(1,y)$. The rest of row $y$ has at least $c_1-8\ge52$ vertices, it is joined to the adjacent row on its
side, and vertical edges along it join the two sides. Each side keeps at least seven full rows of $[1,c_1]$, which
carry its contacts with the rectangles to the right, and its other contacts are unchanged. So both families are
admissible.

In both cases $R^+$ and $R^-$ differ only in the position of $\sigma$, which lies in $R$ or $R'$, so they form a switch
with support $\set{R,R'}$; and every wall vertex at distance one from $\sigma$ lies in $R\cup R'$ under both.

\emph{Combining.} Two elements of $\Sigma$ differ by at least $c_{\mathrm{far}}$ in some coordinate, so their rectangles differ by at
least $c_{\mathrm{far}}/400-1$ in some index, and the supports are at grid distance at least $c_{\mathrm{far}}/400-3=5c_{\mathrm{sep}}+7\ge2$. By the paragraph
after \cref{lem:diskapp:patch-switch}, with any fixed kept steps on the other paths and
\cref{lem:diskapp:patch-contract} for the wall $H$, the measured vertices $g_\sigma$ have the stated property. They lie
within one index of the rectangles of the $\sigma$, so they are at pairwise distance at least $c_{\mathrm{far}}/400-3\ge c_{\mathrm{sep}}$. A wall
vertex within distance $r/500$ of the center has at least $(r-r/500-400)/200$ column intervals and
$(r/2-r/500-200)/100$ row intervals on each side, so for large $r$ its rectangle, and with it the measured vertex, has
depth at least $c_{\mathrm{sep}}$.
\end{proof}

\begin{proof}[Proof of \cref{thm:disk:square}]
\emph{Batchings.} For every unordered pair of colors, possibly equal, form a \emph{batching} in the sense of
\cref{lem:disk:blocks}: its batched marks are the vertices owned by the nonexempt wall vertices of these colors. Group
these wall vertices into the connected components of the relation ``distance less than $c_{\mathrm{far}}$''. Consecutive members of a chain
of wall vertices at mutual distance less than $c_{\mathrm{far}}$ have different colors, since two of one color are at distance at least
$4c_{\mathrm{far}}$. With two colors, a chain between two wall vertices of one color therefore contains two of that color at chain
distance two, which are at distance less than $2c_{\mathrm{far}}<4c_{\mathrm{far}}$. So a component has at most one wall vertex of each color, hence at most
two wall vertices, and wall vertices in different components are at distance at least $c_{\mathrm{far}}$. The \emph{batches} of the
batching are the sets of marks owned by the components, and a batch is \emph{flexible} if its component meets the box.
There are $s\le\bar s=(4c_{\mathrm{far}})^4$ batchings.

\emph{Bounded witnesses.} We claim that no batching has a witness of size larger than $2k$. Let $Y,\Pi_1,\Pi_2$ be a
witness of size $m$. Since $Y\cup\Pi_1$ is a column basis of the chart, the positions $Y$ are independent, and the
positions have rank $n$ because they contain $I$; so $Y$ extends by a set $Z$ of $m$ positions to a coordinate basis
$Y\cup Z$ of $T$. Multiplying the chart by the inverse of its restriction to $Y\cup Z$ gives the chart on the unit
preimages of $Y\cup Z$, and $Y\cup\Pi_\ell$ is still a column basis of it. Its restriction to $Y$ is the identity on the
rows of $Y$ and zero on the rows of $Z$, so the $m\times m$ matrix of the readings of the unit preimages of $Z$ at the
marks $\Pi_\ell$ is nonsingular, for $\ell=1,2$. Pin all positions outside $Y\cup Z$ and delete $Y$. By
\cref{lem:diskapp:patch-tables}(1) this gives the minor $X_N$ of $V'$ whose $m$ rows of readings are those of the unit
preimages of $Z$; its rows are even and $N[\,\cdot\,,\Pi_\ell]$ is nonsingular for $\ell=1,2$. The $2m$ marks come from
$2m$ distinct batches, so they are owned by $2m$ distinct nonexempt wall vertices of the two colors of the batching, at
pairwise distance at least $c_{\mathrm{far}}$. The wall vertices of $\Pi_1$ lie in flexible batches, hence within distance
$r/1000+c_{\mathrm{far}}\le r/500$ of the center.

Apply \cref{lem:diskapp:square-move} to these $2m$ wall vertices and their marks. For each $\ell$ the columns of
$A_\xi$ at the measured vertices of $\Pi_\ell$ form the matrix $\mathcal C_\ell+N[\,\cdot\,,\Pi_\ell]
\operatorname{diag}(\xi|_{\Pi_\ell})$, with $\mathcal C_\ell$ independent of $\xi$. Choose the coordinates of $\xi$ on
$\Pi_1$ in turn so that every leading principal minor of $N[\,\cdot\,,\Pi_1]^{-1}\mathcal C_1+\operatorname{diag}(\xi)$
is nonzero: the $j$-th one is affine in $\xi_j$ with the $(j-1)$-st as coefficient, so one of the two values works. Do
the same on $\Pi_2$; the two choices concern different coordinates. Then $A_\xi$ is nonsingular on the measured
vertices of each list. The space $X_{A_\xi}$ is a minor of $V'$, so it is within distance $c$ of the minor of $\bin L$
obtained by the same pins and projections (\cref{lem:arith:basic}(2)), which has no $M(K_p)$-minor. The measured
vertices are at pairwise distance at least $c_{\mathrm{sep}}$, and those of $\Pi_1$ have depth at least $c_{\mathrm{sep}}$. By
\cref{lem:disk:sparse}(2), a matrix of rank at most $k$ added to $A_\xi$ on these columns leaves no row meeting both
lists. Each list still has rank at least $m-k$ on its columns, and these ranks are carried by disjoint sets of rows, so
$2(m-k)\le m$ and $m\le2k$.

\emph{Parts.} Apply \cref{lem:disk:blocks} to the chart and the batchings with witness bound $2k$. Each batching discards at
most $4k$ batches, and the change $B$ has rank at most $2^sh_s$ (\cref{lem:disk:blocks} with $t=s$ batchings), where $h_0=0$, $q_j=4k+h_j$ and
$h_{j+1}=h_j+q_j+4q_j^2$; since $h_j$ increases with $j$, this is at most $2^{\bar s}h_{\bar s}$. The rows of the
changed chart are still the identity on $I$, but their marks may have odd weight. Add to the mark of the vertex of one
exempt wall vertex the vector of row parities, a change of rank at most one. Exempt marks are batched in no batching, so the
conclusion of \cref{lem:disk:blocks} still holds. Let $T_0$ and $P_0$ be given by the new chart, and
$V_0=\Att_H(T_0,P_0)$. By the discussion after \cref{def:disk:readings}, $\dist(V',V_0)\le2^{\bar s}h_{\bar s}+1$, so
\[
  \dist(\bin L,V_0)\le b_1=c+2^{\bar s}h_{\bar s}+1 .
\]
Join two positions when both are nonzero in a common row of the new chart, and let the parts be the connected
components of this graph on $F$. Every row is nonzero at its identity position, and all its nonzero positions lie in
one part. The rows whose identity position lies in a part $Q$ span the subspace $T_{0,Q}$ of elements of $T_0$ supported
on $Q$, because the coefficient of a row in $z\in T_0$ is the value of $z$ at the identity position of the row; so
$T_0=\bigoplus_QT_{0,Q}$ is a part decomposition. A wall vertex is active on $Q$ exactly when some row of $T_{0,Q}$ is
nonzero at a mark it owns.

Call a wall vertex \emph{exceptional} if it is exempt or lies in a component whose batch is discarded in some batching.
There are at most $4\cdot21^2+8k\bar s$ of them. Let $u$ be a nonexceptional wall vertex in the box and $u'$ another
nonexceptional wall vertex, both active on a part $Q$, and consider the batching of their two colors. Both are batched,
their batches survive, and the batch of $u$ is flexible, so it has its own block. In this batching every row is assigned
to the block of its identity position, and every nonzero entry of the new chart at a position or a surviving mark
lies in the block of its row. So all nonzero positions of a row lie in its block. Two positions of $Q$ joined in the
graph are nonzero in a common row and hence lie in one block; as $Q$ is connected, all positions of $Q$ lie in one block,
and so do all rows of $T_{0,Q}$, whose identity positions lie in $Q$. Some row of $T_{0,Q}$ is nonzero at a mark of $u$, which lies in the block of
the batch of $u$; so this is the block of all rows of $T_{0,Q}$. Some row of $T_{0,Q}$ is nonzero at a mark of $u'$,
so this mark lies in the same block, which contains no surviving mark outside the batch of $u$. Hence $u$ and $u'$ lie
in one component and are at distance less than $c_{\mathrm{far}}$, and every part active at a nonexceptional wall vertex in the box
has its nonexceptional active wall vertices within diameter $2c_{\mathrm{far}}$. So $V_0$ has property~1 with
\[
  a=2c_{\mathrm{far}}+4\cdot21^2+8k\bar s .
\]

\emph{The forced change.} A \emph{candidate} is a pair $(S,o)$ of a square $S$ in the box, disjoint from the
exceptional wall vertices, and a wall vertex $o$ within distance five of a corner; such a wall vertex is exempt, hence exceptional.
Let $\mathcal Q_S$ be the set of parts active on $S$. For $Q\in\mathcal Q_S$ and $z\in T_{0,Q}$ let $P_{S,o}z$ be
$P_0z$ with all vertices owned by exceptional wall vertices, other than the vertex $o$, set to zero and the vertex $o$
given the value that makes the weight even; on the other parts $P_{S,o}=P_0$. Put $V_{S,o}=\Att_H(T_0,P_{S,o})$. The
change touches only coordinates owned by exceptional wall vertices, so activity at nonexceptional wall vertices is
unchanged and $V_{S,o}$ has property~1 with the same parts. It has property~2 as well: a part active on $S$ is active
at a nonexceptional wall vertex in the box, so its nonexceptional active wall vertices lie within diameter $a$, and after
the change it has no active exceptional coordinate except the vertex $o$. Finally $\dist(V_0,V_{S,o})\le
\rank(P_{S,o}-P_0)$ by the discussion after \cref{def:disk:readings}.

\emph{A good candidate exists.} Apply \cref{lem:disk:patch}(2) to $V_0$, with $b_1$ in place of $b$ and $a_0=a$; its
hypothesis on parts is property~1. Let $\hat\eta,\hat B$ be its constants, and $\hat S$, $o$ and $\hat P$ its square,
corner wall vertex and changed map, with changed space $\hat V$. The refinement of the lemma does not split any of
our parts. Indeed, write a row $z_i$ of $T_0$, with identity position $\pi_i$, as a sum of elements of the refined
summands. Evaluating at the identity positions shows that the summand containing $\pi_i$ contributes $z_i$ and the
others contribute zero, so $z_i$ lies in one refined summand, and rows sharing a nonzero position lie in the same one.
Our parts are connected components of this sharing relation, so they are not split.

Let $S$ be the concentric half of $\hat S$; its side is at least $\hat\eta r/3$, and for large $r$ it is at distance more
than $a+3$ from every exceptional wall vertex, since these lie outside $\hat S$. The coordinates owned by the wall
vertices of $S$ are untouched by the change of the lemma, so $\mathcal Q_S$ is also the set of parts active on $S$ in
$\hat V$. For $Q\in\mathcal Q_S$ the active wall vertices of $Q$ in $\hat V$, ignoring the vertex $o$, lie within
diameter $a$ and include a wall vertex of $S$, so none of them is exceptional. The map $\hat P$ differs from $P_0$
only at exceptional coordinates, and its values have even weight. So $\hat Pz=P_{S,o}z$ for $z\in T_{0,Q}$, and the
forced change of $(S,o)$ is the restriction of the change of the lemma to $\bigoplus_{Q\in\mathcal Q_S}T_{0,Q}$, of rank
at most $\hat B$.

Let $J$ consist of the steps of the subdivided paths that leave wall vertices of $S$ towards increasing coordinates and
the parts in $\mathcal Q_S$, and let $\hat J$ be the analogous set for $\hat S$ in $\hat V$; then $J\subseteq\hat J$. The projections of $V_{S,o}$ and
$\hat V$ onto $J$ coincide by \cref{lem:diskapp:patch-tables}(4), because both maps agree on the summands of the parts
in $J$. The projection of $\hat V$ on $\hat J$ is regular, so the one on $J$ is
regular by \cref{lem:arith:basic}(1), since $\proj{\hat V}J=\proj{(\proj{\hat V}{\hat J})}J$. So $V_{S,o}$ has
property~3 for this candidate, with a forced change of rank at most $\hat B$.

\emph{Selection.} Give each candidate $(S,o)$ for which $V_{S,o}$ has property~3 the score $\rank(P_{S,o}-P_0)+r/t$,
where $t$ is the side of $S$, and choose one of least score. The candidate above has score at most
$\sigma_0=\hat B+3/\hat\eta$, so the chosen one has a forced change of rank at most $\sigma_0$ and side at least
$r/\sigma_0$. Its space $V=V_{S,o}$ has properties~1--3 with $a$ as above and $\eta=1/\sigma_0$, and
\[
  \dist(\bin L,V)\le b=b_1+\lfloor\sigma_0\rfloor .
\]
\end{proof}

\subsection{Plane topology}\label{sec:diskapp:plane}

This subsection proves \cref{lem:disk:jordan,lem:disk:annulus} and the properties of polygonal sets used later in this
appendix. We use the conventions of \cref{sec:disk:gm}. A \emph{polygonal set}
is a finite union of segments of $\R^2$, given together with these segments. Polygonal arcs and closed curves are
polygonal sets with the segments between consecutive bends, and a drawn graph is the polygonal set of the segments of
all its edges. A \emph{polygonal path} is a sequence of segments $[w_0,w_1],\dots,[w_{k-1},w_k]$, not necessarily an arc,
traversed from $w_0$ to $w_k$; its \emph{bends} are the points $w_j$. We write $\mathbb D_r(p)$ and $\mathbb D^\circ_r(p)$
for the closed and the open round disk of radius $r$ about $p\in\R^2$.

\begin{proof}[Proof of \cref{lem:disk:jordan}(1)]
For $z_0\in\R^2$ let $\iota_{z_0}$ map $z\in\R^2\setminus\{z_0\}$ to $z_0+(z-z_0)/\abs{z-z_0}^2$ and exchange $z_0$ and
$\infty$. It is a homeomorphism of $\mathbb S^2$ onto itself and its own inverse, so it maps the sides of a simple closed curve
onto the sides of its image and preserves closures and boundaries. If $\infty\in C$, we apply $\iota_{z_0}$ for some
$z_0\notin C$; so we may assume $C\subseteq\R^2$.

Let $f$ be a homeomorphism of $C$ onto the unit circle $S^1$. By \cite[Theorem~3.1]{Thomassen} there is a homeomorphism
$F$ of $\R^2$ onto itself with $F|_C=f$. The complement of $S^1$ in $\R^2$ consists of the open unit disk and the set
$\set{z:\abs z>1}$, both connected and both with boundary $S^1$. Hence $\R^2\setminus C$ has exactly two components,
$O_{\mathrm b}=F^{-1}(\set{z:\abs z<1})$ and $O_{\mathrm u}=F^{-1}(\set{z:\abs z>1})$, both with boundary $C$, and
$O_{\mathrm b}$ is bounded, since its closure $F^{-1}(\set{z:\abs z\le1})$ is compact. For large $\rho$ the connected
unbounded set $\set{z:\abs z>\rho}$ misses $C$, so it lies in $O_{\mathrm u}$. Therefore $O_{\mathrm u}\cup\{\infty\}$ is
open in $\mathbb S^2$, and it is connected, since $\infty$ lies in the closure of $O_{\mathrm u}$. So the sides of $C$ are exactly
$O_{\mathrm b}$ and $O_{\mathrm u}\cup\{\infty\}$, each with boundary $C$. Moreover $F$ restricts to a homeomorphism of
the closure of $O_{\mathrm b}$ onto the closed unit disk that extends $f$, and $f$ was arbitrary.

For the other side let $\psi$ be a homeomorphism of $C$ onto $S^1$, and choose $z_0\in O_{\mathrm b}$. The curve
$C'=\iota_{z_0}(C)$ lies in $\R^2$, and $\iota_{z_0}$ maps $O_{\mathrm u}\cup\{\infty\}$ onto a side of $C'$ that
contains $z_0=\iota_{z_0}(\infty)$ and misses $\infty=\iota_{z_0}(z_0)$. By the previous paragraph, applied to $C'$,
this is the bounded side of $C'$, and its closure has a homeomorphism $\varphi$ onto the closed unit disk extending
$\psi\circ\iota_{z_0}^{-1}|_{C'}$. Then $\varphi\circ\iota_{z_0}$ maps the closure of $O_{\mathrm u}\cup\{\infty\}$
homeomorphically onto the closed unit disk and extends $\psi$.
\end{proof}

\begin{lemma}[Local structure]\label{lem:diskapp:plane-local}
Let $\Xi$ be a polygonal set whose segments pairwise meet at most in a common end, and let $p\in\R^2$.
\begin{enumerate}
  \item There is $r_0>0$ such that for every $r\in(0,r_0]$ the set $\mathbb D_r(p)\cap\Xi$ is the union of radii of
  $\mathbb D_r(p)$ in distinct directions: one along each segment of $\Xi$ with end $p$, and two opposite ones along a
  segment containing $p$ in its relative interior. The open disk $\mathbb D^\circ_r(p)$ minus these radii is the union
  of the open sectors between angularly consecutive radii (all of $\mathbb D^\circ_r(p)$ if there is no radius), and
  each of them is connected.
  \item If $\Xi$ is a polygonal closed curve and $p\in\Xi$, there are exactly two radii, and the two open sectors lie
  in different sides of $\Xi$.
  \item Let $\Xi$ be a graph $\Gamma$ drawn in $\mathbb S^2$, and let $e$ be an edge. For every point $p$ of $e$ that is neither
  an end nor a bend of $e$, and $r$ as in part~1 and smaller than the distance from $p$ to every isolated vertex of
  $\Gamma$, the two open half-disks of $\mathbb D^\circ_r(p)\setminus\Gamma$ lie
  in faces $f_1,f_2$ of $\Gamma$, and the unordered pair $\set{f_1,f_2}$ does not depend on $p$. We call $f_1$ and
  $f_2$ the two \emph{sides} of $e$; they may coincide.
  \item In part~3, let $q$ be a vertex of degree at least one and $r$ as in part~1. Every sector of $\mathbb D^\circ_r(q)\setminus\Gamma$ lies
  in a face, there is one radius for every end of an edge at $q$, and the two sectors next to the radius of an end of
  $e$ lie in the two sides of $e$ (they are the same sector, and both sides of $e$ are the same face, if $q$ has degree
  one).
\end{enumerate}
\end{lemma}

\begin{proof}
For part~1 take $r_0$ smaller than the distance from $p$ to every segment of $\Xi$ not containing $p$ and to every end
other than $p$ of every segment containing $p$. A segment containing $p$ then meets $\mathbb D_r(p)$ in a radius or in a
diameter. These radii have pairwise different directions, since segments meet at most in a common end; in particular a
segment containing $p$ in its relative interior is the only segment containing $p$. An open circular sector is path
connected.

For part~2, a point of a polygonal closed curve is a bend, the common end of exactly two segments, or lies in the
relative interior of exactly one segment; in both cases there are two radii. Each of the two sectors is connected and
misses $\Xi$, so it lies in one side. By \cref{lem:disk:jordan}(1), $p$ lies in the boundary of both sides, so both
sides meet $\mathbb D^\circ_r(p)\setminus\Xi$, which is the union of the two sectors. Hence the sectors lie in different
sides.

For part~3, each of the two half-disks is connected and misses $\Gamma$, so it lies in one face. If $p'$ lies on the same
segment of $e$ as $p$ and $\mathbb D^\circ_{r'}(p')\subseteq\mathbb D^\circ_r(p)$, the two half-disks at $p'$ lie in the
two half-disks at $p$, on the same sides of the segment; so the pair of faces is constant near $p$. If $p$ is a bend of
$e$ other than its ends, the two radii of part~1 lie along the two segments of $e$ at $p$, and for a point $p'$ on either
radius and $r'$ small the two half-disks at $p'$ lie one in each of the two sectors at $p$. So for all such $p'$ the pair
of faces is the pair of faces of these two sectors. Hence the pair is locally constant on $e$ without its ends, which is
connected (for a loop, a closed curve minus a point), and so it is constant. Part~4 follows in the same way: the radii at
$q$ are the first segments of the edges at $q$ and, for a loop, also its last segment, and for a point $p'$ on the radius
of an end of $e$ the two half-disks at $p'$ lie in the two sectors next to that radius.
\end{proof}

We say that a polygonal path $\zeta$ meets a polygonal set $\Xi$ \emph{in general position} if $\zeta$ passes through
points of $\Xi$ only finitely often, and each time it does so in the relative interior of one of its segments, at a
point that is not an end of a segment of $\Xi$, and this segment of $\zeta$ is parallel to no segment of $\Xi$ through
the point.

\begin{lemma}[Polygonal paths]\label{lem:diskapp:plane-paths}
\leavevmode
\begin{enumerate}
  \item Every polygonal path from $x$ to $y\ne x$ contains a polygonal arc from $x$ to $y$ whose bends are bends of
  the path or points lying on two segments of the path.
  \item Let $O\subseteq \mathbb S^2$ be open and connected, let $\Xi$ be a polygonal set, and let $x\ne y$ be points of
  $O\setminus(\Xi\cup\{\infty\})$. Then $O$ contains a polygonal arc from $x$ to $y$ that meets $\Xi$ in general position.
  \item Let $\mathbb D$ be a polygonal closed disk. Any two distinct points of $\partial\mathbb D$, and any point of
  $\partial\mathbb D$ and any point of $\operatorname{int}\mathbb D\setminus\{\infty\}$, are joined by a polygonal arc whose
  other points lie in $\operatorname{int}\mathbb D$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~1 is proved by induction on the number $k$ of segments $[w_0,w_1],\dots,[w_{k-1},w_k]$ of the path, with $w_0=x$
and $w_k=y$. If $k=1$ or $w_1=y$, the segment $[x,y]$ is the arc. Otherwise, by induction, the path from $w_1$ contains
an arc $A'$ from $w_1$ to $y$ with bends as stated. Let $p$ be the first point of $[w_0,w_1]$, traversed from $w_0$, that
lies on $A'$; it exists since $A'$ is compact and contains $w_1$. Then $[w_0,p]$ followed by the part of $A'$ from $p$ to
$y$ is a polygonal arc, since $[w_0,p]$ meets $A'$ only in $p$, and its new bend $p$ is $w_1$ or lies on $[w_0,w_1]$ and
on a later segment.

For part~2, the set $O'=O\setminus\{\infty\}$ is connected: if $\infty\in O$, a set $\set{z:\abs z>\rho}$ lies in $O'$
and is connected, so a separation of $O'$ would extend to one of $O$ by adding $\infty$ to the part containing that set.
Being joined by a polygonal path in $O'$ is an equivalence relation on $O'$ whose classes are open, since round disks
are convex; as $O'$ is connected, there is a polygonal path in $O'$ from $x$ to $y$, which we may take with $k\ge2$
segments by inserting a bend. Choose $\varepsilon_0>0$ such that the points at distance less than $\varepsilon_0$ from its
segments lie in $O'$. Replace $w_1,\dots,w_{k-1}$ in turn by points $w'_j$ with $\abs{w'_j-w_j}<\varepsilon_0$, writing
$w'_0=x$ and $w'_k=y$, such that $w'_j\notin\Xi\cup\set y$ and the following holds for the new segment $s_j=[w'_{j-1},w'_j]$, and also for
$s_k=[w'_{k-1},y]$ when $j=k-1$: it contains no end of a segment of $\Xi$, it is parallel to no segment of $\Xi$, it is
not collinear with an earlier segment, and it shares no point of $\Xi$ with an earlier segment. Given the earlier
choices, these conditions exclude finitely many lines through $w'_{j-1}$ (for $s_k$, through $y$): the lines parallel
to segments of $\Xi$, and the lines through ends of segments of $\Xi$, through earlier bends, and through the points of
$\Xi$ on earlier segments, which are finitely many by the second condition. As $\Xi$ has empty interior, the choices
exist, and the new path lies in $O'$. For $j=k-1$ the condition that $s_k$ is not collinear with $s_{k-1}$ excludes the
line through $w'_{k-2}$ and $y$, a line since $w'_{k-2}\ne y$; then $s_{k-1}$ and $s_k$ meet only in $w'_{k-1}\notin\Xi$.
It meets $\Xi$ in finitely many points, each in the relative interior of
one of its segments, at no end of a segment of $\Xi$ and on no segment of $\Xi$ parallel to its own, and two of its
segments meet only in points off $\Xi$. By part~1 it contains a polygonal arc from $x$ to $y$, whose bends are
therefore off $\Xi$; this arc meets $\Xi$ in general position.

For part~3 let $u\in\partial\mathbb D$. By \cref{lem:diskapp:plane-local}(2) for $\partial\mathbb D$, one of the two open
sectors at $u$ lies in $\operatorname{int}\mathbb D$, and a segment $[u,u']$ into that sector has all points but $u$ in
$\operatorname{int}\mathbb D$. For two distinct points $u,v\in\partial\mathbb D$ take such disjoint segments $[u,u']$ and
$[v,v']$, and by part~2 (with $\Xi=\emptyset$) a polygonal arc from $u'$ to $v'$ in $\operatorname{int}\mathbb D$. By part~1
the path from $u$ through $u'$, this arc and $v'$ to $v$ contains a polygonal arc from $u$ to $v$, and all its points
other than $u$ and $v$ lie in $\operatorname{int}\mathbb D$. For $u\in\partial\mathbb D$ and $w\in\operatorname{int}
\mathbb D\setminus\{\infty\}$ the same argument applies to $[u,u']$ and an arc from $u'$ to $w$.
\end{proof}

\begin{lemma}[Crossing parity]\label{lem:diskapp:plane-parity}
Let $C$ be a polygonal closed curve and $\zeta$ a polygonal arc whose ends are not on $C$ and which meets $C$ in general
position. Then the ends of $\zeta$ lie on the same side of $C$ if and only if $\zeta$ meets $C$ in an even number of
points.
\end{lemma}

\begin{proof}
Between two consecutive points of $\zeta\cap C$, and before the first and after the last, $\zeta$ misses $C$ and stays
in one side. At a point $p\in\zeta\cap C$, which lies in the relative interior of a single segment of $C$, the set
$\mathbb D^\circ_r(p)\setminus C$ consists, for small $r$, of two open half-disks in different sides of $C$
(\cref{lem:diskapp:plane-local}(2)). The segment of $\zeta$ through $p$ is not parallel to that segment of $C$, so just
before $p$ it runs in one half-disk and just after $p$ in the other. Hence $\zeta$ changes sides exactly at the points
of $\zeta\cap C$.
\end{proof}

\begin{proof}[Proof of \cref{lem:disk:jordan}(2)]
Write $C=\partial\mathbb D$ and $\mathbb D^*=\mathbb S^2\setminus\mathbb D$ for the other side of $C$. For $i=1,2$ the set $C_i=A\cup B_i$
is a polygonal closed curve, since $A$ and $B_i$ are polygonal arcs meeting only in $x$ and $y$. The side $\mathbb D^*$ is
connected and misses $C_i$; let $\mathbb D_i^*$ be the side of $C_i$ that contains it and $\mathbb D_i^\circ$ the other side.

First, $\mathbb D_i^\circ\subseteq\operatorname{int}\mathbb D\setminus A$. Let $q\in B_{3-i}\setminus\{x,y\}$. An open round
disk about $q$ that misses the compact set $C_i$ lies in one side of $C_i$, and it meets $\mathbb D^*$, since $q$ lies in the
boundary of $\mathbb D^*$; so $q\in\mathbb D_i^*$. Hence $\mathbb D_i^\circ$ misses $\mathbb D^*$, $C_i$ and $B_{3-i}$, and as
$\mathbb S^2=\mathbb D^*\cup C\cup\operatorname{int}\mathbb D$ and $C=B_i\cup B_{3-i}$, it lies in $\operatorname{int}\mathbb D\setminus A$.

Second, $\mathbb D_1^\circ\subseteq\mathbb D_2^*$, so that $\mathbb D_1^\circ$ misses $\mathbb D_2^\circ$ and $C_2$. Indeed, by the
first step $\mathbb D_1^\circ$ misses $C_2=A\cup B_2$, so it lies in one side of $C_2$. The points of $B_1\setminus\{x,y\}$
lie in the closure of $\mathbb D_1^\circ$, whose boundary is $C_1$, and in the open set $\mathbb D_2^*$ by the first step; so
$\mathbb D_1^\circ$ meets $\mathbb D_2^*$. By symmetry $\mathbb D_2^\circ\subseteq\mathbb D_1^*$ misses $C_1$.

Third, $\operatorname{int}\mathbb D\setminus A\subseteq\mathbb D_1^\circ\cup\mathbb D_2^\circ$. Otherwise the open set
$\operatorname{int}\mathbb D\cap\mathbb D_1^*\cap\mathbb D_2^*$ is not empty; choose $z\ne\infty$ in it and $w\in\mathbb D^*\setminus
\{\infty\}$. By \cref{lem:diskapp:plane-paths}(2), for the polygonal set $C\cup A$ with the segments of $C$ and of $A$,
there is a polygonal arc $\zeta$ from $z$ to $w$ meeting $C\cup A$ in general position. It then meets each of $C$, $C_1$
and $C_2$ in general position, since the bends of these curves are bends of $C$ or of $A$. Let $a$, $b_1$, $b_2$ be the
numbers of points of $\zeta$ on $A$, $B_1$, $B_2$; the arc avoids $x$ and $y$, which are ends of segments of $A$. By
\cref{lem:diskapp:plane-parity}, $a+b_1$ and $a+b_2$ are even, since $z$ and $w$ lie in $\mathbb D_1^*$ and in $\mathbb D_2^*$,
and $b_1+b_2$ is odd, since $z\in\operatorname{int}\mathbb D$ and $w\in\mathbb D^*$. This is impossible.

So $\operatorname{int}\mathbb D\setminus A$ is the union of the disjoint nonempty connected open sets $\mathbb D_1^\circ$ and
$\mathbb D_2^\circ$, which are therefore its components. By part~1 the closure $\mathbb D_i$ of $\mathbb D_i^\circ$ is
$\mathbb D_i^\circ\cup C_i$, a polygonal closed disk with boundary $C_i$. The two closures cover
$\operatorname{int}\mathbb D\cup A\cup B_1\cup B_2=\mathbb D$, and $\mathbb D_1\cap\mathbb D_2=C_1\cap C_2=A$, since
$\mathbb D_1^\circ\cap\mathbb D_2^\circ$, $\mathbb D_1^\circ\cap C_2$ and $C_1\cap\mathbb D_2^\circ$ are empty.
\end{proof}

\begin{proof}[Proof of \cref{lem:disk:annulus}]
Write $\operatorname{Ann}$ for the closed annulus and $C_j=\partial\mathbb D_j$. The set $\mathbb D_1^*=\mathbb S^2\setminus\operatorname{int}
\mathbb D_1$ is the closure of the other side of $C_1$, a polygonal closed disk with interior $\mathbb S^2\setminus\mathbb D_1$, which
contains $\mathbb D_2$.

\emph{Two arcs.} Choose $p_j\in\operatorname{int}\mathbb D_j\setminus\{\infty\}$ for $j=1,2$ and a vector $v\in\R^2$ that is
not parallel to $p_2-p_1$ and so short that $p_j+v\in\operatorname{int}\mathbb D_j$. For $t\in\{0,1\}$ traverse the
segment from $p_1+t v$ to $p_2+t v$. Let $b_t$ be its first point in $\mathbb D_2$, and $a_t$ its last
point in $\mathbb D_1$ before $b_t$; they exist since the disks are closed, and $a_t\in C_1$ and
$b_t\in C_2$ since the interiors are open. The points of $[a_t,b_t]$ other than its ends lie in neither
disk. The segments $A_1=[a_0,b_0]$ and $A_2=[a_1,b_1]$ lie on distinct parallel lines. So they are disjoint polygonal
arcs in $\operatorname{Ann}$, each joining $C_1$ to $C_2$ and meeting $C_1\cup C_2$ only in its ends.

\emph{Two disks.} Let $\mathcal A,\mathcal A'$ be the two arcs of $C_2$ between $b_0$ and $b_1$, and $\vartheta_1,\vartheta_2$
the two arcs of $C_1$ between $a_0$ and $a_1$. The polygonal arc $A_0=A_1\cup\mathcal A\cup A_2$ joins $a_0$ to $a_1$, and its other
points lie in $\operatorname{int}\mathbb D_1^*$. By \cref{lem:disk:jordan}(2), $\mathbb D_1^*$ is the union of two polygonal
closed disks $\mathbb D_{\mathrm L}$ and $\mathbb D'$ with boundaries $A_0\cup\vartheta_1$ and $A_0\cup\vartheta_2$, meeting
exactly in $A_0$, whose interiors are the components of $\operatorname{int}\mathbb D_1^*\setminus A_0$; we name
$\vartheta_1,\vartheta_2$ so that the connected set $\operatorname{int}\mathbb D_2$, which misses $A_0$, lies in $\operatorname{int}\mathbb D'$. The
points of $\mathcal A'$ other than $b_0,b_1$ lie in $\operatorname{int}\mathbb D_1^*\setminus A_0$, and indeed in
$\operatorname{int}\mathbb D'$: a point of $\mathcal A'$ in the open set $\operatorname{int}\mathbb D_{\mathrm L}$ would have a
neighborhood in $\operatorname{int}\mathbb D_{\mathrm L}$, and this neighborhood would meet $\operatorname{int}\mathbb D_2$,
whose boundary is $C_2$. So $\mathcal A'$ is a polygonal arc in $\mathbb D'$ with its ends on $\partial\mathbb D'$ and its other
points in $\operatorname{int}\mathbb D'$, and the two arcs of $\partial\mathbb D'$ between its ends are $\mathcal A$ and
$A_1\cup\vartheta_2\cup A_2$. By \cref{lem:disk:jordan}(2), $\mathbb D'$ is the union of two polygonal closed disks meeting
exactly in $\mathcal A'$, one bounded by $\mathcal A\cup\mathcal A'=C_2$ and the other, $\mathbb D_{\mathrm R}$, by
$A_1\cup\vartheta_2\cup A_2\cup\mathcal A'$. The interior of the first is a side of $C_2$ that misses
$\operatorname{int}\mathbb D_1$, so it is not the side $\mathbb S^2\setminus\mathbb D_2$, and the first disk is $\mathbb D_2$.

Hence $\mathbb D_1^*=\mathbb D_{\mathrm L}\cup\mathbb D_2\cup\mathbb D_{\mathrm R}$. The set $\operatorname{int}\mathbb D_2$ misses
$\mathbb D_{\mathrm L}$, since it lies in $\operatorname{int}\mathbb D'$, and it misses $\mathbb D_{\mathrm R}$, which meets
$\mathbb D_2$ only in $\mathcal A'$. So $\operatorname{Ann}=\mathbb D_1^*\setminus\operatorname{int}\mathbb D_2=\mathbb D_{\mathrm L}\cup\mathbb D_{\mathrm R}$.
Moreover $\mathbb D_{\mathrm L}\cap\mathbb D_{\mathrm R}\subseteq\mathbb D_{\mathrm L}\cap\mathbb D'=A_0$, and
$\mathbb D_{\mathrm R}\cap\mathcal A\subseteq\mathcal A\cap\mathcal A'=\{b_0,b_1\}$; so $\mathbb D_{\mathrm L}\cap\mathbb D_{\mathrm R}=A_1\cup A_2$,
as both boundaries contain $A_1\cup A_2$.

\emph{The map.} Let $S^1_+$ and $S^1_-$ be the closed half-circles of $S^1$ where the second coordinate is at least,
respectively at most, zero. Each of $S^1_\pm\times[0,1]$ is homeomorphic to a rectangle, and hence to the closed unit disk by a
homeomorphism taking its boundary, formed by $\{\pm1\}\times[0,1]$ and the two half-circles at heights $0$ and $1$, onto
the unit circle. Fix homeomorphisms of $A_1$ onto $\{1\}\times[0,1]$ with $a_0\mapsto(1,0)$ and $b_0\mapsto(1,1)$, of
$A_2$ onto $\{-1\}\times[0,1]$ with $a_1\mapsto(-1,0)$ and $b_1\mapsto(-1,1)$, of $\vartheta_1$ and $\mathcal A$ onto the
half-circles of $S^1_+\times[0,1]$ at heights $0$ and $1$, and of $\vartheta_2$ and $\mathcal A'$ onto those of
$S^1_-\times[0,1]$, agreeing at the ends. They combine to homeomorphisms of $\partial\mathbb D_{\mathrm L}$ onto the boundary
of $S^1_+\times[0,1]$ and of $\partial\mathbb D_{\mathrm R}$ onto that of $S^1_-\times[0,1]$. By \cref{lem:disk:jordan}(1)
these extend to homeomorphisms $\mathbb D_{\mathrm L}\to S^1_+\times[0,1]$ and $\mathbb D_{\mathrm R}\to S^1_-\times[0,1]$.
They agree on $\mathbb D_{\mathrm L}\cap\mathbb D_{\mathrm R}=A_1\cup A_2$, which they map onto $\{\pm1\}\times[0,1]$, the
intersection of the two,
so together they form a continuous bijection $\operatorname{Ann}\to S^1\times[0,1]$, which is a homeomorphism. It maps
$C_1=\vartheta_1\cup\vartheta_2$ onto $S^1\times\{0\}$ and $C_2=\mathcal A\cup\mathcal A'$ onto $S^1\times\{1\}$.
\end{proof}

\begin{lemma}[Fans]\label{lem:diskapp:plane-fan}
Let $\mathbb D$ be a polygonal closed disk, $d\ge2$, and $x_1,\dots,x_d$ distinct points of $\partial\mathbb D$, numbered so
that the arcs into which they cut $\partial\mathbb D$ are $\alpha_1,\dots,\alpha_d$, with $\alpha_j$ from $x_j$ to $x_{j+1}$
(indices modulo $d$). Then there are a point $c\in\operatorname{int}\mathbb D\setminus\{\infty\}$ and polygonal arcs
$Y_1,\dots,Y_d$, with $Y_j$ from $c$ to $x_j$, such that $Y_j\cap Y_l=\{c\}$ for $j\ne l$ and
$Y_j\setminus\{x_j\}\subseteq\operatorname{int}\mathbb D$. Moreover $\mathbb D$ is the union of polygonal closed disks
$F_1,\dots,F_d$ with $\partial F_j=Y_j\cup\alpha_j\cup Y_{j+1}$, whose interiors are pairwise disjoint and miss
$Y_1\cup\dots\cup Y_d$.
\end{lemma}

\begin{proof}
For $2\le j\le d$ let $\alpha^{(j)}_l=\alpha_l$ for $l<j$ and $\alpha^{(j)}_j=\alpha_j\cup\dots\cup\alpha_d$, the arc of
$\partial\mathbb D$ from $x_j$ to $x_1$ that contains no other point $x_l$ with $l\le j$. We construct $c$ and
$Y_1,\dots,Y_j$ with the properties of the lemma for the points $x_1,\dots,x_j$ and the arcs $\alpha^{(j)}_l$, by
induction on $j$.

For $j=2$, take a polygonal arc $A$ from $x_1$ to $x_2$ with its other points in $\operatorname{int}\mathbb D$
(\cref{lem:diskapp:plane-paths}(3)), let $c$ be a point in the relative interior of one of its segments, and let $Y_1,Y_2$ be
the parts of $A$ from $c$ to $x_1$ and to $x_2$. By \cref{lem:disk:jordan}(2), $\mathbb D$ is the union of two polygonal
closed disks bounded by $A\cup\alpha_1$ and $A\cup\alpha^{(2)}_2$, whose interiors are disjoint and miss $A$.

For the step from $j$ to $j+1\le d$, the point $x_{j+1}$ lies on $\alpha^{(j)}_j$ and is not an end of it. Let $F$ be the
disk bounded by $Y_j\cup\alpha^{(j)}_j\cup Y_1$; the points $c$ and $x_{j+1}$ lie on $\partial F$. By
\cref{lem:diskapp:plane-paths}(3) there is a polygonal arc $Y_{j+1}$ from $c$ to $x_{j+1}$ with its other points in
$\operatorname{int}F$. These points miss $\partial\mathbb D$, the earlier arcs, and the interiors of the other disks, all of
which miss $\operatorname{int}F$; so $Y_{j+1}\cap Y_l=\{c\}$ for $l\le j$ and $Y_{j+1}\setminus\{x_{j+1}\}\subseteq
\operatorname{int}\mathbb D$. The two arcs of $\partial F$ between $c$ and $x_{j+1}$ are $Y_j\cup\alpha_j$ and
$\alpha^{(j+1)}_{j+1}\cup Y_1$. By \cref{lem:disk:jordan}(2), $F$ is the union of two polygonal closed disks with
boundaries $Y_j\cup\alpha_j\cup Y_{j+1}$ and $Y_{j+1}\cup\alpha^{(j+1)}_{j+1}\cup Y_1$, whose interiors are disjoint,
miss $Y_{j+1}$ and lie in $\operatorname{int}F$, which misses the other arcs and the other interiors. Replacing $F$ by
these two disks gives the statement for $j+1$.
\end{proof}


The rural divisions of \cref{sec:disk:gm} come with drawings that need not be polygonal. We now show that such a
drawing can be replaced by a polygonal one. An \emph{arc} in a topological space is a subspace homeomorphic to $[0,1]$;
its \emph{ends} are the images of $0$ and $1$. A \emph{simple closed curve} is a subspace homeomorphic to the unit
circle $S^1$. A finite graph is \emph{drawn topologically} in a space $X$ if its vertices are distinct points of $X$,
every edge is an arc in $X$ between its ends (a simple closed curve through its vertex, for a loop), and two edges meet
only in common ends, with no edge passing through another vertex. A \emph{closed disk} is a space $\mathbb D$ together with
a homeomorphism $h$ of $\mathbb D$ onto the closed unit disk $\mathbb D_1(0)$; its \emph{boundary} is
$\partial\mathbb D=h^{-1}(S^1)$. By \cref{lem:disk:jordan}(1), the closure of a side of a simple closed curve $C$ in $\mathbb S^2$ is
a closed disk with boundary $C$. Distinct points $c_1,\dots,c_k$ of a simple closed curve $C$ lie on $C$ \emph{in this
cyclic order} if $k\le2$, or if $k\ge3$ and $C$ is the union of arcs $\alpha_1,\dots,\alpha_k$, where $\alpha_j$ has
ends $c_j$ and $c_{j+1}$ (with $c_{k+1}=c_1$), any two of which meet only in common ends.

\begin{lemma}[Straightening a drawing]\label{lem:diskapp:plane-straighten}
A finite graph drawn topologically in a closed disk has a polygonal drawing in $\R^2$.
\end{lemma}

\begin{proof}
\emph{Reductions.} Let $H$ be drawn topologically in the closed disk $\mathbb D$, and let $h$ be its homeomorphism onto
$\mathbb D_1(0)$. It maps arcs to arcs and simple closed curves to simple closed curves, so we may assume that $H$ is drawn
topologically in $\R^2$, and it suffices to find a polygonal drawing of $H$ that keeps every vertex at its point.

We may also assume that $H$ has no loops. Indeed, choose two distinct points other than its vertex on every loop, and
make them new vertices. Three points of a simple closed curve cut it into three arcs that meet only in common ends, so
every loop becomes a cycle of length three, and the new graph $H_{\mathrm s}$ is drawn topologically in $\R^2$. Suppose
that $H_{\mathrm s}$ has a polygonal drawing with its vertices at their points. For a loop $e$ at $v$, the three polygonal
arcs drawing its new edges meet only in common ends, consecutively. An end of a polygonal arc lies only on its first or
its last segment, so the union of the three arcs, with their segments in order, is a polygonal closed curve through $v$
with at least three segments. These unions, together with the arcs drawing the other edges, draw $H$: a new vertex lies
only on the arcs for its own loop, so the unions meet each other and the other arcs only in common vertices of $H$, and
no union passes through a vertex of $H$ other than $v$.

\emph{Disks at the vertices.} For every edge $e$ fix a homeomorphism
$\lambda_e\colon[0,1]\to e$; its ends $u_e=\lambda_e(0)$ and $v_e=\lambda_e(1)$ are distinct. Choose $r>0$ such that
$\abs{w-w'}>2r$ for distinct vertices $w,w'$, and such that every edge $e$ has distance more than $r$ from every vertex
other than $u_e,v_e$, which is possible as edges are compact and pass through no other vertex. Let $B_w=\mathbb D_r(w)$.
These disks are pairwise disjoint, and $B_w$ meets only the edges at $w$.

For an edge $e$, with $u=u_e$ and $v=v_e$, let $s_e$ be the largest $t\in[0,1]$ with $\lambda_e(t)\in B_u$, and $t_e$ the
smallest $t\ge s_e$ with $\lambda_e(t)\in B_v$. They exist since the disks are closed, and $s_e<t_e$, since $B_u\cap
B_v=\emptyset$. Let $a_e=\lambda_e(s_e)$, $b_e=\lambda_e(t_e)$, and $M_e=\lambda_e([s_e,t_e])$. Then $\abs{a_e-u}=r$, for
otherwise $\lambda_e(t)\in B_u$ for all $t$ slightly larger than $s_e$ (note $s_e<1$, as $v\notin B_u$); likewise
$\abs{b_e-v}=r$. By the choice of $s_e$ and $t_e$, the set $M_e$ meets $B_u$ only in $a_e$, meets $B_v$ only in $b_e$,
and misses every other disk $B_w$; in particular it contains no vertex. Let $S_e^u=[u,a_e]$ and $S_e^v=[b_e,v]$, radii of
$B_u$ and $B_v$, the \emph{segments of $e$ at $u$ and at $v$}.

Let $\mathcal K$ be the family of the sets $\set w$ for $w\in V(H)$, the sets $M_e$, and the segments $S_e^u,S_e^v$ for all
edges $e$. We claim that two members of $\mathcal K$ meet only if one of them is a segment at a vertex $w$ and the other
is $\set w$, or a segment at $w$, which then meets it only in $w$, or the set $M_e$ of the edge $e$ of the first segment.
Indeed, $\set w$ misses every $M_e$ and every segment at another vertex, which lies in another disk. Segments at
distinct vertices lie in disjoint disks. Two distinct segments at the same vertex $u$ belong to distinct edges $e,f$ and
are radii of $B_u$ to the points $a$ of $e$ and $a'$ of $f$ on the boundary circle; these points are not vertices, so
$a\ne a'$, as $e$ and $f$ meet only in vertices, and the two radii meet only in $u$. For distinct edges $e,f$, the sets
$M_e\subseteq e$ and $M_f\subseteq f$ are disjoint, since a common point would be a vertex. Finally let $S$ be a segment
of an edge $f\ne e$ at a vertex $w$. If $w$ is not an end of $e$, then $S\subseteq B_w$ misses $M_e$. Otherwise $M_e$
meets $B_w$ in a single point $p$ of $e$ on the boundary circle, and $S$ meets that circle only in a point $p'$ of $f$;
both are not vertices, so $p\ne p'$, and $S$ misses $M_e$. This proves the claim. Choose $\varepsilon_0>0$ smaller than half
the distance between any two disjoint members of $\mathcal K$, and let $\operatorname{Nb}(M_e)$ be the set of points at
distance less than $\varepsilon_0$ from $M_e$.

\emph{New edges.} Fix an edge $e$, with $u=u_e$ and $v=v_e$. As $\lambda_e$ is uniformly continuous, there are numbers
$s_e=\tau_0<\tau_1<\dots<\tau_m=t_e$ such that each set $\lambda_e([\tau_{l-1},\tau_l])$ has diameter less than $\varepsilon_0$.
Consider the polygonal path from $u$ to $a_e$, then through $\lambda_e(\tau_1),\dots,\lambda_e(\tau_{m-1})$ to $b_e$, and on
to $v$; its consecutive bends are distinct, as $\lambda_e$ is injective and $u\ne a_e$, $b_e\ne v$. The segment
$[\lambda_e(\tau_{l-1}),\lambda_e(\tau_l)]$ has length less than $\varepsilon_0$, so its points have distance less than
$\varepsilon_0$ from $\lambda_e(\tau_{l-1})\in M_e$. Hence the path lies in $S_e^u\cup\operatorname{Nb}(M_e)\cup S_e^v$. By
\cref{lem:diskapp:plane-paths}(1) it contains a polygonal arc $e'$ from $u$ to $v$, and
\[
  e'\subseteq S_e^u\cup\operatorname{Nb}(M_e)\cup S_e^v.
\]

\emph{The new drawing.} Keep every vertex at its point and draw every edge $e$ as $e'$. This is a polygonal drawing of
$H$. Let $e\ne f$ be edges. A segment of $e$ and a segment of $f$ meet at most in a common end of $e$ and $f$. A
segment $S$ of $e$ misses $\operatorname{Nb}(M_f)$, since $S$ and $M_f$ are disjoint members of $\mathcal K$ and so have
distance more than $2\varepsilon_0$; and $\operatorname{Nb}(M_e)$ misses $\operatorname{Nb}(M_f)$ for the same reason. Hence $e'\cap f'$ consists of
common ends of $e$ and $f$. A vertex $w$ other than $u_e,v_e$ lies neither on the segments of $e$ nor in
$\operatorname{Nb}(M_e)$, since $\set w$ is disjoint from these members of $\mathcal K$; so $e'$ does not pass through $w$. This
completes the proof.
\end{proof}

\subsection{A flat wall with an apex}\label{sec:diskapp:apex}

This subsection proves \cref{thm:disk:apex}. We first fix conventions on splits of binary spaces and on walls, then
prove three lemmas (mixed bricks, exposed linear forms, and trees on triangles), and then give the proof in fourteen
steps.

\emph{Splits and components.} Let $V$ be a binary space on a finite set $E$. For $Y\subseteq E$ we say that $V$
\emph{splits along} $Y$ if $V=\sect VY\oplus\sect V{(E\setminus Y)}$, vectors being extended by zero; equivalently,
the zero extension of $x|_Y$ lies in $V$ for every $x\in V$, or $\conn_V(Y)=0$. If $V$ splits along $Y$ and along
$Y'$, it splits along $Y\cap Y'$, since the zero extension of $x|_{Y\cap Y'}$ is obtained by restricting $x$ to $Y$
and the result to $Y'$. Hence there is a finest partition of $E$ into nonempty sets along each of which $V$ splits;
its classes are the \emph{components} of $V$, and $V$ is \emph{connected} if $E\ne\emptyset$ and $E$ is its only
component. A vector of $V$ is \emph{elementary} if it is nonzero and its support is inclusion-minimal among the
supports of the nonzero vectors of $V$. We use the following properties.
\begin{enumerate}
  \item[(F1)] If $V$ splits along $Y$, then $V^\perp$ splits along $Y$, and $\proj V{E'}$ and $\sect V{E'}$ split
  along $Y\cap E'$ for every $E'\subseteq E$: if $V=V_1\oplus V_2$, then $V^\perp=V_1^\perp\oplus V_2^\perp$, and
  projections and sections act on the two factors separately. So $V$ and $V^\perp$ have the same components, and two
  elements in one component of $\proj V{E'}$ or of $\sect V{E'}$ lie in one component of~$V$.
  \item[(F2)] The support of an elementary vector of $V$ lies in one component of $V$: if $x=x_1+x_2$ along a split,
  then $x_1$ and $x_2$ are vectors of $V$ with supports inside that of $x$.
  \item[(F3)] With $r_V(Y)=\dim\proj VY$, we have $\conn_V(Y)=r_V(Y)+r_V(E\setminus Y)-\dim V$, which is the dimension
  of the intersection of the spans of the coordinate functionals of $Y$ and of $E\setminus Y$ in the dual space of
  $V$. In particular $\proj V{(Y_1\cup Y_2)}$ splits along $Y_1$, for disjoint $Y_1,Y_2$, exactly when
  $r_V(Y_1)+r_V(Y_2)=r_V(Y_1\cup Y_2)$. If $V=V_1\oplus V_2$ along $E_1\sqcup E_2$, then
  $\conn_V(Y)=\conn_{V_1}(Y\cap E_1)+\conn_{V_2}(Y\cap E_2)$.
  \item[(F4)] For $Y\subseteq E$ we have $(\proj VY)^\perp=\sect{(V^\perp)}Y$ inside $\F_2^Y$, and $r_{V^\perp}(Y)=\abs Y-\dim V+r_V(E\setminus Y)$.
  \item[(F5)] If $V'$ is a minor of $V$ on $E'\subseteq E$, then $\conn_{V'}(Y\cap E')\le\conn_V(Y)$ for all $Y$
  (\cref{lem:arith:basic}). If $\dist(V,V')\le t$ on the same elements, then
  $\abs{\conn_V(Y)-\conn_{V'}(Y)}\le2t$: passing from $V$ to $V\cap V'$, of codimension at most $t$, lowers the total
  dimension by the codimension and each projection dimension by at most as much, so it changes $\conn$ by at most
  $t$; the same holds from $V'$.
\end{enumerate}

\emph{Graphs and walls.} We identify a set of edges with its indicator vector. For a graph $H$ and a set $y$ of edges,
$\operatorname{odd}(y)$ is the set of vertices of odd degree in $y$; then $\sum_{e\in y}(\nabla a)_e=\sum_{v\in
\operatorname{odd}(y)}a_v$ for every potential $a$. The cycle space $\cyc(H)=\cut(H)^\perp$ consists of the sets $y$
with $\operatorname{odd}(y)=\emptyset$. In a connected graph every vertex set of even size is $\operatorname{odd}(y)$
for some $y$: pair its vertices, join each pair by a path, and add the paths modulo two. Contracting an edge $e$
replaces $\cut(H)$ by its section on $E(H)\setminus\set e$ and $\cyc(H)$ by its projection; deleting $e$ does the
reverse. In the elementary wall $\wall_h$ on $[2h]\times[h]$, the \emph{bricks} are the $6$-cycles bounded by two
consecutive vertical edges between two consecutive rows; in a subdivided wall a brick is the corresponding subdivided
cycle, and its six subdivided paths are its \emph{wall edges}. The edges of a subdivided wall $H$, its steps in
\cref{sec:disk:walls}, are called \emph{subedges} here, and the \emph{location} of a subedge on the subdivided path of a
wall edge $uv$ is $\set{u,v}$. We use these properties of a subdivided wall of order $h\ge2$.
\begin{enumerate}
  \item[(W1)] The bricks can be indexed by $(j,l)\in[h-1]^2$, the \emph{row} $j$ and the \emph{index} $l$ (counted from
  the left), so that bricks $(j,l)$ and $(j,l+1)$ share a vertical wall edge and bricks $(j,l)$ and $(j+1,l)$ share a
  horizontal wall edge. Indeed, each pair of consecutive rows carries $h$ vertical edges, and those of consecutive row
  pairs are offset by one column, so bricks with equal index in consecutive rows overlap in one horizontal edge.
  \item[(W2)] Every subedge lies in a brick, every wall vertex lies in at most three bricks, and every brick meets at most
  twelve other bricks (through its six wall vertices; subdivision vertices lie only in the bricks of their wall edge).
  Every brick lies within distance two of each of its wall vertices, distances being measured in the maximum norm of
  the coordinates.
  \item[(W3)] Let $\mathcal W$ be the set of wall vertices in a coordinate rectangle, or in the difference of two nested
  coordinate rectangles whose boundaries are at distance at least four, all inside the coordinate box of the wall and
  of width and height at least four. The subedges whose locations meet $\mathcal W$ form a connected subgraph that
  contains all vertices owned by wall vertices of $\mathcal W$. The bricks whose six wall vertices lie in $\mathcal W$
  form a family that is connected under sharing a wall edge, and their union contains every subedge and every vertex
  that lies on a wall edge with both ends at distance at least three from the wall vertices outside $\mathcal W$. For a
  rectangle, the statements on subedges follow from (W1) and (W2). For the bricks, in each pair of consecutive rows the
  bricks inside the rectangle form a run of consecutive indices, nonempty since the width is at least four, and
  consecutive bricks of a run share a vertical wall edge. The leftmost bricks of the runs of two consecutive row pairs
  start in columns that differ by one, because the vertical edges of consecutive row pairs are offset by one column, so
  they share a horizontal wall edge; hence the family is connected. A difference of nested rectangles is the union of
  four rectangles of width and height at least four, consecutive ones overlapping in rectangles of width and height at
  least four.
\end{enumerate}

\begin{lemma}[Mixed bricks]\label{lem:diskapp:apex-bricks}
Let $H$ be a subdivided wall of order $h\ge2$, and let $V$ be a binary space on a set $E\supseteq E(H)$ such that the
nonzero vectors of $V^\perp$ supported in $E(H)$ are exactly the nonempty sets $y\subseteq E(H)$ with
$\operatorname{odd}(y)=\emptyset$. Let $Y\subseteq E$ with $\conn_V(Y)\le k$, and call a brick \emph{mixed} if it has
subedges in $Y$ and in $E\setminus Y$.
\begin{enumerate}
  \item At most $13k$ bricks are mixed.
  \item If $h>13k+1$, then for some side $Y'\in\set{Y,E\setminus Y}$ all bricks except at most $(13k)^2$ have no
  subedge in $Y'$, and the subedges in $Y'$ lie on at most $6(13k)^2$ wall edges. If moreover $(h-1)^2>2(13k)^2$, this side is
  unique.
  \item The branch-width of $\cut(\wall_h)$, and of its orthogonal complement, is at least $(h-1)/32$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $B_1,\dots,B_m$ be vertex-disjoint mixed bricks, and let $\chi_j\in V^\perp$ be the indicator of the subedges
of $B_j$. The vectors $\chi_j|_Y$ lie in $\proj{(V^\perp)}Y$, whose quotient by $\sect{(V^\perp)}Y$ has dimension
$\conn_{V^\perp}(Y)=\conn_V(Y)$. Their classes are independent: if $\sum_{j\in I}\chi_j|_Y$ were the restriction of a
vector $d\in V^\perp$ supported in $Y$, then $\sum_{j\in I}\chi_j-d=\sum_{j\in I}\chi_j|_{E\setminus Y}$ would be a
vector of $V^\perp$ supported in $E(H)$, hence a set without odd vertices; but it is a union of nonempty proper subsets
of the cycles $B_j$, which are vertex-disjoint, and each such subset has a vertex of odd degree, so $I=\emptyset$.
Hence $m\le k$. A maximal family of vertex-disjoint mixed bricks therefore has at most $k$ members, and by (W2) every
mixed brick is one of them or meets one of them, so there are at most $13k$ mixed bricks.

(2) Call a row or an index \emph{affected} if it contains a mixed brick; at most $13k$ rows and at most $13k$ indices
are affected, and $h-1>13k$ leaves some of each unaffected. An unmixed brick has all its subedges on one side, and two
unmixed bricks sharing a wall edge have the same side. By (W1) the bricks of an unaffected row, and those of an
unaffected index, all lie on one side, and an unaffected row and an unaffected index meet in a brick. So all bricks of
unaffected rows and unaffected indices lie on one common side, $E\setminus Y'$ say. Every other brick lies in an
affected row and has an affected index, so there are at most $(13k)^2$ of them. Every subedge of $Y'$ lies in a
brick (W2) that is not entirely on the side $E\setminus Y'$, so the subedges of $Y'$ lie on the at most $6(13k)^2$ wall edges of
these bricks. If both sides had the property, every brick but at most $2(13k)^2$ would have no subedge at all, which is
impossible when $(h-1)^2>2(13k)^2$.

(3) Every tree with all inner degrees three and $n\ge2$ leaves has an edge with at least $n/3$ leaves on each side.
Otherwise orient every edge towards its side with more than $2n/3$ leaves; following the orientation we reach a vertex
all of whose edges point to it. It is not a leaf, so it has three branches, each with fewer than $n/3$ leaves, which
is impossible. The wall $\wall_h$ has $(h-1)^2$ bricks with six edges each, and every edge lies in at most two bricks,
so it has at least $3(h-1)^2$ edges. Take a tree as above on its edges, a balanced edge with sides $Y$ and
$E\setminus Y$, and put $k=\conn_{\cut(\wall_h)}(Y)$. If $h\le13k+1$, then $k\ge(h-1)/13$. Otherwise part~(2), applied
to $V=\cut(\wall_h)$, whose complement is the cycle space, gives a side with at most $6(13k)^2$ edges, while both
sides have at least $(h-1)^2$ edges; so $(h-1)^2\le1014k^2$ and $k\ge(h-1)/32$. The orthogonal complement has the same
connectivity function.
\end{proof}

\begin{lemma}[Exposed linear forms]\label{lem:diskapp:apex-forms}
\begin{enumerate}
  \item Let $V$ be a connected binary space and $\psi_1,\psi_2$ nonzero linear functionals on $V$. Then some
  elementary vector $t$ of $V$ has $\psi_1(t)=\psi_2(t)=1$.
  \item Let $V_0\le V\le\F_2^Y$ with $V_0$ connected on $Y$ and $\dim(V/V_0)\le2$, and put $\mathfrak C=V/V_0$. For
  every nonzero linear form $f$ on $\mathfrak C$ there is an elementary vector $t$ of $V_0^\perp$ with $t\cdot x=f(x+V_0)$
  for all $x\in V$, and for every such $t$ the classes of the vectors of $V$ that vanish on the support of $t$ are
  exactly the elements of $\ker f$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Choose a basis $m_1,\dots,m_n$ of $V$ in reduced form: there are elements $e_1,\dots,e_n$ such that $m_i$ has entry
one at $e_i$ and zero at $e_j$ for $j\ne i$. Join $m_i$ and $m_j$ if their supports meet. This graph on the basis is
connected, since otherwise the supports of the basis vectors in different components would be disjoint and $V$ would
split. Among all pairs $(i,j)$ with $\psi_1(m_i)=1$ and $\psi_2(m_j)=1$ choose one with a shortest path $i=i_0,\dots,i_\ell=j$
in this graph, and put $t=m_{i_0}+\dots+m_{i_\ell}$. By minimality $\psi_1(m_{i_s})=0$ for $s\ge1$ and $\psi_2(m_{i_s})=0$
for $s<\ell$, so $\psi_1(t)=\psi_2(t)=1$. Let $m_{i_s}$ and $m_{i_{s+1}}$ share the element $p_s$; by minimality no other
vector of the path contains $p_s$, so $t$ vanishes at $p_s$. A nonzero vector of $V$ with support inside that of $t$ is a sum
$\sum_{i\in I}m_i$, and $I$ consists of path vectors, since $t$ vanishes at the elements $e_i$ of the others. It
vanishes at every $p_s$, so $I$ contains $i_s$ exactly when it contains $i_{s+1}$. Hence the vector is $t$, and $t$ is
elementary.

(2) Since $V_0$ is connected, so is $V_0^\perp\le\F_2^Y$ (F1). If $\dim\mathfrak C=2$, let $x_1,x_2\in V$ represent the two
classes on which $f$ is one; if $\dim\mathfrak C=1$, let $x_1=x_2$ represent the nonzero class. The functionals $t\mapsto
t\cdot x_s$ on $V_0^\perp$ are nonzero, because $x_s\notin V_0=(V_0^\perp)^\perp$, so part~(1) gives an elementary vector
$t$ of $V_0^\perp$ with
$t\cdot x_1=t\cdot x_2=1$. The form $x\mapsto t\cdot x$ vanishes on $V_0$ and equals one on the classes of $x_1$ and
$x_2$, so it is~$f$. Now let $t$ be any such vector, with support $\Sigma$, and let $\mathfrak C_\Sigma\le\mathfrak C$ be the set of classes of
vectors of $V$ vanishing on $\Sigma$. Every class in $\mathfrak C_\Sigma$ lies in $\ker f$, since $t\cdot x=0$ when $x$ vanishes on $\Sigma$. Let $\psi$ be a linear form on $\mathfrak C$ vanishing on $\mathfrak C_\Sigma$.
As a functional on $V$ it vanishes on the kernel of $x\mapsto x|_\Sigma$, so $\psi(x+V_0)=t'\cdot x$ for some $t'$
supported in $\Sigma$; since $\psi$ vanishes on $V_0$, we have $t'\in V_0^\perp$, and elementarity of $t$ gives
$t'\in\set{0,t}$, so $\psi\in\set{0,f}$. Hence the annihilator of $\mathfrak C_\Sigma$ is contained in that of $\ker f$, and
$\mathfrak C_\Sigma=\ker f$.
\end{proof}

\begin{lemma}[Trees on triangles]\label{lem:diskapp:apex-triangles}
Let $V$ be a binary space on a finite set $J$, partitioned into at least two \emph{classes} of size one or three, such
that on every class $\set{e_1,e_2,e_3}$ of size three the coordinate functionals satisfy $e_1+e_2+e_3=0$ on $V$. If
$\bw(V)\le k$, there is a tree with all inner degrees three whose leaves are the classes such that, for every tree
edge, the union $Y$ of the classes on one side satisfies $\conn_V(Y)\le4k$.
\end{lemma}

\begin{proof}
Take a tree $\mathcal S$ with all inner degrees three, leaf set $J$ and all cuts of connectivity at most $k$. For a class
$T$ of size three (a \emph{triangle}) let $m_T$ be its median in $\mathcal S$, the inner vertex common to the three paths
between its leaves; its three leaves lie in the three different branches at $m_T$. For an edge $f$ of
$\mathcal S$, at most one leaf of $T$ lies on the side of $f$ not containing $m_T$, because the path between two
leaves on that side would contain $m_T$. Moving that leaf, if any, to the other side does not increase the
connectivity: its coordinate functional is the sum of the other two, so it lies in the span of the receiving side and
the rank of that side stays the same, while the rank of the other side does not increase. Doing this for all
triangles at once (each moved leaf joins its two partners, which do not move), the partition of the classes at
$f$ in which every triangle goes to the side of its median has connectivity at most~$k$.

For an inner vertex $u$ of $\mathcal S$ let $\mathcal T_u$ be the set of triangles with median $u$. The leaves of
these triangles in one branch at $u$ are each the sum of two leaves in the other two branches, so they span a
subspace of the intersection of the spans of that branch and of its complement, of dimension at most $k$ by (F3).
Hence all leaves of the triangles in $\mathcal T_u$ together have rank at most $3k$.

Build a new tree: replace every inner vertex $u$ by a tree with all inner degrees three whose leaves are the three
edges at $u$ and one new leaf for each triangle of $\mathcal T_u$; delete the leaves of $\mathcal S$ that belong to
triangles; then repeatedly delete inner vertices that have become leaves and suppress vertices of degree two. The
leaves are now the classes. An edge that comes from an edge $f$ of $\mathcal S$ induces on the classes the
partition by medians described above, of connectivity at most $k$. An edge inside the tree replacing $u$ separates
some of the three branches at $u$, together with some triangles of $\mathcal T_u$, from the rest. Up to taking
complements it groups at most one branch. If it groups none, the side is a set of triangles of $\mathcal T_u$ and
its connectivity is at most its rank, $3k$. If it groups one branch, the side is the median partition at the
corresponding edge of $\mathcal S$ with a set of leaves of rank at most $3k$ added. Adding columns of rank at most $3k$ to a
side raises its rank by at most $3k$ and does not raise the rank of the other side, so the connectivity is at most
$4k$.
\end{proof}

\begin{proof}[Proof of \cref{thm:disk:apex}]
\emph{Step 1: grounding, parts and charges.} We fix $i$ and drop it from the notation where no confusion arises:
$V=V_i$, $H=H_i$ of order $r$, $S=S_i$, $v_0=v_i$, and $\Att=\Att_H(T,P)$ on $E=E(H)\sqcup F$. Constants do not
depend on $i$, and \emph{large} means for all large $i$ along the current subsequence. Since every value of
$P$ has even weight, $\Att$ does not change when all potentials are shifted by a constant, so we use only potentials
with $a(v_0)=0$. For $z\in T$ the \emph{charge} $\bar Pz$ is $Pz$ with the coordinate of $v_0$ removed; thus
$w\cdot z=a\cdot\bar Pz$ on $\Att$, and $\bar Pz$ has odd weight exactly when $(Pz)_{v_0}=1$. We replace every part $Q$
by the components of $T_Q$; since $T_Q$ is the direct sum of its sections on its components, this is again a part
decomposition. A refined part is contained in an old one, so its active wall vertices are among those of the old
part, property~(1) persists, and the projection in~(2) for the refined parts is a projection of the old one, hence
regular by \cref{lem:arith:basic}. From now on every $T_Q$ is connected. A part $Q$ \emph{has an odd charge} if
$\bar Pz$ has odd weight for some $z\in T_Q$. For every part $Q$ fix a linear map $\varphi_Q\colon\F_2^{V(H)}\to\F_2^Q$
with $\varphi_Q(a)\cdot z=a\cdot\bar Pz$ for all $z\in T_Q$ (take a set $I_Q\subseteq Q$ on which $T_Q$ projects
bijectively onto $\F_2^{I_Q}$, let $z_e\in T_Q$ be the preimage of the unit vector of $e\in I_Q$, and put
$\varphi_Q(a)_e=a\cdot\bar Pz_e$ for $e\in I_Q$ and $\varphi_Q(a)_e=0$ for $e\in Q\setminus I_Q$); then
\[
  \Att=\set*{\bigl(\nabla a,(\varphi_Q(a)+y_Q)_Q\bigr): a(v_0)=0,\ y_Q\in T_Q^\perp}.
\]
The map $\varphi_Q$ depends only on the potentials of the vertices that $Q$ \emph{reads}, the vertices in the support
of $P(T_Q)$ other than $v_0$.

\emph{Step 2: the odd-charge dichotomy.} Let $n^{\mathrm f}_i$ be the largest side of a square contained in $S_i$ that contains no
wall vertex at which a part with an odd charge is active ($n^{\mathrm f}_i=0$ if there is no such square). We pass to a subsequence on which either $n^{\mathrm f}_i\to\infty$ (the
\emph{sparse case}) or $n^{\mathrm f}_i$ is bounded (the \emph{dense case}). In the sparse case we replace $S_i$ by such a square
of side $n^{\mathrm f}_i$. This keeps its position, the absence of ends of omitted edges and properties~(1) and~(2), the latter
because the new projection is a projection of the old one; and now no part active on $S$ has an odd charge. In the
dense case we enlarge $\alpha$ so that every square of side $\alpha$ contained in $S$ contains a wall vertex at which
some part with an odd charge is active. In both cases the side $n_S$ of $S$ tends to infinity.

\emph{Step 3: the central subwall, the space $\check V$ and locations.} Let $H_{\mathrm c}$ be a subwall of $H$ of order
$h_{\mathrm c}=\lfloor n_S/4\rfloor$ whose coordinate box lies in $S$ at distance at least $n_S/8$ from the wall vertices
outside $S$ (a translate by even offsets, so that it is a subwall); $h_{\mathrm c}\to\infty$. For $0<t\le1$ the
\emph{$t$-box} is the coordinate box of $H_{\mathrm c}$ scaled by the factor $t$ about its center. A part is
\emph{retained} if it is active at a wall vertex of the $\tfrac12$-box. Let $F_R$ be the set of elements of retained
parts, $E_R=E(H_{\mathrm c})\sqcup F_R$, $T_R=\bigoplus_{Q\text{ retained}}T_Q$, and let $\check V=\proj\Att{E_R}$. Every
subedge of $H_{\mathrm c}$ lies on a subdivided path leaving a wall vertex of $S$ towards increasing coordinates, and every retained
part is active on $S$, so $\check V$ is a projection of the space in~(2) and is regular (\cref{lem:arith:basic}). The vertex
$v_0$ is at distance at least $r/3$ from $S$ for large $i$. A retained part $Q$ is active on $S$, so by~(1) the wall
vertices that own a vertex read by $Q$ lie within distance $\alpha$ of a wall vertex of the $\tfrac12$-box. In
particular $v_0$ owns no vertex read by $Q$, and $Q$ reads only vertices of $H_{\mathrm c}$
(this uses that $v_0$ is grounded).

The \emph{location} of an element of a retained part $Q$ is the set of wall vertices other than $v_0$ at which $Q$ is
active; all elements of $Q$ have the same location. Subedges have their locations from the paragraph on walls, and
locations have diameter at most $\alpha$. An element \emph{meets} a set of wall vertices if its location does, and it is
\emph{located at} a wall vertex $u$ if $u$ lies in its location. By construction:
\begin{enumerate}
  \item[(L)] every element of $\check V$ reads only potentials of vertices owned by wall vertices of its location; a subedge
  reads its two ends, and $\bar Pz$ for $z\in T_Q$ is supported on vertices owned by the location of $Q$.
\end{enumerate}

\emph{Claim 1 (the spaces $\check V$ and $\check V^\perp$).}
\begin{gather*}
  \check V=\set*{(\nabla a,w): a\in\F_2^{V(H_{\mathrm c})},\ w\in\F_2^{F_R},\ w\cdot z=a\cdot\bar Pz\ \text{for all }z\in T_R},\\
  \check V^\perp=\set*{(y,z): z\in T_R,\ y\subseteq E(H_{\mathrm c}),\ \operatorname{odd}(y)=\bar Pz}.
\end{gather*}
Indeed, by Step~3 the coordinates of $\Att$ on $E_R$ depend only on the potentials of $V(H_{\mathrm c})$, which do not
include $v_0$, and on the variables $y_Q$ of retained parts, and for every potential the equations of a part have a
solution. For the complement, $(y,z)$ is orthogonal to $\check V$ exactly when it is orthogonal to the vectors $(0,w)$ with
$w\in T_R^\perp$, which says $z\in T_R$, and to the vectors $(\nabla a,w)$, which then says $a\cdot\operatorname{odd}(y)
+a\cdot\bar Pz=0$ for all $a$. In particular the nonzero vectors of $\check V^\perp$ supported in $E(H_{\mathrm c})$ are the nonempty
sets without odd vertices, and in the sparse case every charge $\bar Pz$, $z\in T_R$, has even weight.

\emph{Step 4: the exterior.} Let $E_{\mathrm{out}}=E\setminus E_R$. An element of $E_{\mathrm{out}}$ reads, among the
vertices of $H_{\mathrm c}$, only vertices owned by wall vertices outside the $\tfrac12$-box: a subedge of
$E_{\mathrm{out}}$ has at most its ends in $H_{\mathrm c}$, and these lie on the perimeter of $H_{\mathrm c}$, while
a part that is not retained is active at no wall vertex of the $\tfrac12$-box. Call these vertices of $H_{\mathrm c}$
\emph{fringe vertices}, and the subedges of $H_{\mathrm c}$ whose locations lie outside the $\tfrac13$-box \emph{fringe
subedges}. By (W3), applied to the set $\mathcal W$ of wall vertices of $H_{\mathrm c}$ at distance at least two from the
$\tfrac13$-box, the subedges meeting $\mathcal W$ form a connected subgraph of fringe subedges that contains every fringe
vertex: their locations miss the $\tfrac13$-box, and every fringe vertex is owned by a wall vertex of $\mathcal W$. Fix a
fringe vertex $v_*$ and, for each fringe vertex $v$, a path of fringe subedges from $v_*$ to $v$, so that $a(v)$ is the
sum of $a(v_*)$ and of the values $(\nabla a)_e$ over its subedges $e$. Substituting this into the coordinates of
$E_{\mathrm{out}}$ in the parametrization of Step~1, each of them becomes $\Upsilon_e(x)+\eta_e$ or
$\Upsilon_e(x)+a(v_*)+\eta_e$, where $x$ is the vector on $E_R$, $\Upsilon_e$ is a linear form in the fringe subedges of
$x$, and $\eta_e$ is linear in the potentials of the vertices outside $H_{\mathrm c}$ and in the variables $y_Q$ of parts
that are not retained. Dropping the terms $a(v_*)$ gives a space $\Att'$ that agrees with $\Att$ on the parameters with $a(v_*)=0$, a subspace of codimension
at most one of the parameter space, so $\dist(\Att,\Att')\le1$ and $\dist(V,\Att')\le b+1$. The parameters of $x$ and
those of the $\eta_e$ are disjoint, so
\[
  \Att'=\set{(x,\Upsilon x+\eta): x\in \check V,\ \eta\in V_{\mathrm{ext}}}
\]
for a subspace $V_{\mathrm{ext}}\le\F_2^{E_{\mathrm{out}}}$ and a linear map $\Upsilon$ that reads only fringe subedges; also
$\dist(V^\perp,\Att'^\perp)\le b+1$ (\cref{lem:arith:basic}).

\emph{Step 5: regions and the two local properties.} Put $\varrho_0=100\alpha$. For a point $c$ and radii $0\le\varrho_1<\varrho_2$
let $B(c,\varrho)$ be the set of wall vertices $w$ of $H_{\mathrm c}$ with $\norm{w-c}_\infty\le\varrho$ (a
\emph{disk}) and $A(c;\varrho_1,\varrho_2)$ the set with $\varrho_1<\norm{w-c}_\infty\le\varrho_2$ (an \emph{annulus}
of thickness $\varrho_2-\varrho_1$). The \emph{middle} of $B(c,\varrho)$ is $B(c,\varrho/3)$, and that of an annulus
of thickness $\tau$ is $A(c;\varrho_1+\tau/3,\varrho_1+2\tau/3)$; we write $\mathcal U^\circ$ for the middle of $\mathcal U$.
A disk or annulus $\mathcal U$ is \emph{admissible} if it has radius at least $3\varrho_0$ (disk), or inner radius at least $\varrho_0$
and thickness at least $3\varrho_0$ (annulus), and $B(c,\varrho+\varrho_0)$ lies in the $\tfrac13$-box, where $\varrho$ is the
(outer) radius. An element touches $\mathcal U^\circ$ if its location meets $\mathcal U^\circ$; for an annulus
$A(c;\varrho_1,\varrho_2)$ an element lies \emph{inside} it if its location lies in $B(c,\varrho_1)$, and \emph{outside}
it if its location misses $B(c,\varrho_2)$. Let $E_R(\mathcal U)$ be the set of elements of $\check V$ meeting $\mathcal U$. Every part
active at a wall vertex of an admissible region is retained, since that region lies in the $\tfrac12$-box.

\emph{Claim 2 (independence across an annulus).} Let $A=A(c;\varrho_1,\varrho_2)$ be an admissible annulus and let
$X_{\mathrm{in}}$ and $X_{\mathrm{out}}$ be the sets of elements of $\check V$ inside and outside it. For $\hat V\in\set{\check V,\check V^\perp}$,
$\proj{\hat V}{(X_{\mathrm{in}}\cup X_{\mathrm{out}})}$ splits along $X_{\mathrm{in}}$.

For $\hat V=\check V$, let $(\nabla a^1,w^1),(\nabla a^2,w^2)\in \check V$. Let $a$ agree with $a^1$ on the vertices owned by wall vertices
of $B(c,\varrho_1)$ and with $a^2$ elsewhere, and let $w$ agree with $w^1$ on parts inside $A$, with $w^2$ on parts
outside $A$, and solve the equations of Claim~1 on the other retained parts. By (L) the vector $(\nabla a,w)$ lies in
$\check V$ and agrees with the first vector on $X_{\mathrm{in}}$ and with the second on $X_{\mathrm{out}}$.

For $\hat V=\check V^\perp$, by (F4) it suffices to show that $\sect{\check V}{(X_{\mathrm{in}}\cup X_{\mathrm{out}})}$ splits along
$X_{\mathrm{in}}$. Let $x=(\nabla a,w)\in \check V$ vanish off $X_{\mathrm{in}}\cup X_{\mathrm{out}}$. Every element meeting $A$
lies neither inside nor outside, so $x$ vanishes on all subedges meeting $A$; by (W3) these form a connected subgraph
containing all vertices owned by wall vertices of $A$, so $a$ takes one value $a_A$ on these vertices. In the dense
case, the middle $A^\circ$ contains a square of side $\alpha$ at distance more than $2\alpha$ from the complement of
$A^\circ$, hence a wall vertex at which a part $Q$ with an odd charge is active. Its location lies in $A$, so $Q$ is
retained, $x$ vanishes on $Q$, and for $z\in T_Q$ with $\bar Pz$ odd we get $0=a\cdot\bar Pz=a_A$. In the sparse
case all charges in $T_R$ are even, so $(\nabla a',w)\in \check V$ for $a'=a+a_A\ones$. In both cases we may assume
that $a$ vanishes on all vertices owned by wall vertices of $A$. Put $\varrho_{\mathrm m}=(\varrho_1+\varrho_2)/2$,
let $a^{\mathrm{in}}$ agree with $a$ on the vertices owned by wall vertices of $B(c,\varrho_{\mathrm m})$ and vanish
elsewhere, and let $w^{\mathrm{in}}$ agree with $w$ on parts whose location lies in $B(c,\varrho_{\mathrm m})$ and
vanish on the other parts. An element whose location meets both $B(c,\varrho_{\mathrm m})$ and its complement has its
location in $A$, since $\alpha<(\varrho_2-\varrho_1)/2$; so $x$ vanishes on it, and by (L) it reads only vertices where
$a$, and hence $a^{\mathrm{in}}$, vanishes. Checking the equations of Claim~1 element by element with (L) now shows that
$(\nabla a^{\mathrm{in}},w^{\mathrm{in}})\in \check V$, and that it equals $x$ on $X_{\mathrm{in}}$ and zero elsewhere: subedges
and parts with locations in $B(c,\varrho_{\mathrm m})$ see $a^{\mathrm{in}}=a$, those with locations outside see
$a^{\mathrm{in}}=0$ and $w^{\mathrm{in}}=0$, and the remaining ones were just treated. Hence $x$ is the sum of two
vectors of $\check V$ supported in $X_{\mathrm{in}}$ and in $X_{\mathrm{out}}$.

\emph{Claim 3 (connectivity of a region).} Let $\mathcal U$ be an admissible region, $E_R(\mathcal U)\subseteq E'\subseteq
E_R$ and $\hat V\in\set{\check V,\check V^\perp}$. Then all elements of $\check V$ touching $\mathcal U^\circ$ lie in one component of $\proj{\hat V}{E'}$.
Moreover $\check V$ is connected.

We first construct some vectors of $\check V^\perp$. Let $Q$ be a part touching $\mathcal U^\circ$ and $z\in T_Q$. By (L) and the
margins, the vertices of $\bar Pz$ lie on wall edges with both ends at distance at least three from the complement of
$\mathcal U$, so by (W3) and the parity remark above there is a set $y$ of subedges in the union $\mathcal U^\square$ of the
bricks with all wall vertices in $\mathcal U$ with $\operatorname{odd}(y)=\bar Pz$ if $\bar Pz$ is even. If it is odd (dense
case), $\mathcal U^\circ$ contains a square of side $\alpha$ at distance more than $4\alpha$ from the location of $Q$, and
hence a retained part $Q'$ with an odd charge whose location touches $\mathcal U^\circ$ and lies at distance more than
$2\alpha$ from that of $Q$. Fix $z'\in T_{Q'}$ with $\bar Pz'$ odd; the charges of $z$ and $z'$ have disjoint supports,
and we choose $y\subseteq\mathcal U^\square$ with $\operatorname{odd}(y)=\bar Pz+\bar Pz'$. By Claim~1 we obtain a vector
$d_z\in \check V^\perp$, equal to $(y,z)$ or to $(y,z+z')$, supported in $E_R(\mathcal U)\subseteq E'$.

\emph{The case $\hat V=\check V$.} By Claim~1 the indicator of the subedges of a brick of $\mathcal U$ is a nonzero vector of $\check V^\perp$
supported in $E'$, and no nonzero vector of $\check V^\perp$ has support strictly inside it; so it is an elementary vector of
$\sect{(\check V^\perp)}{E'}=(\proj{\check V}{E'})^\perp$ (F4). By (F2), (F1) and (W3) all subedges of $\mathcal U^\square$ lie in one component
of $\proj{\check V}{E'}$, and by (W3) these include all subedges touching $\mathcal U^\circ$. Let $\proj{\check V}{E'}$ split along $E'_1\sqcup
E'_2$ with the subedges of $\mathcal U^\square$ in $E'_1$, and let $Q$ touch $\mathcal U^\circ$. For $z\in T_Q$ the restriction of
$d_z$ to $E'_2$ lies in $(\proj{\check V}{E'})^\perp$ by the split, hence in $\check V^\perp$, and by Claim~1 its part on $Q$, which is
$z|_{Q\cap E'_2}$, lies in $T_Q$. So $T_Q$ splits along $Q\cap E'_2$, and since $T_Q$ is connected, $Q\subseteq E'_1$ or
$Q\subseteq E'_2$; this holds for $Q'$ as well. Suppose $Q\subseteq E'_2$, and choose $z\in T_Q$ with $\bar Pz\ne0$,
which exists because $Q$ is active. The vector $d_z|_{E'_2}$ lies in $\check V^\perp$ and has no subedges, so by Claim~1 its
charge vanishes. This charge is $\bar Pz$, or $\bar Pz+\bar Pz'$ when $Q'\subseteq E'_2$, and both are nonzero.
Hence $Q\subseteq E'_1$.

\emph{The case $\hat V=\check V^\perp$.} Let $Y_{E'}$ be the set of subedges in $E'$ and $V_{\mathrm s}=\sect{(\proj{\check V^\perp}{E'})}{Y_{E'}}$, whose
complement is $\proj{(\sect{\check V}{E'})}{Y_{E'}}$ by (F4). For a vertex $v$ owned by a wall vertex within distance one of
$\mathcal U^\circ$, let $x_v\in \check V$ be the vector with potential $\ones_v$, with $w_Q=0$ on parts that do not read $v$,
and with any solution on the parts that read $v$. These parts meet $\mathcal U$, so $x_v\in\sect{\check V}{E'}$, and its projection
to $Y_{E'}$ is the star of $v$, the set of subedges at $v$. The star is an elementary vector of $V_{\mathrm s}^\perp$: brick indicators
of $\mathcal U$ lie in $V_{\mathrm s}$, and if a nonzero vector of $V_{\mathrm s}^\perp$ had support strictly inside the star, a
brick of $\mathcal U$ through one subedge of the star in that support and one subedge outside it would contain no third subedge of
the star and would meet the support in one subedge, which is impossible; such a brick exists, because every brick at $v$
lies in $\mathcal U$ by the margins, and any two subedges at $v$ lie in a common brick: at a subdivision vertex both lie on one
wall edge, and at a wall vertex, which has degree three here, each of the three bricks at $v$ contains two of its three
subedges. Consecutive subedges of the connected subgraph formed by the
subedges touching $\mathcal U^\circ$ lie in a common star, so by (F2) and (F1) all these subedges lie in one component of
$\proj{\check V^\perp}{E'}$. Next let $Q$ touch $\mathcal U^\circ$. Every $z\in T_Q$ is the $Q$-part of a vector of $\check V^\perp$, by the
construction of $d_z$ without the support condition, so $\proj{\check V^\perp}Q=T_Q$, which is connected; by (F1) $Q$ lies on
one side of every split of $\proj{\check V^\perp}{E'}$. Suppose $\proj{\check V^\perp}{E'}$ splits along $E'_1\sqcup E'_2$ with the subedges
touching $\mathcal U^\circ$ in $E'_1$ and $Q\subseteq E'_2$. Choose a wall vertex $u$ of $\mathcal U^\circ$ in the location of
$Q$, a vertex $v$ owned by $u$ and $z\in T_Q$ with $(Pz)_v=1$. In the dense case choose an odd partner $Q'$ at
distance more than $3\alpha$ from $u$, so that $Q'$ does not read $v$. Claim~1 gives $d\in \check V^\perp$ with part $z$ on
$Q$, possibly $z'$ on $Q'$, and zero on all other parts. By the split there is $d'\in \check V^\perp$ whose restriction to
$E'$ equals $d$ on $E'_2$ and vanishes on $E'_1$. Then $0=d'\cdot x_v$, since $x_v$ is supported in $E'$. The subedges at $v$ touch $\mathcal U^\circ$ and lie
in $E'_1$, the parts other than $Q$ that read $v$ carry no coefficient in $d$, and $Q$ contributes
$z\cdot w_Q=\ones_v\cdot\bar Pz=1$. This contradiction shows $Q\subseteq E'_1$.

\emph{Connectivity of $\check V$.} The same arguments with $E'=E_R$, the bricks of $H_{\mathrm c}$ in place of those of
$\mathcal U$ (every subedge lies in one, by (W2)), paths in $H_{\mathrm c}$, and partners anywhere in the $\tfrac12$-box, show
that all subedges and all elements of retained parts, that is, all elements of $E_R$, lie in one component of $\check V$, which
is therefore connected.

\emph{Step 6: small sides and the graphic structure.} Let $Y\subseteq E_R$ with $\conn_{\check V}(Y)\le10$. By Claim~1,
\cref{lem:diskapp:apex-bricks} applies to $\check V$ and the subwall $H_{\mathrm c}$; for large $i$ we have
$h_{\mathrm c}-1>130$ and $(h_{\mathrm c}-1)^2>3\cdot130^2$, so exactly one of $Y$, $E_R\setminus Y$, called
\emph{small}, has no subedge in all bricks but at most $130^2$, and its subedges lie on at most $c_{\mathrm w}=6\cdot130^2$ wall edges.
This is a small-side designation of order $11$ for $\check V$ in the sense of \cref{sec:dist:graphic}. A singleton $\set e$
is small, because all bricks avoiding $e$, which are all but at most two, have no subedge in it. Three small sets cannot
cover $E_R$: each misses all bricks but at most $130^2$, so some brick, which has subedges, avoids all three.
\Cref{thm:dist:graphic}, applied to the space $\check V$ with the regular space $\check V$, $t=0$ and $w=11$, gives $\check V'\in\set{\check V,\check V^\perp}$ and
pairwise disjoint small sets $\Pi_j$ (\emph{groups}), possibly none, with $\conn_{\check V}(\Pi_j)\le2$, such that the
following holds. Let $\mathcal Z$ be the set of elementary vectors of $(\bigoplus_j\sect{\check V'}{\Pi_j})^\perp$. Then
$\set{(x\cdot t)_{t\in\mathcal Z}:x\in \check V'}$ is the cut space of a graph with edge set $\mathcal Z$. We pass to a
subsequence on which the polarity is constant: $\check V'=\check V$ for all $i$ or $\check V'=\check V^\perp$ for all $i$. In the first case we
put $\tilde V_i=V_i$, in the second $\tilde V_i=V_i^\perp$. The space $\check V'$ is connected (Claim~3 and (F1)), and Claims~2 and~3 hold
for $\hat V=\check V'$ and $\hat V=\check V'^\perp$.

\emph{Step 7: pieces, devices and the graph $\Gamma_0$.} The \emph{pieces} of a group $\Pi_j$ are the components of
$\sect{\check V'}{\Pi_j}$, so $\sect{\check V'}{\Pi_j}=\bigoplus_Y\sect{\check V'}Y$ over its pieces; every element outside the groups is a piece
by itself. Let $\mathcal Y$ be the set of pieces, a partition of $E_R$, and for $\mathcal Y_0\subseteq\mathcal Y$
we write $\bigcup\mathcal Y_0$ for the union of its pieces. For a piece $Y$ put $\mathfrak C_Y=\proj{\check V'}Y/\sect{\check V'}Y$; then $\dim\mathfrak C_Y=
\conn_{\check V'}(Y)$. Restriction maps $\proj{\check V'}{\Pi_j}$ onto $\proj{\check V'}Y$ and $\sect{\check V'}{\Pi_j}$ onto $\sect{\check V'}Y$, so
$\dim\mathfrak C_Y\le\conn_{\check V'}(\Pi_j)\le2$. A piece is a proper subset of $E_R$ (groups are small and $E_R$ is not), so
$\dim\mathfrak C_Y\ge1$, since otherwise the connected space $\check V'$ would split along~$Y$.

For a piece $Y$ in a group choose a surjective linear map $\pi_Y\colon\F_2^2\to\mathfrak C_Y$ and let the \emph{device} be
\[
  \mathfrak D_Y=\set*{(\zeta,x)\in\F_2^2\times\F_2^Y: x\in\proj{\check V'}Y,\ x+\sect{\check V'}Y=\pi_Y(\zeta)},
\]
a subspace projecting onto $\F_2^2$, as \cref{def:dist:amalgam}(3) requires. The pins of the definition set elements
of $Y$ to zero, and the attainable inputs are the $\zeta$ whose class contains a vector vanishing on the pinned
elements; this set always contains $\ker\pi_Y$. Since $\sect{\check V'}Y$ is connected, \cref{lem:diskapp:apex-forms}(2) shows
that the exposed forms $J_Y$ are exactly the forms $f\circ\pi_Y$ with $f$ a nonzero linear form on $\mathfrak C_Y$: one if
$\dim\mathfrak C_Y=1$, three if $\dim\mathfrak C_Y=2$. For a piece $\set e$ outside the groups put $J_Y=\set e$. Let
$J=\bigsqcup_YJ_Y$ (the \emph{exposed elements}), $J(\mathcal Y_0)=\bigsqcup_{Y\in\mathcal Y_0}J_Y$, and let $\chi\colon \check V'\to\F_2^J$
send $x$ to $x_e$ on singleton pieces and to $f(x_Y+\sect{\check V'}Y)$ on the exposed element $f\circ\pi_Y$. Put $\bar V_0=\chi(\check V')$. For
a piece in a group, $\proj{\bar V_0}{J_Y}=m_Y(\F_2^2)$ with $m_Y(\zeta)=(j(\zeta))_{j\in J_Y}$, and the coordinate
functionals of the three exposed elements of a triangle piece are distinct, nonzero and sum to zero.

\emph{Claim 4.} The space $\bar V_0$ equals $\cut(\Gamma_0)$ for a loopless graph $\Gamma_0$ with edge set $J$, and $\check V'\to \bar V_0$ is a device
compression with uncompressed elements the elements outside the groups and devices $\mathfrak D_Y$.

The space $(\bigoplus_j\sect{\check V'}{\Pi_j})^\perp$ is the direct sum of $\F_2^e$ over the elements $e$ outside the groups and
of the spaces $(\sect{\check V'}Y)^\perp\le\F_2^Y$ over the pieces in groups. An elementary vector of a direct sum is an
elementary vector of one summand, so $\mathcal Z$ consists of the unit vectors of the elements outside the groups and the
elementary vectors $t$ of the spaces $(\sect{\check V'}Y)^\perp$. For such $t$ and $x\in \check V'$, $x\cdot t$ is the value at
$x_Y+\sect{\check V'}Y$ of the form represented by $t$, which is zero or one of the forms $f$; by
\cref{lem:diskapp:apex-forms}(2) every nonzero form arises. Deleting from the graph of \cref{thm:dist:graphic} the
edges with zero reading, which are loops, and all but one edge for each nonzero form of each piece, we obtain a graph
$\Gamma_0$ with edge set $J$ whose cut space is $\bar V_0$, since deleting edges projects the cut space. Exposed elements have
nonzero readings, so $\Gamma_0$ has no loops. For the device compression, let $\iota_Y\colon\mathfrak C_Y\to\F_2^{J_Y}$ send a class to
its values under the forms $f$ with $f\circ\pi_Y\in J_Y$; it is injective, and $m_Y=\iota_Y\circ\pi_Y$. Let $x$ be a
vector on $E_R$ with uncompressed part $x_0$ and pieces $x_Y$. If $(x_0,(m_Y(\zeta_Y))_Y)\in \bar V_0$ and
$(\zeta_Y,x_Y)\in \mathfrak D_Y$ for all $Y$, write $(x_0,(m_Y(\zeta_Y))_Y)=\chi(x')$ with $x'\in \check V'$. Then $x'_0=x_0$, and
$\iota_Y(x'_Y+\sect{\check V'}Y)=m_Y(\zeta_Y)=\iota_Y(x_Y+\sect{\check V'}Y)$, so $x_Y-x'_Y\in\sect{\check V'}Y\le \check V'$ for every piece and
$x\in \check V'$. Conversely, for $x\in \check V'$ choose $\zeta_Y$ with $\pi_Y(\zeta_Y)=x_Y+\sect{\check V'}Y$; then $(\zeta_Y,x_Y)\in \mathfrak D_Y$
and $(x_0,(m_Y(\zeta_Y))_Y)=\chi(x)\in \bar V_0$. This is the identity of \cref{def:dist:amalgam}(3).

\emph{Claim 5 (rank transfer).} For $\mathcal Y_0\subseteq\mathcal Y$ put $\omega(\mathcal Y_0)=\sum_{Y\in\mathcal Y_0}\dim
\sect{\check V'}Y$. Then
\[
  r_{\check V'}\bigl(\textstyle\bigcup\mathcal Y_0\bigr)=r_{\bar V_0}(J(\mathcal Y_0))+\omega(\mathcal Y_0),\qquad
  r_{\check V'^\perp}\bigl(\textstyle\bigcup\mathcal Y_0\bigr)=r_{\bar V_0^\perp}(J(\mathcal Y_0))+\abs{\textstyle\bigcup\mathcal Y_0}
  -\abs{J(\mathcal Y_0)}-\omega(\mathcal Y_0).
\]
Consequently, for disjoint $\mathcal Y_1,\mathcal Y_2\subseteq\mathcal Y$, the space $\proj{\check V'}{\bigcup(\mathcal Y_1\cup
\mathcal Y_2)}$ splits along $\bigcup\mathcal Y_1$ exactly when $\proj{\bar V_0}{J(\mathcal Y_1\cup\mathcal Y_2)}$ splits along
$J(\mathcal Y_1)$, the same holds for $\check V'^\perp$ and $\bar V_0^\perp$, and the connectivities of $\bigcup\mathcal Y_1$ in
$\proj{\check V'}{\bigcup(\mathcal Y_1\cup\mathcal Y_2)}$ and of $J(\mathcal Y_1)$ in $\proj{\bar V_0}{J(\mathcal Y_1\cup\mathcal Y_2)}$
agree.

The map $\chi$ induces a surjection $\proj{\check V'}{\bigcup\mathcal Y_0}\to\proj{\bar V_0}{J(\mathcal Y_0)}$ whose kernel consists of
the vectors with $x_Y\in\sect{\check V'}Y$ for all $Y\in\mathcal Y_0$; these all lie in $\proj{\check V'}{\bigcup\mathcal Y_0}$, because
each $\sect{\check V'}Y$ does. This gives the first identity, and also $\dim \check V'=\dim \bar V_0+\omega(\mathcal Y)$. The second
follows from (F4) applied to $\check V'$ and to $\bar V_0$ with the complement $\mathcal Y\setminus\mathcal Y_0$. The correction
terms are additive over pieces, so (F3) gives the consequences.

\emph{Step 8: cliques.} By \cref{thm:dist:compress}(3) for the distance $b+1$ and the clique size $p$, there is $m_1$
such that neither $\Att'$ nor $\Att'^\perp$ has a minor equal to $\cut(K_{m_1})$, since otherwise $V$ or $V^\perp$
would have an $M(K_p)$-minor. The spaces $\check V=\proj{\Att'}{E_R}$ and $\check V^\perp=\sect{(\Att'^\perp)}{E_R}$ are minors of
these, so $\check V'$ has no such minor. A second application of \cref{thm:dist:compress}(3), to the device compression
$\check V'\to \bar V_0$ of Claim~4 and the clique size $m_1$, gives a constant $p'$ such that $\bar V_0=\cut(\Gamma_0)$ has no minor
equal to $\cut(K_{p'})$. Hence $\Gamma_0$ has no $K_{p'}$ minor: deleting edges projects the cut space, contracting
edges takes sections, and loops and parallel copies created by contraction are deleted.

\emph{Step 9: pieces near the center have bounded diameter.} The \emph{diameter} of a piece is that of the union of
the locations of its elements. Put $m_{\mathrm b}=c_{\mathrm w}+3$ and $\theta=36(m_{\mathrm b}+1)\varrho_0$.

\emph{Claim 6.} Every piece that has an element located at a wall vertex $u$ of the $\tfrac14$-box lies in
$B(u,\theta/2)$; in particular it has diameter at most $\theta$.

A piece outside the groups is a single element, of diameter at most $\alpha$. Let $Y$ be a piece of the group $\Pi_j$.
Consider the annuli $A'_k=A(u;18k\varrho_0,(18k+9)\varrho_0)$ for $k=1,\dots,m_{\mathrm b}$, and between consecutive ones the annuli
$A''_k=A(u;(18k+9)\varrho_0+\alpha,18(k+1)\varrho_0-\alpha)$; all of them, and the middles $A_k'^\circ$, are admissible for large $i$. The
subedges of one wall edge meet at most one $A'_k$, so at least three of the annuli $A'_k$ meet no subedge of $\Pi_j$. Suppose
that $\Pi_j$ touches the middles of three of these subedge-free annuli, $A'_{k_1},A'_{k_2},A'_{k_3}$ with $k_1<k_2<k_3$, and let
$E'_s=E_R(A'_{k_s})$. By Claim~3 the elements touching $A_{k_s}'^\circ$ lie in one component of $\proj{\check V'}{E'_s}$; among
them are an element of $\Pi_j$ and a subedge not in $\Pi_j$, so $\conn_{\proj{\check V'}{E'_s}}(\Pi_j\cap E'_s)\ge1$. The elements of
$E'_1$ lie inside $A''_{k_1}$ and those of $E'_2\cup E'_3$ outside it, and similarly for $E'_2$, $E'_3$ and $A''_{k_2}$; so
by Claim~2 the projection of $\check V'$ onto $E'_1\cup E'_2\cup E'_3$ is the direct sum of its projections onto the three
sets. By (F5) and (F3), $2\ge\conn_{\check V'}(\Pi_j)\ge\sum_s\conn_{\proj{\check V'}{E'_s}}(\Pi_j\cap E'_s)\ge3$, a contradiction. Hence some
subedge-free $A'_k$ has a middle that $\Pi_j$ does not touch. Every element of $\Pi_j$ then lies inside or outside the annulus
$A_k'^\circ$, whose thickness $3\varrho_0$ exceeds $\alpha$, and Claim~2 for $\hat V=\check V'^\perp$ shows that $\proj{\check V'^\perp}{\Pi_j}$
splits along the elements inside. By (F4) and (F1) so does $\sect{\check V'}{\Pi_j}$, and the component $Y$ lies on one side. It
contains the element located at $u$, which is inside, so all its elements lie in $B(u,(18k+3)\varrho_0)\subseteq B(u,\theta/2)$.

\emph{Step 10: supports of regions.} Let $c_{\mathrm c}$ be the center of the coordinate box of $H_{\mathrm c}$. Put
$\varrho_{\mathrm g}=2\theta+9\varrho_0$ and $\tau_A=3(\theta+3\varrho_0)$, let $n_0=\binom{\nu_0}2+1$ with $\nu_0=\binom{p'}2$ for the constant $p'$ of
Step~8, and let $\varrho_B=\lfloor h_{\mathrm c}/100\rfloor$. Consider the disk $B=B(c_{\mathrm c},\varrho_B)$ and the
annuli (\emph{bands})
\[
  A_k=A\bigl(c_{\mathrm c};\ \varrho_B+k\varrho_{\mathrm g}+(k-1)\tau_A,\ \varrho_B+k\varrho_{\mathrm g}+k\tau_A\bigr),\qquad k=1,\dots,n_0 .
\]
For large $i$ all of them lie in the $\tfrac14$-box and are admissible, and the middle $A_k^\circ$ of each band has
thickness $\theta+3\varrho_0$. For $\mathcal U\in\set{B,A_1,\dots,A_{n_0}}$ let $E'_{\mathcal U}$ be the union of the pieces meeting
$\mathcal U$. It contains $E_R(\mathcal U)$, so by Claim~3 the elements touching $\mathcal U^\circ$ lie in one component
$E^\circ_{\mathcal U}$ of $\proj{\check V'}{E'_{\mathcal U}}$, the \emph{central component}. Let $\mathcal Y(\mathcal U)$ be the set of
pieces meeting $E^\circ_{\mathcal U}$; they are pieces meeting $\mathcal U$, and by Claim~6 they lie within distance $\theta$ of
$\mathcal U$. Let $J(\mathcal U)=J(\mathcal Y(\mathcal U))$ and let the \emph{support} $\Gamma_{\mathcal U}$ be the subgraph of
$\Gamma_0$ formed by the edges $J(\mathcal U)$ and their ends.

\emph{Claim 7.} (a) The space $\proj{\bar V_0}{J(\mathcal U)}=\cut(\Gamma_{\mathcal U})$ is connected, and $\Gamma_{\mathcal U}$ is connected and
has no cut vertex. (b) The graph obtained from $\Gamma_0$ by deleting its isolated vertices is connected and has no
cut vertex. (c) For distinct $\mathcal U,\mathcal U'$ the sets $\mathcal Y(\mathcal U)$ and $\mathcal Y(\mathcal U')$ are disjoint,
and $\Gamma_{\mathcal U}$ and $\Gamma_{\mathcal U'}$ share at most one vertex.

(a) Suppose that $\proj{\bar V_0}{J(\mathcal U)}$ splits along $J_1\sqcup J_2$. If the exposed elements of a triangle piece
were separated, say $e_1\in J_1$ and $e_2,e_3\in J_2$, the functional of $e_1$ would equal $e_2+e_3$ and lie in the
intersection of the spans of $J_1$ and $J_2$, which is zero along a split, although it is nonzero. So the split is
by pieces, $J_s=J(\mathcal Y_s)$, and by Claim~5 the projection of $\check V'$ onto $\bigcup\mathcal Y(\mathcal U)$ splits along
$\bigcup\mathcal Y_1$. Projecting further to $E^\circ_{\mathcal U}\subseteq\bigcup\mathcal Y(\mathcal U)$ gives a split of the
connected space $\proj{\check V'}{E^\circ_{\mathcal U}}$ (F1), and both sides are nonempty because every piece of $\mathcal
Y(\mathcal U)$ meets $E^\circ_{\mathcal U}$. Hence one of $J_1,J_2$ is empty. No coordinate of $\bar V_0$ vanishes identically. If
$\Gamma_{\mathcal U}$ were disconnected, or had a cut vertex $v$ with $J(\mathcal U)=J_1\sqcup J_2$ and $J_1,J_2$ nonempty and
meeting only at $v$, the cut space would split along $J_1$, because potentials on the two sides can be chosen
independently and matched at~$v$.

(b) The same argument with $\mathcal Y$ in place of $\mathcal Y(\mathcal U)$ and the connectivity of $\check V'$ shows that
$\bar V_0$ is connected.

(c) Between $\mathcal U$ and $\mathcal U'$ there is a gap of thickness at least $\varrho_{\mathrm g}$, so there is an admissible annulus $A''$ of
thickness $9\varrho_0$ such that the pieces of $\mathcal Y(\mathcal U)$ lie inside $A''$ and those of $\mathcal Y(\mathcal U')$ outside
it, or conversely. In particular the two sets of pieces are disjoint. By Claim~2 and Claim~5 the projection of $\bar V_0$
onto $J(\mathcal U)\cup J(\mathcal U')$ splits along $J(\mathcal U)$. If $\Gamma_{\mathcal U}$ and $\Gamma_{\mathcal U'}$ shared two
vertices $u\ne v$, the sum of the edge sets of a $u$--$v$ path in each of the two supports would be a vector of
$\cyc(\Gamma_0)=\bar V_0^\perp$ supported in $J(\mathcal U)\cup J(\mathcal U')$, so by the split the edge set $y$ of the first path
alone would be orthogonal to $\bar V_0$; but $\sum_{e\in y}(\nabla a)_e=a_u+a_v$ is not zero for $a=\ones_u$.

\emph{Step 11: a wall in the support of the disk.} Let $H_{\mathrm d}$ be a subwall of $H_{\mathrm c}$ of order
$h_{\mathrm d}=\lfloor\varrho_B/20\rfloor$ whose coordinate box lies in $B(c_{\mathrm c},\varrho_B/3-\varrho_0)$. Its subedges, the
subedges of $H_{\mathrm c}$ at its vertices, and the parts reading its vertices all touch $B^\circ$, so they lie in
$E^\circ_B\subseteq E'_{\mathrm d}:=\bigcup\mathcal Y(B)$. Let $E_{\mathrm w}$ consist of one subedge from each wall edge of
$H_{\mathrm d}$. We claim that $\proj{\check V'}{E'_{\mathrm d}}$ has a minor on $E_{\mathrm w}$ equal to $\cut(\wall_{h_{\mathrm
d}})$ or to its orthogonal complement, up to identifying each subedge of $E_{\mathrm w}$ with its wall edge. If $\check V'=\check V$,
project onto $E(H_{\mathrm d})$; by Claim~1 this gives $\cut(H_{\mathrm d})$, and contracting all subedges outside
$E_{\mathrm w}$ (sections of the cut space) gives $\cut(\wall_{h_{\mathrm d}})$. If $\check V'=\check V^\perp$, pin to zero the parts reading
vertices of $H_{\mathrm d}$ and the subedges of $H_{\mathrm c}$ at vertices of $H_{\mathrm d}$ that are not in
$H_{\mathrm d}$, and project onto $E(H_{\mathrm d})$. By Claim~1 a vector of the result has no odd vertex, since every
subedge and every part at a vertex of $H_{\mathrm d}$ is in $H_{\mathrm d}$ or pinned; and every set without odd
vertices in $H_{\mathrm d}$, extended by zero, lies in $\check V^\perp$. So we obtain $\cyc(H_{\mathrm d})$, and contracting all
subedges outside $E_{\mathrm w}$ (projections of the cycle space) gives $\cyc(\wall_{h_{\mathrm d}})$. By \cref{lem:diskapp:apex-bricks}(3)
the branch-width of this minor is at least $(h_{\mathrm d}-1)/32$, which tends to infinity.

\emph{Claim 8.} The branch-width of $\cut(\Gamma_B)=\proj{\bar V_0}{J(B)}$ tends to infinity.

Suppose that it is at most $k$ on a subsequence. Every piece contains at most $c_{\mathrm w}$ elements of
$E_{\mathrm w}$: a piece outside the groups is a single element, and the subedges of a group lie on at most $c_{\mathrm w}$
wall edges. Since $\abs{E_{\mathrm w}}\to\infty$, there are at least two pieces in $\mathcal Y(B)$ for large $i$. The sets
$J_Y$, $Y\in\mathcal Y(B)$, as classes satisfy the hypothesis of \cref{lem:diskapp:apex-triangles}, which gives a tree
whose leaves are the pieces of $\mathcal Y(B)$ and whose cuts have connectivity at most $4k$ in $\proj{\bar V_0}{J(B)}$,
hence, by Claim~5, at most $4k$ in $\proj{\check V'}{E'_{\mathrm d}}$. Delete the pieces without elements of
$E_{\mathrm w}$, suppress vertices of degree two, and replace each remaining piece by a tree with inner degrees three
whose leaves are its elements in $E_{\mathrm w}$ and one attachment leaf, spliced into its old leaf edge. A cut of the new tree is either induced by a cut of the old one, of connectivity at most $4k$ in the
minor by (F5), or has a side of at most $c_{\mathrm w}$ elements. So the minor of Step~11 has branch-width at most
$\max(4k,c_{\mathrm w})$, contradicting Step~11 for large $i$.

Let $w^\ast_h$ be the bound of \cref{thm:disk:wall-or-bw} for the even integer $h$. By Claim~8, for every even $h$ we
have $\bw(\cut(\Gamma_B))>w^\ast_h$ for large $i$, so $\Gamma_B$ contains an $h$-wall. Hence there are even heights
tending to infinity and, for large $i$, a wall $\hat H$ in $\Gamma_B$ of such a height.

\emph{Step 12: flat subwalls, a band and a compass.} For each even $h\ge2$ let $h'(h)$ be the height given by
\cref{thm:disk:flat} for $p'$, four subwalls and $h$. Let $h_i$ be the largest even $h$ with $2\le h\le\hat h$ and $h'(h)\le\hat h$, where $\hat h$ is the height of
$\hat H$; it exists for large $i$, and $h_i\to\infty$ because $\hat h\to\infty$. Let
$\hat H'$ be a subwall of $\hat H$ of height $h'(h_i)$. Since $\Gamma_0$ has no $K_{p'}$ minor, \cref{thm:disk:flat}
applied to $\Gamma_0$ and $\hat H'$ gives a set $X\subseteq V(\Gamma_0)$ with $\abs X<\nu_0$ and pairwise
vertex-disjoint subwalls $\hat H_1,\dots,\hat H_4$ of $\hat H'$ of height $h_i$, disjoint from $X$, each flat and
dividing in $\Gamma^X=(\Gamma_0\setminus X)\cup\hat H'$. By Claim~7(c) two vertices of $X$ lie together in at most one
band support. Since there are more than $\binom{\abs X}2$ bands, some band $A=A_k$ has $\abs{V(\Gamma_A)\cap X}\le1$,
and by Claim~7(a) the graph $\Gamma_A-X$ is connected. Let $V_A=V(\Gamma_A)$.

A piece not in $\mathcal Y(A)$ is \emph{inner} if all its elements lie inside the annulus $A^\circ$, and \emph{outer}
if all lie outside; let $J_{\mathrm{in}}$ and $J_{\mathrm{out}}$ be the sets of exposed elements of inner and outer pieces; their elements are
the \emph{inner} and \emph{outer edges} of $\Gamma_0$.

\emph{Claim 9.} (a) Every piece not in $\mathcal Y(A)$ is inner or outer; the pieces of $\mathcal Y(B)$ are inner, and
the pieces containing fringe subedges are outer. (b) The section of $\bar V_0$ on $J_{\mathrm{in}}\cup J_{\mathrm{out}}$
splits along $J_{\mathrm{in}}$. (c) No vertex outside $V_A$ is incident with both an inner and an outer edge.

(a) An element touching $A^\circ$ lies in $E^\circ_A$, so its piece lies in $\mathcal Y(A)$. A piece with elements inside and
outside $A^\circ$ would have an element in the $\tfrac14$-box and, by Claim~6, diameter at most $\theta$, which is less
than the thickness of $A^\circ$. The pieces of $\mathcal Y(B)$ lie within distance $\theta$ of $B$ and are not in
$\mathcal Y(A)$ (Claim~7(c)), and fringe subedges lie outside the $\tfrac13$-box; so a piece containing a fringe subedge is not in $\mathcal Y(A)$, since
the pieces of $\mathcal Y(A)$ lie within distance $\theta$ of $A$ and hence in the $\tfrac13$-box for large $i$, and it is
outer. (b) By (a), Claim~2 for the annulus
$A^\circ$ and $\hat V=\check V'^\perp$, and Claim~5, the projection of $\bar V_0^\perp$ onto $J_{\mathrm{in}}\cup J_{\mathrm{out}}$
splits along $J_{\mathrm{in}}$; by (F4) and (F1) so does the section of $\bar V_0$. (c) Let $v\notin V_A$ be incident with
an inner edge $e=vu$ and an outer edge $e'=vu'$. Contract the edges $J(A)$ of $\Gamma_A$ to obtain $\Gamma'$; by (a)
its edge set is $J_{\mathrm{in}}\cup J_{\mathrm{out}}$, and $\cut(\Gamma')$ is the section in~(b). By the split, the
inner part $y$ of the star of $v$ in $\Gamma'$ is a vector of $\cut(\Gamma')$. By Claim~7(b) there is a path from
$u$ to $u'$ in $\Gamma_0-v$; its image in $\Gamma'$, together with $e$ and $e'$, forms a closed walk whose edges, taken
modulo two, form a vector of $\cyc(\Gamma')$ meeting $y$ only in $e$, since $v$ is not identified with any other
vertex. A cut and a cycle-space vector meet in an even number of edges, a contradiction.

Let $V_{\mathrm{in}}$ ($V_{\mathrm{out}}$) be the set of vertices outside $V_A$ incident with an inner (outer) edge. By
(c) they are disjoint, every edge at a vertex of $V_{\mathrm{in}}$ is an inner edge (the edges of $\Gamma_A$ have both
ends in $V_A$), and the ends of outer edges lie in $V_{\mathrm{out}}\cup V_A$.

For $j=1,\dots,4$ let $\Sigma_j$ be the perimeter of $\hat H_j$, let $I_j$ be the component of $\Gamma^X-V(\Sigma_j)$
containing the vertices of $\hat H_j$ not on $\Sigma_j$, and let $K_j^+$ be the compass of $\hat H_j$ in $\Gamma^X$,
induced on $V(\Sigma_j)\cup V(I_j)$.

\emph{Claim 10.} (a) The compass $K_j^+$ meets $\hat H'$ only in vertices of $\hat H_j$. (b) The compasses $K_1^+,\dots,K_4^+$ are pairwise
disjoint. (c) Some $K_j^+$ is disjoint from $\Gamma_A-X$. (d) For such $j$, the compass $K$ of $\hat H_j$ in
$\Gamma_0\setminus X$ is contained in $K_j^+$, is flat, and has a rural division; its vertices lie in
$V_{\mathrm{in}}$, and every edge of $\Gamma_0$ at a vertex of $K$ is an inner edge.

(a) Every edge of $\hat H'$ at a vertex of $\hat H_j-V(\Sigma_j)$ lies in $\hat H_j$. Let $y\in V(\hat H')\setminus
V(\hat H_j)$ lie in $K_j^+$; then $y\in I_j$, and a path in $I_j$ from a vertex of $\hat H_j-V(\Sigma_j)$ to $y$ has
two consecutive vertices of $\hat H'$, one inside $\Sigma_j$ and one outside it in the drawing of $\hat H'$, joined by a
subpath with no internal vertex in $\hat H'$ that is not an edge of $\hat H'$ (an edge of $\hat H'$ cannot join a vertex
strictly inside $\Sigma_j$ to one strictly outside without meeting $\Sigma_j$). This is an $\hat H'$-path forbidden by
the dividing property of $\hat H_j$. (b) Let $y\in K_1^+\cap K_2^+$. By (a) and the disjointness of $\hat H_1,\hat
H_2$, $y\notin\hat H'$, so $y\in I_1\cap I_2$. Paths from $y$ to $\hat H_1-V(\Sigma_1)$ in $I_1$ and to $\hat
H_2-V(\Sigma_2)$ in $I_2$ reach $\hat H'$ first at vertices $y_1\in I_1$ and $y_2\in I_2$, which by (a) are inside
$\Sigma_1$ and inside $\Sigma_2$, hence $y_2$ is outside $\Sigma_1$. Their initial segments contain a path from $y_1$
to $y_2$ with no internal vertex in $\hat H'$ and no edge of $\hat H'$, which is forbidden by the dividing property of
$\hat H_1$. (c) By Claim~7(c), $\Gamma_A$ meets $\Gamma_B\supseteq\hat H'$ in at most one vertex. If the connected
graph $\Gamma_A-X\subseteq\Gamma^X$ meets $K_j^+$ but avoids $V(\Sigma_j)$, it lies in $I_j$. So it meets at most one
$K_j^+$ through a perimeter and lies in at most one $I_j$, by (b); at least two of the four compasses are disjoint
from it. (d) The component of $(\Gamma_0\setminus X)-V(\Sigma_j)$ containing $\hat H_j-V(\Sigma_j)$ lies in $I_j$, so
$K\subseteq K_j^+$; a cross in $K$ would be a cross in $K_j^+$, so $K$ is flat, and \cref{thm:disk:rural} gives a
rural division. The graph $K$ is connected, contains $\hat H_j$, whose edges are inner edges by Claim~9(a), and avoids
$V_A$, since it avoids $X$ and $\Gamma_A-X$. Every edge of $K$ therefore is an inner or an outer edge, and two edges of
$K$ sharing a vertex are of the same kind by Claim~9(c); so all edges of $K$ are inner, all vertices of $K$ lie in
$V_{\mathrm{in}}$, and all edges of $\Gamma_0$ at them are inner edges.

Fix $j$ as in Claim~10(c) and $K$ as in Claim~10(d).

\emph{Step 13: the partial compression and the widths.} Let $\mathcal Y_{\mathrm{in}}$ be the set of inner pieces
contained in groups; these are the devices. For every piece $Y$ in a group fix a linear section $\ell_Y\colon\mathfrak C_Y\to\proj{\check V'}Y$
of the quotient map, with $\iota_Y$ as in the proof of Claim~4. For a potential $a$ on $V(\Gamma_0)$ and $\psi=(\psi_Y)_Y$ with $\psi_Y\in\sect{\check V'}Y$ let $x(a,\psi)$ be the vector
with $x(a,\psi)_Y=\ell_Y(\iota_Y^{-1}(\nabla a|_{J_Y}))+\psi_Y$ (for a singleton piece outside the groups, $x(a,\psi)_e=(\nabla a)_e$). By Claim~4
and the argument of its last part, $\check V'=\set{x(a,\psi)}$. The coordinate $x(a,\psi)_Y$ depends only on $\psi_Y$ and on the
potentials of the ends of the exposed elements $J_Y$.

If $\check V'=\check V$, let $V'=\Att'=\set{(x,\Upsilon x+\eta)}$; if $\check V'=\check V^\perp$, let $V'=\Att'^\perp=\set{(x'+\Upsilon\T\eta',\eta'):x'\in
\check V^\perp,\ \eta'\in V_{\mathrm{ext}}^\perp}$: for a vector $(x'',\eta')$ the orthogonality conditions are $\eta'\in V_{\mathrm{ext}}^\perp$ and
$x''+\Upsilon\T\eta'\in \check V^\perp$, so $x''=x'+\Upsilon\T\eta'$ with $x'\in \check V^\perp$. In both
cases $\dist(\tilde V_i,V')\le b+1$, and by Claim~9(a) the map $\Upsilon$, or $\Upsilon\T\eta'$, involves only coordinates of outer
pieces. Let $\bar V_1$ be the space of the vectors
\begin{align*}
  &\Bigl((\nabla a|_{J_Y})_{Y\in\mathcal Y_{\mathrm{in}}},\ \bigl(x(a,\psi)_Y\bigr)_{Y\notin\mathcal Y_{\mathrm{in}}},\
  \Upsilon x(a,\psi)+\eta\Bigr)&&\text{if }\check V'=\check V,\\
  &\Bigl((\nabla a|_{J_Y})_{Y\in\mathcal Y_{\mathrm{in}}},\ \bigl(\tilde x_Y\bigr)_{Y\notin\mathcal Y_{\mathrm{in}}},\
  \eta'\Bigr)\ \text{with } \tilde x=x(a,\psi)+\Upsilon\T\eta'&&\text{if }\check V'=\check V^\perp,
\end{align*}
over all $a$, $\psi$ and $\eta\in V_{\mathrm{ext}}$ (or $\eta'\in V_{\mathrm{ext}}^\perp$), with $x(a,\psi)$ taken in $\check V'$. Then $V'\to \bar V_1$ is a device
compression with devices $\mathfrak D_Y$, $Y\in\mathcal Y_{\mathrm{in}}$, and with all other elements uncompressed. Indeed
$\proj{\bar V_1}{J_Y}=\proj{\bar V_0}{J_Y}=m_Y(\F_2^2)$. If $(\zeta_Y,x_Y)\in \mathfrak D_Y$ with $m_Y(\zeta_Y)=\nabla a|_{J_Y}$, then
$x_Y+\sect{\check V'}Y=\pi_Y(\zeta_Y)=\iota_Y^{-1}(\nabla a|_{J_Y})$, since $m_Y=\iota_Y\circ\pi_Y$, so $x_Y=x(a,\psi')_Y$ for some
$\psi'_Y$; the expanded vectors are therefore exactly the vectors of $V'$, because the terms with $\Upsilon$ do not involve
inner pieces. The coordinates of $\bar V_1$ that belong to inner pieces, compressed or not, read $\nabla a$ on the edges
$J_{\mathrm{in}}$ of $\Gamma_0$, for the same potentials $a$ as in $\bar V_0$. Every other coordinate of
$\bar V_1$ depends on $a$ only through the potentials of the ends of the exposed elements of pieces in $\mathcal Y(A)$ and of outer
pieces, which lie in $V_A\cup V_{\mathrm{out}}$, and otherwise on the free variables $\psi$ and $\eta$ (or $\eta'$).

For the widths, let $H_{\mathrm r}$ be a subwall of $H_{\mathrm c}$ of order $h_{\mathrm r}=\lfloor h_{\mathrm c}/50\rfloor$
whose coordinate box lies in the $\tfrac12$-box at distance at least $h_{\mathrm c}/25$ from the $\tfrac14$-box and
from the boundary of the $\tfrac12$-box. The inner pieces lie inside $A^\circ\subseteq$ the $\tfrac14$-box, so for every device
$Y$ the set $E\setminus Y$ contains the subedges of $H_{\mathrm r}$, the subedges of $H_{\mathrm c}$ at its vertices, and the
elements of the parts reading its vertices. If $V'=\Att'$, the projection onto $E(H_{\mathrm r})$ is $\cut(H_{\mathrm
r})$. If $V'=\Att'^\perp$, pinning $E_{\mathrm{out}}$ gives $\sect{(\Att'^\perp)}{E_R}=\check V^\perp$ (this commutes with
deleting $Y$, which is disjoint from $E_{\mathrm{out}}$), and the pinning of Step~11 gives $\cyc(H_{\mathrm r})$. In
both cases contracting the extra subedges (sections of the cut space, projections of the cycle space) gives $\cut(\wall)$ or its complement for a wall of order
$h_{\mathrm r}$. Branch-width does not increase on minors, by (F5), so by \cref{lem:diskapp:apex-bricks}(3) the
branch-width of $\proj{V'}{(E\setminus Y)}$ is at least $(h_{\mathrm r}-1)/32$ for every device $Y$, a bound that
tends to infinity and does not depend on~$Y$.

\emph{Step 14: the apex.} Let $V''$ be the subspace of $\bar V_1$ given by the potentials $a$ that are constant on $X$; it
has codimension at most $\max(0,\abs X-1)$, so $\dist(\bar V_1,V'')<\nu_0$. Let $\Gamma$ be obtained from $K$ by adding a vertex $o$
and, for every edge of $\Gamma_0$ from a vertex of $K$ to a vertex of $X$, an apex edge from $o$ to that vertex of
$K$. We show that $V''$ is a rural compass with an apex on $\hat H_j$, with extra elements all elements of $\bar V_1$ other than
the edges of $K$ and the apex edges. Write the potentials of $V''$ as $a_K$ on $V(K)$, the common value $a_o$ on $X$ (a free parameter if
$X=\emptyset$), and $a_{\mathrm{rest}}$ on the remaining vertices of $\Gamma_0$, and substitute $a_{\mathrm{rest}}=a_o\ones+a'$. By Claim~10(d) the edges of $K$ and the apex edges are inner edges, and they read $\nabla(a_K,a_o)$. Every other
coordinate is linear in $(a_K,a_o,a',\psi,\eta)$ (or $(a_K,a_o,a',\psi,\eta')$ in the dual case). It does not involve the potentials of vertices of $K$ off the perimeter
$\Sigma_j$: an inner edge at such a vertex is an edge of $K$ or an apex edge, because $K$ contains the component
$(\Gamma_0\setminus X)-V(\Sigma_j)$ around it together with all its edges in $\Gamma_0\setminus X$; and the other
coordinates involve only vertices of $V_A\cup V_{\mathrm{out}}$ and of $X$, which are not in $K$. So the extra elements
read $\mathfrak M(a_K,a_o)+z$, where $\mathfrak M$ depends only on the potentials of $\Sigma_j$ and of $o$ and $z$ is a
linear function of the free variables $(a',\psi,\eta)$; these range over a subspace $V_F$. Every coordinate of $\bar V_1$ is
unchanged when all potentials of $\Gamma_0$ are shifted by a constant, and after the substitution such a shift changes
only $a_K$ and $a_o$; hence $\mathfrak M$ vanishes on constant potentials. The compass $K$ of the $h_i$-wall $\hat H_j$ in
$\Gamma_0\setminus X$ has a rural division by Claim~10(d), and $h_i$ is even. If $X=\emptyset$ the apex is isolated.
This is the form of \cref{def:disk:compass}.

This proves \cref{thm:disk:apex} with $\dist(\tilde V_i,V'_i)\le b+1$ and $\dist(\bar V_{1,i},V''_i)<\binom{p'}2$, on the
subsequence of Steps~2 and~6 and for large $i$.
\end{proof}

\providecommand{\nd}{\operatorname{nd}}       

\subsection{Deep disks and apex grids}\label{sec:diskapp:deep}

This subsection proves \cref{thm:disk:deep}. We first study a rural division through the graph of its nodes, then
trace nested cycles around squares of a grid that the wall induces in that graph, and finally treat the two cases of
the theorem.

Fix one rural compass with an apex (\cref{def:disk:compass}); we drop the index of the sequence until the end of the
proof. Thus $H$ is an $h$-wall, $h$ even, in a graph, with perimeter $C$ and compass $K$, and the members of the rural
division of $K$ are its \emph{flaps}. The apex is $o$, and $\Gamma$ is $K$ together with $o$ and the apex edges. The space
is $V=\set{(\nabla a,\mathfrak M a+z):a\in\F_2^{V(\Gamma)},\ z\in V_F}$ on $E(\Gamma)\sqcup F$, where $\mathfrak M$ reads only the
potentials of the vertices of $C$ and of $o$ and vanishes on constant potentials. We write $\nd(A)$ for the set of nodes
of a flap $A$ and call a vertex of $K$ a \emph{node} if it is a node of some flap. The flaps cover $K$. The compass is connected: it consists of $C$ and a component of the rest of
the graph that contains a vertex of $H$, and a path in $H$ from that vertex to $C$ joins the component to $C$. It
contains $H$, since the vertices of $H$ off $C$ induce a connected subgraph of $H$. The corners lie on $C$. Distinct
flaps have disjoint edge sets, so every edge of $K$ lies in exactly one flap.

\begin{lemma}[Flaps and nodes]\label{lem:diskapp:deep-flaps}
\begin{enumerate}
  \item A vertex of $K$ that is not a node lies in exactly one flap, its \emph{flap}, and every edge of $K$ at it lies in
  that flap. A node that lies in a flap $A$ belongs to $\nd(A)$.
  \item Let $P$ be a path in $K$ whose first vertex $x$ is not a node, and let $A$ be the flap of $x$. If $P$ contains no
  node, then $P$ lies in $A$. Otherwise all vertices and edges of $P$ up to its first node lie in $A$, and its first node
  lies in $\nd(A)$.
  \item The corners are nodes. Every flap is connected and has a node.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Distinct flaps meet only in common nodes, so a vertex in two flaps is a node. An edge of $K$ at a vertex $x$ that is not
a node lies in a flap, which contains $x$; it is the flap $A$ of $x$, since an edge at $x$ outside $A$ would make $x$ a node
of $A$. If a node $v$ lies in $A$ and is a node of a flap $A'$, then $A=A'$ or $v$ is a common node of $A$ and $A'$; in
both cases $v\in\nd(A)$.

(2) Walk along $P$ from $x$. As long as the current vertex is not a node, it lies in $A$ and in no other flap, by
part~1; so the next edge of $P$ lies in $A$, by part~1, and so does its other end. Hence $P$ lies in $A$ up to its first
node, or entirely if it has none, and the first node lies in $\nd(A)$ by part~1.

(3) A corner lies in some flap and is a node of it by definition. Let $X$ be a component of a flap $A$ that contains no
node. By part~1 every edge of $K$ at a vertex of $X$ lies in $A$, hence in $X$, so $X$ is a component of $K$ and equals
$K$. Then $A$ contains the four corners, which are nodes; a contradiction. Hence every component of $A$ contains a node,
and as any two nodes of $A$ are joined by a path in $A$, the flap is connected. It is nonempty, since it has an edge or
a vertex in no other flap, so it has a node.
\end{proof}

The \emph{node graph} $\hat K$ has the nodes as vertices and, for every flap $A$ and every two distinct nodes of $A$, an
edge joining them that \emph{belongs} to $A$: every flap contributes a clique on its nodes, and two flaps with two common
nodes contribute parallel edges. It has no loops. The \emph{incidence graph} $\tilde K$ is the bipartite graph on the
flaps and the nodes in which a flap $A$ is adjacent to the nodes in $\nd(A)$; it has no parallel edges, and every flap
has degree at most three in it. Since the division is rural, $\tilde K$ is drawn topologically in a closed disk, so by
\cref{lem:diskapp:plane-straighten} it has a polygonal drawing in the plane.

\begin{lemma}[Projections and hulls]\label{lem:diskapp:deep-project}
\begin{enumerate}
  \item Let $u,v$ be nodes that are consecutive along a path or a cycle of $K$, with no node between them. Then the part
  between them lies in a single flap $A$ with $u,v\in\nd(A)$, so $\hat K$ has an edge $uv$ belonging to $A$. In
  particular a path of $K$ between two nodes \emph{projects} to a walk of $\hat K$ through its nodes in their order, and
  $\hat K$ is connected.
  \item Let $X$ be a connected subgraph of $K$ that contains a node. Then $\hat K$ has a connected subgraph whose vertex
  set is the set of nodes of $X$. If $X'$ is another such subgraph, disjoint from $X$, and an edge of $K$ joins $X$ to
  $X'$, then an edge of $\hat K$ joins a node of $X$ to a node of $X'$.
  \item For a set $\mathcal N$ of nodes let $K\langle \mathcal N\rangle$ be the union of the flaps $A$ with $\nd(A)\cap \mathcal N\ne\emptyset$. If
  $X$ is as in part~2 and $\mathcal N$ is its set of nodes, then every vertex of $X$ and every edge of $K$ at a vertex of $X$
  lies in $K\langle \mathcal N\rangle$. If no path of $\hat K$ with at most two edges joins a node in $\mathcal N$ to a node in $\mathcal N'$, then
  $K\langle \mathcal N\rangle$ and $K\langle \mathcal N'\rangle$ have no common vertex.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) If the part between $u$ and $v$ is one edge, its flap contains both ends, which belong to its node set by
\cref{lem:diskapp:deep-flaps}(1). Otherwise its second vertex $x$ is not a node; by \cref{lem:diskapp:deep-flaps}(2),
applied to the part from $x$ to $v$, that part lies in the flap $A$ of $x$ and $v\in\nd(A)$, and the edge $ux$ lies in $A$
by \cref{lem:diskapp:deep-flaps}(1), so $u\in\nd(A)$. The corners are nodes, and any two nodes are joined by a path of the
connected graph $K$, whose projection joins them in $\hat K$.

(2) The projections of all paths of $X$ between nodes of $X$ form a subgraph of $\hat K$ on the nodes of $X$, which is
connected because $X$ is. For the second claim let $xx'$ be the edge, with $x\in X$ and $x'\in X'$. A path in $X$ from a
node to $x$, the edge $xx'$ and a path in $X'$ from $x'$ to a node form a path of $K$; on it the last node in $X$ and
the first node in $X'$ are consecutive nodes, and part~1 applies.

(3) A node of $X$ lies in a flap, which has that node and so belongs to $K\langle \mathcal N\rangle$. A vertex $x$ of $X$ that is
not a node lies only in its flap $A$, and the first node of a path in $X$ from $x$ to a node of $X$ lies in $\nd(A)$ by
\cref{lem:diskapp:deep-flaps}(2), so $A\subseteq K\langle \mathcal N\rangle$. An edge of $K$ at a vertex $x$ of $X$ lies in a
flap containing $x$: one with the node $x$, or the flap of $x$. For the last claim suppose a vertex $y$ lies in flaps
$A\subseteq K\langle \mathcal N\rangle$ and $A'\subseteq K\langle \mathcal N'\rangle$, with $u\in\nd(A)\cap \mathcal N$ and $u'\in\nd(A')\cap \mathcal N'$.
If $A=A'$, then $u=u'$ or $uu'$ is an edge of $\hat K$. Otherwise $y$ is a common node of $A$ and $A'$, and $u,y,u'$ is a
walk with at most two edges. Either way some path with at most two edges joins $\mathcal N$ to $\mathcal N'$.
\end{proof}

\begin{lemma}[Local redrawing]\label{lem:diskapp:deep-redraw}
Let $H^\circ$ be a graph without loops or parallel edges that is drawn in the plane with straight edges: distinct
vertices are distinct points, every edge is the segment between its ends, two edges meet only in common ends, and no
edge passes through another vertex. Let
$y$ be a vertex of degree $d\in\set{2,3}$, and let $y_1,\dots,y_d$ be its neighbors in the counterclockwise order of
their segments around $y$ (indices modulo $d$). For $k\in[d]$ let $\Sigma_k$ be the closed angular sector at $y$ swept
counterclockwise from the segment $yy_k$ to the segment $yy_{k+1}$; it contains no other segment at $y$. Let
$P\subseteq[d]$ be a set of indices, with $\abs P\le1$ if $d=2$. Let $H^\circ_y$ arise from $H^\circ$ by deleting $y$ and
adding, for every $k\in P$, a new vertex adjacent to $y_k$ and $y_{k+1}$. Then $H^\circ_y$ is drawn with straight edges
by keeping the drawing of $H^\circ-y$ and placing each new vertex inside its sector $\Sigma_k$, close to $y$.
\end{lemma}

\begin{proof}
For $k\in P$ let $\theta_k\in(0,2\pi)$ be the angle of $\Sigma_k$, and for $\varepsilon_0>0$ let $x_k$ be the point at
distance $\varepsilon_0$ from $y$ on the bisector of $\Sigma_k$. The new vertex for $k$ is placed at $x_k$, and its edges are the
segments $y_kx_k$ and $x_ky_{k+1}$. The two halves of $\Sigma_k$ cut out by its bisector are convex sectors of angle
$\theta_k/2<\pi$. The segment $y_kx_k$ lies in the half bounded by the ray through $y_k$, meets the bisector only in
$x_k$, meets the ray through $y_k$ only in $y_k$, and misses the other bounding ray of $\Sigma_k$. Moreover the point
$(1-t)y_k+t x_k$ is within distance $t\varepsilon_0\le\varepsilon_0$ of the point $(1-t)y_k+t y$ of the segment $yy_k$. The same
holds for $x_ky_{k+1}$, with $y_{k+1}$ in place of $y_k$ and the other half.

Let $\varepsilon_0$ be smaller than the distance from $y$ to every vertex other than $y$ and to every edge not at $y$, and
smaller than the distance from each segment $yy_k$ to every vertex other than $y,y_k$ and to every edge of $H^\circ$
without a common end with $yy_k$. We check the conditions on the new drawing.
\begin{itemize}
  \item An old vertex other than $y_k$, and an old edge of $H^\circ-y$ not at $y_k$, have no common end with $yy_k$, so
  they miss $y_kx_k$ by the distance bound.
  \item An old edge at $y_k$ leaves $y_k$ in a direction different from that of the segment $y_ky$, since edges meet only in
  common ends. As $\varepsilon_0\to0$ the direction from $y_k$ to $x_k$ tends to that of $y_ky$; so for $\varepsilon_0$ small, this
  edge and $y_kx_k$ leave $y_k$ in different directions and meet only in $y_k$.
  \item The two new edges for one $k$ lie in different halves of $\Sigma_k$ and meet the bisector only in $x_k$, so they
  meet only in $x_k$.
  \item New edges for $k\ne l$ lie in $\Sigma_k$ and $\Sigma_l$. These sectors meet only in $y$ and in common bounding rays,
  and a common bounding ray is the ray through a common neighbor $y_m$; a new edge meets the bounding rays of its sector
  only in its end on them. So the two edges meet at most in a common end $y_m$.
  \item The point $x_k$ lies within $\varepsilon_0$ of $y$, so it is no old vertex and lies on no old edge of $H^\circ-y$; it
  lies in the interior of $\Sigma_k$ and so on no new edge for $l\ne k$.
\end{itemize}
These are finitely many conditions, each holding for all small $\varepsilon_0>0$, so one $\varepsilon_0$ satisfies all of them.
\end{proof}

\begin{lemma}[Drawing the node graph]\label{lem:diskapp:deep-draw}
The node graph $\hat K$ has a polygonal drawing in the plane.
\end{lemma}

\begin{proof}
Subdivide every edge of the polygonal drawing of $\tilde K$ at the bends of its arc. This gives a straight-edge drawing of
a subdivision of $\tilde K$, without loops or parallel edges, in which the edge between a flap $A$ and a node $u$ becomes
a path, the \emph{arm} from $A$ to $u$. We change the graph by \cref{lem:diskapp:deep-redraw}, keeping straight edges.

First treat every flap $A$ in turn. If $\abs{\nd(A)}=1$, delete the vertex $A$ and the inner vertices of its arm. If
$\abs{\nd(A)}=2$, apply the lemma to $y=A$ with one index, and if $\abs{\nd(A)}=3$, with all three indices. Flap vertices
are pairwise nonadjacent and keep their neighbors under these steps, so the steps for different flaps do not interfere.
Afterwards each flap $A$ with at least two nodes has, for each $u\in\nd(A)$, an \emph{end} $r_u$, the former neighbor of
$A$ on the arm to $u$ (possibly $u$ itself). The rest of that arm, from $r_u$ to $u$, is still called the arm. For any
two nodes $u,v$ of $A$ there is a path $\pi_{uv}$ from $r_u$ to $r_v$ whose inner vertices are new vertices of degree two. Distinct flaps have
disjoint arms and paths apart from their nodes.

Next, as long as some end $r_u$ differs from $u$, choose one, of a flap $A$. It is not a node, and its neighbors are the
next vertex $r'$ of its arm and the second vertices $s_v$ of the paths $\pi_{uv}$, $v\in\nd(A)\setminus\set u$. So it has
degree three or two. In the first case apply the lemma to $y=r_u$ with the two sectors bounded by the segment to
$r'$, one for each $s_v$; in the second case, with one of the two sectors between $r'$ and the single $s_v$. The new vertex for $s_v$ is adjacent to $r'$ and
$s_v$, so the path $\pi_{uv}$ now starts at $r'$, which becomes the new end, and the arm loses one edge. When every end
$r_u$ equals $u$, every arm is trivial, every flap vertex and inner arm vertex has been deleted, and for every flap $A$
and every two nodes $u,v$ of $A$ the path $\pi_{uv}$ joins $u$ to $v$. These paths are internally disjoint and their
inner vertices have degree two, so the graph is a subdivision of $\hat K$ drawn with straight edges. Its paths
$\pi_{uv}$ are polygonal arcs, which is a polygonal drawing of $\hat K$.
\end{proof}

Fix such a drawing, and regard it as a drawing in $\mathbb S^2=\R^2\cup\{\infty\}$; its arcs and closed curves are polygonal,
and \cref{lem:disk:jordan} applies to them. A cycle $Q$ of $\hat K$ is a polygonal simple closed curve, and the two
components of $\mathbb S^2\setminus Q$ are its \emph{sides}. Since two edges meet only in common ends and no vertex lies
inside an edge, the drawings of two subgraphs without a common vertex are disjoint, and the drawing of a connected
subgraph is connected. Hence:
\begin{itemize}
  \item[(D1)] a connected subgraph of $\hat K$ with no vertex on $Q$ lies in one side of $Q$;
  \item[(D2)] an edge of $\hat K$ that is not an edge of $Q$ lies, apart from its ends, in one side of $Q$, and its ends
  lie in the closure of that side;
  \item[(D3)] a path of $\hat K$ with one end in each side of $Q$ contains a vertex of $Q$ (its drawing meets $Q$, and a
  common point of two subgraphs is a common vertex or lies on a common edge).
\end{itemize}

\begin{lemma}[A grid in the node graph]\label{lem:diskapp:deep-model}
Let $t=\lfloor(h-20)/40\rfloor$. There are pairwise disjoint connected subgraphs $X_q$ of $K$, $q\in[t]^2$, avoiding
$V(C)$ and each containing a node, and for any two indices $q,q'$ that differ by one in exactly one coordinate an edge $e_{qq'}$ of $K$ joining $X_q$
to $X_{q'}$. Consequently there are trees $Y_q\subseteq\hat K$ with $V(Y_q)$ the set of nodes of $X_q$, and edges
$f_{qq'}$ of $\hat K$ joining $Y_q$ to $Y_{q'}$ for any two such indices; they form a model of the $t\times t$ grid in
$\hat K$ that avoids the nodes on $C$.
\end{lemma}

\begin{proof}
Write the $h$-wall in the coordinates of \cref{sec:disk:gm}: the graph $\wall$ on the points $(x,y)$ with $0\le x\le 2h+1$
and $0\le y\le h$ other than $(0,0)$ and $(2h+1,h)$, with all horizontal edges and the vertical edges $(x,y)(x,y+1)$ with
$x+y$ odd. Then $H$ is a subdivision of $\wall$, the corners are $(1,0)$, $(2h+1,0)$, $(0,h)$ and $(2h,h)$, and the
perimeter uses only vertices in the rows $0$ and $h$ and in the columns $0$, $1$, $2h$ and $2h+1$. A subgraph of $\wall$ has
an image in $H$, and disjoint subgraphs have disjoint images. For $1\le c\le h-1$ the subgraph of $\wall$ induced by the
columns $2c$ and $2c+1$ is a path $\zeta_c$ from $(2c,0)$ to $(2c+1,h)$ (recall that $h$ is even) that meets every row in a
horizontal edge; it enters row $0$, coming down, at $(2c+1,0)$ and row $h$, going up, at $(2c,h)$.

For $q=(q_1,q_2)\in[t]^2$ let the \emph{room} $H_q$ be the image of the subgraph of $\wall$ induced by the box of columns
$x_q,\dots,x_q+39$ and rows $y_q,\dots,y_q+19$, where $x_q=80q_2-60$ and $y_q=40q_1-20$. Each row of the box is a path, and
consecutive rows are joined by a vertical edge inside the box, so $H_q$ is connected. By the choice of $t$ all boxes lie
in the columns $20,\dots,2h-61$ and the rows $20,\dots,h-21$, so the rooms and the connectors below avoid the perimeter.
Join $H_q$ to $H_{q+(0,1)}$ by the image of row $y_q+10$ between the two boxes. Join it to $H_{q+(1,0)}$ by the image of the subpath of $\zeta_c$, $c=x_q/2+10$, from its last vertex in row $y_q+19$ to its first vertex in row
$y_q+40$.
These connectors are pairwise disjoint and meet the rooms only in their ends. Let $X_q$ be $H_q$ together with the
connectors from $q$ to $q+(0,1)$ and to $q+(1,0)$ without their last vertices, and let $e_{qq'}$ be the last edge of the
connector from $q$ to $q'$. These subgraphs are connected, pairwise disjoint and avoid $V(C)$.

Each room $H_q$ contains a node. Otherwise, by \cref{lem:diskapp:deep-flaps}(1), all edges of $H_q$ at a common vertex lie
in the same flap, so the connected graph $H_q$ lies in a single flap $A$, and none of its vertices is a node. With
$c=x_q/2+1$ and $c'=x_q/2+18$, the images of the following four paths of $\wall$ are disjoint paths of $K$ from $H_q$ to
the four corners.
\begin{itemize}
  \item Follow $\zeta_c$ from row $y_q+19$ up to $(2c,h)$, then row $h$ to $(0,h)$.
  \item Follow $\zeta_c$ from row $y_q$ down to $(2c+1,0)$, then row $0$ to $(1,0)$.
  \item Follow $\zeta_{c'}$ from row $y_q+19$ up to $(2c',h)$, then row $h$ to $(2h,h)$.
  \item Follow $\zeta_{c'}$ from row $y_q$ down to $(2c'+1,0)$, then row $0$ to $(2h+1,0)$.
\end{itemize}
The two upward paths use only rows at least $y_q+19$, and the downward ones only rows at most $y_q$. The paths along
$\zeta_c$ use only columns at most $2c+1$, and the others only columns at least $2c'$. Each path starts at a vertex of
$H_q$ and ends at a corner, which is a node, so by \cref{lem:diskapp:deep-flaps}(2) its first node lies in $\nd(A)$. The four first
nodes are distinct, which contradicts $\abs{\nd(A)}\le3$.

The trees $Y_q$ and the edges $f_{qq'}$ now come from \cref{lem:diskapp:deep-project}(2), with $Y_q$ a spanning tree of
the connected subgraph given there. They are vertex-disjoint since the $X_q$ are, and they avoid the nodes on $C$.
\end{proof}

We use the notation of \cref{lem:diskapp:deep-model} from now on. Indices $q,q'\in[t]^2$ are adjacent if they differ by one
in exactly one coordinate. A \emph{square} is a set $S=[i,i+s]\times[j,j+s]\subseteq[2,t-1]^2$ with $s\ge2$, its \emph{side}; its
\emph{interior} is $S^\circ=[i+1,i+s-1]\times[j+1,j+s-1]$, its \emph{boundary} is $S\setminus S^\circ$, and
$S^{+r}=[i-r,i+s+r]\times[j-r,j+s+r]$ and $S^{-r}=S^{+(-r)}$ for integers $r$ (a square again when it lies in
$[2,t-1]^2$ and has side at least two). Going around the boundary of $S$ in cyclic order, consecutive indices $q,q'$ are joined by the edge $f_{qq'}$, and
in each $Y_q$ the unique path between the ends of the two such edges at $Y_q$ connects them; the union of these edges and
paths is the cycle $Q(S)$ of $\hat K$. Let $\mathrm{In}(S)$ be the union of the trees $Y_q$, $q\in S^\circ$, and of the
edges $f_{qq'}$ with $q,q'\in S^\circ$, and $\mathrm{Out}(S)$ the same for indices not in $S$. Both are connected
subgraphs of $\hat K$ without vertices on $Q(S)$, since $S^\circ$ and $[t]^2\setminus S$ are connected sets of indices.

\begin{lemma}[Square cycles]\label{lem:diskapp:deep-squares}
Let $S$ be a square.
\begin{enumerate}
  \item $\mathrm{In}(S)$ and $\mathrm{Out}(S)$ lie in different sides of $Q(S)$. Let $\mathbb D(S)$ be the closure of the
  side containing $\mathrm{In}(S)$; it is a closed disk with boundary $Q(S)$.
  \item If $S'$ is a square with $S'\subseteq S^\circ$, then $\mathbb D(S')$ lies in the interior of $\mathbb D(S)$. If $S'$ is a
  square disjoint from $S$, then $\mathbb D(S')\cap\mathbb D(S)=\emptyset$.
  \item For every flap $A$, either $\nd(A)\subseteq\mathbb D(S)$ or $\nd(A)$ misses the interior of $\mathbb D(S)$. Every node
  in $\mathbb D(S)$ is joined to $Q(S)$ by a path of $\hat K$ drawn in $\mathbb D(S)$.
  \item If $S^{+2}$ is a square, every path of $\hat K$ from a node in $\mathbb D(S)$ to a node outside $\mathbb D(S^{+2})$ has
  at least three edges, so $K\langle \mathcal N\rangle$ and $K\langle \mathcal N'\rangle$ have no common vertex when the nodes of $\mathcal N$ lie in
  $\mathbb D(S)$ and those of $\mathcal N'$ outside $\mathbb D(S^{+2})$. The latter holds for $\mathcal N'=V(Y_q)$ with $q\notin S^{+2}$, for the
  nodes in $\mathbb D(S')$ with $S'$ a square disjoint from $S^{+2}$, and for $\mathcal N'=V(Q(S'))$ with $S'$ a square containing
  $S^{+3}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By (D1) each of $\mathrm{In}(S)$ and $\mathrm{Out}(S)$ lies in one side. Let $S=[i,i+s]\times[j,j+s]$ and choose
$j'$ and $i'$ strictly between $j$ and $j+s$, respectively $i$ and $i+s$. The trees $Y_{(i,j')},\dots,Y_{(i+s,j')}$ with
the edges $f$ between consecutive ones form a tree that meets $Q(S)$ only in $Y_{(i,j')}$ and $Y_{(i+s,j')}$. Take a path
in it from a vertex of $Q(S)$ in $Y_{(i,j')}$ to a vertex of $Q(S)$ in $Y_{(i+s,j')}$, and let $P_{\mathrm{in}}$ be its part
from the last vertex $a$ on $Q(S)$ in $Y_{(i,j')}$ to the next vertex $b$ on $Q(S)$. Then $b\in Y_{(i+s,j')}$, the path
$P_{\mathrm{in}}$ meets $Q(S)$ only in $a$ and $b$, and it passes through $Y_{(i+1,j')}\subseteq\mathrm{In}(S)$. In the
same way, using $\mathrm{Out}(S)$, which is connected and contains $Y_{(i',j-1)}$ and $Y_{(i',j+s+1)}$, the edges
$f$ from these trees to $Y_{(i',j)}$ and $Y_{(i',j+s)}$, and these two trees, we get a path $P_{\mathrm{out}}$ that meets
$Q(S)$ only in its ends $l\in Y_{(i',j)}$ and $r\in Y_{(i',j+s)}$ and passes through $\mathrm{Out}(S)$. The two paths are
disjoint, as they use different trees. Along $Q(S)$ the four ends lie in the trees of the top, right, bottom and left
sides of $S$ in this cyclic order, so $l$ and $r$ lie in different components $Q_1,Q_2$ of $Q(S)\setminus\set{a,b}$.

Suppose that the interiors of both paths lie in the same side, with closure $\mathbb D$, a closed disk with boundary $Q(S)$
by \cref{lem:disk:jordan}. Then $P_{\mathrm{in}}$ is a polygonal arc in $\mathbb D$ with its ends on the boundary and its
interior in the interior, so by \cref{lem:disk:jordan} the set $\mathbb D\setminus P_{\mathrm{in}}$ has two components, whose
closures $\mathbb D_1,\mathbb D_2$ meet exactly in $P_{\mathrm{in}}$ and have boundaries $P_{\mathrm{in}}\cup\bar Q_1$ and
$P_{\mathrm{in}}\cup\bar Q_2$. The interior of $P_{\mathrm{out}}$ is connected and misses $P_{\mathrm{in}}$, so it lies in
one component, say the one with closure $\mathbb D_1$; then $l,r\in\mathbb D_1$. But one of $l,r$ lies in $Q_2\subseteq
\mathbb D_2\setminus P_{\mathrm{in}}$, which misses $\mathbb D_1$. Hence the interiors lie in different sides, and so do
$\mathrm{In}(S)$ and $\mathrm{Out}(S)$, which they meet. The closure of a side is a closed disk with boundary $Q(S)$ by
\cref{lem:disk:jordan}.

(2) If $S'\subseteq S^\circ$, then $Q(S)\subseteq\mathrm{Out}(S')$ lies outside $\mathbb D(S')$ by part~1, so the connected set
$\mathbb D(S')$ lies in one side of $Q(S)$; it contains $Q(S')\subseteq\mathrm{In}(S)$, so it lies in the interior of
$\mathbb D(S)$. If $S'\cap S=\emptyset$, then $Q(S)\subseteq\mathrm{Out}(S')$ again misses $\mathbb D(S')$, and now
$Q(S')\subseteq\mathrm{Out}(S)$ lies outside $\mathbb D(S)$, so $\mathbb D(S')$ misses $\mathbb D(S)$.

(3) Two nodes of $A$ are joined by an edge of $\hat K$ belonging to $A$. If one of them lies in the interior of
$\mathbb D(S)$, that edge is not an edge of $Q(S)$, and by (D2) the other end lies in $\mathbb D(S)$. For the second claim let
$v$ be a node in the interior of $\mathbb D(S)$ (nodes on $Q(S)$ are trivial). The connected graph $\hat K$ has a path from
$v$ to a vertex of $\mathrm{Out}(S)$, and by (D3) it meets $Q(S)$. Its part up to the first vertex on $Q(S)$ has no other
vertex on $Q(S)$ and no edge of $Q(S)$. So, apart from that vertex, it lies in the side of $v$ by (D1) and (D2).

(4) By part~2, $\mathbb D(S)$ lies in the interior of $\mathbb D(S^{+1})$, which lies in the interior of $\mathbb D(S^{+2})$. A
path from a node in $\mathbb D(S)$ to a node outside $\mathbb D(S^{+2})$ has ends in different sides of $Q(S^{+1})$ and of
$Q(S^{+2})$, so by (D3) it contains a vertex of each; these cycles are disjoint and contain neither end, so the path has
at least two inner vertices. The statement about $K\langle\cdot\rangle$ is \cref{lem:diskapp:deep-project}(3). For
$q\notin S^{+2}$ the tree $Y_q$ lies in $\mathrm{Out}(S^{+2})$; for $S'$ disjoint from $S^{+2}$ part~2 applies; and if
$S'\supseteq S^{+3}$, the boundary of $S'$ is disjoint from $S^{+2}$, so $Q(S')\subseteq\mathrm{Out}(S^{+2})$.
\end{proof}

For a square $S$, call a vertex $x$ of $K$ \emph{inside} $S$ if $x$ is a node in the interior of $\mathbb D(S)$, or not a
node and its flap has a node in the interior of $\mathbb D(S)$; call it \emph{outside} $S$ if the same holds with
$\mathbb S^2\setminus\mathbb D(S)$ in place of the interior of $\mathbb D(S)$. By \cref{lem:diskapp:deep-squares}(3) no vertex is
both. The \emph{fence} $\mathcal F(S)$ is the union of the flaps to which the edges of $Q(S)$ belong. It is connected, since
its flaps are connected (\cref{lem:diskapp:deep-flaps}(3)) and consecutive edges of $Q(S)$ have a common end, which lies
in both flaps; it contains $V(Q(S))$; and $\mathcal F(S)\subseteq K\langle V(Q(S))\rangle$.

\begin{lemma}[Separation in the compass]\label{lem:diskapp:deep-sep}
Let $S$ be a square. Every path of $K$ from a vertex inside $S$ to a vertex outside $S$ contains a vertex of $Q(S)$.
\end{lemma}

\begin{proof}
Let $P$ be such a path from $x$ to $y$. If $P$ contains no node, then $x$ and $y$ are not nodes, and by
\cref{lem:diskapp:deep-flaps}(2) the path lies in the flap of $x$, which is then also the flap of $y$; this flap would have nodes on both sides of $Q(S)$, contrary to
\cref{lem:diskapp:deep-squares}(3). Let $u_1,\dots,u_m$ be the nodes of $P$ in order. By \cref{lem:diskapp:deep-flaps}(2)
the node $u_1$ is $x$ or lies in the flap of $x$, so $u_1\in\mathbb D(S)$ by \cref{lem:diskapp:deep-squares}(3); likewise
$u_m$ lies outside the interior of $\mathbb D(S)$. Consecutive nodes $u_{k-1},u_k$ are adjacent in $\hat K$
(\cref{lem:diskapp:deep-project}(1)). If no $u_k$ lies on $Q(S)$, take the first $u_k$ outside the interior of
$\mathbb D(S)$; then $u_{k-1}$ lies in the interior, and by (D2) the edge $u_{k-1}u_k$ puts $u_k$ in $\mathbb D(S)$, hence on
$Q(S)$. So some node of $P$ lies on $Q(S)$.
\end{proof}

\begin{lemma}[Width of grids]\label{lem:diskapp:deep-width}
If $w\ge0$ and $n\ge23(w+1)$, then $\bw(\cut(\grid_n))>w$. Hence if $V$ is a binary space and $Y$ a set of its elements
with $\proj VY=\cut(H)$ for a graph $H$ with edge set $Y$ that has a minor isomorphic to $\grid_n$, then
$\bw(\proj VX)>w$ for every set $X\supseteq Y$ of elements.
\end{lemma}

For $n\ge3$ the $n\times n$ grid, as a graph, has branch-width at least $n$ \cite[(4.3) and (7.3)]{GMX}; we include a self-contained proof of the
weaker bound we need for its cut space.

\begin{proof}
Let $E$ be the edge set of $\grid_n$, so $\abs E=2n(n-1)\ge3$, and let $V'=\cut(\grid_n)$, the row space of the incidence
matrix. For $X\subseteq E$ the dimension of $\proj{V'}X$ is the rank of the incidence columns of $X$, so
$\conn_{V'}(X)=\dim\proj{V'}X+\dim\proj{V'}{E\setminus X}-\dim V'$ is the dimension of the intersection of the spans of the
columns of $X$ and of $E\setminus X$, as these two spans add up to the span of all columns. Suppose that a tree with
leaf set $E$ and all other degrees three has $\conn_{V'}(X)\le w$ for every set $X$ cut off by a tree edge.

Some tree edge cuts off a set $X$ with $\abs X\ge\abs E/3$ and $\abs{E\setminus X}\ge\abs E/3$. Otherwise orient every tree
edge towards its side with more than $2\abs E/3$ leaves. Following the orientation from any vertex never returns to a
vertex, so it ends at a vertex $v$ all of whose edges point towards $v$. It is not a leaf, since a single leaf is fewer than
$2\abs E/3$ leaves; so each of the three branches at $v$ has fewer than $\abs E/3$ leaves, which is impossible.

Color the edges in $X$ red and the others blue. A \emph{unit square} is a four-cycle of $\grid_n$, and it is
\emph{mixed} if it has edges of both colors. For a mixed unit square the sum of the columns of its red edges equals the
sum over its blue edges, since all four columns sum to zero; this vector is nonzero, since a proper nonempty set of edges
of a cycle has a vertex of odd degree; and its support lies in the four corners. So pairwise vertex-disjoint mixed unit
squares give independent vectors in the intersection of the two spans, and there are at most $w$ of them. Each unit
square shares a vertex with at most eight others, so a maximal family of pairwise vertex-disjoint mixed squares shows
that at most $9w$ unit squares are mixed. The unit squares form $n-1$ rows and $n-1$ columns, and $n-1>9w$, so some row
and some column of unit squares contain no mixed square; call such rows and columns \emph{clean}. All squares of a clean
row have one color, since consecutive ones share an edge; a clean row and a clean column share a square; so all squares
of clean rows and columns have one color, say red (the other case is symmetric). A blue edge lies only in squares that
are in no clean row and no clean column; there are at most $9w$ rows and $9w$ columns that are not clean, so at most
$(9w)^2$ such squares and at most $4(9w)^2$ blue edges. But there are at least $\abs E/3=2n(n-1)/3\ge\frac23\cdot23\cdot22
(w+1)^2>324w^2$ blue edges. This contradiction proves $\bw(V')>w$.

For the second statement: deleting an edge of a graph projects its cut space, contracting an edge that is not a loop
takes the section of its cut space at that edge, and deleting an isolated vertex changes nothing. So $\cut(\grid_n)$ is,
up to renaming elements, a minor of $\cut(H)=\proj VY$, which is a minor of $\proj VX$. Branch-width does not increase
on minors: restrict a tree to the smallest subtree containing the remaining leaves and suppress vertices of degree two;
each new tree edge cuts off the remaining elements of a set cut off by an old tree edge, and connectivity does not increase
on minors (\cref{lem:arith:basic}(4)).
\end{proof}

In the spaces below, every edge reads the difference of free potentials of its ends, so the projection onto a set $Y$
of edges is the cut space of the graph formed by these edges and their ends, and \cref{lem:diskapp:deep-width} applies
when that graph contains a model of a large grid.

\begin{proof}[Proof of \cref{thm:disk:deep}]
Apply the lemmas above to each space of the sequence; the model size $t$ tends to infinity with the wall height.

\emph{The working square.} We consider only the indices with $t\ge10$, which are all large indices. Let
$s=\lfloor(t-6)/2\rfloor\ge2$ and consider the disjoint squares $S'=[2,2+s]^2$ and
$S''=[4+s,4+2s]\times[2,2+s]$. The nodes on $C$, in their cyclic order along $C$, are consecutive nodes of a cycle, so by
\cref{lem:diskapp:deep-project}(1) they form a closed walk of $\hat K$; let $\hat C$ be the subgraph it traverses. It is
connected and has no vertex on $Q(S')$ or $Q(S'')$, because the model avoids the nodes on $C$; so by (D1) it lies in one
side of each. It cannot lie in the interiors of both $\mathbb D(S')$ and $\mathbb D(S'')$, which are disjoint by
\cref{lem:diskapp:deep-squares}(2). Let $S_{\mathrm w}$ be one of the two squares with $\hat C$ outside
$\mathbb D(S_{\mathrm w})$, and $S_{\mathrm x}$ the other. A square $S$ is \emph{working} if $S\subseteq S_{\mathrm w}^\circ$;
then $\mathbb D(S)$ lies in the interior of $\mathbb D(S_{\mathrm w})$.

(a) A vertex of $C$ that is not a node lies in a flap with a node on $C$: the first node reached from it along $C$ is
such a node, by \cref{lem:diskapp:deep-flaps}(2). The nodes on $C$ lie on $\hat C$, outside $\mathbb D(S_{\mathrm w})$. Hence
every vertex of $C$ is outside every working square. Now let $S$ be a working square and $A$ a flap with a node in
$\mathbb D(S)$. Then $\nd(A)\subseteq\mathbb D(S_{\mathrm w})$ by \cref{lem:diskapp:deep-squares}(3), so $A$ has no node on $C$.
By the first remark it has no other vertex on $C$ either, and so $\mathfrak M$ reads no vertex of $A$.

(b) Let $X_{\mathrm x}$ be the union of the $X_q$, $q\in S_{\mathrm x}$, and of the edges $e_{qq'}$ with $q,q'\in
S_{\mathrm x}$; it contains a model of $\grid_{s+1}$, and $s\to\infty$. Every vertex and edge of $X_{\mathrm x}$ lies in a
flap with a node in some $Y_q$, $q\in S_{\mathrm x}$ (\cref{lem:diskapp:deep-project}(3)), which lies outside
$\mathbb D(S_{\mathrm w})$; by \cref{lem:diskapp:deep-squares}(3) this flap has no node in the interior of
$\mathbb D(S_{\mathrm w})$. For the same reason the vertices of $X_{\mathrm x}$ are outside every working square.

\emph{The dichotomy.} Call a node \emph{near the apex} if some flap containing it contains an end of an apex edge. Let
$s_0$ be the largest side of a working square $S$ such that $\mathbb D(S)$ contains no node near the apex ($s_0=1$ if there
is none). Passing to a subsequence, either $s_0\to\infty$ (Case~A) or $s_0$ is bounded by a constant $\bar s$ (Case~B).

\emph{Case A: compression.} Let $S$ be a working square of side $s_0$ with no node near the apex in $\mathbb D(S)$, put
$n_g=\lfloor(s_0-8)/5\rfloor$, and assume $n_g\ge1$ (this holds for all large indices). Consider the squares
\[
  S_{\mathrm c}=S^{-1},\quad S_{\mathrm{rim}}=S^{-2},\quad S_k=S^{-(3+2n_g-k)}\ (k=n_g,\dots,1),\quad S_{\mathrm{in}}=S^{-(3+2n_g)},
\]
each in the interior of the previous one. The side of $S_{\mathrm{in}}$ is $s_0-6-4n_g\ge n_g+2$. Let $\mathcal A$ be the set of
flaps with a node in $\mathbb D(S_{\mathrm c})$. For $A\in\mathcal A$ all nodes lie in $\mathbb D(S)$
(\cref{lem:diskapp:deep-squares}(3)), so none is near the apex, and therefore $A$ contains no end of an apex edge; by~(a),
$A$ contains no vertex of $C$.

For $A\in\mathcal A$ fix a node $u_A$ of $A$. Its \emph{device} is
\[
  \mathfrak D_A=\set{(\iota_A(a,\xi),\nabla a|_{E(A)}):a\in\F_2^{V(A)},\ \xi\in\F_2^2}\le\F_2^2\times\F_2^{E(A)},
\]
where, for $\xi=(\xi_1,\xi_2)$, we put $\iota_A(a,\xi)=(a(v)-a(u_A),a(w)-a(u_A))$ if $\nd(A)=\set{u_A,v,w}$,
$\iota_A(a,\xi)=(a(v)-a(u_A),\xi_2)$ if $\nd(A)=\set{u_A,v}$, and $\iota_A(a,\xi)=\xi$ if $\nd(A)=\set{u_A}$. It projects onto
$\F_2^2$, since the potentials of distinct vertices are independent. Pins on a set $P\subseteq E(A)$ (setting these
elements to zero) leave as attainable inputs the values $\iota_A(a,\xi)$ for potentials $a$ that are constant on the
components of the graph $(V(A),P)$. For nodes $v\ne v'$ of $A$ there is a path in $A$ between them that avoids the other
nodes, by the definition of a division; pinning its edges leaves exactly the inputs with $a(v)=a(v')$ and the other
coordinates free, the kernel of the form $a(v')-a(v)$ of the inputs. Every set of pins leaves the inputs given by some
equalities among the potentials of the nodes, which is $\F_2^2$, the kernel of one such difference, or zero; and the
coordinates coming from $\xi$ are never constrained. Hence the set $J_A$ of \cref{def:dist:amalgam}(3) consists of the
differences of two nodes of $A$, as forms of the input: three forms if $A$ has three nodes, one if it has two, and none
if it has one. We identify each of them with the edge of $\hat K$ that belongs to $A$ and joins the two nodes. The map
$m_A$ sends an input to the values of these differences, and it is injective when $A$ has three nodes.

Let $E_0$ be the set of elements of $V$ outside $\bigcup_{A\in\mathcal A}E(A)$. Let $\Gamma'$ be the graph obtained from
$\Gamma$ by deleting, for every $A\in\mathcal A$, the edges of $A$ and the vertices of $A$ that are not nodes, and adding
the edges of $\hat K$ that belong to $A$. Every edge of $\Gamma$ in $E_0$ keeps its ends, since a vertex of $A$ that is not
a node lies only on edges of $A$ (\cref{lem:diskapp:deep-flaps}(1)) and on no apex edge. The vertices of $C$ and $o$ are
vertices of $\Gamma'$, by~(a). Put
\[
  \bar V=\set{(\nabla b,\mathfrak M b+z):b\in\F_2^{V(\Gamma')},\ z\in V_F},
\]
a space on $E_0\sqcup\bigsqcup_{A}J_A$. It plays the role of the compressed space $\bar V$ in \cref{def:dist:amalgam}(3), with expanded space $V$ and the devices $\mathfrak D_A$; its projection onto $J_A$ consists of differences of the potentials of the nodes of $A$,
which lie in the image of $m_A$. We check that $V$ is the expansion. If $a\in\F_2^{V(\Gamma)}$ and $z\in V_F$, then
$b=a|_{V(\Gamma')}$, the inputs $\iota_A(a,0)$ and the device vectors $(\iota_A(a,0),\nabla a|_{E(A)})$ exhibit
$(\nabla a,\mathfrak M a+z)$ as an element of the expansion. Conversely, let $(\nabla b,\mathfrak M b+z)\in \bar V$ and, for each
$A$, inputs $\zeta_A$ with $m_A(\zeta_A)$ the node differences of $b$ and device vectors $(\zeta_A,\nabla c_A|_{E(A)})\in
\mathfrak D_A$ with $\iota_A(c_A,\xi_A)=\zeta_A$. Then $c_A$ and $b$ have the same differences on $\nd(A)$, so after adding a constant
to $c_A$, which does not change $\nabla c_A$, they agree on $\nd(A)$. The vertex sets of the flaps in $\mathcal A$ meet
each other and $V(\Gamma')$ only in nodes, so the potential $a$ equal to $b$ on $V(\Gamma')$ and to $c_A$ on $V(A)$ is
well defined. Its vector $(\nabla a,\mathfrak M a+z)\in V$ is the given one, because $\mathfrak M a=\mathfrak M b$. So $V$ is the
expansion of $\bar V$, and this is a device compression; its devices are the flaps in $\mathcal A$.

\emph{Case A: the deep disk.} Let $\hat K_{\mathrm{rim}}$ be the subgraph of $\hat K$ formed by the edges drawn in
$\mathbb D(S_{\mathrm{rim}})$ and their ends. Each of its edges has an end in $\mathbb D(S_{\mathrm{rim}})\subseteq
\mathbb D(S_{\mathrm c})$, so it belongs to a flap in $\mathcal A$ and is an edge of $\Gamma'$. It is drawn polygonally in
$\mathbb S^2$ in the closed disk $\mathbb D(S_{\mathrm{rim}})$, whose boundary, the rim $Q(S_{\mathrm{rim}})$, is a cycle of
$\hat K_{\mathrm{rim}}$. It is connected: by \cref{lem:diskapp:deep-squares}(3) every node in $\mathbb D(S_{\mathrm{rim}})$ is
joined to the rim inside the disk. Take the input cycle $Q(S_{\mathrm{in}})$ and the further cycles $Q(S_1),\dots,
Q(S_{n_g})$. They lie in $\hat K_{\mathrm{rim}}$, have length at least eight, are pairwise vertex-disjoint and disjoint from
the rim (they use different trees), and by \cref{lem:diskapp:deep-squares}(2) we have $\mathbb D(S_{\mathrm{in}})\subseteq
\operatorname{int}\mathbb D(S_1)$, $\mathbb D(S_{k-1})\subseteq\operatorname{int}\mathbb D(S_k)$ for $2\le k\le n_g$, and
$\mathbb D(S_{n_g})\subseteq\operatorname{int}\mathbb D(S_{\mathrm{rim}})$. Here $\mathbb D(S_k)$ is the closure of the side
of $Q(S_k)$ that misses the rim, since the rim lies in $\mathrm{Out}(S_k)$; so with $C_0=Q(S_{\mathrm{in}})$ and
$C_k=Q(S_k)$ for $1\le k\le n_g$ these are the cycles and disks of \cref{def:disk:settings}(1), with $n=n_g$.

No element of $\bar V$ outside $\hat K_{\mathrm{rim}}$ reads the potential of a vertex $v$ of $\hat K_{\mathrm{rim}}$ in the
interior of $\mathbb D(S_{\mathrm{rim}})$. Indeed every flap containing $v$ has the node $v\in\mathbb D(S_{\mathrm c})$, so it
lies in $\mathcal A$, and no edge of $\Gamma$ in $E_0$ meets $v$ except apex edges; there is no apex edge at $v$, as $v$ is
not near the apex. Every edge of $\hat K$ at $v$ lies, apart from its ends, in the side of the rim that contains $v$
(D2), so it is drawn in $\mathbb D(S_{\mathrm{rim}})$ and belongs to $\hat K_{\mathrm{rim}}$. And $\mathfrak M$ reads only
vertices of $C$, which lie outside $\mathbb D(S_{\mathrm w})$ or are not nodes, and $o$, which is not a node. Now fix a
vertex $r_0$ of the rim and write $b(v)=b(r_0)+\varphi(v)$ for the vertices $v$ of $\Gamma'$ not in $\hat K_{\mathrm{rim}}$, with
$\varphi$ free. Every element outside $\hat K_{\mathrm{rim}}$ then reads a linear function of the rim potentials that vanishes on
constants, plus a linear function of $(\varphi,z)$.
\begin{itemize}
  \item An edge with no end in $\hat K_{\mathrm{rim}}$ reads a difference of values of $\varphi$.
  \item An edge from a rim vertex $r$ to a vertex $v$ outside $\hat K_{\mathrm{rim}}$ reads $b(r)-b(r_0)+\varphi(v)$.
  \item An edge between two rim vertices reads the difference of their potentials.
  \item An extra element reads $\mathfrak M b+z=\mathfrak M\varphi+z$, as $\mathfrak M$ vanishes on constants and reads no vertex of
  $\hat K_{\mathrm{rim}}$.
\end{itemize}
As $(\varphi,z)$ ranges over all values, the second terms range over a subspace. So $\bar V$ is the binary space of the
deep disk $\hat K_{\mathrm{rim}}$ of depth $n_g$ with all other elements as extra elements.

\emph{Case A: widths.} The edges of $\mathrm{In}(S_{\mathrm{in}})$ are drawn in the interior of $\mathbb D(S_{\mathrm{in}})$
(\cref{lem:diskapp:deep-squares}(1)), so they are inside elements, and they contain a model of $\grid_{n_g+1}$. The block
$P=[i+3,i+2+n_g]\times[j+3,j+2+n_g]$, where $S=[i,i+s_0]\times[j,j+s_0]$, lies in $S_{\mathrm{rim}}^\circ$ and is disjoint
from $S_{n_g}$. The trees $Y_q$, $q\in P$, and the edges $f_{qq'}$ between them lie in the interior of
$\mathbb D(S_{\mathrm{rim}})$ and outside $\mathbb D(S_{n_g})\supseteq\mathbb D(S_{\mathrm{in}})$, so they are outside elements
of $\hat K_{\mathrm{rim}}$ and form a model of $\grid_{n_g}$. Finally, by~(b), $X_{\mathrm x}$ uses no edge of a flap in $\mathcal A$, so for every device $A$ the
complement of $E(A)$ contains $E(X_{\mathrm x})$. By \cref{lem:diskapp:deep-width} the inside and outside projections of
$\bar V$ and the projections of $V$ onto the complements of all devices have branch-widths tending to infinity, the last
uniformly over the devices. This proves the theorem in Case~A, with $n=n_g$.

\emph{Case B: layout.} Every working square of side $\bar s+1$ has a node near the apex in its disk. Put $\tau=\bar s+1$, let $S_{\mathrm w}=[i_{\mathrm w},i_{\mathrm w}+s]\times[j_{\mathrm w},j_{\mathrm w}+s]$, and let $n$ be the
largest integer with $n(\tau+30)+14\le s$. Then $n\to\infty$; we assume $n\ge1$, which holds for all large indices. With
$i_1=i_{\mathrm w}+9n+13$ and $j_1=j_{\mathrm w}+9n+13$, the \emph{tiles} are the squares
\[
  T_{ab}=[\alpha_a,\,\alpha_a+\tau]\times[\beta_b,\,\beta_b+\tau]\quad(a,b\in[n]),
\]
where $\alpha_a=i_1+(a-1)(\tau+12)$ and $\beta_b=j_1+(b-1)(\tau+12)$.
The tile row $a=1$ is the \emph{top} row. Distinct tiles are at
distance at least twelve. Let $S_0=[i_1-12,\ i_1+n(\tau+12)]\times[j_1-12,\ j_1+n(\tau+12)]$, which contains $T^{+3}$
for every tile $T$, and $S_k=S_0^{+3k}$ for $1\le k\le3n-1$; then $S_{3n-1}^{+3}=S_0^{+9n}\subseteq S_{\mathrm w}^\circ$ by
the choice of $n$, so all these squares are working squares. Let $\mathcal F_k=\mathcal F(S_k)$ for $0\le k\le3n-1$, and let
$\mathcal A_{\mathrm{in}}$ consist of the flaps of $\mathcal F_0$ and the flaps with a node in the interior of $\mathbb D(S_0)$. Every flap of
$\mathcal A_{\mathrm{in}}$ has a node in $\mathbb D(S_0)$.
\begin{itemize}
  \item[(c)] The fences $\mathcal F_0,\dots,\mathcal F_{3n-1}$ are pairwise disjoint and contain no vertex of $C$, and for $k\ge1$ no
  vertex of $\mathcal F_k$ lies in a flap of $\mathcal A_{\mathrm{in}}$.
  \item[(d)] For $1\le k\le 3n-1$ and $0\le k'\le3n-1$, every vertex of $\mathcal F_{k'}$ is outside $S_k$ if $k'>k$ and inside $S_k$
  if $k'<k$; every vertex of $C$ is outside $S_k$.
\end{itemize}
For (c), note $\mathcal F_k\subseteq K\langle V(Q(S_k))\rangle$ and $S_{k'}\supseteq S_k^{+3}$ for $k<k'$; so
\cref{lem:diskapp:deep-squares}(4) makes $K\langle V(Q(S_k))\rangle$ and $K\langle V(Q(S_{k'}))\rangle$ disjoint, and, for
$k'\ge1$, it makes $K\langle V(Q(S_{k'}))\rangle$ disjoint from the union of the flaps with a node in $\mathbb D(S_0)$, which
contains the flaps of $\mathcal A_{\mathrm{in}}$. By~(a) no fence meets $C$. For (d), a node $v$ of a flap of $\mathcal F_{k'}$ is a vertex of
$Q(S_{k'})$ or adjacent in $\hat K$ to one, through an edge belonging to that flap. If $k'>k$, then $v\notin\mathbb D(S_k)$, since
otherwise a path with at most one edge would join $\mathbb D(S_k)$ to $V(Q(S_{k'}))$, against \cref{lem:diskapp:deep-squares}(4)
for $S_k$ and $S_{k'}\supseteq S_k^{+3}$. If $k'<k$, then $v\in\mathbb D(S_{k'}^{+2})$ for the same reason, and $\mathbb D(S_{k'}^{+2})$
lies in the interior of $\mathbb D(S_k)$ by \cref{lem:diskapp:deep-squares}(2). A vertex of $\mathcal F_{k'}$ that is not a node lies
only in its flap, which is a flap of $\mathcal F_{k'}$, so it is outside, respectively inside, $S_k$ too. Vertices of $C$ are
outside $S_k$ by~(a).

\emph{Case B: inside and outside.} Let $B$ be the set of nodes of the flaps of $\mathcal F_0$; it contains $V(Q(S_0))$, so
it is nonempty. A vertex $v$ that lies in a flap $A\in\mathcal A_{\mathrm{in}}$ and in a flap $A'\notin\mathcal A_{\mathrm{in}}$ lies in $B$. Indeed
$v$ is a common node of $A$ and $A'$. If $A$ is a flap of $\mathcal F_0$, then $v\in B$. Otherwise $A$ has a node in the
interior of $\mathbb D(S_0)$, so $v\in\nd(A)\subseteq\mathbb D(S_0)$ by \cref{lem:diskapp:deep-squares}(3). It is not in the
interior, as $A'\notin\mathcal A_{\mathrm{in}}$, so it lies on $Q(S_0)$ and in $B$. The \emph{inside graph} $\Gamma_{\mathrm{in}}$ is the
union of the flaps in $\mathcal A_{\mathrm{in}}$ together with $o$ and the apex edges whose end in $K$ is a vertex of these flaps not in
$B$. The \emph{outside graph} $\Gamma_{\mathrm{out}}$ is the union of the other flaps together with $B$, $o$ and the other
apex edges. The two graphs share exactly $B\cup\set o$, their edge sets partition $E(\Gamma)$, and the extra elements are
outside elements. The vertices of $C$ lie in no flap of $\mathcal A_{\mathrm{in}}$, by~(a), and neither do the vertices of $\mathcal F_k$ for
$k\ge1$, by~(c); so all of them are vertices of $\Gamma_{\mathrm{out}}$ not in $B$.

\emph{Case B: levels.} Give level $0$ to the vertices of $C$, level $3n-k$ to the vertices of $\mathcal F_k$ ($1\le k\le3n-1$) and
level $3n$ to $B$; by~(c) these sets are disjoint. Let $\Gamma_{\mathrm{out}}^{\mathrm{ord}}$ be the ordinary part of $\Gamma_{\mathrm{out}}$ (without
$o$ and apex edges). Suppose that vertices of levels $\ell$ and $\ell'\ge\ell+2$ are joined by a path of $K$ whose inner vertices
have no level, and let $k=3n-\ell-1$, so $1\le k\le3n-1$. The first vertex lies on $C$ or in $\mathcal F_{k+1}$, and the last in
$B\subseteq\mathcal F_0$ or in $\mathcal F_{k'}$ with $k'<k$. By~(d) the first vertex is outside $S_k$ and the last inside, so by \cref{lem:diskapp:deep-sep} the path
contains a vertex of $Q(S_k)\subseteq\mathcal F_k$, whose level is $\ell+1$; this is impossible. Now let $Y$ be a component of the
graph obtained from $\Gamma_{\mathrm{out}}^{\mathrm{ord}}$ by deleting the vertices with a level. A vertex of $Y$ is not in $B$ and so lies in no flap of
$\mathcal A_{\mathrm{in}}$; hence every edge of $K$ at it is an edge of $\Gamma_{\mathrm{out}}^{\mathrm{ord}}$. As $K$ is connected and $Y$ contains no vertex of $C$, some
edge of $\Gamma_{\mathrm{out}}^{\mathrm{ord}}$ joins $Y$ to a vertex with a level, and by the above the levels of such vertices are one value $\ell$ or two
values $\ell,\ell+1$. If $\ell<3n$, give every vertex of $Y$ the level $\ell$. If $\ell=3n$, so that $Y$ attaches only to
$B$, move $Y$, its edges, its edges to $B$ and the apex edges at its vertices into $\Gamma_{\mathrm{in}}$; the shared
vertices remain $B\cup\set o$. After this, every vertex of $\Gamma_{\mathrm{out}}$ other than $o$ has a level, and level $3n$ is
exactly $B$. An ordinary edge of $\Gamma_{\mathrm{out}}$ changes the level by at most one: if both ends had a level from
the start, this is the case of a path without inner vertices above; if one end lies in a component $Y$, the other end lies
in $Y$ or has the level $\ell$ or $\ell+1$ of the attachments of $Y$, while $Y$ received level $\ell$; and no edge joins two
different components. For $1\le\ell\le3n-1$ the
level $\ell$ consists of the connected fence $\mathcal F_{3n-\ell}$, whose edges are outside, and of components each joined to it
by an outside edge; so it is nonempty and induces a connected subgraph of $\Gamma_{\mathrm{out}}$. The extra elements read
$C$, which has level zero, and $o$.

No vertex of the graph $X_{\mathrm x}$ of~(b) lies in a flap of $\mathcal A_{\mathrm{in}}$. Its vertices lie in $K\langle V(Y_q)\rangle$
for indices $q\in S_{\mathrm x}$, with $Y_q$ outside $\mathbb D(S_{\mathrm w})\supseteq\mathbb D(S_0^{+2})$, and the flaps of
$\mathcal A_{\mathrm{in}}$ lie in $K\langle \mathcal N\rangle$ for the nodes $\mathcal N$ in $\mathbb D(S_0)$; apply \cref{lem:diskapp:deep-squares}(4). So
$X_{\mathrm x}$ consists of outside edges and its vertices are vertices of $\Gamma_{\mathrm{out}}$ not in $B$. If a component $Y$ that was moved contained a vertex of $X_{\mathrm x}$, a path from it
through $Y$ to $B$ would join a vertex outside $S_{3n-1}$ (by~(b)) to a vertex inside $S_{3n-1}$ (by~(d)) without meeting
$\mathcal F_{3n-1}$, contrary to \cref{lem:diskapp:deep-sep}.

\emph{Case B: the grid.} For a tile $T$ let $K_T=K\langle \mathcal N_T\rangle$, where $\mathcal N_T$ is the set of nodes in $\mathbb D(T)$. It
is connected: by \cref{lem:diskapp:deep-squares}(3) the edges of $\hat K$ drawn in $\mathbb D(T)$ form a connected graph on
$\mathcal N_T$, each of them belongs to a connected flap of $K_T$ containing its ends, and every other flap of $K_T$ is connected
and contains a node in $\mathcal N_T$. It contains an end of an apex edge, since $\mathbb D(T)$ contains a node near the apex and
$K_T$ contains every flap at that node. Its flaps lie in $\mathcal A_{\mathrm{in}}$, since $\mathbb D(T)$ lies in the interior of
$\mathbb D(S_0)$. By \cref{lem:diskapp:deep-squares}(4), different tiles have disjoint sets $K_T$, and $K_T$ misses
$B\subseteq K\langle V(Q(S_0))\rangle$ (as $S_0\supseteq T^{+3}$) and every $X_q$ with $q\notin T^{+2}$ (as
$X_q\subseteq K\langle V(Y_q)\rangle$ by \cref{lem:diskapp:deep-project}(3)). So the vertices of $K_T$ are vertices of
$\Gamma_{\mathrm{in}}$ not in $B$, and every edge of $K$ at them is an inside edge.

For horizontally adjacent tiles $T=T_{ab}$ and $T'=T_{a,b+1}$ let $q^0,\dots,q^r$ be the indices in row
$\alpha_a+\lfloor\tau/2\rfloor$, which meets both tiles in boundary indices, from the right column of $T$ to the left
column of $T'$. The union of $X_{q^0},\dots,X_{q^r}$ and the edges $e_{q^0q^1},\dots,e_{q^{r-1}q^r}$ is connected and
contains a node $x\in Q(T)\cap Y_{q^0}$ and a node $x'\in Q(T')\cap Y_{q^r}$, which lie in $K_T$ and $K_{T'}$. A path from
$x$ to $x'$ in this union, cut at its last vertex in $K_T$ and the next vertex in $K_{T'}$, is the \emph{connector}
$\rho_{TT'}$: its inner vertices avoid $K_T\cup K_{T'}$ and lie in the sets $X_{q^0},\dots,X_{q^r}$. Vertically adjacent tiles
$T_{ab}$ and $T_{a+1,b}$ are treated in the same way along column $\beta_b+\lfloor\tau/2\rfloor$. For the tile $T_{1b}$ of
the top row let $q^0,\dots,q^r$ be the indices of column $\beta_b+\lfloor\tau/2\rfloor$ from the top row of $T_{1b}$
towards smaller first coordinate, up to the first index not in $S_n$. A path in the union of $X_{q^0},\dots,X_{q^r}$ and
the edges between them from a node in $Y_{q^r}$ to a node in $Q(T_{1b})\cap Y_{q^0}$ is the \emph{upward path} $P'_b$. The index sequences of all connectors and upward paths are pairwise disjoint, so these paths are pairwise disjoint
apart from the ends of connectors in the sets $K_T$. Every index on such a sequence lies outside $T^{+2}$ for every tile
$T$ other than its own one or two tiles, so the path misses $K_T$ for these tiles $T$. For an index $q$ of a connector, the square $S_q=[q_1-1,q_1+1]\times[q_2-1,q_2+1]$ has $S_q^{+3}\subseteq S_0$, since
the tiles and the gaps between them are at distance twelve from the boundary of $S_0$. The set $X_q\subseteq K\langle
V(Y_q)\rangle$ therefore lies in flaps with a node in the interior of $\mathbb D(S_0)$, which are flaps of $\mathcal A_{\mathrm{in}}$, and
misses $K\langle V(Q(S_0))\rangle\supseteq B$ by \cref{lem:diskapp:deep-squares}(4). So the inner vertices of connectors
are vertices of $\Gamma_{\mathrm{in}}$ not in $B$ as well.

For a tile $T$ let $K_T^+$ be the subgraph formed by $K_T$ and the connectors from $T$ to its right and lower neighbors
without their last edges and last vertices. These subgraphs are connected, pairwise disjoint and disjoint from
$B\cup\set o$, and their edges are inside edges; the last edge of the connector from $T$ to $T'$ joins $K_T^+$ to
$K_{T'}^+$. Contract a spanning tree of each $K_T^+$ to a vertex $z_T$. These are contractions of inside edges that keep
the shared vertices distinct, and the last edges of the connectors now form an $n\times n$ grid on the vertices $z_T$,
disjoint from $B\cup\set o$. For a top tile $T_{1b}$, the end of an apex edge in $K_{T_{1b}}$ is a vertex of
$\Gamma_{\mathrm{in}}$ not in $B$, so that apex edge is an inside edge, and it becomes an apex edge at $z_{T_{1b}}$.

\emph{Case B: the paths.} The upward path $P'_b$ starts at a node outside $\mathbb D(S_n)$, which is outside $S_n$. Cut it at
its first vertex in $K^+_{T_{1b}}$, which lies in $K_{T_{1b}}$. Every vertex of $K_T$ is inside $S_n$: a flap of $K_T$ has a
node in $\mathbb D(T)$, so all its nodes are within one edge of $\mathbb D(T)$ in $\hat K$ and lie in $\mathbb D(T^{+2})$ by
\cref{lem:diskapp:deep-squares}(4), which lies in the interior of $\mathbb D(S_n)$. By \cref{lem:diskapp:deep-sep} the cut path meets
$Q(S_n)\subseteq\mathcal F_n$, whose vertices have level $2n$. Let $v_b$ be its last vertex of level $2n$ and $P_b$ its part from
$v_b$ to the end. Suppose $P_b$ contains a vertex $y\ne v_b$ of $\Gamma_{\mathrm{out}}$ of level less than $2n$. The part of
$P_b$ after $y$ ends in $\Gamma_{\mathrm{in}}\setminus B$; let $y'$ be its first vertex in $\Gamma_{\mathrm{in}}$. The edge of
$P_b$ entering $y'$ comes from a vertex not in $\Gamma_{\mathrm{in}}$, so it is an outside edge and $y'\in B$. All vertices
of $P_b$ from $y$ to the vertex before $y'$ lie in $\Gamma_{\mathrm{out}}\setminus B$, and consecutive ones are joined by
ordinary outside edges, so the levels along them change by at most one per step, from below $2n$ to at least $3n-1$. So
some vertex after $y$ has level $2n$, contrary to the choice of $v_b$. Hence every vertex of $P_b$ is a vertex of $\Gamma_{\mathrm{in}}$ or an
outside vertex of level at least $2n$, and every edge of $P_b$ is an inside edge or an outside edge between such outside
vertices. The paths $P_b$ are pairwise disjoint and meet the sets $K^+_T$ only in their last vertices,
so after the contractions they are $n$ vertex-disjoint ordinary paths from level $2n$ to the top vertices $z_{T_{1b}}$ that
meet the grid only at their ends. With no devices, $V$ itself is the binary space of the apex grid
$(\Gamma_{\mathrm{in}},\Gamma_{\mathrm{out}})$ with $3n$ levels.

\emph{Case B: widths.} The projection of $V$ onto the inside elements is the cut space of $\Gamma_{\mathrm{in}}$, which has a
minor isomorphic to $\grid_n$ by the contractions above. The outside elements contain $E(X_{\mathrm x})$, and $X_{\mathrm x}$
has a minor isomorphic to $\grid_{s+1}$. By \cref{lem:diskapp:deep-width} both branch-widths tend to infinity, and the width
condition on devices holds vacuously. This proves the theorem in Case~B.
\end{proof}

\subsection{Unique minor partitions}\label{sec:diskapp:unique}

This subsection and the following ones prove \cref{thm:amalgam:bordered} and derive \cref{thm:amalgam:unique} from
it. The hypothesis of \cref{thm:amalgam:bordered} is the bordered condition \eqref{eq:amalgam:border}, and a basis
chart of $M$ adapted to the unique partition satisfies it too (\cref{lem:diskapp:chart}). If charts with this
condition had unbounded path-width, they would contain arbitrarily long \emph{admissible paths}, repeated patterns in
which the rows are the sites of a path and the columns its ties (\cref{lem:diskapp:jumps}). Admissible paths are then
shown to be short. A compactness argument pairs their readings (\cref{lem:diskapp:pairing}), using a local analysis of
induced infinite paths in jump graphs (\cref{lem:diskapp:contacts,lem:diskapp:align}). A well-quasi-order argument
turns such a pairing into a forbidden system of equations (\cref{lem:diskapp:sites}).

Throughout, matrices are binary, rows and columns are indexed by sets, and $A[I,J]$ is the submatrix on rows $I$
and columns $J$.

\begin{definition}[Bordered charts]\label{def:diskapp:chart}
A \emph{bordered chart} of \emph{border bound} $h$ is a triple $(A,Y_{\mathrm{in}},Y_{\mathrm{out}})$ of binary matrices
$A\in\F_2^{\mathcal R\times\mathcal C}$, $Y_{\mathrm{in}}\in\F_2^{\mathcal R\times s}$ and $Y_{\mathrm{out}}\in
\F_2^{r\times\mathcal C}$, with $r,s\le h$, such that every nonempty finite nonsingular square submatrix $A[I,J]$ has
nonzero \emph{response}
\[
  Y_{\mathrm{out}}[\,\cdot\,,J]\,A[I,J]^{-1}\,Y_{\mathrm{in}}[I,\,\cdot\,],
\]
that is, satisfies \eqref{eq:amalgam:border}.
\end{definition}

Two operations preserve bordered charts. Restricting $A$ to some rows and columns, with the corresponding rows of
$Y_{\mathrm{in}}$ and columns of $Y_{\mathrm{out}}$, keeps every response. Transposition $(A,Y_{\mathrm{in}},
Y_{\mathrm{out}})\mapsto(A\T,Y_{\mathrm{out}}\T,Y_{\mathrm{in}}\T)$ transposes every response. Both are used freely.
For $\eta\in\F_2^s$ and $\theta\in\F_2^r$ let $\mathcal R_\eta$ be the rows whose row of $Y_{\mathrm{in}}$ is $\eta$
and $\mathcal C_\theta$ the columns whose column of $Y_{\mathrm{out}}$ is $\theta$; there are at most $2^h$ classes of
each kind. A list of $t$ pairwise disjoint pairs $(R_a,C_a)$, each consisting of an ordered list $R_a$ of $p$ rows
and an ordered list $C_a$ of $q$ columns, is \emph{homogeneous} with blocks $B_0,B_+,B_-\in\F_2^{p\times q}$ if
$A[R_a,C_b]$ equals $B_0$ for $a=b$, $B_+$ for $a<b$ and $B_-$ for $a>b$, and the $k$-th rows of $Y_{\mathrm{in}}$ on
the lists $R_a$ and the $k$-th columns of $Y_{\mathrm{out}}$ on the lists $C_a$ do not depend on $a$. By Ramsey's
theorem \cite{Ramsey}, applied to the coloring of pairs $a<b$ by $(A[R_a,C_a],A[R_a,C_b],A[R_b,C_a],A[R_b,C_b])$ and
the border values, for all $p,q,t$ there is $N$ such that any $N$ pairwise disjoint pairs of lists of sizes $p,q$
contain a homogeneous subfamily of $t$ pairs. We call this \emph{pruning}.

\begin{lemma}[Responses of blocks]\label{lem:diskapp:blocks}
Let $(A,Y_{\mathrm{in}},Y_{\mathrm{out}})$ be a bordered chart of border bound $h\ge1$ with finite index sets.
\begin{enumerate}
  \item \emph{Block-Toeplitz zero response.} Let $d\ge1$ and $B_0,B_+,B_-\in\F_2^{d\times d}$ with $B_0+B_+$ and
  $B_0+B_-$ nonsingular, and put $Q=(B_0+B_+)^{-1}(B_0+B_-)$. For every $t\ge1$ with $\sum_{j=0}^{t-1}Q^j=0$ (for
  example $t$ twice the order of $Q$), the $td\times td$ block matrix $\mathcal T_t$ with diagonal blocks $B_0$,
  blocks $B_+$ above and blocks $B_-$ below the diagonal is nonsingular, and $(\hat Y_{\mathrm{out}},\dots,
  \hat Y_{\mathrm{out}})\,\mathcal T_t^{-1}\,(\hat Y_{\mathrm{in}};\dots;\hat Y_{\mathrm{in}})=0$ for all $\hat Y_{\mathrm{out}}\in
  \F_2^{r\times d}$ and $\hat Y_{\mathrm{in}}\in\F_2^{d\times s}$. Consequently, if $A$ contains a homogeneous family of
  $t\ge2\min(p,q)$ pairs of lists of sizes $p,q$ with blocks $B_0,B_+,B_-$, then the directed bipartite graph on
  $[p]\sqcup[q]$ with an arc $i\to j$ for every one of $B_0+B_+$ at $(i,j)$ and an arc $j\to i$ for every one of
  $B_0+B_-$ at $(i,j)$ is acyclic; in particular $B_0$ agrees with $B_+$ or with $B_-$ at every entry.
  \item \emph{Monochromatic Ferrers property.} For all $\eta,\theta$, the submatrix
  $A[\mathcal R_\eta,\mathcal C_\theta]$ contains neither $\bigl(\begin{smallmatrix}1&0\\0&1\end{smallmatrix}\bigr)$ nor
  $\bigl(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\bigr)$ as a submatrix, so the supports of its rows are totally
  preordered by inclusion.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Part~1.} Write $\mathcal T_tx=b$ in blocks $x=(x_1,\dots,x_t)$, $b=(b_1,\dots,b_t)$ of size $d$. Adding block row
$i-1$ to block row $i$, for $i=t,t-1,\dots,2$ in turn, is an invertible row operation, and gives the equivalent system
\[
  B_0x_1+B_+\sum_{j\ge2}x_j=b_1,\qquad (B_0+B_-)x_{i-1}+(B_0+B_+)x_i=b_{i-1}+b_i\quad(2\le i\le t).
\]
If all $b_i$ equal one vector $y$, the last equations say $x_i=Qx_{i-1}$, so $x_i=Q^{i-1}x_1$, and the first becomes
\[
  \Bigl(B_0+B_+\sum_{j=1}^{t-1}Q^j\Bigr)x_1=\Bigl(B_0+B_++B_+\sum_{j=0}^{t-1}Q^j\Bigr)x_1=(B_0+B_+)x_1=y .
\]
For $y=0$ this forces $x_1=0$ and then $x=0$, so $\mathcal T_t$ is nonsingular. For general $y$ the solution has
$\sum_ix_i=(\sum_{j<t}Q^j)x_1=0$, so $(\hat Y_{\mathrm{out}},\dots,\hat Y_{\mathrm{out}})x=\hat Y_{\mathrm{out}}\sum_ix_i=0$; applied
to the columns $y$ of $\hat Y_{\mathrm{in}}$ this is the zero response. If $Q$ has order $o$, then $\sum_{j<2o}Q^j=(\Id+Q^o)
\sum_{j<o}Q^j=0$.

For the consequence put $X=B_0+B_+$ and $X'=B_0+B_-$, and suppose the graph has a directed cycle. A shortest one
alternates $i_1\to j_1\to i_2\to\dots\to i_d\to j_d\to i_1$ with distinct rows $i_k$, distinct columns $j_k$ and
$d\le\min(p,q)$. It has no chords: a one of $X$ at $(i_k,j_l)$ with $l\ne k$, or of $X'$ at $(i_{l+1},j_k)$ with $l\ne
k$, would close a shorter directed cycle. So on the rows $I_0=(i_1,\dots,i_d)$ and columns $J_0=(j_1,\dots,j_d)$ the
matrix $X[I_0,J_0]$ is the identity and $X'[I_0,J_0]$ is the cyclic permutation matrix $P_d$ with ones at $(k+1,k)$,
indices modulo $d$. Restrict the first $2d\le t$ pairs of the family to the roles $I_0$ and $J_0$. This gives a
square submatrix of $A$ equal to $\mathcal T_{2d}$ for the blocks $B_0[I_0,J_0],B_+[I_0,J_0],B_-[I_0,J_0]$, with $Q=P_d$
of order $d$, and with borders constant on the blocks. By the first statement it is nonsingular with zero response,
contradicting \eqref{eq:amalgam:border}. A cycle of length two is a position where $X$ and $X'$ are both one, that
is, where $B_0$ differs from both $B_+$ and $B_-$; so no such position exists.

\emph{Part~2.} Both $2\times2$ permutation matrices $P$ satisfy $P\ones=\ones$, hence $P^{-1}\ones=\ones$. If one of them were $A[I,J]$ with $I\subseteq\mathcal R_\eta$ and $J\subseteq\mathcal C_\theta$, its
response would be $(\theta,\theta)P^{-1}\ones\eta\T=(\theta+\theta)\eta\T=0$. Hence any two rows of
$A[\mathcal R_\eta,\mathcal C_\theta]$ have nested supports.
\end{proof}

\begin{lemma}[Charts of unique partitions]\label{lem:diskapp:chart}
Let $M$, $S$, $M'$ and the unique partition $(C,D)$ be as in \cref{thm:amalgam:unique}. Then $C$ is independent, and for
every basis $S_0$ of $M'$ the set $C\cup S_0$ is a basis of $M$. In the binary representation of $M$ whose columns on
$C\cup S_0$ form the identity,
\[
  \begin{array}{c|cc}
    & D & S\setminus S_0\\\hline
    C & A & Y_{\mathrm{in}}\\
    S_0 & Y_{\mathrm{out}} & A_S
  \end{array}
\]
(the other columns being unit vectors), the triple $(A,Y_{\mathrm{in}},Y_{\mathrm{out}})$ is a bordered chart of border
bound $h$. If the binary space $\row[\Id_C\mid A]$ on $C\cup D$ has path-width at most $w_0$, then some linear order of
$E(M)$ has $r_M(X)+r_M(E(M)\setminus X)-r_M(E(M))\le w_0+2h$ for every prefix $X$.
\end{lemma}

\begin{proof}
Recall that $r_{M/T}(X)=r_M(X\cup T)-r_M(T)$ for $X$ disjoint from $T$, and that $M/C\setminus D$ is determined by
the values of this function for $T=C$ and $X\subseteq S$. If some $c\in C$ were spanned by $C\setminus\{c\}$, then
$r_M(X\cup C)-r_M(C)=r_M(X\cup(C\setminus\{c\}))-r_M(C\setminus\{c\})$ for all $X\subseteq S$, so $(C\setminus\{c\},
D\cup\{c\})$ would be a second partition. Hence $C$ is independent. Since $r_M(C\cup S_0)=r_M(C)+r_{M'}(S_0)=\abs C+
\abs{S_0}$, the set $C\cup S_0$ is independent, and every $e\in S\setminus S_0$ is spanned by it because $r_{M'}(S_0\cup
\{e\})=r_{M'}(S_0)$. If some $e\in D$ were not spanned by $C\cup S_0$, then $e$ would not be spanned by $C\cup S$, so
$r_M(X\cup C\cup\{e\})-r_M(C\cup\{e\})=r_M(X\cup C)-r_M(C)$ for all $X\subseteq S$, and $(C\cup\{e\},D\setminus\{e\})$
would be a second partition. So $C\cup S_0$ is a basis.

Contracting a set of elements whose columns are distinct unit vectors deletes their rows and columns. Thus
$M'=M/C\setminus D$ is represented by $[\Id_{S_0}\mid A_S]$. Let $A[I,J]$ be nonempty and nonsingular, $I\subseteq C$,
$J\subseteq D$, and put $C'=(C\setminus I)\cup J$ and $D'=(D\setminus J)\cup I$. Contracting $C\setminus I$ deletes the
rows and columns $C\setminus I$. Premultiplying the remaining rows $I\cup S_0$ by the invertible matrix that replaces the
rows $I$ by $A[I,J]^{-1}$ times themselves and adds $Y_{\mathrm{out}}[\,\cdot\,,J]A[I,J]^{-1}$ times them to the rows
$S_0$ turns the columns $J$ into distinct unit vectors on the rows $I$. Contracting $J$ and deleting $D'$ then leaves
the representation $[\Id_{S_0}\mid A_S+Y_{\mathrm{out}}[\,\cdot\,,J]A[I,J]^{-1}Y_{\mathrm{in}}[I,\,\cdot\,]]$ of
$M/C'\setminus D'$. Since $J\ne\emptyset$, the partition $(C',D')$ differs from $(C,D)$, so by uniqueness the response
is nonzero. The borders have $\abs{S\setminus S_0},\abs{S_0}\le h$ rows and columns.

Let $V$ be the row space of the displayed representation, so that $r_M(X)=\dim(\proj VX)$ and the quantity in the
lemma is $\conn_V(X)$; let $V_A=\row[\Id_C\mid A]$. Take an order of $C\cup D$ with prefix connectivity at most $w_0$ in
$V_A$ and append $S$ in any order. For a prefix $X\subseteq C\cup D$, adding the rows $S_0$ raises the column rank of
$X$ and of $(C\cup D)\setminus X$ by at most $\abs{S_0}$ each, adding the columns $S$ raises the second by at most $\abs
S$, and $\dim V=\dim V_A+\abs{S_0}$; hence $\conn_V(X)\le\conn_{V_A}(X)+\abs{S_0}+\abs S\le w_0+2h$. For a longer prefix
$X$, $\conn_V(X)\le\dim(\proj V{(E(M)\setminus X)})\le\abs S\le h$.
\end{proof}

\begin{definition}[Admissible data]\label{def:diskapp:admissible}
Let $\mathcal R$ and $\mathcal C$ be sets, possibly infinite. Binary matrices $A^0,A^1\in\F_2^{\mathcal R\times\mathcal C}$
with borders $Y_{\mathrm{in}}\in\F_2^{\mathcal R\times s}$ and $Y_{\mathrm{out}}\in\F_2^{r\times\mathcal C}$, $r,s\le h$,
form \emph{data} of border bound $h$. An \emph{occurrence list} is a finite list of \emph{occurrences} of rows and of
columns, repetitions allowed, with pairwise distinct real \emph{times}. Its \emph{array} has a row for every row
occurrence and a column for every column occurrence; the entry at an occurrence of $i$ and an occurrence of $c$ is
$A^0_{ic}$ if the occurrence of $i$ is earlier and $A^1_{ic}$ if it is later; the borders are the corresponding rows of
$Y_{\mathrm{in}}$ and columns of $Y_{\mathrm{out}}$. The data are \emph{admissible} if every array is a bordered chart.
The \emph{jump} is $A^0+A^1$, and the \emph{jump graph} is the bipartite graph on $\mathcal R\sqcup\mathcal C$ with an
edge $ic$ whenever $A^0_{ic}\ne A^1_{ic}$. An \emph{admissible path} of length $n$ is admissible data with
$\mathcal R=[n]$, whose elements are \emph{sites}, and $\mathcal C=[n-1]$, whose elements are \emph{ties}, such that the
jump is the incidence matrix $\Psi_n$ of the path: tie $j$ has jump $e_j+e_{j+1}$.
\end{definition}

Restricting admissible data to subsets of rows and columns keeps them admissible. So does transposition
$(A^0,A^1,Y_{\mathrm{in}},Y_{\mathrm{out}})\mapsto((A^0)\T,(A^1)\T,Y_{\mathrm{out}}\T,Y_{\mathrm{in}}\T)$: reversing all
times turns the array of an occurrence list of the transposed data into the transpose of an array of the original data,
since a row occurrence is earlier than a column occurrence before the reversal exactly when it is later after it.
Transposition exchanges rows and columns of the jump graph.

\begin{proof}[Proof of \cref{thm:amalgam:bordered}]
The hypothesis says that $(A,Y_{\mathrm{in}},Y_{\mathrm{out}})$ is a bordered chart of border bound $h$ with finite
index sets. Suppose no $w(h)$ exists. By \cref{cor:diskapp:paths} there are then admissible paths of border bound $h$
of every length $n\ge3$. We show that their length is bounded, which is the contradiction.

Let $(A^0,A^1,Y_{\mathrm{in}},Y_{\mathrm{out}})$ be an admissible path of length $n$, and let $k$ be the constant of
\cref{lem:diskapp:pairing}. That lemma gives a perfect matching $\iota$ of the readings $(i,a)\in[n]\times\{0,1\}$ such
that the vectors $A^a_{i,\cdot}+A^b_{j,\cdot}$ over the matched pairs $\{(i,a),(j,b)\}$ span a space of dimension at
most $k$, and $\iota$ maps all but at most $k$ of the pairs $\{(i,a),(i+1,a)\}$ to pairs of this form. Let $\Pi\in
\F_2^{n\times n}$ have first column zero and $\Pi_{\cdot,j}+\Pi_{\cdot,j+1}=A^0_{\cdot,j}$ for $j<n$. For $x\in\F_2^n$
the vectors $p(x)=\Pi\T x$ and $q(x)=p(x)+x$ are the terminal values of \cref{sec:diskapp:sites} at $z=0$: $p_1=0$ and
$p_j+p_{j+1}=(A^{0\mathsf T}x)_j$. Moreover $A^a_{i,\cdot}=(\Pi+a\Id)_{i,\cdot}\Psi_n$ for $a=0,1$. Transport $\iota$ to
the terminals by $q_i\leftrightarrow(i,0)$ and $p_i\leftrightarrow(i,1)$.

Let $V=\set{(p(x),q(x)):x\in\F_2^n}\le\F_2^{2n}$, indexed by the terminals, and let $V'$ be the space of
vectors with equal entries on every matched pair. Then $V'^\perp=V'$, since $V'$ is spanned by
the indicator vectors of the pairs, and $V^\perp=\set{((\Pi+\Id)v,\Pi v):v\in\F_2^n}$, a space of dimension $n$
annihilating $V$ because $\Pi(\Pi+\Id)=(\Pi+\Id)\Pi$. The codimension of $\set{x:(p(x),q(x))\in V'}$ is
$n-\dim(V\cap V')$, and
\[
  \dim(V\cap V')=2n-\dim(V^\perp+V')=\dim(V^\perp\cap V').
\]
A vector $((\Pi+\Id)v,\Pi v)$ lies in $V'$ exactly when $(\varpi_\ell+\varpi_{\ell'})v=0$ for every matched pair
$\{\ell,\ell'\}$, where $\varpi_\ell$ is the row $(\Pi+\Id)_{i,\cdot}$ for $\ell=p_i$ and $\Pi_{i,\cdot}$ for $\ell=q_i$.
Let $B$ be the matrix with the rows $\varpi_\ell+\varpi_{\ell'}$. Its product $B\Psi_n$ has the rows
$A^a_{i,\cdot}+A^b_{j,\cdot}$ of the matched readings, so $\rank(B\Psi_n)\le k$; since $\Psi_n$ has rank $n-1$,
$\rank B\le k+1$. So the matching condition of \cref{lem:diskapp:sites} holds with codimension at most $k+1$. The
cyclic order $p_1,\dots,p_n,q_n,\dots,q_1$ has the adjacencies $\{p_i,p_{i+1}\}$ and $\{q_i,q_{i+1}\}$, which correspond
to the pairs $\{(i,1),(i+1,1)\}$ and $\{(i,0),(i+1,0)\}$, and two more. So all but at most $k+2$ of them are mapped to
adjacencies. By \cref{lem:diskapp:sites} with the bound $k+2$, $n$ is bounded in terms of $h$.
\end{proof}

\begin{proof}[Proof of \cref{thm:amalgam:unique}]
By \cref{lem:diskapp:chart}, a basis chart adapted to the unique partition is a bordered chart of border bound $h$, so
\cref{thm:amalgam:bordered} bounds the path-width of $\row[\Id_C\mid A]$ by $w(h)$, and \cref{lem:diskapp:chart} gives
the order with prefix connectivity at most $w(h)+2h$.
\end{proof}

\subsection{Forbidden systems}\label{sec:diskapp:systems}

\Cref{lem:diskapp:partitions,lem:diskapp:contacts} use admissibility through one principle: a square system of
equations on a layered copy of the rows, built from zero increments and zero readings, cannot determine its unknowns
uniquely and have zero output.

Fix admissible data, finite sets $R_0$ of rows and $C_0$ of columns, and an integer $m\ge1$. The unknowns are
\emph{increments} $\xi^l_i\in\F_2$ for $i\in R_0$ and $1\le l\le m$, with \emph{totals} $x_i=\sum_l\xi^l_i$; a
\emph{parameter} $z\in\F_2^r$ is given. The \emph{reading} of $c\in C_0$ at \emph{level} $l\in\{0,\dots,m\}$ is
\[
  \rho_{c,l}=\bigl(Y_{\mathrm{out}}\T z\bigr)_c+\sum_{i\in R_0}\Bigl(A^0_{ic}\sum_{l'>l}\xi^{l'}_i+A^1_{ic}
  \sum_{l'\le l}\xi^{l'}_i\Bigr),
\]
and the \emph{output} is $Y_{\mathrm{in}}[R_0,\,\cdot\,]\T x\in\F_2^s$.

\begin{lemma}[Forbidden systems]\label{lem:diskapp:forbidden}
Let $\mathcal S$ be a set of $\abs{R_0}m$ equations, each of the form $\xi^l_i=0$ or $\rho_{c,l}=0$, at least one of the
second form. If for every $z$ the system $\mathcal S$ has exactly one solution, then for some $z$ this solution has
nonzero output.
\end{lemma}

\begin{proof}
Consider the occurrence list $\omega$ with an occurrence of each $i\in R_0$ at time $-l+\frac12+o_i$ for $1\le l\le m$
(the \emph{row occurrence} $(i,l)$) and an occurrence of each $c\in C_0$ at time $-l+o'_c$ for $0\le l\le m$ (the
\emph{column occurrence} $(c,l)$), with small distinct offsets $o_i,o'_c$. The row occurrence $(i,l')$ is earlier than
the column occurrence $(c,l)$ exactly when $l'>l$, so the coefficient of $\xi^{l'}_i$ in $\rho_{c,l}$ is the entry of
the array $A_\omega$ at $((i,l'),(c,l))$. Let $I$ be the row occurrences whose increments are not set to zero in
$\mathcal S$, and let $J$ be the column occurrences whose readings are set to zero in $\mathcal S$. Counting equations gives $\abs I=\abs J$, and
$J\ne\emptyset$. After substituting the zero increments, $\mathcal S$ reads
$A_\omega[I,J]\T\xi_I=Y'_{\mathrm{out}}[\,\cdot\,,J]\T z$, where $Y'_{\mathrm{out}}$ is the copied
border. Unique solvability for every $z$ means that $A_\omega[I,J]$ is nonsingular, and then the output is
$Y'_{\mathrm{in}}[I,\,\cdot\,]\T\xi_I=\bigl(Y'_{\mathrm{out}}[\,\cdot\,,J]A_\omega[I,J]^{-1}Y'_{\mathrm{in}}
[I,\,\cdot\,]\bigr)\T z$. Admissibility makes this map nonzero.
\end{proof}

We describe such systems by \emph{potentials}. Suppose given linear forms $p_i$ in $(x,z)$ for $i\in R_0$, the
\emph{bottom ends}, and put $\varphi_l(i)=p_i+\sum_{l'\le l}\xi^{l'}_i$, so that $\varphi_0=p$ and $\varphi_m=p+x=:q$,
the \emph{top ends}. The increments correspond bijectively to the totals $x$ together with the interior potentials
$\varphi_l$, $0<l<m$, and $\xi^l_i=0$ says $\varphi_{l-1}(i)=\varphi_l(i)$, a \emph{vertical copy}. With $\vartheta_c=
(Y_{\mathrm{out}}\T z+A^0[R_0,\,\cdot\,]^{\mathsf T}x)_c+\sum_i(A^0+A^1)_{ic}\,p_i$, a fixed form, the reading is
\begin{equation}\label{eq:diskapp:reading}
  \rho_{c,l}=\vartheta_c+\sum_{i\in R_0}(A^0+A^1)_{ic}\,\varphi_l(i).
\end{equation}
A \emph{bottom step} from level $l$ to $l+1$ is a set of equations at level $l+1$ (vertical copies between $l$ and $l+1$
and readings at level $l+1$) of which $\abs{R_0}$ determine $\varphi_{l+1}$ uniquely from $\varphi_l$ and $(x,z)$,
while the others, the \emph{tests} of the step, then become linear equations in $\varphi_l$ and $(x,z)$. Top steps
from level $l$ to $l-1$ are defined in the same way, with vertical copies between $l-1$ and $l$ and readings at level $l-1$. A
\emph{protocol} consists of bottom steps from level $0$ to a level $l_0$, top steps from level $m$ to level $l_0+1$,
and \emph{middle tests}, which are vertical copies between $l_0$ and $l_0+1$.

\begin{corollary}[Forbidden protocols]\label{cor:diskapp:protocol}
No protocol has all of the following properties: it uses a reading; it has $\abs{R_0}$ tests in all; and, after the
potentials determined by its steps are substituted, its tests are equivalent to a system of linear equations in
$(x,z)$ that has exactly one solution $x$ for every $z$, and that solution has zero output.
\end{corollary}

\begin{proof}
The protocol has $\abs{R_0}(m-1)+\abs{R_0}=\abs{R_0}m$ equations. For given $(x,z)$ its steps determine all interior
potentials uniquely, so the solutions of the whole system correspond to the solutions $x$ of the substituted tests,
one for each $z$. \Cref{lem:diskapp:forbidden} gives the contradiction.
\end{proof}

\subsection{Strands}\label{sec:diskapp:utracks}

This subsection orders the rows of a bordered chart into boundedly many lists along which every column changes at most
once; it is used for long jump paths (\cref{lem:diskapp:jumps}) and for pairing readings (\cref{lem:diskapp:pairing}).

A \emph{strand} is a list of rows with a linear order. Its \emph{gaps} are the pairs of consecutive rows. If a column
changes value exactly once along a strand, the gap where it changes is its \emph{contact} on the strand. Two pairs
$(c_1,c_2)$ and $(c_3,c_4)$ of columns with contacts on strands $\tau$ and $\tau'$ form a \emph{crossing} if the contact
of $c_1$ is strictly before that of $c_2$ on both strands, while the contact of $c_3$ is strictly before that of $c_4$
on $\tau$ and strictly after it on $\tau'$. A partition of the rows into strands is \emph{uncrossed} if every column
changes at most once along every strand and no two strands have a crossing; that is, on any two strands the contact orders
of their common columns weakly agree or weakly reverse.

Two tools recur. The first is bracketing. In a homogeneous family of pairs $(R_a,C_a)$ with blocks $B_0,B_\pm$ (rows
of earlier pairs against columns of later pairs give $B_+$), the \emph{jump graph} of the family is the bipartite graph
on the \emph{roles} $[p]\sqcup[q]$ with an edge $ij$ where $B_+$ and $B_-$ differ; the arcs of
\cref{lem:diskapp:blocks}(1) orient its edges.

\begin{observation}[Bracketing]\label{obs:diskapp:bracket}
In a homogeneous family of at least three pairs, if the column of role $j$ in some pair $b$ takes different values on
the rows of role $i$ in a pair $a<b$ and in a pair $a'>b$, then $ij$ is an edge of the jump graph. Its arc points from
$i$ to $j$ if the row of role $i$ in pair $b$ agrees there with the rows of later pairs, and from $j$ to $i$ if it
agrees with the rows of earlier pairs.
\end{observation}

\noindent Indeed the two values are $(B_+)_{ij}$ and $(B_-)_{ij}$, and the arc $i\to j$ marks a one of $B_0+B_+$, that
is, $(B_0)_{ij}=(B_-)_{ij}$. Whenever, in arbitrarily many disjoint pairs of lists
of bounded size, bracketing produces a directed cycle, pruning to $2\min(p,q)$ pairs contradicts
\cref{lem:diskapp:blocks}(1).

The second tool is the transversal bound $8b$ for $2$-interval families of \cref{lem:cycles:intervals}.

\begin{lemma}[Uncrossed strands]\label{lem:diskapp:utracks}
For every $h\ge1$ there is $k$ such that the rows of every bordered chart of border bound $h$ with finite index sets have
an uncrossed partition into at most $k$ strands.
\end{lemma}

\begin{proof}
\emph{Coordinates.} Fix a row class $\mathcal R_\eta$. For each column class $\mathcal C_\theta$ let $\chi_\theta(i)$
be the number of ones of $A[i,\mathcal C_\theta]$. By \cref{lem:diskapp:blocks}(2) the supports of the rows of
$\mathcal R_\eta$ on $\mathcal C_\theta$ are nested, so $\chi_\theta(i)<\chi_\theta(i')$ exactly when the support of
$i$ is properly contained in that of $i'$, and every column $c\in\mathcal C_\theta$ is a threshold function of
$\chi_\theta$ on $\mathcal R_\eta$: it is one on a row exactly when $\chi_\theta$ is at least some value. Hence every
column changes at most once along any list of rows of one class on which every $\chi_\theta$ is weakly monotone. It
remains to split each $\mathcal R_\eta$ into boundedly many such lists and then to remove crossings.

\emph{Comparable coordinates.} Fix $\theta_1\ne\theta_2$, and let $O_1,O_2$ be disjoint copies of the integers, the
value lines of $\chi_{\theta_1}$ and $\chi_{\theta_2}$. A \emph{reversal witness} is the union of the interval of $O_1$
spanned by the $\chi_{\theta_1}$-values and the interval of $O_2$ spanned by the $\chi_{\theta_2}$-values of four rows,
not necessarily distinct, $i,i',j,j'\in\mathcal R_\eta$ such that $i<i'$ strictly in both coordinates while $j<j'$ strictly in
$\chi_{\theta_1}$ and $j>j'$ strictly in $\chi_{\theta_2}$. Suppose there are many pairwise disjoint witnesses. Their
$O_1$-intervals are disjoint, hence linearly ordered; by Ramsey's theorem we may keep many whose $O_2$-intervals are
ordered in the same direction, say increasing after replacing $\chi_{\theta_2}$ by its negative if necessary. In each
witness one of its two pairs, call it $(u,u')$, is then \emph{locally reversed}: $\chi_{\theta_1}(u)<\chi_{\theta_1}(u')$
and $\chi_{\theta_2}(u)>\chi_{\theta_2}(u')$ in the chosen direction. By nestedness there are columns $c\in\mathcal C_{\theta_1}$ and
$c'\in\mathcal C_{\theta_2}$ whose thresholds separate the values of $u$ and $u'$ in the respective coordinate. The pairs of lists
$((u,u'),(c,c'))$ of different witnesses are disjoint, since the thresholds of $c$ and $c'$ lie in the intervals of
their witness. Prune them to a homogeneous family of four pairs. The rows of earlier pairs lie below the witness of a
later pair in both coordinates, so bracketing applies to all four incidences: in its own pair, $u$ agrees on $c$ with
earlier pairs and on $c'$ with later pairs, and $u'$ the other way round. This gives the directed cycle $u\to c'\to
u'\to c\to u$, a contradiction. So pairwise disjoint witnesses are fewer than some $b_1(h)$, and boundedly many values
hit all of them. Cut each value line at these values, making each a singleton piece and the stretches between them the
other pieces. On the set of rows whose two values lie in a fixed pair of pieces there is no witness, since a witness
there would avoid all hitting values (a singleton piece makes its coordinate constant). On such a set either no two rows
compare strictly in opposite directions in $\chi_{\theta_1}$ and $\chi_{\theta_2}$, and we call the two coordinates
\emph{agreeing} there, or no two rows compare strictly in the same direction, and we call them \emph{reversing} there
(both, if no two rows compare strictly in both). Refining over all pairs
$\theta_1,\theta_2$ splits $\mathcal R_\eta$ into boundedly many \emph{cells} on which every two coordinates are
agreeing or reversing.

\emph{Monotone lists.} For a set $\mathcal K$ of column classes we show by induction on $\abs{\mathcal K}$ that a cell
splits into at most $3^{\abs{\mathcal K}^2}$ lists along each of which every $\chi_\theta$, $\theta\in\mathcal K$, is
weakly monotone. Suppose a list $L$ is ordered so that
the coordinates of $\mathcal K'$ are weakly monotone, oriented to be weakly increasing, and add a coordinate $\chi_\theta$.
Let $\mathcal K''$ be the coordinates of $\mathcal K'$ that are not constant on $L$. If $\chi_\theta$ or $-\chi_\theta$ is
agreeing with all of them, reorder each run of rows with equal $\mathcal K''$-values (such rows are consecutive) by that
coordinate.
Rows in different runs differ strictly in some coordinate of $\mathcal K''$ and hence compare weakly in the right way in
$\chi_\theta$, so all coordinates of $\mathcal K'\cup\{\theta\}$ are now weakly monotone. Otherwise some $\alpha\in
\mathcal K''$ is agreeing and not reversing with $\chi_\theta$, and some $\psi\in\mathcal K''$ is reversing and not agreeing.
Let $r_-,r_+$ be the first and last rows of $L$; they differ strictly in $\alpha$ and in $\psi$, so $\chi_\theta(r_-)
=\chi_\theta(r_+)=v$. A row $r$ with $\chi_\theta(r)>v$ compares strictly with $r_+$ and with $r_-$ in $\chi_\theta$, so
it maximizes $\alpha$ and minimizes $\psi$; a row with $\chi_\theta(r)<v$ minimizes $\alpha$ and maximizes $\psi$.
Split $L$, keeping its order, into the rows with $\chi_\theta$ above, equal to, and below $v$. On the middle list
$\chi_\theta$ is constant; on the outer lists $\alpha$ and $\psi$ are constant, and we repeat the argument there with
fewer nonconstant coordinates. This terminates after at most $\abs{\mathcal K'}/2$ rounds. Applied with $\mathcal K$ the at most
$2^h$ column classes, this gives the strands of the class $\mathcal R_\eta$; over all classes there are at most $k_0(h)$
strands, and every column changes at most once along each of them.

\emph{Removing crossings.} Fix two strands $\tau\ne\tau'$, with their gaps as the two linear orders. A \emph{crossing
witness} is the union of the interval of gaps of $\tau$ spanned by the contacts of four columns forming a crossing, and
the corresponding interval of gaps of $\tau'$. Suppose there are many pairwise disjoint crossing witnesses. As before we
may keep many whose $\tau$-intervals and $\tau'$-intervals progress in the same direction, after reversing $\tau'$ if
needed, and take in each witness a locally reversed pair $(c,c')$: the contact of $c$ is before that of $c'$ on $\tau$
and after it on $\tau'$. Choose a row $u$ of $\tau$ strictly between the two contacts on $\tau$ and a row $v$ of
$\tau'$ strictly between them on $\tau'$; the pairs $((u,v),(c,c'))$ of different witnesses are disjoint. Prune to four
homogeneous pairs. Rows of earlier pairs precede, and rows of later pairs follow, both contacts of a pair on both
strands, so bracketing gives the directed cycle $u\to c\to v\to c'\to u$: $u$ follows the contact of $c$ and precedes
that of $c'$, and $v$ follows the contact of $c'$ and precedes that of $c$. Hence disjoint crossing witnesses are
fewer than some $b_2(h)$, and at most $8b_2$ gaps of $\tau\cup\tau'$ meet every crossing witness of the pair. Cut every
strand at all these gaps, for all pairs of strands, so that each cut gap separates two new strands. A column changes at
most once on each new strand. Two new strands inside one old strand have no common column, since a column has at most one
contact on the old strand. Two new strands inside different old strands have no crossing, since its witness would be a
witness of the old pair avoiding all cut gaps. The number of strands is at most $k=k_0+8b_2k_0^2$.
\end{proof}

\subsection{Long homogeneous jump paths}\label{sec:diskapp:jumps}

This subsection shows that a bordered chart of large path-width contains many repeated copies of a pattern whose jumps
form a long path; the resulting admissible paths feed the proof of \cref{thm:amalgam:bordered}.

\begin{lemma}[Long jump paths]\label{lem:diskapp:jumps}
For all integers $h\ge1$, $n\ge3$ and $m\ge1$ there is $w$ as follows. Let $(A,Y_{\mathrm{in}},Y_{\mathrm{out}})$ be a
bordered chart of border bound $h$ with finite index sets and $\pw(\row[\Id\mid A])>w$. Then $A$ contains a homogeneous
family of $m$ pairs of lists of $n$ rows and $n-1$ columns whose blocks satisfy $B_++B_-=\Psi_n$, the incidence matrix
of the path.
\end{lemma}

\begin{proof}
Restricting a homogeneous family to some roles keeps it homogeneous, and the conclusion asks for exactly a row-to-row
induced path with $n$ rows in its jump graph. A shortest path between two roles is induced, and an induced path
contains induced paths of every smaller length starting at its first vertex. So we may assume:
\begin{itemize}
  \item[$(\ast)$] in every homogeneous family of at least $m$ pairs, any two row roles joined in the jump graph are at
  distance less than $2n-2$.
\end{itemize}
We show that $(\ast)$ bounds the path-width. All bounds below depend only on $h,n,m$. Take the uncrossed strands of
\cref{lem:diskapp:utracks}; cutting strands at gaps keeps them uncrossed, as shown in its proof.

\emph{Returns.} A \emph{return} of length
$\ell\ge2$ with \emph{itinerary} $(\tau_0;\tau_1,\dots,\tau_{\ell-1})$, where $\tau_1,\dots,\tau_{\ell-1}$ are distinct
strands different from $\tau_0$, is a list of columns $c_1,\dots,c_\ell$ such that $c_k$ has contacts on $\tau_{k-1}$
and on $\tau_k$, with $\tau_\ell=\tau_0$. Its \emph{start} and \emph{end} are the contacts of $c_1$ and $c_\ell$ on
$\tau_0$, and its \emph{span} on $\tau_k$, $0<k<\ell$, is the closed interval of gaps of $\tau_k$ between the contacts
of $c_k$ and $c_{k+1}$. A family of returns with a common itinerary is \emph{parallel} if their column sets are pairwise
disjoint, their starts are distinct, their ends are distinct, all starts lie on one side and all ends on the other side
of some cut of $\tau_0$ into a prefix and a suffix, and on each $\tau_k$ their spans are pairwise disjoint.

\emph{Claim 1. For each itinerary of length $\ell$ there is a set of boundedly many gaps of $\tau_0$ such that, after
$\tau_0$ is cut at them, no new strand inside $\tau_0$ contains the starts and ends of $3\ell+2$ parallel returns with
this itinerary.} Call the interval of gaps of $\tau_0$ spanned by the starts and ends of $3\ell+2$ parallel returns their
\emph{hull}. Intervals of a line with no $b$ pairwise disjoint members are met by $b-1$ points, so it suffices to bound
the number of pairwise disjoint hulls. Suppose there are many, each hosting a \emph{packet} of $3\ell+2$ parallel
returns, and order the packets along $\tau_0$. Keeping half of them, either the starts precede the ends in every packet
or the ends precede the starts in every packet; we treat the first case, the second being symmetric. Index the returns
of each packet by the order of their starts. Orient $\tau_1$ so that the contact orders of its common columns with
$\tau_0$ weakly agree, which the absence of crossings allows. The \emph{arrivals} on $\tau_1$ (contacts of the first columns) are
then weakly increasing in the global order of the returns, strictly within a packet because spans are disjoint, and the
spans of each packet are ordered by index. Discard the first and last return of every packet. The remaining spans of a
packet lie strictly between its first and last arrivals, so they are strictly ordered within packets and strictly
separated between packets; so are the \emph{departures} from $\tau_1$ (contacts of the second columns). Repeat with
$\tau_2,\dots,\tau_{\ell-1}$, orienting each to agree with its predecessor. Each packet keeps $\ell+4$ returns, and on
every $\tau_k$, $0<k<\ell$, their spans are strictly ordered by index and strictly separated from those of other
packets.

In each packet choose returns with indices $r_1>r_2>\dots>r_\ell$ and take the column $c_k$ of return $r_k$. On
$\tau_k$, $0<k<\ell$, the arrival of $c_k$ lies in the span of $r_k$, strictly after the departure of $c_{k+1}$ in the
span of $r_{k+1}$; on $\tau_0$ the end of $r_\ell$ lies strictly after the start of $r_1$. Choose on each $\tau_k$,
$0\le k<\ell$, a row $u_k$ strictly between these two contacts. The pair $((u_0,\dots,u_{\ell-1}),(c_1,\dots,c_\ell))$ of
a packet has distinct rows and columns. On each strand its rows lie in the \emph{region} of its packet, the hull on $\tau_0$
and the interval from the first to the last kept span on $\tau_k$; regions of different packets are disjoint. A column
occurs at position $k$ in at most one packet, because its contact on $\tau_k$ lies in that region. So the pair of a
packet shares a column with the pairs of at most $\ell^2$ other packets, and a greedy choice keeps a fraction
$1/(1+\ell^2)$ of the packets with pairwise disjoint pairs. Prune them to $2\ell$ homogeneous pairs. For each $k$ the contacts
of $c_k$ on $\tau_{k-1}$ and on $\tau_k$ lie in the regions of its pair, after the rows of earlier pairs and before
the rows of later pairs, so bracketing applies to every incidence
$(u_{k-1},c_k)$ and $(u_k,c_k)$: the row $u_k$ follows the contact of $c_{k+1}$ and precedes that of $c_k$, and $u_0$
follows the start and precedes the end. This gives the directed cycle $u_0\to c_1\to u_1\to c_2\to\dots\to
u_{\ell-1}\to c_\ell\to u_0$ of length $2\ell$, a contradiction. In the second case the same choice with increasing
indices gives the reversed cycle.

\emph{Claim 2. After cutting in stages $j=2,3,\dots,n$, where stage $j$ applies Claim~1 simultaneously to all itineraries
of length $j$ of the current strands, every parallel family of returns of length $\ell\le n$ has fewer than $3\ell+2$
members.} We show by induction on $j$ that after stage $j$ this holds for $\ell\le j$. Take a parallel family on the
strands after stage $j$ with itinerary $(\sigma_0;\sigma_1,\dots,\sigma_{\ell-1})$, $\ell\le j$, and let $\tau_k$ be the
strand before stage $j$ that contains $\sigma_k$. If $\tau_1,\dots,\tau_{\ell-1}$ are distinct and different from
$\tau_0$, the family is parallel on the old strands, because a gap of $\sigma_0$ is a gap of $\tau_0$. It has fewer than
$3\ell+2$ members by induction if $\ell<j$, and by the cuts of stage $j$ if $\ell=j$, since its starts and ends lie in
one new strand $\sigma_0$. Otherwise choose $0\le k<k'\le\ell$ with $\tau_k=\tau_{k'}$, $(k,k')\ne(0,\ell)$ and $k'-k$
least. Then $\sigma_k\ne\sigma_{k'}$ are separated by a cut of $\tau_k$, the strands $\tau_{k+1},\dots,\tau_{k'-1}$ are
distinct and different from $\tau_k$, and $k'-k\ge2$ because a column has at most one contact on $\tau_k$. The columns
$c_{k+1},\dots,c_{k'}$ of the returns form a parallel family with itinerary $(\tau_k;\tau_{k+1},\dots,\tau_{k'-1})$ on the
old strands: its starts and ends are distinct because they are starts or ends of the original family or lie in its
disjoint spans. Its length is less than $\ell$, so the induction hypothesis bounds it. The number of strands stays
bounded; call it $k_1$.

\emph{Claim 3. Let $\Gamma$ be the graph whose vertices are the rows, the gaps of the final strands and the columns, in
which each strand is the path through its rows and gaps in order and each column is adjacent to its contacts. For every
set $\mathcal T$ of strands, every $\tau\in\mathcal T$ and every cut of $\tau$ into a prefix and a suffix, at most
$b(\abs{\mathcal T})$ vertex-disjoint paths of the subgraph $\Gamma_{\mathcal T}$ induced by the strands of $\mathcal T$
and all columns join the prefix to the suffix.} We induct on $\abs{\mathcal T}$. Shorten each path to run from its last
vertex in the prefix to its first vertex in the suffix. At most one path is the edge of $\tau$ across the cut; every
other one starts at a gap of the prefix, ends at a gap of the suffix, and has no inner vertex on $\tau$, so it passes
through other strands (a single column would have two contacts on $\tau$). Hence $b(1)=1$. Suppose there are many paths,
and keep many that visit the same set $\mathcal Q$ of strands other than $\tau$. For $Q\in\mathcal Q$, the \emph{span}
of a path on $Q$ is the interval of $Q$ between its first and last vertices on $Q$ in the order of $Q$. A vertex $v$ of
$Q$ lies in the spans of at most $b(\abs{\mathcal T}-1)+1$ paths: at most one of them contains $v$, and each other one contains a subpath of
$\Gamma_{\mathcal T\setminus\{\tau\}}$ joining the part of $Q$ before $v$ to the rest of $Q$. A family of
intervals of bounded ply contains a proportional subfamily of pairwise disjoint ones. Treat the strands
$Q\in\mathcal Q$ one at a time: keep a proportional subfamily of paths with pairwise disjoint spans on $Q$, and replace
the part of each path between its first and last vertex on $Q$, in the order of the path, by the interval of $Q$
between these two vertices, which lies in its span. The paths stay
vertex-disjoint, since all vertices of a path on $Q$ lie in its span, and they still join the prefix to the suffix
without inner vertices on $\tau$. A later replacement only removes vertices; it removes the whole visit to an earlier
treated strand or none of it, so afterwards every path meets every strand it meets in one interval. Keep many paths with
the same sequence of visited strands. Columns are adjacent only to gaps, so between
consecutive strand visits a path uses exactly one column, and the paths are a parallel family of returns of some length $\ell\ge2$
with itinerary $(\tau;\tau_1,\dots,\tau_{\ell-1})$; but $\ell$ may exceed $n$, and we shorten it.

From each return take the pair whose columns are $c_1,\dots,c_\ell$ and whose rows are, for each of the
\emph{occurrences} $\tau$-start, $\tau_1,\dots,\tau_{\ell-1}$, $\tau$-end, the row immediately preceding the first gap
of the span there (on $\tau$, preceding the start, respectively the end). These pairs are disjoint. Prune them to many
homogeneous pairs whose rows progress strictly along the strand of every occurrence. Then for every occurrence, the
contacts that bound the span of a pair there (on $\tau$, its start, respectively its end) lie strictly between the rows
of that occurrence in the preceding and in the following pair, so by bracketing the roles
$\tau$-start, $c_1$, $\tau_1$, $c_2,\dots,c_\ell$, $\tau$-end form a walk in the jump graph. By $(\ast)$ a shortest path
between the two $\tau$-roles has row roles $\rho_0,\dots,\rho_{\ell'}$ and column roles $c'_1,\dots,c'_{\ell'}$
with $\ell'\le n-2$; its inner row roles are occurrences on distinct strands other than $\tau$. In a pair $b$ that is
neither first nor last, the column of role $c'_k$ takes different values on the rows of role $\rho_{k-1}$ in pairs
$b-1$ and $b+1$, so it has a contact on that strand strictly between these rows, and likewise for $\rho_k$. The start
rows lie in the prefix, and the end rows lie in the suffix except possibly one end row, which is then the last vertex of
the prefix; so the contacts at the $\tau$-start lie in the prefix and those at the $\tau$-end in the suffix. In
particular $\ell'\ge2$. Keeping every third inner pair makes these intervals disjoint across pairs, and the columns of
roles $c'_1,\dots,c'_{\ell'}$ form many parallel returns of length $\ell'\le n-2$. This contradicts Claim~2 and
proves Claim~3.

\emph{Path-width.} The graph $\Gamma$ consists of $k_1$ disjoint strands with no edges between them and the independent
set of columns, and Claim~3 is the linkage hypothesis of \cref{lem:cycles:tracks}, with the strands as its
tracks. That lemma gives an order of the vertices of $\Gamma$ in
which, at every prefix, the edges leaving the prefix are covered by a set $\Xi$ of at most $K=k_1(2b+1)$ vertices, where $b$ is the largest of the bounds $b(\abs{\mathcal T})$.
Restrict the order to the rows and columns, and let $X=\mathcal R_1\sqcup\mathcal C_1$ be a prefix with complement
$\mathcal R_2\sqcup\mathcal C_2$; take $\Xi$ for the corresponding prefix of $\Gamma$. Removing $\Xi$ cuts the strands into at
most $k_1+K$ intervals, each inside the prefix or inside the suffix. A column of $\mathcal C_2\setminus\Xi$ is constant on
each such interval inside the prefix, since otherwise its contact there would give an uncovered edge leaving the
prefix. So $A[\mathcal R_1\setminus\Xi,\mathcal C_2\setminus\Xi]$ has at most $k_1+K$ distinct rows and $\rank
A[\mathcal R_1,\mathcal C_2]\le k_1+2K$; likewise $\rank A[\mathcal R_2,\mathcal C_1]\le k_1+2K$. For $V=\row[\Id\mid A]$
on $\mathcal R\sqcup\mathcal C$ we have $\dim(\proj VX)=\abs{\mathcal R_1}+\rank A[\mathcal R_2,\mathcal C_1]$, and
similarly for the complement, so
\[
  \conn_V(X)=\rank A[\mathcal R_2,\mathcal C_1]+\rank A[\mathcal R_1,\mathcal C_2]\le2k_1+4K. \qedhere
\]
\end{proof}

\begin{corollary}[Admissible paths]\label{cor:diskapp:paths}
If bordered charts of border bound $h$ with finite index sets have unbounded path-width $\pw(\row[\Id\mid A])$, then for
every $n\ge3$ there is an admissible path of length $n$ and border bound $h$.
\end{corollary}

\begin{proof}
Fix $n$. For every $m$, \cref{lem:diskapp:jumps} gives a homogeneous family of $m$ pairs with $B_++B_-=\Psi_n$. The
blocks $B_\pm$ and the border values on the roles range over a finite set, so one choice of $(B_+,B_-)$ and of the
border rows and columns on the roles occurs for infinitely many $m$. Put $A^0=B_+$ and $A^1=B_-$, and let
$Y_{\mathrm{in}}$ and $Y_{\mathrm{out}}$ be these border rows and columns. For an occurrence list
of at most $m$ occurrences, such an $m$, assign its occurrences in the order of time to the pairs $1,2,\dots$; a row
occurrence of site $i$ becomes the row of role $i$ of its pair, and a column occurrence of tie $j$ the column of role
$j$. An earlier row occurrence and a later column occurrence lie in pairs $a<b$, where the entry is $(B_+)_{ij}=
A^0_{ij}$, and in the other case it is $A^1_{ij}$. So the array is a submatrix of a bordered chart with the
corresponding borders, hence a bordered chart. The jump is $B_++B_-=\Psi_n$.
\end{proof}

\subsection{Bounded site counts}\label{sec:diskapp:sites}

This subsection shows that an admissible path whose terminal values can be paired, up to bounded errors, has
boundedly many sites. The proof embeds a short path into a long one and uses \cref{lem:diskapp:forbidden}.

Fix an admissible path $(A^0,A^1,Y_{\mathrm{in}},Y_{\mathrm{out}})$ of length $n$ and border bound $h$, with
$Y_{\mathrm{in}}\in\F_2^{n\times s}$ and $Y_{\mathrm{out}}\in\F_2^{r\times(n-1)}$. For $x\in\F_2^n$ and $z\in\F_2^r$ the
\emph{terminal values} are the linear forms $p_i,q_i$ in $(x,z)$, $i\in[n]$, given by
\[
  p_1=0,\qquad p_j+p_{j+1}=\bigl(A^{0\mathsf T}x+Y_{\mathrm{out}}\T z\bigr)_j\quad(j\in[n-1]),\qquad q_i=p_i+x_i .
\]
We call the $2n$ symbols $p_i,q_i$ \emph{terminals}, the $p_i$ forming the \emph{bottom shore} and the $q_i$ the
\emph{top shore}, and we arrange them in the cyclic order $p_1,\dots,p_n,q_n,\dots,q_1$. With these bottom ends, the
form $\vartheta_j$ of \eqref{eq:diskapp:reading} vanishes, so the reading of tie $j$ at level $l$ is $\varphi_l(j)+
\varphi_l(j+1)$, and a zero reading is an equality of potentials of neighboring sites.

Let $\Gamma_m$ be the grid graph on $[n]\times\{0,\dots,m\}$ whose edges join $(i,l)$ to $(i+1,l)$ and to $(i,l+1)$.
Place $p_i$ at $(i,0)$ and $q_i$ at $(i,m)$. A partition of the terminals is \emph{realizable} if for some $m\ge2$ there
are pairwise disjoint connected vertex sets of $\Gamma_m$, one for each part, each containing exactly the terminals of
its part. The \emph{through partition} is $\set{\{p_i,q_i\}:i\in[n]}$. A partition determines the linear system
saying that terminal values in a common part are equal.

\begin{lemma}[Forbidden partitions]\label{lem:diskapp:partitions}
Let $\mathcal P$ be a realizable partition of the terminals of an admissible path into $n$ parts, other than the through
partition. Then it is not the case that for every $z$ the system of $\mathcal P$ has exactly one solution $x$ and
that this solution has $Y_{\mathrm{in}}\T x=0$.
\end{lemma}

\begin{proof}
Suppose otherwise, and take sets $T_1,\dots,T_n$ realizing $\mathcal P$ in $\Gamma_m$. Choose a spanning tree of each
$T_k$, and attach the vertices outside $\bigcup_kT_k$ one at a time by an edge to a vertex already covered; this is
possible since $\Gamma_m$ is connected, and these vertices are not terminals. The result is a spanning forest $F$ of
$\Gamma_m$ with $n$ components, each containing the terminals of one part, so $F$ has $n(m+1)-n=nm$ edges. Let
$\mathcal S$ consist of the equations $\xi^l_i=0$ for the vertical edges $(i,l-1)(i,l)$ of $F$ and $\rho_{j,l}=0$ for its
horizontal edges $(j,l)(j+1,l)$, in the notation of \cref{sec:diskapp:systems} with $R_0=[n]$ and $C_0=[n-1]$. Every
equation of $\mathcal S$ says that the potentials at the ends of an edge of $F$ are equal. If all edges of $F$ were
vertical, $F$ would consist of all $nm$ vertical edges and $\mathcal P$ would be the through partition; so $\mathcal S$
contains a reading.

The increments correspond bijectively to $x$ together with the interior potentials. A solution of $\mathcal S$ is
therefore an $x$ and an assignment of interior potentials such that all potentials are constant on every component of
$F$. Since each component contains a terminal, the interior potentials are then determined by $x$, and such an
assignment exists exactly when terminal values in a common part are equal. So $\mathcal S$ has exactly one solution for
every $z$, and that solution has zero output, contrary to \cref{lem:diskapp:forbidden}.
\end{proof}

\begin{lemma}[Higman's lemma]\label{lem:diskapp:higman}
Let $\mathcal A$ be a finite alphabet. In every infinite sequence $w^1,w^2,\dots$ of finite words over $\mathcal A$
there are indices $a<b$ such that $w^a$ is a subsequence of $w^b$, written $w^a\sqsubseteq w^b$.
\end{lemma}

We include the minimal bad sequence proof; \cite[Lemma~12.1.3]{Diestel} gives the same argument for finite sets.

\begin{proof}
Call a sequence \emph{bad} if no such indices exist, and suppose bad sequences exist. Choose $u^1$ of least length such
that some bad sequence starts with $u^1$, then $u^2$ of least length such that some bad sequence starts with $u^1,u^2$,
and so on. The sequence $u^1,u^2,\dots$ is bad, since each of its finite initial parts extends to a bad sequence. No
$u^a$ is empty, since the empty word is a subsequence of every word. Some letter $\alpha$ ends $u^a$ for infinitely
many $a$, say $a_1<a_2<\cdots$; let $v^{a_k}$ be $u^{a_k}$ with its last letter removed. The sequence
$u^1,\dots,u^{a_1-1},v^{a_1},v^{a_2},\dots$ is bad: $v^{a_j}\sqsubseteq v^{a_k}$ for $j<k$ would give $u^{a_j}
\sqsubseteq u^{a_k}$ after appending $\alpha$, and $u^a\sqsubseteq v^{a_k}$ for $a<a_1$ would give $u^a\sqsubseteq
u^{a_k}$. Since $v^{a_1}$ is shorter than $u^{a_1}$, this contradicts the choice of $u^{a_1}$.
\end{proof}

\begin{lemma}[Bounded site count]\label{lem:diskapp:sites}
For all integers $a,h\ge0$ there is $n_0$ as follows. Let an admissible path of length $n$ and border bound $h$ have a
perfect matching $\iota$ of its terminals such that the space of $x$ with equal terminal values at $z=0$ on every
matched pair has codimension at most $a$ in $\F_2^n$, and such that $\iota$ maps all but at most $a$ of the $2n$
adjacencies of the cyclic order $p_1,\dots,p_n,q_n,\dots,q_1$ to adjacencies. Then $n\le n_0$.
\end{lemma}

\begin{proof}
Suppose that for some $a,h$ there is an infinite sequence of such paths whose lengths increase strictly. We find two
of them, a \emph{small} one of length $n$ and a \emph{large} one of length $n_1>n$, and a partition of the terminals of
the large path that \cref{lem:diskapp:partitions} forbids. Passing to subsequences, we fix finitely many discrete
data along the way.

\emph{Matching coordinates.} Let $X_0$ be the space of $x$ with equal terminal values at $z=0$ on matched pairs and
with $Y_{\mathrm{in}}\T x=0$; its codimension $c$ is at most $a+s\le a+h$. Index the matched pairs by $[n]$ in some
way, and for $x\in X_0$ let $y_k$ be the common value at $z=0$ on pair $k$. The map $x\mapsto y$ is injective on $X_0$,
since $x_i=p_i+q_i$; its image has dimension $n-c$, so it is $\ker B$ for some $B\in\F_2^{c\times n}$ of rank $c$.
Extend a basis of $X_0$ by vectors $u_1,\dots,u_c$ to a basis of $\F_2^n$. Then $x=x_0+\sum_jt_ju_j$ with $x_0\in X_0$
identifies $\F_2^n$ with the pairs $(y,t)$, $y\in\ker B$, $t\in\F_2^c$. Terminal values are linear in $(x,z)$, so the
value at an end $\ell$ of pair $k$ is
\[
  y_k+f_\ell(t,z)
\]
for a linear form $f_\ell$ on $\F_2^c\times\F_2^r$, which we treat as a row vector of length $c+r$. We fix $c$ and $r$.

\emph{Lists.} Call an adjacency of the cyclic order \emph{good} if both its terminals lie in one shore and $\iota$
maps it to an adjacency within one shore. The two adjacencies between the shores are not good, at most two adjacencies
are mapped onto them, and at most $a$ are mapped to non-adjacencies; so all but at most $a+4$ adjacencies are good. The
involution $\iota$ maps good adjacencies to good adjacencies, hence permutes the \emph{intervals}, the vertex sets of
the components of the graph of good adjacencies, and maps each interval onto its image preserving or reversing the
order. Each interval lies in one shore. Since the good adjacencies form a union of paths with at least $2n-a-4$ edges on $2n$ vertices, there are at most $a+4$ intervals. If $\iota$ maps an interval onto itself, it
reverses it without fixed point, so the interval has even length; split it into its two halves, which $\iota$
exchanges. Now the intervals come in pairs $\{I,\iota(I)\}$ with $I\ne\iota(I)$. For each pair choose $I$ to be the one
that comes first in the cyclic order read from $p_1$, and form the \emph{list} of the matched pairs with one end in $I$,
ordered along $I$; the ends in $I$ are the \emph{first ends}, and the other ends, the \emph{second ends}, run through
$\iota(I)$ in the same or in the reverse order. There are at most $a+4$ lists, and every list is nonempty. The
\emph{type} of the path consists of the number of intervals, their order along the cyclic order, their shores, the list of
each interval, whether it holds first or second ends, and the direction in which the second ends of each list run. We
fix the type.

\emph{Letters.} For a pair $k$ in a list, its \emph{letter} consists of the column $B_k$, the forms $f_\ell$ of its first
and second ends, and the prefix sum
\[
  \sigma_k=\sum_{k'}\bigl(B_{k'},\,B_{k'}f_{\mathrm{first}(k')}\bigr)\in\F_2^c\times\F_2^{c\times(c+r)}
\]
over the pairs $k'$ strictly before $k$ in its list. The \emph{total} of a list is the same sum over the whole list.
Letters range over a finite set, and we fix the totals of all lists. Concatenate the words of letters of the lists, in
a fixed order of the lists, separated by distinct new letters. By \cref{lem:diskapp:higman} the word of some path is a
subsequence of the word of a later path; call them small and large. Since the separators occur once each, this gives a
letter-preserving embedding $\phi$ of each list of the small path into the list of the large path with the same
index. The pairs $\phi(\pi)$ are \emph{retained}, the others \emph{omitted}. Mapping first ends to first ends
and second ends to second ends, $\phi$ also maps the terminals of the small path to the terminals of retained
pairs.

\emph{Order.} Within each interval of the small path, the ends of its pairs keep their order under $\phi$, since
$\phi$ keeps the order of each list and second ends run in the same direction in both paths. As the intervals
lie in the same order and shores in both paths, $\phi$ maps the bottom shore $p_1,\dots,p_n$ of the small path
increasingly into the bottom shore of the large one, and likewise for the top shores: $\phi(p_i)=p_{\alpha(i)}$
and $\phi(q_i)=q_{\alpha'(i)}$ with $\alpha,\alpha'$ increasing.

\emph{The partition.} Define a partition $\mathcal P$ of the terminals of the large path. For every $i\in[n]$ the
\emph{base part} $\{p_{\alpha(i)},q_{\alpha'(i)}\}$ is the image of the through pair $\{p_i,q_i\}$. Let a \emph{hole} be a
nonempty maximal run of consecutive omitted pairs in a list. Its first ends form a run of the interval of first ends;
add them all to the part of the retained first end immediately before the run in that interval, or, if there is none,
immediately after it. The second ends of omitted pairs form singleton parts. So $\mathcal P$ has $n+(n_1-n)=n_1$ parts, and
it is not the through partition because $n_1>n$ gives a singleton part.

\emph{Realization.} Each part meets each shore in a run of consecutive terminals: the run attached to a retained first end
consists of it and omitted first ends following it, up to the next retained first end of the same interval, together
with the omitted first ends preceding the first retained one when it is the first. These runs lie in the order of the
base parts on each shore, since $\alpha$ and $\alpha'$ increase. Hence the following sets realize $\mathcal P$ in
$\Gamma_m$ for $m=2n+4$. For the bottom half, let the part of the $i$-th base part be its bottom run at level $0$,
connected by edges of level $0$, together with a vertical path from the leftmost site $a_i$ of the run, where $a_1<a_2<
\dots<a_n$. At level $i+1$, $1\le i\le n$, move the path of index $i$ horizontally from site $a_i$ to site $i$; the
sites in between are free at that level, because the paths of smaller index are at sites less than $i$ and those of
larger index at sites greater than $a_i$. All other paths continue vertically. At level $n+1$ the path of index $i$ is
at site $i$. The top half is built in the same way downward from level $m$, and the two halves are joined by vertical
segments at the sites $i\in[n]$ between levels $n+1$ and $m-n-1$. Each singleton part is realized by its terminal alone. These
sets are disjoint and connected, and the only terminals they contain are those of their parts.

\emph{Solving.} Write the system of $\mathcal P$ in the coordinates $(y,t)$ of the large path. For a hole $J$ attached
to a retained first end with value $v$, its equations say $y_k=v+f_{\mathrm{first}(k)}(t,z)$ for $k\in J$; they
determine the omitted coordinates. Substituting, the contribution of $J$ to $By$ is
\[
  \Bigl(\sum_{k\in J}B_k\Bigr)v+\Bigl(\sum_{k\in J}B_kf_{\mathrm{first}(k)}\Bigr)\binom tz=0,
\]
because $\sum_{k\in J}(B_k,B_kf_{\mathrm{first}(k)})=0$. Indeed, if $J$ lies between the retained images of
consecutive pairs $\pi,\pi'$ of a small list, this sum is $\sigma_{\phi(\pi')}-\sigma_{\phi
(\pi)}-(B,Bf_{\mathrm{first}})_{\phi(\pi)}$, which equals the same expression in the small path, namely
zero. If $J$ precedes all retained pairs, the sum is the prefix sum of the first retained pair, equal to that of the
first small pair, which is zero. If $J$ follows all retained pairs, the sum is the total minus the prefix sum and
the term of the last retained pair, equal to the same expression in the small path, which is zero. With $\tilde
y_\pi=y_{\phi(\pi)}$, the condition $By=0$ therefore becomes $B^{\mathrm{small}}\tilde y=0$, since letters
contain $B_k$. The base equations equate the values $\tilde y_\pi+f_\ell(t,z)$ at the images of $p_i$ and $q_i$, where
the forms are those of the small path. They are the through equalities of the small path, written in its coordinates
$(\tilde y,t)$, and these say $x^{\mathrm{small}}=0$, that is, $(\tilde y,t)=(0,0)$. So for every $z$ the system of
$\mathcal P$ has exactly one solution, with $t=0$ and hence with $x\in X_0$, so with zero output. This contradicts
\cref{lem:diskapp:partitions}.
\end{proof}

\subsection{Switches on induced paths}\label{sec:diskapp:contacts}

This subsection and the next concern admissible data with possibly infinite index sets. Their jump graph may contain
\emph{induced two-way infinite paths}: sequences $(\pi_k)_{k\in\Z}$ of distinct vertices, alternating between rows and
columns, such that $\pi_k\pi_{k'}$ is an edge of the jump graph exactly when $\abs{k-k'}=1$. A vertex of the jump graph
is \emph{outside} such a path if it is not one of its vertices, and its \emph{switches} on the path are its neighbors
on it. For a path $P$ we call its rows \emph{sites} and its columns \emph{ties}, number the sites by $\Z$, and write
$c_j$ for the tie between the sites $j$ and $j+1$. By transposition (\cref{sec:diskapp:unique}) every statement about
sites and ties has a transposed form with the roles of rows and columns exchanged.

\begin{lemma}[Switches on induced paths]\label{lem:diskapp:contacts}
Let $P$ be an induced two-way infinite path in the jump graph of admissible data.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item A column outside $P$ has at most two switches on $P$, and if it has two, they are consecutive sites.
  \item A row outside $P$ has at most two switches on $P$, and if it has two, they are the ties $c_{j-1},c_j$ for
  some site $j$.
  \item If a column $b$ outside $P$ has exactly one switch $j$ on $P$, then every row outside $P$ that meets $b$ in
  the jump graph has the switches $c_{j-1}$ and $c_j$ on $P$.
\end{enumerate}
\end{lemma}

The proof constructs forbidden protocols (\cref{cor:diskapp:protocol}) on finite segments of $P$. We first set up the
calculus, then show that two neighboring values can never be exchanged, and finally show that every failure of
(i)--(iii) would allow such an exchange.

\emph{Systems on segments.} Fix a column $b$ outside $P$ and possibly a row $r_0$ outside $P$, the \emph{extra row}.
For a finite interval $\Sigma$ of sites, numbered $1,\dots,n$ from left to right, take $R_0=\Sigma$ (together with
$r_0$) and $C_0=\set{c_1,\dots,c_{n-1},b}$ in \cref{sec:diskapp:systems}, with the bottom ends $p_1=0$, $p_j+
p_{j+1}=(A^0[R_0,\,\cdot\,]^{\mathsf T}x+Y_{\mathrm{out}}\T z)_{c_j}$ and $p_{r_0}=0$. Since $P$ is induced, \eqref{eq:diskapp:reading}
gives the reading of $c_j$ at level $l$ as $\varphi_l(j)+\varphi_l(j+1)+J_{r_0c_j}\varphi_l(r_0)$, where $J$ is the jump
and the last term is absent without extra row. The reading of $b$ is $k_b+\sum_{i}J_{ib}\varphi_l(i)$, summed over
$\Sigma$ and $r_0$, for a fixed form $k_b$. We write $w$ for the current potential $\varphi_l(r_0)$, the \emph{extra
value}.

\emph{Operations.} An \emph{operation} is a step, bottom or top, without tests; it is given by $\abs{R_0}$ equations
of the new level that determine all new potentials from the old ones. We build operations from three moves: to
\emph{hold} a vertex is to copy its potential vertically; to \emph{copy along} the ties $c_j,\dots,c_{j'-1}$ from a
site $j$ whose new potential is already determined is to use their readings, which determine the new potentials of
$j+1,\dots,j'$ one after the other (and likewise leftward); to \emph{read} $b$ at a switch $a$ is to use its reading
to determine the new potential at $a$ when all other switches of $b$ in $R_0$ are already determined. All
operations below except consume determine the new potentials one move at a time; consume is treated after the list.
A \emph{signal} is a value
stored at a site and carried by operations; all other sites hold values that we never test, and we may overwrite
them. Signals are moved by \emph{slides}: to slide a signal from site $j$ to site $j'$ across sites holding no
signals, hold everything except the sites strictly after $j$ up to $j'$, which are filled by copying along ties from
$j$. Two signals at sites $j<j'$ with no signal between them are \emph{merged} by a step that holds $j$ and $j'$,
copies along $c_j,\dots,c_{j'-2}$ from $j$, and uses the reading of $c_{j'-1}$ as a test; this test equates the two
signals, and the signal at $j$ remains. A signal is \emph{discarded} by ceasing to regard it as one.
With an extra row, copying along a tie $c_j$ adds $J_{r_0c_j}w$, so slides and merges carry and equate signals only
up to multiples of the extra value $w$.

\emph{Exchanges.} Let $I_0$ be a finite interval of sites. An \emph{exchange in $I_0$} is a sequence of operations,
for all segments $\Sigma\supseteq I_0$, that holds every site outside $I_0$, ends with the same extra value as it
starts, and moves the signals at two sites $a_1<a_2$ of $I_0$ to two sites $o_1<o_2$ of $I_0$ with their order
reversed: $\varphi_{\mathrm{end}}(o_1)=\varphi_{\mathrm{start}}(a_2)$ and $\varphi_{\mathrm{end}}(o_2)=
\varphi_{\mathrm{start}}(a_1)$, identically in the starting potentials. Reversing the direction of levels turns an
exchange into a sequence of top steps with the same effect.

\begin{claim}\label{clm:diskapp:noexchange}
There is no exchange in any finite interval of sites.
\end{claim}

\begin{proof}
Suppose there is one in $I_0$. Let $\Sigma\supseteq I_0$ have $d$ sites on each side of $I_0$, with $d$ chosen
below, and let $n$ be its number of sites. The \emph{terminal values} are the forms $p_i$ and $q_i=p_i+x_i$ for
$i\in\Sigma$, taken at $x_{r_0}=0$ when there is an extra row; they are linear forms in $(x,z)$ with $x\in\F_2^\Sigma$.

\emph{Design.} Since $p_i+q_i=x_i$, the restrictions of the terminal values to $z=0$ span the dual of $\F_2^\Sigma$; choose
$n$ terminals, the \emph{anchors}, whose restrictions form a basis. The anchor values $\alpha$ and $z$ are coordinates
for $(x,z)$. The \emph{color} of an anchor is $\zeta\in\F_2^r$ such that its value at $x=0$ is $\zeta\T z$. At $x=0$,
anchors of equal color have equal values and anchors of color $0$ vanish, like the terminal $p_1$. Let $t\le2^r-1$
be the number of nonzero colors that occur. On the space where anchors of each color are equal and anchors of color
$0$ vanish, parametrized by the common values $\varsigma\in\F_2^t$ and $z$, the map $(\varsigma,0)\mapsto x$ is injective;
so the $n$ equations $p_i=q_i$, that is $x_i=0$, have rank $t$ in $\varsigma$ there, and we choose a set $T$ of $t$ of
them that are independent in $\varsigma$. For every $z$ they have the unique solution given by $x=0$. Express these $t$
equations and the $s$ output coordinates in the coordinates $(\alpha,z)$; each anchor then has a coefficient column in
$\F_2^{t+s}$. In each nonzero color class keep one reserved anchor, and as long as two other anchors of the class have
equal coefficient columns, move both to the class of color $0$. Afterwards each nonzero class has at most
$1+2^{t+s}$ anchors. On the new space where anchors of each class are equal and those of the zero class vanish, each
of the $t+s$ expressions equals a fixed form in $z$ plus the sum over the classes of the class value times the sum
of the coefficient columns of the class; the moves change no such sum. Hence on the new space the equations of $T$
still have exactly one solution for every $z$, and the output vanishes there.

Let $\mathcal P$ be the partition of the $2n$ terminals into the connected components of the graph whose edges are
spanning trees of the classes (with $p_1$ added to the zero class) and the pairs $\{p_i,q_i\}$, $i\in T$. Its $n$ edge
equations define the new space and then the equations of $T$, so they are independent; hence the graph is a forest
and $\mathcal P$ has $n$ parts. The equalities of $\mathcal P$ have exactly one solution $x$ for every $z$, and it has
zero output. Let $\mathcal Z$ be the part containing $p_1$. Outside $\mathcal Z$, at most $B=(2^h-1)(1+2^{2^h+h})+2^{h+1}$
terminals lie in parts with more than one terminal. Counting terminals and parts shows $\abs{\mathcal Z}\ge n+1-B$.

\emph{The protocol.} We take $d$ and $n$ large in terms of $B$ and $\abs{I_0}$. At level $0$ regard the bottom terminals
in parts with more than one terminal as signals, labeled by their parts, and discard the others; do the same at level
$m$. On the bottom side, first merge the signals of each maximal run of consecutive signals in $\mathcal Z$, ignoring
discarded terminals; at most $2B+1$ signals remain. Next sort the signals by their parts, by adjacent exchanges: to
exchange two signals that are adjacent among the signals, slide the signals before them to distinct sites left of $I_0$
and those after them to distinct sites right of $I_0$, keeping their order, slide the two to the sites $a_1,a_2$, apply
the exchange, and slide back. Slides of an ordered set of signals to any ordered set of free target sites are possible,
by packing the signals to one end of $\Sigma$ one at a time and then reversing the packing for the targets. Merge the
signals of each part, now consecutive, so that each part has at most one signal on the bottom side. Do the same on the
top side. Finally discard the signals of parts that occur on one side only, and slide the remaining ones, on both
sides, to the sites $1,2,\dots$ in a common order of their parts; the middle tests are the vertical copies at these
sites between the two middle levels, and, with an extra row, also at $r_0$. Pad with operations that hold everything.

On the bottom side the extra value stays $0$ outside exchanges, and on the top side it stays $x_{r_0}$; copying along
ties that meet $r_0$ adds the extra value, so every top signal equals a terminal value plus a multiple of $x_{r_0}$.
Each merge or middle test equates two signals of one part, and a part with $e$ terminals receives exactly
$e-1$ of these tests, which join its terminals in a tree. So there are $2n-n=n$ tests, and $n+1$ with an extra
row, where the last one says $x_{r_0}=0$. The tests are equivalent to $x_{r_0}=0$ together with the equalities of
$\mathcal P$, so for every $z$ they have exactly one solution, and it has zero output. Since
$\abs{\mathcal Z}\ge n+1-B\ge3$ for large $n$, two terminals of $\mathcal Z$ lie on one side; they are signals of one
part there, so some merge takes place, and every merge uses a reading. This contradicts
\cref{cor:diskapp:protocol}.
\end{proof}

\begin{proof}[Proof of \cref{lem:diskapp:contacts}]
(i) Let $Q$ be the set of switches of the column $b$ on $P$, and use no extra row. Suppose $Q$ has three consecutive
elements $a_1<a_2<a_3$. With $f$ at $a_1$ and $f'$ at $a_2$, consider three operations that hold everything outside
$[a_1,a_3]$. First hold all of $[a_1,a_3]$ except $a_3$, and read $b$ at $a_3$; since the other switches of $b$ are
held, the new value $\varphi(a_3)$ satisfies $f+f'+\varphi(a_3)=k$ for a form $k$ that stays fixed during the whole
procedure. Second, hold the sites from $a_2$ to $a_3$ and copy along ties leftward from $a_2$ to $a_1$, so that $a_1$
and $a_2$ carry $f'$. Third, hold everything except $a_2$ and read $b$ at $a_2$; its new value is $k+f'+\varphi(a_3)=f$.
This is an exchange in $[a_1,a_3]$, which \cref{clm:diskapp:noexchange} forbids. So $\abs Q\le2$. Suppose next
$Q=\{a_1,a_2\}$ with $a_2\ge a_1+2$. With $f$ at $a_1$ and $f'$ at $a_1+1$: read $b$ at $a_2$, which stores $f+k$
there; discard the signal at $a_1$ and slide $f'$ from $a_1+1$ to $a_1-1$; read $b$ at $a_1$, which recovers
$(f+k)+k=f$. This is an exchange in $[a_1-1,a_2]$. So two switches are consecutive.

(ii) This is (i) for the transposed data.

(iii) Let $r_0$ be a row outside $P$ meeting $b$, used as the extra row. By (ii) its switches are finitely many;
choose an interval $I=[u,v]$ of sites containing $j$ such that all of them are among $c_u,\dots,c_{v-1}$, and let
$n_-$ and $n_+$ be the numbers of switches of $r_0$ before and after $j$, modulo $2$, and $\bar n=n_-+n_+$. The
reading of $b$ says $\varphi(j)=k+w$ with a fixed form $k$. Copying a value $\varphi(u)$ along the ties from $u$ to
$v$ yields $\varphi(v)=\varphi(u)+\bar nw$, and the reading of $b$ then holds exactly when
\[
  \varphi(u)=k+\alpha w,\qquad \varphi(v)=k+(\alpha+\bar n)w,\qquad \alpha=1+n_- .
\]
This gives the following operations, each holding everything outside $I$ and the sites it copies from or to.
\begin{itemize}
  \item \emph{Transfer}: hold $r_0$ and copy a signal across $I$, which adds $\bar nw$.
  \item If $\alpha=1$, \emph{generate} on the left: hold $r_0$, read $b$ at $j$ and copy along ties to both ends of
  $I$, which puts $k+w$ at $u$; and \emph{consume} on the left: copy a signal from a site left of $I$ into $u$ and
  along the ties of $I$, and determine $w$ by the reading of $b$, which sets $w$ to the signal plus $k$.
  \item If $\alpha+\bar n=1$, generate and consume on the right in the same way.
\end{itemize}
Consume is an operation even when $r_0$ has switches in $I$ on both sides of $j$. Its equations give, along $I$,
the new potential $\varphi(i)=\varphi(u)+\nu_iw$ at each site $i$ of $I$, where $\varphi(u)$ is the copied signal and
$\nu_i$ is the number of switches of $r_0$ among $c_u,\dots,c_{i-1}$, modulo two; in particular
$\varphi(j)=\varphi(u)+n_-w$. The reading of $b$ then says $\varphi(u)+n_-w=k+w$, that is, $\alpha w=k+\varphi(u)$,
which with $\alpha=1$ determines $w=k+\varphi(u)$, and then every $\varphi(i)$. On the right, $\alpha+\bar n=1$ plays
the same role.
Signals outside $I$ are moved by slides in the spare sites $[u-8,u-1]$ and $[v+1,v+8]$; we let $I_0=[u-8,v+8]$.

Suppose $\alpha=\alpha+\bar n=1$, so $\bar n=0$, and let $f,f'$ be signals left of $I$ with $f'$ nearer, and $w_0$ the
current extra value. Generate on the right, storing $k+w_0$ right of $I$. Consume $f'$ on the left, so $w=k+f'$.
Transfer $f$ to the right of $I$, between $I$ and the stored value. Generate on the left, which yields $k+w=f'$, and
move it to the old place of $f$. Transfer $f$ back to the old place of $f'$. Consume the stored value on the right,
which sets $w$ to $k+w_0+k=w_0$. This is an exchange in $I_0$.

Suppose $\alpha=1$ and $\alpha+\bar n=0$, so $\bar n=1$; the case $\alpha=0$, $\alpha+\bar n=1$ is the same after
reversing the numbering of $P$. For signals $f_1,f_2,f_3$ left of $I$, in this order with $f_3$ nearest, put
$y_j=f_j+w+k$. For $i\in\{1,2,3\}$ let $\mathrm{Op}_i$ be the following procedure: transfer $f_3,\dots,f_i$ in turn to
the right of $I$, stacking them there, and keep a copy of $f_i$ on the left; consume this copy, which sets the extra
value to $w'=k+f_i=w+y_i$; transfer the stacked signals back in reverse order, to their old places. A transferred
signal $f_j$ returns as $f_j+w+w'=f_j+y_i$. So $\mathrm{Op}_i$ adds $y_i$ to $w$ and to $f_j$ for $j\ge i$; in terms of
the new extra value, it adds $y_i$ to $y_j$ for $j<i$ and changes no other $y_j$. A direct substitution shows that
$\mathrm{Op}_3,\mathrm{Op}_1,\mathrm{Op}_3,\mathrm{Op}_1$ adds $y_3$ to $w$ and changes no $y_j$, and that
$\mathrm{Op}_3,\mathrm{Op}_2,\mathrm{Op}_3,\mathrm{Op}_2$ adds $y_3$ to $w$ and to $y_1$. Now start from two signals
$f,f'$ left of $I$ with $f'$ nearer. Transfer $f'$ and then $f$ to the right, generate $k+w$ on the left and place it
farthest left, and transfer $f$ and then $f'$ back; this gives $f_1=k+w$, $f_2=f$, $f_3=f'$ with $y_1=0$, since the
two transfers add $2w=0$. Applying both sequences restores $w$ and replaces $y_1$ by $y_3$, that is, $f_1$ by
$f_3=f'$. Discarding $f_3$ leaves $f',f$, which is an exchange in $I_0$.

Both cases are forbidden by \cref{clm:diskapp:noexchange}, so $\alpha=\alpha+\bar n=0$, that is, $n_-=n_+=1$.
By (ii) the switches of $r_0$ are then exactly $c_{j-1}$ and $c_j$.
\end{proof}

\subsection{Alignment of induced paths}\label{sec:diskapp:align}

Let $P=(\pi_k)_{k\in\Z}$ and $Q=(\theta_k)_{k\in\Z}$ be disjoint induced two-way infinite paths in the jump graph of
admissible data. By \cref{lem:diskapp:contacts}(i) and (ii) every vertex of $Q$ has at most two switches on $P$, and if
it has two, they are $\pi_{m-1},\pi_{m+1}$ for some $m$; we then call $\pi_m$, which has the same type as the
vertex, its \emph{representative} on $P$. Replacing $\pi_m$ in $P$ by such a vertex gives again an induced two-way
infinite path. We use \cref{lem:diskapp:contacts}(iii) also in its transposed form: if a row outside a path has exactly
one switch, a tie $c_j$, then every column outside the path that meets the row has the switches $j$ and $j+1$.

\begin{lemma}[Alignment]\label{lem:diskapp:align}
Let $P_1,\dots,P_K$ be pairwise disjoint induced two-way infinite paths in the jump graph of admissible data. Then the
paths fall into \emph{classes} with no edges between paths of different classes, and the vertices of the paths of each
class can be indexed by $\Z$, consecutively along each path, rows at even and columns at odd indices, so that two
vertices on different paths of a class are adjacent exactly when their indices differ by one.
\end{lemma}

\begin{proof}
\emph{No singleton switches.} Suppose a vertex of $Q$ has exactly one switch on $P$; after transposing, it is a column
$b$ whose only switch is a site $j$ of $P$. Let $\rho_-,b,\rho_+,b',\rho'$ be consecutive on $Q$. By
\cref{lem:diskapp:contacts}(iii) both $\rho_-$ and $\rho_+$ meet $c_{j-1}$ and $c_j$. These ties then have the two
consecutive sites $\rho_-,\rho_+$ of $Q$ as switches, hence no other switch on $Q$. Replace $j$ by $\rho_+$ in $P$;
the column $b'$ meets $\rho_+$. If $\rho_+$ were its only switch on the new path, then $\rho'$ would meet $c_{j-1}$ and
$c_j$, which it does not. So $b'$ has a second switch, a site of $P$ next to $j$, say $j+1$, and $j+1$ is its only
switch on $P$ other than $j$. Now replace $j$ by $\rho_-$ instead. The column $b'$ does not meet $\rho_-$, since $Q$ is
induced, so its only switch on this path is $j+1$, and $\rho_+$ meets $b'$. By \cref{lem:diskapp:contacts}(iii)
$\rho_+$ meets $c_{j+1}$, contrary to \cref{lem:diskapp:contacts}(ii), as $\rho_+$ already meets $c_{j-1}$ and $c_j$.
So every vertex of $Q$ has no switch or exactly two switches on $P$.

\emph{Propagation.} Suppose $\theta_i$ has the representative $\pi_m$. We show that $\theta_{i+1}$ meets $\pi_m$.
Let $P'$ be $P$ with $\pi_m$ replaced by $\theta_i$. By the first step $\theta_{i+1}$ has no switch or two
switches on $P$. If it had two switches on $P$ other than $\pi_m$,
it would have three on $P'$. If it had none, $\theta_i$ would be its only switch on $P'$, so $\theta_{i+2}$ would meet
both $\pi_{m-1}$ and $\pi_{m+1}$; these would then have the switches $\theta_i,\theta_{i+2}$ on $Q$ and no others.
Applying the same reasoning to $\theta_{i-1}$ on $P'$ and to $\theta_{i+3}$ on $P$ with $\pi_m$ replaced by
$\theta_{i+2}$ (whose representative is $\pi_m$), the option of no switch would force $\theta_{i-2}$ or $\theta_{i+4}$ to meet $\pi_{m\pm1}$, which is
impossible, and the option of two switches other than $\pi_m$ again gives three. So $\theta_{i-1}$ and $\theta_{i+3}$
would both meet $\pi_m$, which are two switches of $\pi_m$ on $Q$ at distance four, contrary to
\cref{lem:diskapp:contacts}(i) or (ii). Hence $\theta_{i+1}$ meets $\pi_m$, and by symmetry so does $\theta_{i-1}$.
By the first step both have two switches on $P$, and their representatives are $\pi_{m\pm1}$.

\emph{Monotonicity.} So if one vertex of $Q$ has a representative on $P$, then all do, and the index $m(i)$ of the
representative of $\theta_i$ satisfies $\abs{m(i+1)-m(i)}=1$. Suppose $m(i+2)=m(i)=m$. Then $\pi_{m-1}$ and
$\pi_{m+1}$ have the switches $\theta_i,\theta_{i+2}$ on $Q$ and no others. But $m(i-2)\in\{m-2,m,m+2\}$,
so $\theta_{i-2}$ meets $\pi_{m-1}$ or $\pi_{m+1}$, a contradiction. Hence $m(i)=m(0)+i$ for all $i$, or
$m(i)=m(0)-i$ for all $i$. In this case we say that $P$ and $Q$ are \emph{aligned}; then also every vertex of $P$ has a
representative on $Q$, and the two maps of representatives are inverse to each other.

\emph{Composition.} Let $P,Q,R$ be pairwise disjoint, with $P,Q$ aligned and $Q,R$ aligned. Let $\pi\in P$ have the
representative $\theta$ on $Q$, and replace $\pi$ in $P$ by $\theta$. A switch $\rho$ of $\theta$ on $R$ has on the
new path either no switch, which is impossible as it meets $\theta$, or two. If $\rho$ had no switch on $P$, then
$\theta$ would be its only one; if it had two switches on $P$ other than $\pi$, it would have three. So $\rho$ meets
$\pi$. Hence $P$ and $R$ are aligned, and the representative of $\pi$ on $R$ is that of $\theta$, since both are the
vertex between the two common switches.

\emph{Indexing.} Call two of the paths related if they are equal or aligned; by the composition step this is an equivalence
relation on $P_1,\dots,P_K$, and its classes are the classes of the lemma. Paths that are not aligned have no edges
between them. In a class fix one path $P_0$ and index it consecutively along the path with rows at even indices;
give every vertex of another path of the class the index of its representative on $P_0$. This indexing is consecutive
along each path by monotonicity, and preserves types. If $\theta\in Q$ and $\rho\in R$ lie on different paths of the
class, then by composition the representative of $\theta$ on $R$ is the vertex of $R$ with the same index as $\theta$,
and the switches of $\theta$ on $R$ are the two neighbors of that vertex on $R$, whose indices differ by one from
that of $\theta$.
\end{proof}

\subsection{Pairing readings}\label{sec:diskapp:pairing}

Let $(A^0,A^1,Y_{\mathrm{in}},Y_{\mathrm{out}})$ be an admissible path of length $n\ge3$. Its \emph{readings} are the
pairs $(i,a)\in[n]\times\{0,1\}$, with the \emph{reading rows} $A^a_{i,\cdot}$. The \emph{reading array} is the array
of the occurrence list with every site at two times, one in $(-2,-1)$ and one in $(1,2)$, and every tie at a time in
$(-1,1)$, all these times distinct: its rows are the reading rows, with $(i,0)$ from the earlier occurrence, and its
columns are the ties. It is a bordered chart. The two readings of a site $i$ differ exactly on its \emph{own}
ties $c_{i-1},c_i$ (only one of them if $i\in\{1,n\}$), where $c_j$ denotes the tie $j$.

\begin{lemma}[Pairing readings]\label{lem:diskapp:pairing}
For every $h\ge1$ there is $k$ such that every admissible path of length $n\ge3$ and border bound $h$ has a perfect
matching $\iota$ of its readings with the following properties: the sums $A^a_{i,\cdot}+A^b_{j,\cdot}$ over the matched
pairs $\{(i,a),(j,b)\}$ span a space of dimension at most $k$, and $\iota$ maps all but at most $k$ of the pairs
$\{(i,a),(i+1,a)\}$ to pairs of the form $\{(j,b),(j+1,b)\}$.
\end{lemma}

\begin{proof}
\emph{Step 1: strands of readings.} We find, for $k_1=2k_{\mathrm{tr}}$ with $k_{\mathrm{tr}}$ the constant of \cref{lem:diskapp:utracks}, an
uncrossed partition of the rows of the reading array into at most $k_1$ strands such that
\begin{itemize}
  \item[(T1)] the two readings of every site are consecutive on a common strand, and
  \item[(T2)] two different sites on a common strand are not consecutive sites of the path.
\end{itemize}
Take the array of the occurrence list with $3k_{\mathrm{tr}}^n+1$ \emph{rounds}, each consisting of one occurrence of every site,
and an occurrence of every tie between any two successive rounds. \Cref{lem:diskapp:utracks} partitions its rows into
at most $k_{\mathrm{tr}}$ uncrossed strands; split every strand by the parity of its sites. Sublists of uncrossed strands are
uncrossed, also two sublists of one strand, since a strict contact order on a sublist is strict on the original
strand. Now two sites on a common strand have no common own tie. Some four rounds have the same assignment of sites to
strands; keep only their rows. For a site $i$ and each of the three pairs of successive kept rounds, an occurrence of an
own tie of $i$ between them separates the occurrences of $i$ in the earlier rounds from those in the later rounds,
since its values there differ and it changes once along the strand. So the four occurrences of $i$ lie on its strand in
the order of the rounds or in the reverse order. No occurrence of another site $i'$ on that strand lies between the two
middle occurrences. If it did, it would lie after the contact of an own tie $c$ of $i$ from the cut between the first
two kept rounds and before the contact of $c$ from the cut between the last two, so $A^1_{ic}=A^0_{i'c}=A^0_{ic}$,
since $c$ is not an own tie of $i'$; this is false. Keep the rows of the two middle rounds and the columns of one cut
between them; this is the reading array, and (T1) and (T2) hold.

On a strand, the two readings of a site form its \emph{segment}; its own ties have their contact on the strand inside
the segment and nowhere else. A gap between two segments is an \emph{outer gap}. For a reading $\ell$, its
\emph{outward gap} is the outer gap next to $\ell$ on the side away from the other reading of its site, if it exists,
and the reading $\ell'$ across it is the \emph{facing reading}. The set $\mathcal D$ of \emph{differing ties} of the gap
consists of the ties on which $\ell$ and $\ell'$ differ, that is, which change at the gap.

\emph{Step 2: the rule.} Let $\ell$ be a reading on the strand $T$, oriented from $\ell$ toward $\ell'$. The
\emph{proposal} of $\ell$ is defined as follows, and is undefined whenever a requirement fails.
\begin{itemize}
  \item[(R1)] There is an outward gap, and every maximal set of consecutive ties contained in $\mathcal D$ has exactly two
  elements; they are $c_{j-1},c_j$ for a site $j$, a \emph{candidate}.
  \item[(R2)] The strand $T(j)$ of each candidate $j$ is oriented so that its contact order on common columns weakly agrees
  with that of $T$ (with either orientation if both qualify). For candidates $j\ne j'$ put $j\prec j'$ if $c_{j'}$
  changes on $T(j)$, is not an own tie of $j$, and takes on the segment of $j$ the value it takes on the first row of
  $T(j)$. The relation $\prec$ is a strict total order.
  \item[(R3)] If there is no candidate, $\ell$ proposes $\ell'$; otherwise $\ell$ proposes the reading of the
  $\prec$-least candidate that comes first on its oriented strand.
\end{itemize}
In the limits of Step~5 the candidates are the sites, at the index of the site of $\ell$, of the clusters strictly
between the clusters of $\ell$ and $\ell'$, and $\prec$ is the order of these clusters (see (C1)).
A pair of readings proposing each other is \emph{mutual}. Mutual pairs are disjoint, and we let $\iota$ consist of
the mutual pairs together with any perfect matching of the remaining readings. We show that there is $k_2$, depending
on $h$ only, such that in every admissible path of border bound $h$ the following hold; we prove each of (C1)--(C4)
with its own bound, in this order, and $k_2$ is the largest of the four:
\begin{itemize}
  \item[(C1)] at most $k_2$ proposals are undefined;
  \item[(C2)] at most $k_2$ readings with a defined proposal are not in mutual pairs;
  \item[(C3)] at most $k_2$ pairs $\{(i,a),(i+1,a)\}$ of readings in mutual pairs are mapped by $\iota$ to pairs not of
  the form $\{(j,b),(j+1,b)\}$;
  \item[(C4)] the sums over the mutual pairs take at most $k_2$ distinct values.
\end{itemize}
This proves the lemma with $k=7k_2$: at most $2k_2$ readings are not in mutual pairs, each of them spoils at most two
pairs $\{(i,a),(i+1,a)\}$, and the remaining pairs of $\iota$ add at most $k_2$ to the dimension.

\emph{Step 3: limits.} Each of (C1)--(C4) is proved by contradiction: we take admissible paths $\mathfrak P_\nu$,
$\nu\ge1$, of border bound $h$, with strands as in Step~1, and in $\mathfrak P_\nu$ a family of $N_\nu\to\infty$
\emph{configurations}, lists of at most $q$ positions (sites and ties), each position lying in at most $q$
configurations, where $q$ is fixed. Number the positions along the path. For $R\ge1$, the \emph{$R$-ball} of a
configuration is the set of positions at distance at most $R$ from it; a \emph{role} is a pair $(m,d)$, $m\le q$,
$\abs d\le R$, denoting the position at offset $d$ from the $m$-th position. A list of configurations is
\emph{separated} if the $R$-balls are pairwise at distance at least two and avoid the first and last $R$ positions; by
bounded usage, $\mathfrak P_\nu$ contains separated lists of length tending to infinity with $\nu$. The \emph{color}
of a configuration consists of the following data: which roles denote the same position, their types, the distance between any two of them when it is at
most $2R+2$ (and otherwise only that it is larger), a finite label (specified
in each application), the entries of $A^0$ and $A^1$ between its roles, their borders, the strands of its site roles
and the order of their readings on each strand, and for each tie role and each such strand where on it, relative to
these readings, the tie changes. The color of an ordered pair of configurations consists of the entries of $A^0$ between
site roles of each and tie roles of the other, the relative order on each strand of the readings of their site roles,
and on which side of the contact of each tie role of one these readings of the other lie. A list is
\emph{homogeneous} if all its configurations have one color and all its ordered pairs (earlier, later) one pair
color. Ramsey's theorem \cite{Ramsey} gives homogeneous sublists of length tending to infinity. A pair of colors at
radius $R$ is \emph{recurrent} if it occurs on homogeneous separated lists of every length; at every radius some pair is
recurrent, and restriction to a smaller radius keeps recurrence. Choosing recurrent pairs one radius at a time, each
the restriction of recurrent pairs at all larger radii (König's argument), we obtain a compatible sequence of recurrent
color pairs for all $R$.

In this sequence, two roles are at \emph{finite distance} if their recorded distance is at most $2R+2$ at some radius
$R$, and then at all larger radii, since the colors are compatible. The positions of a configuration at finite
distance form a \emph{cluster}. The roles of a cluster are
numbered by $\Z$ along the path, alternately sites and ties, and distinct clusters lie at infinite distance. The
\emph{limit} has the site roles as rows and the tie roles as columns, the matrices $\bar A^0(x,y)$ and $\bar A^1(x,y)$
given by the entry between the site role $x$ of an earlier and the tie role $y$ of a later configuration and of a
later and an earlier configuration, and the borders of the roles. Within a configuration we write $M^0(x,y),M^1(x,y)$
for the entries $A^0,A^1$ of the positions; they agree unless $x$ and $y$ are consecutive in a cluster. Every property
of finitely many roles that we use is read off the colors: the entries $M^0,M^1,\bar A^0,\bar A^1$, the borders, the
recorded distances, orders and contact positions, and the labels are those of every configuration and every ordered
pair of configurations of homogeneous separated lists of arbitrary length in some $\mathfrak P_\nu$. The entry
$\bar J(x,y)$ compares two ordered pairs of configurations and is not an entry of the jump of $\mathfrak P_\nu$, which
vanishes between non-incident positions. Each contradiction below is between these colors and a property that the
limit must have. The limit is admissible: an array
of it with $N$ occurrences equals, after assigning the occurrences in time order to $N$ configurations of such a list,
a submatrix of $A^0$ of $\mathfrak P_\nu$ at non-incident positions, hence an array of $\mathfrak P_\nu$. Let $\bar J=
\bar A^0+\bar A^1$.

\emph{Step 4: the structure of limits.} Each item uses \cref{lem:diskapp:blocks}(1) for homogeneous families whose
pairs are formed by the configurations of a long list, each contributing occurrences of some of its roles in a chosen
internal time order; the cross blocks are then given by $\bar A^0,\bar A^1$, and the diagonal blocks by $M^0,M^1$. By
our arc convention, a diagonal entry equal to $\bar A^0$ gives an arc from the column to the row, one equal to
$\bar A^1$ an arc from the row to the column.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Consecutive roles of a cluster are adjacent in $\bar J$.} The diagonal entry $M^0(x,y)$ or $M^1(x,y)$,
  according as the row occurrence is put first or second, must agree with $\bar A^0(x,y)$ or $\bar A^1(x,y)$; as
  $M^0\ne M^1$, these differ.
  \item \emph{Each cluster has a type: either $M^0=\bar A^0$ on all its consecutive pairs, or $M^0=\bar A^1$ on all.}
  If two own ties $y,y'$ of a site role $x$ disagreed, two occurrences of $x$, one before and one after $y$ and $y'$,
  would give the directed cycle of length four through $x,y,x,y'$; likewise at a tie role.
  \item \emph{Clusters are induced paths of $\bar J$.} Within a cluster each orientation of a finite segment is realized
  by an internal time order, by (b). An edge of $\bar J$ between non-consecutive roles of a cluster has a fixed arc, and
  orienting the segment between them closes a directed cycle.
  \item \emph{Between two clusters all arcs point the same way.} Opposite arcs, joined by oriented segments of the two
  clusters, would close a directed cycle. For clusters $P,P'$ with edges between them write $P\lhd P'$ if the arcs point
  from $P'$ to $P$.
  \item \emph{Classes.} By \cref{lem:diskapp:align} the clusters fall into classes indexed by $\Z$ as described there,
  and within a class any two clusters are joined by edges. The relation $\lhd$ is a total order on each class, since a
  directed cycle of clusters lifts to a directed cycle of roles by orienting segments.
  \item \emph{First readings.} For a site role $x$ the segments of $x$ in the configurations of a list progress strictly
  along its strand, in one direction; its \emph{first} reading is the one nearer to the earlier configurations, the other
  its \emph{last}. An own tie $y$ of $x$ changes inside the segment, and its values on the rows of $x$ in earlier and
  later configurations are $\bar A^0(x,y)$ and $\bar A^1(x,y)$; so the first reading takes the value $\bar A^0$ and
  the last the value $\bar A^1$ on own ties, and by (b) the bit of the first reading is the same for all sites of a
  cluster. More generally, for a site role $x$ and a tie role $y$ with $\bar J(x,y)=1$, the tie $y$ of a configuration
  changes on the strand of $x$ strictly between the segments of $x$ in the neighboring configurations, and conversely
  (\emph{bracketing}).
  \item \emph{Gaps.} Let $x,x'$ be site roles whose segments are adjacent on a common strand in every configuration, $x$
  before $x'$ in the direction of progression; the adjacent pairs progress together. By bracketing, $x$ meets the own ties of $x'$ and $x'$ those of $x$.
  By (c) and (T2), $x$ and $x'$ lie on different clusters $P,P'$, so by \cref{lem:diskapp:align} they have the same
  index, and the readings of $x$ take the value $\bar A^0$ on the own ties of $x'$, so $P\lhd P'$. A tie role $y$ that
  changes at the gap jumps against $x$ and $x'$ by bracketing, so it lies on neither $P$ nor $P'$ (its contact there
  is not inside a segment), and it lies on a cluster $P''$ of the class at the index of $x$ plus or minus one; the
  readings of $x$ take the value $\bar A^0$ and those of $x'$ the value $\bar A^1$ on it, so $P\lhd P''\lhd P'$.
  Conversely, for every cluster $P''$ with $P\lhd P''\lhd P'$, both ties of $P''$ next to the index of $x$ change at
  the gap, by the same values and the single contact; and no other tie of $P''$ does.
\end{enumerate}

\emph{Step 5: the claims.} The readings without outward gap, at the ends of strands, are at most $2k_1$. In each of
(C1)--(C4) the label of a configuration records which of its site roles carry the readings named there, which of the
two readings of each such site is meant, the orientation of each strand involved, and in (C1) which requirement fails
and which roles form the witness. Reversing the order of the
configurations exchanges first and last readings and reverses $\lhd$; so in the limits below we may assume that the
reading $\ell$ under consideration is the last reading of its site role $x$ on the cluster $P$, and its facing reading
is the first reading of a site role $x'$ on a cluster $P'$, with $P\lhd P'$ by (g).

(C1) Suppose a requirement of (R1) or (R2) fails for unboundedly many readings. Take as configurations the two sites
of the gap with a witness: a tie of $\mathcal D$ whose maximal set in $\mathcal D$ is a single tie, or three consecutive ties of
$\mathcal D$, or two or three candidates on which $\prec$ fails to be a strict total order (a complete strict relation without
cyclic triples is transitive). A tie changes at one gap per strand and a site is a candidate only where its own ties
change, so the usage is bounded. In the limit, by (g) every tie of $\mathcal D$ among the roles lies on a cluster strictly
between $P$ and $P'$, next to the index of $x$, together with the other tie next to that index, and no third tie of
that cluster is in $\mathcal D$; so maximal sets in $\mathcal D$ have two elements, and the candidates are the sites $z$ of the clusters
$P_z$ strictly between $P$ and $P'$ at the index of $x$, one for each cluster. The own ties of $z$ change on $T$ at the
gap and on $T(z)$ inside the segment of $z$, in the order of the configurations on both strands; so (R2) orients $T(z)$
in the direction of progression. For candidates $z\ne z'$ the tie $c_{z'}$ jumps against $z$, so it changes on
$T(z)$, its first value there is $\bar A^0(z,c_{z'})$ by bracketing, and $z\prec z'$ holds exactly when the readings
of $z$ take the value $\bar A^0$ on $c_{z'}$, that is, when $P_z\lhd P_{z'}$. Hence $\prec$ is $\lhd$ on the
candidates among the roles, a contradiction.

So, with boundedly many exceptions, the proposal $\hat\ell$ of $\ell$ is defined, and in every limit whose
configurations contain the sites of $\ell$, of its facing reading and of $\hat\ell$, $\hat\ell$ is the first reading of the site $\hat x$ at the index of $x$ on the
$\lhd$-least cluster $\hat P$ among $P'$ and the clusters of the candidates. Moreover $\hat P$ is the successor of $P$
in its class: a cluster $P^*$ of that class with $P\lhd P^*\lhd\hat P$ would lie between $P$ and $P'$, so by the
converse in (g) its site at the index of $x$ would be a candidate preceding $\hat x$.

(C2) A reading of a site $j$ can be proposed only by its facing reading and, with $j$ as a candidate, by a reading
next to an outer gap at which both own ties of $j$ change; a tie changes at most once on each strand, so there is at
most one such gap per strand, and the reading is proposed by at most $2k_1+1$ readings. Let $k_{\mathrm u}$ be the bound
obtained for (C1). Readings whose proposal is one of the at most $k_{\mathrm u}$ readings with undefined proposal
are therefore at most $(2k_1+1)k_{\mathrm u}$ in number, so it suffices to bound those $\ell$ for which the proposal of $\hat\ell$
is defined and differs from $\ell$. Suppose unboundedly many readings $\ell$ have a defined proposal $\hat\ell$ whose proposal is
defined and differs from $\ell$; take configurations consisting of the sites of $\ell$, $\hat\ell$, their facing readings, and the proposal of
$\hat\ell$. In the limit $\hat\ell$ is the first reading of $\hat x\in\hat P$, the successor of $P$. By the same
statement with the order of the configurations reversed, the proposal of the first reading $\hat\ell$ is the last
reading of the site at the index of $\hat x$ on the predecessor of $\hat P$ in its class, which is $P$; so it is
the last reading of $x$, that is $\ell$, a contradiction.

(C3) Suppose unboundedly many pairs $\{(i,a),(i+1,a)\}$ of readings in mutual pairs fail; take the sites $i,i+1$, their
mates, and the sites of the facing readings of all four readings. In the limit $i$ and $i+1$ are consecutive sites $x,x^+$ of one cluster $P$, at
indices $l$ and $l+2$. By (f) the readings $(i,a)$ and $(i+1,a)$ are both first or both last readings, say
last. Their mates are the first readings of the sites at the indices $l$ and $l+2$ of the successor of $P$,
which are consecutive sites, and both first readings have the same bit by (f). So the pair is mapped to a pair
$\{(j,b),(j+1,b)\}$, a contradiction.

(C4) Suppose the sums $s_\pi$ over mutual pairs $\pi$ take $N\to\infty$ distinct values. Choose representatives
$\pi_1,\dots,\pi_N$ with distinct sums and select pairs as follows: in the current set of representatives choose a tie
$y$ on which the sums are not all equal, select one representative from the smaller side and its tie $y$, and keep the
larger side. This selects at least $\log_2N$ pairs $\pi$ with ties $y_\pi$, distinct since each tie separates sums that agree
at all earlier ties, such that every pair selected later
has at $y_\pi$ a sum different from $s_\pi(y_\pi)$. List the selected pairs in the reverse order of selection,
with configurations consisting of the two sites of $\pi$, the tie $y_\pi$, and the sites of the facing readings of
the two readings; every site lies in at most two mutual pairs, so the usage is bounded. Here we keep the order of the
list. In the limit, by the description of proposals after (C1), applied to the list or to its reverse, one reading of
$\pi$ is the last reading of a site role $x$ on a cluster $P$ and the other is the first reading of the site role
$\hat x$ at the index of $x$ on the successor $\hat P$ of $P$ in its class, and $y_\pi$ is a tie role
$\eta$. Within a configuration the sum at $\eta$ is $s(\eta)=M(x,\eta)+M(\hat x,\eta)$ with the entries of
these readings, while for every earlier configuration it is $\bar A^0(x,\eta)+\bar A^0(\hat x,\eta)$; by the choice of
the order these differ. We show that they agree. If $\eta$ jumps against neither site, it is no own tie of them by
(a), so both entries are cross values by \cref{lem:diskapp:blocks}(1), and $\bar A^0=\bar A^1$ there. Otherwise $\eta$
lies on a cluster of the class at index $l\pm1$, where $l$ is the index of $x$ and $\hat x$, and jumps against
both, so $\bar A^0(x,\eta)+\bar A^0(\hat x,\eta)=\bar A^1(x,\eta)+\bar A^1(\hat x,\eta)$. If $\eta\in P$, the last
reading of $x$ gives $\bar A^1$ by (f) and $\hat x$ gives $\bar A^1$ since the arcs point from $\hat P$ to $P$; if
$\eta\in\hat P$, both give $\bar A^0$ in the same way; if $\eta$ lies on a cluster $P^*\lhd P$ both give $\bar A^1$,
and if $\hat P\lhd P^*$ both give $\bar A^0$; no cluster lies strictly between $P$ and $\hat P$. In all cases
$s(\eta)$ equals the sum for earlier configurations, a contradiction.
\end{proof}

\subsection{Conventions for binary charts}\label{sec:diskapp:conv}

The next subsections prove, in this order, \cref{lem:amalgam:laminar}, \cref{lem:amalgam:sample},
\cref{lem:amalgam:swap}, \cref{thm:amalgam:tests}, \cref{lem:amalgam:cylinder} and \cref{prop:amalgam:transport}.
Matrices are binary and ranks are taken over $\F_2$ unless an integer
matrix is meant. Rows and columns are finite sets of elements, and $\abs x$ is the weight of a vector $x$.

\emph{Approximating spaces.} For a binary matrix $A$ and $k\ge0$, $\spd(A)\le k$ holds if and only if there is a space
$X$ of dimension at most $k$ such that every row of $A$ is within Hamming distance two of an element of $X$. Indeed,
if $A'$ has row weights at most two and $\rank(A-A')\le k$, the row space of $A-A'$ is such a space; conversely,
subtracting from every row an element of $X$ within distance two gives a matrix with row weights at most two. We call
$X$ an \emph{approximating space} and the chosen elements \emph{approximants}. Restricting a matrix to some of its
rows or columns does not increase $\spd$ or $\lmd$, since row weights and laminarity survive restriction.

\emph{Rank costs.} A change of a matrix that is supported on $b$ rows, or on $b$ columns, has rank at most $b$; so does
a change whose rows, or whose columns, take at most $b$ distinct values. A binary matrix of rank $r$ has at most $2^r$
distinct rows and at most $2^r$ distinct columns.

\emph{Forbidden sequences.} We write a forbidden sequence of length $h$ in a matrix $A$ as copies $i=1,\dots,h$, copy
$i$ having the ordered pair of rows $(r_i^1,r_i^2)$ (its \emph{roles}) and the ordered triple of columns
$(c_i^1,c_i^2,c_i^3)$ (its \emph{slots}). For copies $i,j$ let $A\langle i,j\rangle$ be the $2\times3$ block on the rows
of copy $i$ and the columns of copy $j$, in these orders. Then $A\langle i,j\rangle$ is a fixed block $B_0$ for $i=j$
(the \emph{diagonal} block), a fixed block $B_+$ for $i<j$ (the \emph{upper} block) and a fixed block $B_-$ for $i>j$
(the \emph{lower} block), and the columns of $B_0-B_+$ are $10$, $01$, and $11$ in some order. Any subfamily of at least
two of the copies, in the same order, is again a forbidden sequence; in particular, a matrix with no forbidden sequence
of length $h$ has none of any larger length.

We use the following ordered form of Ramsey's theorem for pairs \cite{Ramsey}; we include the short proof.

\begin{lemma}[Thinning]\label{lem:diskapp:thin}
For all integers $a,b,m\ge1$ the following holds with $N(a,b,m)=a(b+1)^{bm}$. Let $x_1,\dots,x_N$ be a sequence with
$N\ge N(a,b,m)$, let every term have one of $a$ colors, and let every pair $(x_i,x_j)$ with $i<j$ have one of $b$
colors. Then there are $i_1<\dots<i_m$ such that all $x_{i_l}$ have one color and all pairs $(x_{i_l},x_{i_{l'}})$ with
$l<l'$ have one color.
\end{lemma}

\begin{proof}
Keep the at least $(b+1)^{bm}$ terms of the most frequent color. Let $y_1$ be the first kept term, and keep, among the
later kept terms, a largest set whose pairs with $y_1$ have one color; let $y_2$ be its first term, and repeat. If $M$
terms remain before a step, at least $(M-1)/b$ remain after it, so starting from $(b+1)^{L}$ terms we obtain
$y_1,\dots,y_L$, where $L=b(m-1)+1$. The color of a pair $(y_l,y_{l'})$ with $l<l'$ depends only on $l$. Some color
is attained for at least $m-1$ indices $l<L$; these terms followed by $y_L$ are as required.
\end{proof}

\subsection{Forbidden sequences and laminar supports}\label{sec:diskapp:laminar}

Two rows $f,g$ are \emph{compatible} on a set $X$ of columns if the pairs $(f(x),g(x))$, $x\in X$, do not take all four
values, and a family of rows is compatible on $X$ if every two of its rows are. If a family is compatible on a
nonempty set $X$ and $x_0\in X$, complementing on $X$ every row of the family that is $1$ at $x_0$ gives laminar
supports within $X$: every pair then takes the value $00$ at $x_0$, so it misses one of $11$, $10$, $01$, which means
that the two supports are disjoint or nested. Complementing a set of rows on $X$ is a change of rank at most one.
Conversely, rows with laminar supports are compatible.

The first lemma is the finite statement behind \cref{lem:amalgam:sample}.

\begin{lemma}[Three copies]\label{lem:diskapp:three}
Let $A$ be a $6\times9$ binary matrix whose rows and columns are those of a forbidden sequence of length three. Then the
row supports of $A$ are not laminar.
\end{lemma}

\begin{proof}
Two row supports \emph{cross} if they meet and neither contains the other, that is, if the two rows take the values
$11$, $10$ and $01$ on some columns; the supports are laminar exactly when no two cross. Permuting the slots in the
same way in every copy does not change whether two supports cross, so we may assume that $B_0-B_+$ has the columns
$10$, $11$, $01$ in this order. Let $a,c\in\F_2^3$ be the rows of roles $1$ and $2$ of $B_+$, and write $x_i^\rho$ for
the row of role $\rho$ of copy $i$. On the slots of a copy $j>i$ the rows $x_i^1,x_i^2$ read $a$ and $c$, and on the
slots of copy $i$ they read $a+(1,1,0)$ and $c+(0,1,1)$. We show that one of the pairs $P_1=(x_1^1,x_1^2)$,
$P_2=(x_1^1,x_2^2)$ and $P_3=(x_1^2,x_2^1)$ crosses. On slot $k$ they take the following values, where $[\,\cdot\,]$ is
one if the condition holds and zero otherwise:
\begin{itemize}
  \item $P_1$: $(a_k,c_k)$ on copy~$2$ and $(a_k+[k\le2],\,c_k+[k\ge2])$ on copy~$1$;
  \item $P_2$: $(a_k,c_k)$ on copy~$3$ and $(a_k,\,c_k+[k\ge2])$ on copy~$2$;
  \item $P_3$: $(c_k,a_k)$ on copy~$3$ and $(c_k,\,a_k+[k\le2])$ on copy~$2$.
\end{itemize}
Suppose first $a_2=1$. At slot~$2$, $P_2$ takes $10$ and $11$, and if $a_3=0$ it takes $01$ at slot~$3$; so let $a_3=1$.
At slot~$3$, $P_1$ takes $10$ and $11$; it takes $01$ at slot~$2$ if $c_2=0$ and at slot~$1$ if $c_1=1$; so let $c_1=0$
and $c_2=1$. Then $P_3$ takes $11$ and $10$ at slot~$2$ and $01$ at slot~$1$. Suppose next $a_2=0$ and $c_2=1$. At
slot~$2$, $P_3$ takes $10$ and $11$, and if $c_1=0$ it takes $01$ at slot~$1$; if $c_1=1$, then $P_1$ takes $01$ and
$11$ at slot~$1$ and $10$ at slot~$2$. Suppose finally $a_2=c_2=0$; then $P_1$ takes $11$ at slot~$2$. If $a_3=1$, $P_2$
takes $01$ at slot~$2$ and $10$, $11$ at slot~$3$. If $a_3=0$, $P_1$ takes $01$ at slot~$3$, and $10$ at slot~$1$ if
$c_1=0$; if $c_1=1$, $P_3$ takes $01$ at slot~$2$ and $10$, $11$ at slot~$1$. In every case two supports cross.
\end{proof}

\begin{proof}[Proof of \cref{lem:amalgam:laminar}]
Fix $h$ and suppose that no $c_h$ works. Then for every $j\ge1$ there is a matrix $A_j$ with $\lmd(A_j)>j$ such that,
for every $\rho\le j$, no matrix of the same size within rank $\rho$ of $A_j$ has a forbidden sequence of length
$h(\rho)$. We show that $\lmd(A_j)$ is bounded independently of $j$, which is a contradiction. Below,
\emph{bounded} means bounded in terms of $h$ alone; every bound is fixed before the next one, and $j$ is taken
larger than all of them, so that the hypothesis applies to every matrix within a bounded rank of $A_j$.

\emph{Step 1: compatible cells.} Start with the partition of the columns into one \emph{cell}. While two rows $f,g$
take all four values on some cell $X$, choose columns $x^{00},x^{01},x^{10},x^{11}\in X$ on which $(f,g)$ takes these
values, call $(f,g;x^{00},x^{01},x^{10},x^{11})$ a \emph{step}, make each of the four columns a cell of its
own, and refine every cell, including the rest of $X$, by the values of $f$ and $g$. After the step, $f$ and $g$ are constant on every cell, and
a row constant on a cell takes at most two values together with any other row there; so the rows of different steps
are distinct, and so are their columns.

Suppose that there are $N_1=N(1,2^{16},h(0))$ steps. Color a pair of steps $\sigma<\sigma'$ by the two $2\times4$
blocks of $A_j$ on the rows of $\sigma$ and the columns of $\sigma'$, and on the rows of $\sigma'$ and the columns of
$\sigma$. By \cref{lem:diskapp:thin} there are $h(0)$ steps on which both blocks are constant, say $B_+$ and
$B_-$. The four columns of a later step lie in one cell of the refinement made at an earlier step, on which
the rows of the earlier step are constant; so the four columns of $B_+$ are one vector $u\in\F_2^2$. The
diagonal block of a step has the columns $00,01,10,11$, so subtracting $B_+$ from it gives the columns $u+00$,
$u+01$, $u+10$, $u+11$, again the four values. In every step choose the three columns at which the diagonal block minus
$B_+$ takes the values $10$, $01$, $11$; they are the same three positions in every step. With the two rows of
each step these columns form a forbidden sequence of length $h(0)$ in $A_j$, which is excluded. Hence there are fewer
than $N_1$ steps, and the columns are partitioned into at most $q=4^{N_1}+4N_1$ cells, each compatible.

\emph{Step 2: merging two cells.} We show by induction on $l\le q-1$ that there is a bounded $\rho_l$ and, for large
$j$, a matrix $A_j^{(l)}$ within rank $\rho_l$ of $A_j$ whose columns are partitioned into at most $q-l$ cells that are
compatible for its rows; $\rho_0=0$. Given $l$, let $M=A_j^{(l)}$; if it has only one cell, put $A_j^{(l+1)}=M$.
Otherwise let $X_1,X_2$ be two of its cells and $X=X_1\cup X_2$. We construct a matrix $M''$ that agrees with $M$
outside the columns $X$, lies within bounded rank of $M$, and whose rows are compatible on $X$. Merging $X_1$ and $X_2$
then gives $A_j^{(l+1)}=M''$.

\emph{(a) Parts and activity.} We keep a partition of $X$ into \emph{parts}, starting with $\{X_1,X_2\}$ and refined by
values of rows; some rows and columns are \emph{removed} along the way. A row is \emph{active} on a part if it is not
constant there. Each row is active on at most one part inside $X_1$: two parts inside $X_1$ were separated by the
values of some row $g$, and a row $f$ active on both would take all four values with $g$ on $X_1$. Likewise inside
$X_2$. A \emph{flip assignment} for a family of rows chooses for each row $f$ and each part $P$ a bit $\mathrm{fl}(f,P)$
and complements $f$ on $P$ when it is one. The family \emph{admits compatible flips} if some flip assignment makes it
compatible on the union of the parts. Whether two rows are compatible on the union of two parts $P,P'$ depends only
on their \emph{relative flips} $\mathrm{fl}(f,P)+\mathrm{fl}(f,P')$, because flipping a row on both parts translates all
values of the pair by the same vector.

\emph{(b) Refinement.} While some family $Q$ of at most four rows that are not removed admits no compatible flips,
choose such a $Q$. In every part on which some row of $Q$ is active, choose one column of each value that the rows of
$Q$ take there; let $S$ be the chosen columns, at most $8\cdot2^4$ since each row is active on at most two parts.
Remove the rows $Q$ and the columns $S$, and refine every part by the values of the rows of $Q$. No flip assignment
makes $Q$ compatible on $S$. Indeed, some part is active for $Q$, since otherwise flipping every row to zero on every
part would make $Q$ compatible; so $S$ is not empty. Given flips making $Q$ compatible on $S$, extend them to the
inactive parts, on each of which $Q$ takes a single value, so that this value becomes one of the values taken on $S$.
On an active part every column has the value of a chosen column. The set of values of $Q$ on the union of the parts
is then that on $S$, so $Q$ would admit compatible flips.

Suppose that there are $N_2$ refinement steps, $N_2$ large in terms of $\rho_l$. Order $Q$ and $S$ in each step, with
the columns of $S$ grouped by their part, and use \cref{lem:diskapp:thin} to find $h(\rho_l)$ steps with the same
number of rows, the same group sizes, the same diagonal block $M[Q,S]$, and the same blocks $M[Q_\sigma,S_{\sigma'}]$
and $M[Q_{\sigma'},S_\sigma]$ for $\sigma<\sigma'$. The rows of $Q_\sigma$ are constant on every part refined after
step $\sigma$, so the upper block $B_+=M[Q_\sigma,S_{\sigma'}]$ is constant on each group of columns of every
row. Subtracting $B_+$ from the diagonal block therefore applies a flip assignment on $S$, and some two rows of
$Q$ take all four values in the result. Choose, in the same positions in every step, these two rows and three columns
at which the diagonal block minus $B_+$ takes the values $10$, $01$, $11$. Since removed rows and columns are not
used again, this is a forbidden sequence of length $h(\rho_l)$ in $M$, which is excluded. So there are fewer than $N_2$
steps; afterwards the number of parts is bounded, boundedly many rows and columns are removed, and every family of at
most four remaining rows admits compatible flips.

\emph{(c) Links.} The \emph{split} of a row on a part where it is active is the partition of the part by the row's
values. Parts $P\subseteq X_1$ and $P'\subseteq X_2$ are \emph{linked} if three remaining rows active on both have
pairwise distinct splits on $P$ and pairwise distinct splits on $P'$. For linked parts let the \emph{group} $C_{PP'}$
be the set of all remaining rows active on both; groups are pairwise disjoint, since a row is active on at most two
parts. For unlinked parts with a common active row choose a maximal list of at most two rows active on both, with
pairwise distinct splits on each part. By maximality every row active on both has, on $P$ or on $P'$, the split of a
listed row; it will be \emph{erased} on that part and is \emph{private} at the other one. A row active on exactly one
part is private there; a row active on no part is \emph{inactive}.

\emph{(d) Linked parts admit compatible flips for all rows.} Let $P,P'$ be linked by $g_1,g_2,g_3$. For every remaining
row $f$ choose $g_f\in\{g_1,g_2,g_3\}$, different from $f$, whose split differs from that of $f$ on each of $P,P'$ on
which $f$ is active; at most one of $g_1,g_2,g_3$ shares the split of $f$ on each part. We claim that the relative flip
of $f$ on $P,P'$ has one and the same value $\nu(f)$ under every flip assignment for which $f$ and $g_f$ are compatible
on $P\cup P'$; such assignments exist because $\{f,g_f\}$ admits compatible flips. If $f$ is active on both parts, the
pair $(f,g_f)$ takes at least three values on each part (two nonconstant rows with different splits) and hence exactly
three; compatibility means that the missing values on $P$ and on $P'$ agree after flipping, which fixes the relative
flips of both rows. If $f$ is active on $P$ only, with constant value $b$ on $P'$, then $g_f$ takes both values on $P'$,
and compatibility means that the flipped value of $f$ on $P'$ differs from the first coordinate of the missing value on
$P$. If $f$ is active on neither part, compatibility means that the flipped constants of $f$ on $P$ and $P'$ agree. Now
flip every row $f$ on $P$ by $\nu(f)$ and not on $P'$. For any rows $f,f'$ the family $\{f,f',g_f,g_{f'}\}$ admits
compatible flips, and in such an assignment the relative flips of $f$ and $f'$ are $\nu(f)$ and $\nu(f')$; since
compatibility of $f$ and $f'$ depends only on these, they are compatible under our assignment.

\emph{(e) Zones.} Fix a part $P$, say $P\subseteq X_1$. The groups at $P$ are those $C_{PP'}$ with $P'$ linked to $P$,
and the \emph{pattern} of a column $x\in P$ on a group is the vector of values of the group's rows at $x$. Let
$C=C_{PP'}$ and $C'=C_{PP''}$ be two groups at $P$. We claim that there are no three columns $x_1,x_2,x_3\in P$ with
pairwise distinct patterns on $C$ and pairwise distinct patterns on $C'$. On three columns every row is constant or
isolates one column; distinct patterns on $C$ require rows of $C$ isolating at least two of the three columns, and the
same holds for $C'$. So some column, say $x_1$, is isolated by some $g\in C$ and some $f\in C'$, and there are $g'\in C$
and $f'\in C'$ isolating columns other than $x_1$. Take compatible flips for $f,g,f',g'$, complemented on all parts so
that $f$ and $g$ read $1,0,0$ on $x_1,x_2,x_3$. The row $f$ is active on $P''$, hence constant on $P'$; there $g'$ takes
both values, and $g'$ also takes both values on $\{x_2,x_3\}$, where $f$ is zero; so $f$ is zero on $P'$. Likewise $g$
is zero on $P''$. Then $(f,g)$ takes $11$ at $x_1$, $00$ at $x_2$, $01$ on $P'$, and $10$ on $P''$, a contradiction.

For each pair of groups $C,C'$ at $P$ choose a maximal list of columns of $P$ with pairwise distinct patterns on $C$ and
on $C'$, so at most two columns, and call their patterns on $C$ and on $C'$ \emph{special}. By maximality a column of
$P$ has a nonspecial pattern on at most one group at $P$. The \emph{zone} of a group $C$ in $P$ is the set of columns of
$P$ with a nonspecial pattern on $C$; the remaining columns of $P$ form its \emph{free zone}. The zones partition $P$,
and the number of special patterns on a group is bounded.

\emph{(f) A private row varies in at most one zone.} Let $f$ be private at $P$. For every group $C=C_{PP'}$ at $P$ the
row $f$ is constant on $P'$, since otherwise it would belong to $C$. For $k\in C$, in compatible flips for $f,k$ the
flipped row $f$ has a constant value $b$ on $P'$ while $k$ takes both values there, so $k$ is constant on the columns of
$P$ where the flipped $f$ is $b+1$, that is, on one of the two classes $\{f=0\}$, $\{f=1\}$ of $P$. Applying this to
compatible flips for $f,k,k'$ shows that any two rows of $C$ are constant on a common class; hence all rows of $C$ are
constant on one class $Z_C$, and the pattern on $C$ is constant on $Z_C$. If $f$ takes both values in the zone of $C$,
this zone meets $Z_C$, so the pattern on $Z_C$ is nonspecial and $Z_C$ lies in the zone of $C$. If $f$ took both values
in two zones, at least one of them the zone of a group $C$, then $Z_C$ would lie in the zone of $C$, the other zone
would lie in the other class of $f$, and $f$ would be constant on it; this is impossible.

\emph{(g) The new matrix.} The \emph{arrays} are the following. For each linked pair $P,P'$, the columns of the zones of
$C_{PP'}$ in $P$ and in $P'$, with the rows of $C_{PP'}$ and the private rows at $P$ or $P'$ that take both values in
these zones. For each part $P$, its free zone with the private rows at $P$ that take both values there. Arrays have
pairwise disjoint rows and pairwise disjoint columns. Let $M'$ agree with $M$ on every array and outside the columns
$X$, and vanish on the other entries in the columns $X$. The change $M'-M$ has bounded rank: removed rows and columns
are boundedly many; inactive rows are constant on every part; a group row is constant on parts other than its two, and
outside its zones it takes boundedly many patterns on its group; a private row at $P$ is constant on each zone of $P$
other than its own, constant on parts other than $P$, except on the part where it is erased, where it agrees with or
complements one of at most two listed rows. Each array admits compatible flips: a linked array by restriction of (d),
and a free-zone array because it lies inside one of the compatible cells $X_1,X_2$. Applying these flips and then
complementing, in every array with at least one column, the rows that are one at a fixed column of the array gives a
matrix $M''$ with $\rank(M''-M')$ bounded by the number of parts and arrays. In $M''$ the supports of rows of one array
are laminar, and rows of different arrays have disjoint supports in $X$; so the rows of $M''$ are compatible on $X$.

\emph{Step 3: conclusion.} After $q-1$ merges, all columns form one cell that is compatible for $A_j^{(q-1)}$.
Complementing the rows that are one at a fixed column gives laminar supports at a further cost of one, so
$\lmd(A_j)\le\rho_{q-1}+1$, which is bounded. This contradicts $\lmd(A_j)>j$ for large $j$.
\end{proof}

\subsection{From samples to the whole chart}\label{sec:diskapp:sample}

We first show that a large value of $\spd$ is witnessed by a bounded submatrix; the lemma is also used in
\cref{sec:diskapp:swap}.

\begin{lemma}[Bounded witnesses]\label{lem:diskapp:witness}
For every $k\ge0$ there is $q_0(k)$ such that every binary matrix $A$ with $\spd(A)>k$ has a submatrix with at most
$q_0(k)$ rows and at most $q_0(k)$ columns whose value of $\spd$ is also greater than $k$.
\end{lemma}

\begin{proof}
In this proof \emph{bounded} means bounded in terms of $k$. We first bound the rows. Choose a maximal family of rows of
$A$ with pairwise distances at least five, the \emph{references}. If there are more than $2^k$ of them, keep $2^k+1$: an
approximating space of dimension at most $k$ has at most $2^k$ elements, so two of these rows would share an
approximant, which is impossible at distance five. So assume that there are at most $2^k$ references; by maximality
every row is within distance four of one. If the rows of some set $Q$ have an approximating space $X$ of dimension at
most $k$, then $X$ can be replaced by the span of the approximants of the rows of $Q$, which has a basis consisting of
approximants, each within distance six of a reference; padded by zero vectors, this basis gives $k$ \emph{generators}.

For each of the at most $(2^k+1)^k$ choices of $k$ generators among the references and zero, run the following search.
The current generators start as the chosen ones, and some columns are \emph{fixed}. Since $\spd(A)>k$, some row $x$ of $A$
is at distance at least three from every combination of the current generators; \emph{list} it. For each of the $2^k$
combinations choose three columns where it differs from $x$, at most $3\cdot2^k$ columns in all. For each of these columns
that is not fixed and each of the $2^k$ values in $\F_2^k$, branch: fix the column and set the generators there to that
value. Stop a branch after listing a row at depth $6k$, or when no branch exists. The search tree for one choice has at
most $\sum_{j\le6k}(3\cdot4^k)^j$ nodes, so the set $Q_0$ of all listed rows is bounded.

The rows $Q_0$ have no approximating space of dimension at most $k$. Otherwise take generators $g_1^*,\dots,g_k^*$ for
them as above, each within distance six of a chosen reference or zero, and follow the search from that choice, always
branching to the values of the $g^*$. Then the current generators agree with the $g^*$ on the fixed columns and with the
starting ones elsewhere. At each node the listed row $x$ is within distance two of some combination of the $g^*$, and
at distance at least three from the same combination of the current generators; so the $g^*$ differ from the current
generators at one of the three chosen columns of that combination, which is therefore not fixed, and the search can branch
there. Every branch fixes a new column on which the $g^*$ differ from the starting generators, and there are at most
$6k$ such columns; but the search reaches depth $6k$ and lists a row there, which needs a further one. This is a
contradiction.

Finally we bound the columns. Let $Q$ be the bounded set of rows found, of size $m$. Among the columns of $A[Q,\,\cdot\,]$ with
a given value in $\F_2^Q$, keep $2m+1$ of them, or all if there are fewer; let $Z$ be the kept columns. Suppose that
$A[Q,Z]$ has an approximating space $X$ of dimension at most $k$, with approximants $e_x$, $x\in Q$. The approximants
disagree with their rows at most $2m$ times in all, so for every value with $2m+1$ kept columns one kept column $z$ of that
value carries no disagreement. Extend each vector of $X$ to all columns by copying its entry at $z$ to the deleted columns
of the same value. This is a linear map, so the extended space has dimension at most $k$, and the extended approximants
agree with their rows on the deleted columns; so $\spd(A[Q,\,\cdot\,])\le k$, a contradiction. Hence $\spd(A[Q,Z])>k$, and
$\abs Z\le2^m(2m+1)$.
\end{proof}

\begin{proof}[Proof of \cref{lem:amalgam:sample}]
For each of the quantities $\spd(\cycd P)$ and $\lmd(P)$ we show that if it exceeds a bound depending only on $c$,
then a set of boundedly many columns of $P$ forces the corresponding quantity for $P_J$ above $c$ for every $J$
containing this set. Two consecutive columns of $P$ stay consecutive in $P_J$ whenever both belong to $J$, so every
column of $\cycd P$ whose two ends lie in $J$ is a column of
$\cycd P_J$; and $\spd$ and $\lmd$ do not increase on restriction to some of the columns.

\emph{Differences.} If $\spd(\cycd P)>c$, \cref{lem:diskapp:witness} gives a submatrix of $\cycd P$ whose value of
$\spd$ exceeds $c$ and whose set $S$ of columns has at most $q_0(c)$ elements; so $\spd(\cycd P[\,\cdot\,,S])>c$. Let
the \emph{difference witness} $J_{\mathrm{dif}}$ consist of the two ends in $P$ of the columns in $S$. It has at most
$2q_0(c)$ columns, and $\spd(\cycd P_J)>c$ for every $J\supseteq J_{\mathrm{dif}}$, since the columns in $S$ are then
columns of $\cycd P_J$.

\emph{Laminar supports.} Apply \cref{lem:amalgam:laminar} with $h(r)=3\cdot2^{5(r+c)}$, giving $c_h$. If $\lmd(P)>c_h$,
then for some $r\le c_h$ a matrix $P'$ within rank $r$ of $P$ has a forbidden sequence of length $h(r)$; let the
\emph{laminar witness} $J_{\mathrm{lam}}$ be the set of its $3h(r)\le3h(c_h)$ columns. Suppose that $J\supseteq
J_{\mathrm{lam}}$ and $\lmd(P_J)\le c$. Restricting a laminar matrix within rank $c$ of $P_J$ to the witness gives a
laminar matrix $A_1$ on these columns within rank $r+c$ of $P'$ restricted there. Let $X=A_1-P'$ on the witness, of rank
$d\le r+c$. Fix $d$ columns of $X$ forming a basis of its column space: every column of $X$ is one of the $2^d$
combinations of them, and every row of $X$ is determined by its $d$ entries there. For a copy $i$ of the sequence, with
row pair $I_i$ and column triple $J_i$, the \emph{signature} of $i$ is the pair consisting of the two rows
$X[I_i,\,\cdot\,]$ and the three columns $X[\,\cdot\,,J_i]$; there are at most $2^{5d}\le2^{5(r+c)}$ signatures, so
three copies have the same signature. For any two of them $i,j$, possibly equal, and the first of them $k$,
\[
  X[I_i,J_j]=X[I_k,J_j]=X[I_k,J_k],
\]
by the equality of the rows in the signatures and then of the columns. So the same $2\times3$ block is added in all nine
places, and $A_1$ restricted to the rows and columns of these three copies is a forbidden sequence of length three with
laminar row supports, against \cref{lem:diskapp:three}. Hence $\lmd(P_J)>c$.

\emph{Conclusion.} Let $c'=\max(c,c_h)$ and $m_0=2q_0(c)+3h(c_h)$, and let $m\ge m_0$. If $\spd(\cycd P)>c'$, the
set $J_{\mathrm{dif}}$ exists; padding it to $m$ columns gives an $m$-element $J$ with $\spd(\cycd P_J)>c$, which proves
part~1. If $\spd(\cycd P)>c'$ and $\lmd(P)>c'$, the set $J_{\mathrm{dif}}\cup J_{\mathrm{lam}}$, padded to $m$ columns,
gives $J$ with $\spd(\cycd P_J)>c$ and $\lmd(P_J)>c$, which proves part~2.
\end{proof}

\subsection{A uniform alternative over all bases}\label{sec:diskapp:swap}

In this subsection \emph{bounded} means bounded in terms of $k$.

We use two properties of changes of basis. Let $\mathcal R^I=\mathcal R_I^{-1}\mathcal R$, so that
$\mathcal R^I[\,\cdot\,,I]$ is the identity and $A^{I'}=\mathcal R^I[\,\cdot\,,I']^{-1}A^I$ for every basis $I'$, the rows
of the right side being indexed by $I'$ in the order of its columns. If $F'\subseteq I$ and $J'\subseteq I'$ are the removed
and the added elements of $I'=(I\setminus F')\cup J'$, then
\begin{equation}\label{eq:diskapp:pivot}
  \mathcal R^I[\,\cdot\,,I']=\begin{pmatrix}\Id&\mathcal R^I[I\setminus F',J']\\0&\mathcal R^I[F',J']\end{pmatrix},\qquad
  \mathcal R^I[\,\cdot\,,I']^{-1}=\begin{pmatrix}\Id&\mathcal R^I[I\setminus F',J']\,\mathcal R^I[F',J']^{-1}\\
  0&\mathcal R^I[F',J']^{-1}\end{pmatrix}
\end{equation}
in the row order $I\setminus F'$, $F'$ and the column order $I\setminus F'$, $J'$. So $I'$ is a basis exactly when
$\mathcal R^I[F',J']$ is nonsingular; the rows of $A^{I'}$ at $I\setminus F'$ are those of $A^I$ plus combinations of
its rows at $F'$, and the rows at $J'$ are combinations of its rows at $F'$.

\begin{proof}[Proof of \cref{lem:amalgam:swap}]
\emph{Part 1: setup.} Let $A=A^I$ and $F=I\setminus I_0$, and assume $F\ne\emptyset$. Let
$C=\mathcal R^I[F,I_0\setminus I]$. By \eqref{eq:diskapp:pivot} for $I'=I_0$, the matrix $C$ is square and nonsingular.
If $F'\subseteq F$ and $J'\subseteq I_0\setminus I$ index a nonempty nonsingular submatrix of $C$, then
$I'=(I\setminus F')\cup J'$ is a basis with $I_0\cap I\subseteq I'\subseteq I_0\cup I$ and
$I'\ne I$, so $\spd(A^{I'})\le k$ by hypothesis; we say that $I'$ \emph{undoes} $F'$. For a single entry
$C[f,g]=1$, the rows of $A^{I'}$ are those of $A$ plus multiples of the row $f$, with the row $g$ in place of the row
$f$ equal to it; so after matching $g$ with $f$ the two matrices differ by rank at most one, and $\spd(A)\le k+1$.

Suppose that $\rank A[F,\,\cdot\,]$ is larger than a bound $N$, which will be fixed large in terms of $k$. By
\cref{lem:diskapp:witness} there are sets $Q$ of rows and $Q'$ of columns of $A$, both of size at most $q_0(k)$, with
$\spd(A[Q,Q'])>k$.

\emph{Selected rows.} We select many rows of $A$ in $F\setminus Q$ of the form $x_0+\chi_{P_i}$, where $x_0$ is a common
vector and the sets $P_i$ are pairwise disjoint, disjoint from $Q'$, and of one common size $p\in\{1,2\}$. The rows of $F$
include at least $N$ distinct ones. Fix an approximating space of dimension at most $k+1$ for $A$; at most $2^{k+1}$
approximants occur, so many distinct rows of $F\setminus Q$ have a common approximant $x_0$, and their \emph{residuals}
(row minus $x_0$) are distinct of weight at most two. At most one residual is empty. If many residuals have weight two,
take a maximal family of pairwise disjoint ones. If it is short, its at most twice as many elements meet every
residual of weight two, so one element $v$ lies in many residuals, and replacing $x_0$ by $x_0+\chi_{\{v\}}$ turns these
into distinct singletons. Distinct singletons are disjoint. Discard the sets meeting $Q'$, at most $\abs{Q'}$, and in the
case $p=1$ keep only sets $P_i=\{x_i\}$ for which the bit of $x_0$ at $x_i$ and the column $A[Q,x_i]$ are the same for all
$i$. The number $M$ of selected rows still tends to infinity with $N$, at a rate depending only on $k$.

\emph{Undoing one or two exchanges.} Let $\mathcal L$ be the set of elements of the selected rows, and consider the
columns of $C[\mathcal L,\,\cdot\,]$; as rows of a nonsingular matrix, the rows of $C[\mathcal L,\,\cdot\,]$ are
distinct and nonzero. Suppose first that some nonzero column $g$ vanishes on at least a third of $\mathcal L$, and pivot
at an entry $C[i,g]=1$ with $i\in\mathcal L$: undo $\{i\}$. By \eqref{eq:diskapp:pivot}, every selected row $l\ne i$
with $C[l,g]=0$ is unchanged, so at least $M/3$ selected rows of $A^{I'}$ read $x'_0+\chi_{P_l}$ with $x'_0=x_0$.
Otherwise every nonzero column is one on more than two thirds of $\mathcal L$. If the supports of the nonzero columns
within $\mathcal L$ were totally ordered by inclusion, all rows in the smallest nonempty support would agree on every
column, and this support has more than one element; this is impossible. So there are nonzero columns $g,g'$ with
incomparable supports; take $i$ in the support of $g$ only and $j$ in that of $g'$ only, so that $C[\{i,j\},\{g,g'\}]$
is the identity, and undo $\{i,j\}$. By \eqref{eq:diskapp:pivot}, every selected row $l$ in both supports, of which
there are more than $M/3$, becomes $A_l+A_i+A_j$, that is, $x'_0+\chi_{P_l}$ with $x'_0=x_0+\chi_{P_i}+\chi_{P_j}$. In
both cases every row of $A^{I'}$ other than at the added elements is the corresponding row of $A$ plus a sum of some of
the \emph{pivot rows} $A_i$, respectively $A_i,A_j$.

\emph{The approximant of the unchanged rows.} Take an approximating space $X$ of dimension at most $k$ for $A^{I'}$.
For $M$ large, some $e\in X$ is the approximant of five of the rows $x'_0+\chi_{P_l}$ found above. Then $\abs{e+x'_0}\le2+p\le4$,
so one of these five disjoint sets $P_l$ misses the support of $e+x'_0$, and for it
$2\ge\abs{e+x'_0+\chi_{P_l}}=\abs{e+x'_0}+p$. Hence $\abs{e+x'_0}\le2-p$.

\emph{A projection.} Let $\mathcal K$ be the set of columns of $A$. We define a linear map $\psi\colon\F_2^{\mathcal K}\to\F_2^{Q'}$
that sends every unit vector to zero or to a unit vector, restricts to the identity on the rows $Q$ of
$A$ (that is, $\psi(A_q)=A[q,Q']$), and sends every pivot row to $\psi(e)$.
\begin{itemize}
  \item If $e$ and $x_0$ agree on $Q'$, let $\psi$ be the restriction to $Q'$. The pivot rows are $x_0+\chi_{P_i}$ with $P_i$
  outside $Q'$, so they map to $x_0|_{Q'}=e|_{Q'}$.
  \item Otherwise $p=1$, since for $p=2$ we have $e=x'_0$, which agrees with $x_0$ on $Q'$. So $e=x'_0+\chi_{\{z_0\}}$ for a
  column $z_0$, which lies in $Q'$ because $x'_0$ agrees with $x_0$ on $Q'$. Let $\psi$ be the restriction to $Q'$ plus
  the map sending the unit vector at the singleton of each pivot row to the unit vector at $z_0$, and in the one-pivot
  case also the unit vector at the singleton $x_{l_0}$ of one further selected row. These two extra coordinates carry
  equal bits in $x_0$ and in every row $A_q$, $q\in Q$, by the choice of the selected rows, so their contributions
  cancel there: $\psi(x_0)=x_0|_{Q'}$ and $\psi(A_q)=A[q,Q']$. Each pivot row maps to $x_0|_{Q'}+\chi_{\{z_0\}}$, and so
  does $e=x'_0+\chi_{\{z_0\}}$, because $\psi(x'_0)=\psi(x_0)$: in the two-pivot case the two extra terms of $x'_0$ have
  the same image.
\end{itemize}
\emph{Conclusion of part 1.} The rows $Q$ lie in $I'$, since the pivot rows are selected rows outside $Q$. Each row
$A^{I'}[q,\,\cdot\,]$, $q\in Q$, equals $A_q$ plus a sum of $j_q\in\{0,1,2\}$ pivot rows, and it is within distance
two of its approximant $e_q\in X$. Applying $\psi$, which does not increase weights, $A[q,Q']=\psi(A^{I'}[q,\,\cdot\,])+
j_q\psi(e)$ is within distance two of $\psi(e_q)+j_q\psi(e)\in\psi(X)$. So $\psi(X)$ is an approximating space of
dimension at most $k$ for $A[Q,Q']$, a contradiction. Hence $\rank A[F,\,\cdot\,]\le N=:\phi(k)$.

\emph{The interpolation clause.} Suppose that some basis has $\spd>k$, and among the bases $I$ with $\spd(A^I)>k$
choose one with $\abs{I\setminus I_0}$ least. A basis $I'\ne I$ with $I_0\cap I\subseteq I'\subseteq
I_0\cup I$ has $I'\setminus I_0\subsetneq I\setminus I_0$ (equality would give $I'\cap I_0=I\cap I_0$,
since $\abs{I'}=\abs{I}$, and so $I'=I$), so $\spd(A^{I'})\le k$, and part~1 gives
$\rank A^I[F,\,\cdot\,]\le\phi(k)$. By \eqref{eq:diskapp:pivot} for $I'=I_0$, the rows of $A^{I_0}$ at
$I_0\cap I$ are those of $A^I$ plus combinations of the rows at $F$, and the rows of both matrices at the
unmatched elements lie in the row space of $A^I[F,\,\cdot\,]$. So after matching the common elements and pairing the others
arbitrarily, $A^I$ and $A^{I_0}$ differ by a matrix with rows in this row space, of rank at most $\phi(k)$.

\emph{Part 2.} Cyclic differencing is multiplication on the right by a fixed matrix, so $\cycd
A^I=\mathcal R_I^{-1}\cycd Y$, and part~1 applies to $\cycd Y$ in place of $Y$. Suppose that some basis has $\spd(\cycd A^I)>k$, and
let $I_0$ be any basis. The interpolation clause gives a basis $I$ with $\spd(\cycd A^I)>k$ such that, after matching,
$\cycd A^I-\cycd A^{I_0}$ has rank at most $\phi(k)$. The kernel of cyclic differencing on row vectors consists of the
constant vectors, so $A^I-A^{I_0}$ has rank at most $\phi(k)+1$. At $I$ the alternative gives $\lmd(A^I)\le k$, hence
$\lmd(A^{I_0})\le k+\phi(k)+1$; a renaming of rows changes neither $\spd$ nor $\lmd$.
\end{proof}

\subsection{Boundary tests}\label{sec:diskapp:tests}

This subsection proves \cref{thm:amalgam:tests}. Part~1 is a consequence of \cref{sec:dist}; parts~2 and~3 build,
in the orthogonal complement given by \cref{lem:amalgam:dualgrid}, many disjoint copies of two small configurations,
each containing $F_7$, arranged so that they are successive layers.

\begin{proof}[Proof of \cref{thm:amalgam:tests}, part~1]
A relation of the form $S=\set{(x,Px):x\in\mathcal J}$ is the readout of the display $(\mathcal J,P)$ of
\cref{sec:dist:readout}. The chart of a coordinate basis is its array there, so $\spd^*(S)=k(\mathcal J,P)$. By
\cref{thm:dist:readout}(1), $t(S)\le3\spd^*(S)$. For the second inequality fix a coordinate basis $I$ of $\mathcal J$
with chart $A$, and let $W$ be a set of rows and $C_1,C_2,C_3$ disjoint sets of outputs with every $A[W,C_j]$ square and
nonsingular. Pin the physical elements of $I$ outside $W$. The section consists of the vectors $\sum_{i\in
W}\alpha_i(z_i,Pz_i)$, where $z_i$ is the unit preimage of $i$, so it has dimension $\abs W$, and its projection onto
$C_j$ is $\alpha\mapsto\alpha^\top A[W,C_j]$, which is bijective. Hence $\abs W\le t(S)$, and \cref{lem:disk:witness}
with $q=3$ gives a matrix $B$ with at most two nonzero entries in each row and $\rank(A-B)\le4t(S)$; thus
$\spd^*(S)\le4t(S)$. The two repairs are \cref{thm:dist:readout}(2) and~(3), with $b_0(t_0)=\max_{t\le t_0}h_0(t)$ and
$b_1(a)=\max_{k\le a}h_1(k)$; \cref{thm:dist:readout}(3) keeps the map even.
\end{proof}

\emph{The dual side.} Let $C$ be the perimeter of $\grid_n$ with its edges, the \emph{positions}, in clockwise order,
and call the vertices of $C$ the \emph{joints}; the positions are the gaps of \cref{sec:amalgam:tables}, and a joint is
\emph{internal} to a side if both its positions lie on that side. For a binary matrix $P$ with rows $F$ and columns
$E(C)$ let $V_P=\set{(\nabla a,Pu(a))}$, where $u(a)$ is the vector of perimeter differences. Over $\F_2$ the row $f$ of
$Pu(a)$ is $a\cdot\chi_{\partial_C\pi_f}$ for the support $\pi_f$ of row $f$, so $V_P$ is the space of
\cref{lem:amalgam:dualgrid}. Hence $V_P^\perp$ is represented, in the binary space $\mathcal A$ with a \emph{face unit}
$\xi_\psi$ for every bounded face $\psi$ and a \emph{mark unit} $\zeta_f$ for every $f\in F$, by the columns
\[
  \xi_\psi+\xi_{\psi'}\ \text{(interior edge between $\psi,\psi'$)},\qquad
  \xi_{\psi_j}+\textstyle\sum_fP_{fj}\zeta_f\ \text{(position $j$)},\qquad
  \zeta_f\ \text{(mark $f$)},
\]
where $\psi_j$ is the face containing position $j$. The column of position $j$ is its \emph{attachment}, and
$\sum_fP_{fj}\zeta_f$ is the \emph{reading} of position $j$.
Recall that $\layers(V_P^\perp)=\layers(V_P)$, that $\layers$ does not increase under minors, and that pinning a column is
the quotient by it: pinning an interior edge identifies two face units, pinning a column with a nonzero coordinate
at a unit eliminates that unit by substitution, and pinning a mark column sets its unit to zero. If $\rank(P-P')\le r$,
then $V_P$ and $V_{P'}$ share the subspace where $(P-P')u(a)=0$, so $\dist(V_P,V_{P'})\le r$ and, by
\eqref{eq:cliques:lip}, $\layers(V_{P'})\le\layers(V_P)+2r$.

\begin{lemma}[Two Fano gadgets]\label{lem:diskapp:gadgets}
Let a binary space be represented by the columns $\xi_v+\xi_w$ for the edges $vw$ of a graph $\Gamma$, one column
$\xi_v+r_v$ for every vertex $v$, and the units of a set of marks, where the $\xi_v$ and the mark units are
independent and every $r_v$ is a sum of mark units. In each of the following cases the space has a minor equal to $F_7$.
\begin{enumerate}
  \item The graph $\Gamma$ is a cycle $v_1v_2v_3v_4$, the marks are $a,b$, and $(r_{v_1},r_{v_2},r_{v_3},r_{v_4})=(a+b,a,b,0)$.
  \item The graph $\Gamma$ is a ladder with rails $t_1t_2t_3$, $s_1s_2s_3$ and rungs $t_is_i$, the marks are $a,b,c$,
  $(r_{t_1},r_{t_2},r_{t_3})$ is $(a,b,a+b)$ up to order, and $(r_{s_1},r_{s_2},r_{s_3})=(c,0,c)$.
\end{enumerate}
\end{lemma}

\begin{proof}
The seven nonzero vectors of a three-dimensional binary space represent $F_7$, which is nonregular (\cref{sec:arith}),
so it suffices to reach columns containing these seven vectors and delete the rest. In case~1, pin the edge $v_4v_1$,
which identifies $\xi_{v_4}$ and $\xi_{v_1}$ to $x$, and the columns of $v_2$ and $v_3$, which set $\xi_{v_2}=a$ and
$\xi_{v_3}=b$. The remaining columns are $x+a$, $a+b$, $b+x$ on the edges, $x+a+b$ and $x$ at $v_1$ and $v_4$, and $a$,
$b$. In case~2, suppose first that $r_{t_2}=a+b$. Pin the rungs, identifying $\xi_{t_i}$ and $\xi_{s_i}$ to $y_i$, and
the columns of $s_1$, $s_3$ and $t_2$, which set $y_1=y_3=c$ and $y_2=a+b$. The rail edges give $a+b+c$, the columns of
$t_1$, $t_3$ and $s_2$ give $a+c$, $b+c$ and $a+b$, and the marks give $a,b,c$. Otherwise, by symmetry, $r_{t_1}=a+b$.
Pin the mark $c$, the bottom rail edges and the rung $t_1s_1$, which identifies
$\xi_{t_1},\xi_{s_1},\xi_{s_2},\xi_{s_3}$ to $x$, and the columns of $t_2$ and $t_3$, which set $\xi_{t_2},\xi_{t_3}$ to
the marks $r_{t_2}$ and $r_{t_3}$, which are $a$ and $b$ in some order. The top rail edges give $x+\xi_{t_2}$ and $a+b$,
the rung $t_3s_3$ gives $x+\xi_{t_3}$, the columns of $t_1$ and $s_1$ give $x+a+b$ and $x$, and the marks give $a,b$.
\end{proof}

\begin{lemma}[Triangular layers]\label{lem:diskapp:flags}
Let a binary space $V$ be represented by columns $(x_e)_{e\in E}$ in $\mathcal A=\mathcal
A_1\oplus\dots\oplus\mathcal A_q$, let $E_1,\dots,E_q\subseteq E$ be disjoint, and for each $g$ let $\mathcal Z_g\le\mathcal A_g$ be spanned by
columns of $E_g$. Suppose that $x_e\in\mathcal A_g\oplus\bigoplus_{g'>g}\mathcal Z_{g'}$ for $e\in E_g$, and let $V_g$
be the space represented by the $\mathcal A_g$-components of the columns of $E_g$. Then $\layers(V)$ is at least the
number of nonregular spaces $V_g$.
\end{lemma}

\begin{proof}
Take the ordered partition $(E_q,E_{q-1},\dots,E_1,E\setminus\bigcup_gE_g)$. The layer of $E_g$ is represented by the
columns of $E_g$ in $\mathcal A/\mathcal S_g$, where $\mathcal S_g$ is spanned by the columns of $E_{g'}$ for $g'>g$.
By hypothesis $\mathcal S_g\le\bigoplus_{g'>g}\mathcal A_{g'}$, so the quotient map is injective on $\mathcal A_g$, and
$\mathcal S_g$ contains $\mathcal Z_{g'}$ for $g'>g$, so each column of $E_g$ is congruent to its
$\mathcal A_g$-component. A space represented by columns does not change under an injective linear map of the columns,
so the layer of $E_g$ is $V_g$.
\end{proof}

The third lemma describes lists of positions after thinning. Let positions on one side of the perimeter be
identified with integers in their order along the side.

\begin{lemma}[Lanes]\label{lem:diskapp:gtracks}
Let $\mathcal O$ be a finite set of \emph{roles}, $\ell\ge5$, and $(\alpha_i)_{\alpha\in\mathcal O,i\in[\ell]}$ distinct
integers such that the order of $\alpha_i$ and $\alpha'_j$ depends only on $\alpha,\alpha'$ and on whether $i<j$, $i=j$
or $i>j$. After deleting the items $1$ and $\ell$, the roles split into classes, the \emph{lanes}, such that the convex
hulls of the positions of distinct lanes are disjoint and, for each lane, either for all $i<j$ or for all $i>j$ every
position of the lane in item $i$ precedes every position of the lane in item $j$.
\end{lemma}

\begin{proof}
Each role is monotone in $i$. Call roles $\alpha,\alpha'$ \emph{separated} if all positions of $\alpha$ precede all
those of $\alpha'$ or conversely, and \emph{interleaved} if, in their common direction,
$\max(\alpha_i,\alpha'_i)<\min(\alpha_j, \alpha'_j)$ whenever $i$ precedes $j$. Let $\alpha$ increase; the case that
$\alpha$ decreases follows by reversing the order of the items, which exchanges the items $1$ and $\ell$, both of which
are deleted. If $\alpha'$ decreases and $\alpha_i<\alpha'_j$ for all $i<j$, then for $i<\ell$ and any $j$ either $j>i$,
or $\alpha_i<\alpha'_\ell<\alpha'_j$; so after deleting item $\ell$ all positions of $\alpha$ precede those of
$\alpha'$. If $\alpha'$ decreases and $\alpha_i>\alpha'_j$ for all $i<j$, then for $i,j\ge2$ either $j>i$ or
$\alpha_i>\alpha_1>\alpha'_j$; so after deleting item $1$ the roles are separated. If $\alpha'$ increases, consider for
$i<j$ the comparisons of $\alpha_i$ with $\alpha'_j$ and of $\alpha_j$ with $\alpha'_i$. If $\alpha_i<\alpha'_j$ and
$\alpha'_i<\alpha_j$, the roles are interleaved. If $\alpha_i<\alpha'_j$ and $\alpha_j<\alpha'_i$, then
$\alpha_j<\alpha'_1\le \alpha'_i$ for $j\ge2$ and $\alpha_1<\alpha_2<\alpha'_1$, so all of $\alpha$ precedes all of
$\alpha'$. If $\alpha_i>\alpha'_j$, then $\alpha'_j<\alpha_i<\alpha_j$, so $\alpha_j<\alpha'_i$ is impossible as it
would make $\alpha'$ decrease; thus also $\alpha_j>\alpha'_i$, and $\alpha_i>\alpha'_{i+1}>\alpha'_i$ for $i<\ell$ and
$\alpha_\ell>\alpha_{\ell-1}>\alpha'_\ell$, so all of $\alpha'$ precedes all of $\alpha$.

Interleaving is transitive: if $\alpha,\alpha'$ and $\alpha',\alpha''$ are interleaved, then for items $i<l<j$ in their
direction $\alpha_i<\alpha'_l<\alpha''_j$ and $\alpha''_i<\alpha'_l<\alpha_j$, and by homogeneity these hold for all
$i<j$, since the remaining items include three consecutive ones. The lanes are the classes of interleaved roles, and
within a lane the positions of each item form a block, the blocks being ordered as claimed. If $\alpha,\tilde\alpha$ are
in one lane, $\alpha',\tilde\alpha'$ in another and all positions of $\alpha$ precede those of $\alpha'$, then a
position of $\tilde\alpha$ lies between two positions of $\alpha$, and likewise for $\tilde\alpha'$, so all positions of
$\tilde\alpha$ precede those of $\tilde\alpha'$, because separation is decided by one comparison. Hence the hulls of
distinct lanes are disjoint.
\end{proof}

If two roles $\alpha,\alpha'$ satisfy $\alpha'_i=\alpha_i+1$ for all $i$, they lie in one lane: if all positions of
$\alpha$ preceded those of $\alpha'$, then $\alpha_j<\alpha_i+1$ for all $i,j$, and the converse fails likewise.

\begin{proof}[Proof of \cref{thm:amalgam:tests}, parts~2 and~3]
\emph{Reductions.} For part~2, fix $\rho\ge0$ and put $q=k+2(\rho+8)+1$. We show below that there are $S(\rho)$ and
$h(\rho)\ge2$ such that, if $\layers(V_P)\le k$, no matrix $Q$ with $\rank(Q-P)\le\rho$ has both $\spd(\cycd Q)>S(\rho)$
and a forbidden sequence of length $h(\rho)$. Let $c_h$ be the constant of \cref{lem:amalgam:laminar} for this function
$h$ and $c_2(k)=\max(c_h,\max_{\rho\le c_h}(S(\rho)+\rho))$. If $\spd(\cycd P)>c_2(k)$, then every $Q$ within rank $\rho\le c_h$
of $P$ has $\spd(\cycd Q)\ge\spd(\cycd P)-\rho>S(\rho)$, since $\cycd$ is linear and does not increase rank; hence no
such $Q$ has a forbidden sequence of length $h(\rho)$, and $\lmd(P)\le c_h\le c_2(k)$.

For part~3, pin the first spoke. The potential of the apex becomes that of the first top vertex, the spoke at the
$i$-th top vertex reads the sum of the differences of the first $i-1$ top edges, and $Mx=Qu$ for the matrix $Q$ whose
column at the $j$-th top edge is $\sum_{i>j}M_{\cdot,i}$ and whose other columns vanish. So the pinned space is
$V_{\hat P}$, where $\hat P$ consists of the \emph{prefix rows} $\chi_{\set{1,\dots,i-1}}$ on the top edges, one for
each spoke $i\ge2$, and the rows of $Q$, and $\layers(V_{\hat P})\le k$. The differences of consecutive top columns
of $Q$ at the internal top joints are the columns $2,\dots,n-1$ of $M$, so $\spd(M)$ exceeds the value $\spd(\cycd_{\rm
top}Q)$ of this difference matrix by at most two. We show $\spd(\cycd_{\rm top}Q)\le S(0)$, with $q=k+17$, and take
$c_3(k)=S(0)+2$.

In both parts we assume the contrary and derive $\layers>k$. Write $Y$ for $\cycd Q$ on all joints (part~2) or for
$\cycd_{\rm top}Q$ on the internal top joints (part~3). Positions within distance $3q+3$ of a corner along $C$ form the
\emph{margins}. Since $\spd(Y)$ is at most the number of joints, $S(\rho)\ge40q+80$ forces $n>10q+20$.

\emph{Probes.} We choose rows $f_1,f_2,\dots,f_{T_0}$ of $Q$, the \emph{probes}, with $T_0$ fixed below in terms of $q$.
Suppose $f_1,\dots,f_{r-1}$ are chosen, each with six joints. Put two joints in one \emph{class} if $Y$ has the same
entries at them on the rows $f_1,\dots,f_{r-1}$, except that a joint forms a class by itself if either of its two
positions is in the margins or is a position of an earlier chosen joint. There are at most $K=2^{T_0}+8(3q+5)+24T_0$
classes. Let $Y'$ have at each joint, in each row, the value of that row taken by most joints of the class (ties broken
arbitrarily). It has at most $K$ distinct columns, so if every row of $Y-Y'$ had at most two nonzero entries, then
$\spd(Y)\le K$. Taking $S(\rho)=K+40q+80$, some row $f_r$ differs from $Y'$ at three joints; it is not an earlier probe,
since those are constant on classes. Each of these joints lies in a class that is not a singleton and has at least as
many joints where $f_r$ takes the majority value, so we can pair the three joints with three distinct joints of their
classes where $f_r$ takes the majority value. The probe $r$ consists of $f_r$ and these three pairs of joints.

Color each probe by the sides of its joints, the order of their positions, coincidences among them and the entries of
$Q$ on its row at its positions, and each pair $r<r'$ by the order of the positions of $r$ and $r'$ and the entries
of $Q$ on the row of $r$ at the positions of $r'$ and on the row of $r'$ at the positions of $r$. By
\cref{lem:diskapp:thin}, for $T_0$ large we keep any prescribed number of probes, homogeneous for both colorings,
in their order; then drop the first. For each pair of a probe, both joints carry the same entries of $Y$ on all
earlier rows, which by homogeneity form a common value $\nu^+$ (the \emph{upper} difference), and the two
\emph{diagonal} differences on the own row differ; keep the joint whose diagonal difference is $\nu^++1$. Now each
probe has three joints, of three \emph{joint roles}, with upper differences $\nu_i^+$, diagonal differences
$\nu_i^++1$ and \emph{lower} differences $\nu_i^-$ (later rows on earlier probes), and the six positions of its joints
are distinct from those of all other probes.

\emph{The first list (part~2).} Let $Q$ have a forbidden sequence of length $h(\rho)$. Its copies are the
\emph{items}; item $i$ has two rows (its \emph{pair}) and three positions, of the three \emph{types} $s\in\set{10,01,
11}$ given by the columns of $B_0-B_+$. Discard the items whose rows
are probes or whose positions are probe positions or margin positions; at most $T_0+12T_0+8(3q+4)$ are discarded.
Color each remaining item by the sides of its positions, by the entries of $Q$ on its rows at all probe positions
and on the probe rows at its positions, and by the interval, between consecutive probe positions and corners, that
contains each of its positions; color pairs of items by the order of their positions. Since the probes are fixed,
these are boundedly many colors, and for $h(\rho)$ large \cref{lem:diskapp:thin} keeps any prescribed number of items.

\emph{Lanes.} Apply \cref{lem:diskapp:gtracks} on each side to the positions of each list, with the positions of a
type (items) or of an endpoint of a joint role (probes) as roles; roles that coincide in every item are merged, and
the two positions of a joint lie in one lane. A lane of the first list lies inside one of the intervals of its
coloring, since its roles interleave; so it contains no probe position. The first list has at most three lanes.
For each probe and each of its three joints, note which of the at most four segments cut out of its side by these
lanes contains it, and keep the probes with the most frequent of the $4^3$ patterns. Now the hulls of all lanes of
both lists are pairwise disjoint. We take the lengths so that at least $6q$ probes and $4q$ items remain.

\emph{Output lanes.} For the first list, the \emph{output lane} is the only lane if there is one, the lane
containing two types $v,w$ if there are two, and the lane of type $11$ if there are three. For the probes, if
$\nu_i^+\ne\nu_i^-$ for some joint role $i$ (\emph{case~A}), the output lane is the lane of the positions of $i$;
otherwise (\emph{case~B}) it is a lane containing the positions of the largest number $m$ of joint roles. If
necessary reverse the order of the probes, which exchanges upper and lower readings, so that in part~2 the probe
output lane lists the probes clockwise in the order opposite to the one in which the first-list output lane lists
the items. In part~3 either order is allowed.

\emph{Edits.} In part~2 change $Q$ as follows. By the coloring, the entries of a probe row at the first-list positions
of a type do not depend on the item, and the entries of the first and of the second row of an item at the probe
positions do not depend on the item; so the probe rows on the first-list positions, and the first-list rows on the probe
positions, can be set to zero at rank cost $3+2$. On the first-list rows and positions subtract the matrix all of whose
blocks are $B_+$, of rank at most two; afterwards the blocks above the diagonal vanish, the diagonal blocks are
$B_0-B_+$, and below the diagonal every column of type $s$ reads a fixed vector $\tau_s\in\F_2^2$. On the probe rows and
positions subtract the matrix whose rows all equal the common readings of earlier probes at later probe positions, in
the chosen order, of rank one. Afterwards earlier probes read zero at later probe positions; in case~A the lower
difference of the chosen joint role becomes $\nu_i^++\nu_i^-=1$; in case~B, where $\nu^+=\nu^-$, the diagonal
differences become one and the lower differences zero. In part~3 the probe edit is the same, and in addition, if the
probe output lane lists the probes from right to left, add the indicator vector of the top edges to every prefix row, an
edit of rank one. Call the result $Q'$ (in part~3, the changed $\hat P$). Then $\rank(Q'-P)\le\rho+8$ (in part~3,
$\rank(Q'-\hat P)\le2$), so $\layers(V_{Q'})\le k+2(\rho+8)=q-1$; we now show $\layers(V_{Q'}^\perp)\ge q$.

\emph{Groups.} Group the items into consecutive fours and the probes into consecutive threes. In the first list, write
$c(i,s)$ for the position of type $s$ of item $i=0,1,2,3$ of a group. On the pair of item $j$ it reads $\tau_s$ if
$i<j$, $s$ if $i=j$, and $00$ if $i>j$. Gadget $g$, for $g=1,\dots,q$, will consist of first-list group $g$ and probe
group $g$ in part~2, and of probe groups $2g-1$ and $2g$ in part~3. Pin the mark units of all rows except the probes of
the groups used by the gadgets, the rows of items $0,1,2$ of the first-list groups used by the gadgets, and, in part~3,
one prefix row per gadget, chosen below.

\emph{Contracting a difference.} For two positions $j,j'$ of one group on a lane, contract the path of faces containing
positions between $j$ and $j'$, which identifies $\xi_{\psi_j}$ and $\xi_{\psi_{j'}}$, and pin the attachment of $j$;
the attachment of $j'$ becomes the difference of the two readings, and pinning it eliminates a mark unit at which this
difference is nonzero. We use this only for positions of one type in one first-list group, and, in case~B, for positions
of one joint role in two probes of one group. Then the difference vanishes on all marks outside the group: rows of
earlier groups read zero at both positions, rows of later groups read the same lower values at both (in case~B because
lower differences vanish), and the cross readings vanish. Hence the substitution changes readings only on the marks of
the group, it changes no reading of a later group, and it preserves all zeros above the diagonal. The paths used lie on
lanes other than the output lanes, at most one per lane and group, so they are disjoint.

\emph{Concentrating a first-list group.} Let $\alpha,\alpha'$ denote the two marks that survive.
\begin{itemize}
  \item One lane: keep the pair of item $0$; the positions $c(0,10),c(0,01),c(0,11)$ read $10,01,11$.
  \item Two lanes, with $v,w$ on the output lane and $s=v+w$: contract the difference of $c(0,s)$ and $c(h,s)$,
  $h\in\set{1,2}$, which reads $s$ on pair $0$, $\tau_s+[h=1]s$ on pair $1$ and $[h=2](\tau_s+s)$ on pair $2$, and
  eliminate a unit of pair $0$ where $s$ is one. Modulo $s$, both $v$ and $w$ read one on the remaining unit $\alpha$
  of pair $0$. Exactly one of $v,w$ is one at the eliminated unit, so on pair $1$ the readings of $c(0,v)$ and $c(0,w)$
  now differ by $\tau_v+\tau_w+\tau_s+[h=1]s$, and $h$ can be chosen to make this nonzero; let $\alpha'$ be a unit of
  pair $1$ where they differ. The positions $c(1,v),c(1,w)$ read zero on pair $0$, hence are unchanged, read $v,w$ on
  pair $1$, and one of them reads one at $\alpha'$. So $c(0,v)$, $c(0,w)$ and that position read $1x$, $1(x+1)$ and
  $01$ on $(\alpha,\alpha')$.
  \item Three lanes: contract the differences of $c(0,10)$ and $c(h,10)$, $h\in\set{1,3}$, and of $c(0,01)$ and
  $c(l,01)$, $l\in\set{2,3}$; on pair $0$ they read $10$ and $01$, so both units of pair $0$ are eliminated. On the
  output lane, $c(0,11)$ reads $11$ on pair $0$ and the other positions read $00$ there, so only $c(0,11)$ changes,
  by the sum of the two differences on pairs $1$ and $2$. On the first unit $\alpha$ of pair $1$ the positions
  $c(i,11)$, $i=0,1,2,3$, read $(\ast,1,0,0)$, and the choice of $h$ toggles the entry $\ast$, so it can be made one;
  on the second unit $\alpha'$ of pair $2$ they read $(\ast',b,1,0)$, where $b$ is the second entry of $\tau_{11}$, and
  the choice of $l$ toggles $\ast'$ without changing $\ast$, so it can be made $1-b$. Thus $c(0,11),c(1,11),c(2,11)$
  read $1(1-b)$, $1b$ and $01$ on $(\alpha,\alpha')$.
\end{itemize}
In each case three positions of the output lane read $10$, $01$ and $11$ on the two surviving marks; pin all other
mark units of the group.

\emph{Concentrating a probe group.} Let $r_1<r_2<r_3$ be its probes.
\begin{itemize}
  \item Case~A, with joint role $i$: the row of $r_3$ reads at the two positions of the joint $i$ of $r_1$ the same pair
of values as at those of $r_2$, and the two values differ, since the lower difference is now one. Along the output lane
these four values contain the pattern $1,0,1$. Keep the mark of $r_3$.
  \item Case~B: lower differences now vanish. Use $r_1,\dots,r_{4-m}$. For consecutive $r_i,r_{i+1}$ choose a joint
  role on a lane other than the output lane, a different one for each $i$ (the joint roles fill the lanes as $3$,
  $2+1$ or $1+1+1$). Let $v_0$ be the common value of the row of $r_{i+1}$ at the two positions of this joint in $r_i$,
  and contract the difference of the position of this joint in $r_i$ where the row of $r_i$ reads one and the position
  of this joint in $r_{i+1}$ where the row of $r_{i+1}$ reads $1+v_0$. Later rows read equal values there, earlier rows
  zero, and the cross readings vanish, so the difference is $\zeta_{f_{r_i}}+\zeta_{f_{r_{i+1}}}$, and pinning it
  identifies the two marks. On the resulting single mark, every joint of $r_1,\dots,r_{4-m}$ on the output lane
  has difference one, because the own row has difference one there and the other rows difference zero. These are
  $(4-m)m\ge3$ joints, so the values along the output lane change at least three times and contain the
  pattern $1,0,1$.
\end{itemize}
In both cases pin the other mark units of the group. The group now has one mark $\omega$ and three positions on its
output lane, in lane order, reading $\omega,0,\omega$.

\emph{Part~3: the four-cycles.} For gadget $g$, take the three positions $p_1,p_2,p_3$ of probe group $2g-1$ and a
position $p_4$ of probe group $2g$ on the output lane; the mark $\omega$ of group $2g-1$ reads $1,0,1,0$ on them,
the last because earlier probes read zero on later ones. Pin the mark units of group $2g$. Keep the prefix row whose
cut lies between $p_2$ and $p_3$; after the edit it reads $1,1,0,0$ on $p_1,\dots,p_4$, zero on the positions of
later gadgets, and it is constant on every lane other than the output lane, so it does not enter the contracted
differences. Thus $(p_1,\dots,p_4)$ read $(\alpha+\omega,\alpha,\omega,0)$, with $\alpha$ the unit of the prefix
row.

\emph{Drawing.} Faces of depth $0$ are those containing positions, and the faces of each depth $d\le3q+1$ form a
cycle. From a position outside the margins, the \emph{normal} of length $d$ is the straight path of faces from its
face to depth $d$; normals of length at most $3q$ from distinct positions are disjoint, and the order of their
feet along the cycle of depth $d$ agrees with the order of the positions along $C$. In coordinates, the faces are the unit
squares $(r,c)$, $1\le r,c\le n-1$, of depth $\min(r-1,c-1,n-1-r,n-1-c)$; those of depth $d$ form the square ring
of side $n-1-2d$, and the normal at a top position in column $c$, with $3q+4\le c\le n-3q-4$, consists of the faces
$(1,c),\dots,(d+1,c)$, and likewise on the other three sides.

In part~3, for each gadget take the path of faces of depth $0$ from $p_1$ to $p_4$ and close it by the normals of
length one at $p_1,p_4$ and the path of depth one between their feet. In part~2, cut $C$ just before the first-list
output lane. For gadget $g$ let $t_1<t_2<t_3$ be its first-list positions and $s_1<s_2<s_3$ its probe positions in
the resulting linear order. The rails are the paths of faces of depth $0$ from $t_1$ to $t_3$ and from $s_1$ to $s_3$,
and the rungs join $t_1,t_2,t_3$ to $s_3,s_2,s_1$. By the choice of the probe order and the disjointness of the
hulls, the $3q$ spans $[t_i,s_{4-i}]$ of all gadgets are nested; give them the depths $1,\dots,3q$ from the innermost
outwards, and draw each as its two normals to its depth joined by the arc of that depth between their feet, on the
side not crossing the cut. If a span $A$ lies inside a span $B$, the normals of $A$ are shorter than the depth of $B$,
and the normals of $B$ meet the cycle of the depth of $A$ outside the arc of $A$; arcs of different
depths are disjoint. So the rungs are disjoint and meet depth $0$ only at their ends. In both parts the rails lie on
the output lanes of distinct groups, and the contracted paths on other lanes, so all these paths are disjoint.

\emph{The minor.} Pin all edges of each rung but one, all edges of the rails except one between each two consecutive
chosen positions, and in part~3 all edges of each closed path except one between each two consecutive chosen positions
and one on the inner side; delete all other edges and attachments. The result has, for each gadget $g$, face units for
the vertices of a ladder with rails $t_1t_2t_3$ and $s_3s_2s_1$ (part~2) or of a four-cycle $p_1p_2p_3p_4$ (part~3), its
marks, its edges, its attachments and its mark columns. By the zeros above the diagonal and the vanishing cross
readings, the attachments of gadget $g$ involve only its own face units and marks and the marks of later gadgets. In
part~2 the top positions read $a,b,a+b$ in some order on the two first-list marks and zero on $\omega$, and the bottom
ones read $\omega,0,\omega$ and zero on the first-list marks; in part~3 the positions read
$\alpha+\omega,\alpha,\omega,0$. By \cref{lem:diskapp:gadgets} each gadget space contains $F_7$, so it is nonregular,
and \cref{lem:diskapp:flags}, with $\mathcal A_g$ spanned by the face units and marks of gadget $g$ and $\mathcal Z_g$
by its marks, gives $\layers(V_{Q'}^\perp)\ge q$, a contradiction.

\emph{Constants.} In this order: $q$; the number of probes kept after the colorings, so that the segment patterns, the
deletion of two items in \cref{lem:diskapp:gtracks} and the grouping leave $6q$ probes; $T_0$ by \cref{lem:diskapp:thin}
for the probe colors, which depend only on $q$; $S(\rho)=K+40q+80$; and $h(\rho)$ by \cref{lem:diskapp:thin} for the
item colors, which depend on $q$ and $T_0$, allowing for the discards and leaving $4q+2$ items.
\end{proof}

\subsection{Cylindrical grids}\label{sec:diskapp:cylinder}

\begin{proof}[Proof of \cref{lem:amalgam:cylinder}]
Let $\Gamma$ be the multigraph, $o_1,\dots,o_d$ the given outer vertices in their circular order, and $K_1,\dots,K_N$ the
listed cycles, $N\ge(d+2)t$, numbered from the outer to the inner boundary, so that every $K_j$ separates the outer circle
from $K_{j'}$ for $j<j'$ and $K_{j'}$ from the inner circle for $j'<j$. A path from the outer to the inner circle meets every
$K_j$, and a path between vertices of $K_j$ and $K_{j'}$ meets every $K_{j''}$ with $j''$ between $j$ and $j'$, by
\cref{lem:disk:jordan}.

\emph{The flow.} Build a network with a node pair $q^-,q^+$ for every vertex $q$ and a \emph{split arc} $q^-\to q^+$ of
capacity one and cost zero; for every edge $qq'$ and both of its directions a \emph{traversal arc} $q^+\to q'^-$ of capacity
$d+1$ (for a loop at $q$, the arc $q^+\to q^-$), of cost zero if the edge lies on a listed cycle and one otherwise; a
source with arcs to $o_1^-,\dots,o_d^-$ and a sink with arcs from $q^+$ for all vertices $q$ on the inner circle, all of
capacity one and cost zero. The given paths give an integral flow of value $d$. Among the finitely many integral flows of
value $d$ take one of least cost, and among those one with the least total flow on all arcs. Its support contains no
directed cycle, since lowering the flow by one along such a cycle would not increase the cost and would lower the total;
so it decomposes into $d$ paths from the source to the sink. Every node $q^-$ has the split arc as its only outgoing arc,
so these are $d$ vertex-disjoint paths $P_1,\dots,P_d$ of $\Gamma$, with $P_i$ starting at $o_i$. Each $P_i$ ends at its
first vertex $q$ on the inner circle: otherwise the sink arc at $q^+$ is unused, and replacing the rest of the path by
this arc keeps the value, does not increase the cost, and lowers the total.

\emph{Heights.} In the residual network of the flow (forward arcs with spare capacity at their cost, backward arcs of
arcs with positive flow at the negative cost) there is no directed cycle of negative cost, since sending one unit around it
would lower the cost \cite[Theorem~9.1, p.~307]{AMO}. Let $h(x)$ be the least cost of a residual walk to the node $x$ from an
additional node joined to all nodes by arcs of cost zero; it is a finite integer, since walks can be shortened to paths
without increasing their cost. Along every residual arc $x\to y$ of cost $c_0$ we have $h(y)-h(x)\le c_0$. The flow on a traversal
arc is at most one, below its capacity, because its head $q^-$ passes at most one unit. Hence:
\begin{enumerate}
  \item on a traversal arc carrying flow, $h$ increases by exactly its cost, since both directions are residual;
  \item on a split arc carrying flow, $h$ does not decrease, since only the backward arc is residual; on an unused split
  arc it does not increase;
  \item on every traversal arc of an edge of a listed cycle, used or not, $h$ does not increase.
\end{enumerate}
So $h$ is nondecreasing along every path $P_i$. A cycle $K_j$ \emph{straddles} a half-integer $h^*$ if $h$ takes values
below and above $h^*$ on the nodes $q^\pm$ of its vertices. Then the closed walk around $K_j$ through the nodes
$q^-,q^+$ of its vertices, alternating split arcs and traversal arcs of its edges, crosses $h^*$ upwards at some step,
which by items~2 and~3 is a used split arc. Its vertex lies on some $P_i$, along which $h$ crosses $h^*$ upwards at most once.
As the listed cycles are disjoint, at most $d$ of them straddle $h^*$.

\emph{Visit order.} The \emph{rings} are the cycles $\mathcal Y_a=K_{a(d+2)}$, $a=1,\dots,t$. We claim that on every
path $P_i$ every vertex on $\mathcal Y_a$ precedes every vertex on $\mathcal Y_{a+1}$. Otherwise $P_i$ has a vertex $v$
on $\mathcal Y_{a+1}$ followed by a vertex on $\mathcal Y_a$. Put $h_0=h(v^-)$. Each of the $d+1$ cycles $K_j$ strictly
between $\mathcal Y_a$ and $\mathcal Y_{a+1}$ contains a vertex $x$ of $P_i$ before $v$ (on the part from $o_i$ to $v$)
and a vertex $y$ after $v$. The part of $P_i$ from $x$ to $v$ contains an edge from a vertex of $K_j$ to a vertex off
$K_j$, which lies on no listed cycle because the listed cycles are vertex-disjoint; by item~1 and monotonicity
$h(x^+)\le h_0-1$. Likewise the part from $v$ to $y$ leaves $\mathcal Y_{a+1}$ through an edge of cost one, so
$h(y^-)\ge h_0+1$. So all $d+1$ cycles straddle $h_0-\tfrac12$, a contradiction.

\emph{Connections on a ring.} Let $\mathbb D_{\mathrm{out}}$ and $\mathbb D_{\mathrm{in}}$ be the disjoint polygonal closed disks
whose interiors the closed annulus omits, the outer and the inner \emph{cap}, and let $q_i$ be the last vertex of $P_i$.
By \cref{lem:diskapp:plane-fan}, applied to $\mathbb D_{\mathrm{out}}$ and $o_1,\dots,o_d$, there are a point
$c_{\mathrm{out}}$, polygonal arcs $Y_i$ from $c_{\mathrm{out}}$ to $o_i$, and polygonal closed disks $F_i$ bounded by
$Y_i\cup\alpha_i\cup Y_{i+1}$, as in that lemma; here $\alpha_i$ is the arc of the outer circle from $o_i$ to $o_{i+1}$
that contains no other $o_j$ (indices modulo $d$). The same lemma, applied to $\mathbb D_{\mathrm{in}}$ and the points
$q_1,\dots,q_d$ in the order in which they lie on the inner circle, gives a point $c_{\mathrm{in}}$ and polygonal arcs
$Y'_i$ from $c_{\mathrm{in}}$ to $q_i$. The polygonal arcs $\Upsilon_i=Y_i\cup P_i\cup Y'_i$ from $c_{\mathrm{out}}$ to
$c_{\mathrm{in}}$ meet pairwise only in $c_{\mathrm{out}}$ and $c_{\mathrm{in}}$, since the paths are disjoint and lie in
the closed annulus, while $Y_i\setminus\{o_i\}$ and $Y'_i\setminus\{q_i\}$ lie in the interiors of the caps.

Fix $i$ and let $\Xi_i=\Upsilon_i\cup\Upsilon_{i+1}$, a polygonal closed curve. Take a small closed round disk about
$c_{\mathrm{out}}$ in $\operatorname{int}\mathbb D_{\mathrm{out}}$ as in \cref{lem:diskapp:plane-local}(1): it meets
$Y_1\cup\dots\cup Y_d$ in $d$ radii, one on each $Y_j$, and $\Xi_i$ in the radii on $Y_i$ and $Y_{i+1}$. These two radii
cut the open disk into two sectors. By \cref{lem:diskapp:plane-local}(2), applied to $\partial F_i$ and to $\Xi_i$, one
of the sectors, $\Theta_{\mathrm{out}}$, lies in $\operatorname{int}F_i$, and the two sectors lie in different sides of
$\Xi_i$. Let $D_i$ be the side of $\Xi_i$ that contains $\Theta_{\mathrm{out}}$; it contains $\operatorname{int}F_i$,
which is connected and misses $\Xi_i$. The other sector contains the radii on all other arcs $Y_j$, as
$\operatorname{int}F_i$ misses them. It also meets $\operatorname{int}F_j$ for every $j\ne i$, because
$c_{\mathrm{out}}$ lies in the boundary of $\operatorname{int}F_j$, which misses $\operatorname{int}F_i$ and the radii.
Hence every $\Upsilon_j$ with $j\ne i,i+1$, which without its ends is connected and misses $\Xi_i$, and every
$\operatorname{int}F_j$ with $j\ne i$ lie in the other side of $\Xi_i$. So $D_i$ is a connected open set that misses
$\Upsilon_1\cup\dots\cup\Upsilon_d$ and has its boundary $\Xi_i$ in this union, which makes it a component of the
complement of the union. Moreover $D_j\ne D_i$ for $j\ne i$, since $\operatorname{int}F_j\subseteq D_j$ misses $D_i$. So
$D_1,\dots,D_d$ are pairwise disjoint, and the closure $\bar D_i$ is a polygonal closed disk bounded by $\Xi_i$.

We claim that every ring $\mathcal Y$ has a subpath $Q$ from a vertex of $P_i$ to a vertex of $P_{i+1}$ whose interior
lies in $D_i$, and so avoids all paths. In the same way, a small closed round disk about $c_{\mathrm{in}}$ in
$\operatorname{int}\mathbb D_{\mathrm{in}}$ meets $\Xi_i$ in two radii, on $Y'_i$ and $Y'_{i+1}$, and one of the two
sectors they bound, $\Theta_{\mathrm{in}}$, lies in $D_i$ (\cref{lem:diskapp:plane-local}(2)). Choose
$s_{\mathrm{out}}\in \Theta_{\mathrm{out}}$ and $s_{\mathrm{in}}\in\Theta_{\mathrm{in}}$. By
\cref{lem:diskapp:plane-paths}(2), applied to $D_i$ and to $\Gamma$ as a polygonal set, there is a polygonal arc from
$s_{\mathrm{out}}$ to $s_{\mathrm{in}}$ in $D_i$ that meets $\Gamma$ in general position. With the segments
$[c_{\mathrm{out}},s_{\mathrm{out}}]$ and $[s_{\mathrm{in}},c_{\mathrm{in}}]$, which lie in the two sectors apart from
their ends and so miss $\Gamma$, it forms a polygonal path. By \cref{lem:diskapp:plane-paths}(1) this path contains a
polygonal arc $\varsigma$ from $c_{\mathrm{out}}$ to $c_{\mathrm{in}}$ whose other points lie in $D_i$. Its bends are
off $\Gamma$, since two segments of the path meet only at bends of the middle arc or at points of the two added
segments; so $\varsigma$ meets $\Gamma$ in general position. The ring $\mathcal Y$ is a cycle in the open annulus that
separates the two circles, so the connected sets $\mathbb D_{\mathrm{out}}$ and $\mathbb D_{\mathrm{in}}$, which miss
$\mathcal Y$, lie in different sides of $\mathcal Y$. By \cref{lem:diskapp:plane-parity}, $\varsigma$ meets $\mathcal Y$
in an odd number of points.

The ring meets $P_i$, which joins the two circles, so it shares a vertex with $P_i$, as edges meet only in common ends;
likewise with $P_{i+1}$. Since $\mathcal Y$ misses the arcs $Y_j$ and $Y'_j$, the set $\mathcal Y\cap
\Xi_i=\mathcal Y\cap(P_i\cup P_{i+1})$ consists of the vertices and edges that $\mathcal Y$ shares with the two paths. So the closure
$Q'$ of every component of $\mathcal Y\setminus \Xi_i$ is a subpath of $\mathcal Y$ with two distinct end vertices on
$P_i\cup P_{i+1}$, and its interior lies in $D_i$ or misses $\bar D_i$. By \cref{lem:disk:jordan}(2), $\varsigma$
divides $\bar D_i$ into two polygonal closed disks bounded by $\varsigma\cup\Upsilon_i$ and
$\varsigma\cup\Upsilon_{i+1}$. Let $Q'$ have its interior in $D_i$ and both ends on $P_i$. The ends lie in
$\Upsilon_i\setminus\{c_{\mathrm{out}},c_{\mathrm{in}}\}$, which is connected and misses the curve
$\varsigma\cup\Upsilon_{i+1}$, so they lie on the same side of this curve. The path $Q'$ meets the curve only in points
of $\varsigma$, in general position, since $\varsigma$ meets $\Gamma$ in general position. By
\cref{lem:diskapp:plane-parity}, $Q'$ meets $\varsigma$ in an even number of points, and the same holds if both ends of
$Q'$ lie on $P_{i+1}$. Every point of $\varsigma\cap\mathcal Y$ lies in $D_i$, and so on exactly one such $Q'$. As their
total number is odd, some $Q'$ with interior in $D_i$ has one end on $P_i$ and the other on $P_{i+1}$; let $Q$ be this
path.


\emph{The cylinder.} Let $B_{1,i}$ be the part of $P_i$ from $o_i$ to its last vertex on $\mathcal Y_1$, and for $a\ge2$
let $B_{a,i}$ be the part of $P_i$ from its first to its last vertex on $\mathcal Y_a$. By the visit order these $dt$
paths are pairwise disjoint, and the part $S_{a,i}$ of $P_i$ strictly between $B_{a,i}$ and $B_{a+1,i}$, with its two
end edges, meets no ring in its interior. Let $Q_{a,i}$ be the subpath of $\mathcal Y_a$ found above for the disk $D_i$;
its ends lie on $\mathcal Y_a\cap P_i\subseteq B_{a,i}$ and on $\mathcal Y_a\cap P_{i+1}\subseteq B_{a,i+1}$. The
interiors of the paths $Q_{a,i}$ miss all paths and one another, as the disks $D_i$ and the rings are disjoint. Contract
every $B_{a,i}$ to a vertex, contract each $S_{a,i}$ and each $Q_{a,i}$ to a single edge, and delete all other edges and
vertices. The result is $C_d\,\square\,P_t$, with $o_i$ in the branch set of the vertex $(1,i)$ and the first ring in
the cyclic order of the $o_i$.

\emph{The binary statement.} Write $S=\{(\nabla a,w):\mathcal Rw=\mathcal Hu(a)\}$. Pinning $w$ to zero off $I$ and
removing these elements leaves $\{(\nabla a,w_I):w_I=\mathcal R_I^{-1}\mathcal Hu(a)\}$. A contraction of an edge is the
zero pin of its element, which forces equal potentials at its ends, and a deletion is the projection away from its element.
So for every minor $\Gamma'$ of $\Gamma$ in which each $o_i$ lies in a branch set, these operations give $\{(\nabla
a',\mathcal R_I^{-1}\mathcal Hu(a')):a'\in\F_2^{V(\Gamma')}\}$, where $u(a')$ reads the potentials of the branch
vertices of the $o_i$; every $a'$ extends to $\Gamma$, constant on branch sets and arbitrary elsewhere. Apply this to
the cylinder, and then contract the edges of every ring at the gaps outside $J$, keeping one of the parallel edges
between consecutive rings in every group. The gaps outside $J$ now have zero differences, and the others give the
differences around a cycle of length $4p$; this is $C_{4p}\,\square\,P_t$ with the matrix
$(\mathcal R_I^{-1}\mathcal H)_{:,J}$ on its first ring.

It remains to obtain the square grid with $p+1$ vertices per side, keeping the first ring as its perimeter. Choose four
vertices of the first ring, $p$ edges apart in its cyclic order, as \emph{corners}; the ring is a \emph{shell of side
$p$}. Suppose that the current shell has side $j$ and the next ring and all deeper rings have $4j$ vertices each, with
radial edges joining corresponding vertices of consecutive rings. If $j\ge3$, delete the four radial edges at the
corners of the shell; on the next ring and on all deeper rings contract the two edges at the vertex corresponding to
each corner, merging it with its two neighbors (the four triples are disjoint), and keep one radial edge between the
merged groups of consecutive deeper rings. The next ring becomes a shell of side $j-2$ whose corners are the merged
groups. On each side the $j-1$ noncorner vertices of the old shell are joined in order to the $j-1$ vertices of the
corresponding side of the new shell, consecutive sides sharing the new corners; these are exactly the edges between the
two outer shells of a grid. If $j=2$, contract the next ring to a vertex and delete the four radial edges at the
corners, which gives the grid with three vertices per side; if $j=1$, the shell is the grid with two vertices per side.
Finally delete the unused rings. This uses at most $p+1\le t$ rings, never changes the first ring, and gives the stated
space.
\end{proof}

\subsection{Transport of tests}\label{sec:diskapp:transport}

\emph{Conventions.} Let the list be $o_1,\dots,o_n$, $n\ge1$, with gap $j$ between $o_j$ and $o_{j+1}$ (indices modulo
$n$), and let $\mathrm{Inc}_{\mathrm{gap}}$ be the gap-vertex incidence matrix, so that
$u(a)=\mathrm{Inc}_{\mathrm{gap}}a$; the kernel of $\mathrm{Inc}_{\mathrm{gap}}$ consists of the constant vectors and
its image is the space of even vectors on the gaps. Let $E_{\mathrm{ph}}$ be the set of physical elements. For a
subspace $\mathcal S$ of pairs $(w,a)\in\F_2^{E_{\mathrm{ph}}}\times\F_2^n$, the \emph{solutions} of a system, put
\[
  S_g=\set{(w,u(a)):(w,a)\in\mathcal S},\qquad S_v=\mathcal S^\perp=\set{(y,v):y^{\mathsf T}w=v^{\mathsf T}a\text{ for all }(w,a)\in\mathcal S}.
\]
For the system $\mathcal Rw=\mathcal Hu(a)$ these are the gap and the vertex relation; we use the same formulas for
every subspace $\mathcal S$ arising below. Here $\mathcal S$ is the kernel of $(\mathcal
R\;\;\mathcal H\mathrm{Inc}_{\mathrm{gap}})$, so $S_v$ is its row space, and every even vector on the gaps is $u(a)$ for some $a$, by
summing along the list. Hence
\begin{equation}\label{eq:diskapp:rel}
  S_g=\set{(w,u):u\text{ even},\ \mathcal Rw=\mathcal Hu},\qquad
  S_v=\set{(\mathcal R^{\mathsf T}z,(\cycd\mathcal H)^{\mathsf T}z):z},
\end{equation}
where $\cycd\mathcal H=\mathcal H\mathrm{Inc}_{\mathrm{gap}}$ has the column $\mathcal H_{j-1}+\mathcal H_j$ at the
vertex $o_j$ between the gaps $j-1$ and $j$. Both relations are even, since $\mathrm{Inc}_{\mathrm{gap}}^{\mathsf T}x$
has even weight for every $x$. Conversely, if $\mathcal S$ projects onto $\F_2^n$ and contains $(w,a+\ones)$ with every
$(w,a)$, then $\mathcal S$ is the solution space of a system $\mathcal Rw=\mathcal Hu(a)$ with $\mathcal R$ of full row
rank: choose $\mathcal R$ with independent rows and kernel $\set{w:(w,0)\in\mathcal S}$; then $\mathcal Rw$ is a linear
function of $a$ on $\mathcal S$ that vanishes at $\ones$, hence a linear function of $u(a)$, and extending it linearly
to all vectors on the gaps gives $\mathcal H$.

We use the following results of earlier sections. The distance $\dist$ satisfies the triangle inequality, is invariant
under orthogonal complements, and does not increase when both spaces are mapped by a common linear map or intersected
with a common subspace (\cref{sec:arith}); it is unchanged by products with a common space, since dimensions add. From
\cref{sec:dist}: the graph of a linear map that sends every elementary vector of its domain to weight at most two is a
pair-generating relation; pair-generating relations are preserved by products on disjoint elements, by zero pins of
outputs, and by \emph{equating and dropping} two outputs (keeping the elements with equal values there and forgetting
both). From \cref{thm:amalgam:tests}(1): every even relation $S$ with $t(S)\le t_0$ is within $b_0(t_0)$ of an even
pair-generating relation; every even graph $S$ of a map with $\spd^*(S)\le a$ is within $b_1(a)$ of an even graph of a
map sending every elementary vector of its domain to weight at most two; and $\spd^*(S)\le4t(S)$ for even graphs of
maps. Zero pins and projections of physical elements preserve pair-generating and even relations, directly from the
definitions.

\begin{lemma}[Three bases near pairs]\label{lem:diskapp:count}
Let $V$ be a binary space of dimension $a$ with three pairwise disjoint coordinate bases, and let $V'$ be a space spanned
by vectors of weight at most two with $\dist(V,V')\le\rho$. Then $a\le5\rho$.
\end{lemma}

\begin{proof}
We have $\dim V'\le a+\rho$, and a basis of $V'$ by vectors of weight at most two shows that at most $2(a+\rho)$
coordinates are not identically zero on $V'$. The space $V\cap V'$ has dimension at least $a-\rho$ and projects
injectively to each of the three bases, so each basis contains at least $a-\rho$ such coordinates. Hence
$3(a-\rho)\le2(a+\rho)$.
\end{proof}

\begin{lemma}[Planar gradients]\label{lem:diskapp:faces}
Let $\Gamma$ be a finite multigraph embedded in the sphere. A vector $x$ on $E(\Gamma)$ is a gradient $\nabla a$ if and
only if for every face $f$ the sum of $x_e$ over the sides of edges on $f$ (\cref{lem:diskapp:plane-local}(3)) is zero,
an edge with both sides on $f$ counting twice.
\end{lemma}

\begin{proof}
For an edge $e$ and a face $f$ let $m_f(e)\in\{0,1,2\}$ be the number of sides of $e$ on $f$, so that the face sum at $f$
is $\sum_em_f(e)x_e$. Let $x=\nabla a$, so that $x_e$ is the sum of $a$ over the two ends of $e$ (zero for a loop). Then
the face sum at $f$ is $\sum_qa(q)\,n_f(q)$, where $n_f(q)$ is the sum of $m_f(e)$ over the ends at $q$ of edges $e$; it
vanishes if $q$ has no edges. Otherwise take a small disk about $q$ as in \cref{lem:diskapp:plane-local}(4). By that
lemma, $m_f(e)$ is the number of the two sectors next to the radius of the end that lie in $f$, so $n_f(q)$ counts the
pairs of a sector in $f$ and a radius next to it. Every sector has two radii next to it (one radius twice if $q$ has
degree one), so $n_f(q)$ is twice the number of sectors at $q$ in $f$, and the face sum vanishes.

Conversely, let $Q$ be a cycle of $\Gamma$ (possibly a loop or a digon), a polygonal closed curve, and fix a side of $Q$.
Every face lies in one side of $Q$. For an edge $e$ of $Q$ and a point $p$ of $e$ as in
\cref{lem:diskapp:plane-local}(3), the two half-disks at $p$ lie in different sides of $Q$
(\cref{lem:diskapp:plane-local}(2)), so exactly one side of $e$ lies on a face in the fixed side of $Q$. For any other
edge, a small disk about such a point $p$ misses $Q$ and lies in one side of $Q$, so both or none of its sides lie on
faces in the fixed side. Hence the sum of the face sums over the faces in the fixed side is $\sum_{e\in Q}x_e$, and it
vanishes. Fix a spanning forest, a root in each component, and define $a$ by summing $x$ along forest paths from the
root. Every other edge closes a cycle with the forest, on which $x$ sums to zero, so $x=\nabla a$.
\end{proof}


\begin{proof}[Proof of \cref{prop:amalgam:transport}]
\emph{Part 1.} By \cref{lem:amalgam:swap}(2) for $\mathcal R$ and $Y=\mathcal H$, for which
$A^I=P^I=\mathcal R_I^{-1}\mathcal H$, either $\spd(\cycd P^I)\le c$ at every basis or $\lmd(P^I)\le r$ at every basis,
where $r=c+\phi(c)+1$.

In the first case, by \eqref{eq:diskapp:rel} and since $\mathcal R^{\mathsf T}$ is injective, $S_v$ is the graph of a
map on the row space $\row\mathcal R$ of $\mathcal R$. The coordinate bases of $\row\mathcal R$ are the column bases $I$
of $\mathcal R$, the preimage of the unit vector at $\ell\in I$ is the row $\ell$ of $\mathcal
R^I=\mathcal R_I^{-1}\mathcal R$ (take $z=\mathcal R_I^{-\mathsf T}e_\ell$), and its output vector is the row $\ell$ of
$\mathcal R_I^{-1}\mathcal H\mathrm{Inc}_{\mathrm{gap}}=\cycd P^I$. So the charts of $S_v$ are the matrices $\cycd P^I$,
$\spd^*(S_v)\le c$, and by \cref{thm:amalgam:tests}(1) $S_v$ is within $b_1(c)$ of an even graph of a map sending
elementary vectors to weight at most two, which is a pair-generating relation. So $S_v$ admits error $b_1(c)$.

In the second case we show $t(S_g)\le5r$. Let $\Sigma$ be a section of $S_g$, given by zero pins on a set
$Z_{\mathrm{ph}}$ of physical elements and a set $Z_{\mathrm{out}}$ of outputs, of dimension $a$ with three disjoint
coordinate bases among the outputs. Since the projection of $\Sigma$ to the outputs is injective, the columns of
$\mathcal R$ outside $Z_{\mathrm{ph}}$ are independent: a dependence $w$ among them would give $(w,0)\in\Sigma$. Extend
them to a column basis $I$ of $\mathcal R$. Every $(w,u)\in\Sigma$ has $w$ zero off $I$, so $w_I=P^Iu$, and $\Sigma$ is
isomorphic to its projection
\[
  M=\set{u:u\text{ even},\ u_{Z_{\mathrm{out}}}=0,\ P^I[Z_{\mathrm{ph}}\cap I,\,\cdot\,]\,u=0}.
\]
Let $P^I=Q+B$ with $Q$ of laminar row supports and $\rank B\le r$, and let $M'$ be defined like $M$ with $Q$ in place of
$P^I$. The two spaces agree on the kernel of $B[Z_{\mathrm{ph}}\cap I,\,\cdot\,]$, which has codimension at most $r$, so
$\dist(M,M')\le r$. The space $M'$ is cut out by the conditions $\sum_{g\in X}u_g=0$ for the sets $X$ of a laminar
family $\mathcal X$: all gaps, the singletons in $Z_{\mathrm{out}}$, and the supports of the rows of
$Q[Z_{\mathrm{ph}}\cap I,\,\cdot\,]$. For $X\in\mathcal X$ let $X^\circ$ be $X$ minus its maximal proper subsets in
$\mathcal X$. The sets $X^\circ$ partition the gaps, and the conditions for the sets $X$ are equivalent to those for the
sets $X^\circ$, by induction from the smallest sets. So $M'$ is the space of vectors that are even on every part of a
partition, which is spanned by pairs, and \cref{lem:diskapp:count} gives $a\le5r$. Thus $t(S_g)\le5r$, and by
\cref{thm:amalgam:tests}(1) $S_g$ admits error $b_0(5r)$. Put $b_2(c)=\max(b_1(c),b_0(5(c+\phi(c)+1)))$.

\emph{Converse.} Now $\mathcal R=\Id$, $\mathcal H=P$, and $P$ itself is the only chart. Suppose first that $S_v$ is
within $b$ of an even pair-generating relation $\hat S$. Let $\Sigma$ be a section of $S_v$ of dimension $t(S_v)$ with
three disjoint coordinate bases $I_1,I_2,I_3$ among the outputs, and let $\hat S'$ be the section of $\hat S$ by the
same pins, so $\dist(\Sigma,\hat S')\le b$. The attainable outputs of $\hat S'$ are spanned by vectors of weight at most
two; lifting such a basis and adding a basis of the vectors of $\hat S'$ with zero outputs gives a basis of $\hat S'$
whose vectors have at most two nonzero outputs, so each of them vanishes on one of the $I_i$. The vectors of $\hat S'$
vanishing on $I_i$ meet $\Sigma\cap \hat S'$ only in zero, since $\Sigma$ projects injectively to $I_i$; so there are at
most $q=\dim \hat S'-\dim(\Sigma\cap \hat S')\le b$ independent ones for each $i$, and $\dim \hat S'\le3q$. Hence
$\dim(\Sigma\cap \hat S')\le2q\le2b$, and $t(S_v)=\dim \Sigma\le\dim(\Sigma\cap \hat S')+b\le3b$. The output vectors of
the unit vectors of $S_v$ are the rows of $\cycd P$, so by \cref{thm:amalgam:tests}(1) $\spd(\cycd
P)=\spd^*(S_v)\le4t(S_v)\le12b$.

Suppose next that $S_g$ is within $b$ of an even pair-generating relation $\hat S$. Apply \cref{lem:amalgam:laminar}
with the function $r\mapsto6(b+r+3)$ in place of $h$, giving $c_h$, and suppose that $\lmd(P)>c_h$. Then for some $r\le
c_h$ a matrix $P'$ within rank $r$ of $P$ has a forbidden sequence of length $m=6(b+r+3)$, with $2m$ rows (physical
elements) and $3m$ columns (gaps). Pin these $2m$ physical elements and all outputs outside the $3m$ columns to zero,
and project to these outputs. From $S_g$ this gives $M=\set{u:u\text{ even},\ P_mu=0}$, where $P_m$ is the restriction
of $P$ to these rows and columns; from $\hat S$ it gives a space $\hat S'$ spanned by vectors of weight at most two, and
$\dist(M,\hat S')\le b$. Let $M_1$ use $P'_m$ instead of $P_m$, let $M_2$ use instead $P''_m$, obtained by adding the
block $B_+$ to all blocks, and let $M_3=\set{u:P''_mu=0}$ drop the parity condition. Then $\dist(M,M_3)\le r+2+1$, since
the first two changes have ranks at most $r$ and $2$. In $P''_m$ the blocks above the diagonal vanish, and the diagonal
blocks are $B_0-B_+$, with columns $10$, $01$, $11$; any two of these are independent. So in $M_3$ the entry of $u$ at
one chosen slot of every copy is free, and the other two entries of that copy are determined by the entries of earlier
copies; so $\dim M_3=m$, with three disjoint coordinate bases formed by the slots. By \cref{lem:diskapp:count},
$m\le5(b+r+3)$, a contradiction. So $\lmd(P)\le c_h$. Let $c_{\mathrm{conv}}(b)$ be the larger of the two bounds.

\emph{Part 2: vertex outputs.} Let $\Gamma$ be the annular multigraph, with outer vertices $o_1,\dots,o_n$ and inner
vertices $i_1,\dots,i_m$, and let $\mathrm{Inc}\,x\in\F_2^{V(\Gamma)}$ be the vector of parities of the degrees of a
vector $x$ on $E(\Gamma)$ (a loop counting twice). The new solution space is $\mathcal S'=\set{((w,\nabla
a'),a'|_{\mathrm{in}}):(w,a'|_{\mathrm{out}})\in\mathcal S,\ a'\in\F_2^{V(\Gamma)}}$; it projects onto all inner
potentials and is invariant under adding $\ones$, so it is again the solution space of a system $\mathcal
R'w'=\mathcal H'u(a')$. Since $x^{\mathsf T}\nabla a'=(\mathrm{Inc}\,x)^{\mathsf T}a'$, a triple $(y,x,v)$ lies in the new vertex
relation $S_v'$ exactly when $y^{\mathsf T}w+(\mathrm{Inc}\,x)^{\mathsf T}a'+v^{\mathsf T}a'|_{\mathrm{in}}=0$ for all
these solutions. Taking $w=0$ and $a'$ zero on the outer vertices shows that $\mathrm{Inc}\,x+v$ vanishes off the outer
vertices (with $v$ extended by zero), and then the condition says that $(y,(\mathrm{Inc}\,x)|_{\mathrm{out}})\in S_v$.
So
\[
  S_v'=\set{(y,x,v):\text{for some }v_{\mathrm{out}}\text{ with }(y,v_{\mathrm{out}})\in S_v,\ \mathrm{Inc}\,x+v_{\mathrm{out}}+v=0\text{ at every vertex}},
\]
with $v_{\mathrm{out}}$ and $v$ extended by zero. This is obtained from the product of $S_v$ with the following
relations by equating and dropping outputs: for every edge $e$, the relation $\set{(x_e,x_e,x_e)}$ with the physical
element $e$ and one output for each of its two ends; and for every vertex $q$, the space of even vectors on the outputs
of the ends at $q$, together with one output for $q$ as an outer vertex and one as an inner vertex where these apply.
Equate every end output of an edge with the corresponding end output at its vertex, and every outer output at $o_j$ with
the output of $S_v$ at $o_j$; the inner outputs remain. The added relations are even and pair-generating: an edge
relation is the graph of a map sending its unit vector to a pair, and a vertex relation is spanned by pairs. If $S_v$ is
within $b$ of an even pair-generating relation $\hat S$, the same operations applied to $\hat S$ give a pair-generating
relation within $b$ of $S_v'$, since products with a common space, intersections with a common subspace, and projections
do not increase $\dist$. It is even: summing the vertex conditions gives $\sum v=\sum v_{\mathrm{out}}$, which is even.

\emph{Part 2: gap outputs.} Add to $\Gamma$ the arcs of the outer circle between consecutive outer vertices and the arcs
of the inner circle between consecutive inner vertices, as new edges named by the outer and inner gaps. Since $\Gamma$
meets the two circles only in these vertices, the result $\Gamma^+$ is a graph drawn in the sphere, and the interiors of
the two caps are faces of $\Gamma^+$: each is connected, misses $\Gamma^+$, and has its boundary circle in $\Gamma^+$.
By \cref{lem:diskapp:plane-local}(2),(3), every gap edge has exactly one side on its cap, and no other edge has a side
on a cap, since its points other than its ends lie in the open annulus or on the other circle. For a potential $a'$ on
$V(\Gamma)$ the gradient on $\Gamma^+$ is $(\nabla a',u(a'|_{\mathrm{out}}),u(a'|_{\mathrm{in}}))$. So, by the
definition of $S_g'$ and since $(w,a)\in\mathcal S$ whenever $(w,u(a))\in S_g$ (by the invariance under adding $\ones$),
the new gap relation is
\[
  S_g'=\set{(w,x,u_{\mathrm{in}}):\text{for some }u_{\mathrm{out}}\text{ with }(w,u_{\mathrm{out}})\in S_g,\ (x,u_{\mathrm{out}},u_{\mathrm{in}})
  \text{ is a gradient on }\Gamma^+}.
\]
By \cref{lem:diskapp:faces} the last condition says that every face of $\Gamma^+$ has an even face sum. Let $\mathcal Q$ be the relation with physical elements $E(\Gamma)$ and outputs the outer and inner gaps consisting of the vectors on
$E(\Gamma^+)$ with even face sums at all faces other than the two caps. The face sums of all faces add up to zero, since
every edge has two sides, and the face sum of the outer cap is $\sum u_{\mathrm{out}}$, which is zero for
$(w,u_{\mathrm{out}})\in S_g$; so the condition at the inner cap follows from the others. Hence $S_g'$ is obtained from
$S_g\times\mathcal Q$ by equating and dropping the outer gap outputs.

The relation $\mathcal Q$ is even and pair-generating. Let $\Psi$ be the graph whose vertices are the faces of
$\Gamma^+$ other than the caps together with one \emph{terminal} for every gap, and which has one edge for every edge of
$\Gamma^+$, joining the faces on its two sides, where the cap side of a gap edge is replaced by the terminal of that
gap. A vector on $E(\Gamma^+)$ lies in $\mathcal Q$ exactly when it has even degree at every nonterminal vertex of
$\Psi$; terminals have degree one in $\Psi$. Pinning a set of physical elements to zero deletes these edges from $\Psi$.
In each component of the rest, the degrees of the selected edges add up to an even number, so an even number of selected
edges end at terminals; conversely a path in that component between two terminals is a selection with even degrees at
all nonterminal vertices whose outputs are exactly these two gaps. So the attainable outputs are the vectors that are
even on the terminals of every component, which are spanned by pairs; and with no pins they are even. If $S_g$ is within
$b$ of an even pair-generating relation $\hat S$, then equating and dropping the outer outputs of $\hat
S\times\mathcal Q$ gives a pair-generating relation within $b$ of $S_g'$; it is even, since the outer outputs of $\hat S$ and all
outputs of $\mathcal Q$ have even total weight.

\emph{Part 2: pins and projections.} Pinning a physical element $\ell$ of a system to zero and dropping it replaces
$\mathcal S$ by its section at $w_\ell=0$, and projecting $\ell$ away replaces $\mathcal S$ by its projection. On $S_g$
these act as the same operation on the physical element $\ell$. On $S_v=\mathcal S^\perp$ they are exchanged: the
orthogonal complement of the section is $\mathcal S^\perp+\F_2e_\ell$ restricted to the other elements, that is, the
projection of $S_v$; and the orthogonal complement of the projection consists of the vectors of $\mathcal S^\perp$
vanishing at $\ell$, that is, the section of $S_v$. Sections and projections of physical elements preserve
pair-generating and even relations and do not increase $\dist$, so every error bound persists, also when the pins
restrict the attainable potentials.

\emph{Part 3.} Let $\Gamma_{\mathrm{in}}$ be the disk multigraph, with boundary cycle $C$ whose edges are the gaps. The space of the statement is
\[
  V=\set{(w,x):x\in\cut(\Gamma_{\mathrm{in}}),\ (w,x|_C)\in S_g},
\]
since $x|_C=u(a'|_{\text{list}})$ for $x=\nabla a'$. For the orthogonal complement,
$z^{\mathsf T}\nabla a'=(\mathrm{Inc}\,z)^{\mathsf T}a'$, and as in part~2 one finds
\[
  V^\perp=\set{(y,z):z\in\mathcal F_{\Gamma_{\mathrm{in}}},\ (y,\mathrm{bd}\,z)\in S_v},
\]
where $\mathcal F_{\Gamma_{\mathrm{in}}}$ is the space of vectors on $E(\Gamma_{\mathrm{in}})$ with even degree at every
vertex off the list, and $\mathrm{bd}\,z$ is the restriction of $\mathrm{Inc}\,z$ to the list. In both cases a relation
$S_*$ (that is, $S_g$ or $S_v$) on $E_{\mathrm{ph}}$ is matched with a map $p\colon
S_{\Gamma_{\mathrm{in}}}\to\F_2^{\Theta_0}$ on a space $S_{\Gamma_{\mathrm{in}}}$ on $E(\Gamma_{\mathrm{in}})$, where
$\Theta_0$ is the set of gaps or of listed vertices: the space is $\set{(w,x):x\in S_{\Gamma_{\mathrm{in}}},\
(w,p(x))\in S_*}$. Both maps send elementary vectors to weight at most two. For $p(x)=x|_C$ on
$\cut(\Gamma_{\mathrm{in}})$: by \cref{lem:diskapp:faces} the gradients of $\Gamma_{\mathrm{in}}$ are the vectors with
even degrees in the graph of faces of $\Gamma_{\mathrm{in}}$, with one vertex per face and one edge per edge of
$\Gamma_{\mathrm{in}}$; the support of a nonzero such vector contains a cycle, which is again the support of such a
vector, so an elementary gradient is a cycle of the face graph. It passes at most once through the outer face, the
complement of the closed disk, which is a face of $\Gamma_{\mathrm{in}}$. By \cref{lem:diskapp:plane-local}(2),(3), the
edges with a side on the outer face are those of $C$, each with one side on it, since every other edge has its points
other than its ends in the interior of the disk. So $\abs{x|_C}\le2$. For $p=\mathrm{bd}$ on
$\mathcal F_{\Gamma_{\mathrm{in}}}$: if $\mathrm{bd}\,z\ne0$, a vertex of odd degree lies in a component of $z$ with a second one,
which is listed, and a path in $z$ between them lies in $\mathcal F_{\Gamma_{\mathrm{in}}}$; for elementary $z$ this
path is $z$, so $\abs{\mathrm{bd}\,z}=2$. The images are even.

Let $\hat S$ be an even pair-generating relation within $b$ of $S_*$. The space $V_{\hat S}=\set{(w,x):x\in
S_{\Gamma_{\mathrm{in}}},\ (w,p(x))\in \hat S}$ is within $b$ of the space for $S_*$, since it arises by the same
product with the graph of $p$, intersection, and projection. We show that $V_{\hat S}$ is a graphic amalgam across
$E_{\mathrm{ph}}$ and $E(\Gamma_{\mathrm{in}})$. The attainable outputs with all physical elements pinned to zero form a
space $K$ spanned by vectors of weight at most two, all even, hence by pairs; so $K$ consists of the vectors even on
every part of a partition $\Theta$ of $\Theta_0$. Let $\sigma\colon\F_2^{\Theta_0}\to\F_2^\Theta$ sum the entries in
each part; its kernel is $K$, and it maps even vectors to $\ev(\Theta)$. Let $S_{\mathrm{ph}}$ be the projection of
$\hat S$ to $E_{\mathrm{ph}}$. For $w\in S_{\mathrm{ph}}$ the output vectors $u$ with $(w,u)\in \hat S$ form a coset of
$K$, so $p_{\mathrm{ph}}(w)=\sigma(u)$ is a well-defined linear map $S_{\mathrm{ph}}\to\ev(\Theta)$. Then
\[
  V_{\hat S}=\set{(w,x)\in S_{\mathrm{ph}}\times S_{\Gamma_{\mathrm{in}}}:p_{\mathrm{ph}}(w)=\sigma(p(x))},
\]
since a difference in $K$ between $p(x)$ and an output vector $u$ of $w$ can be absorbed by adding $(0,p(x)-u)\in \hat
S$. The map $\sigma\circ p$ sends elementary vectors to weight at most two, since $\sigma$ does not increase weight. Let
$w$ be elementary in $S_{\mathrm{ph}}$. After pinning the physical elements off the support of $w$, only $0$ and $w$
remain attainable, so the attainable outputs are spanned by vectors of weight at most two whose images under $\sigma$
span $\set{0,p_{\mathrm{ph}}(w)}$; hence, if $p_{\mathrm{ph}}(w)\ne0$, it is the image of one of them, and in either
case $\abs{p_{\mathrm{ph}}(w)}\le2$. So $V_{\hat S}$ is a graphic amalgam, and $V$ (for $S_g$) or $V^\perp$ (for $S_v$)
is within $b$ of it.
\end{proof}

\subsection{The graphic amalgam at a deep disk or an apex grid}\label{sec:diskapp:disk}

This subsection proves \cref{thm:amalgam:disk}. We first describe the relations of an exterior system and how they
behave when a graph is glued on (\cref{lem:diskapp:disk-systems,lem:diskapp:disk-vertex}), then state the two tests at a
linked boundary (\cref{lem:diskapp:disk-linked}), three properties about polygonal drawings
(\cref{lem:diskapp:disk-glue,lem:diskapp:disk-contract,lem:diskapp:disk-thicken}) and a bound on crossing paths
(\cref{lem:diskapp:disk-cross}).

\emph{Systems.} Let $E_{\mathrm{ph}}$ be a finite set of physical elements and $\Theta_0$ a finite set of vertices. As in
\cref{sec:diskapp:transport}, a \emph{system} is a subspace $\mathcal S\le\F_2^{E_{\mathrm{ph}}}\times\F_2^{\Theta_0}$ of pairs $(w,a)$ of
vectors on the physical elements and potentials on $\Theta_0$, and its \emph{vertex relation} is
\[
  S_v(\mathcal S)=\mathcal S^\perp=\set{(y,v)\in\F_2^{E_{\mathrm{ph}}}\times\F_2^{\Theta_0}:y\T w=v\T a\text{ for all }(w,a)\in\mathcal S},
\]
with physical elements $E_{\mathrm{ph}}$ and one output for each vertex of $\Theta_0$. If $\Theta_0$ is a cyclic list, the \emph{gap
relation} $S_g(\mathcal S)=\set{(w,u(a)):(w,a)\in\mathcal S}$ has the gaps as outputs. For the solution space of a system
$\mathcal Rw=\mathcal Hu(a)$ these are the relations of \cref{prop:amalgam:transport}. The system is \emph{free} if it projects onto
$\F_2^{\Theta_0}$, and \emph{translation invariant} if it contains $(0,\ones)$, so that $(w,a)\in\mathcal S$ implies
$(w,a+\ones)\in\mathcal S$. \emph{Pinning} a physical element $q$ replaces $\mathcal S$ by
$\set{(w,a)\in\mathcal S:w_q=0}$ with the element $q$ dropped, and \emph{projecting} it away drops $q$ from every pair.
Recall that a relation admits error $b$ if it is within distance $b$ of an even pair-generating relation on the same
physical elements and outputs.

The \emph{exterior system} of a deep disk or an apex grid has the outside elements as physical elements and the interface
as $\Theta_0$: the vertices of the input cycle, in their cyclic order along it, for a deep disk, and $B\cup\set o$ for an
apex grid. It consists of the pairs $(w,a'|_{\Theta_0})$, where $a'$ is a potential on the vertices of the outside graph
and of $\Theta_0$ and $w$ lists the edge differences of $a'$ on the outside edges and the extra readings produced by $a'$ and an element of
the free subspace of the extra elements. It is free, and translation invariant because edge differences and extra readings
are. The inside graph $\Gamma_{\mathrm{in}}$ shares with the outside graph only vertices of $\Theta_0$ (for a deep disk, a
vertex incident with edges inside and outside the input cycle lies on it). Hence the space $V$ of the setting is
\begin{equation}\label{eq:diskapp:disk-glue}
  V=\set{(w,\nabla a'):a'\in\F_2^{V(\Gamma_{\mathrm{in}})},\ (w,a'|_{\Theta_0})\in\mathcal S}.
\end{equation}

\begin{lemma}[Exterior systems]\label{lem:diskapp:disk-systems}
Let $\mathcal S\le\F_2^{E_{\mathrm{ph}}}\times\F_2^{\Theta_0}$ be a free and translation invariant system, and let $\mathcal R$ be a matrix with
independent rows whose kernel is $\set{w:(w,0)\in\mathcal S}$.
\begin{enumerate}
  \item There is a unique matrix $\mathcal N$ with $\mathcal S=\set{(w,a):\mathcal Rw=\mathcal Na}$, and $\mathcal N\ones=0$.
  \item The vertex relation $S_v(\mathcal S)=\set{(\mathcal R\T z,\mathcal N\T z):z}$ is even. It is the graph of a linear map on the row
  space of $\mathcal R$, whose coordinate bases are the column bases $I$ of $\mathcal R$, and its chart at $I$ is
  $T^I=\mathcal R_I^{-1}\mathcal N$. Pinning the physical elements outside $I$ leaves the system $\set{(w_I,a):w_I=T^I a}$.
  \item If $\spd(T^I)\le c$ for every column basis $I$, then $S_v(\mathcal S)$ admits error $b_1(c)$, where $b_1$ is the
  function of \cref{thm:amalgam:tests}(1).
  \item If $\Theta_0$ is a nonempty cyclic list, then $\mathcal N=\mathcal H\,\mathrm{Inc}_{\mathrm{gap}}$ for a matrix $\mathcal H$ with one column per gap, where $\mathrm{Inc}_{\mathrm{gap}}$ is the
  gap-vertex incidence matrix. So $\mathcal S$ is the solution space of the system $\mathcal Rw=\mathcal Hu(a)$, with $\mathcal R$ of full row rank,
  and $T^I=\cycd P^I$ for $P^I=\mathcal R_I^{-1}\mathcal H$, with the column of $\cycd P^I$ at a vertex indexed by that vertex.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) If $(w,a)$ and $(w',a)$ lie in $\mathcal S$, then $(w-w',0)\in\mathcal S$ and $\mathcal Rw=\mathcal Rw'$. So $\mathcal Rw$ is a linear function of
$a$ on $\mathcal S$, defined for every $a$ since $\mathcal S$ is free, that is, $\mathcal Rw=\mathcal Na$ for a unique $\mathcal N$. Conversely, if
$\mathcal Rw=\mathcal Na$, pick $(w',a)\in\mathcal S$; then $\mathcal R(w-w')=0$, so $(w-w',0)\in\mathcal S$ and $(w,a)\in\mathcal S$. Applying
this to $(0,\ones)\in\mathcal S$ gives $\mathcal N\ones=0$.

(2) Over $\F_2$, $\mathcal S$ is the kernel of $(\mathcal R\;\,\mathcal N)$, so $\mathcal S^\perp$ is its row space. Its outputs are even,
since $\ones\T \mathcal N\T z=0$. The map $z\mapsto \mathcal R\T z$ is injective, so $S_v(\mathcal S)$ is the graph of $\mathcal R\T z\mapsto \mathcal N\T z$ on
the row space of $\mathcal R$. Projection of that row space onto a set $I$ of elements is bijective exactly when $\mathcal R_I$ is
invertible. The preimage of the unit vector at $q\in I$ is $\mathcal R\T z$ for $z=\mathcal R_I^{-\mathsf T}e_q$, and its output $\mathcal N\T z$ is the
row $q$ of $\mathcal R_I^{-1}\mathcal N$. A vector $w$ that vanishes outside $I$ has $\mathcal Rw=\mathcal R_I w_I$, so $\mathcal Rw=\mathcal Na$ if and only if
$w_I=T^I a$.

(3) By (2), $\spd^*(S_v(\mathcal S))\le c$ (\cref{sec:amalgam:tests}). By \cref{thm:amalgam:tests}(1) the even
graph $S_v(\mathcal S)$ is within $b_1(c)$ of an even graph of a map that sends every elementary vector of its domain to weight at
most two. By \cref{lem:dist:display}(1) that graph is a pair-generating relation.

(4) We have $u(a)=\mathrm{Inc}_{\mathrm{gap}}a$. The kernel of $\mathrm{Inc}_{\mathrm{gap}}$ consists of the constant potentials and its image is the space of even vectors on the gaps.
Since $\mathcal N\ones=0$, the rule $\mathcal H(\mathrm{Inc}_{\mathrm{gap}}a)=\mathcal Na$ defines a linear map on the even vectors on the gaps, and we extend it linearly to all vectors
on the gaps. Then $\mathcal Na=\mathcal Hu(a)$ and $T^I=\mathcal R_I^{-1}\mathcal H\,\mathrm{Inc}_{\mathrm{gap}}=P^I \mathrm{Inc}_{\mathrm{gap}}$, whose column at the vertex between the gaps $j-1$ and $j$ is the
sum of the columns $j-1$ and $j$ of $P^I$.
\end{proof}

The next lemma is the counterpart, for an arbitrary set of interface vertices, of \cref{prop:amalgam:transport}(2) for
the vertex relation and of \cref{prop:amalgam:transport}(3) for $V^\perp$. For a vector $x$ on the edges of a multigraph let
$\mathrm{Inc}\,x$ be the vector of parities of its degrees at the vertices (a loop counting twice), so that
$x\T\nabla a'=(\mathrm{Inc}\,x)\T a'$ for every potential $a'$.

\begin{lemma}[Vertex relations under gluing]\label{lem:diskapp:disk-vertex}
Let $\mathcal S\le\F_2^{E_{\mathrm{ph}}}\times\F_2^{\Theta_0}$ be a system and $b\ge0$.
\begin{enumerate}
  \item \emph{(Adjoining a graph.)} Let $\Gamma$ be a finite multigraph with $\Theta_0\subseteq V(\Gamma)$ and $E(\Gamma)\cap
  E_{\mathrm{ph}}=\emptyset$, let $\Theta_1\subseteq V(\Gamma)$, and let
  $\mathcal S'=\set{((w,\nabla a'),a'|_{\Theta_1}):a'\in\F_2^{V(\Gamma)},\ (w,a'|_{\Theta_0})\in\mathcal S}$. Then
  \[
    S_v(\mathcal S')=\set{(y,x,v'):\text{for some }v\text{ with }(y,v)\in S_v(\mathcal S),\ \mathrm{Inc}\,x+v+v'=0},
  \]
  with $v$ and $v'$ extended by zero to $V(\Gamma)$. If $S_v(\mathcal S)$ admits error $b$, so does $S_v(\mathcal S')$.
  \item \emph{(Identifying two vertices.)} Let $u_1\ne u_2$ lie in $\Theta_0$, and let $\mathcal S''$ consist of the pairs
  $(w,a'')$ on $\Theta_0''=(\Theta_0\setminus\set{u_1,u_2})\cup\set u$ such that $(w,a)\in\mathcal S$ for the potential $a$
  that agrees with $a''$ off $\set{u_1,u_2}$ and has $a(u_1)=a(u_2)=a''(u)$. Then $S_v(\mathcal S'')$ arises from
  $S_v(\mathcal S)$ by replacing the outputs at $u_1,u_2$ by their sum, and if $S_v(\mathcal S)$ admits error $b$, so does
  $S_v(\mathcal S'')$.
  \item \emph{(Pins and projections.)} Pinning a physical element in $\mathcal S$ projects it away in $S_v(\mathcal S)$, and
  projecting it away in $\mathcal S$ pins it in $S_v(\mathcal S)$. Both preserve the property that $S_v$ admits error $b$.
  \item \emph{(The dual amalgam.)} Let $\Gamma_{\mathrm{in}}$ be a finite multigraph with $\Theta_0\subseteq V(\Gamma_{\mathrm{in}})$ and $E(\Gamma_{\mathrm{in}})\cap
  E_{\mathrm{ph}}=\emptyset$, and let $V=\set{(w,\nabla a'):a'\in\F_2^{V(\Gamma_{\mathrm{in}})},\ (w,a'|_{\Theta_0})\in\mathcal S}$. If $S_v(\mathcal S)$
  admits error $b$, then $V^\perp$ is within distance $b$ of a graphic amalgam across $E_{\mathrm{ph}}$ and $E(\Gamma_{\mathrm{in}})$.
\end{enumerate}
\end{lemma}

\begin{proof}
We use that $\dist$ does not increase when both spaces are intersected with a common subspace or mapped by a common
linear map (\cref{lem:prelim:dist}, \cref{lem:arith:basic}(2)), and is unchanged by products with a common space, since
dimensions add. Pair-generating relations are preserved by products on disjoint elements, by replacing two outputs by their sum, and by
equating two outputs and dropping both (\cref{lem:dist:display}(2)), and by zero pins and projections of physical elements, directly from the definition.

(1) Since $x\T\nabla a'=(\mathrm{Inc}\,x)\T a'$, a triple $(y,x,v')$ lies in $S_v(\mathcal S')$ if and only if
\begin{equation}\label{eq:diskapp:disk-test}
  y\T w+(\mathrm{Inc}\,x+v')\T a'=0\quad\text{whenever }(w,a'|_{\Theta_0})\in\mathcal S .
\end{equation}
If $(y,v)\in S_v(\mathcal S)$ and $\mathrm{Inc}\,x+v+v'=0$, the left side equals $y\T w+v\T a'|_{\Theta_0}=0$. Conversely,
assume \eqref{eq:diskapp:disk-test}. Taking $w=0$ and any $a'$ that vanishes on $\Theta_0$ shows that $\mathrm{Inc}\,x+v'$
vanishes off $\Theta_0$; let $v$ be its restriction to $\Theta_0$. Every $(w,a)\in\mathcal S$ arises with some $a'$ extending
$a$, so \eqref{eq:diskapp:disk-test} says $y\T w+v\T a=0$, that is, $(y,v)\in S_v(\mathcal S)$.

This description is a product followed by equating and dropping outputs. For every edge $f$ take the relation
$\mathcal E_f=\set{(x_f,x_f,x_f)}$ with the physical element $f$ and one output for each of its two ends, and for every vertex $q$
of $\Gamma$ the relation $\mathcal P_q$ without physical elements whose outputs are the ends of edges at $q$, an output $q_0$ if
$q\in\Theta_0$, and an output $q_1$ if $q\in\Theta_1$, consisting of all even vectors on these outputs. In the product of
$S_v(\mathcal S)$ with all $\mathcal E_f$ and $\mathcal P_q$, equate each end output of $\mathcal E_f$ with the same end output in
$\mathcal P_q$, and each output $q_0$ with the output of $S_v(\mathcal S)$ at $q$, dropping both each time; the outputs $q_1$
remain. The result is $S_v(\mathcal S')$ by the description above, with $v'$ read on the outputs $q_1$. Each $\mathcal E_f$ is
the graph of a map sending its unit vector to a pair, and each $\mathcal P_q$ is spanned by pairs, so both are even pair-generating
relations. If $\hat S$ is an even pair-generating relation within $b$ of $S_v(\mathcal S)$, the same operations applied to $\hat S$ give a pair-generating
relation $\hat S'$ within $b$ of $S_v(\mathcal S')$. It is even: for an element of $\hat S'$ arising from $(y,v)\in \hat S$, summing the vertex
conditions over all vertices gives $\abs{v}+\abs{v'}\equiv\sum_q(\mathrm{Inc}\,x)_q\equiv0$, since every edge has two ends,
and $v$ is even.

(2) The system $\mathcal S''$ is, up to renaming the coordinates, the section of $\mathcal S$ by $a(u_1)=a(u_2)$. For
$(w,a'')\in\mathcal S''$ with associated $a$ and any $v''$ on $\Theta_0''$, put $\tilde v=v''$ off $u$, $\tilde v(u_1)=v''(u)$ and
$\tilde v(u_2)=0$; then $y\T w+(v'')\T a''=y\T w+\tilde v\T a$. So $(y,v'')\in S_v(\mathcal S'')$ if and only if $(y,\tilde v)$ is
orthogonal to the section, that is, $(y,\tilde v)\in S_v(\mathcal S)+\F_2(0,e_{u_1}+e_{u_2})$. Hence $(y,v'')\in S_v(\mathcal S'')$
if and only if some $(y,v)\in S_v(\mathcal S)$ agrees with $v''$ off $\set{u_1,u_2}$ and has $v(u_1)+v(u_2)=v''(u)$,
which is the first claim. Summing two outputs is a linear map that preserves pair-generating relations and the parity of the outputs,
so the error bound is preserved.

(3) Let $q$ be a physical element. The orthogonal complement of the section $\set{(w,a)\in\mathcal S:w_q=0}$ is
$S_v(\mathcal S)+\F_2e_q$, and on the remaining elements this is the projection of $S_v(\mathcal S)$. The orthogonal complement of
the projection of $\mathcal S$ consists of the vectors of $S_v(\mathcal S)$ that vanish at $q$, which is the section of
$S_v(\mathcal S)$. Sections and projections of physical elements preserve even pair-generating relations and do not increase $\dist$.

(4) As in (1), $(y,z)\in V^\perp$ if and only if $y\T w+(\mathrm{Inc}\,z)\T a'=0$ whenever $(w,a'|_{\Theta_0})\in\mathcal S$. Taking
$w=0$ and $a'$ zero on $\Theta_0$ shows that $z$ lies in the space $\mathcal F_{\Gamma_{\mathrm{in}}}$ of vectors with even degree at every vertex
of $\Gamma_{\mathrm{in}}$ off $\Theta_0$, and then the condition says $(y,\mathrm{bd}\,z)\in S_v(\mathcal S)$, where $\mathrm{bd}\,z$ is the restriction of
$\mathrm{Inc}\,z$ to $\Theta_0$. So $V^\perp=\set{(y,z):z\in\mathcal F_{\Gamma_{\mathrm{in}}},\ (y,\mathrm{bd}\,z)\in S_v(\mathcal S)}$. The map $\mathrm{bd}$ is
even on $\mathcal F_{\Gamma_{\mathrm{in}}}$, since $\abs{\mathrm{Inc}\,z}$ is even. It sends every elementary vector $z$ of $\mathcal F_{\Gamma_{\mathrm{in}}}$ to weight at
most two: if $\mathrm{bd}\,z\ne0$, a vertex of odd degree in $z$ lies in a component of the subgraph $z$ that contains a second
vertex of odd degree, which lies in $\Theta_0$, and a path in $z$ between the two lies in $\mathcal F_{\Gamma_{\mathrm{in}}}$, so it is $z$.

The last paragraph of the proof of \cref{prop:amalgam:transport} in \cref{sec:diskapp:transport} uses only that the
relation $S_*$ there is matched with an even map $p$ that sends elementary vectors to weight at most two, and that $S_*$ is
within $b$ of an even pair-generating relation. Applied to $S_v(\mathcal S)$ and the map $\mathrm{bd}$ on $\mathcal F_{\Gamma_{\mathrm{in}}}$, it shows that
$V^\perp$ is within distance $b$ of a graphic amalgam across $E_{\mathrm{ph}}$ and $E(\Gamma_{\mathrm{in}})$.
\end{proof}

We next state the two tests at a linked boundary. Fix $k\ge0$. Let $c_2(k)$ and $c_3(k)$ be the bounds of
\cref{thm:amalgam:tests}(2),(3), $b_1(\cdot)$ the function of \cref{thm:amalgam:tests}(1), and $b_2(\cdot)$ that of
\cref{prop:amalgam:transport}(1). Let $m_0$ and $c'$ be the numbers given by \cref{lem:amalgam:sample} for $c=c_2(k)$, put
$p=\max(3,\lceil m_0/4\rceil)$, and
\begin{equation}\label{eq:diskapp:disk-eL}
  b_L(k)=\max\bigl(b_1(c_3(k)+1),\,b_2(c'),\,4p\bigr).
\end{equation}

\begin{lemma}[Tests at a linked boundary]\label{lem:diskapp:disk-linked}
Let $\mathcal S\le\F_2^{E_{\mathrm{ph}}}\times\F_2^{\Theta_0}$ be a free and translation invariant system, let $\Gamma$ be a finite multigraph
with $\Theta_0\subseteq V(\Gamma)$ and $E(\Gamma)\cap E_{\mathrm{ph}}=\emptyset$, and suppose that
$V_\Gamma=\set{(w,\nabla a'):a'\in\F_2^{V(\Gamma)},\ (w,a'|_{\Theta_0})\in\mathcal S}$ has $\layers(V_\Gamma)\le k$.
\begin{enumerate}
  \item \emph{(Apex test.)} Let $\Theta_0=X\cup\set o$, and let $\Gamma$ consist of a grid with $n'\ge2$ vertices per side whose
  vertices avoid $\Theta_0$, an edge from $o$ to every vertex of its top row, and vertex-disjoint paths from the vertices of
  $X$ to distinct top vertices that avoid $o$ and meet the grid only at their last vertices. Then $S_v(\mathcal S)$ admits
  error $b_L(k)$.
  \item \emph{(Annulus test.)} Let $\Theta_0=X$ be a cyclic list of $d\ge1$ distinct vertices. If $d<4p$, then $S_v(\mathcal S)$
  admits error $d$, whatever $\Gamma$ is. If $d\ge4p$, suppose that $\Gamma$ is embedded in a closed annulus on the sphere, with
  the vertices of $X$ on the outer boundary circle in their circular order, that $\Gamma$ has $d$ vertex-disjoint paths from
  the vertices of $X$ to vertices on the inner boundary circle, and that $\Gamma$ has at least $(d+2)(p+1)$ vertex-disjoint
  nested cycles in the open annulus, each separating the two boundary circles. Then $S_v(\mathcal S)$ or $S_g(\mathcal S)$ admits
  error $b_L(k)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Minors do not increase the layer number (\cref{lem:arith:basic}(5)). In a space of edge differences, contracting an edge
is a zero pin of its element (the two ends get equal potentials) and deleting it is a projection.

(1) Let $\mathcal R,\mathcal N$ and the charts $T^I$ be as in \cref{lem:diskapp:disk-systems}. If $X=\emptyset$, the only column of $T^I$
is the one at $o$, which is zero since $\mathcal N\ones=0$, so $S_v(\mathcal S)$ is already an even pair-generating relation. Otherwise fix a
column basis $I$. Contract every path, which identifies each $x\in X$ with a top vertex $\tau(x)$, and pin the physical
elements outside $I$. By \cref{lem:diskapp:disk-systems}(2) the result is the space of all
$(w_I,\nabla a')$ on $I$ and the edges of the grid and the apex edges, where $a'$ is a potential on the grid and $o$ and
$w_I=T^I a$ for $a(x)=a'(\tau(x))$ and $a(o)=a'(o)$. Since $T^I\ones=0$,
\[
  T^I a=\sum_{x\in X}T^I[\,\cdot\,,x]\,\bigl(a'(\tau(x))+a'(o)\bigr)=M\xi(a'),
\]
where $\xi(a')$ lists the differences of $a'$ along the apex edges and $M$ has the column $T^I[\,\cdot\,,x]$ at the top
vertex $\tau(x)$ and zero columns at the other top vertices. This is the space of \cref{thm:amalgam:tests}(3), with layer
number at most $k$, so $\spd(M)\le c_3(k)$. Deleting zero columns does not change $\spd$, so $\spd(T^I[\,\cdot\,,X])\le c_3(k)$.
Restoring the column at $o$ adds a matrix of rank at most one: if $T^I[\,\cdot\,,X]=A'+B$ with rows of $A'$ of
weight at most two, then $T^I=(A'\;0)+(B\;\,T^I[\,\cdot\,,o])$. So $\spd(T^I)\le c_3(k)+1$ for every $I$, and
\cref{lem:diskapp:disk-systems}(3) shows that $S_v(\mathcal S)$ admits error $b_1(c_3(k)+1)$.

(2) Let $d<4p$, and let $V$ consist of the pairs $(y,0)$ with $y$ in the projection of $S_v(\mathcal S)$ to $E_{\mathrm{ph}}$; it is an even
pair-generating relation, since its outputs vanish. Let $K_0$ be the set of elements of $S_v(\mathcal S)$ with zero outputs. Then $K_0\le
V\cap S_v(\mathcal S)$, and both $\dim V$ and $\dim S_v(\mathcal S)$ exceed $\dim K_0$ by at most $d$, the number of outputs. So
$\dist(V,S_v(\mathcal S))\le d$.

Let $d\ge4p$. By \cref{lem:diskapp:disk-systems}(4), $\mathcal S$ is the solution space of a system $\mathcal Rw=\mathcal Hu(a)$, and $V_\Gamma$ is
the space $\set{(\nabla a,w):\mathcal Rw=\mathcal Hu(a)}$ of \cref{lem:amalgam:cylinder}, where $a$ ranges over the potentials on $V(\Gamma)$. The
hypotheses of that lemma hold with $t=p+1$ (the paths start at the vertices of $X$, listed in their circular order), and
$p\ge3$, $d\ge4p$. So for every column basis $I$ and every set $J$ of $4p$ gaps, $V_\Gamma$ has as a minor the space of
\cref{thm:amalgam:tests}(2) on the grid with $p+1$ vertices per side, read by the matrix $(P^I)_J$ on the perimeter
differences in the cyclic order of $J$. (If this order runs counterclockwise, note that $\spd(\cycd P)$ and $\lmd(P)$ do not
change when the cyclic order of the columns is reversed, since $\cycd$ then yields the same columns up to order.) That
space has layer number at most $k$, so $\spd(\cycd(P^I)_J)\le c_2(k)$ or $\lmd((P^I)_J)\le c_2(k)$. Since $4p\ge m_0$ and
$P^I$ has $d\ge4p$ columns, \cref{lem:amalgam:sample}(2) gives $\spd(\cycd P^I)\le c'$ or $\lmd(P^I)\le c'$, for every
$I$. By \cref{prop:amalgam:transport}(1), $S_v(\mathcal S)$ or $S_g(\mathcal S)$ admits error $b_2(c')$.
\end{proof}

The disk case needs three properties about polygonal drawings. Polygonal closed disks and their interiors are as in
\cref{sec:disk:gm}; all drawings lie in $\R^2$.

\begin{lemma}[Gluing disks]\label{lem:diskapp:disk-glue}
Let $\mathbb D',\mathbb D''$ be polygonal closed disks in the sphere such that $\vartheta=\mathbb D'\cap\mathbb D''$ is an arc
contained in $\partial\mathbb D'\cap\partial\mathbb D''$. Then $\mathbb D'\cup\mathbb D''$ is a polygonal closed disk whose boundary is
the union of the closures of $\partial\mathbb D'\setminus\vartheta$ and $\partial\mathbb D''\setminus\vartheta$.
\end{lemma}

\begin{proof}
Let $s_1,s_2$ be the ends of $\vartheta$, and let $\vartheta_1$ and $\vartheta_2$ be the closures of $\partial\mathbb D'\setminus\vartheta$
and $\partial\mathbb D''\setminus\vartheta$, arcs from $s_1$ to $s_2$.
Since $\vartheta_1\cap\vartheta_2\subseteq\mathbb D'\cap\mathbb D''=\vartheta$, the curve $C=\vartheta_1\cup\vartheta_2$ is a polygonal simple closed
curve. The set $\operatorname{int}\mathbb D'$ is connected and disjoint from $C$, because it misses $\mathbb D''$; let $\mathbb E$ be the
closure of the side of $C$ that contains it. The interior points of $\vartheta$ lie in the closure of $\operatorname{int}\mathbb D'$ and
not on $C$, so $\vartheta$ is an arc in $\mathbb E$ with its ends on $\partial\mathbb E$ and its interior in $\operatorname{int}\mathbb E$. By
\cref{lem:disk:jordan}, $\mathbb E$ is the union of two closed disks $\mathbb E_1,\mathbb E_2$ that meet exactly in $\vartheta$, with
boundaries $\vartheta\cup\vartheta_1$ and $\vartheta\cup\vartheta_2$, and each $\operatorname{int}\mathbb E_i$ is a side of its boundary curve. The
connected set $\operatorname{int}\mathbb D'$ misses $\vartheta$, so it lies in $\operatorname{int}\mathbb E_1$ or in $\operatorname{int}\mathbb E_2$. In the
second case it lies in the side of $\partial\mathbb D''$ that misses $\mathbb D''$, so that side is $\operatorname{int}\mathbb E_2$; but this side
contains the interior points of $\vartheta_1$, which lie on $C=\partial\mathbb E$, a contradiction. So $\operatorname{int}\mathbb D'$ is the side
$\operatorname{int}\mathbb E_1$ of $\partial\mathbb D'$, and $\mathbb E_1=\mathbb D'$. The side $\operatorname{int}\mathbb E_2$ of $\partial\mathbb D''$ misses
$\operatorname{int}\mathbb D'$, whereas the other side of $\partial\mathbb D''$ contains it; so $\mathbb E_2=\mathbb D''$ and $\mathbb E=\mathbb D'\cup\mathbb D''$.
\end{proof}

\begin{lemma}[Contracting edges of disjoint cycles]\label{lem:diskapp:disk-contract}
Let a finite multigraph $\Gamma$ be drawn polygonally in the sphere, let $C_1,\dots,C_q$ be pairwise vertex-disjoint cycles of
$\Gamma$, and let $F$ be a set of edges of these cycles that contains no whole $C_i$. For every neighborhood $\operatorname{Nb}$ of the
drawing of $F$, the multigraph $\Gamma/F$ has a polygonal drawing with the following properties.
\begin{enumerate}
  \item It agrees with the drawing of $\Gamma$ outside $\operatorname{Nb}$, and edges of $\Gamma$ without an end in $V(F)$ keep their drawing.
  \item Each $C_i/F$ is a cycle (possibly a loop), drawn as a polygonal simple closed curve, and two points outside $\operatorname{Nb}\cup C_i$
  lie on the same side of $C_i/F$ if and only if they lie on the same side of $C_i$.
\end{enumerate}
\end{lemma}

\begin{proof}
Subdivide every edge of $F$ at its bends and replace $F$ by the set of resulting straight segments; this changes neither
$\Gamma/F$ nor the hypotheses. We contract one segment $s=[u,v]$ at a time, subdividing again where the drawing has acquired
new bends, and keep all changes inside $\operatorname{Nb}$. Since $s$ lies on a cycle $C=C_i$ that still has an edge outside $F$, $C$ has
length at least two and $u\ne v$. Every segment of the drawing that contains $u$ or $v$ has it as an end. Let $\tau>0$ be
less than a third of the distance from $s$ to every segment containing neither $u$ nor $v$, to every vertex other than $u$
and $v$, and to every end of a segment other than $u$ and $v$, and so small that the $3\tau$-neighborhood of $s$ lies in $\operatorname{Nb}$. Let $\mathbf d$ be the unit vector from
$u$ to $v$ and $\mathbf n$ a unit normal, and let $Q$ be the rectangle with corners $u-\tau\mathbf d\pm\tau\mathbf n$ and
$v+\tau\mathbf d\pm\tau\mathbf n$. It is convex, contains $s$ in its interior, and lies within $2\tau$ of $s$, hence in $\operatorname{Nb}$.
A segment containing neither $u$ nor $v$ misses $Q$. A segment $\sigma\ne s$ with an end at $u$, say, does not contain $v$, since
two segments with the same ends coincide; its other end lies outside $Q$, so $\sigma\cap Q$, a segment by convexity, is an
initial segment of $\sigma$ from the interior point $u$ to a point of $\partial Q$, and $\sigma$ crosses $\partial Q$ exactly
once. So $Q$ meets the drawing only in $s$ and in an initial straight segment of every other edge end at $u$ or $v$. Draw the merged vertex at the midpoint $m$ of $s$, keep the drawing outside
$Q$, and inside $Q$ join $m$ by straight segments to the points where the other edge ends at $u$ and $v$ leave $Q$. These
segments meet only at $m$, since their other ends are distinct points of $\partial Q$, so the drawing is again polygonal, and
property~(1) holds for this step. The cycles $C_j$ with $j\ne i$ miss $Q$, since they avoid $u$ and $v$.

Let $p$ and $q$ be the points where the edges of $C$ at $u$ and at $v$ other than $s$ leave $Q$. Then $\alpha=C\cap Q$ is the
arc $[p,u]\cup s\cup[v,q]$, and the new curve $C^*$ equals $C$ outside $Q$ and meets $Q$ in the arc $\alpha^*=[p,m]\cup[m,q]$.
Both arcs run through the interior of $Q$ between the same ends on $\partial Q$, so $C^*$ is a polygonal simple closed curve.
Let $\vartheta_1,\vartheta_2$ be the two open arcs of $\partial Q\setminus\set{p,q}$. By \cref{lem:disk:jordan}, $Q\setminus\alpha$ has two
components $K_1\supseteq\vartheta_1$ and $K_2\supseteq\vartheta_2$. Each is connected and disjoint from $C$, so it lies in one side of $C$.
They lie in different sides: a point of $\alpha$ other than $p,q$ is a boundary point of both sides of $C$ and has a neighborhood
contained in $K_1\cup K_2\cup\alpha$. Let $A_1\supseteq\vartheta_1$ and $A_2\supseteq\vartheta_2$ be the two sides of $C$. Now let $z\notin Q\cup C$. If $z\in A_1$, a path in $A_1$ from $z$ to a point of $\vartheta_1$, stopped when it
first meets $Q$, reaches $\vartheta_1$, since it avoids $C$ and $\vartheta_2\subseteq A_2$; so $z$ is joined to $\vartheta_1$ by a path in
$\mathbb S^2\setminus(\operatorname{int}Q\cup C)$. Conversely such a path shows $z\in A_1$. The same holds for $C^*$, with the sides $A_1^*$ and
$A_2^*$ of $C^*$ containing $\vartheta_1$ and $\vartheta_2$, and $\mathbb S^2\setminus(\operatorname{int}Q\cup C)=\mathbb S^2\setminus(\operatorname{int}Q\cup C^*)$. Hence
$A_i\setminus Q=A_i^*\setminus Q$, which gives property~(2) for this step. Composing the steps proves the lemma, since every
polygon $Q$ lies in $\operatorname{Nb}$ and the cycle images keep at least one edge outside $F$.
\end{proof}

\begin{lemma}[Thickening arcs]\label{lem:diskapp:disk-thicken}
Let a finite multigraph $\Gamma$ be drawn polygonally in the sphere, let $\mathbb D^+$ be a polygonal closed disk, and let $\Xi$ be the drawing of a subgraph of $\Gamma$ such that $\mathbb D^+\cap \Xi$ is a finite set $Y_0$ of vertices, all on $\partial \mathbb D^+$. Let
$P_1,\dots,P_\ell$ be pairwise vertex-disjoint paths of $\Gamma$ with no edges in $\Xi$, such that $P_i$ meets $\mathbb D^+$ only in its first
vertex $r_i$, which is not in $\Xi$, and meets $\Xi$ only in its last vertex $y_i$. Then every neighborhood of $\mathbb D^+\cup P_1\cup\dots\cup
P_\ell$ contains a polygonal closed disk $\mathbb D\supseteq \mathbb D^+\cup P_1\cup\dots\cup P_\ell$ with $\mathbb D\cap \Xi=Y_0\cup\set{y_1,\dots,y_\ell}$,
all these points lying on $\partial\mathbb D$.
\end{lemma}

\begin{proof}
For $\ell=0$ take $\mathbb D=\mathbb D^+$. Otherwise we add the paths one at a time. Suppose that the lemma holds for $\ell=1$, and let $\operatorname{Nb}$ be the given neighborhood. The
proof below for $\ell=1$ produces a disk $\mathbb D'=\mathbb D^+\cup\Pi$, where $\Pi$ lies within any prescribed distance $\rho_1>0$ of
$P_1$. Take $\rho_1$ less than the distance from $P_1$ to $P_2\cup\dots\cup P_\ell$ and so small that $\mathbb D'\subseteq \operatorname{Nb}$.
Then each $P_j$ with $j\ge2$ misses $\Pi$ and so meets $\mathbb D'$ only in $r_j$. Moreover $\mathbb D'\cap \Xi=Y_0\cup\set{y_1}$,
all on $\partial\mathbb D'$; so the hypotheses hold for $\mathbb D'$, the paths $P_2,\dots,P_\ell$, and $Y_0\cup\set{y_1}$ in place
of $Y_0$, and $\operatorname{Nb}$ is a neighborhood of $\mathbb D'\cup P_2\cup\dots\cup P_\ell$. So let $\ell=1$ and $P=P_1$, and
subdivide $P$ at its bends into straight segments $s_j=[c_{j-1},c_j]$, $j=1,\dots,t$, with $c_0=r_1$ and $c_t=y_1$. The
point $r_1$ lies on $\partial \mathbb D^+$, since it lies in $\mathbb D^+$ and the points of $s_1$ near it do not.

\emph{Choice of the sizes.} The sets $\mathbb D^+$ and $\Xi$ are compact, $P$ meets $\mathbb D^+$ only in $c_0$ and $\Xi$ only in $c_t$, and
$c_0\notin \Xi$. Fix $\rho>0$ smaller than a third of each of the following positive numbers: the length of every segment
$s_j$; the distance between any two nonadjacent segments; the distance from $s_2\cup\dots\cup s_t$ to $\mathbb D^+$ (if $t\ge2$);
the distance from $s_1\cup\dots\cup s_{t-1}\cup\set{c_0}$ to $\Xi$; and a number $\varepsilon_0$ such that the
$\varepsilon_0$-neighborhood of $\mathbb D^+\cup P$ lies in the given neighborhood. Then choose, in this order:
\begin{enumerate}
  \item a convex polygon $Q_0$ of diameter less than $\rho$ with $c_0$ in its interior, so small that $Q_0\cap\partial \mathbb D^+$
  consists of two straight segments from $c_0$ to $\partial Q_0$ (\cref{lem:diskapp:plane-local}(1)), and such that $s_1$ leaves
  $Q_0$ through the relative interior of a side; then $Q_0\cap\partial \mathbb D^+$ is an arc through the
  interior of $Q_0$ between two points of $\partial Q_0$, and by \cref{lem:disk:jordan} the closure $K_0$ of $Q_0\setminus \mathbb D^+$
  is a polygonal closed disk meeting $\mathbb D^+$ exactly in that arc;
  \item for $0<j<t$ a convex polygon $K_j$ of diameter less than $\rho$ with $c_j$ in its interior, such that $s_j$ and $s_{j+1}$
  leave it through relative interiors of sides;
  \item a width $w\in(0,\rho)$, below the distance from each \emph{middle part} (the part of a segment $s_j$ outside the interiors of
  the polygons at its ends, $Q_0$ standing for $K_0$) to $\mathbb D^+$, to $\Xi$ (except for the last middle part) and to every middle part
  and polygon $K_i$ not at an end of $s_j$;
  \item for $1\le j<t$ the convex quadrilateral of width $w$ along the middle part of $s_j$, with two opposite sides on
  $\partial K_{j-1}$ and $\partial K_j$ (inside the sides through which $s_j$ leaves them, for $w$ small), and the triangle along the middle part of $s_t$ with apex $y_1$ and base on
  $\partial K_{t-1}$, of apex angle so small that the triangle lies within $w$ of $s_t$ and that its angle at $y_1$ contains no
  direction of an edge of $\Xi$ at $y_1$.
\end{enumerate}
Each $K_j$ with $0<j<t$ meets only the segments $s_j$ and $s_{j+1}$, since every other segment is nonadjacent to one of them and
so at distance at least $3\rho$ from $c_j$, and each of these leaves the convex polygon $K_j$ through its boundary exactly once.
Likewise $Q_0$ meets only $s_1$, since $s_2\cup\dots\cup s_t$ is at distance at least $3\rho$ from $\mathbb D^+\ni c_0$. The polygons are pairwise disjoint, as their centers are at least $3\rho$ apart, and they miss
$\Xi$ and, apart from $K_0$, also $\mathbb D^+$, by the choice of $\rho$. By the choice of $w$, consecutive pieces meet exactly in the side or
base they share, which lies on the boundary of both, nonconsecutive pieces are disjoint, and the pieces other than $K_0$ miss
$\mathbb D^+$. The triangle meets $\Xi$ only in $y_1$: near $y_1$ the set $\Xi$ consists of segments from $y_1$ (\cref{lem:diskapp:plane-local})
whose directions lie outside the angle of the triangle, and away from a small ball around $y_1$ the triangle lies within $w$ of
the middle part of $s_t$ minus that ball, which is at positive distance from $\Xi$, once the apex angle is small enough.
All pieces lie within $\rho<\varepsilon_0$ of $P$, and $\rho$ can be taken below any prescribed $\rho_1$. Gluing $\mathbb D^+$ and the pieces in order, by \cref{lem:diskapp:disk-glue}, gives a
polygonal closed disk $\mathbb D$ with $\mathbb D\cap \Xi=Y_0\cup\set{y_1}$. The point $y_1$ is the apex of the triangle, and the points
of $Y_0$ lie on $\partial \mathbb D^+$ outside $K_0$, which is the only piece meeting $\mathbb D^+$; so all lie on $\partial\mathbb D$.
\end{proof}

For two disjoint vertex sets $Y,Y'$ of a graph, a $Y$--$Y'$ path is a path that meets $Y$ only in its first vertex and $Y'$
only in its last vertex. The cut space $\cut(\Gamma)\le\F_2^{E(\Gamma)}$ of a multigraph $\Gamma$ has dimension $\abs{V(\Gamma)}$
minus the number of components of $\Gamma$, and its projection onto the edge set of a forest is the whole space on those
edges, by integrating along the trees.

\begin{lemma}[Crossing paths and path-width]\label{lem:diskapp:disk-cross}
Let $c_{\mathrm{pw}}\ge0$ and $m\ge c_{\mathrm{pw}}+2$ be integers, let $\Gamma$ be a finite multigraph with
$\pw(\cut(\Gamma))\le c_{\mathrm{pw}}$, and let $Y_0,Y_1,\dots,Y_{m+1}$ be pairwise disjoint vertex sets, each inducing a connected subgraph, such that every
$Y_0$--$Y_{m+1}$ path meets every $Y_i$. Then
$\Gamma$ has at most $c_{\mathrm{pw}}+1$ vertex-disjoint $Y_0$--$Y_{m+1}$ paths.
\end{lemma}

\begin{proof}
Suppose that $P_1,\dots,P_r$ are vertex-disjoint $Y_0$--$Y_{m+1}$ paths with $r\ge c_{\mathrm{pw}}+2$; each has at least one edge. Fix an order
of $E(\Gamma)$ whose prefixes have connectivity at most $c_{\mathrm{pw}}$, and let $X$ be the shortest prefix that contains all edges of
some path, say of $P_a$. The last edge of $X$ lies on at most one path, so $P_a$ is the only path all of whose edges lie in $X$.
Call the edges in $X$ red and the others blue. For a minor $V'$ of $\cut(\Gamma)$ on a set $E'$ of edges we have
$\conn_{V'}(X\cap E')\le\conn_{\cut(\Gamma)}(X)\le c_{\mathrm{pw}}$ (\cref{lem:arith:basic}(4)). We find a connected minor graph $\Gamma'$ in
which both color classes are forests and whose cycle rank $\abs{E(\Gamma')}-\abs{V(\Gamma')}+1$ is at least $c_{\mathrm{pw}}+1$. This is a
contradiction: if $X'$ is the set of red edges of $\Gamma'$, then $\dim\proj{\cut(\Gamma')}{X'}=\abs{X'}$ and
$\dim\proj{\cut(\Gamma')}{(E(\Gamma')\setminus X')}=\abs{E(\Gamma')\setminus X'}$, so
$\conn_{\cut(\Gamma')}(X')=\abs{E(\Gamma')}-\abs{V(\Gamma')}+1$.

If no path has all its edges blue, contract a spanning tree of each of the connected subgraphs induced by $Y_0$ and $Y_{m+1}$ and
delete all edges and vertices not on the paths. The result $\Gamma'$ consists of $r$ internally disjoint paths between two vertices, with cycle
rank $r-1\ge c_{\mathrm{pw}}+1$. A cycle of $\Gamma'$ is the union of two of the paths, so a red cycle would need two paths all of whose edges
are red, and a blue cycle a path all of whose edges are blue; so both color classes are forests.

Otherwise some $P_b$ has all its edges blue. For $1\le i\le m$ the set $Y_i$ meets $P_a$ and $P_b$, and a shortest path in the
subgraph induced by $Y_i$ from $V(P_a)$ to $V(P_b)$ is a \emph{connector} $K_i$ whose inner vertices avoid $P_a\cup P_b$. The
connectors are pairwise disjoint, and none of their edges lies on $P_a$ or $P_b$. Let $\Gamma'$ be the subgraph $P_a\cup P_b\cup
K_1\cup\dots\cup K_m$; it is connected, and counting vertices and edges gives cycle rank $m-1\ge c_{\mathrm{pw}}+1$. Every cycle of $\Gamma'$
uses edges of both $P_a$ and $P_b$: in $\Gamma'$ without the edges of $P_b$, each connector ends at a vertex of degree one, so a cycle
there would lie in the path $P_a$, and symmetrically. Since all edges of $P_a$ are red and all edges of $P_b$ are blue, both color
classes are forests.
\end{proof}

\begin{proof}[Proof of \cref{thm:amalgam:disk}]
\emph{Constants.} Fix $k$ and let $p$ and $b_L=b_L(k)$ be as in \eqref{eq:diskapp:disk-eL}. Let $c_{\mathrm{conv}}(\cdot)$ be the function of
\cref{prop:amalgam:transport}(1) and $m_1,c_1$ the numbers of \cref{lem:amalgam:sample} for $c=c_{\mathrm{conv}}(b_L)$; put $m=\max(m_1,3)$ and
$c_*=\max(c_1,m)$. Put $t=5b_L+1$, $h=\max(2^m,4t)$, let $c_{\mathrm{pw}}=w(h)$ be the bound of \cref{thm:amalgam:bordered}, and put
$c_g=(c_{\mathrm{pw}}+3)(p+1)+1$, $c_L=(c_{\mathrm{pw}}+2)(c_g+2)+2$, and
\[
  b=\max\bigl(b_2(c_*),\,b_1(4t+1)\bigr),\qquad n_0=(2h+1)(c_L+2)+c_{\mathrm{pw}}+3 .
\]
All of these depend only on $k$. We prove the theorem with this $b$ and this $n_0$.

\emph{Exterior calculus.} Let $\mathcal S$ be the exterior system of a deep disk or an apex grid, so that \eqref{eq:diskapp:disk-glue}
holds. For a deep disk, $\mathcal S$ is the solution space of a system $\mathcal Rw=\mathcal Hu(a)$ on the cyclic list of the input cycle
(\cref{lem:diskapp:disk-systems}(4)). The inside graph $\Gamma_{\mathrm{in}}$ is embedded in the closed disk bounded by the input cycle, which
is a cycle of $\Gamma_{\mathrm{in}}$ of length at least two through exactly the listed vertices. So \cref{prop:amalgam:transport}(3) applies:
if $S_g(\mathcal S)$ admits error $b$, then $V$ is within $b$ of a graphic amalgam across the inside and the outside, and if
$S_v(\mathcal S)$ admits error $b$, then $V^\perp$ is within $b$ of such an amalgam. For an apex grid, \cref{lem:diskapp:disk-vertex}(4) with
$\Theta_0=B\cup\set o\subseteq V(\Gamma_{\mathrm{in}})$ shows that $V^\perp$ is within $b$ of such an amalgam if $S_v(\mathcal S)$ admits error $b$.

So let an instance with $n\ge n_0$ and $\layers(V)\le k$ be given, and suppose, for a contradiction, that $S_v(\mathcal S)$, and for a
deep disk also $S_g(\mathcal S)$, does not admit error $b$.

\emph{Virtual inputs for a deep disk.} Let $\mathcal R,\mathcal H$ and $P^I=\mathcal R_I^{-1}\mathcal H$ be as in \cref{lem:diskapp:disk-systems}(4). Call
$\min(\spd(\cycd P),\lmd(P))$ the \emph{cost} of a chart $P$. If every chart had cost at most $c_*$, then by
\cref{prop:amalgam:transport}(1) $S_v(\mathcal S)$ or $S_g(\mathcal S)$ would admit error $b_2(c_*)\le b$. So some column basis
$I$ has $\spd(\cycd P^I)>c_*$ and $\lmd(P^I)>c_*$. Since $\spd$ of a matrix is at most its number of columns, the input
cycle has more than $c_*\ge m$ vertices, and $P^I$ has at least $m$ columns. By \cref{lem:amalgam:sample}(2) for $c=c_{\mathrm{conv}}(b_L)$, some
set $J$ of $m$ gaps has $\spd(\cycd(P^I)_J)>c_{\mathrm{conv}}(b_L)$ and $\lmd((P^I)_J)>c_{\mathrm{conv}}(b_L)$. Choose a set $Q\subseteq I$ of rows containing
exactly one row index for each distinct row of $(P^I)_J$, so $\abs Q\le2^m$, and let $P'=P^I[Q,J]$. Removing repeated rows
does not change $\spd(\cycd\,\cdot\,)$ or $\lmd$, since a change of rank $r$ to row weight at most two, or to laminar
supports, on the remaining rows extends to the repeated rows by repeating its rows. So $\spd(\cycd P')>c_{\mathrm{conv}}(b_L)$ and $\lmd(P')>c_{\mathrm{conv}}(b_L)$.

\emph{Specialize} the interface by requiring the differences at the gaps outside $J$ to vanish. The potentials on the input cycle
are then constant on the $m$ runs of consecutive vertices between the gaps of $J$, and the specialized system $\mathcal S_{\mathrm{sp}}$
is a system on the cyclic list of runs, with gaps $J$. Fix $j_0\in J$, and let the \emph{inputs} $\mathcal I$ be the gaps of
$J\setminus\set{j_0}$, with the input map $\iota(a)=(u_j(a))_{j\in\mathcal I}$; the difference at $j_0$ is $\sum_{j\in\mathcal I}u_j(a)$,
since $u(a)$ is even. The \emph{final system} $\mathcal S_{\mathrm{fin}}=\set{(P'u_J(a),a)}$ on the physical elements $Q$ and the run
list satisfies $\spd(\cycd P')>c_{\mathrm{conv}}(b_L)$ and $\lmd(P')>c_{\mathrm{conv}}(b_L)$, so by the converse in \cref{prop:amalgam:transport}(1) \emph{neither of its
relations admits error $b_L$}.

\emph{Virtual inputs for an apex grid.} Let $\mathcal R,\mathcal N$ and $T^I=\mathcal R_I^{-1}\mathcal N$ be as in \cref{lem:diskapp:disk-systems}. If
$\spd(T^I)\le4t+1$ at every $I$, then $S_v(\mathcal S)$ admits error $b_1(4t+1)\le b$ by \cref{lem:diskapp:disk-systems}(3).
So some $I$ has $\spd(T^I)>4t+1$. Restoring a removed column raises $\spd$ by at most one, as in the proof of
\cref{lem:diskapp:disk-linked}(1), so $\spd(T^I[\,\cdot\,,B])>4t$. Over $\F_2$ the least rank of \cref{lem:disk:witness} with
$q=3$ is $\spd$, so that lemma gives a row set $Z$ with $\abs{Z}\ge\spd(T^I[\,\cdot\,,B])/4>t$ and three pairwise disjoint column sets $K_1,K_2,K_3\subseteq
B$ with every $T^I[Z,K_j]$ square and nonsingular. Choose $Q\subseteq Z$ with $\abs Q=t$. The rows of $T^I[Q,K_j]$ are
independent, so some $K_j'\subseteq K_j$ of size $t$ has $T^I[Q,K_j']$ nonsingular. Put $K'=K_1'\cup K_2'\cup K_3'$, of size $3t$.

\emph{Specialize} the interface by identifying every vertex of $B\setminus K'$ with $o$, which gives a system $\mathcal S_{\mathrm{sp}}$ on
$K'\cup\set o$. Let the inputs be $\mathcal I=K'$, with input map $\iota(a)=(a(x)+a(o))_{x\in K'}$. Since $T^I\ones=0$, the
\emph{final system} is $\mathcal S_{\mathrm{fin}}=\set{(\mathcal N'\iota(a),a)}$ on the physical elements $Q$, with $\mathcal N'=T^I[Q,K']$. Its vertex
relation is $\set{(y,(\mathcal N')\T y,\ones\T(\mathcal N')\T y)}$, with outputs on $K'$ and $o$. The projection $M$ of this relation to its
outputs has dimension $t$, and each $K_j'$ is a coordinate basis of $M$, since $T^I[Q,K_j']$ is nonsingular. If an even pair-generating
relation $\hat S$ were within $b_L$ of the vertex relation, the projection of $\hat S$ to its outputs would be spanned by vectors of weight at most
two and would be within $b_L$ of $M$, and \cref{lem:diskapp:count} would give $t\le5b_L$. So \emph{the vertex relation of
$\mathcal S_{\mathrm{fin}}$ does not admit error $b_L$}.

\emph{Responses.} In both settings the specialized potentials form a space on which $\iota$ is onto with kernel the constant
potentials, and $\mathcal S_{\mathrm{sp}}$ is free and translation invariant. Let $\Sigma=\set{(w,\iota(a)):(w,a)\in\mathcal S_{\mathrm{sp}}}$
be the \emph{specialized exterior}, a space on the outside elements and the input elements $\mathcal I$. The set $\mathfrak B_0=\mathcal I\cup
(E_{\mathrm{ph}}\setminus I)$ is a coordinate basis of $\Sigma$ that misses $Q\subseteq I$. Given values $\tau$ on $\mathcal I$ and arbitrary values
off $I$, the specialized potentials $a$ with $\iota(a)=\tau$ form one class modulo constants, on which $\mathcal Hu(a)$ (respectively $\mathcal Na$) is
constant. So $\mathcal Rw=\mathcal Hu(a)$ (respectively $\mathcal Rw=\mathcal Na$) has exactly one solution $w_I$, since $\mathcal R_I$ is invertible. For
a coordinate basis $\mathfrak B$ of $\Sigma$ with $\mathcal I\subseteq\mathfrak B$ and $\mathfrak B\cap Q=\emptyset$, the
\emph{response} $\rho_{\mathfrak B}\colon\F_2^{\mathcal I}\to\F_2^Q$ sends $\tau$ to the restriction to $Q$ of the element of $\Sigma$ that
equals $\tau$ on $\mathcal I$ and vanishes on $\mathfrak B\setminus\mathcal I$. Then:
\begin{enumerate}
  \item[(R)] pinning the elements of $\mathfrak B\setminus\mathcal I$ in $\mathcal S_{\mathrm{sp}}$ and projecting onto $Q$ gives the system
  $\set{(\rho_{\mathfrak B}(\iota(a)),a)}$.
\end{enumerate}
Indeed, for every specialized $a$ the element of $\Sigma$ with value $\iota(a)$ on $\mathcal I$ and zero on $\mathfrak B\setminus\mathcal I$ is
$(w,\iota(a))$ for some $(w,a')\in\mathcal S_{\mathrm{sp}}$ with $\iota(a')=\iota(a)$; then $a'-a$ is constant, so $(w,a)\in\mathcal S_{\mathrm{sp}}$
by translation invariance, and it is the only element over $a$ that vanishes on $\mathfrak B\setminus\mathcal I$. For $\mathfrak B_0$ the
response is $\tau\mapsto P'u_J$ (with $u_J$ the even vector on $J$ that extends $\tau$), respectively $\tau\mapsto \mathcal N'\tau$, so by (R) the
system obtained with $\mathfrak B_0$ is $\mathcal S_{\mathrm{fin}}$. By (R) again, \emph{every} admissible $\mathfrak B$ with
$\rho_{\mathfrak B}=\rho_{\mathfrak B_0}$ gives $\mathcal S_{\mathrm{fin}}$ as well.

\emph{The strip.} The observations $Q$ are at most $h$ outside elements. For a deep disk, the nested cycles $C_1,\dots,C_n$ of
\cref{def:disk:settings} run from the input cycle $C_0$ towards the rim. Every outside edge is drawn in the closed region between two consecutive cycles of the
sequence $C_0,\dots,C_n$, rim, or in two of them if it lies on some $C_i$; extra elements are not drawn. For an apex grid, an
ordinary outside edge touches at most two consecutive levels and a nonloop apex edge one level. We choose $1\le s<s+c_L\le n$ such that no element of $Q$ is drawn in the closed region between $C_s$ and $C_{s+c_L}$, or
respectively has an end in the levels $s,\dots,s+c_L$. This is possible: an element of $Q$ is drawn in at most two of the regions between
consecutive cycles, or has its ends in at most two levels, and $n\ge(2h+1)(c_L+2)$ leaves $2h+1$ disjoint candidate windows. The
\emph{horizontal} elements $E_{\mathrm h}$ are the edges of $C_s,\dots,C_{s+c_L}$, or
the ordinary outside edges with both ends in one of the levels $s,\dots,s+c_L$. The \emph{vertical} elements $E_{\mathrm v}$ are the other
outside edges drawn in that closed region, or the other outside edges that have an ordinary end and all of whose ordinary ends lie in these levels,
including the apex edges there. No element of $Q$ or $\mathcal I$ is horizontal or vertical. A vertex is \emph{strictly inside} the strip if it is
drawn strictly between $C_s$ and $C_{s+c_L}$, or lies in one of the levels $s+1,\dots,s+c_L-1$. Every outside edge at such a vertex is
horizontal or vertical, by planarity or by the level rule, and the extra readings do not depend on its potential.

\emph{Clearing the strip.} Among the coordinate bases $\mathfrak B$ of $\Sigma$ with $\mathcal I\subseteq\mathfrak B$, $\mathfrak B\cap
Q=\emptyset$ and $\rho_{\mathfrak B}=\rho_{\mathfrak B_0}$ (there is one, $\mathfrak B_0$) choose $\mathfrak B^*$ maximizing
$\abs{\mathfrak B\cap E_{\mathrm h}}-\abs{\mathfrak B\cap E_{\mathrm v}}$. For $q\in\mathfrak B^*$ let $\chi_q\in\Sigma$ be the element equal to the
unit vector $e_q$ on $\mathfrak B^*$; the chart of $\Sigma$ has the entries $A[q,f]=(\chi_q)_f$ for $f\notin\mathfrak B^*$. Put
$\bar F_{\mathrm v}=\mathfrak B^*\cap E_{\mathrm v}$ and $\bar F_{\mathrm h}=E_{\mathrm h}\setminus\mathfrak B^*$, and let
\[
  A'=A[\bar F_{\mathrm v},\bar F_{\mathrm h}],\qquad Y_{\mathrm{out}}=A[\mathcal I,\bar F_{\mathrm h}],\qquad Y_{\mathrm{in}}=A[\bar F_{\mathrm v},Q].
\]
We claim that $Y_{\mathrm{out}}[\,\cdot\,,J']\,A'[Z_{\mathrm r},J']^{-1}\,Y_{\mathrm{in}}[Z_{\mathrm r},\,\cdot\,]\ne0$ for every nonempty nonsingular square $A'[Z_{\mathrm r},J']$.
Otherwise let $\mathfrak B'=(\mathfrak B^*\setminus Z_{\mathrm r})\cup J'$. An element of $\Sigma$ vanishing on $\mathfrak B'$ is $\sum_{q\in Z_{\mathrm r}}\lambda_q\chi_q$ with
$\lambda\T A'[Z_{\mathrm r},J']=0$, so it is zero, and $\mathfrak B'$ is a coordinate basis, since $\abs{\mathfrak B'}=\abs{\mathfrak B^*}=\dim\Sigma$. It contains
$\mathcal I$ and misses $Q$. The element of $\Sigma$ equal to $\tau$ on $\mathcal I$ and zero on $\mathfrak B'\setminus\mathcal I$ is
$\sum_{q\in\mathcal I}\tau_q\chi_q+\sum_{q\in Z_{\mathrm r}}\lambda_q\chi_q$ with $\tau\T Y_{\mathrm{out}}[\,\cdot\,,J']+\lambda\T A'[Z_{\mathrm r},J']=0$, so
$\lambda\T=\tau\T Y_{\mathrm{out}}[\,\cdot\,,J']A'[Z_{\mathrm r},J']^{-1}$, and its value on $Q$ is
$\tau\T A[\mathcal I,Q]+\tau\T Y_{\mathrm{out}}[\,\cdot\,,J']A'[Z_{\mathrm r},J']^{-1}Y_{\mathrm{in}}[Z_{\mathrm r},\,\cdot\,]=\tau\T A[\mathcal I,Q]=\rho_{\mathfrak B^*}(\tau)$. So
$\rho_{\mathfrak B'}=\rho_{\mathfrak B_0}$, while the count increases by $2\abs{Z_{\mathrm r}}$, contradicting the choice of $\mathfrak B^*$. Since
$\abs{\mathcal I},\abs Q\le h$, \cref{thm:amalgam:bordered} gives $\pw(\row[\,\Id\mid A'\,])\le c_{\mathrm{pw}}$, where $\Id$ is the identity matrix on the rows $\bar F_{\mathrm v}$.

The \emph{strip moves} contract the horizontal basis elements $F_{\mathrm h}=\mathfrak B^*\cap E_{\mathrm h}$ and delete the vertical
nonbasis elements $F_{\mathrm v}=E_{\mathrm v}\setminus\mathfrak B^*$; on spaces they pin $F_{\mathrm h}$ and project away $F_{\mathrm v}$. We apply them to
the actual outside graph, with the interface unrestricted, and write $\Gamma^\star$ for the result. They are part of pinning
$\mathfrak B^*\setminus\mathcal I$ and projecting onto $Q$, and they commute with the specialization: pins and projections of physical elements act on disjoint sets of
elements (the pins on basis elements, the projections on nonbasis elements), so they commute with each other, and they
commute with sections in the potentials. Hence, by (R) for $\mathfrak B^*$:
\begin{enumerate}
  \item[(F)] if $\mathcal S^\star$ is the exterior system of $\Gamma^\star$, then specializing $\mathcal S^\star$, pinning
  $\mathfrak B^*\setminus(\mathcal I\cup F_{\mathrm h})$ and projecting onto $Q$ gives $\mathcal S_{\mathrm{fin}}$.
\end{enumerate}
No whole cycle $C_i$ lies in $F_{\mathrm h}$, since the readings around a cycle sum to zero on $\Sigma$, so its elements are dependent there.
For an apex grid the contractions merge vertices of one level only, so $\Gamma^\star$ again has levels, ordinary edges change the level
by at most one, and every level induces a connected subgraph. For a deep disk we draw $\Gamma^\star$ by \cref{lem:diskapp:disk-contract},
applied to the whole graph with the cycles $C_s,\dots,C_{s+c_L}$ and a neighborhood $\operatorname{Nb}$ of the drawing of $F_{\mathrm h}$ that misses the input
cycle, the inside, the rim, every vertex that is not an end of an edge of $F_{\mathrm h}$, every edge without such an end, and a point in the
interior of one edge outside $F_{\mathrm h}$ on each $C_i$. Such a neighborhood exists, since these sets are compact and disjoint from the drawing of
$F_{\mathrm h}$, edges meeting only at common ends. So every vertex that is not an end of an edge of $F_{\mathrm h}$ keeps its position and, by
\cref{lem:diskapp:disk-contract}(2), its side of each $C_i^\star$ it does not lie on, and every merged vertex lies on its cycle $C_i^\star$. The images $C_i^\star$ are then
pairwise vertex-disjoint cycles, each separating the input cycle from the rim, and $C_j^\star$ lies on the input side of $C_i^\star$ for
$j<i$, because the chosen points lie outside $\operatorname{Nb}$.

Let $\Gamma^\star_{\mathrm{str}}$ be the subgraph of $\Gamma^\star$ on the vertices strictly inside the strip and the edges of $\Gamma^\star$ with
both ends there; all its edges lie in $\bar F_{\mathrm v}\cup \bar F_{\mathrm h}$. We claim that $\cut(\Gamma^\star_{\mathrm{str}})$ is a projection of
$\row[\,\Id\mid A'\,]$, which is the projection onto $\bar F_{\mathrm v}\cup \bar F_{\mathrm h}$ of the elements of $\Sigma$ vanishing on
$\mathfrak B^*\setminus \bar F_{\mathrm v}$. Given a potential $\varphi$ on $V(\Gamma^\star_{\mathrm{str}})$, let $a'$ equal $\varphi$ on the vertices strictly
inside the strip (constant on the classes merged by $F_{\mathrm h}$) and zero elsewhere, and take the free part of the extra readings
zero. Its readings vanish on $\mathcal I$, on $F_{\mathrm h}$, and on every element that is neither horizontal nor vertical, so they give an
element of $\Sigma$ vanishing on $\mathfrak B^*\setminus \bar F_{\mathrm v}$, whose restriction to $E(\Gamma^\star_{\mathrm{str}})$ is $\nabla\varphi$.
Conversely, an element of $\Sigma$ vanishing on $F_{\mathrm h}$ comes from a potential constant on the merged classes, so its restriction is a
gradient of $\Gamma^\star_{\mathrm{str}}$. Restricting an order to a subset of elements does not increase prefix connectivities
(\cref{lem:arith:basic}(4)), so $\pw(\cut(\Gamma^\star_{\mathrm{str}}))\le c_{\mathrm{pw}}$.

\emph{Crossing bound.} Let $Y$ and $Y'$ be the vertex sets of two of the cycles $C_i^\star$ with $s<i<s+c_L$, or of two of the
levels $s+1,\dots,s+c_L-1$, with at least $c_{\mathrm{pw}}+2$ of these cycles or levels strictly between them. Each of them induces a connected
subgraph of $\Gamma^\star_{\mathrm{str}}$, and every $Y$--$Y'$ path of $\Gamma^\star_{\mathrm{str}}$ meets each cycle or level between them, by
separation, or since ordinary edges change the level by at most one. By \cref{lem:diskapp:disk-cross}, $\Gamma^\star_{\mathrm{str}}$ has at
most $c_{\mathrm{pw}}+1$ vertex-disjoint $Y$--$Y'$ paths.

\emph{The separator for an apex grid.} Let $\Gamma_{\mathrm{aug}}$ consist of the ordinary part of the outside graph of $\Gamma^\star$
together with the inside parts of the $n$ given paths from level $2n$ to the top vertices $Y_{\mathrm{top}}$ of the inside grid, in the
inside minor of \cref{def:disk:settings}; let $A_0$ be the level zero. Let $X$ be a minimum set of vertices meeting every
$A_0$--$Y_{\mathrm{top}}$ path of $\Gamma_{\mathrm{aug}}$, and $d=\abs X$. By Menger's theorem \cite[Theorem~3.3.1]{Diestel} there are $d$ vertex-disjoint $A_0$--$Y_{\mathrm{top}}$ paths, each meeting $X$ exactly once. Each of them
reaches the inside only through $B$, at level $3n$, so it contains a path from level $s+1$ to level $s+c_L-1$ with inner vertices strictly
between, which is a path of $\Gamma^\star_{\mathrm{str}}$. By the crossing bound, since $c_L\ge c_{\mathrm{pw}}+5$, $d\le c_{\mathrm{pw}}+1$. Since $n-1>c_{\mathrm{pw}}+1$, some level $\ell$ with $2n<\ell<3n$ contains no
vertex of $X$, and since $n>d$, some given path avoids $X$. That path passes through every level from $2n$ to $3n$ before it uses an inside
edge, and level $\ell$ induces a connected subgraph untouched by the strip moves, so every vertex of level $\ell$ reaches $Y_{\mathrm{top}}$
avoiding $X$. Let $\operatorname{Reach}$ be the set of vertices reachable from $A_0\setminus X$ in $\Gamma_{\mathrm{aug}}-X$. Then $\operatorname{Reach}$ misses level $\ell$, so it lies
in the levels below $\ell$. Every $x\in X$ lies in $A_0$ or is adjacent to $\operatorname{Reach}$ (its predecessor on its Menger path), so $X$ also lies
below level $\ell$; in particular $X\cap B=\emptyset$.

The \emph{new exterior} consists of the edges of $\Gamma^\star$ with an end in $\operatorname{Reach}$, including the apex edges at vertices of $\operatorname{Reach}$, and the extra elements. Its edges have
their ends in $\operatorname{Reach}\cup X\cup\set o$, and the extra readings depend on the potentials of level zero, which lies in $\operatorname{Reach}\cup X$, and of $o$. So, with potentials on $\operatorname{Reach}\cup X\cup\set o$, it
defines a free and translation invariant system $\mathcal S_{\mathrm{new}}$ with interface $X\cup\set o$. For each Menger path, its
\emph{tail} from its vertex in $X$ to $Y_{\mathrm{top}}$ avoids $\operatorname{Reach}$: a vertex of $\operatorname{Reach}$ on the tail would give an $A_0$--$Y_{\mathrm{top}}$ walk avoiding
$X$. So the tails use no edge of the new exterior. Let $\Gamma$ consist of the tails, the inside grid and one apex edge at each vertex of its top row. Its
vertices meet $\operatorname{Reach}\cup X\cup\set o$ exactly in $X\cup\set o$, since the given paths meet the grid only at their ends and the grid avoids
$B\cup\set o$. The space $V_\Gamma$ of \cref{lem:diskapp:disk-linked} for $\mathcal S_{\mathrm{new}}$ and $\Gamma$ is the space of all differences and
extra readings of the graph formed by the new exterior and $\Gamma$. It is a minor of $V$: apply the strip moves and the inside deletions
and contractions of \cref{def:disk:settings}, which keep the shared vertices distinct, and project onto these elements. Hence
$\layers(V_\Gamma)\le k$, and \cref{lem:diskapp:disk-linked}(1) shows that $S_v(\mathcal S_{\mathrm{new}})$ admits error $b_L$.

\emph{The separator for a deep disk.} Let $C'_0,C'_1,\dots,C'_{n_{\mathrm c}}$ be the cycles $C_{s+c_L-1}^\star$, $C_{s+c_L-2}^\star$, \dots, $C_{s+1}^\star$, numbered
from the rim side inwards, with $n_{\mathrm c}=c_L-2$. Let $\mathbb D^{\mathrm{out}}$ be the closure of the side of $C'_0$ containing the rim, $\mathbb D_j$ the closure of the side of
$C'_j$ containing the input cycle, and, for $1\le j\le n_{\mathrm c}$, $\Gamma_j$ the subgraph of $\Gamma^\star$ drawn in the closed annulus $\mathbb S^2\setminus(\operatorname{int}\mathbb D^{\mathrm{out}}\cup
\operatorname{int}\mathbb D_j)$. Let $\nu(j)$ be the largest number of vertex-disjoint $V(C'_0)$--$V(C'_j)$ paths in $\Gamma_j$. An initial segment of such a path in
$\Gamma_{j+1}$, up to its first vertex on $C'_j$, is such a path in $\Gamma_j$, so $\nu$ is nonincreasing. The vertices of $\Gamma_j$ lie on $C'_0$, on $C'_j$ or strictly between them, so they are images of vertices strictly inside the strip,
by the positions and sides just described, and $\Gamma_j$ is a subgraph of $\Gamma^\star_{\mathrm{str}}$. So for $j\ge c_{\mathrm{pw}}+3$ the crossing bound gives $\nu(j)\le c_{\mathrm{pw}}+1$. On the $n_{\mathrm c}-c_{\mathrm{pw}}-2$ indices $j\ge c_{\mathrm{pw}}+3$ the function $\nu$
takes at most $c_{\mathrm{pw}}+2$ values, each on an interval of indices. Since $n_{\mathrm c}-c_{\mathrm{pw}}-2=(c_{\mathrm{pw}}+2)(c_g+1)$ by the choice of $c_L$, there are
$j_a<j_b$ with $j_b-j_a\ge c_g$ and $\nu(j_a)=\nu(j_b)=:d\le c_{\mathrm{pw}}+1$. By Menger's theorem there is a set $X$ of $d$ vertices meeting every
$V(C'_0)$--$V(C'_{j_a})$ path of $\Gamma_{j_a}$, and $d$ vertex-disjoint such paths (\emph{Menger paths}), each meeting $X$ exactly once. Let $\operatorname{Reach}$ be
the set of vertices reachable from $V(C'_0)\setminus X$ in $\Gamma_{j_a}-X$; it misses $C'_{j_a}$, and $V(C'_0)\subseteq \operatorname{Reach}\cup X$.

\emph{The case $d=0$.} Then no path of the outside graph of $\Gamma^\star$ joins the input cycle to the rim. Such a path would meet $C'_0$
and $C'_{j_a}$, which separate the input cycle from the rim. A shortest subpath between a vertex of $C'_0$ and a vertex of $C'_{j_a}$ would have
its inner vertices and edges in one component of the complement of $C'_0\cup C'_{j_a}$, which touches both cycles and so is the open annulus
between them. It would be a $V(C'_0)$--$V(C'_{j_a})$ path of $\Gamma_{j_a}$. Let $\Gamma_C$ be the union of the components of the outside graph of $\Gamma^\star$ that meet the input
cycle, with all vertices of the input cycle added. The extra readings depend only on rim potentials and the free subspace, so
$\mathcal S^\star=\mathcal S_1\times\mathcal T$, where $\mathcal S_1=\set{(\nabla a',a'|_{C_0}):a'\in\F_2^{V(\Gamma_C)}}$ and $\mathcal T$ is a space of
readings that do not depend on the interface. Then $S_v(\mathcal S^\star)=S_v(\mathcal S_1)\times\mathcal T^\perp$, with zero outputs on the second
factor. By \cref{lem:diskapp:disk-vertex}(1), applied to the system $\set{(\emptyset,a):a\in\F_2^{V(C_0)}}$, whose vertex relation is $\set0$,
and to $\Gamma_C$ with $\Theta_0=\Theta_1=V(C_0)$, the relation $S_v(\mathcal S_1)$ is an even pair-generating relation. So $S_v(\mathcal S^\star)$ is an even
pair-generating relation and admits error $0\le b_L$; we continue with \emph{Returning} below.

\emph{The case $d\ge1$.} The \emph{new exterior} $E_{\mathrm{new}}$ consists of the outside edges of $\Gamma^\star$ with an end in $\operatorname{Reach}$, the edges of
$C'_0$, the edges drawn in $\mathbb D^{\mathrm{out}}$, and the extra elements. Let $\Gamma_{\mathrm{rest}}$ consist of the other outside edges of $\Gamma^\star$, with the
vertices of $X$ and of the input cycle added. A vertex of $\operatorname{Reach}$ has only edges of $E_{\mathrm{new}}$; a vertex drawn in $\operatorname{int}\mathbb D^{\mathrm{out}}$ has only edges
drawn in $\mathbb D^{\mathrm{out}}$; and the vertices of $C'_0$ lie in $\operatorname{Reach}\cup X$. So the vertices of $E_{\mathrm{new}}$ meet those of $\Gamma_{\mathrm{rest}}$ only in $X$, and
$E_{\mathrm{new}}$ defines a free and translation invariant system $\mathcal S_{\mathrm{new}}$ with interface $X$, the extra readings depending
on rim potentials only. An edge of $\Gamma_{\mathrm{rest}}$ is not drawn in $\mathbb D^{\mathrm{out}}$, so the drawing $\Xi$ of $\Gamma_{\mathrm{rest}}$ meets $\mathbb D^{\mathrm{out}}$ exactly in
$X\cap V(C'_0)$.

For $x\in X\setminus V(C'_0)$, the initial segment $\Pi_x$ of its Menger path up to $x$ starts at a vertex of $C'_0$ not in $X$, meets $\mathbb D^{\mathrm{out}}$ only
there, and has all vertices before $x$ in $\operatorname{Reach}$; so its edges lie in $E_{\mathrm{new}}$ and it meets $\Xi$ only in $x$. These segments are
vertex-disjoint. By \cref{lem:diskapp:disk-thicken} (with $\mathbb D^+=\mathbb D^{\mathrm{out}}$ and $Y_0=X\cap V(C'_0)$, which lies on $C'_0=\partial \mathbb D^{\mathrm{out}}$) there is a polygonal closed disk $\mathbb D_X$, inside a neighborhood of $\mathbb D^{\mathrm{out}}$ and
the segments that misses $\mathbb D_{j_b}$ (which contains the inside), with $\mathbb D_X\cap \Xi=X$ and $X\subseteq\partial\mathbb D_X$. We order $X$ cyclically along $\partial\mathbb D_X$.
By \cref{lem:disk:annulus}, $\mathbb S^2\setminus(\operatorname{int}\mathbb D_X\cup\operatorname{int}\mathbb D(C_0))$, where $\mathbb D(C_0)$ is the closed disk bounded by the input
cycle that contains the inside, is a closed annulus with boundary circles $\partial\mathbb D_X$ and the input cycle. It contains $\Gamma_{\mathrm{rest}}$,
which meets $\partial\mathbb D_X$ exactly in $X$ and the input cycle exactly in its vertices; the input cycle edges are inside elements and are not edges
of $\Gamma_{\mathrm{rest}}$.

Let $\Pi_1,\dots,\Pi_d$ be vertex-disjoint $V(C'_0)$--$V(C'_{j_b})$ paths in $\Gamma_{j_b}$. The initial segment of $\Pi_i$ up to its first vertex on
$C'_{j_a}$ is a $V(C'_0)$--$V(C'_{j_a})$ path of $\Gamma_{j_a}$, so it contains a vertex of $X$; as $\abs X=d$, every $\Pi_i$ contains exactly one
vertex $x_i$ of $X$. The \emph{tail} $\eta_i$ of $\Pi_i$ from $x_i$ avoids $\operatorname{Reach}$: if a vertex of $\operatorname{Reach}$ were on $\eta_i$, the part of $\eta_i$ from it to
its next vertex on $C'_{j_a}$ would lie in $\Gamma_{j_a}$ and avoid $X$, and $C'_{j_a}$ would contain a vertex of $\operatorname{Reach}$. A tail uses no edge of $C'_0$,
since both ends of such an edge lie in $\operatorname{Reach}\cup X$ and $\eta_i$ contains only $x_i$ from $X$, and no edge drawn in $\mathbb D^{\mathrm{out}}$, since $\Pi_i$ lies in
$\Gamma_{j_b}$. So the tails are paths of $\Gamma_{\mathrm{rest}}$, and so are the \emph{additional cycles} $C'_{j_a+1},\dots,C'_{j_b-1}$, which lie
on the input side of $C'_{j_a}$ and so avoid $\operatorname{Reach}$ and $\mathbb D^{\mathrm{out}}$. Let $\Gamma$ be the union of the tails and the additional cycles, drawn in the closed
annulus $\mathbb S^2\setminus(\operatorname{int}\mathbb D_X\cup\operatorname{int}\mathbb D_{j_b})$ (\cref{lem:disk:annulus}). The tails run from $x_1,\dots,x_d$ on $\partial\mathbb D_X$
to vertices on $C'_{j_b}$. The $j_b-j_a-1\ge(c_{\mathrm{pw}}+3)(p+1)\ge(d+2)(p+1)$ additional cycles are vertex-disjoint and nested in the open
annulus, each separating $\partial\mathbb D_X$ from $C'_{j_b}$, since $\mathbb D_X$ is connected, misses them and meets $C'_0$, which lies on their rim side.
The vertices of $\Gamma$ meet those of $E_{\mathrm{new}}$ exactly in $X$, so the space $V_\Gamma$ of \cref{lem:diskapp:disk-linked} for
$\mathcal S_{\mathrm{new}}$ and $\Gamma$ is the space of differences and extra readings of the graph formed by $E_{\mathrm{new}}$ and $\Gamma$, a minor of
$V$ (apply the strip moves and project). Hence $\layers(V_\Gamma)\le k$, and \cref{lem:diskapp:disk-linked}(2) shows that $S_v(\mathcal S_{\mathrm{new}})$
or $S_g(\mathcal S_{\mathrm{new}})$ admits error $b_L$.

\emph{Returning to the observations.} For a deep disk with $d\ge1$, $\mathcal S^\star$ arises from $\mathcal S_{\mathrm{new}}$ by adjoining the
differences of $\Gamma_{\mathrm{rest}}$, with the vertices of the input cycle, in their order, as the new list, since the two parts share only $X$. By
\cref{prop:amalgam:transport}(2), applied in the annulus between $\partial\mathbb D_X$ and the input cycle, the vertex or the gap relation of
$\mathcal S^\star$ admits error $b_L$, whichever of the two did for $\mathcal S_{\mathrm{new}}$. For an apex grid, $\mathcal S^\star$ arises from
$\mathcal S_{\mathrm{new}}$ by adjoining the graph $\Gamma_{\mathrm{rest}}$ of the outside edges of $\Gamma^\star$ without an end in $\operatorname{Reach}$, with $X$, $B$ and $o$
added, as in \cref{lem:diskapp:disk-vertex}(1) with $\Theta_0=X\cup\set o$ and $\Theta_1=B\cup\set o$: the new edges miss $\operatorname{Reach}$, and the vertices of
$X$, which are not in $B$, get no new outputs. So $S_v(\mathcal S^\star)$ admits error $b_L$. With the case $d=0$, in all cases the vertex relation of
$\mathcal S^\star$, or for a deep disk its vertex or its gap relation, admits error $b_L$.

Now specialize. For a deep disk, setting the differences at the gaps outside $J$ to zero pins these outputs of the gap relation, and for the
vertex relation it identifies the vertices of each run, which sums their outputs. These are the relations of the system on the run list, since a
specialized potential is a potential on the runs. For an apex grid the identifications sum outputs. Pinning an output and summing two outputs preserve
even pair-generating relations and do not increase $\dist$ (\cref{lem:dist:display}(2), \cref{lem:diskapp:disk-vertex}(2)). Finally pin the elements of
$\mathfrak B^*\setminus(\mathcal I\cup F_{\mathrm h})$ and project onto $Q$; this preserves the error bound by the last part of
\cref{prop:amalgam:transport}(2), or by \cref{lem:diskapp:disk-vertex}(3), also when the pins restrict the potentials. The inputs remain free,
since they belong to the basis $\mathfrak B^*$, and by (F) the result is $\mathcal S_{\mathrm{fin}}$. So a relation of $\mathcal S_{\mathrm{fin}}$ admits
error $b_L$, which contradicts the virtual inputs. This proves the theorem.
\end{proof}

\section{Proofs for Section~\ref*{sec:approx}}\label{app:approx}

This appendix proves \cref{lem:approx:tree}, the invariance behind
\cref{lem:approx:sign}, and \cref{thm:approx:lift}. Notation is that of
\cref{sec:approx}.

\subsection{Proof of Lemma~\ref*{lem:approx:tree}}\label{app:approx:tree}

We apply \cref{thm:dist:sumtree} to the given TU matrix. It returns a tree
with $O(\abs E)$ bags, and every element of $E$ occurs in exactly one bag.
Removing a tree edge leaves two subtrees, whose bags hold the elements of a set
$X$ and of $\bar X$. The edge carries a separator $\partial X$ of size $0$, $1$
or $3$, with one copy at each of its two bags; the separators at one bag are disjoint.
The subtree containing $X$ represents a binary matroid on $X\cup \partial X$, its \emph{side}; we write
$V_X$ for its binary row space, so that $V_X^\perp$ is its cycle space
(binary kernel). The same applies to every subtree, with the separators
of the tree edges leaving it treated as real elements: it is itself a tree
of sums whose bags satisfy the hypotheses of \cref{cor:dist:sumtree}. By
\cref{cor:dist:sumtree}(1) the binary kernel of the input consists of the
vectors $(x|X,x'|\bar X)$ with $x\in V_X^\perp$, $x'\in V_{\bar X}^\perp$ and $x|\partial X=x'|\partial X$.
By \cref{cor:dist:sumtree}(2), $V_X^\perp$ projects onto $\F_2^{\partial X}$. The
restrictions to $\partial X$ of its vectors vanishing on $X$ form $\allow_{\partial X}^\perp$, which is
$0$ if $\abs{\partial X}\le1$ and the line of $(1,1,1)$ if $\abs{\partial X}=3$. Passing to
orthogonal complements inside $\F_2^{\partial X}$ by \eqref{eq:prelim:dual}, so that
$\proj{V_X}{\partial X}=(\sect{V_X^\perp}{\partial X})^\perp=\allow_{\partial X}$ and
$\sect{V_X}{\partial X}=(\proj{V_X^\perp}{\partial X})^\perp=0$, this says:
\begin{equation}\label{eq:approx:sideprops}
 \proj{V_X}{\partial X}=\allow_{\partial X},\qquad\text{and every }w\in V_X\text{ with }w|X=0\text{ has }w|\partial X=0 .
\end{equation}
Here $\allow_{\partial X}$ is as in \cref{sec:approx}, and $r=\dim\allow_{\partial X}\in\{0,1,2\}$.

\begin{stepclaim}[Joining row spaces]\label{claim:approx:join}
At a tree edge with separator $\partial X$ and sides $X,\bar X$, the space $V$ is
the join of $V_X$ and $V_{\bar X}$, and $\conn_V(X)=r\le2$. The same holds
inside every subtree.
\end{stepclaim}

\begin{proof}
Let $f=(f_1,f_2)$ be a vector on $X\cup\bar X$ orthogonal to the binary
kernel described above. The functional
$(k_1,k_2)\mapsto f_1\cdot k_1|X+f_2\cdot k_2|\bar X$ on $V_X^\perp\times V_{\bar X}^\perp$
vanishes on the kernel of the mismatch map
$(k_1,k_2)\mapsto k_1|\partial X-k_2|\partial X$, which is onto $\F_2^{\partial X}$; so it is $s$
applied to the mismatch for some $s\in\F_2^{\partial X}$. Hence $(f_1,s)\perp V_X^\perp$ and
$(f_2,s)\perp V_{\bar X}^\perp$, that is, $f$ is the join of a vector of $V_X$
and a vector of $V_{\bar X}$ with the same reading $s$. Conversely every
such join is orthogonal to that kernel. So $V$ is the join. The connectivity
is \cref{cor:dist:sumtree}(3): $\conn_V(X)=\abs{\partial X}-\dim\allow_{\partial X}^\perp=r$.
\end{proof}

\begin{stepclaim}[Joining TU matrices]\label{claim:approx:tujoin}
Let $T_1$ on $X\cup \partial X$ and $T_2$ on $\bar X\cup \partial X$ be TU matrices whose
binary row spaces $V_1,V_2$ satisfy $\proj{V_1}{\partial X}=\allow_{\partial X}\supseteq\proj{V_2}{\partial X}$
and the second part of \eqref{eq:approx:sideprops} for $V_1$. Then a TU
matrix of full row rank on $X\cup\bar X$ whose binary row space is the
join of $V_1$ and $V_2$ is computed in polynomial bit time.
\end{stepclaim}

\begin{proof}
Discard dependent rows of $T_1$ and $T_2$; this keeps them TU and keeps
their row spaces. For $r=0$ take the direct sum of $T_1$ restricted to $X$
and $T_2$ restricted to $\bar X$, after discarding dependent rows.
Otherwise the ports have rank $r$ in $T_1$. If $r=2$, the three port
columns of each $T_i$ sum to zero modulo two. In $T_1$ they form a
circuit, and circuit vectors of a TU matrix have entries $\pm1$. In $T_2$
they form a circuit, or one of them is zero and the other two are
parallel, hence equal up to sign, or all are zero. In each case, after
changing the signs of port columns of both matrices, the third port column
is the sum of the first two. Normalize $T_1$ on a column basis consisting
of $r$ ports and physical elements. The rows at the physical basis elements
vanish on these ports, hence on all ports, since readings on $\partial X$ are
determined by those on a basis of $\allow_{\partial X}$. After signing rows and port
columns, $T_1$ becomes $\begin{psmallmatrix}T&0\\A&J_r\end{psmallmatrix}$.
Write $T_2=[C\mid PJ_r]$ with $P$ the first $r$ port columns of $T_2$, and
form
\[
 M=\begin{pmatrix}T&0\\PA&C\end{pmatrix}.
\]
Its binary row space is the join: a row combination $(y,z)$ of $M$ is the
join of the vector of $T_1$ with coefficients $(y,zP)$ and the vector $z$
of $T_2$, whose readings agree. Every vector of the join arises in this
way, since a vector of $V_1$ with readings equal to those of $zT_2$ has
coefficients $zP$ on the port rows. The matrix $M$ has full row rank: if
$(y,z)M=0$, then $zC=0$ and $yT+zPA=0$. So the combination of the rows
of $T_1$ with coefficients $(y,zP)$ is $(0,zPJ_r)$, a vector of the
rational row space of $T_1$ supported on $\partial X$. That section is zero, since
by \cref{lem:approx:tu}(b) its binary reduction is the section of $V_1$ on
$\partial X$, which is zero by \eqref{eq:approx:sideprops}. So $zPJ_r=0$, hence
$zP=0$, then $yT=0$ and $y=0$, and finally $zT_2=0$ and $z=0$, because
$T$ and $T_2$ have full row rank. A nonsingular maximal minor of $M$ uses
a column basis $B'$ of $T$ among its columns in $X$. Subtracting
combinations of the rows of $T$ from the lower rows clears $PA$ on $B'$,
and a selected column $j\in X\setminus B'$ then has lower part $PAz$,
where $z$ is the circuit of $T$ on $B'\cup\{j\}$ with $z_j=1$. By
\cref{lem:approx:test}, $Az$ is zero or $\pm$ a column of $J_r$, so $PAz$
is zero or $\pm$ a port column of $T_2$. So the minor is, up to sign, a
maximal minor of $T_2$, and lies in $\{0,\pm1\}$. A matrix of full row rank
whose nonzero maximal minors are $\pm1$ has a TU chart at every column
basis, by \cref{lem:approx:tu}(a).
\end{proof}

\begin{proof}[Proof of \cref{lem:approx:tree}]
The bound $\conn_V(X)\le2$ at every tree edge is \cref{claim:approx:join}.
Fix a node $c$ and let $E_0$ be its elements. Applying
\cref{claim:approx:join} at the tree edges at $c$ in turn, inside the
subtrees that remain, shows that $V$ is the join of the row space $V_0$ of
the bag at $c$ and the row spaces $V_j$ of the sides away from $c$.
Property (a) is \eqref{eq:approx:sideprops} for these sides.

The binary row space of every bag projects into $\allow_{\partial X}$ on each of its
separators $\partial X$: in a graphic bag a cut vector has even weight on a
triangle, in a cographic bag a cycle vector has even weight on a star, and
the separators of an $R_{10}$ bag are singletons or empty. For (b), the side
containing $c$ at the edge with separator $\partial X_j$ projects onto $\allow_{\partial X_j}$
by \eqref{eq:approx:sideprops}; this projection is contained in
$\proj{V_0}{\partial X_j}$, which is contained in $\allow_{\partial X_j}$ by the bag fact. So
$\proj{V_0}{\partial X_j}=\allow_{\partial X_j}$.

A TU matrix for $V_j$ is obtained from the TU bag matrices of the branch by
\cref{claim:approx:tujoin}, gluing in order of decreasing distance from
$c$. At each gluing along a separator $\partial X$, the first matrix is the side
already assembled beyond $\partial X$, which satisfies \eqref{eq:approx:sideprops},
and the second is the bag on the near side of $\partial X$, possibly already glued
with some of its other children. The binary row space of the second
projects into $\allow_{\partial X}$, since it is contained in the projection of that bag
by the bag fact.

By \cref{thm:dist:sumtree} the bag at $c$ is of one of three kinds. If it
is a parallel extension of $R_{10}$, it has rank five, and its separators
are singletons or empty; this is the first alternative of (c). If it is
graphic, $V_0$ is the cut space of its loopless graph
(\cref{thm:dist:sumtree}(1)); a port of size one is a nonloop edge, and a
port triple is a triangle on three distinct vertices. This is the second alternative for $V$.

Suppose the bag at $c$ is cographic, on a connected loopless graph $H_c$
(\cref{thm:dist:sumtree}(2)), so $V_0$ is the cycle space of $H_c$ and
$V_0^\perp$ its cut space. A port triple $\partial X$ is the star at a vertex $u_0$
of degree three, its \emph{star center}. Its three edges are not loops, and they end at distinct
vertices $u_1,u_2,u_3$. Indeed two parallel star edges would form a cycle
of $H_c$, a vector of $V_0$ supported on $\partial X$; extended by zero vectors of
the other branches it would be a nonzero vector of the side of
$E\setminus X_j$ supported on the separator, against
\eqref{eq:approx:sideprops}. Two star centers are not adjacent, and no
$u_i$ is a star center, because an edge between two star centers would lie
in two separators of the bag, which are disjoint. By
\cref{cor:dist:sumtree}(1), $V^\perp$ is the join of $V_0^\perp$ and the
kernels $V_j^\perp$ of the sides, with exact agreement on the
separators. For a singleton separator $\partial X$, \cref{cor:dist:sumtree}(2) gives
$\proj{V_j^\perp}{\partial X}=\F_2^{\partial X}=\allow_{\partial X}$ and shows that a vector of $V_j^\perp$ vanishing on
$X_j$ vanishes on $\partial X$; so $V_j^\perp$ with a TU matrix obtained from one of $V_j$
by passing to the complementary chart already has property (a), and the
port is a nonloop edge of $H_c$. For a port triple $\partial X$, both $V_0^\perp$
(the cut of the vertex $u_0$) and $V_j^\perp$ contain the vector $(1,1,1)$
supported on $\partial X$, so tuples whose readings on $\partial X$ differ by $(1,1,1)$ can
be corrected. Hence $V^\perp$ is also the join in which readings
$a\in\F_2^{\partial X}$ are replaced by $\zeta(a)=(a_1+a_3,\,a_2+a_3,\,a_1+a_2)$,
whose kernel is the line of $(1,1,1)$ and whose image is the even triples.
On the center, a potential $\phi$ gives star readings $\phi(u_i)-\phi(u_0)$
and recoded readings $\phi(u_1)-\phi(u_3)$, $\phi(u_2)-\phi(u_3)$,
$\phi(u_1)-\phi(u_2)$: the cut readings of the triangle on $u_1,u_2,u_3$.
So we delete every star center $u_0$ (its edges are exactly the ports) and
add the triangle on its neighbors. The new graph has cut space equal to
the recoded center, its singleton ports are nonloops, and its port
triples are triangles on distinct vertices.

It remains to give the recoded branches at port triples TU matrices with
properties (a) and (b). Let $M$ be a TU matrix of $V_j^\perp$, obtained from one
of $V_j$ by passing to the complementary chart. Since $V_j^\perp$ projects onto
$\F_2^{\partial X}$, the ports have rank three; normalize $M$ on them and physical
elements to $\begin{psmallmatrix}T&0\\A&I_3\end{psmallmatrix}$. The rational
row space of $M$ contains a vector supported on $\partial X$ with entries $\pm1$
there (its section on $\partial X$ has binary reduction spanned by $(1,1,1)$ and
$\mur=1$, by \cref{lem:approx:tu}(b)); after changing signs of port columns
and port rows it is $(0,1,1,1)$, so $yT+a_1+a_2+a_3=0$ for some $y$, where
$a_i$ are the rows of $A$. Replace the readings $\rho$ by the rational recoding
$(\rho_1-\rho_3,\rho_2-\rho_3,\rho_1-\rho_2)$. The port rows become $(a_i,\zeta(e_i))$,
and the third is minus the sum of the first two minus $yT$, since
$\zeta(1,1,1)=0$. So the recoded space is the row space of
\[
 M'=\begin{pmatrix}T&0\\a_1&(1,0,1)\\a_2&(0,1,-1)\end{pmatrix}.
\]
For a circuit $z$ of $T$, the vector $Az$ lies in $\{0,\pm1\}^3$: as in the
proof of \cref{lem:approx:test}, completing $Az$ by two columns of $I_3$
gives a maximal minor of $M$ equal to $\pm(Az)_i$. Its entries sum to
$-yTz=0$; so $Az$ is $0$ or $\pm(e_i-e_k)$, and $(a_1z,a_2z)$ is $0$,
$\pm e_1$, $\pm e_2$ or $\pm(e_1-e_2)$. After negating the second port row
and the second port column, these become the columns of $J_2$ up to sign,
and $M'$ becomes $\begin{psmallmatrix}T&0\\A'&J_2\end{psmallmatrix}$, which
is TU by \cref{lem:approx:test}. Its binary row space is the recoded $V_j^\perp$.
A vector with zero physical part comes from a vector of $V_j^\perp$ supported on
$\partial X$, whose recoded reading is $\zeta(1,1,1)=0$, and the readings range
over $\zeta(\F_2^{\partial X})=\allow_{\partial X}$. This is the second alternative for
$V^\perp$, with the recoded kernels as the spaces $V_j$. All steps are
elimination and sign changes, in polynomial bit time
\cite[Section~2.1]{GroupIP}.
\end{proof}

\subsection{The invariance behind Lemma~\ref*{lem:approx:sign}}\label{app:approx:sign}

\begin{stepclaim}[Diagonal invariance]\label{claim:approx:diag}
Let $T,A,\hat T$ be as in \cref{lem:approx:sign}. If $\Psi$ is a rational diagonal
matrix with $(\row T)\Psi\subseteq\row\hat T$, then $(\row\hat T)\Psi\subseteq\row\hat T$.
\end{stepclaim}

\begin{proof}
Since $\row\hat T=(\ker\hat T)^\perp$, the hypothesis says $\Psi\ker\hat T\subseteq\ker T$
and the conclusion says $\Psi\ker\hat T\subseteq\ker\hat T$. The circuits of $\hat T$ span
$\ker\hat T$, so it suffices to show that $\Psi$ is constant on the support $F$ of
every circuit of $\hat T$. The matrix $\hat T$ is TU, so after changing the signs
of some columns the circuit is the indicator $\ones_F$. This change commutes with $\Psi$. We also change the signs
of the rows of $T$ whose pivot columns were changed; this keeps $T$ a chart and $A$ zero on its basis columns, so all
hypotheses still hold.

\emph{Pieces.} Let $z$ be a circuit of $T$ supported in $F$ and $i\in F$.
Then $\hat Tz=\hat T(z-z_i\ones_F)$, and $z-z_i\ones_F$ vanishes at $i$, so its
entries are the coordinates of $\hat Tz$ on a column basis of $\hat T$ containing
$F\setminus\{i\}$. This is also a column basis of the TU matrix
$\begin{psmallmatrix}T&0\\A&J_r\end{psmallmatrix}$, which has the same rows,
and $\hat Tz=\binom0{Az}$ is zero or a signed column of it
(\cref{lem:approx:test}); so these coordinates are $0$ or $\pm1$. Hence
$\abs{z_j-z_i}\le1$ on $F$, and $z$
is $\pm$ an indicator vector. Two such circuits with different supports are disjoint:
otherwise their difference has a conformal circuit \cite[Lemma~2.2]{GroupIP}
of $T$ in $F$, which is again an indicator and lies properly inside one of
them. Since $T\ones_F=0$, the vector $\ones_F$ is a sum of such
indicators $z_1,\dots,z_k$ of disjoint \emph{pieces} $F_1,\dots,F_k$
partitioning $F$. Every circuit of $T$ inside $F$ is $\pm$ one of the
$z_t$: it is $\pm$ an indicator, it meets some piece $F_t$, and two
such indicators with different supports are disjoint. Omitting one element $o_t$ from each piece
therefore leaves a set independent in $T$, since a circuit inside it would
be $\pm$ some $z_t$, whose support contains $o_t$. Extend it to a column basis; it contains no $o_t$, which depends on
the set, and the fundamental circuits of the omitted elements are the $z_t$.
So every vector of $\ker T$ supported in $F$ is a combination of the
$z_t$, that is, constant on each piece. As $T\Psi\ones_F=0$, we get $\Psi z_t=d_tz_t$ for
scalars $d_t$.

\emph{Joining pieces.} We write the argument for $r=2$; for $r=1$ the points below are $0$ and $1$, and for $r=0$ there is only one piece. Suppose $k>1$. The vectors $Az_t$ are nonzero and
sum to $A\ones_F=0$, with no proper nonempty subsum zero, by minimality
of $F$. Each is a difference of two of the affinely independent points
$0,e_1,e_1+e_2$ (\cref{lem:approx:test}), so they are the arcs of a
balanced directed graph on these points, which is connected by the
minimality. Let pieces $s,t$ have arcs with a common end. The graph of $T$
in the chart at the basis above is still connected: whether the graph of a chart is connected does not depend on the
basis, since a disconnected one exhibits the column matroid of $T$ as a direct sum. Take a shortest path in the new graph
between $o_s$ and $o_t$. As in the proof of \cref{lem:approx:subst},
coefficients $\pm1$ on its nonbasis elements $j_1=o_s,\dots,j_\ell=o_t$, in path order, give a circuit $z$ of $T$,
and every consecutive segment of these elements, with the same coefficients, gives a circuit as well. Let $f_m$ be the
fundamental circuit of $j_m$ at this basis, multiplied by $z_{j_m}$, and put $p_k=\sum_{m\le k}Af_m$, so $p_0=0$.
Then $p_k-p_i$ is the image under $A$ of the circuit $\sum_{i<m\le k}f_m$ of the segment $j_{i+1},\dots,j_k$, so
the partial sums differ pairwise by $0$ or by a
difference $w_a-w_b$ of two of the points $w_0=0$, $w_1=e_1$, $w_2=e_1+e_2$.
They form a translate of a set of the points or of their negatives. Indeed, if two distinct nonzero differences
$w_a-w_b$ and $w_c-w_d$ differ by a third one $w_e-w_f$, then $w_a+w_d+w_f=w_b+w_c+w_e$,
and affine independence makes the two multisets $\{a,d,f\}$ and
$\{b,c,e\}$ equal; as $a\ne b$ and $c\ne d$, either $a=c$ (a common
\emph{head}) or $a=e$ and then $d=b$ (a common \emph{tail}). So any two
distinct nonzero values $p_k-p_0$ share a head or a tail. If two of them
share a head $w_h$ with different tails, every other one shares the head $w_h$,
since it cannot share a tail with both; likewise for tails. So all nonzero
values are $w_h-w_b$ for one $h$, or all are $w_a-w_h$ for one $h$, and the
set of partial sums is $w_h$ minus a set of points or a set of points
minus $w_h$; with at most one nonzero value this is immediate. The first
and last steps are
$\pm Az_s$ and $\pm Az_t$, the images of the fundamental circuits of $o_s$
and $o_t$. Since a nonzero difference $w_a-w_b$ determines $a$ and $b$,
the two partial sums at each of these steps correspond to the two ends of
the arc of $s$, respectively of $t$. So the total $Az=p_\ell-p_0$ is $\pm$
the difference of an end of the arc of $t$ and an end of the arc of $s$.
As the two arcs share an end, this is an integer combination
$\lambda_sAz_s+\lambda_tAz_t$ with $\lambda_s,\lambda_t\in\{0,\pm1\}$. Then
$z-\lambda_sz_s-\lambda_tz_t\in\ker\hat T$, so $\Psi(z-\lambda_sz_s-\lambda_tz_t)\in\ker T$, hence $\Psi z\in\ker T$.
Being supported in $\operatorname{supp}z$, the vector $\Psi z$ is a multiple
$dz$, and the coordinates at $o_s$ and $o_t$ give
$d_s=d=d_t$. Connectivity of the arcs gives one scalar on $F$.
\end{proof}

\subsection{Proof of Theorem~\ref*{thm:approx:lift}}\label{app:approx:lift}

Write $V=\cut(H)$, and for an element set $A'$ write $\defect(A')$ for the defect
$\defect(\proj U{A'},\proj V{A'})$ of the pair of projections
(\cref{def:approx:defect}). By \cref{lem:approx:split}, $\defect(A')\le
\defect(U,V)\le2\beta'$ for every $A'$. For every $A'$,
\[
 \abs{\dim\proj U{A'}-\dim\proj V{A'}}\le \beta',
\]
since $\dim\proj U{A'}-\dim\proj{\bin U}{A'}\le\lfloor\log_2\mur(U)\rfloor$
by \cref{lem:prelim:minors}(iii), $\dim\proj U{A'}\ge\dim\proj{\bin U}{A'}$,
and $\abs{\dim\proj{\bin U}{A'}-\dim\proj V{A'}}\le\dist(\bin U,V)$ by
\cref{lem:prelim:dist}. Below, \emph{few} means at most an absolute
constant times $\beta'$ (zero if $\beta'=0$). Let $F^\circ$ be the set of nonloop
edges. Every output vanishes on the loops, and the space
$U^\circ=\proj U{F^\circ}\oplus0$ satisfies
$\dist(U,U^\circ)\le\dim U-\dim\sect U{F^\circ}=\dim\proj U{F\setminus F^\circ}\le \beta'$
by the displayed bound, since $\proj V{F\setminus F^\circ}=0$. Steps 1--6
work with nonloop element sets only.

\emph{Step 1 (star tests).} For a current set $A'$ of nonloop elements and
a vertex $v$, let $\operatorname{st}(v)$ be the set of elements of $A'$ at $v$ (the \emph{star}),
$U'=\proj U{A'}$ and $V'=\proj V{A'}$, the cut space of the graph with edge
set $A'$. The \emph{star test} at $v$ asks whether a chart of $\sect{U'}{\operatorname{st}(v)}$
has rows with disjoint supports covering $\operatorname{st}(v)$ and entries $\pm1$ there.
If the test fails, we delete $v$, that is, we replace
$A'$ by $A'\setminus \operatorname{st}(v)$. Each failure lowers $\defect(A')$ by at least one.
Indeed, put $X=A'\setminus \operatorname{st}(v)$ and $j=\dim\proj{U'}X-\dim\proj{\bin{U'}}X$, the
quantity $\varrho_X-\varrho^{(2)}_X$ of \eqref{eq:approx:rankloss} for $U'$ in place of $L$. As in the proof of \cref{lem:approx:split},
\cref{lem:approx:esplit}, the codimension $j$ and
\eqref{eq:approx:rankloss} give
\[
 \defect(X)\le\defect(A')-\dsym(\sect{\bin{U'}}{\operatorname{st}(v)},\sect{V'}{\operatorname{st}(v)})-j-2\lfloor\log_2\mur(\sect{U'}{\operatorname{st}(v)})\rfloor .
\]
If this is not smaller than $\defect(A')$, then $j=0$, $\mur(\sect{U'}{\operatorname{st}(v)})=1$, and
$\bin{(\sect{U'}{\operatorname{st}(v)})}=\sect{\bin{U'}}{\operatorname{st}(v)}=\sect{V'}{\operatorname{st}(v)}$. The space $\sect{V'}{\operatorname{st}(v)}$ is spanned
by the indicators of the sets of edges of $\operatorname{st}(v)$ from $v$ to each component of
the graph $(V(H),X)$, since a potential whose cut vector vanishes on $X$ is constant
on each of these components. A TU chart of $\sect{U'}{\operatorname{st}(v)}$ (\cref{lem:approx:tu}(a))
reduces to a chart of $\sect{V'}{\operatorname{st}(v)}$, whose rows are these indicators up to
the choice of basis; so its rows are $\pm1$ on disjoint groups covering
$\operatorname{st}(v)$, and the test passes.

\emph{Step 2 (six rounds).} We construct disjoint vertex sets
$X_1,\dots,X_6$ in turn. In round $i$, let $\Pi_i$ be the nonloop elements not
incident to $X_i$, starting with $X_i=\emptyset$; test every vertex
outside $X_1\cup\dots\cup X_i$ on its current star in $\Pi_i$, add it to
$X_i$ on failure, and restart, until all tests pass. By Step 1,
$\abs{X_i}\le2\beta'$. Put $X_\cup=\bigcup_iX_i$. (The sixth round defines $H'$ in Step 3; five charts are needed
for the pigeonhole argument at the end of Step 6.) Summing the chart rows of each
passing star gives a row for every vertex outside $X_\cup$, and these rows form
a signed incidence matrix $P_i$ on $\Pi_i$, whose rows lie in $\proj U{\Pi_i}$.
Modulo two $P_i$ is the incidence matrix of $H$ without the rows of $X_\cup$,
and a binary nonsingular minor has odd determinant, so
$\rank P_i\ge\dim\proj V{\Pi_i}-\abs{X_\cup}$ and $\dist(\proj U{\Pi_i},\row P_i)$
is few. If $\nu$ vertex-disjoint unbalanced cycles exist in $P_i$, then on their
edge set $F'$ the rows of $P_i$ have rank $\abs{F'}$, since around an unbalanced cycle
a combination of rows vanishing on its edges propagates a potential to
its negative. So $\dim\proj U{F'}\ge\abs{F'}$, while $\dim\proj V{F'}=\abs{F'}-\nu$;
hence $\nu\le \beta'$ by the bound on $\abs{\dim\proj U{A'}-\dim\proj V{A'}}$.

\emph{Step 3 (the part near $X_6$).} Let $H'$ be the union of the
components of $H-(X_1\cup\dots\cup X_5)$ that meet $X_6$. Let $A$ be the
nonloop elements with an end in $H'$, and $B$ the other nonloop elements.
Only vertices of $X_1\cup\dots\cup X_5$ meet both $A$ and $B$, so
$\conn_V(A)\le\abs{X_\cup}$: splitting each such vertex into a copy for $A$
and a copy for $B$ gives a graph whose cut space is
$\proj VA\oplus\proj VB$, and identifying the copies again lowers the
dimension by at most one per vertex. Replacing $U^\circ$ by
$\proj UA\oplus\proj UB$ costs
\[
 \dim\proj UA+\dim\proj UB-\dim\proj U{A\cup B}
 \le(\dim\proj VA+\dim\proj VB-\dim\proj V{A\cup B})+3\beta'
 \le\abs{X_\cup}+3\beta',
\]
by three applications of the bound on $\abs{\dim\proj U{A'}-\dim\proj V{A'}}$. On $B\subseteq \Pi_6$ we use the rows of $P_6$ at vertices
outside $H'$, restricted to $B$; as in Step 2 this is a signed incidence
matrix within few of $\proj UB$. It remains to treat $A$.

\emph{Step 4 (five charts on one forest).} For $i\le5$ let $A_i=A\cap \Pi_i$.
On $A_i$ only rows of $P_i$ at vertices of $H'$ contribute; we add rows at
the vertices of $X_6$ with arbitrary signs on their edges, and delete one
\emph{root} vertex from each component of $H'$. This changes few
dimensions. Fix a spanning forest $\Upsilon$ of $H'$; its edges lie in
every $A_i$, and in each modified $P_i$ its columns form a basis (delete
leaves). Switching row signs from the roots down, we may assume that the
column of a forest edge $t$ from a child to its parent is
$\alpha^i_t(e_{\mathrm{child}}-e_{\mathrm{parent}})$ with $\alpha^i_t=\pm1$.
Let $\tau_u$ be the indicator on $\Upsilon$ of the forest path from the root to $u$, and
$\Psi_\alpha=\operatorname{diag}(\alpha_t)$. By telescoping, the chart of the
modified $P_i$ on $\Upsilon$ has the column $\Psi_{\alpha^i}(x\tau_u+y\tau_v)$ for
an edge $uv$ inside $H'$ with entries $x,y$, and $\Psi_{\alpha^i}x\tau_u$ for an
edge leaving $H'$ at $u$. Only edges leaving $H'$ can be missing from some
$A_i$, and each is missing from exactly one. Each chart spans a space
within few of $\proj U{A_i}$, so on common elements two charts differ by a
matrix of few rank: both are identities on $\Upsilon$, so the rank of
their difference equals the distance of their row spaces.

\emph{Notation for Steps 5 and 6.} The nonforest edges of $A$ are
\emph{chords}, with both ends in $H'$, and \emph{leaving edges}, with one
end $u$ in $H'$ and the other in $X_1\cup\dots\cup X_5$. Chords lie in
all five sets $A_i$; a leaving edge is missing from exactly one. We write
$x^i,y^i$ for the entries of an edge in chart $i$ ($y^i$ absent for a
leaving edge). The \emph{path} of a chord $uv$ is the forest path from $u$
to $v$, whose highest vertex (nearest the root) is its \emph{top}; the path
of a leaving edge is the forest path from $u$ to the root. For a path $Q$
traversed from one end, let $\tau_Q$ be the vector on $\Upsilon$ that is
$+1$ on edges of $Q$ traversed from child to parent, $-1$ on edges
traversed from parent to child, and $0$ elsewhere; thus
$\tau_u-\tau_w=\tau_Q$ for the path $Q$ from $u$ to $w$. A chord with $x^i=y^i$
closes an unbalanced cycle with its path in the graph of chart $i$ before the
roots are dropped, since forest edges have sign $+1$ and the chord has
sign $-x^iy^i=-1$.

\emph{Step 5 (marked vertices).} We choose a set $\Xi$ of few vertices of
$\Upsilon$, the \emph{marked} vertices, in four stages.

(i) The roots are marked. Their number is the number of components of
$H'$, at most $\abs{X_6}$.

(ii) For each $i\le5$, let $\mathcal Q_i$ be the paths of the chords with
$x^i=y^i$. Repeat: choose a path in $\mathcal Q_i$ whose top is deepest,
mark its top, and discard from $\mathcal Q_i$ every path through
that top. The chosen paths are pairwise disjoint. Indeed, let $Q$ be chosen
with top $\vartheta$, and let $Q'$ be chosen later with top $\vartheta'$ and meet $Q$ at a
vertex $w$. Both $\vartheta$ and $\vartheta'$ are ancestors of $w$, and $\vartheta'$ is not deeper
than $\vartheta$ by the choice of $Q$, so $\vartheta$ lies on the forest path from $w$ up to
$\vartheta'$, which is part of $Q'$. Then $Q'$ was discarded, a contradiction. The
chosen paths with their chords form disjoint unbalanced cycles in the graph
of the modified $P_i$. The graph of $P_i$ has at most $\beta'$ of them (Step 2),
and restoring the rows at $X_6$ adds only cycles meeting $X_6$, so there
are at most $\beta'+\abs{X_6}$ chosen paths and as many new marked vertices. Every
path of $\mathcal Q_i$ contains a marked vertex.

\emph{Pieces.} For a chord whose path contains a marked vertex of stage (ii),
fix one such marked vertex $\vartheta$ (the same for all charts). Its \emph{pieces} are
the subpaths from $u$ to $\vartheta$ and from $v$ to $\vartheta$, and in every chart its
column is
\begin{equation}\label{eq:approx:pieces}
 \Psi_{\alpha^i}\bigl(x^i\tau_u+y^i\tau_v\bigr)
 =x^i\Psi_{\alpha^i}\tau_{u\to \vartheta}+y^i\Psi_{\alpha^i}\tau_{v\to \vartheta}+(x^i+y^i)\Psi_{\alpha^i}\tau_\vartheta .
\end{equation}
Every other chord has $y^i=-x^i$ in every chart, by (ii); its only piece is
its path from $u$ to $v$, and its column is $x^i\Psi_{\alpha^i}\tau_{u\to v}$.
The only piece of a leaving edge is its path, and its column is
$x^i\Psi_{\alpha^i}\tau_{u\to\mathrm{root}}$. In all cases a column is the sum
of its \emph{piece contributions} $x^i_\xi\Psi_{\alpha^i}\tau_\xi$, one for each
piece $\xi$ with its end sign $x^i_\xi\in\{x^i,y^i\}$, and a vector in the span
of $\{\Psi_{\alpha^i}\tau_\vartheta:\vartheta\in\Xi\}$. For a forest edge $t$ on a piece $\xi$,
we say that charts $i$ and $j$ \emph{disagree at} $(\xi,t)$ if
$\alpha^i_tx^i_\xi\ne\alpha^j_tx^j_\xi$.

(iii) Fix two charts $i\ne j$ and $\theta\in\{1,-1\}$, and let $\Upsilon_\theta$ be the set of forest edges with $\alpha^i_t=\theta\alpha^j_t$. On a
piece, the two charts disagree either at all edges of $\Upsilon_\theta$
or at none, according as $x^i_\xi\ne\theta x^j_\xi$ or not. Contract the edges
of $\Upsilon$ outside $\Upsilon_\theta$, write $\bar u$ for the image of
a vertex $u$ and $o$ for the root of the component containing $u$. Consider the difference $\psi_{ij}$ of the two
charts on their common elements, restrict it to the rows of $\Upsilon_\theta$, multiply the rows by $\alpha^i_t$, and apply the incidence map of
the contracted forest, which sends the indicator of the path from the root
to $\bar u$ to $e_{\bar u}-e_{\bar o}$. These operations do not increase
rank, so the result has few rank. On rows of $\Upsilon_\theta$ we have
$\Psi_{\alpha^j}=\theta \Psi_{\alpha^i}$, so the column of an edge $uv$ becomes
\begin{equation}\label{eq:approx:contracted}
 (x^i-\theta x^j)(e_{\bar u}-e_{\bar o})+(y^i-\theta y^j)(e_{\bar v}-e_{\bar o}),
\end{equation}
without the last term for a leaving edge. Each column has at most three
nonzero entries, and each column is a combination of the columns of a
column basis, so the union $\Sigma$ of all supports has size at most three
times the rank. Let $\Sigma^+$ be $\Sigma$ together with the images of the
marked vertices chosen so far.

We claim: if the charts disagree at $(\xi,t)$ for some $t\in\Upsilon_\theta$,
then both ends of the image of $\xi$ lie in $\Sigma^+$. The image of $\xi$ is a
path of positive length, since $\xi$ contains $t$. Consider first a piece
from $u$ to a marked vertex $\vartheta$ of a split chord; the piece from $v$ is
symmetric. Its far end $\bar \vartheta$ lies in
$\Sigma^+$. We have $\bar u\ne\bar v$, because $\bar \vartheta$ lies on the image of
the path from $u$ to $v$ and differs from $\bar u$. So if $\bar u\ne\bar o$,
the entry of \eqref{eq:approx:contracted} at $\bar u$ is $x^i-\theta x^j\ne0$,
and $\bar u\in\Sigma$; if $\bar u=\bar o$, it is the image of a root. For an
unsplit chord, $y^i-\theta y^j=-(x^i-\theta x^j)\ne0$, so the column is a
nonzero multiple of $e_{\bar u}-e_{\bar v}$ with $\bar u\ne\bar v$, and both
ends lie in $\Sigma$. For a leaving edge the column is a nonzero multiple of
$e_{\bar u}-e_{\bar o}$, and both ends lie in $\Sigma^+$.

Now take, in each component of the contracted forest, the smallest subtree
spanning the points of $\Sigma^+$ in it. Its leaves lie in $\Sigma^+$, so it
has fewer branch vertices than points of $\Sigma^+$. Cutting it at the
points of $\Sigma^+$ and at the branch vertices gives few \emph{chains},
paths whose interior vertices have degree two and lie outside $\Sigma^+$.
Each edge of the contracted forest is the image of a unique edge of
$\Upsilon_\theta$. For each chain we mark both ends, in
$\Upsilon$, of the edges of $\Upsilon_\theta$ whose images are the
first and the last edge of the chain. By the claim, the image of a disputed
piece runs between two points of $\Sigma^+$ inside the subtree, so it is a
concatenation of whole chains. Hence the first and the last edge of
$\Upsilon_\theta$ along a piece $\xi$ at which the charts disagree have
both of their ends in $\Xi$. We do this for all ten pairs $\{i,j\}$ and
both values of $\theta$; marked vertices added later only help, since the
property concerns specific edges.

(iv) Finally we add the branch vertices of the smallest subforest of
$\Upsilon$ spanning all marked vertices. Each stage adds few vertices, so
$\Xi$ is few.

\emph{Step 6 (one signing).} The \emph{segments} of a nonforest edge are
defined as follows. If its path contains no marked vertex (then it is an
unsplit chord), its only segment is the whole path. Otherwise its segments
are the subpaths from each end of the path up to the first marked vertex met
from that end, omitting empty ones; a leaving edge uses only the end $u$.
Each segment lies inside one piece, because every piece ends at a
marked vertex or at an end of the path. The \emph{end sign} $x^i_f$ of a segment
$f$ is the entry $x^i$ or $y^i$ of chart $i$ at the end where $f$ starts.
For $f$ inside the piece $\xi$ it equals $\pm x^i_\xi$, with the same sign for
all charts: the sign is negative only for the segment at $v$ of an unsplit
chord, where $y^i=-x^i$. So for $t\in f$ the charts disagree at $(\xi,t)$
exactly when $\alpha^i_tx^i_f\ne\alpha^j_tx^j_f$, and the piece
contribution of chart $i$ on $f$ is $x^i_f\Psi_{\alpha^i}\tau_f$, where $\tau_f$
is taken from the starting end of $f$.

\emph{No segment contains a disputed edge.} Suppose that charts $i,j$
disagree at $(\xi,t)$ with $t\in\Upsilon_\theta$ and that a segment $f$ of
the same edge, inside $\xi$, starts at an end $u$ of $\xi$ and contains $t$.
Let $t_1$ be the first edge of $\Upsilon_\theta$ along $\xi$ from $u$; it
lies on $f$ no later than $t$. By (iii) both ends of $t_1$ are marked,
in particular the end nearer to $u$. So the path contains a marked vertex, $f$
ends at the first marked vertex met from $u$, and this is at or before the near
end of $t_1$. Then $f$ contains neither $t_1$ nor $t$, a contradiction. The same argument from
the other end of an unsplit chord uses the last edge of $\Upsilon_\theta$ along $\xi$. So for every segment $f$ and edge $t\in f$, the number
$\sigma_{f,t}=\alpha^i_tx^i_f$ is the same for all charts $i$ that contain the
edge.

\emph{Factorization.} We want signs $\alpha_t$ for forest edges and
$\eta_f$ for segments with $\alpha_t\eta_f=\sigma_{f,t}$ whenever $t\in f$.
Let $\Gamma$ be the bipartite graph on forest edges and segments with an
edge $\{t,f\}$ of sign $\sigma_{f,t}$ whenever $t\in f$. Signs exist if and
only if every cycle of $\Gamma$ has sign product $1$: propagate the signs
along a spanning forest of $\Gamma$ and check each remaining edge, whose
fundamental cycle gives exactly its condition. Suppose a cycle with product
$-1$ exists, and let $C$ be a shortest one. Each chart $i$ supplies signs
$\alpha^i_t$ and $\eta_f=x^i_f$ for all segments of edges in $A_i$, so $C$
contains, for each $i\le5$, a segment of an edge missing from $A_i$. Such
an edge is a leaving edge missing from that chart only, so $C$ contains at
least five segments of leaving edges.

Call two forest edges \emph{adjacent} if they share a vertex outside
$\Xi$, and call the classes of the generated equivalence relation
\emph{regions}. A segment has no marked vertex in its interior, so its edges lie
in one region; two segments adjacent in $C$ share a forest edge. Hence all
forest edges in $C$ lie in one region $\Upsilon'$, a subtree of
$\Upsilon$ whose interior vertices are unmarked. At most two
marked vertices are incident to $\Upsilon'$. Indeed, three such marked vertices
$\vartheta_1,\vartheta_2,\vartheta_3$ lie in one component of $\Upsilon$, and the forest path
between any two of them runs inside $\Upsilon'$ with unmarked interior.
Their median, the common vertex of the three paths between them, is either
one of them, which is then an interior vertex of the path between the
other two, or a vertex of degree three in the subforest spanning the
marked vertices, which is marked by (iv). Both are impossible. Also each
marked vertex $\vartheta$ is incident to at most one edge of $\Upsilon'$. Indeed,
assign each edge of the component of $\Upsilon$ containing $\vartheta$ to a
component of $\Upsilon-\vartheta$: an edge at $\vartheta$ to the component of its other
end, and any other edge to the component containing it. Two edges sharing
a vertex other than $\vartheta$ get the same component, so all edges of one region
get the same component. Two edges $\vartheta w$ and $\vartheta w'$ get different components,
since $\Upsilon$ is a forest.

The path of a leaving edge ends at a root, which is marked, so each
leaving segment in $C$, which is nonempty, ends at a marked vertex incident to
$\Upsilon'$, and its last
edge is one of at most two edges. Among the five leaving segments of $C$,
three, say $f_1,f_2,f_3$, therefore share their last edge $t^*$. List the
segments of $C$ in cyclic order; there are at least five, so two of
$f_1,f_2,f_3$, say $f$ and $f'$, are not consecutive. They split $C$ into
two arcs from $f$ to $f'$, each of length at least four in $\Gamma$. Closing
each arc by the two edges $\{f',t^*\}$ and $\{t^*,f\}$ gives two closed
walks, each shorter than $C$. The product of their signs is the product
over $C$ times $(\sigma_{f,t^*}\sigma_{f',t^*})^2$, which is $-1$, so one of
the walks has product $-1$. Splitting a closed walk at a repeated vertex
splits it into two shorter closed walks whose products multiply to its
product, and a walk that goes back and forth along one edge has product
$1$. So one of these walks contains a cycle with product $-1$ shorter than
$C$, a contradiction.

\emph{The new matrix.} With these signs we define one signed incidence
matrix on $A$ without root rows. A forest edge $t$ has column
$\alpha_t(e_{\mathrm{child}}-e_{\mathrm{parent}})$. A chord whose path has no
marked vertex has column $\eta_f(e_u-e_v)$ for its segment $f$. Every other
chord has column $\eta_{f_u}e_u+\eta_{f_v}e_v$, and a leaving edge
$\eta_{f_u}e_u$, where $f_u,f_v$ are the segments at $u$ and $v$ (with an
arbitrary sign if a segment is empty). We compare its chart with chart $i$
on $A_i$, column by column. Split each piece $\xi$ of an edge at the first
marked vertices reached from its ends: $x^i_\xi\tau_\xi$ is the sum of the
$x^i_f\tau_f$ over the segments $f$ in $\xi$ and of $x^i_\xi$ times
$\pm(\tau_\vartheta-\tau_{\vartheta'})$ for marked vertices $\vartheta,\vartheta'$, or times $\tau_\vartheta$ for a leaving edge,
since $\tau_\vartheta-\tau_{\vartheta'}=\tau_{\vartheta\to \vartheta'}$ and $\tau_{\mathrm{root}}=0$. By \eqref{eq:approx:pieces}, the column of
chart $i$ is therefore $\sum_fx^i_f\Psi_{\alpha^i}\tau_f$ plus a vector in the
span of $\{\Psi_{\alpha^i}\tau_\vartheta:\vartheta\in\Xi\}$. By telescoping in the same way,
the column of the new chart is $\sum_f\eta_f\Psi_\alpha\tau_f$ plus a vector
in the span of $\{\Psi_\alpha \tau_\vartheta:\vartheta\in\Xi\}$. The two sums over segments
are equal, entry by entry, since $\alpha^i_tx^i_f=\sigma_{f,t}=\alpha_t\eta_f$.
Hence the difference of the two charts on $A_i$ has all its columns in a
space of dimension at most $2\abs\Xi$, which is few.

Let $P_A$ be the new matrix and $U_A=\proj UA$. Each
$\dist(\proj{U_A}{A_i},\proj{(\row P_A)}{A_i})$ is few. A vector $x\in U_A$ with
$x|A_i\in\proj{(\row P_A)}{A_i}$ for all $i$ lies in $\row P_A$, since $\Upsilon$ is a
basis of every $\proj{(\row P_A)}{A_i}$ and the $A_i$ cover $A$; so $U_A\cap\row P_A$ has few
codimension in $U_A$. Also $\dim\row P_A=\abs{\Upsilon}\le\dim\proj VA\le\dim U_A+\beta'$.
Hence $\dist(U_A,\row P_A)$ is few.

\emph{Step 7 (assembly, relations, rooting).} Delete the rows at $X_6$
and combine the matrix on $A$ with the one on $B$; their rows are at
disjoint vertices, and every remaining vertex carries all its incidences,
because only vertices of $X_1\cup\dots\cup X_5$ meet both parts. The
result $P'_H$ has $\dist(U,\row P'_H)\le b$ for some $b$ that is few, by the
triangle inequality through $U^\circ$, Step 3 and Step 6; and at most
$b+\beta'$ disjoint unbalanced cycles, by the argument of Step 2. The map
$\row P'_H\to\Q^{\mathcal R}$, $w\mapsto(w\cdot\rho)_\rho$, vanishes on
$\row P'_H\cap U$, so the columns $P'_H\rho$ span a space of dimension at most
$b$. Deleting the rows in the supports of a basis of these columns, at most
$\omega b$ vertices, makes $P'_H\rho=0$ for all $\rho\in\mathcal R$. Finally we
delete one vertex $v$ in each component $Y$ without a half-edge. Every
component of $Y-v$ contains a neighbor of $v$, whose edge to $v$ becomes a
half-edge, so the result is rooted. In a balanced component the rows
sum to zero after switching, so the deletion does not change the row
space. At most $b+\beta'$ components are unbalanced, each containing an
unbalanced cycle, and each costs at most one dimension. This gives $P_H$, with distance
and packing $O((\omega+1)\beta')$. A nonsingular maximal minor of a rooted signed
incidence matrix decomposes into trees with one half-edge, contributing
$\pm1$, and unicyclic parts with an unbalanced cycle, contributing $\pm2$;
these cycles are vertex-disjoint, so
$\mur(\row P_H)\le2^{b+\beta'}$.

\emph{Running time and lower bound.} There are polynomially many star
tests, each computed afresh from the input by elimination
\cite[Section~2.1]{GroupIP}; the columns $P'_H\rho$ and a basis of their span are computed from the input relations by
exact elimination; everything else is graph search, signs and
small integers, so the algorithm is strongly polynomial in the dimensions and the number of relations. If $U=\Q^n$ and
$H$ consists of $n$ loops, every output vanishes on the loops, so
$\dist(U,\row P_H)=n=\beta'$. If $U$ is spanned by $n$ copies of $(1,2)$ on an
ordinary edge and a loop, then $\bin U=V$ and $\mur(U)=2^n$, so $\beta'=n$,
while $\row P_H$ vanishes on the loops and meets $U$ only in zero. \qed

\section{Proof of the graphic host reduction}\label{app:host}

This appendix proves \cref{lem:signed:host}. Blocks with at most three terminals are kept as they are. The blocks with
$m\ge4$ terminals are treated one at a time, and the new vertices and new columns introduced for different blocks
are distinct. For one such block we maintain a TU matrix, the host, through which the block exports its traces, and
we cut the host along separations of order at most two until none is left
(\cref{sec:host:config,sec:host:search,sec:host:cut}). The remaining host is then graphic
(\cref{sec:host:graphic}), and its graph carries the new blocks (\cref{sec:host:proof}).

\paragraph{Notation.} For a finite set $A$ of vectors of a rational vector space, $\langle A\rangle$ is its linear
span and $\rank(A)=\dim\langle A\rangle$; a set of vectors is identified with the matrix having these columns. Two
nonzero vectors are \emph{parallel} if one is a multiple of the other. As in \cref{sec:signed}, a \emph{circuit} of
$\ker M$ is a primitive integral vector of $\ker M$ whose support is minimal among the supports of nonzero vectors of
$\ker M$. For a matrix $M$ and a set $B$ of its columns, $M_B$ is the submatrix on $B$. We write
$[m]=\set{1,\dots,m}$, $\Q^m_0=\set{\xi\in\Q^m:\sum_j\xi_j=0}$, and $e_j$ for unit vectors.

\subsection{Totally unimodular matrices}\label{sec:host:tu}

The following properties of TU matrices are standard (see \cite[Chapter~19]{Schrijver}); we include their short proofs.

\begin{lemma}[Properties of TU matrices]\label{lem:host:tu}
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $M$ be an integral matrix with $p$ rows whose columns include the $p$ unit vectors. If every $p\times p$
minor of $M$ lies in $\set{0,\pm1}$, then $M$ is TU.
\item Let $M$ be TU with independent rows and let $B$ be a column basis. Then $\det M_B=\pm1$, and $M_B^{-1}M$ is
integral and TU. For a column $f\notin B$, the \emph{fundamental circuit} $z^{B,f}$, the vector of $\ker M$ with
$z^{B,f}_f=1$ and support in $B\cup\set f$, has entries in $\set{0,\pm1}$ and is a circuit of $\ker M$. Every circuit
$z$ of $\ker M$ with $\supp z\subseteq B\cup\set f$ equals $\pm z^{B,f}$, and for every circuit $z$ and every
$f\in\supp z$ some column basis $B$ satisfies $\supp z\subseteq B\cup\set f$.
\item A matrix each of whose columns has at most one entry $1$, at most one entry $-1$, and all other entries $0$, is
TU.
\item Let $M$ be TU. A square submatrix of $M$ is nonsingular over $\Q$ if and only if it is nonsingular over $\F_2$,
so the column matroids of $M$ over $\Q$ and of $M$ modulo~$2$ over $\F_2$ coincide. Two nonzero columns of $M$ that
are not parallel are distinct modulo~$2$. Three columns $a,b,c$ of $M$ that form a circuit of the column matroid
satisfy $c=\pm a\pm b$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $Q$ be a square submatrix on rows $I$ and columns $J$. If $J$ contains a unit vector $e_s$ with
$s\notin I$, then $Q$ has a zero column. Otherwise adding to $J$ the unit vectors $e_s$, $s\notin I$, gives a
$p\times p$ minor equal to $\pm\det Q$ by expansion along these columns.

(ii) The determinant $\det M_B$ is a nonzero minor of a TU matrix. By Cramer's rule the entries of $M_B^{-1}M$ are quotients of
minors of $M$ by $\det M_B$, so they are integral, and every $p\times p$ minor of $M_B^{-1}M$ is
$\det M_{B'}/\det M_B\in\set{0,\pm1}$ for a set $B'$ of $p$ columns. As $M_B^{-1}M$ contains the identity on $B$, it is TU by~(i). The vector
$z^{B,f}$ has $z^{B,f}_B=-M_B^{-1}M_f$, which is ternary. Since $B$ is independent, the vectors of $\ker M$ supported in
$B\cup\set f$ form the line through $z^{B,f}$. Hence $\supp z^{B,f}$ is minimal, $z^{B,f}$ is primitive because one of
its entries is $1$, and a circuit $z$ supported in $B\cup\set f$ lies on this line and is primitive, so $z=\pm
z^{B,f}$. For a circuit $z$ and $f\in\supp z$, the columns $\supp z\setminus\set f$ are independent by minimality and
extend to a basis~$B$.

(iii) Let $Q$ be a square submatrix. If a column of $Q$ is zero, $\det Q=0$. If a column has exactly one nonzero entry,
expand along it and use induction. Otherwise every column of $Q$ has one entry $1$ and one entry $-1$, the rows of
$Q$ sum to zero, and $\det Q=0$.

(iv) The determinant of a square submatrix of $M$ lies in $\set{0,\pm1}$, so it is nonzero if and only if it is odd.
If two nonzero columns $a,b$ are equal modulo~$2$ they have the same support. If moreover $a\ne\pm b$, there are rows
$p,q$ with $a_p=b_p$ and $a_q=-b_q$, and the minor on rows $p,q$ and columns $a,b$ is $\pm2$, which is impossible. For a
circuit $\set{a,b,c}$ of the column matroid, delete dependent rows (this keeps the kernel) and apply~(ii): the circuit
of the kernel supported on $\set{a,b,c}$ has entries $\pm1$.
\end{proof}

\subsection{Configurations}\label{sec:host:config}

Fix a block $M_i$ of $S$ with column set $E_i$ and $m\ge4$ terminals $\epsilon_je_{v_j}$ ($j\in[m]$) at distinct
vertices $v_j$, and let $P_i$ be the submatrix of $P$ on the columns $E_i$. The block allows the pairs
\begin{equation}\label{eq:host:Ki}
  \mathcal R_i=\set[\Big]{(x,\xi)\in\Q^{E_i}\times\Q^m_0:\ M_ix=0,\ P_ix=\sum_{j\in[m]}\xi_j\epsilon_je_{v_j}}.
\end{equation}
For every $x\in\ker M_i$ there is exactly one $\xi$ with $(x,\xi)\in \mathcal R_i$. Indeed $\ker M_i$ is spanned by the
fundamental circuits of a column basis, each circuit is mapped by $P_i$ to zero or to a difference
$\epsilon_je_{v_j}-\epsilon_ke_{v_k}$ by the terminal condition, and the vectors $\epsilon_je_{v_j}$ are linearly
independent because the vertices $v_j$ are distinct.

\begin{definition}[Configurations]\label{def:host:config}
A \emph{configuration} for the block consists of the following data.
\begin{enumerate}[label=\textup{(\alph*)}]
\item A finite set $E'_0$ of new columns, a space $U=\Q^d$ with its unit basis, and an injective linear map
$\omega:\Q^m_0\to U$.
\item A \emph{host}: a finite set $\mathcal C\subseteq\Z^d$ of nonzero, pairwise nonparallel vectors that contains the $d$
unit vectors and whose matrix is TU, together with, for every pair $j<k$ in $[m]$, a vector $\hat a_{jk}\in \mathcal C$ with
$\omega(e_j-e_k)=\pm\hat a_{jk}$, the \emph{anchor} of $jk$.
\item A partition of $E_i\cup E'_0$ into \emph{sites}. Each site $F$ carries an integral TU matrix $M_F$ with column
set $F$ and a set $B_F\subseteq F$ such that $M_F$ has $\abs{B_F}$ rows and its columns on $B_F$ form an identity
matrix; an integral matrix $\hat P_F\in\Z^{d\times F}$, its \emph{export matrix}, that is zero on the columns $B_F$; and an \emph{assigned set}
$T_F\subseteq \mathcal C$ that is empty, a single vector, or a \emph{triangle} of $\mathcal C$, that is, three vectors of $\mathcal C$
forming a circuit of the column matroid. They satisfy
\begin{equation}\label{eq:host:circuit}
  \hat P_Fz\in\set0\cup T_F\cup-T_F\qquad\text{for every circuit $z$ of $\ker M_F$.}
\end{equation}
\item The \emph{relation}
\[
  \mathcal R=\set[\Big]{(x,\xi)\in\Q^{E_i\cup E'_0}\times\Q^m_0:\ M_Fx_F=0\text{ for every site }F,\
  \sum_F\hat P_Fx_F=\omega(\xi)},
\]
where $x_F$ is the restriction of $x$ to $F$, satisfies $\set{(x,\xi)\in\Q^{E_i}\times\Q^m_0:((x,0),\xi)\in \mathcal R}=\mathcal R_i$;
here $(x,0)$ has zero coordinates on $E'_0$.
\end{enumerate}
\end{definition}

For $f\in F\setminus B_F$ the fundamental circuit $z$ of $f$ at $B_F$ has $\hat P_Fz=\hat P_Fe_f$, because $\hat P_F$ vanishes on
$B_F$. By \eqref{eq:host:circuit}, every column of $\hat P_F$ is therefore zero or a vector of $\pm T_F$. In particular
$\hat P_F$ has entries in $\set{0,\pm1}$ and image in $\langle T_F\rangle$. The anchors are pairwise nonparallel, since
$\omega$ is injective.

\begin{lemma}[First configuration]\label{lem:host:first}
A configuration for the block with $E'_0=\emptyset$, $d=\rank M_i+m-1$ and $\abs{\mathcal C}\le\abs{E_i}+\binom m2$ can be
computed in time polynomial in the binary encoding of $S$.
\end{lemma}

\begin{proof}
Choose a maximal set of independent rows of $M_i$, forming a matrix $M_i^0$ with $q=\rank M_i$ rows, and a column basis
$B$ of $M_i^0$. By \cref{lem:host:tu}(ii), $\bar M=(M_i^0)_B^{-1}M_i^0$ is integral and TU, its columns on $B$ form an
identity, and $\ker \bar M=\ker M_i$. Put $P'=P_i-(P_i)_B\bar M$; this is integral, zero on $B$, and $P'x=P_ix$ for $x\in\ker
M_i$. For $f\in E_i\setminus B$ the fundamental circuit $z=z^{B,f}$ of $\bar M$ is a circuit of $\ker M_i$, so $P'e_f=P'z=P_iz$
is zero or a difference $\epsilon_je_{v_j}-\epsilon_ke_{v_k}$. As the vectors $\epsilon_je_{v_j}$ are independent,
there is a unique matrix $\Xi\in\Z^{m\times E_i}$, zero on $B$, whose columns are zero or of the form $e_j-e_k$,
with $P'=[\epsilon_1e_{v_1}\ \cdots\ \epsilon_me_{v_m}]\,\Xi$. Then $P_ix=\sum_j(\Xi x)_j\epsilon_je_{v_j}$ for
$x\in\ker M_i$.

Let $d=q+m-1$, $U=\Q^q\times\Q^{m-1}$, and $\omega(\xi)=(0,\xi_1,\dots,\xi_{m-1})$, which is injective on $\Q^m_0$. For
$e\in E_i$ let $A_e=(\bar Me_e,\Xi'e_e)$, where $\Xi'$ is $\Xi$ without its last row. We claim that the matrix with
the columns $A_e$ ($e\in E_i$) and $\omega(e_j-e_k)$ ($j<k$) is TU. It contains the unit vectors: the columns $A_b$,
$b\in B$, and the columns $\omega(e_j-e_m)=(0,e_j)$, $j<m$. Let $\Sigma$ be a set of $d$ columns with nonzero
determinant. Only the columns $A_e$ are nonzero in the first $q$ rows, so $\Sigma$ contains columns $A_e$, $e\in B'$,
with $\bar M_{B'}$ nonsingular. For every other $A_f$ in $\Sigma$, subtract the combination of the columns $A_e$, $e\in
B'$, with coefficients $\bar M_{B'}^{-1}\bar Me_f$. This leaves the determinant unchanged and turns $A_f$ into $Az$ for the
fundamental circuit $z=z^{B',f}$ of $\bar M$. Since $z$ is a circuit of $\ker M_i$, the vector $P'z=P_iz=\sum_j(\Xi
z)_j\epsilon_je_{v_j}$ is zero or a terminal difference, so $\Xi z$ is zero or of the form $e_j-e_k$, and $Az=(0,\Xi'z)$.
The matrix is now block triangular, with diagonal blocks $\bar M_{B'}$, of determinant $\pm1$, and a square matrix whose
columns are vectors $e_j-e_k$ or zero with the last coordinate deleted, which is TU by \cref{lem:host:tu}(iii). So
every $d\times d$ minor lies in $\set{0,\pm1}$, and the matrix is TU by \cref{lem:host:tu}(i).

Let the host $\mathcal C$ consist of one vector of each direction of the nonzero columns of this matrix, taking the unit vector
whenever the direction contains one. It is TU (a column subset up to signs), contains the unit vectors, and spans $U$.
Parallel nonzero vectors with entries in $\set{0,\pm1}$ differ by a sign, so the anchor $\hat a_{jk}$, the chosen
vector of the direction of $\omega(e_j-e_k)$, satisfies $\omega(e_j-e_k)=\pm\hat a_{jk}$. Every $e\in E_i$ is a site
$\set e$ with no rows ($B_{\set e}=\emptyset$), with $\hat P_{\set e}=A_e$ and with $T_{\set e}$ the chosen vector
of the direction of $A_e$, or empty if $A_e=0$. The circuits of the kernel of the empty matrix on $\set e$ are
$\pm e_e$, which gives \eqref{eq:host:circuit}. The relation is $\mathcal R=\set{(x,\xi):\sum_eA_ex_e=\omega(\xi)}$, that is,
$\bar Mx=0$ and $\Xi'x=(\xi_1,\dots,\xi_{m-1})$. Since the columns of $\Xi$ and $\xi$ sum to zero, the second condition
is $\Xi x=\xi$. For $x\in\ker \bar M=\ker M_i$ we have $P_ix=\sum_j(\Xi x)_j\epsilon_je_{v_j}$, so by independence of
the terminals $P_ix=\sum_j\xi_j\epsilon_je_{v_j}$ holds if and only if $\Xi x=\xi$. Hence $\mathcal R=\mathcal R_i$. All steps are
Gaussian elimination, which runs in polynomial time \cite[Theorem~3.3]{Schrijver}.
\end{proof}

\subsection{Finding separations}\label{sec:host:search}

For a partition $(X,Y)$ of the host $\mathcal C$ put
\[
  \conn(X)=\rank(X)+\rank(Y)-\rank(\mathcal C)=\dim\bigl(\langle X\rangle\cap\langle Y\rangle\bigr),
\]
the second form because $\langle X\rangle+\langle Y\rangle=\langle \mathcal C\rangle$. A \emph{separation of order $k$} is a
partition $(X,Y)$ with $\conn(X)=k$ and $\rank(X),\rank(Y)\ge k+1$.

\begin{lemma}[Finding separations]\label{lem:host:search}
Let $\mathcal C$ be a finite set of rational vectors and $k\in\set{0,1,2}$, and suppose that $\mathcal C$ has no separation of order
less than $k$. In time polynomial in the binary encoding of $\mathcal C$ one finds a separation of order $k$ of $\mathcal C$ or decides
that there is none.
\end{lemma}

\begin{proof}
If a partition $(X,Y)$ has $\rank(X),\rank(Y)\ge k+1$ and $\conn(X)<k$, it is a separation of order $\conn(X)<k$; so every
such partition has $\conn(X)\ge k$. Every separation of order $k$ has disjoint independent sets $O_X\subseteq X$ and
$O_Y\subseteq Y$ of size $k+1$. We run over all ordered pairs $(O_X,O_Y)$ of disjoint independent $(k+1)$-subsets of
$\mathcal C$, at most $\abs{\mathcal C}^{6}$ pairs, and for each find the minimum of $\conn(X)$ over the partitions with $O_X\subseteq
X$ and $O_Y\subseteq Y$, together with a partition attaining it. A separation of order $k$ exists if and only if one
of these minima equals $k$, and then the minimizing partition is one.

Fix $(O_X,O_Y)$ and let $\mathcal C_0=\mathcal C\setminus(O_X\cup O_Y)$. For $J\subseteq \mathcal C_0$ put $r_1(J)=\rank(J\cup O_X)-(k+1)$ and
$r_2(J)=\rank(J\cup O_Y)-(k+1)$. For $X=O_X\cup J$ and $Y=O_Y\cup(\mathcal C_0\setminus J)$,
\[
  \conn(X)=r_1(J)+r_2(\mathcal C_0\setminus J)+2(k+1)-\rank(\mathcal C),
\]
so we minimize $\varphi(J)=r_1(J)+r_2(\mathcal C_0\setminus J)$. The function $r_1$ is the rank function of the matroid on
$\mathcal C_0$ represented by the images of the vectors in $\langle \mathcal C\rangle/\langle O_X\rangle$, and $r_2$ likewise with
$O_Y$. A set $I\subseteq \mathcal C_0$ is \emph{common independent} if $r_1(I)=r_2(I)=\abs I$. For such $I$ and every
$J\subseteq \mathcal C_0$,
\begin{equation}\label{eq:host:mi}
  \abs I=\abs{I\cap J}+\abs{I\setminus J}\le r_1(J)+r_2(\mathcal C_0\setminus J).
\end{equation}
We find $I$ and $J$ with equality by Edmonds' matroid intersection algorithm \cite[Section~13.5, Lemmas~13.28 and
13.30, Theorem~13.31]{KorteVygen}, which makes polynomially many rank tests; each is Gaussian elimination
\cite[Theorem~3.3]{Schrijver}.
\end{proof}

\subsection{Cutting along a separation}\label{sec:host:cut}

\begin{lemma}[Coordinates at a separation]\label{lem:host:separator}
Let $\mathcal C$ be the host of a configuration, let $\nu\in\set{0,1,2}$, and let $(X,Y)$ be a separation of order $\nu$ of $\mathcal C$
such that $\mathcal C$ has no separation of order less than $\nu$. Put $U_{XY}=\langle X\rangle\cap\langle Y\rangle$, of dimension
$\nu$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Exactly one of $\langle X\rangle$ and $\langle Y\rangle$ contains all anchors. If it is $\langle Y\rangle$, every
anchor in $X$ lies in $U_{XY}$.
\item There are sets $I_X\subseteq X$, $I_Y\subseteq Y$ and $J\subseteq X$ with $\abs{I_X}=\rank(X)-\nu$,
$\abs{I_Y}=\rank(Y)-\nu$ and $\abs J=\nu$, and vectors $w_c\in U_{XY}$ ($c\in J$), such that $I_X\cup I_Y\cup\set{w_c:c\in J}$ is a
basis of $U$ whose matrix is integral with determinant $\pm1$, $\langle X\rangle=\langle I_X\rangle\oplus U_{XY}$,
$\langle Y\rangle=\langle I_Y\rangle\oplus U_{XY}$, and $c-w_c\in\langle I_X\rangle$ for $c\in J$.
\item Write vectors of $U$ in the coordinates of this basis as $u=(u_X,u_Y,u_{XY})$. There is a set $T_{XY}\subseteq U_{XY}$,
empty if $\nu=0$, equal to $\set{w_c}$ if $\nu=1$ and $J=\set c$, and equal to $\set{w_1,w_2,w_1+\eta w_2}$ for a
sign $\eta$ if $\nu=2$, $J=\set{c_1,c_2}$ and $w_h=w_{c_h}$, such that the matrices
\[
  X^+=\bigl[(u_X,u_{XY})\bigr]_{u\in X\cup T_{XY}}\quad\text{and}\quad Y^+=\bigl[(u_Y,u_{XY})\bigr]_{u\in Y\cup T_{XY}}
\]
are TU and contain the unit vectors of their rows.
\item Every vector of $\mathcal C$ that lies in $U_{XY}$ lies in $T_{XY}\cup-T_{XY}$.
\end{enumerate}
All these objects can be computed in polynomial time.
\end{lemma}

\begin{proof}
(i) Color each pair $jk$ by the side containing $\hat a_{jk}$. If the pairs colored $X$ form a connected graph on $[m]$,
then every $e_j-e_k$ is a signed sum of vectors $e_a-e_b$ along a path of such pairs, so all anchors lie in $\langle
X\rangle$. Otherwise the pairs colored $Y$ form a connected graph: two elements of $[m]$ in different components of the
$X$-colored graph are joined by a $Y$-colored pair, and two elements of one component are both joined by
$Y$-colored pairs to an element of another component. Then all anchors lie in $\langle Y\rangle$. Both cannot hold,
since then $\omega(\Q^m_0)\subseteq U_{XY}$ and $m-1\ge3>\nu$. If all anchors lie in $\langle Y\rangle$, an anchor in $X$
lies in $\langle X\rangle\cap\langle Y\rangle=U_{XY}$.

(ii) Choose $I_X\subseteq X$ greedily, independent modulo $U_{XY}$, with $\abs{I_X}=\rank(X)-\nu$; then $\langle X\rangle=\langle
I_X\rangle\oplus U_{XY}$. Choose $J\subseteq X$ such that $I_X\cup J$ is a basis of $\langle X\rangle$, and in the same way
$I_Y\subseteq Y$ with $\langle Y\rangle=\langle I_Y\rangle\oplus U_{XY}$ and $J'\subseteq Y$ such that $I_Y\cup J'$ is a
basis of $\langle Y\rangle$. Then $U=\langle I_X\rangle\oplus\langle I_Y\rangle\oplus U_{XY}$: the sum is $\langle
X\rangle+\langle Y\rangle=U$, and if $p+q+w=0$ with $p\in\langle I_X\rangle$, $q\in\langle I_Y\rangle$, $w\in U_{XY}$, then
$p=-q-w\in\langle X\rangle\cap\langle Y\rangle=U_{XY}$, so $p=0$, and then $q=-w\in\langle I_Y\rangle\cap U_{XY}$, so $q=w=0$.
Hence $I_X\cup J\cup I_Y$ and $I_X\cup I_Y\cup J'$ are bases of $U$ consisting of vectors of $\mathcal C$, and both have
determinant $\pm1$ because $\mathcal C$ is TU. For $c\in J$, the coefficients of $c$ in the second basis are integral by
Cramer's rule; write $c=p_c+w_c$ with $p_c$ the integral combination of $I_X$ and $w_c\in\langle I_Y\cup
J'\rangle=\langle Y\rangle$. Then $w_c=c-p_c\in\langle X\rangle$, so $w_c\in U_{XY}$. Replacing each $c\in J$ by $w_c$ in
the first basis subtracts integral combinations of $I_X$, so the new basis matrix $Q$ is integral with determinant
$\pm1$, and the $w_c$ form a basis of $U_{XY}$.

In the new coordinates every integral vector has integral coordinates, since $Q^{-1}$ is integral. Vectors of $X$ have
$u_Y=0$, vectors of $Y$ have $u_X=0$, and the vectors of $I_X$, $I_Y$ and the $w_c$ are unit vectors. The determinant
of any $d$ vectors of $\mathcal C$ in the new coordinates is $\pm$ their determinant in the old ones, hence lies in
$\set{0,\pm1}$. Below, determinants of vectors of $U_{XY}$ are taken in the coordinates $u_{XY}$.

\emph{Residuals.} Let $Z\in\set{X,Y}$ and let $\bar Z$ be the other side. A \emph{private basis} of $Z$ is a set
$B\subseteq Z$ of $\abs{I_Z}$ vectors whose matrix $B_Z$ of $Z$-coordinates is nonsingular; $I_Z$ is one, with $B_Z$
the identity. For $c\in Z$ the \emph{residual} $\rho_B(c)=c-\sum_{b\in B}\vartheta_bb$ with $\vartheta=B_Z^{-1}c_Z$ has
zero $Z$- and $\bar Z$-coordinates, so it lies in $U_{XY}$; it is the only vector of $U_{XY}$ in $c+\langle B\rangle$, because
$\langle B\rangle\cap U_{XY}=0$. For $B=I_Z$ the residual is $(0,0,c_{XY})$; in particular $\rho_{I_X}(c)=w_c$ for $c\in J$.

\emph{Claim 1.} (a) Every private basis $B$ of $Z$ has $\det B_Z=\pm1$, and the matrix of $Z$-coordinates of the
vectors of $Z$ is TU. (b) Let $B$ and $B'$ be private bases of $X$ and $Y$, let $0\le a\le \nu$, and let $c_1,\dots,c_a\in X$
and $c_1',\dots,c'_{\nu-a}\in Y$. Then $\det(\rho_B(c_1),\dots,\rho_B(c_a),\rho_{B'}(c'_1),\dots,\rho_{B'}(c'_{\nu-a}))\in
\set{0,\pm1}$. (c) Every residual has integral coordinates. (d) For a fixed private basis $B$ of $Z$, the residuals
$\rho_B(c)$, $c\in Z$, span $U_{XY}$.

For (a) with $Z=X$, fix a basis $B''\subseteq Y$ of $\langle Y\rangle$. The $d$ vectors $B\cup B''$ have, with rows in
the order $u_X,u_Y,u_{XY}$, the matrix $\left(\begin{smallmatrix}B_X&0\\0&B''_Y\\B_{XY}&B''_{XY}\end{smallmatrix}\right)$, whose
determinant is $\det B_X$ times the determinant of the $(u_Y,u_{XY})$-coordinates of $B''$. Both factors are integers,
the second is nonzero because $B''$ is a basis of $\langle Y\rangle=\langle I_Y\rangle\oplus U_{XY}$, and the product lies
in $\set{0,\pm1}$; so $\det B_X=\pm1$. The case $Z=Y$ is symmetric. The matrix of $Z$-coordinates contains the identity
(on $I_Z$), so it is TU by \cref{lem:host:tu}(i). For (b), the determinant is $0$ if some $c_h\in B$ or $c'_h\in B'$
(a zero residual) or if two of the listed vectors coincide. Otherwise $B$, the $c_h$, $B'$ and the $c'_h$ are $d$
distinct vectors of $\mathcal C$. Subtracting from each $c_h$ the combination of $B$ that gives $\rho_B(c_h)$, and likewise for
the $c'_h$, does not change the determinant. The result is block triangular with diagonal blocks $B_X$, $B'_Y$ and the
$\nu\times \nu$ matrix of the residuals, so (a) gives (b). For (c), $\vartheta=B_Z^{-1}c_Z$ is integral by (a). For (d),
$\langle Z\rangle=\langle B\rangle\oplus U_{XY}$ by dimension, and $c\in\rho_B(c)+\langle B\rangle$.

\emph{The case $\nu=0$.} Then $U_{XY}=0$, $T_{XY}=\emptyset$, and $X^+$, $Y^+$ are the matrices of $X$- and $Y$-coordinates,
TU by Claim~1(a).

\emph{The case $\nu=1$.} By Claim~1(b) with one residual, every residual of either side is $0$ or $\pm w_c$, where
$J=\set c$.

\emph{The case $\nu=2$.}

\emph{Claim 2.} For each side $Z$, the residuals of $Z$ with respect to all private bases of $Z$ include three pairwise
nonparallel vectors.

By Claim~1(d) there are $c^1,c^2\in Z$ such that $u_1=\rho_{I_Z}(c^1)$ and $u_2=\rho_{I_Z}(c^2)$ are independent. If
some nonzero $\rho_{I_Z}(c)$ is parallel to neither, we are done. Otherwise every $c\in Z$ has $\rho_{I_Z}(c)=\alpha u_i$ for
some $i\in\set{1,2}$ and $\alpha\in\Q$, and Claim~1(b) for two residuals of $Z$ gives $\alpha\det(u_1,u_2)\in\set{0,\pm1}$
with $\det(u_1,u_2)=\pm1$, so $\alpha\in\set{0,\pm1}$. Say that $c$ has \emph{class} $i$ if $\rho_{I_Z}(c)=\pm u_i$, and
class $0$ if $\rho_{I_Z}(c)=0$. Let $\Gamma$ be the bipartite graph on the vertex set $Z$ in which $p\in I_Z$ and
$c\in Z\setminus I_Z$ are adjacent if the $p$-coordinate of $c$ is nonzero.

Suppose first that no component of $\Gamma$ contains vectors of both classes $1$ and $2$. Let $A_1$ be the union of the
components containing a vector of class~$1$, and $A_2=Z\setminus A_1$; then $A_i$ contains no vector of class $3-i$.
Let $I_Z^i=A_i\cap I_Z$. Every $c\in A_i$ has its $Z$-coordinates supported on $I_Z^i$ (a vector of $I_Z$ is a unit
vector, and the other vectors of $A_i$ are adjacent only to vectors of $I_Z^i$), its $\bar Z$-coordinates zero, and
$c_{XY}=\rho_{I_Z}(c)\in\Q u_i$. So $\langle A_i\rangle$ lies in the space of vectors supported on the coordinates $I_Z^i$
plus $\Q u_i$, while $\mathcal C\setminus A_i=A_{3-i}\cup\bar Z$ lies in the space of vectors with zero coordinates in $I_Z^i$.
These two spaces meet in $\Q u_i$, so $\conn(A_i)\le1$. As $\rank(A_1)+\rank(A_2)\ge \rank(Z)\ge \nu+1=3$, some $A_i$ has
$\rank(A_i)\ge2$, and $\rank(\mathcal C\setminus A_i)\ge \rank(\bar Z)\ge3$. Then $(A_i,\mathcal C\setminus A_i)$ is a separation of order
$\conn(A_i)\le1$, contrary to the hypothesis.

So some component of $\Gamma$ contains a vector of class~$1$ and one of class~$2$. Take a shortest path
$c_0,p_1,c_1,\dots,p_\ell,c_\ell$ in $\Gamma$ from a vector $c_0$ of class $1$ to a vector $c_\ell$ of class $2$; here
$p_h\in I_Z$ and $\ell\ge1$. The vectors $c_h$ with $0<h<\ell$ have class $0$, since otherwise a shorter path would
exist, and the path has no chord: the $p_h$-coordinate of $c_i$ is nonzero only for $i\in\set{h-1,h}$. By Claim~1(a)
these coordinates are $\pm1$. Define $z\in\Q^Z$ by $z_{c_0}=1$, then $z_{c_h}=-z_{c_{h-1}}(c_{h-1})_{p_h}/(c_h)_{p_h}\in
\set{\pm1}$ for $h=1,\dots,\ell$, then $z_p=-\sum_hz_{c_h}(c_h)_p$ for $p\in I_Z\setminus\set{p_1,\dots,p_\ell}$, and
$z=0$ elsewhere. The vector $v=\sum_{c\in Z}z_cc$ has zero $Z$-coordinates: at $p_h$ only $c_{h-1}$ and $c_h$
contribute and they cancel, and at the other $p\in I_Z$ the term $z_pp$ cancels the rest. Its $U_{XY}$-coordinates are
$z_{c_0}\rho_{I_Z}(c_0)+z_{c_\ell}\rho_{I_Z}(c_\ell)=\pm u_1\pm u_2$, because the vectors of $I_Z$ and the internal
$c_h$ contribute nothing there. So $v=\pm u_1\pm u_2\in U_{XY}$.

The support $\Sigma=\supp z$ is minimally dependent in the matrix of $Z$-coordinates. Indeed let $z'$ be a vector with
support in $\Sigma$ and $\sum_cz'_cc_Z=0$. The $p_h$-coordinate gives $z'_{c_{h-1}}(c_{h-1})_{p_h}+z'_{c_h}(c_h)_{p_h}=0$,
because $p_h\notin\Sigma$. So $z'$ agrees on the path with $\theta z$ for some $\theta$, and $z'-\theta z$ is supported on
vectors of $I_Z$, which are independent; hence $z'=\theta z$. Therefore $\Sigma\setminus\set{c_\ell}$ is independent,
and it extends to a private basis $B$ of $Z$. Now $v/z_{c_\ell}=c_\ell+\sum_{c\in\Sigma\setminus\set{c_\ell}}(z_c/z_{c_\ell})c$
lies in $(c_\ell+\langle B\rangle)\cap U_{XY}$, so $\rho_B(c_\ell)=\pm v=\pm(u_1\pm u_2)$, which is parallel to neither
$u_1$ nor $u_2$. This proves Claim~2.

\emph{Claim 3.} There is a sign $\eta$ such that every residual of $X$ and of $Y$ lies in $\set0\cup\pm T_{XY}$
with $T_{XY}=\set{w_1,w_2,w_1+\eta w_2}$.

Write residuals in the coordinates $u_{XY}$, so that $w_1=(1,0)$ and $w_2=(0,1)$; recall $w_h=\rho_{I_X}(c_h)$. For a
residual $(y_1,y_2)$ of $Y$, Claim~1(b) with one residual from each side gives
$\det(w_1,(y_1,y_2))=y_2\in\set{0,\pm1}$ and $\det(w_2,(y_1,y_2))=-y_1\in\set{0,\pm1}$. So every residual of $Y$ lies in
$\set{0,\pm w_1,\pm w_2,\pm(w_1+w_2),\pm(w_1-w_2)}$. If residuals of $Y$ included $\pm(w_1+w_2)$ and $\pm(w_1-w_2)$,
then every residual $(x_1,x_2)$ of $X$, which is integral by Claim~1(c), would satisfy $\abs{x_1-x_2}\le1$ and
$\abs{x_1+x_2}\le1$ by Claim~1(b). This leaves only $0,\pm w_1,\pm w_2$, contrary to Claim~2 for $X$. By Claim~2 for
$Y$, the residuals of $Y$ therefore have exactly the directions $w_1$, $w_2$ and $w_1+\eta w_2$ for one sign
$\eta$, and all of them lie in $\set0\cup\pm T_{XY}$. For an integral residual $(x_1,x_2)$ of $X$, the
determinants with the residuals $\pm w_1$, $\pm w_2$ and $\pm(w_1+\eta w_2)$ of $Y$ give $\abs{x_2}\le1$,
$\abs{x_1}\le1$ and $\abs{\eta x_1-x_2}\le1$. This excludes $\pm(w_1-\eta w_2)$, so every residual of
$X$ also lies in $\set0\cup\pm T_{XY}$.

\emph{Proof of (iii).} In each case every residual of either side lies in $\set0\cup\pm T_{XY}$, and the matrix of
$T_{XY}$ in the coordinates $u_{XY}$, which is empty, $(1)$ or $\left(\begin{smallmatrix}1&0&1\\0&1&\eta
\end{smallmatrix}\right)$, is TU. The matrix $X^+$ contains the unit vectors: those of $I_X$ and, for $\nu\ge1$, the
vectors $w_c$ of $T_{XY}$. Let $\Sigma$ be a set of $\abs{I_X}+\nu$ columns of $X^+$ with nonzero determinant. Since
the vectors of $T_{XY}$ have zero $X$-coordinates, $\Sigma\cap X$ contains a private basis $B$ of $X$. Clearing the
other vectors $c\in\Sigma\cap X$ by $B$ replaces them by $\rho_B(c)$ and leaves the determinant unchanged, which then
equals $\pm\det B_X=\pm1$ times a $\nu\times \nu$ determinant of vectors of $\set0\cup\pm T_{XY}$. So it lies in
$\set{0,\pm1}$, and $X^+$ is TU by \cref{lem:host:tu}(i). The same argument applies to $Y^+$.

\emph{Proof of (iv).} If $c\in \mathcal C$ lies in $U_{XY}$ and $c\in Z$, then $c_Z=0$, so $\rho_B(c)=c$ for every private basis $B$
of $Z$, and $c\in\pm T_{XY}$ because $c\ne0$.

All objects are found by Gaussian elimination \cite[Theorem~3.3]{Schrijver}; for $\nu=2$ the sign $\eta$ is
read off from the residuals of $Y$ at $I_Y$ or, failing that, from the residual constructed in the proof of Claim~2
by a shortest path in $\Gamma$.
\end{proof}

\begin{lemma}[Absorption]\label{lem:host:absorb}
Let a configuration with host $\mathcal C$ in $U=\Q^d$ be given, let $\nu\in\set{0,1,2}$, and let $(X,Y)$ be a separation of
order $\nu$ of $\mathcal C$ such that $\mathcal C$ has no separation of order less than $\nu$ and all anchors lie in $\langle Y\rangle$. Then
one computes in polynomial time a configuration whose space has dimension $d-\rank(X)+\nu<d$, whose host consists of one
vector of each direction of $Y\cup T_{XY}$, so that it has at most $\abs{\mathcal C}+2$ vectors, and whose set of new columns is
$E'_0\cup E'_X$ with $\abs{E'_X}=\abs X$. All matrices of the new configuration have entries in $\set{0,\pm1}$.
\end{lemma}

\begin{proof}
Take the objects of \cref{lem:host:separator}. Let $U'=\langle Y\rangle=\langle I_Y\rangle\oplus U_{XY}$ with the
coordinates $(u_Y,u_{XY})$; its dimension is $\rank(Y)=d-\rank(X)+\nu$, since $d=\rank(X)+\rank(Y)-\nu$, and $\rank(X)\ge \nu+1$. All anchors lie
in $\langle Y\rangle$ and span $\omega(\Q^m_0)$, so $\omega$ maps into $U'$; let $\omega'$ be $\omega$ in these coordinates.

\emph{The host.} Let $\mathcal C'$ consist of one vector of each direction of $Y\cup T_{XY}$, chosen to be a unit vector when
the direction contains one. Up to signs this is a set of columns of $Y^+$, so it is TU; it contains the unit vectors,
spans $U'$, and consists of nonzero, pairwise nonparallel vectors. Each anchor $\hat a_{jk}$ lies in $Y$ or, by
\cref{lem:host:separator}(i),(iv), in $\pm T_{XY}$; the new anchor $\hat a'_{jk}$ is the vector of $\mathcal C'$ of its
direction, and $\omega'(e_j-e_k)=\pm\hat a'_{jk}$. Since $\abs X\ge1$, $\abs{\mathcal C'}\le\abs Y+3\le\abs{\mathcal C}+2$.

\emph{Sides of the sites.} A site $F$ is \emph{on $X$} if a majority of the vectors of $T_F$ lie in $X$, and
\emph{on $Y$} otherwise (in particular if $T_F=\emptyset$). If $F$ is on a side $Z$, every vector of $T_F$
lies in $Z$ or in $\mathcal C\cap U_{XY}$. Indeed only a triangle $\set{a,b,c}$ has a minority vector, say $c\in\bar Z$ with $a,b\in
Z$; by \cref{lem:host:tu}(iv), $c=\pm a\pm b\in\langle Z\rangle$, so $c\in\langle X\rangle\cap\langle Y\rangle=U_{XY}$. By
\cref{lem:host:separator}(iv), $\mathcal C\cap U_{XY}\subseteq\pm T_{XY}$. Consequently $\hat P_F$ has image in $\langle Z\rangle$: if $F$
is on $Y$ its columns have $u_X=0$, and if $F$ is on $X$ they have $u_Y=0$.

\emph{Sites on $Y$.} Such a site keeps $M_F$ and $B_F$; its new export matrix is $\hat P_F$ in the coordinates $(u_Y,u_{XY})$,
and its assigned set is the set of vectors of $\mathcal C'$ of the directions of $T_F$, again empty, a single vector or a
triangle. Condition \eqref{eq:host:circuit} holds because the vectors are the same up to sign.

\emph{The merged site.} Let $\mathcal X$ be the set of sites on $X$, let $E'_X=\set{e'_c:c\in X}$ be new columns, and
let $F_\star=\bigcup_{F\in\mathcal X}F\cup E'_X$. The matrix $M_\star$ has as rows the rows of all $M_F$, $F\in\mathcal X$,
and the $\abs{I_X}$ rows indexed by $I_X$. A column $f\in F$, $F\in\mathcal X$, of $M_\star$ is the column $f$ of $M_F$ in
the rows of $M_F$, the vector $(\hat P_Fe_f)_X$ in the rows $I_X$, and zero elsewhere; the column $e'_c$ is zero in the rows of
the $M_F$ and $c_X$ in the rows $I_X$. The export matrix $\hat P_\star$ has the column $(0,(\hat P_Fe_f)_{XY})$ at $f$ and $(0,c_{XY})$
at $e'_c$, in the coordinates $(u_Y,u_{XY})$. Put $B_\star=\bigcup_{F\in\mathcal X}B_F\cup\set{e'_c:c\in I_X}$ and let
$T_\star$ be the set of vectors of $\mathcal C'$ of the directions of $T_{XY}$; for $\nu=2$ it is a triangle of $\mathcal C'$, since
$w_1+\eta w_2$, $w_1$ and $w_2$ are pairwise independent and dependent. The columns of $M_\star$ on $B_\star$ form
an identity matrix: on $B_F$ the matrix $M_F$ is an identity and $\hat P_F$ vanishes, and $c\in I_X$ has $c_X$ a unit vector.
The matrix $\hat P_\star$ vanishes on $B_\star$, since $\hat P_F$ vanishes on $B_F$ and $c_{XY}=0$ for $c\in I_X$.

\emph{Claim.} The matrix $\Sigma$ obtained by stacking $M_\star$ above the $u_{XY}$-rows of $\hat P_\star$ and adjoining the
columns $(0,w)$, $w\in T_{XY}$, is TU.

It contains the unit vectors of its rows: the columns on $B_\star$ and the columns $(0,w_c)$, $c\in J$. Let $\Pi$ be a
set of columns of $\Sigma$ with nonzero square determinant on all rows. The rows of $M_F$ are zero outside the columns
$F$, so $\Pi\cap F$ contains a column basis $B$ of $M_F$ for every $F\in\mathcal X$. For each other column $f\in\Pi\cap
F$, subtract the combination of the columns $B$ that clears its entries in the rows of $M_F$. This leaves the
determinant unchanged and turns the column into $(0,(\hat P_Fz)_X,(\hat P_Fz)_{XY})$, where $z=z^{B,f}$ is a fundamental circuit
of $M_F$, so that $\hat P_Fz\in\set0\cup\pm T_F$ by \eqref{eq:host:circuit}. The matrix is now block triangular, with
diagonal blocks $(M_F)_B$ of determinant $\pm1$ and one square block on the rows $I_X$ and $u_{XY}$. Each column of that
block is $(u_X,u_{XY})$ for a vector $u\in\set0\cup\pm T_F$ with $F$ on $X$, for $u\in X$ (a column $e'_c$), or for
$u\in T_{XY}$. Since $T_F\subseteq X\cup\pm T_{XY}$, all these are zero or signed columns of $X^+$, which is TU.
So every maximal minor of $\Sigma$ lies in $\set{0,\pm1}$, and $\Sigma$ is TU by \cref{lem:host:tu}(i).

The matrix $M_\star$ consists of rows of $\Sigma$, so it is TU. Let $z$ be a circuit of $\ker M_\star$ and $f\in\supp z$. By
\cref{lem:host:tu}(ii) there is a column basis $B$ of $M_\star$ with $z=\pm z^{B,f}$. For $\nu=0$, $\hat P_\star=0$, since $U_{XY}=0$. For $\nu\ge1$ and any $\nu-1$ vectors
$t_1,\dots,t_{\nu-1}$ of $T_{XY}$, the square submatrix of $\Sigma$ on the columns $B\cup\set f$ and $(0,t_h)$ has
determinant $\pm\det(\hat P_\star z^{B,f},t_1,\dots,t_{\nu-1})$, computed in $u_{XY}$, after clearing $f$ by $B$. This lies in
$\set{0,\pm1}$. For $\nu=1$ this says $\hat P_\star z\in\set{0,\pm w_c}$. For $\nu=2$, write $\hat P_\star z=(x_1,x_2)$, which is integral;
taking $t_1=w_1$, $w_2$ and $w_1+\eta w_2$ gives $\abs{x_2}\le1$, $\abs{x_1}\le1$ and $\abs{\eta
x_1-x_2}\le1$, so $\hat P_\star z\in\set0\cup\pm T_{XY}$. So the merged site satisfies
\eqref{eq:host:circuit}.

\emph{The relation.} In the coordinates $(u_X,u_Y,u_{XY})$ the equation $\sum_F\hat P_Fx_F=\omega(\xi)$ splits into three parts.
The anchors and the sites on $Y$ have $u_X=0$, and the sites on $X$ have $u_Y=0$. So the $u_X$-part reads
$\sum_{F\in\mathcal X}(\hat P_Fx_F)_X=0$, the $u_Y$-part involves only sites on $Y$, and the $u_{XY}$-part involves all
sites. In the new configuration the rows $I_X$ of $M_\star$ give $\sum_{F\in\mathcal X}(\hat P_Fx_F)_X+\sum_{c\in
X}c_Xx_{e'_c}=0$, and the export of the merged site adds $\sum_{c\in X}c_{XY}x_{e'_c}$ to the $u_{XY}$-part. With $x_{e'_c}=0$
for all $c\in X$, the new equations are exactly the old ones. So the new relation $\mathcal R'$ satisfies
$\set{(x,\xi):((x,0),\xi)\in \mathcal R'}=\mathcal R$, with zero coordinates on $E'_X$, and condition (d) of \cref{def:host:config}
follows from the old one.

All matrices have entries in $\set{0,\pm1}$: the hosts and the private matrices are TU, and every column of an export
matrix is zero or a signed vector of the host. Every step is Gaussian elimination.
\end{proof}

\subsection{The final host is graphic}\label{sec:host:graphic}

We use the trees of sums of \cref{thm:dist:sumtree} with the terms defined before it (bags, real and virtual
labels, separators, sides, proper sums, directed graphic and directed cographic bags), and \cref{cor:dist:sumtree}.

\begin{lemma}[The final host]\label{lem:host:graphic}
Let a configuration have a host $\mathcal C$ with no separation of order $0$, $1$ or $2$. Then one computes in polynomial time
a connected directed graph $\Gamma$ without loops and without two arcs on the same pair of vertices, a bijection $c\mapsto
e(c)$ from $\mathcal C$ onto the arcs of $\Gamma$, an injective linear map $\Upsilon:U\to\Q^{V(\Gamma)}$ with $\Upsilon c=\chi_{e(c)}$ for $c\in \mathcal C$,
where $\chi_e=e_u-e_w$ for an arc $e$ from $u$ to $w$, and an injective map $\pi:[m]\to V(\Gamma)$, such that
\[
  \Upsilon\omega(\xi)=\sum_{j\in[m]}\xi_je_{\pi(j)}\qquad\text{for }\xi\in\Q^m_0.
\]
Every triangle of $\mathcal C$ is mapped onto the three arcs of a triangle of $\Gamma$, on three distinct vertices.
\end{lemma}

\begin{proof}
Let $\mathcal M$ be the column matroid of $\mathcal C$; by \cref{lem:host:tu}(iv) it is the binary matroid of $\mathcal C$ modulo $2$,
and it is simple, since $\mathcal C$ has no zero and no parallel vectors. It has no coloop $c$: otherwise $(\set c,\mathcal C\setminus\set
c)$ would be a separation of order $0$, as $\rank(\mathcal C)=d\ge m-1\ge3$. For $j<k<l$, the anchors $\hat a_{jk},\hat
a_{kl},\hat a_{jl}$ form a triangle, since $\omega(e_j-e_k)+\omega(e_k-e_l)=\omega(e_j-e_l)$ and they are pairwise
nonparallel.

\emph{Step 1: one bag.} Apply \cref{thm:dist:sumtree} to the TU matrix $\mathcal C$. Suppose that the tree has an edge, with
separator $D$. Deleting it splits the real labels into $X$ and $Y=\mathcal C\setminus X$. By the definition of a proper sum,
each side contains at least $\abs D+1$ real labels, so $\abs X,\abs Y\ge1,2,4$ for $\abs D=0,1,3$. The tree of
\cref{thm:dist:sumtree} satisfies the hypotheses of \cref{cor:dist:sumtree}, and part~(3) of the corollary gives
$\rank(X)+\rank(Y)-\rank(\mathcal C)=\abs D-\dim L_D$, that is, $\conn(X)=0,1,2$ for $\abs D=0,1,3$; ranks in $\mathcal M$ are ranks of
rational vectors by \cref{lem:host:tu}(iv). A simple binary matroid of rank $\rho$ has at most $2^\rho-1$ elements,
so $\rank(X),\rank(Y)\ge1,2,3$. Hence $(X,Y)$ is a separation of order $\conn(X)\le2$, which is excluded. So the tree is a
single bag whose real labels are the vectors of $\mathcal C$. With a single bag a matched family is one integer kernel vector
of the bag, so by the kernel clause of \cref{thm:dist:sumtree} the integer kernel of the bag's matrix is $\ker_\Z \mathcal C$.
The bag is directed graphic, connected directed cographic, or a parallel extension of $R_{10}$; by the definition of
these kinds before \cref{thm:dist:sumtree}, the first means that $\ker_\Z \mathcal C$ is the set of integral circulations of a
loopless directed graph on the arc set $\mathcal C$, and the second that it is the set of integral tensions of a connected
loopless directed graph on $\mathcal C$.

\emph{Step 2: not $R_{10}$.} Seymour defines $R_{10}$ as the matroid of the ten vectors of $\F_2^5$ with three
entries $1$ \cite[p.~328]{Seymour}. Each has odd weight, and a sum of three vectors of odd weight has odd weight, so
$R_{10}$ has no triangle. A simple parallel extension of $R_{10}$ is $R_{10}$ itself, while $\mathcal M$ has triangles.

\emph{Step 3: the cographic case.} Suppose $\ker_\Z \mathcal C$ is the set of integral tensions $(\varphi_w-\varphi_u)_{e}$, for arcs $e$
from $u$ to $w$, of a connected loopless directed graph $\Gamma_0$ with arc set $\mathcal C$ and $\varphi\in\Z^{V(\Gamma_0)}$. Then $\ker_\Q \mathcal C$
is the space of rational tensions. For $A\subseteq \mathcal C$, a tension is supported in $A$ if and only if $\varphi$ is constant on
the components of $\Gamma_0-A$ (delete the arcs $A$, keep all vertices), and $\varphi$ gives the zero tension if and only if it is
constant, as $\Gamma_0$ is connected. Hence
\begin{equation}\label{eq:host:cographic}
  \rank(A)=\abs A-\dim\set{y\in\ker_\Q \mathcal C:\supp y\subseteq A}=\abs A+1-\#\mathrm{comp}(\Gamma_0-A),
\end{equation}
where $\#\mathrm{comp}$ counts components, including isolated vertices. If $E(Q,\bar Q)$ is the set of arcs between a nonempty proper
vertex subset $Q$ and its complement $\bar Q=V(\Gamma_0)\setminus Q$, then $\#\mathrm{comp}(\Gamma_0-E(Q,\bar Q))\ge2$, so $\rank(E(Q,\bar Q))<\abs{E(Q,\bar Q)}$, and $E(Q,\bar Q)$
contains a circuit of $\mathcal M$, which has at least three elements by simplicity. So $\abs{E(Q,\bar Q)}\ge3$, and in
particular every vertex has degree at least three. Two arcs $e,f$ on the same two vertices would give $\rank(\set{e,f})=2$,
$\rank(\mathcal C\setminus\set{e,f})=\abs{\mathcal C}-\abs{V(\Gamma_0)}=\rank(\mathcal C)-1$ by \eqref{eq:host:cographic}, so $\conn(\set{e,f})=1$ with ranks
$2$ and $\rank(\mathcal C)-1\ge2$, a separation of order $1$; so there are none.

Let $\mathcal A$ be the set of anchors, $q=\abs{\mathcal A}=\binom m2$, and call the components of the graph
$(V(\Gamma_0),\mathcal C\setminus\mathcal A)$ \emph{parts}. Contracting each part to a vertex gives a connected graph $\Gamma'$ with
arc set $\mathcal A$ and $\abs{V(\Gamma')}$ vertices. For $A\subseteq\mathcal A$, the components of $\Gamma_0-A$ are unions of parts and
correspond to those of $\Gamma'-A$, so $\rank(A)=\abs A+1-\#\mathrm{comp}(\Gamma'-A)$. A loop $a$ of $\Gamma'$ would give $\rank(\mathcal A\setminus\set
a)=\abs{\mathcal A}-\abs{V(\Gamma')}=\rank(\mathcal A)-1$, a coloop of the restriction of $\mathcal M$ to $\mathcal A$, which is impossible
because $a$ lies in a triangle of anchors. Every cut of $\Gamma'$ has at least three arcs by the argument
above. Since $\rank(\mathcal A)=\dim\omega(\Q^m_0)=m-1$, we get $q+1-\abs{V(\Gamma')}=m-1$, so $\abs{V(\Gamma')}=q-m+2\ge4$, and $2q=\sum_o\deg_{\Gamma'}o\ge3\abs{V(\Gamma')}$.
Then $3(q-m+2)\le2q$ gives $m(m-1)\le6m-12$, that is $(m-3)(m-4)\le0$, so $m=4$, $q=6$, $\abs{V(\Gamma')}=4$, and every vertex of $\Gamma'$
has degree three. Two arcs of $\Gamma'$ on the same vertices $o,o'$ would leave at most $6-4=2$ arcs between $\set{o,o'}$ and the other vertices. So $\Gamma'$ is
the complete graph on four vertices.

Suppose a part $Q$ has $\abs Q\ge2$ vertices, and let $A\subseteq \mathcal C\setminus\mathcal A$ be the set of arcs with both ends
in $Q$; the graph $(Q,A)$ is connected. The arcs leaving $Q$ are the three anchors at the vertex $Q$ of $\Gamma'$. Every
vertex of $\Gamma_0$ has degree at least three, so $2\abs A+3\ge3\abs Q$ and $\abs A\ge(3\abs Q-3)/2$. For $\abs Q=2$ this gives two arcs
on the same two vertices, which is excluded, so $\abs Q\ge3$ and $\abs A\ge3$. Let $n_Q$ be the number of vertices of $Q$
incident with the three leaving anchors, $1\le n_Q\le3$. The vertices outside $Q$ induce a connected subgraph, made of
three connected parts joined by the anchors of a triangle of $\Gamma'$. So $\#\mathrm{comp}(\Gamma_0-A)=1+\abs Q-n_Q$ and $\#\mathrm{comp}(\Gamma_0-(\mathcal C\setminus
A))=1+\abs{V(\Gamma_0)}-\abs Q$, and \eqref{eq:host:cographic} gives
\[
  \conn(A)=(\abs A-\abs Q+n_Q)+(\abs{\mathcal C}-\abs A-\abs{V(\Gamma_0)}+\abs Q)-(\abs{\mathcal C}-\abs{V(\Gamma_0)}+1)=n_Q-1\le2.
\]
Here $\rank(\mathcal C\setminus A)\ge \rank(\mathcal A)=3$. If $\abs A\ge4$, then $\rank(A)\ge3$ by simplicity. If $\abs A=3$, then $\abs Q=3$,
every vertex of $Q$ has degree three, $(Q,A)$ is a triangle, each vertex of $Q$ is incident with one leaving anchor,
$n_Q=3$, and $\rank(A)=\abs A-\abs Q+n_Q=3$. In both cases $(A,\mathcal C\setminus A)$ is a separation of order $n_Q-1\le2$, which is excluded.
So every part is a single vertex. An arc not in $\mathcal A$ would then be a loop, so $\mathcal C=\mathcal A$, $m=4$ and
$d=3$.

In this case $\omega$ is a bijection from $\Q^4_0$ onto $U$. Let $\Gamma$ have the vertex set $[4]$ and, for $j<k$, an arc
$e(\hat a_{jk})$ from $j$ to $k$ if $\hat a_{jk}=\omega(e_j-e_k)$ and from $k$ to $j$ otherwise. With $\Upsilon=\omega^{-1}$,
followed by the inclusion of $\Q^4_0$ in $\Q^{[4]}$, and $\pi$ the identity, all assertions hold; the triangles of $\mathcal C$
are the triples $\hat a_{jk},\hat a_{kl},\hat a_{jl}$.

\emph{Step 4: the graphic case.} Suppose $\ker_\Z \mathcal C$ is the set of integral circulations of a loopless directed graph
$\Gamma$ with arc set $\mathcal C$, that is, of the vectors $x$ with $\sum_cx_c\chi_{e(c)}=0$. Then $\ker_\Q \mathcal C=\ker_\Q P_\Gamma$ for the
incidence matrix $P_\Gamma$ with columns $\chi_{e(c)}$, so $P_\Gamma$ and $\mathcal C$ have the same row space. As $\mathcal C$ has independent rows
(it contains the unit vectors), $P_\Gamma=\Upsilon\mathcal C$ for a unique matrix $\Upsilon$, and $\Upsilon$ is injective because $\rank P_\Gamma=\rank \mathcal C=d$. A
loop or two arcs on the same pair of vertices would give a zero vector or two parallel vectors $\Upsilon c$, hence in $\mathcal C$.
Delete isolated vertices. If $\Gamma$ had two components, the arcs $X$ of one of them would give $\conn(X)=0$ with
$\rank(X),\rank(\mathcal C\setminus X)\ge1$, a separation of order $0$. So $\Gamma$ is connected.

Let $c_1,c_2,c_3$ be a triangle of $\mathcal C$. Applying $\Upsilon$ to its relation gives $\sum_h\vartheta_h\chi_{e(c_h)}=0$ with all
$\vartheta_h\ne0$. A vertex incident with exactly one of the three arcs would have a nonzero coefficient, so each of their
end vertices is incident with at least two of them. The three arcs have six ends, so they lie on at most three
vertices; they are on three distinct pairs, so they lie on exactly three vertices and form a triangle.

Write $f_{jk}=e(\hat a_{jk})$. The arcs $f_{12},f_{13},f_{23}$ form a triangle; let $\pi(1)$ be the common vertex of
$f_{12}$ and $f_{13}$, $\pi(2)$ that of $f_{12}$ and $f_{23}$, and $\pi(3)$ that of $f_{13}$ and $f_{23}$. Then $f_{jk}$
joins $\pi(j)$ and $\pi(k)$ for $j<k\le3$. Let $l\ge4$. The triangle $f_{12},f_{1l},f_{2l}$ has a third vertex $o$
outside $\set{\pi(1),\pi(2)}$, and $\set{f_{1l},f_{2l}}$ joins $o$ to $\pi(1)$ and to $\pi(2)$. The triangle
$f_{13},f_{1l},f_{3l}$ has a third vertex $o'$ outside $\set{\pi(1),\pi(3)}$, and $\set{f_{1l},f_{3l}}$ joins $o'$ to
$\pi(1)$ and to $\pi(3)$. If $f_{1l}$ joined $o$ and $\pi(2)$, then, since it also joins $o'$ to $\pi(1)$ or to $\pi(3)$ and
$\pi(2)\notin\set{\pi(1),\pi(3)}$, we would have $o'=\pi(2)$ and $o\in\set{\pi(1),\pi(3)}$, so $o=\pi(3)$ as
$o\ne\pi(1)$; then $f_{1l}$ would join $\pi(2)$ and $\pi(3)$, like $f_{23}$. Hence $f_{1l}$ joins $\pi(1)$ and $o$. If
it joined $o'$ and $\pi(3)$, then $\set{\pi(1),o}=\set{o',\pi(3)}$ and $\pi(1)\ne\pi(3)$ would give $o'=\pi(1)$, which is
excluded. So it joins $\pi(1)$ and $o'$, and $o=o'$; then $f_{2l}$ joins $\pi(2)$ and $o$, and $f_{3l}$ joins $\pi(3)$ and $o$. Put $\pi(l)=o$; it
differs from $\pi(3)$, since otherwise $f_{1l}$ and $f_{13}$ would join the same vertices. For distinct $l,l'\ge4$,
$\pi(l)\ne\pi(l')$, since otherwise $f_{1l}$ and $f_{1l'}$ would join the same vertices; and the triangle
$f_{1l},f_{1l'},f_{ll'}$ shows that $f_{ll'}$ joins $\pi(l)$ and $\pi(l')$. So $\pi$ is injective and $f_{jk}$ joins
$\pi(j)$ and $\pi(k)$ for all $j<k$.

Hence $\Upsilon\omega(e_j-e_k)=\pm \Upsilon\hat a_{jk}=\rho_{jk}(e_{\pi(j)}-e_{\pi(k)})$ with $\rho_{jk}\in\set{\pm1}$. Applying $\Upsilon\omega$ to
$(e_j-e_k)+(e_k-e_l)=e_j-e_l$ and comparing the coefficients at $\pi(j)$ and $\pi(l)$ gives
$\rho_{jk}=\rho_{jl}=\rho_{kl}$. Any two pairs are linked by a chain of pairs in which consecutive pairs share an
element, so $\rho_{jk}=\rho$ for all pairs. If $\rho=-1$, replace $\Upsilon$ by $-\Upsilon$ and reverse every arc of $\Gamma$; then still
$\Upsilon c=\chi_{e(c)}$. Now $\Upsilon\omega(e_j-e_k)=e_{\pi(j)}-e_{\pi(k)}$, which gives the displayed formula by linearity.

The tree is computed in polynomial time by \cref{thm:dist:sumtree}. The map $\Upsilon=(P_\Gamma)_B(\mathcal C_B)^{-1}$, for a column basis
$B$ of $\mathcal C$, is found by Gaussian elimination, and $\pi$ by inspecting the arcs $f_{jk}$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{lem:signed:host}}{the graphic host reduction}}\label{sec:host:proof}

\emph{Construction for one block.} Let $M_i$ have $m\ge4$ terminals. Start with the configuration of
\cref{lem:host:first}, of dimension $d_0=\rank M_i+m-1$. As long as the host has a separation of order at most two,
take the least $k$ for which it has one, find a separation of order $k$ by \cref{lem:host:search} (applied for
$k=0,1,2$ in turn), name its sides by \cref{lem:host:separator}(i), and apply \cref{lem:host:absorb}. Each application
lowers the dimension, so there are at most $d_0$ of them. The sum of $d$ and the numbers of rows of all private
matrices stays $d_0$, the host has at most $\abs{E_i}+\binom m2+2d_0$ vectors, and at most $d_0(\abs{E_i}+m^2+2d_0)$
new columns are added. When no separation of order at most two is left, \cref{lem:host:graphic} gives $\Gamma$, $\Upsilon$ and
$\pi$. All matrices have entries in $\set{0,\pm1}$, each step runs in polynomial time, and so the construction for one
block runs in time polynomial in the binary encoding of $S$.

\emph{The new system.} Let $E'$ be the union of the new columns of all treated blocks. The vertex set of $S'$ is $V(H)$
together with, for each treated block, the vertices of its graph $\Gamma$ outside $\pi([m])$, as new vertices; we identify
$\pi(j)$ with $v_j$. For a treated block let $\iota:\Q^{V(\Gamma)}\to\Q^{V(H')}$ be the linear map with
$\iota(e_{\pi(j)})=\epsilon_je_{v_j}$ and $\iota(e_u)=e_u$ for the other vertices $u$ of $\Gamma$. Each site $F$ of the
final configuration becomes a block of $S'$ with private matrix $M_F$ and coupling rows $\Psi_F=\iota \Upsilon\hat P_F$, and with
the list $\Lambda_F=\set{\iota(e_u):u\text{ an end of an arc }e(c),\ c\in T_F}$. All other blocks and native
columns of $S$ are kept. Thus $S'$ is a system on $E\cup E'$. Its blocks are TU, on disjoint column sets, and their
lists consist of signed unit vectors at distinct vertices. A site with no private rows is a single column, which is
zero or a signed pair (merged sites have at least one private row by \cref{lem:host:absorb}, and sites on $Y$ keep
theirs, so the sites without private rows are the single columns of \cref{lem:host:first}).

\emph{Part~(i).} The list $\Lambda_F$ has two elements if $T_F$ is a single vector and three if it is a triangle,
by \cref{lem:host:graphic}. A terminal at a new vertex has sign $+1$, and a terminal at $v_j$ is
$\epsilon_je_{v_j}$. For a circuit $z$ of $\ker M_F$, \eqref{eq:host:circuit} gives $\hat P_Fz\in\set0\cup\pm T_F$, so
$\Psi_Fz$ is zero or $\pm\iota(\chi_{e(c)})=\pm(\iota(e_u)-\iota(e_w))$ for an arc $e(c)$ from $u$ to $w$ with
$c\in T_F$, a difference of two elements of $\Lambda_F$. This is the terminal condition.

\emph{Part~(ii).} For a treated block $i$ with final relation $\mathcal R$, let $(x_i,x_{E'_i})$ be its columns. We claim that
$(x_i,0)$ satisfies the private equations of all sites of $i$ and makes the coupling of these sites vanish at all new
vertices of $i$ if and only if $x_i\in\ker M_i$, and that then the coupling of the sites equals $P_ix_i$ at the old
vertices. Suppose $x_i\in\ker M_i$, and let $\xi$ be such that $(x_i,\xi)\in \mathcal R_i$. By (d) of
\cref{def:host:config}, $((x_i,0),\xi)\in \mathcal R$, so $M_Fx_F=0$ and $\sum_F\hat P_Fx_F=\omega(\xi)$. Applying $\iota \Upsilon$ gives
$\sum_F\Psi_Fx_F=\iota(\sum_j\xi_je_{\pi(j)})=\sum_j\xi_j\epsilon_je_{v_j}=P_ix_i$, which vanishes at new vertices.
Conversely, suppose $M_Fx_F=0$ for all sites and $y=\sum_F\Upsilon\hat P_Fx_F$ vanishes at the new vertices of $i$; only sites of
$i$ have nonzero coupling there. The vector $y$ lies in the image of $\Upsilon$, which is spanned by vectors $\chi_e$, so its
coordinates sum to zero. Hence $y=\sum_j\xi_je_{\pi(j)}$ with $\xi\in\Q^m_0$, that is, $y=\Upsilon\omega(\xi)$, and
$\sum_F\hat P_Fx_F=\omega(\xi)$ by injectivity of $\Upsilon$. So $((x_i,0),\xi)\in \mathcal R$, hence $(x_i,\xi)\in \mathcal R_i$, $x_i\in\ker M_i$, and
the coupling at the old vertices is $\iota(y)=P_ix_i$ as before. Since the untreated blocks and native columns are
unchanged, $x\in\ker S$ if and only if $(x,0)\in\ker S'$. For the row space, the restriction to $E$ of a vector $r$
of $\row S'$ satisfies $r|_E\cdot x=r\cdot(x,0)=0$ for every $x\in\ker S$; conversely, the vectors of $\Q^E$
orthogonal to all these restrictions are the $x$ with $(x,0)\perp\row S'$, that is, with $(x,0)\in\ker S'$. So the
restriction of $\row S'$ to $E$ is the annihilator of $\ker S$, which is $\row S$, and $\mur$ agrees.

\qed

\section{Planar networks for the cheapest costs}\label{app:planar}

This appendix proves \cref{thm:tables:planar}, which represents the cheapest cost of a table, up to a constant, by a
planar flow network and by a planar tension network with three terminals. Throughout, $f\colon\Z^3_0\to\Z\cup\set{+\infty}$
has a nonempty finite set $\Omega$ of finite values, and indices of traces are read modulo $3$. A \emph{unit transfer} is a
vector $e_i-e_k$ with $i\ne k$, and the \emph{root inequalities} are the inequalities
\begin{equation}\label{eq:app-planar:root}
  f(\xi+\vartheta_1)+f(\xi+\vartheta_2)\le f(\xi)+f(\xi+\vartheta_1+\vartheta_2)\qquad(\vartheta_1,\vartheta_2\text{ unit transfers, }\vartheta_1=\vartheta_2\text{ or }\vartheta_1\T \vartheta_2=1)
\end{equation}
of \cref{lem:tables:exchange}(ii).

By hypothesis $\Omega$ is the set of points of $\Z^3_0$ in a box and $f$ satisfies \eqref{eq:app-planar:root} whenever all four
values are finite. We take the smallest such box, $l_k=\min_\Omega\xi_k$ and $u_k=l_k+n_k=\max_\Omega\xi_k$; then
$n_k\le2\rho$, and $\Omega$ is still the set of points of $\Z^3_0$ in this box, since the box lies inside the given one.

\subsection{Slots and a four-point identity}

Put $\bar n=n_1+n_2+n_3$ and $p=-(l_1+l_2+l_3)$. A point $\xi$ of $\Omega$ is $l+\nu$ with $0\le\nu_k\le n_k$ and
$\nu_1+\nu_2+\nu_3=p$, and every such $\nu$ gives a point of $\Omega$; in particular $0\le p\le \bar n$. Put
$m=\bar n-p$. If $p=0$, then $\nu=0$ and $\Omega$ is a single point; then $n=0$ and $\bar n=0$. Likewise $m=0$ forces
$\nu=n$ and again $\bar n=0$. So either $\Omega$ is a single point and $p=m=\bar n=0$, or $p\ge1$ and $m\ge1$.

The \emph{slots} are $1,\dots,\bar n$, divided into the consecutive \emph{runs} $O_1=[1,n_1]$, $O_2=[n_1+1,n_1+n_2]$ and
$O_3=[n_1+n_2+1,\bar n]$; a run may be empty. For a $p$-subset $J$ of $[\bar n]$ put
\[
  \xi(J)=l+\bigl(\abs{J\cap O_1},\abs{J\cap O_2},\abs{J\cap O_3}\bigr)\in\Omega,
\]
so every point of $\Omega$ is $\xi(J)$ for some $J$. Put $\xi^0=\xi([p])$, $f_0=f(\xi^0)$ and $\bar f_J=f(\xi(J))-f_0$, an integer,
with $\bar f_{[p]}=0$. For a $(p-2)$-set $X$ and slots $s,s'\notin X$ we write $\bar f_{ss'}$ for $\bar f_{X\cup\set{s,s'}}$ when $X$ is
fixed.

\begin{lemma}[Four-point identity]\label{lem:app-planar:four}
Let $p\ge2$, let $X\subseteq[\bar n]$ have $p-2$ elements and let $a<b<c<d$ be slots outside $X$. Then
\begin{equation}\label{eq:app-planar:four}
  \bar f_{ac}+\bar f_{bd}=\min\bigl(\bar f_{ab}+\bar f_{cd},\ \bar f_{ad}+\bar f_{bc}\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Let $\iota(s)$ be the run of the slot $s$, and put $\xi_X=l+(\abs{X\cap O_k})_k$. Then
$\xi(X\cup\set{s,s'})=\xi_X+e_{\iota(s)}+e_{\iota(s')}$ depends only on the runs of $s$ and $s'$. Since the runs are consecutive,
$\iota(a)\le\iota(b)\le\iota(c)\le\iota(d)$, and as there are only three runs, two consecutive slots in the list
$a,b,c,d$ lie in a common run $i$. All six values in \eqref{eq:app-planar:four} are finite.

If $\iota(a)=\iota(b)=i$, then $\bar f_{ac}=\bar f_{bc}$ and $\bar f_{bd}=\bar f_{ad}$, so the left side equals $\bar f_{ad}+\bar f_{bc}$, and it
remains to show $\bar f_{ac}+\bar f_{bd}\le \bar f_{ab}+\bar f_{cd}$. Put $j=\iota(c)$, $k=\iota(d)$ and $\xi'=\xi(X\cup\set{a,b})$. If $j=i$, then
$\bar f_{ac}=\bar f_{ab}$ and $\bar f_{bd}=\bar f_{cd}$; if $k=i$, then also $j=i$. Otherwise $j,k\ne i$, and with the unit transfers
$\vartheta_1=e_j-e_i$ and $\vartheta_2=e_k-e_i$ the four sets give the traces $\xi'$ ($ab$), $\xi'+\vartheta_1$ ($ac$), $\xi'+\vartheta_2$ ($bd$) and $\xi'+\vartheta_1+\vartheta_2$ ($cd$). Here
$\vartheta_1=\vartheta_2$ if $j=k$, and $\vartheta_1\T \vartheta_2=1$ otherwise, so \eqref{eq:app-planar:root} is the required inequality.

If $\iota(c)=\iota(d)=i$, then $\bar f_{ac}=\bar f_{ad}$ and $\bar f_{bd}=\bar f_{bc}$, and it remains to show $\bar f_{ad}+\bar f_{bc}\le \bar f_{ab}+\bar f_{cd}$.
With $j=\iota(a)$, $k=\iota(b)$ and $\xi'=\xi(X\cup\set{c,d})$ the sets $cd,ad,bc,ab$ give the traces $\xi'$, $\xi'+(e_j-e_i)$,
$\xi'+(e_k-e_i)$ and $\xi'+(e_j-e_i)+(e_k-e_i)$; if $k=i$ the two sides agree, and otherwise \eqref{eq:app-planar:root} applies as
before.

If $\iota(b)=\iota(c)=i$, then $\bar f_{ac}=\bar f_{ab}$ and $\bar f_{bd}=\bar f_{cd}$, and it remains to show $\bar f_{ab}+\bar f_{cd}\le \bar f_{ad}+\bar f_{bc}$.
With $j=\iota(a)$, $k=\iota(d)$ and $\xi'=\xi(X\cup\set{b,c})$ the sets $bc,ab,cd,ad$ give the traces $\xi'$, $\xi'+(e_j-e_i)$,
$\xi'+(e_k-e_i)$ and $\xi'+(e_j-e_i)+(e_k-e_i)$; if $j=i$ or $k=i$ the two sides agree, and otherwise \eqref{eq:app-planar:root}
applies.
\end{proof}

\begin{lemma}[Values on staircase sets determine the array]\label{lem:app-planar:determine}
For $0\le A\le m$ and $0\le B\le p$ put $J(A,B)=[p-B]\cup[p-B+A+1,p+A]$. Let $\bar f$ and $\bar f'$ be real functions on the $p$-subsets
of $[\bar n]$ that both satisfy \eqref{eq:app-planar:four} for all $X,a,b,c,d$ as in \cref{lem:app-planar:four}. If $\bar f$ and $\bar f'$
agree on all sets $J(A,B)$, then $\bar f=\bar f'$.
\end{lemma}

\begin{proof}
The membership string of $J(A,B)$ is $1^{p-B}0^A1^B0^{m-A}$, so the sets $J(A,B)$ are exactly the $p$-sets whose string
has the form $1^\alpha0^\beta1^\gamma0^\epsilon$. For a $p$-set $J$ that is not of this form let $\phi(J)$ be its largest
element minus its smallest missing slot, and $\sigma(J)$ the sum of its elements. We prove $\bar f_J=\bar f'_J$ by induction on the
pair $(\phi(J),-\sigma(J))$ in lexicographic order; there are finitely many $p$-sets, and the sets $J(A,B)$ are the base.

Let $J$ be of the other kind. Let $a$ be the smallest missing slot. Some element of $J$ exceeds $a$, since otherwise
$J=[p]$; let $b$ be the smallest one, $d$ the largest element of $J$, and $c$ the largest missing slot below $d$, which
exists since $a<d$. We claim $b<c$. Otherwise $c<b$, and since all slots from $a$ to $b-1$ are missing and all slots
from $c+1$ to $d$ are present, $c=b-1$ and $J=[1,a-1]\cup[b,d]$, which has the excluded form. So $a<b<c<d$, with $b,d\in J$
and $a,c\notin J$. Put $X=J\setminus\set{b,d}$, so that $J=X\cup\set{b,d}$, and
\[
  \bar f_J=\min\bigl(\bar f_{ab}+\bar f_{cd},\ \bar f_{ad}+\bar f_{bc}\bigr)-\bar f_{ac},
\]
and likewise for $\bar f'$. It suffices to show that each of the five sets $X\cup\set{a,b}$, $X\cup\set{c,d}$,
$X\cup\set{a,d}$, $X\cup\set{b,c}$, $X\cup\set{a,c}$ is of the form $J(A,B)$ or has a smaller pair. All slots below $a$
lie in $X$. The sets containing $a$, namely those with $ab$, $ad$ and $ac$, contain $[1,a]$, so their smallest missing slot
exceeds $a$; their largest element is at most $d$. The sets without $d$, namely those with $ab$, $bc$ and $ac$, have largest
element below $d$, because $J$ has no element above $d$; those with $bc$ still miss $a$. Hence the sets with $ab$, $ad$, $ac$
and $bc$ have smaller $\phi$. The set $X\cup\set{c,d}$ still misses $a$ and contains all of $[1,a-1]$ and $d$, so it has the
same $\phi$, and its element sum is larger by $c-b>0$.
\end{proof}

\subsection{The grid and its corner values}

Let $p,m\ge1$. The \emph{grid} $\Gamma_0$ has, for each cell $(i,j)$ with $1\le i\le p$ and $1\le j\le m$ (rows numbered
from the top, columns from the left), an \emph{input} $x_{ij}$ and an \emph{output} $z_{ij}$, and it has slot vertices
$w_1,\dots,w_{\bar n}$. Its arcs are the \emph{internal} arcs $x_{ij}\to z_{ij}$, the \emph{east} arcs $z_{ij}\to x_{i,j+1}$ for
$j<m$, the \emph{south} arcs $z_{ij}\to x_{i+1,j}$ for $i<p$, the \emph{entry} arcs $w_i\to x_{i1}$ for $1\le i\le p$, and the
\emph{exit} arcs $z_{pj}\to w_{p+j}$ for $1\le j\le m$ (\cref{fig:app-planar:grid}). The entry arc of row $i$ is the arc of
slot $i$, and the exit arc of column $j$ the arc of slot $p+j$. Every input has exactly one leaving arc and every output
exactly one entering arc, namely its internal arc.

The \emph{corners} are the pairs $(i,j)$ with $0\le i\le p$ and $0\le j\le m$; corner $(i,j)$ is the lower right corner of
cell $(i,j)$. We assign to each arc of the grid two corners: to the east arc leaving cell $(i,j)$, and to the entry arc of row $i$ (where $j=0$), the corners $(i-1,j)$ and
$(i,j)$; to the south arc leaving cell $(i,j)$, and to the exit arc of column $j$ (where $i=p$), the corners $(i,j-1)$ and
$(i,j)$; to the internal arc of cell $(i,j)$ the corners $(i,j-1)$ and $(i-1,j)$. The \emph{boundary corners}
$c_0,\dots,c_{\bar n}$ are $c_k=(k,0)$ for $k\le p$ and $c_{p+j}=(p,j)$ for $j\le m$; the arc of slot $s$ has the corners $c_{s-1}$
and $c_s$.

We call a real function $y$ on the arcs a \emph{circulation} of the grid if at every input and every output the values
on entering arcs sum to the values on leaving arcs; slot vertices are exempt. For a circulation write $E_{ij}$ for its
value on the east arc leaving cell $(i,j)$ ($1\le j<m$), $E_{i0}$ for its value on the entry arc of row $i$, $S_{ij}$ for
its value on the south arc leaving cell $(i,j)$ ($i<p$), $S_{pj}$ for its value on the exit arc of column $j$, and
$I_{ij}$ for its value on the internal arc of cell $(i,j)$. Put $E_{im}=0$ and $S_{0j}=0$.

\begin{lemma}[Corner values]\label{lem:app-planar:heights}
The formulas
\[
  E_{ij}=Y_{ij}-Y_{i-1,j},\qquad S_{ij}=Y_{i,j-1}-Y_{ij},\qquad I_{ij}=Y_{i,j-1}-Y_{i-1,j}
\]
give a bijection between the circulations of the grid and the real functions $Y$ on the corners with $Y_{0j}=0$ for all
$j$ and $Y_{im}=0$ for all $i$. Integral circulations correspond to integral $Y$. For every arc, its value is the
difference of the values at its two corners.
\end{lemma}

\begin{proof}
Given a circulation, define $Y_{0j}=0$ and $Y_{ij}=Y_{i-1,j}+E_{ij}$, so that $Y_{ij}=\sum_{i'\le i}E_{i'j}$. Then
$Y_{im}=0$, because $E_{im}=0$. We show $S_{ij}=Y_{i,j-1}-Y_{ij}$ by induction on $i$; for $i=0$ both sides are zero.
Conservation at the input and at the output of cell $(i,j)$ reads $E_{i,j-1}+S_{i-1,j}=I_{ij}=E_{ij}+S_{ij}$. With the
induction hypothesis $S_{i-1,j}=Y_{i-1,j-1}-Y_{i-1,j}$ this gives
\[
  S_{ij}=E_{i,j-1}+Y_{i-1,j-1}-Y_{i-1,j}-E_{ij}=Y_{i,j-1}-Y_{ij},
\]
and then $I_{ij}=E_{i,j-1}+S_{i-1,j}=Y_{i,j-1}-Y_{i-1,j}$. Conversely, given $Y$ with zero top row and right column,
define the arc values by the formulas. They give $E_{im}=Y_{im}-Y_{i-1,m}=0$ and $S_{0j}=Y_{0,j-1}-Y_{0j}=0$, as required for
the absent arcs, and at cell $(i,j)$ both the entering and the leaving values sum to $Y_{i,j-1}-Y_{i-1,j}$, so they define a
circulation. The two constructions are inverse to each other, and both preserve integrality.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.66,>={Stealth[length=4pt]}]
\foreach \i in {0,...,3}{\draw[gray!60] (0,\i)--(5,\i);}
\foreach \j in {0,...,5}{\draw[gray!60] (\j,0)--(\j,3);}
\foreach \i in {1,2,3}{\draw[->,thick] (-1.1,\i-0.5)--(-0.1,\i-0.5);}
\foreach \j in {1,...,5}{\draw[->,thick] (\j-0.5,-0.1)--(\j-0.5,-1.1);}
\foreach \i in {0,...,3}{\foreach \j in {0,...,5}{\fill[gray] (\j,\i) circle (1.3pt);}}
\draw[very thick,->] (-0.1,1.5)--(2.5,1.5)--(2.5,-0.1);
\draw[very thick,->] (-0.1,0.5)--(1.5,0.5)--(1.5,-0.1);
\node[left] at (-1.1,2.5) {\small $1$};\node[left] at (-1.1,1.5) {\small $2$};\node[left] at (-1.1,0.5) {\small $3$};
\foreach \j in {1,...,5}{\node[below] at (\j-0.5,-1.1) {\small $\j$};}
\draw[decorate,decoration={brace,amplitude=4pt}] (-1.9,0) -- (-1.9,3) node[midway,left=5pt] {\small rows};
\draw[decorate,decoration={brace,amplitude=4pt,mirror}] (0,-1.9) -- (5,-1.9) node[midway,below=5pt] {\small columns};
\end{tikzpicture}
\caption{The grid with $p=3$ rows and $m=5$ columns. Cells are the squares, corners the dots. Slots $1,2,3$ are the
entries on the left and slots $4,\dots,8$ the exits at the bottom. The two paths form the only flow selecting
$J(3,2)=\set{1,5,6}$: rows $2,3$ are used and are matched to columns $3,2$.}
\label{fig:app-planar:grid}
\end{figure}

For a circulation, the boundary values $Y(c_k)$ satisfy $Y(c_0)=Y(c_{\bar n})=0$, and
\begin{equation}\label{eq:app-planar:boundary}
  Y(c_s)-Y(c_{s-1})=E_{s0}\quad(s\le p),\qquad Y(c_{p+j})-Y(c_{p+j-1})=-S_{pj}\quad(1\le j\le m).
\end{equation}

An integral circulation with values in $\set{0,1}$ is a \emph{flow} of the grid. A flow $y$ \emph{selects} the set
$J(y)$ of slots whose entry arc carries $0$ or whose exit arc carries $1$.

\begin{lemma}[Flows and slot sets]\label{lem:app-planar:flows}
For every flow $y$ the set $J(y)$ has $p$ elements, and the arcs of value one form vertex-disjoint directed paths, each
from the slot vertex of a used entry to the slot vertex of a used exit. Every $p$-subset of $[\bar n]$ is selected by a flow.
\end{lemma}

\begin{proof}
Summing conservation over all inputs and outputs, the values on the entry arcs and on the exit arcs have the same sum
$t$; then $J(y)$ has $(p-t)+t=p$ elements. An input has one leaving arc and an output one entering arc, so each carries
the value $0$ or $1$ in total, and lies on at most one arc of value one on each side. The grid is acyclic, since every arc
goes east or south, so the arcs of value one form vertex-disjoint directed paths, which begin and end at slot vertices.

Let $J$ be a $p$-set. The used entries are the rows $r_1<\dots<r_t$ in $[p]\setminus J$, and the used exits the columns
$j$ with $p+j\in J$; there are $\abs{J\setminus[p]}=p-\abs{J\cap[p]}=t$ of them, say $k_1>\dots>k_t$. Let the path $Q_s$
enter row $r_s$, run east along row $r_s$ through the cells $(r_s,1),\dots,(r_s,k_s)$, and then south through the cells
$(r_s,k_s),\dots,(p,k_s)$ to the exit of column $k_s$. For $s<s'$ the path $Q_{s'}$ uses the cells of row $r_{s'}$ in columns
at most $k_{s'}<k_s$ and the cells of column $k_{s'}$ in rows at least $r_{s'}>r_s$; the path $Q_s$ uses row $r_s$ and, in
rows below $r_s$, only column $k_s$. So the paths use disjoint cells, and their indicator vectors sum to a flow selecting
$J$.
\end{proof}

\begin{lemma}[No alternating ends]\label{lem:app-planar:nonalt}
Let $Q$ and $Q'$ be vertex-disjoint paths in the underlying undirected graph of the grid, $Q$ joining the slot vertices
$w_{s_1}$ and $w_{s_2}$ and $Q'$ joining $w_{s_3}$ and $w_{s_4}$, with $s_1<s_2$ and $s_3<s_4$. Then the slots do not
alternate, that is, neither $s_1<s_3<s_2<s_4$ nor $s_3<s_1<s_4<s_2$.
\end{lemma}

\begin{proof}
Slot vertices have degree one, so both paths have all their inner vertices among inputs and outputs. Let $y$ be the signed
unit flow along $Q$: the value $1$ on arcs of $Q$ traversed forward from $w_{s_1}$ to $w_{s_2}$, $-1$ on arcs traversed
backward, and $0$ elsewhere. It is a circulation, so it has corner values $Y$ by \cref{lem:app-planar:heights}. By
\eqref{eq:app-planar:boundary} the boundary values change only at the slots $s_1$ and $s_2$, by $\pm1$ each, and since
$Y(c_0)=Y(c_{\bar n})=0$ the two changes are opposite. So $Y(c_k)\ne0$ for $s_1\le k<s_2$ and $Y(c_k)=0$ for $k<s_1$ and for $k\ge s_2$.

The three arcs at an input $x_{ij}$ have as corners the three corners $(i-1,j-1)$, $(i,j-1)$, $(i-1,j)$, and the three arcs
at an output $z_{ij}$ the corners $(i,j-1)$, $(i-1,j)$, $(i,j)$; an absent east or north arc has value zero, consistent with
the conventions $E_{im}=S_{0j}=0$. Every input and every output has at least two arcs, and the corner pairs of any two of its arcs together contain its
three corners. If the node lies off $Q$, all its arcs carry the value $0$, so by \cref{lem:app-planar:heights} its three
corners have equal values. Two consecutive vertices of $Q'$ are joined by an arc,
whose two corners belong to the corner triples of both of them. Hence all corners of all arcs of $Q'$, including the
arcs of the slots $s_3$ and $s_4$, have one common value. In particular $Y(c_{s_3})=Y(c_{s_4})$. If $s_1<s_3<s_2<s_4$, then
$Y(c_{s_3})\ne0=Y(c_{s_4})$; if $s_3<s_1<s_4<s_2$, then $Y(c_{s_3})=0\ne Y(c_{s_4})$. Both are impossible.
\end{proof}

Give the arcs of the grid arbitrary real costs $\gamma$. For a $p$-set $J$ let $\bar f'_J$ be the least cost
$\sum_e\gamma_ey_e$ of a flow $y$ selecting $J$; it is finite by \cref{lem:app-planar:flows}.

\begin{lemma}[Least flow costs satisfy the identity]\label{lem:app-planar:exchange}
For arbitrary real costs, $\bar f'$ satisfies \eqref{eq:app-planar:four}.
\end{lemma}

\begin{proof}
Let $y,y'$ be flows. Form the \emph{difference graph}: orient each arc with $y=1$ and $y'=0$ forward, each arc with $y=0$ and
$y'=1$ backward, and drop the other arcs. At an input or output both flows pass $0$ or $1$ unit through the single arc on
one side. If both pass one unit along the same arcs, or both pass none, no oriented arc meets the node. If both pass one
unit along different arcs, these two arcs lie on the same side of the node; the arc of $y$ is oriented in its own
direction and the arc of $y'$ against it, so one of them enters the node and the other leaves it. If only $y$ passes one unit, its two arcs are oriented through the node in its
direction; if only $y'$ does, its two arcs are oriented through the node against its direction. So every input and output
has in-degree and out-degree equal and at most one. A slot vertex has an oriented arc exactly when it lies in
$J(y)\triangle J(y')$. It is a \emph{sink} (the arc enters it) when it lies only in $J(y)$, because an exit used by $y$ alone and an entry used by $y'$ alone are both oriented toward the slot vertex. It is a \emph{source} when it lies only in $J(y')$.
Hence the difference graph is a disjoint union of directed cycles and of directed paths, each from a source to a sink.

Let $Q$ be one of these paths, from the source $w_s$ to the sink $w_t$. Interchange the values of $y$ and $y'$ on the arcs
of $Q$. The results $\tilde y,\tilde y'$ are again flows: on $Q$ the difference $y-y'$ is the signed unit flow of $Q$, which
conserves at the inner vertices of $Q$, and no other arc at these vertices has $y\ne y'$. Moreover
$\tilde y+\tilde y'=y+y'$, so the total cost is unchanged, $J(\tilde y)=J(y)\setminus\set t\cup\set s$ and
$J(\tilde y')=J(y')\setminus\set s\cup\set t$.

Fix $X$ and $a<b<c<d$. Take optimal flows $y$ for $X\cup\set{a,c}$ and $y'$ for $X\cup\set{b,d}$. The sinks are $w_a,w_c$ and
the sources $w_b,w_d$, joined by two paths. If the path ending at $w_a$ starts at $w_b$, the interchange on it gives flows
for $X\cup\set{b,c}$ and $X\cup\set{a,d}$; if it starts at $w_d$, flows for $X\cup\set{c,d}$ and $X\cup\set{a,b}$. Either way
$\min(\bar f'_{ab}+\bar f'_{cd},\bar f'_{ad}+\bar f'_{bc})\le \bar f'_{ac}+\bar f'_{bd}$.

Conversely take optimal flows $y$ for $X\cup\set{a,b}$ and $y'$ for $X\cup\set{c,d}$. The sinks are $w_a,w_b$ and the sources
$w_c,w_d$. The two paths are vertex-disjoint paths of the underlying graph, so by \cref{lem:app-planar:nonalt} they do not
join $a$ with $c$ and $b$ with $d$; hence one joins $w_c$ to $w_b$, and the interchange on it gives flows for $X\cup\set{a,c}$
and $X\cup\set{b,d}$. So $\bar f'_{ac}+\bar f'_{bd}\le \bar f'_{ab}+\bar f'_{cd}$. In the same way, from optimal flows for $X\cup\set{a,d}$ and
$X\cup\set{b,c}$ the paths cannot join $b$ with $d$ and $a$ with $c$, so one joins $w_b$ to $w_a$, and the interchange gives
flows for $X\cup\set{b,d}$ and $X\cup\set{a,c}$; so $\bar f'_{ac}+\bar f'_{bd}\le \bar f'_{ad}+\bar f'_{bc}$.
\end{proof}

\subsection{Prices and the forced flows}

\begin{lemma}[Staircase sets have one flow]\label{lem:app-planar:forced}
Let $0\le A\le m$, $0\le B\le p$ and $t=\min(A,B)$. Exactly one flow selects $J(A,B)$. It consists of the paths $Q_s$,
$1\le s\le t$, where $Q_s$ enters row $r_s=p-B+s$, runs east along that row to column $k_s=A-s+1$ and then south along that
column to its exit.
\end{lemma}

\begin{proof}
If $A\ge B$, then $J(A,B)$ contains the entries $1,\dots,p-B$ and the exits of columns $A-B+1,\dots,A$. If $A<B$, it contains
the entries $1,\dots,p-B$ and $p-B+A+1,\dots,p$ and the exits of columns $1,\dots,A$. In both cases the used rows are
$r_1<\dots<r_t$ and the used columns $k_1>\dots>k_t$ as stated. By \cref{lem:app-planar:flows} a flow selecting $J(A,B)$ is a
family of vertex-disjoint directed paths matching the used rows with the used columns. If row $r$ is matched with column
$k$ and row $r'>r$ with column $k'$, the slots are $r<r'<p+k,p+k'$, and \cref{lem:app-planar:nonalt} forbids $k<k'$. So
row $r_s$ is matched with column $k_s$.

A directed path runs east and south. We show that the path from row $r_s$ is $Q_s$, by downward induction on $s$. If $t=0$, the only flow is zero. For $s=t$,
either $t=B$ and $r_t=p$ is the bottom row, where the path can only run east until it leaves by the exit of column $k_t$, or
$t=A$ and $k_t=1$, where the path cannot leave column $1$ and runs south. Let $s<t$, and assume that $Q_{s+1}$ is the path
from row $r_s+1$; it uses the cells $(r_s+1,1),\dots,(r_s+1,k_s-1)$. The path from row $r_s$ runs east along row $r_s$ to some
column $c$ and then enters the cell $(r_s+1,c)$. Since it ends in column $k_s$ and never moves west, $c\le k_s$; since the
cells $(r_s+1,c)$ with $c<k_s$ belong to $Q_{s+1}$, $c=k_s$. From there it cannot move east, so it runs south to the exit.
\end{proof}

For $1\le i\le p$ and $1\le j\le m$ put
\[
  \varpi(i,j)=\bar f_{J(j,\,p-i+1)}-\bar f_{J(j-1,\,p-i)}.
\]
Give the entry arc of row $i$ the cost $\varpi(i,1)$, the east arc from cell $(i,j)$ to cell $(i,j+1)$ the cost $\varpi(i,j+1)-\varpi(i,j)$,
and all other arcs the cost zero. A path that enters row $i$, runs east to column $k$ and then south costs
$\varpi(i,1)+\sum_{j=1}^{k-1}(\varpi(i,j+1)-\varpi(i,j))=\varpi(i,k)$.

\begin{lemma}[The least flow costs are the table values]\label{lem:app-planar:prices}
With these costs, $\bar f'_J=\bar f_J$ for every $p$-set $J$.
\end{lemma}

\begin{proof}
By \cref{lem:app-planar:forced} and the cost of a path,
\begin{align*}
  \bar f'_{J(A,B)}&=\sum_{s=1}^tP(p-B+s,\,A-s+1)=\sum_{s=1}^t\bigl(\bar f_{J(A-s+1,B-s+1)}-\bar f_{J(A-s,B-s)}\bigr)\\
  &=\bar f_{J(A,B)}-\bar f_{J(A-t,B-t)}.
\end{align*}
One of $A-t$ and $B-t$ is zero, and $J(0,B')=J(A',0)=[p]$, so the last term is $\bar f_{[p]}=0$. Thus $\bar f'$ and $\bar f$ agree on all sets
$J(A,B)$. Both satisfy \eqref{eq:app-planar:four}, by \cref{lem:app-planar:four,lem:app-planar:exchange}, so
\cref{lem:app-planar:determine} gives $\bar f'=\bar f$.
\end{proof}

\subsection{Proof of the theorem}

\begin{proof}[Proof of \cref{thm:tables:planar}]
Let $l,n,\bar n,p,m$,
$\xi^0$ and $f_0=f(\xi^0)$ be as above. The \emph{net inflow} of a flow at a vertex is the total value on the arcs entering it
minus the total value on the arcs leaving it, and the cost of a flow or tension is the sum over the arcs of the arc cost
times the value.

\emph{The flow network.} If $\Omega=\set{\xi^0}$, the network has the three terminals $T_1,T_2,T_3$ and the \emph{triangle}
described below. Otherwise $p,m\ge1$; take the grid with the costs of \cref{lem:app-planar:prices}, and identify all slot
vertices $w_s$ with $s\in O_i$ with one new vertex, the terminal $T_i$. Add the triangle: arcs $T_1\to T_2$, $T_2\to T_3$ and
$T_3\to T_1$ of cost zero, whose bounds fix their values to $\varphi_1=-\xi^0_1$, $\varphi_2=-\xi^0_1-\xi^0_2=\xi^0_3$ and
$\varphi_3=0$. All other arcs have bounds $[0,1]$. The triangle gives $T_i$ the net inflow
$\varphi_{i-1}-\varphi_i=\xi^0_i$.

Let $y$ be a flow of the grid. By the definition of $J(y)$, the entry arc of slot $s\le p$ carries $1-[s\in J(y)]$ and the exit
arc of slot $s>p$ carries $[s\in J(y)]$. So the net inflow at $T_i$ from the grid is
\[
  \sum_{s\in O_i,\,s>p}[s\in J(y)]-\sum_{s\in O_i,\,s\le p}\bigl(1-[s\in J(y)]\bigr)=\abs{J(y)\cap O_i}-\abs{O_i\cap[p]}
  =\xi_i(J(y))-\xi^0_i,
\]
and the total net inflow at $T_i$ is $\xi_i(J(y))$. The integral flows of the network with zero net inflow at the inputs and
outputs are exactly the flows of the grid together with the fixed triangle. Hence, for $\xi\in\Z^3_0$, the least cost of an
integral flow with net inflow $\xi_i$ at $T_i$ is the minimum of $\bar f'_J$ over the $p$-sets $J$ with $\xi(J)=\xi$. If $\xi\notin\Omega$,
there is no such set and the minimum is $+\infty$. If $\xi\in\Omega$, all such $J$ have $\bar f'_J=\bar f_J=f(\xi)-f_0$ by
\cref{lem:app-planar:prices}. If $\Omega=\set{\xi^0}$, the network is the triangle alone, which forces the net inflow
$\xi^0$ at cost $0=f(\xi^0)-f_0$, and every other $\xi$ is infeasible. This proves (i).

The grid is planar, and its slot arcs leave it on the outer boundary in the order of the slots, along the west side from the
top and then along the south side from the left. The runs are consecutive, so the identification of each run with a
terminal placed in the outer face keeps the drawing planar, with $T_1,T_2,T_3$ in this order on the outer face. The triangle
is drawn in the outer face around the grid. The network is loopless and connected, since the grid is connected and every
terminal lies on the triangle.

\emph{The tension network.} Its vertices are the corners and three terminals $\tau_1,\tau_2,\tau_3$. For each arc of the grid it
has an arc between the two corners of that arc, directed so that its tension equals the formula of
\cref{lem:app-planar:heights}: from $(i-1,j)$ to $(i,j)$ for the east arcs and entry arcs, from $(i,j)$ to $(i,j-1)$ for the south
arcs and exit arcs, and from $(i-1,j)$ to $(i,j-1)$ for the internal arcs, each with the bounds $[0,1]$ and the cost of the grid
arc. It also has arcs $(0,j-1)\to(0,j)$ for $1\le j\le m$ and $(i-1,m)\to(i,m)$ for $1\le i\le p$ with bounds $[0,0]$ and cost
zero, and for each $i$ a link from $\tau_i$ to the boundary corner $c_{\varrho_i}$, where $\varrho_1=0$, $\varrho_2=n_1$ and
$\varrho_3=n_1+n_2$, of cost zero, whose bounds fix its tension to $\xi^0_1+\dots+\xi^0_{i-1}$. If $\Omega$ is a single point,
there is the single corner $(0,0)$ and the three links. The corners with these arcs form a rectangular mesh with one diagonal in
each cell, which is planar and connected; the leaves $\tau_i$ hang from boundary corners in the order $\varrho_1\le\varrho_2\le\varrho_3$,
so they lie on the outer face in cyclic order, and the network is loopless.

Let $\eta\in\Z^3$ with $\eta_i-\eta_{i+1}=\xi_i$ for all $i$, and let $\pi$ be an integral potential on the network with
$\pi(\tau_i)=\eta_i$ whose tensions satisfy all bounds. The arcs of bounds $[0,0]$ make $\pi$ constant on the top row and the
right column of corners. Subtracting this constant from $\pi$ on the corners gives corner values $Y$ as in
\cref{lem:app-planar:heights}, and the tensions on the arcs of the grid are the values of a circulation with values in
$\set{0,1}$, that is, of a flow $y$, of the same cost. By \eqref{eq:app-planar:boundary} the boundary value changes
across run $O_i$ by
\[
  \sum_{s\in O_i,\,s\le p}\bigl(1-[s\in J(y)]\bigr)-\sum_{s\in O_i,\,s>p}[s\in J(y)]=\xi^0_i-\xi_i(J(y)).
\]
The links give $\pi(c_{\varrho_i})=\eta_i+\xi^0_1+\dots+\xi^0_{i-1}$, and $\pi(c_{\bar n})=\pi(c_0)$, since both corners lie on the top
row or the right column. Comparing, for $i=1,2$,
$\xi^0_i-\xi_i(J(y))=\pi(c_{\varrho_{i+1}})-\pi(c_{\varrho_i})=\eta_{i+1}-\eta_i+\xi^0_i$, so $\xi_i(J(y))=\eta_i-\eta_{i+1}=\xi_i$;
for $i=3$, $\xi^0_3-\xi_3(J(y))=\pi(c_{\bar n})-\pi(c_{\varrho_3})=\eta_1-\eta_3-\xi^0_1-\xi^0_2=\eta_1-\eta_3+\xi^0_3$, so
$\xi_3(J(y))=\eta_3-\eta_1=\xi_3$.
Conversely, for every flow $y$ with $\xi(J(y))=\xi$, take its corner values $Y$ and put $\pi=Y+\eta_1$ on the corners and
$\pi(\tau_i)=\eta_i$; the same computation read backward shows that all links are satisfied, and the cost is that of $y$.
Hence the least cost of such a potential is the minimum of $\bar f'_J$ over the $p$-sets $J$ with $\xi(J)=\xi$, which is $f(\xi)-f_0$
if $\xi\in\Omega$ and $+\infty$ otherwise. This value does not depend on the choice of $\eta$, so it is also the least cost of
an integral potential whose terminal values $\eta$ satisfy $\eta_i-\eta_{i+1}=\xi_i$. An integral tension of the connected network is the tension of an
integral potential, unique up to an additive constant, and
the constant changes neither the tension nor the differences $\eta_i-\eta_{i+1}$; so this is also the least cost of an
integral tension as in (ii). This proves (ii); in the single-point case the three links alone force
$\eta_i-\eta_{i+1}=\xi^0_i$ at cost zero.

\emph{The binary network.} Delete the triangle from the flow network. All remaining arcs have bounds $[0,1]$. If
$\Omega=\set{\xi^0}$, the network consists of the three terminals, the only flow is zero, and its net inflow $\zeta=0$
has cost $0=f(\xi^0)-f_0$, while $f(\xi^0+\zeta)=+\infty$ for $\zeta\ne0$. Otherwise, by the computation above, a flow $y$
of the grid has net inflow $\xi_i(J(y))-\xi^0_i$ at $T_i$, and the integral flows with zero net inflow at the inputs and
outputs are the flows of the grid. So the least cost of an integral flow with net inflow $\zeta_i$ at $T_i$ is the
minimum of $\bar f'_J$ over the $p$-sets $J$ with $\xi(J)=\xi^0+\zeta$, which is $f(\xi^0+\zeta)-f_0$ as in the proof of (i).
Finally $\xi^0=\xi([p])$ fills the slots of $O_1$ first and then those of $O_2$, so it is the point of $\Omega$ with the
largest first coordinate and, among those, the largest second coordinate. This proves (iii).

\emph{Size and work.} Since $n_k\le2\rho$, we have $p+m=\bar n\le6\rho$ and $pm\le(\bar n/2)^2\le9\rho^2$. The grid has $2pm$ inputs and outputs
and $pm+p(m-1)+(p-1)m+p+m=3pm$ arcs. So the flow network has $2pm+3\le18\rho^2+3$ vertices and $3pm+3\le27\rho^2+3$ arcs, and the
tension network has $(p+1)(m+1)+3=pm+p+m+4\le9\rho^2+6\rho+4$ vertices and $3pm+p+m+3\le27\rho^2+6\rho+3$ arcs. All bounds are integers, of
width at most one.

Take points $\xi',\xi''$ of $\Omega$ with $\xi'_k=l_k$ and $\xi''_k=u_k$, and write $\xi''-\xi'$ as a sum of unit transfers
conformal to it, pairing its positive units with its negative units. Adding them to $\xi'$ one at a time gives points
coordinatewise between $\xi'$ and $\xi''$, hence in $\Omega$; they are distinct, since each step lowers the $\ell_1$-distance
to $\xi''$ by two; and there are at least $n_k$ steps, since each changes coordinate $k$ by at most one. So
$n_k\le\abs\Omega-1$ and $\bar n\le3\abs\Omega$. The construction reads $l,n$ from the table, and for each of the $(m+1)(p+1)$ sets $J(A,B)$ it counts the
elements in each run and looks up $f(\xi(J(A,B)))$ in the table. The costs are differences of at most four table values,
and the fixed values are sums of at most two coordinates of $\xi^0$. So the
number of operations is polynomial in $\abs\Omega$, and all numbers have bit length polynomial in that of the input.
\end{proof}

\section{The directed grid theorem for intersecting brambles}\label{app:grid}
\providecommand{\Cyl}{\mathrm{Cyl}}

This appendix proves \cref{thm:cycles:grid} of \cref{sec:cycles}, which gives many disjoint cycles in a digraph
with a large intersecting bramble. We state the case that we prove; the terms are defined in \cref{sec:app-grid:defs}.

\medskip\noindent\textbf{\Cref{thm:cycles:grid} for digraphs without loops or parallel arcs (with $q$ in place of $r$).}\enspace\emph{Let
$\mathrm{tow}_0(x)=x$ and $\mathrm{tow}_{i+1}(x)=2^{\mathrm{tow}_i(x)}$. Let $q\ge2$ be an integer and let $\Gamma$ be a
finite digraph without loops or parallel arcs \textup{(}opposite arcs are allowed\textup{)}. If $\Gamma$ has an
intersecting bramble of order at least $\mathrm{tow}_{500}(\max(128,q))$, then $\Gamma$ contains a subdivision of
$\dwall_q$.}

\medskip
The paragraph after \cref{thm:cycles:grid} reduces the theorem, with its last sentence, to this case. This appendix
proves it, following the method of \cite{KK}; to keep the paper self-contained we prove every
step.

The idea of the proof is sketched after \cref{thm:cycles:grid}.

\subsection{Definitions and two tools}\label{sec:app-grid:defs}

All digraphs are finite; paths are directed, have at least one vertex and repeat none. The subpath of a path $P$
\emph{spanning} its vertices in a set $Y$ runs from its first to its last vertex in $Y$. A \emph{linkage} is a family
of pairwise vertex-disjoint paths; its \emph{order} is the number of paths, and its start and end sets are the sets
of first and last vertices of its paths. An $S$-to-$T$ linkage has its start set in $S$ and its end set in $T$ (a path
may be one vertex of $S\cap T$); $\bigcup\mathcal P$ is the subgraph formed by the paths of $\mathcal P$. A family of
walks has \emph{congestion} at most $c$ if every vertex lies on at most $c$ of them.

A set $\mathcal X\subseteq V(\Gamma)$ is \emph{well-linked} in $\Gamma$ if for all $S,T\subseteq\mathcal X$ with $|S|=|T|$
there is an $S$-to-$T$ linkage of order $|S|$ in $\Gamma$. A linkage $\mathcal Q$ is \emph{anchored} at $\mathcal X$ if
$\Gamma$ has a linkage of order $|\mathcal Q|$ from $\mathcal X$ to the start set of $\mathcal Q$ (the \emph{heads}) and,
separately, one from the end set of $\mathcal Q$ to $\mathcal X$ (the \emph{tails}); these may meet each other and
anything else. A linkage $\mathcal P$ of order $p\ge1$ with start set $S$ and end set $T$ is \emph{minimal relative}
to a subgraph $\Xi$ if for every arc $e$ of $\bigcup\mathcal P$ not in $\Xi$, the digraph
$(\bigcup\mathcal P\cup\Xi)-e$ has no $S$-to-$T$ linkage of order $p$ \cite[Definition~2.13]{KK};
minimal relative to a linkage $\mathcal Q$ means relative to $\bigcup\mathcal Q$. An \emph{intersecting bramble} is a
family of nonempty strongly connected subgraphs any two of which share a vertex; its \emph{order} is the smallest
size of a vertex set meeting every member. These are the brambles of \cite[Definition~3.5]{KK}.

Fences are due to Reed, Robertson, Seymour, and Thomas \cite{RRST}; we use Kawarabayashi and Kreutzer's definition
\cite[Definition~5.1]{KK}, whose columns may extend beyond the first and last rows. For $a,b\ge1$, an
\emph{$(a,b)$-fence} consists of pairwise disjoint paths $P_1,\dots,P_{2a}$ (the \emph{rows}) and pairwise disjoint
paths $Q_1,\dots,Q_b$ (the \emph{columns}) such that every $P_i\cap Q_j$ is a nonempty path, the paths
$P_1\cap Q_j,\dots,P_{2a}\cap Q_j$ occur in this order along $Q_j$, and $P_i\cap Q_1,\dots,P_i\cap Q_b$ occur in this
order along $P_i$ for odd $i$ and in the reverse order for even $i$. Columns run downward and rows alternately
rightward and leftward (\cref{fig:app-grid:fence}); such fences are also called alternating fences. The \emph{top}
consists of the first vertices $a_j$ of the columns $Q_j$, the \emph{bottom} of their last vertices $b_j$.

\begin{figure}[b]
\centering
\begin{tikzpicture}[x=1.0cm,y=0.5cm,>={Stealth[length=2mm]}]
  \foreach \j in {1,...,4} {
    \draw[->,thick] (\j,0.7) -- (\j,-3.7);
    \fill (\j,0.7) circle (1.5pt); \fill (\j,-3.7) circle (1.5pt);
    \node[above right] at (\j-0.05,0.65) {\small $a_{\j}$}; \node[below] at (\j,-3.75) {\small $b_{\j}$};
  }
  \foreach \i/\d in {0/1,-1/-1,-2/1,-3/-1} {
    \ifnum\d=1 \draw[->,gray!70!black,line width=1.5pt] (0.45,\i) -- (4.55,\i);
    \else \draw[->,gray!70!black,line width=1.5pt] (4.55,\i) -- (0.45,\i); \fi
  }
  \foreach \i in {1,...,4} { \node[left] at (0.4,1-\i) {\small $P_{\i}$}; }
  \draw[->,dashed,thick] (4,-3.7) .. controls (6.0,-4.9) and (6.0,2.8) .. (2.5,2.25) .. controls (0.4,2.0) and (0.6,1.0) .. (0.96,0.74);
\end{tikzpicture}
\caption{A $(2,4)$-fence has four downward columns, from the top vertices $a_j$ to the bottom vertices $b_j$, and four
rows $P_1,\dots,P_4$ that alternate direction. The dashed path is a return from a bottom to a top.}
\label{fig:app-grid:fence}
\end{figure}

The \emph{cylindrical grid} $\Cyl_k$ of order $k\ge1$ has vertices $(i,j)$, $1\le i\le k$, $j\in\Z/2k\Z$, the arcs
$(i,j)\to(i,j+1)$ (rings) and, for $1\le i<k$, the arcs $(i,j)\to(i+1,j)$ for even $j$ and $(i+1,j)\to(i,j)$ for odd $j$
(spokes); compare \cite[Definition~3.3]{KK}. The \emph{elementary cylindrical wall} $\dwall_q$ of order
$q\ge2$ arises from $\Cyl_q$ by replacing each vertex $x=(i,j)$ with $1<i<q$ by an arc $x^-x^+$, where $x^-$ receives
the arcs entering $x$ and $x^+$ sends those leaving it \cite[Definition~3.4]{KK}. Each of its vertices
has in-degree one and out-degree two or the reverse, and it has $4q^2-4q$ vertices and $6q^2-6q$ arcs. Its \emph{rings}
are the $q$ pairwise disjoint cycles arising from the rings of $\Cyl_q$. A
\emph{subdivision} of a digraph replaces each arc $xy$ by a path of positive length from $x$ to $y$, with new and
pairwise disjoint interiors; $\Gamma$ \emph{contains} a subdivision if a subgraph of $\Gamma$ is isomorphic to it. An
arc $xy$ is \emph{butterfly contractible} if it is the only arc leaving $x$ or the only arc entering $y$; contracting
it identifies $x$ and $y$, deleting loops and merging parallel arcs. A \emph{butterfly minor} of $\Gamma$ is obtained
from a subgraph by butterfly contractions \cite[Definition~2.2]{KK}.

\begin{lemma}[Menger's theorem]\label{lem:app-grid:menger}
Let $S,T$ be vertex sets of a digraph $\Gamma$ and $m\ge0$. If $\Gamma-X$ has a walk from $S$ to $T$ for every
$X\subseteq V(\Gamma)$ with $|X|<m$, then $\Gamma$ has an $S$-to-$T$ linkage of order $m$.
\end{lemma}

\begin{proof}
Add a vertex with arcs to all of $S$ and a vertex with arcs from all of $T$. They are not adjacent, and deleting fewer
than $m$ other vertices leaves the second reachable from the first, so there are $m$ internally disjoint paths between
them \cite[Theorem~8.10]{KorteVygen}. Deleting the two new vertices gives the linkage.
\end{proof}

\begin{lemma}[Ordering a minimal linkage]\label{lem:app-grid:potential}
Let $\Xi$ be a subgraph of a digraph and $\mathcal S$ a linkage of order $r\ge1$ minimal relative to $\Xi$.
There are an integer function $\phi$ on $V(\Xi)\cup V(\bigcup\mathcal S)$ and, for every integer $a$, a set
$X_a\subseteq V(\bigcup\mathcal S)$ such that:
\begin{enumerate}[label=(\roman*)]
  \item $\phi$ is nondecreasing along every path of $\mathcal S$, and $\phi(x)<\phi(y)$ for every arc $xy$ of
    $\bigcup\mathcal S$ not in $\Xi$;
  \item $X_a$ has at most one vertex on each path of $\mathcal S$, so $|X_a|\le r$;
  \item for every arc $xy$ of $\Xi$ with $y\notin X_a$, $\phi(x)\le a$ implies $\phi(y)\le a$; so along a path of
    $\Xi$ avoiding $X_a$ the vertices with $\phi\le a$ form a final segment.
\end{enumerate}
\end{lemma}

\begin{proof}
Split each vertex $v$ into an arc $v^-v^+$ of capacity one, replace each arc $xy$ of $\bigcup\mathcal S\cup\Xi$ by
$x^+y^-$ of capacity two if $xy\in\Xi$ and one otherwise, add a source with unit arcs to $v^-$ for the starts $v$
and a sink with unit arcs from $v^+$ for the ends, and send one unit along each path of $\mathcal S$. Number the
strong components of the residual digraph so that arcs between components go from larger to smaller numbers, let $b$
be the number of a vertex's component, and put $\phi(v)=b(v^+)$ and $X_a=\{v:b(v^-)\le a<b(v^+)\}$.

For an arc $xy$ of $\mathcal S$ not in $\Xi$, the backward arc $y^-\to x^+$ lies on no residual cycle. Otherwise
push one unit around such a cycle: the saturated source and sink arcs are on no cycle, no arc $x'^+y'^-$ with $x'y'$
outside $\Xi$ gains flow, and $x^+y^-$ loses its flow. By the unit vertex capacities the new flow gives a linkage
with the same start and end sets in $(\bigcup\mathcal S\cup\Xi)-xy$, contradicting minimality. So
$b(x^+)<b(y^-)$, while for arcs of $\mathcal S$ in $\Xi$ the residual arcs in both directions give
$b(x^+)=b(y^-)$, and on vertices of $\mathcal S$ the backward arc gives $b(v^-)\le b(v^+)$. Hence
$b(x^-)\le b(x^+)\le b(y^-)\le b(y^+)$ along $\mathcal S$, which gives (i) and shows that the intervals
$[b(v^-),b(v^+))$ of the vertices of one path are disjoint, giving (ii); a vertex off $\mathcal S$ has the forward arc
$v^-\to v^+$, so it is not in $X_a$. For (iii), an arc $xy$ of $\Xi$ carries at most one unit, so the forward arc
$x^+\to y^-$ gives $b(y^-)\le\phi(x)\le a$, and $y\notin X_a$ gives $\phi(y)\le a$.
\end{proof}

\subsection{Fences from ordered traversals}

Compare \cite[Lemmas~5.21 and~5.5]{KK}.

\begin{lemma}[Fence from ordered traversals]\label{lem:cycles:fence}
For every integer $s\ge2$ there are integers $k_s$ and $w_s$ with the following property. In a finite digraph let
$\Pi_1,\dots,\Pi_{k_s}$ be pairwise vertex-disjoint paths and $C_1,\dots,C_{w_s}$ pairwise vertex-disjoint paths such
that every $C_i$ meets every $\Pi_j$ and, on each $\Pi_j$, all vertices of $C_i$ precede all vertices of $C_{i+1}$
\textup{(}$1\le i<w_s$\textup{)}. Let $\Pi_j^0$ be the subpath of $\Pi_j$ spanning its vertices on
$C_1\cup\dots\cup C_{w_s}$. Then the union of the paths $C_i$ and $\Pi_j^0$ contains an $(s,s)$-fence whose top
consists of first vertices of paths $\Pi_j^0$ and whose bottom consists of last vertices of paths $\Pi_j^0$.
\end{lemma}

Top and bottom are inherited separately: a column may start on one path $\Pi_j^0$ and end on another.

\begin{proof}
Each $C_i$ moves between the paths $\Pi_j$ in some pattern; many $C_i$ share a pattern, and a walk through it that visits
$d$ chosen indices once each can be traced by stepping from one $C_i$ to the next along the $\Pi_j$. This gives a
$d\times d$ grid whose columns are whole paths $\Pi_j^0$, and a staircase in the grid gives the fence. Put $d=(s+1)^2$,
$J=d(2d+1)$, $k_s=1+d(J+1)^d$, $\ell_0=d^2$ and $w_s=d\ell_0 2^{k_s(k_s-1)}$.

\emph{Observation.} A digraph $\Psi$ without loops on $k_s$ vertices with a walk through all vertices has a walk
$u_0,\dots,u_\ell$ with $1\le\ell<\ell_0$ and a set $Y$ of $d$ vertices such that $u_0,u_\ell\in Y$ and each vertex of
$Y$ occurs exactly once among $u_0,\dots,u_\ell$. If $\Psi$ has a path on $d$ vertices, take it and its vertex set;
then $\ell=d-1$. Otherwise every path of $\Psi$ has fewer than $d$ vertices. A walk through all vertices passes
through the strong components in a fixed order, never returning to a component it has left. Joining its arcs between
consecutive components by paths inside the components gives a path meeting every component, so there are at most $d-1$
components. Hence some component $\Psi'$ has more than $k_s/d>(J+1)^d$ vertices. Every vertex of $\Psi'$ is reached
from a fixed vertex of $\Psi'$ by a path inside $\Psi'$ with at most $d-2$ arcs, so if every vertex had at most $J$
out-neighbors in $\Psi'$, then $\Psi'$ would have at most $1+J+\dots+J^{d-2}\le(J+1)^d$ vertices. So some vertex
$v$ has a set $N_v$ of more than $J$ out-neighbors in $\Psi'$. For $y\in N_v$ fix a path $\pi_y$ in $\Psi'$ from
$y$ to $v$, with at most $d-1$ vertices, and call $y,y'\in N_v$ \emph{partners} if $y'\in\pi_y$ or $y\in\pi_{y'}$.
Among any $m'$ members of $N_v$ there are fewer than $dm'$ partner pairs, so one of them has fewer than $2d$ partners
among them. Choosing such a member, deleting it with its partners and repeating, $d$ times, removes at most $d(2d)\le J$
members, so it succeeds and gives $y_1,\dots,y_d\in N_v$, no two partners. The walk that follows $\pi_{y_1}$ to $v$, the
arc to $y_2$, $\pi_{y_2}$ to $v$, and so on, ending with the arc from $v$ to $y_d$, has $\ell\le(d-1)^2<\ell_0$ arcs. It
contains each $y_\iota$ exactly once, since $y_\iota\ne v$ and $y_\iota$ lies on no $\pi_{y_{\iota'}}$ with
$\iota'\ne\iota$. Take $Y=\{y_1,\dots,y_d\}$.

\emph{The grid.} For each $C_i$ let $\Psi_i$ be the digraph on $\{1,\dots,k_s\}$ with an arc $j\to j'$ whenever, along
$C_i$, a vertex on $\Pi_j$ is followed by one on $\Pi_{j'}\ne\Pi_j$ with no vertex of $\bigcup_j\Pi_j$ between them; such a
subpath of $C_i$ \emph{realizes} the arc. Listing the paths $\Pi_j$ in the order in which $C_i$ visits them shows that
$\Psi_i$ has a walk through all vertices. There are at most $2^{k_s(k_s-1)}$ such digraphs, so $d\ell_0$ of the paths
$C_i$ have the same digraph $\Psi$; let $u_0,\dots,u_\ell$ and $Y$ be as in the observation for $\Psi$. Split these
$d\ell_0$ paths, in increasing order of their indices, into $d$ consecutive groups of $\ell_0$. For the $\alpha$-th
group let $\zeta_t$ ($1\le t\le\ell$) be a subpath of its $t$-th member realizing the arc $u_{t-1}\to u_t$, and let
$N_\alpha$ follow $\zeta_1$, then $\Pi_{u_1}$ from the end of $\zeta_1$ to the start of $\zeta_2$, then $\zeta_2$, and so on,
ending with $\zeta_\ell$. These joins go forward, since on $\Pi_{u_t}$ the vertices of the $(t+1)$-st member follow those
of the $t$-th. The interiors of the $\zeta_t$ avoid $\bigcup_j\Pi_j$ and lie on distinct paths $C_i$. A join on $\Pi_j$ runs
between vertices of the $t$-th and the $(t+1)$-st member, and two joins on the same $\Pi_j$ have indices $t,t'$ with
$|t-t'|\ge2$, since $u_t\ne u_{t+1}$. So they are disjoint and contain no end of a $\zeta_{t''}$ other than their
own ends. Hence $N_\alpha$ is a path. Different groups occupy disjoint ranges on every $\Pi_j$, so $N_1,\dots,N_d$ are
pairwise disjoint. Each $y\in Y$ equals exactly one $u_t$, so $N_\alpha$ meets $\Pi_y$ in one subpath: a join if
$0<t<\ell$, and an end of $\zeta_1$ or of $\zeta_\ell$ otherwise. This subpath lies in $\Pi_y^0$, the subpaths occur along
$N_\alpha$ in walk order, and on $\Pi_y^0$ those of $N_1,\dots,N_d$ occur in this order. Number the paths $\Pi_y^0$, $y\in
Y$, in walk order as columns $K_1,\dots,K_d$, directed downward; the paths $N_1,\dots,N_d$ are rows, directed rightward.
Every $N_i\cap K_j$ is a nonempty path, traversed in the same direction by both.

\emph{The staircase.} Put $x_i=i(s+1)$ for $0\le i\le s$; then $x_s+s=s^2+2s<d$. We build $s$ fence columns
$Z_1,\dots,Z_s$; $Z_\omega$ starts at the first vertex of $K_\omega$, which is the first vertex of a path $\Pi_j^0$. In
stage $i=0,\dots,s-1$ the path $Z_\omega$ descends $K_{x_i+\omega}$, crossing row $N_{x_i+1}$, to the first vertex of
$N_{x_i+s+2-\omega}\cap K_{x_i+\omega}$, follows the row $N_{x_i+s+2-\omega}$ rightward to the last vertex of its
intersection with $K_{x_{i+1}+\omega}$ (the \emph{move}), and continues down $K_{x_{i+1}+\omega}$. After stage $s-1$ it
descends to the end of $K_{x_s+\omega}$, the last vertex of a path $\Pi_j^0$. The moves of stage $i$ use the rows
$N_{x_i+2},\dots,N_{x_i+s+1}$, the path $Z_s$ moving first. The column $K_{x_i+\omega}$ is descended only by $Z_\omega$,
in stage $i$, since $1\le\omega\le s$; and different moves use different rows. At the row of the move of $Z_\omega$ in
stage $i$, the paths $Z_{\omega'}$ with $\omega'<\omega$ are still on the columns $K_{x_i+\omega'}$, to the left of the
move. Those with $\omega'>\omega$ have moved to $K_{x_{i+1}+\omega'}$, to its right, and their
segments on $K_{x_i+\omega'}$ end on earlier rows. So $Z_1,\dots,Z_s$ are pairwise disjoint paths.

Fence row $2i+1$ is the subpath of $N_{x_i+1}$ spanning its meetings with $K_{x_i+1},\dots,K_{x_i+s}$; it meets $Z_\omega$
exactly in $N_{x_i+1}\cap K_{x_i+\omega}$, in increasing order of $\omega$. Fence row $2i+2$ is the subpath of
$K_{x_{i+1}}$ spanning its meetings with $N_{x_i+2},\dots,N_{x_i+s+1}$. No fence column descends $K_{x_{i+1}}$, as
$x_{i+1}\not\equiv\omega\pmod{s+1}$. The move of $Z_\omega$ in stage $i$ crosses it, so fence row $2i+2$ meets
$Z_\omega$ exactly in $N_{x_i+s+2-\omega}\cap K_{x_{i+1}}$, in decreasing order of $\omega$. Odd fence rows lie on
distinct grid rows, even ones on distinct grid columns, and an odd fence row meets only grid columns $K_j$ with $j\not\equiv0\pmod{s+1}$, so the $2s$ fence rows are pairwise disjoint. Along $Z_\omega$ they are met in the order
$1,\dots,2s$. Thus the paths $Z_\omega$ and the fence rows form an $(s,s)$-fence in
$\bigcup_iC_i\cup\bigcup_j\Pi_j^0$ whose top consists of first and whose bottom of last vertices of paths $\Pi_j^0$.
\end{proof}

\subsection{Closing a fence}

Part~(i) contains the argument of \cite[Lemma~6.3]{KK} and part~(ii) is the analogue of
\cite[Lemma~6.4]{KK}.

\begin{lemma}[Closing a fence]\label{lem:app-grid:close}
Let $t\ge1$ and $s\ge\max(9q_t,5t+2)$ be integers, where $q_t=(t-1)(2t-1)+1$.
\begin{enumerate}[label=(\roman*)]
  \item Let $\mathcal F$ be an $(s,s)$-fence and $\mathcal W$ a family of $s$ walks of congestion at most nine, with
    distinct first vertices in the bottom and distinct last vertices in the top, each having as its only
    vertices in $\mathcal F$ its first and its last vertex, each occurring once on the walk. Then $\mathcal F\cup\bigcup\mathcal W$ contains $\Cyl_t$ as a butterfly minor.
  \item Let $\mathcal F$ be an $(a,b)$-fence with rows $P_i$ and columns $Q_j$. Let the \emph{box} $\mathcal O$ consist
    of $Q_{j+1},\dots,Q_{j+s}$, each cropped to its subpath spanning its vertices on $P_{i+1}\cup\dots\cup P_{i+2s}$,
    and of $P_{i+1},\dots,P_{i+2s}$, each cropped to its subpath spanning its vertices on $Q_{j+1}\cup Q_{j+s}$, where
    $0\le j\le b-s$, $i$ is even, $i\ge2s+2$ and $2a-i-2s\ge2s+2$. If a linkage $\mathcal R$ of order $s$ from the bottom to the top of
    $\mathcal F$ avoids $\mathcal O$, then $\mathcal F\cup\bigcup\mathcal R$ contains $\Cyl_t$ as a butterfly minor.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Deleting fewer than $q_t$ vertices kills at most $9(q_t-1)<s$ walks, so \cref{lem:app-grid:menger} in the union of
the walks gives $q_t$ disjoint \emph{returns} from the bottom to the top; their interiors avoid $\mathcal F$, since in
that union bottom vertices have no entering and top vertices no leaving arcs. Ordered by top column, the bottom columns
of the returns contain an increasing sequence of length $t$ or a decreasing one of length $2t$ (label each position by
the lengths of the longest increasing and decreasing sequences ending there; labels are distinct). Keep $d\in\{t,2t\}$
such returns, with top columns $a'_1<\dots<a'_d$ and bottom columns $b'_1<\dots<b'_d$. Build disjoint downward
\emph{tracks}: track $\eta$ moves from column $a'_\eta$ to column $\eta$ on the leftward row $P_{2\eta}$, follows column
$\eta$, and moves to column $b'_\eta$ on one of $d$ rightward rows among the last $2d$, in decreasing order of $\eta$;
during each move smaller indices lie left and larger ones right. In the increasing case return $\eta$ closes track
$\eta$; in the decreasing case returns join tracks $\eta$ and $2t+1-\eta$. Either way there are $t$ disjoint cycles, the
$\eta$-th containing column $\eta$ between rows $2d+1$ and $2d+2t$. Keep them and these $2t$ rows cropped to columns
$1,\dots,t$ (using $4d+2t\le2s$). Each cropped row meets each cycle in one common path, odd rows in increasing and even
rows in decreasing order of the cycles; every arc of such a common path is the only arc leaving its tail. Contracting
these paths and then the vertices of in- and out-degree one gives $\Cyl_t$ (for $t=1$, one cycle contracted to a
$2$-cycle).

(ii) Pair each path of $\mathcal R$ with a bottom and a top of $\mathcal O$. From the bottom follow its column down to a
pair of rows below $\mathcal O$ (one pair per path), transfer on the row of that pair whose direction leads to the
column of the start of the path, descend to the start, follow the path, descend from its end to a pair of rows above
$\mathcal O$, transfer to the column of the paired top and descend to it. These walks meet $\mathcal O$ only in their
ends and consist of seven families of pairwise disjoint pieces; (i) applied to the $(s,s)$-fence $\mathcal O$ gives
$\Cyl_t$.
\end{proof}

\subsection{Fences with well-linked ends}

For the two lemmas of this subsection compare the construction of \cite[Section~6.4]{KK}.

\begin{lemma}[Fences with well-linked ends]\label{lem:app-grid:wlfence}
For every integer $k\ge1$ there is an integer $n\ge1$ with the following property. Let $\mathcal F$ be a
$(3n,3n)$-fence in a digraph $\Gamma$ with tops $a_1,\dots,a_{3n}$ and bottoms $b_1,\dots,b_{3n}$ such that
$\{a_1,\dots,a_{3n},b_1,\dots,b_{3n}\}$ is well-linked in $\Gamma$. Then $\Gamma$ has a linkage $\mathcal R$ of order
$n$ from $\{b_{2n+1},\dots,b_{3n}\}$ to $\{a_1,\dots,a_n\}$ such that $\mathcal F\cup\bigcup\mathcal R$ contains
$\Cyl_k$ as a butterfly minor.
\end{lemma}

\begin{proof}
Fix such a linkage $\mathcal R$, which exists by well-linkedness; we show that $\mathcal F\cup\bigcup\mathcal R$
contains $\Cyl_k$. After rerouting, the returns carry two potentials from \cref{lem:app-grid:potential}, and along the
fence the first one decreases downward up to few exceptions. Either the returns avoid a box and
\cref{lem:app-grid:close}(ii) applies, or the pieces of columns and of returns in a middle range of values form two
families crossing each other often; a Ramsey argument extracts ordered traversals, \cref{lem:cycles:fence} gives a
fence, and the two families supply the walks of \cref{lem:app-grid:close}(i). Write $P_1,\dots,P_{6n}$ for the rows and
$Q_1,\dots,Q_{3n}$ for the columns of $\mathcal F$; recall that $a_j$ and $b_j$ are the first and last vertices of
$Q_j$.

\emph{Constants.} Let $q_k=(k-1)(2k-1)+1$ and $s=\max(9q_k,5k+2)$, so that \cref{lem:app-grid:close} applies with
$t=k$, let $u=k_s$ and $w=w_s$ be the integers of \cref{lem:cycles:fence}, and put
\begin{gather*}
u'=u+s,\quad M=2w\tbinom{u'}{u}\tbinom{u'}{s},\quad p=2u(w+s),\quad r_0=p+u',\quad r=r_0+2s(s+1),\\
\ell=\max(3,\,2wr+u,\,w(2r+1)+s),\quad c_0=3^{p^2},\quad h=2^{r_0}c_0^{\,c_0(\ell-1)+1},\\
E=2(2M+4)r,\quad c_2=s(2s+7),\quad c_3=(E+1)c_2+4r+9,\\
n=(2M+5)c_3+(E+1)h+r.
\end{gather*}
Then $r\ge4s$, $r\ge r_0+(2s+1)(s-1)$, $n\ge r$, $6n\ge(2M+4)c_3$ and $3n\ge(E+1)h$. Since $w\ge(s+1)^2$ we have
$\ell\ge w(2r+1)\ge(r+1)s$ and $\ell\ge2wr+u\ge u'$, and $h\ge c_0^{\,c_0(\ell-1)+1}\ge\ell$.

\emph{Two potentials.} Let $\mathcal R_r$ consist of $r$ paths of $\mathcal R$, let $J$ be the union of the columns of
$\mathcal F$, and put $\Gamma_1=\mathcal F\cup\bigcup\mathcal R_r$. Among the linkages in $\Gamma_1$ with the start and
end sets of $\mathcal R_r$, let $\mathcal S$ minimize the number of arcs outside $\mathcal F$, and among these the number
of arcs outside $J$. Then $\mathcal S$ is minimal relative to $\mathcal F$: for an arc $e'$ of $\mathcal S$ outside
$\mathcal F$, a competing linkage in $(\bigcup\mathcal S\cup\mathcal F)-e'$ would have fewer arcs outside $\mathcal F$.
It is also minimal relative to $J$: for an arc $e'$ of $\mathcal S$ outside $J$, a competing linkage in
$(\bigcup\mathcal S\cup J)-e'$ would have its arcs outside $\mathcal F$ among those of $\mathcal S$ and fewer arcs
outside $J$. The paths of $\mathcal S$, the \emph{returns}, run from bottoms $b_j$ ($j>2n$) to tops $a_j$ ($j\le n$).
Let $\phi$ (the \emph{value}) and $X_a$ be given by \cref{lem:app-grid:potential} for $\Xi=\mathcal F$, and $\psi$
and $X'_a$ for $\Xi=J$, both for the linkage $\mathcal S$ of order $r$. A subpath of a return on which $\psi$ is
constant uses only arcs of $J$, so it lies on one column; hence a return has distinct $\psi$-values on different
columns. Likewise a subpath of a return with constant value uses only arcs of $\mathcal F$. Along $Q_j$ the meeting with
$P_1$ precedes those with the other rows, so $a_j$ lies on no row except possibly $P_1$; likewise $b_j$ lies on no row
except possibly $P_{6n}$.

\emph{Samples and clean paths.} For $i=1,\dots,2M+4$ the $i$-th \emph{sample} is the row $P_{\zeta_i}$ with
$\zeta_i=ic_3$. On it mark one vertex of $P_{\zeta_i}\cap Q_j$ for each $j$, and let $m_i$ be the $\lceil3n/2\rceil$-th
smallest of the $3n$ marked values. At least $\lceil3n/2\rceil$ marks on sample $i$ have value at most $m_i$ and at
least $\lfloor3n/2\rfloor+1$ have value at least $m_i$; both numbers exceed $r$, and $3n-r\ge\lceil3n/2\rceil$. A row or
column is \emph{clean} if it avoids every $X_{m_i}$ and every $X_{m_i-1}$. These $2(2M+4)$ sets have at most $E$
vertices in all, and rows are pairwise disjoint, as are columns, so at most $E$ rows and at most $E$ columns are not
clean. Among $(E+1)c$ consecutive indices, deleting at most $E$ leaves a run of at least $c$ consecutive ones. The
\emph{interior} of gap $i$ ($1\le i<2M+4$) consists of the rows $P_l$ with $\zeta_i+2r+4<l<\zeta_{i+1}-2r-4$; these
are $(E+1)c_2$ consecutive rows, so they contain $c_2$ consecutive clean rows. Every interior row has more than $2s+2$
rows of $\mathcal F$ above and below it. The $3n$ columns contain $h$ consecutive clean columns; fix such a run
$\mathcal Q^\circ$.

\emph{Value ranges.} We show for $1\le i<2M+4$:
\begin{enumerate}[label=(\alph*)]
  \item $m_{i+1}\le m_i$;
  \item if a column $Q$ avoids $X_{m_i}$ and $X_{m_{i+1}-1}$, then every vertex of $Q$ from its first vertex on the
    first interior row of gap $i$ to its last vertex on the last one has value in $[m_{i+1},m_i]$;
  \item if moreover an interior row $P$ of gap $i$ avoids $X_{m_i}$ and $X_{m_{i+1}-1}$ and $Q'$ is a second column as
    in (b), with $P\cap Q$ before $P\cap Q'$ along $P$, then every vertex of $P$ from its first vertex on $Q$ to its
    last vertex on $Q'$ has value in $[m_{i+1},m_i]$.
\end{enumerate}
Put $a=m_i$. More than $r$ marks on sample $i$ have value at most $a$ and at most $r$ columns meet $X_a$, so some column
$Q_0$ avoiding $X_a$ has a marked vertex $x_0$ of value at most $a$. By \cref{lem:app-grid:potential}(iii) the vertices
of $Q_0$ of value at most $a$ form a final segment, so all vertices of $Q_0$ after $x_0$ have value at most $a$. The
$2r+4$ rows following sample $i$ contain $r+1$ disjoint pairs $\{P_{2t-1},P_{2t}\}$, and each vertex of $X_a$ lies on
at most one row, so some such pair avoids $X_a$. For $Q=Q_0$ the claims below hold already. Let $Q\ne Q_0$ avoid $X_a$, and let $P\in\{P_{2t-1},P_{2t}\}$ be the row of
the pair directed from $Q_0$ toward $Q$ (odd rows run rightward). The subpath of $P$ from a vertex of $P\cap Q_0$, which follows $x_0$ on $Q_0$, to its
first vertex $y$ on $Q$ avoids $X_a$ and starts at a vertex of value at most $a$, so $y$ has value at most $a$ by
\cref{lem:app-grid:potential}(iii). Then so do all vertices of $Q$ after $y$. These include all vertices of $Q$ on
the interior rows of gap $i$ and the marked vertex of $Q$ on sample $i+1$. As at least $3n-r\ge\lceil3n/2\rceil$
columns avoid $X_a$, at least $\lceil3n/2\rceil$ marks on sample $i+1$ have value at most $m_i$, which is (a).

Now put $a'=m_{i+1}-1$. More than $r$ marks on sample $i+1$ have value greater than $a'$, so some column $Q_1$ avoiding
$X_{a'}$ has a marked vertex $x_1$ of value greater than $a'$, and as the vertices of value at most $a'$ form a final
segment of $Q_1$, all vertices of $Q_1$ before $x_1$ have value greater than $a'$. Some pair $\{P_{2t-1},P_{2t}\}$ among
the $2r+4$ rows preceding sample $i+1$ avoids $X_{a'}$. For $Q=Q_1$ the claim below holds already. Let $Q\ne Q_1$ avoid $X_{a'}$, let $P$ be the row of this pair
directed from $Q$ toward $Q_1$, and let $z$ be a vertex of $P\cap Q$. The subpath of $P$ from $z$ to its first vertex
on $Q_1$ avoids $X_{a'}$ and ends at a vertex of value greater than $a'$, so $z$ has value greater than $a'$, and so do
all vertices of $Q$ before $z$. These include all vertices of $Q$ on the interior rows of gap $i$. Together with the
first part this gives (b). For (c), a vertex $v$ of $P$ in the stated range is reached from the first vertex of
$P\cap Q$, which has value at most $m_i$, along a subpath of $P$ avoiding $X_{m_i}$, and it reaches the last vertex of
$P\cap Q'$, which has value at least $m_{i+1}$, along a subpath avoiding $X_{m_{i+1}-1}$; so $v$ has value in
$[m_{i+1},m_i]$ by \cref{lem:app-grid:potential}(iii).

In particular, if a box in the sense of \cref{lem:app-grid:close}(ii) has clean interior rows of gap $i$ as its rows and
clean columns as its columns, all its vertices have values in $[m_{i+1},m_i]$, as its columns are cropped to their
spans on the box rows and its rows to their spans between the outer box columns.

\emph{Equal medians.} Suppose that $m_i=m_{i+1}=a$ for some $i$. Since $c_2\ge2s+1$, the interior of gap $i$ contains
$2s$ consecutive clean rows $P_{i'+1},\dots,P_{i'+2s}$ with $i'$ even, and $\mathcal Q^\circ$ contains $(r+1)s\le h$
consecutive columns, which we split into $r+1$ blocks of $s$ consecutive columns. These rows and blocks give $r+1$
boxes; they are pairwise disjoint, since a cropped box row meets only the columns of its own block, and they satisfy the
conditions of \cref{lem:app-grid:close}(ii). All their vertices have value $a$. On each return the vertices of value $a$
form a subpath, possibly empty, since the value is nondecreasing along it, and the arcs of this subpath lie in
$\mathcal F$. These at most $r$ subpaths have at most $r$ first vertices, so some box $\mathcal O$ contains none of them.
Let a return $R$ meet $\mathcal O$, and let $x$ be its first vertex in $\mathcal O$. Then $x$ is not the first vertex of
$R$: that is a bottom, which lies on no row except possibly $P_{6n}$ and is the last vertex of its column, so it is not
in $\mathcal O$. Since $x$ has value $a$ and is not the first vertex of value $a$ on
$R$, its predecessor $y$ on $R$ has value $a$, and $yx$ is an arc of a row or column $Z$ of $\mathcal F$, with
$y\notin\mathcal O$. If $Z$ is one of the $3s$ paths defining $\mathcal O$, then $x$ is the first vertex of the cropped
subpath of $Z$, as $y$ precedes $x$ on $Z$. Otherwise $x$ lies on $Z$ and on a cropped path of $\mathcal O$ along a
path $Z'\ne Z$. As rows are pairwise disjoint and so are columns, one of $Z,Z'$ is a row and the other a column. Then $Z\cap Z'$ lies outside the cropped subpath of $Z'$, because the meetings of $Z'$ with the rows (or columns) occur
in order along $Z'$ and the box uses consecutive rows and columns. This contradiction shows that $R$ enters
$\mathcal O$ at the first vertex of one of the $3s$ cropped paths. Disjoint returns have distinct such vertices, so at
most $3s$ returns meet $\mathcal O$ and at least $r-3s\ge s$ avoid it. They form a linkage of order $s$ from the bottom
to the top of $\mathcal F$ avoiding $\mathcal O$, and \cref{lem:app-grid:close}(ii) gives $\Cyl_k$ in
$\mathcal F\cup\bigcup\mathcal S\subseteq\mathcal F\cup\bigcup\mathcal R$.

\emph{Distinct medians.} Otherwise $m_1>m_2>\dots>m_{2M+4}$ by (a). We use gap~$1$ (the \emph{top gap}), the gaps $2t+1$
for $1\le t\le M$ (the \emph{middle gaps}) and gap $2M+3$ (the \emph{bottom gap}); their ranges $[m_2,m_1]$,
$[m_{2t+2},m_{2t+1}]$ and $[m_{2M+4},m_{2M+3}]$ are pairwise disjoint and decrease downward. In middle gap $t$ choose a
clean interior row and let $P^{\mathrm{mid}}_t$ be its subpath spanning its meetings with the first and last columns of
$\mathcal Q^\circ$; by (c) all vertices of $P^{\mathrm{mid}}_t$ have values in the range of middle gap $t$. These are the \emph{middle
rows}. Let $Y$ be the set of vertices with value in $[m_{2M+2},m_3]$.

For $Q\in\mathcal Q^\circ$ the vertices of value at most $m_3$, and those of value at most $m_{2M+2}-1$, form final
segments of $Q$, so the vertices of $Q$ in $Y$ form a subpath $A_Q$, the \emph{column piece} of $Q$. It contains
$P^{\mathrm{mid}}_t\cap Q$ for every $t$, and along $A_Q$ these meetings occur in the order $t=1,\dots,M$. The $h$ column pieces are
pairwise disjoint.

Split $c_2=s(2s+7)$ consecutive clean interior rows of the top gap into $s$ consecutive \emph{blocks} of $2s+7$ rows. In
each block choose $2s$ consecutive rows, starting at an odd index, with at least three rows of the block above them and
three below them; with the first $s$ columns of $\mathcal Q^\circ$ they form a box. This gives boxes
$\mathcal O^{\mathrm{top}}_1,\dots,\mathcal O^{\mathrm{top}}_s$ in distinct blocks of the top gap; in the same way choose
boxes $\mathcal O^{\mathrm{bot}}_1,\dots,\mathcal O^{\mathrm{bot}}_s$ in distinct blocks of the bottom gap and one box
$\mathcal O^{\mathrm{mid}}$ in gap~$3$. All of them satisfy the conditions of \cref{lem:app-grid:close}(ii). If $s$
returns avoid one of these $2s+1$ boxes, that lemma gives $\Cyl_k$. Otherwise each box is avoided by at most $s-1$
returns, so all but at most $(2s+1)(s-1)$ returns meet every box; keep $r_0$ such returns. For a kept return $R$ the
vertices of $R$ in $Y$ form a subpath $B_R$, the \emph{return piece} of $R$, since the value is nondecreasing along $R$;
it is nonempty, because $R$ meets $\mathcal O^{\mathrm{mid}}$, whose values lie in $[m_4,m_3]$. The $r_0$ return pieces
are pairwise disjoint, and along $B_R$ the meetings with $P^{\mathrm{mid}}_t$ precede those with $P^{\mathrm{mid}}_{t'}$ whenever $t>t'$, by the
values.

\emph{Pairing.} We claim: for distinct column pieces $A_1,\dots,A_s$ and distinct return pieces $B_1,\dots,B_s$ there
are walks $\omega_1,\dots,\omega_s$ of congestion at most three, $\omega_\pi$ from the last vertex of $A_\pi$ to the first vertex of
$B_\pi$, each meeting $Y$ only in its ends; and likewise walks from the last vertex of $B_\pi$ to the first vertex of
$A_\pi$. For the first kind let $A_\pi=A_Q$ and $B_\pi=B_R$, let $x$ be the last vertex of $A_Q$, and let $y$ be a
vertex of $R$ in $\mathcal O^{\mathrm{bot}}_\pi$. Let $P$ be a row of the block of $\mathcal O^{\mathrm{bot}}_\pi$ above
the box, directed from $Q$ toward the box column $Q'$ used below. If $y$ lies on a box column, let $Q'$ be that column;
otherwise $y$ lies on a cropped box row strictly between the meetings with two consecutive box columns, and let $Q'$ be
the one met first. The walk $\omega_\pi$ follows $Q$ from $x$ down to its first vertex on $P$ (the \emph{column
extension}), then $P$ to its last vertex on $Q'$, then $Q'$ down to $y$, or, in the second case, to the first vertex of
its meeting with the box row of $y$ and along that row to $y$ (the \emph{transfer}; it is omitted on $P$ if $Q=Q'$),
and finally $R$ from $y$ to the first vertex of $B_R$ (the \emph{return extension}). After $x$ the column $Q$ has
values below $m_{2M+2}$, since the vertices of value at most $m_{2M+2}-1$ form a final segment of $Q$; the transfer
lies on clean rows and columns of the bottom gap between columns of $\mathcal Q^\circ$, so by (b) and (c) its values are
at most $m_{2M+3}$; and $R$ has values below $m_{2M+2}$ before the first vertex of $B_R$. So $\omega_\pi$ meets $Y$ only in
its ends. Column extensions of different walks lie on different columns, transfers of different walks lie in different
blocks, hence on disjoint ranges of rows and of column segments, and return extensions lie on different returns; so
every vertex lies on at most three walks. For the second kind let $z$ be the last vertex of $B_R$ and $y$ a vertex of
$R$ in $\mathcal O^{\mathrm{top}}_\pi$; the walk follows $R$ from $z$ to $y$, leaves the box down the box column
through $y$, or along the box row of $y$ to the next box column and down that column, transfers on a row of the block
below the box directed toward $Q$, and follows $Q$ down to the first vertex of $A_Q$. Its interior has values above
$m_3$, since values on $R$ after $z$ exceed $m_3$, values in the top gap are at least $m_2$, and on $Q$ the vertices of
value at most $m_3$ form a final segment starting at the first vertex of $A_Q$; the count of congestion is the same.

\emph{Ordered traversals.} We now find $u$ paths $\mathcal K$, either all column pieces or all return pieces, pairwise
disjoint paths $T_1,\dots,T_w$ in $Y$ such that each meets every member of $\mathcal K$ and, on each member, all
vertices of $T_\iota$ precede all vertices of $T_{\iota+1}$, and a family $\mathcal U$ of $s$ pieces of the other kind
avoiding the paths $T_\iota$ and the \emph{hulls}, the subpaths of the members of $\mathcal K$ spanning their vertices
on $T_1\cup\dots\cup T_w$. For a column piece $A$ let $N(A)$ be the set of return pieces meeting $A$. There are at most
$2^{r_0}$ such sets, so some set $N$ is $N(A)$ for all $A$ in a family $\mathcal A$ of at least $c_0^{\,c_0(\ell-1)+1}\ge
u'$ column pieces.

If $|N|<p$, choose $u'$ pieces of $\mathcal A$ and $u'$ return pieces outside $N$, which exist as $r_0-p=u'$. These
$2u'$ paths are pairwise disjoint, so every vertex lies on at most one of them. Follow each middle row $P^{\mathrm{mid}}_t$ from its
first vertex until it has met $u$ distinct paths of one of the two selections; this happens, since $P^{\mathrm{mid}}_t$ meets all
$u'\ge u$ selected column pieces. The prefix so obtained has met exactly $u$ paths of that selection and at most $u-1$
of the other, so at least $u'-u+1>s$ paths of the other selection are unmet. Note which selection was met $u$ times,
which $u$ paths, and $s$ unmet paths of the other selection: there are at most $2\binom{u'}{u}\binom{u'}{s}$ signatures,
so $w$ of the $M$ prefixes have the same signature. Let $\mathcal K$ be the $u$ noted paths, $\mathcal U$ the $s$
noted unmet paths, and $T_1,\dots,T_w$ these $w$ prefixes, numbered by increasing $t$ if $\mathcal K$ consists of
column pieces and by decreasing $t$ otherwise. By the orders of the meetings with the middle rows established above,
the traversals occur in order along every member of $\mathcal K$; $\mathcal U$ misses the traversals by the signature, and
the hulls because its members are disjoint from those of $\mathcal K$.

If $|N|\ge p$, choose return pieces $\rho_1,\dots,\rho_p\in N$ and, for $A\in\mathcal A$, let $f_\iota(A)$ be the
least $\psi$-value of a vertex of $\rho_\iota$ on $A$. For fixed $\iota$ the values $f_\iota(A)$, $A\in\mathcal A$, are
distinct, as $\rho_\iota$ has distinct $\psi$-values on different columns. Order $\mathcal A$ arbitrarily and color
each pair $A<A'$ by the list of the outcomes ($<$, $=$ or $>$) of the comparisons of $f_\iota(A)$ with $f_{\iota'}(A')$
for all $\iota,\iota'$; there are $c_0=3^{p^2}$ colors. By the following quantitative form of Ramsey's theorem
(compare \cite[Theorem~B]{Ramsey}), which we prove, $\mathcal A$ contains a \emph{homogeneous list} $A_1<\dots<A_\ell$, one on which all pairs
have the same color: \emph{if the pairs of a linearly ordered set of at least $c^{\,c(\ell-1)+1}$ elements are colored
with $c$ colors, some $\ell$ elements have all their pairs of one color.} To see this, put $t_0=c(\ell-1)+1$, let
$S_1$ be the set, and for $\nu=1,\dots,t_0$ let $v_\nu$ be the least element of $S_\nu$, let $\chi_\nu$ be a color
such that the set $S_{\nu+1}$ of elements of $S_\nu-v_\nu$ joined to $v_\nu$ in color $\chi_\nu$ is largest. Then
$|S_\nu|\ge c^{\,t_0-\nu+1}$ by induction, since $|S_{\nu+1}|\ge(|S_\nu|-1)/c>c^{\,t_0-\nu}-1$; so the construction
runs for $t_0$ steps, every pair $v_\nu<v_{\nu'}$ has color $\chi_\nu$, and $\ell$ of $v_1,\dots,v_{t_0}$ have the same
$\chi_\nu$.

Along the homogeneous list each $f_\iota$ is strictly monotone, as the comparison of $f_\iota(A)$ with $f_\iota(A')$
is part of the color and is never an equality. At least $p/2=u(w+s)$ of the indices $\iota$ have the same direction;
reversing the list if needed (the reversed list is homogeneous for the coloring defined by the reversed order), let these $f_\iota$ be increasing, and let
$I_\iota=[f_\iota(A_1),f_\iota(A_\ell)]$. Among $u(w+s)$ closed intervals, some $w+s$ are pairwise disjoint or some $u$
have a common point. Repeatedly take the least right endpoint $x^*$ of the remaining intervals and remove all remaining
intervals containing $x^*$. If some step removes $u$ intervals, they share $x^*$; otherwise there are at least
$w+s$ steps, and an interval chosen for its right endpoint at a later step misses every earlier point $x^*$ while its
right endpoint is larger, so it lies to the right of all intervals chosen before.

In the first case let $I_{\iota_1},\dots,I_{\iota_{w+s}}$ be pairwise disjoint, in increasing order, with
$I_{\iota_\alpha}=[l_\alpha,v_\alpha]$. Let $T'_\alpha$ ($\alpha\le w$) be the set of vertices of $\rho_{\iota_\alpha}$
with $\psi$-value in $I_{\iota_\alpha}$, a subpath since $\psi$ is nondecreasing along returns; it meets every listed
column piece $A$, at a vertex of $\psi$-value $f_{\iota_\alpha}(A)$. At most $2wr$ column pieces meet one of the $2w$
sets $X'_{l_\alpha-1}$, $X'_{v_\alpha}$ ($\alpha\le w$), so as $\ell\ge2wr+u$ some $u$ listed pieces avoid them all;
these form $\mathcal K$. On $A\in\mathcal K$ the vertices with $\psi$-value in $[l_\alpha,v_\alpha]$ form a subpath
$Z_\alpha$, by \cref{lem:app-grid:potential}(iii) for $\Xi=J$, and $T'_\alpha\cap A\subseteq Z_\alpha$. As
$v_\alpha<l_{\alpha+1}$ and the vertices with $\psi$-value at most $v_\alpha$ form a final segment of $A$, the subpath
$Z_{\alpha+1}$ precedes $Z_\alpha$. So $T_\iota=T'_{w+1-\iota}$ ($\iota\le w$) are traversals in the required order.
On each member of $\mathcal K$ the hull starts in $Z_w$, so all its vertices have $\psi$-value at most $v_w$. Let
$\mathcal U$ consist of $\rho_{\iota_{w+1}},\dots,\rho_{\iota_{w+s}}$. These miss the traversals, which lie on other
returns, and a vertex of $\rho_{\iota_{w+j}}$ on a listed piece $A$ has $\psi$-value at least
$f_{\iota_{w+j}}(A)\ge l_{w+j}>v_w$, so $\mathcal U$ misses the hulls.

In the second case let $\mathcal K$ consist of $u$ return pieces $\rho_\iota$ whose intervals share a point, with index
set $\mathcal I$. For listed $A_\beta<A_\gamma$ and $\iota,\iota'\in \mathcal I$ we have $f_\iota(A_\beta)<f_{\iota'}(A_\gamma)$: by
homogeneity the outcome of this comparison does not depend on $\beta<\gamma$; the outcome $>$ would give
$f_\iota(A_1)>f_{\iota'}(A_\ell)$, so $I_\iota$ would lie to the right of $I_{\iota'}$, and the outcome $=$ would give
$f_{\iota'}(A_2)=f_\iota(A_1)=f_{\iota'}(A_3)$, contrary to distinctness. Split the first $w(2r+1)$ listed pieces into
$w$ consecutive groups of $2r+1$, and let $[l'_\alpha,v'_\alpha]$ be the range of the values $f_\iota(A)$, $\iota\in \mathcal I$,
$A$ in group $\alpha$; then $v'_\alpha<l'_{\alpha+1}$. At most $2r$ column pieces meet $X'_{l'_\alpha-1}\cup
X'_{v'_\alpha}$, so group $\alpha$ contains a piece $A^\alpha$ avoiding both, and the vertices of $A^\alpha$ with
$\psi$-value in $[l'_\alpha,v'_\alpha]$ form a subpath $T_\alpha$, which meets every $\rho_\iota$, $\iota\in \mathcal I$, at a
vertex of $\psi$-value $f_\iota(A^\alpha)$. The paths $T_\alpha$ lie on distinct columns, and since $\psi$ is
nondecreasing along returns and the ranges increase, they occur in the order $T_1,\dots,T_w$ along every member of
$\mathcal K$. The hulls have $\psi$-values at most $v'_w$. Let $\mathcal U$ consist of the last $s$ listed pieces,
which exist as $\ell\ge w(2r+1)+s$. They miss the traversals, which lie on other columns, and a vertex of $\rho_\iota$
($\iota\in \mathcal I$) on a piece $A\in\mathcal U$ has $\psi$-value at least $f_\iota(A)>v'_w$, so $\mathcal U$ misses the
hulls.

\emph{The fence and the walks.} The members of $\mathcal K$ are pairwise disjoint paths and $T_1,\dots,T_w$ pairwise
disjoint paths satisfying the hypotheses of \cref{lem:cycles:fence}, with the hulls as the paths $\Pi_j^0$. So the union
of the hulls and the traversals contains an $(s,s)$-fence $\mathcal F'$ whose $s$ tops are first vertices and whose $s$
bottoms are last vertices of hulls; distinct tops lie on distinct members of $\mathcal K$, and so do distinct bottoms.
Pair the bottoms bijectively with the members of $\mathcal U$, and the members of $\mathcal U$ with the tops. For a
bottom $b^\circ$ on $K\in\mathcal K$ paired with $A'\in\mathcal U$, which is paired with a top $a^\circ$ on $K'\in\mathcal K$, let
the walk follow $K$ from $b^\circ$ to its last vertex, then a pairing walk to the first vertex of $A'$, then $A'$, then a
pairing walk from the last vertex of $A'$ to the first vertex of $K'$, then $K'$ to $a^\circ$; the pairing walks are of the
first or second kind according to the kinds of the pieces. The part of $K$ after its hull and the part of $K'$ before
its hull contain no vertex of a traversal and meet no other member of $\mathcal K$, so they avoid $\mathcal F'$; the
members of $\mathcal U$ avoid the hulls and the traversals; and the pairing walks meet $Y\supseteq V(\mathcal F')$ only in
piece ends, which lie outside $\mathcal F'$ unless they are the ends $b^\circ$ or $a^\circ$ themselves. So these $s$ walks meet
$\mathcal F'$ only in their ends, they have distinct first vertices in the bottom and distinct last vertices in the
top, and their congestion is at most $1+3+1+3+1=9$. By \cref{lem:app-grid:close}(i), $\mathcal F'$ and the walks, all in
$\mathcal F\cup\bigcup\mathcal R$, contain $\Cyl_k$ as a butterfly minor.
\end{proof}

\begin{lemma}[Returns between the outer thirds]\label{lem:app-grid:thirds}
For every integer $k\ge1$ there is an integer $m\ge1$ with the following property. Let $\mathcal F$ be a $(3p,c)$-fence
in a digraph with $p\ge m$, rows $P_i$, columns $Q_j$, tops $a_1,\dots,a_c$ and bottoms $b_1,\dots,b_c$, and put $\bar c=\lfloor c/3\rfloor$. If
$\mathcal R$ is a linkage of order at least $m$ from $\{b_{c-\bar c+1},\dots,b_c\}$ to $\{a_1,\dots,a_{\bar c}\}$, whose paths may
meet $\mathcal F$ anywhere, then $\mathcal F\cup\bigcup\mathcal R$ contains $\Cyl_k$ as a butterfly minor.
\end{lemma}

\begin{proof}
Let $n_0$ be given by \cref{lem:app-grid:wlfence} for $k$, put $m=12n_0$ and $\Gamma_0=\mathcal F\cup\bigcup\mathcal R$.
It suffices to build a $(3n_0,3n_0)$-fence in $\Gamma_0$ whose tops and bottoms together are well-linked in $\Gamma_0$,
and to apply \cref{lem:app-grid:wlfence} with $\Gamma_0$ as the digraph: the linkage it provides lies in $\Gamma_0$, so
the butterfly minor lies in $\Gamma_0$.

\emph{The smaller fence.} As $\mathcal R$ has at least $m$ paths with distinct starts among $\bar c$ bottoms, $c\ge \bar c\ge
m\ge6n_0$. Take the rows $P_{2m+1},\dots,P_{2m+6n_0}$, the first of which has odd index, and the rightward row
$P^*=P_{2m+6n_0+1}$. For $j\le3n_0$ let $Q'_j$ follow $Q_{2j-1}$ from its first vertex on $P_{2m+1}$ to its last vertex
on $P^*$, and then $P^*$ to its first vertex on $Q_{2j}$. The common subpath $P^*\cap Q_{2j-1}$ ends where the path
turns, so $Q'_j$ is a path; the turns lie on disjoint intervals of $P^*$, each between the meetings with $Q_{2j-1}$ and
$Q_{2j}$, which meet no other column $Q_{2j'-1}$. So $Q'_1,\dots,Q'_{3n_0}$ are pairwise disjoint, they meet the
chosen rows exactly as $Q_1,Q_3,\dots,Q_{6n_0-1}$ do, and with these rows they form a $(3n_0,3n_0)$-fence. Its $6n_0$
tops and bottoms lie on the distinct columns $Q_1,\dots,Q_{6n_0}$, below the first $2m$ rows and above the last $2m$
rows in the order of their columns, as $2m+6n_0+1\le4m\le6p-2m$.

\emph{Well-linkedness.} Let $S,T$ be sets of $\ell'\ge1$ of these ends and $X\subseteq V(\Gamma_0)$ with $|X|<\ell'$;
then $|X|<6n_0$. At most $|X|$ columns of $\mathcal F$ meet $X$, so some $x\in S$ and $y\in T$ lie on columns avoiding
$X$. Each column carries at most one start or end of a path of $\mathcal R$, as the two outer thirds are disjoint, so
at most $2|X|<12n_0\le|\mathcal R|$ paths of $\mathcal R$ meet $X$ or start or end on a column meeting $X$, and some
$R\in\mathcal R$ does neither. The first $2m$ rows form $m$ pairs $\{P_{2t-1},P_{2t}\}$ and $|X|<m$, so some pair among
them avoids $X$; likewise among the last $2m$ rows. The walk from $x$ down its column to the lower clean pair, along
the row of that pair directed toward the column of the start of $R$, down that column to the start of $R$, along $R$,
down the column of the end of $R$ to the upper clean pair, along the row of that pair directed toward the column of
$y$, and down to $y$ avoids $X$; each transfer leaves a column at its first common vertex with the row and enters the
next column at its last common vertex with the row, and transfers between equal columns are omitted. By
\cref{lem:app-grid:menger} there is an $S$-to-$T$ linkage of order $\ell'$ in $\Gamma_0$.

\end{proof}

\subsection{From grids to walls}

\begin{lemma}[From grids to walls]\label{lem:app-grid:lift}
If a digraph $\Gamma$ has $\Cyl_{2q}$ as a butterfly minor for an integer $q\ge2$, then $\Gamma$ contains a subdivision of
$\dwall_q$.
\end{lemma}

\begin{proof}
First, $\Cyl_{2q}$ contains a subdivision of $\dwall_q$. For $i\le q$ let the cycle $O_i$ use, at each column
$j=0,\dots,2q-1$, the spoke between rings $2i-1$ and $2i$ (downward for even and upward for odd $j$), joined by ring
arcs, and return along ring $2i-1$ through columns $2q,\dots,4q-1$; the spokes between rings $2i$ and $2i+1$ in columns
$0,\dots,2q-1$ join $O_i$ to $O_{i+1}$. The spoke inside $O_i$ at column $j$ runs from the vertex receiving the arcs into
it to the vertex sending the arcs out of it, so it plays the arc $x^-x^+$ for the interior rings $1<i<q$. On $O_1$ and $O_q$, where $\dwall_q$ does not split
vertices, the end of the spoke that carries the arc to the neighboring cycle is the branch vertex, and the other end
subdivides the ring arc. Mapping ring $i$ to $O_i$ and column $j$ to column $j$ gives the subdivision.

Second, let $\Gamma'$ arise from $\Gamma''$ by contracting a butterfly contractible arc $uv$ into $x$, and let
$\Gamma'$ contain a subdivision $\Sigma$ of a digraph whose vertices have total degree at most three and in- or
out-degree one; then so does $\Gamma''$, and applying this to each contraction in reverse proves the lemma. If
$x\notin\Sigma$, take preimages of the arcs. Otherwise, by symmetry, $uv$ is the only arc leaving $u$, so the arcs of
$\Sigma$ leaving $x$ leave $v$. If those entering $x$ all enter $v$, use $v$; if they all enter $u$, use the path $u,v$
with the branch vertex on the side with two arcs; otherwise $x$ has two entering arcs and one leaving arc, and we use
$v$ and extend the entering arc at $u$ by $uv$.
\end{proof}

\subsection{Dense intersections}

Compare \cite[Theorem~5.2]{KK} and the construction of \cite[Section~6]{KK}.

\begin{lemma}[Dense intersections give a wall]\label{lem:app-grid:dense}
For every integer $q\ge2$ there are positive integers $z$ and $\xi$ with the following property. Let $\mathcal X$ be a
well-linked set in a digraph $\Gamma$, $\mathcal Q$ a linkage anchored at $\mathcal X$, and $\mathcal P$ a linkage of
order $p\ge1$ minimal relative to $\mathcal Q$. If some $z$ paths of $\mathcal P$ all meet each of at least $\xi p$
paths of $\mathcal Q$, then $\Gamma$ contains a subdivision of $\dwall_q$.
\end{lemma}

\begin{proof}
The potential of \cref{lem:app-grid:potential} orders the contacts in time. Cutting the $z$ given paths at suitable
times gives either many pieces that all surviving paths of $\mathcal Q$ meet in one order, or many pieces on which their
contacts are disjoint; \cref{lem:cycles:fence} then gives a fence, and $\mathcal X$ supplies returns.

\emph{Constants.} Let $m$ be given by \cref{lem:app-grid:thirds} for $k=2q$, put $n=7m$ and $s=3n$, let $k_s,w_s$ be
as in \cref{lem:cycles:fence}, and put $h=\max(2,k_s,w_s+2n)$, $c_1=k_sh!$, $z=2c_1+w_s$, $M=h^{2^z}$ and
$\xi=8zM(2M)^{z+1}+1$.

\emph{Time.} Call the paths of $\mathcal P$ \emph{horizontals} and those of $\mathcal Q$ \emph{verticals}, and let
$\phi$ (the \emph{time}) and $X_a$ be given by \cref{lem:app-grid:potential} for $\Xi=\bigcup\mathcal Q$ and
$\mathcal S=\mathcal P$. Time is nondecreasing along horizontals. If a horizontal meets a vertical $Q$ at $x$ and later a
vertical $Q'\ne Q$ at $y$, its subpath from $x$ to $y$ uses an arc outside $\bigcup\mathcal Q$, as arcs of
$\bigcup\mathcal Q$ never join two verticals, so $\phi(x)<\phi(y)$: contacts with different verticals have different
times. On a vertical avoiding $X_a$ the vertices of time at most $a$ form a final segment, and at most $p$ verticals
meet $X_a$, since $|X_a|\le p$.

\emph{Histories and the sample.} Let $P_1,\dots,P_z$ be the given horizontals and $\mathcal Q_0$ the set of at least
$\xi p$ verticals meeting all of them. As $\xi p>M+z$, we may choose distinct $Q_1,\dots,Q_M\in\mathcal Q_0$ uniformly
at random in this order. A \emph{piece} is a subpath of some $P_\zeta$. A \emph{history} consists of an index
$\zeta\le z$ and a sequence $(j_1,\theta_1),\dots,(j_{\ell'},\theta_{\ell'})$ with $0\le\ell'\le z$, distinct
$j_\iota\le M$ (the \emph{pivots}) and $\theta_\iota\in\{\mathrm{low},\mathrm{high}\}$. It determines pieces
$A_0=P_\zeta,A_1,\dots,A_{\ell'}$: if $Q_{j_\iota}$ meets $A_{\iota-1}$, let $a_\iota$ be the time of the last vertex
of $A_{\iota-1}$ on $Q_{j_\iota}$, and let $A_\iota$ consist of the vertices of $A_{\iota-1}$ of time at most $a_\iota$
if $\theta_\iota=\mathrm{low}$ and of time greater than $a_\iota$ otherwise, a subpath if nonempty, as time is
nondecreasing. If $Q_{j_\iota}$ misses $A_{\iota-1}$ or $A_\iota$ is empty, the history is void. A history with $\ell'\ge1$ that is not void has \emph{last cut} $a_{\ell'}$. Call the
sample \emph{good} if for every such history and every $j\le M$ other than its pivots, $Q_j$ avoids $X_{a_{\ell'}}$.

Fix a history and an index $j$ other than its pivots. The last cut depends only on $Q_{j_1},\dots,Q_{j_{\ell'}}$, and
given these, $Q_j$ is uniform among the at least $\xi p-z\ge\xi p/2$ other members of $\mathcal Q_0$, at most $p$ of
which meet $X_{a_{\ell'}}$. So $Q_j$ meets it with probability at most $2/\xi$. There are at most
$z\sum_{\ell'=1}^{z}(2M)^{\ell'}\le2z(2M)^z$ histories with $\ell'\ge1$ and $M$ indices, so the probability that the
sample is not good is at most $4zM(2M)^z/\xi<1$. Fix a good sample.

\emph{Extraction.} For a piece $A$ and a vertical $Q$ meeting it, the \emph{hull} of $Q$ on $A$ is the subpath of $A$
spanning its vertices on $Q$. We run $z$ operations and maintain a \emph{pool} of sampled verticals, none of them a
pivot of a history used so far, and pairwise disjoint pieces, each with a history: a list $A_1,\dots,A_t$ of
\emph{active} pieces and a set of \emph{finished} pieces. Every pool vertical meets every piece; on every pool vertical
all vertices on $A_\iota$ precede all vertices on $A_{\iota+1}$; and on every finished piece the hulls of the pool
verticals are pairwise disjoint. Initially the pool is $\{Q_1,\dots,Q_M\}$ and there are no pieces. Operation $\iota$
($1\le\iota\le z$) starts with at least $u^2$ pool verticals, where $u=h^{2^{z-\iota}}$, and ends with exactly $u$.

If there is no active piece, the operation appends an unused horizontal $P_\zeta$, with history $\zeta$, as active
piece and keeps any $u$ pool verticals; all of them meet $P_\zeta$, as they lie in $\mathcal Q_0$. Otherwise it tests
the last active piece $A_t$. Starting from all hulls of pool verticals on $A_t$, it repeatedly takes the remaining hull
$\eta$ whose last vertex $x$ comes first along $A_t$, and discards $\eta$ together with all remaining hulls meeting
$\eta$.

Suppose some round discards at least $u$ hulls other than its $\eta$, of the vertical $Q$, and let $a$ be the time of
$x$. Each such hull $\eta'$, of a vertical $Q'$, meets $\eta$ and ends after $x$, since last vertices of hulls of
different verticals are different vertices. So $\eta'$ contains $x$, and as contacts of different verticals have
different times, $Q'$ has vertices on $A_t$ of time less than $a$ and of time greater than $a$. Keep $u$ such verticals
as the new pool and replace $A_t$ in the list by its part $A_t^{>}$ of time greater than $a$ followed by its part
$A_t^{\le}$ of time at most $a$; their histories extend that of $A_t$ by the pivot $Q$ with $\mathrm{high}$ and
$\mathrm{low}$, so both have last cut $a$. A kept vertical $Q'$ is neither $Q$ nor a pivot of the history of $A_t$, so
it avoids $X_a$ as the sample is good. Hence its vertices of time at most $a$ form a final segment, and it meets
$A_t^{>}$ before $A_t^{\le}$; as it met $A_{t-1}$ before $A_t$, the list order is preserved, and $Q$ leaves the pool.

Otherwise every round discards at most $u$ hulls including its own, so there are at least $u$ rounds, and the hulls
chosen in different rounds are pairwise disjoint, since a hull meeting a chosen hull is discarded in that round. Keep
the verticals of $u$ chosen hulls as the new pool and move $A_t$ from the list to the finished pieces. In both cases the
conditions on the other pieces persist, as they only concern pool verticals and the pool shrinks.

Each operation raises twice the number of finished pieces plus the number of active pieces by exactly one. An unused
horizontal is consumed only by an operation of the first kind, so one is always available, and histories have length
at most $z$, so the sample property covers every cut. After $z$ operations the pool has $h$ verticals, and twice the
number of finished pieces plus the number of active ones is $z=2c_1+w_s$, so there are at least $w_s$ active or at
least $c_1$ finished pieces.

\emph{The fence.} In the active case let the paths $\Pi_j$ of \cref{lem:cycles:fence} be $k_s\le h$ pool verticals and
the paths $C_i$ be $w_s$ active pieces in list order. In the finished case the disjoint hulls of the $h$ pool verticals
on a finished piece occur in some order along it; since there are $c_1=k_sh!$ finished pieces, $k_s$ of them give the
same order $Q'_1,\dots,Q'_h$. Let these pieces be the $\Pi_j$, let $C_i=Q'_{n+i}$ for $i\le w_s$, and keep the
\emph{first reserve} $Q'_1,\dots,Q'_n$ and the \emph{second reserve} $Q'_{n+w_s+1},\dots,Q'_{2n+w_s}$, using $h\ge
w_s+2n$. In both cases the hypotheses of \cref{lem:cycles:fence} hold for $s=3n$, so we get a $(3n,3n)$-fence
$\mathcal F$ with tops $a_1,\dots,a_{3n}$ and bottoms $b_1,\dots,b_{3n}$ whose tops are first and whose bottoms are last
vertices of paths $\Pi_j^0$. Distinct tops lie on distinct paths $\Pi_j$, and so do distinct bottoms.

\emph{The returns.} Let $\mathcal H$ be a linkage from $\mathcal X$ to the start set of $\mathcal Q$ and $\mathcal T_{\mathrm{tail}}$ one
from its end set to $\mathcal X$, given by the anchoring. For $\nu>2n$ let $b_\nu$ lie on $\Pi_j$. In the active case $\Pi_j$ is
a vertical; follow it from $b_\nu$ to its end and then its path in $\mathcal T_{\mathrm{tail}}$. In the finished case assign to $b_\nu$
its own vertical $Q'$ of the second reserve; on $\Pi_j$ the hull of $Q'$ follows $\Pi_j^0$, which ends with the hull of
$Q'_{n+w_s}$, so follow $\Pi_j$ from $b_\nu$ to its first vertex on $Q'$, then $Q'$ to its end, then the path of $Q'$ in
$\mathcal T_{\mathrm{tail}}$. For $\nu\le n$ let $a_\nu$ lie on $\Pi_{j'}$. In the active case follow the path of $\mathcal H$ ending at
the start of the vertical $\Pi_{j'}$ and then $\Pi_{j'}$ to $a_\nu$; in the finished case assign to $a_\nu$ its own vertical
$Q''$ of the first reserve, whose hull on $\Pi_{j'}$ precedes $\Pi_{j'}^0$, and follow the path of $Q''$ in $\mathcal H$,
then $Q''$ to a vertex on $\Pi_{j'}$, then $\Pi_{j'}$ to $a_\nu$. The $n$ walks from the bottoms end at $n$ distinct
vertices of $\mathcal X$, as $\mathcal T_{\mathrm{tail}}$ is a linkage, and the $n$ walks to the tops start at $n$ distinct vertices of
$\mathcal X$; join the two sets by a linkage of order $n$, which exists by well-linkedness. Concatenating gives $n$ walks
from $\{b_{2n+1},\dots,b_{3n}\}$ to $\{a_1,\dots,a_n\}$, one from each bottom and one to each top. They consist of seven
families of pieces, the pieces in each family pairwise disjoint: the parts on the $\Pi_j$ after bottoms, the parts on
second-reserve verticals, the paths of $\mathcal T_{\mathrm{tail}}$, the joining linkage, the paths of $\mathcal H$, the parts on
first-reserve verticals and the parts on the $\Pi_{j'}$ before tops. So every vertex lies on at most seven walks, and a
set of fewer than $m$ vertices meets fewer than $7m=n$ of them. By \cref{lem:app-grid:menger} there is a linkage
$\mathcal R$ of order $m$ from $\{b_{2n+1},\dots,b_{3n}\}$ to $\{a_1,\dots,a_n\}$. Now $\mathcal F$ is a
$(3n,3n)$-fence with $n\ge m$ and $\lfloor3n/3\rfloor=n$, so \cref{lem:app-grid:thirds} shows that
$\mathcal F\cup\bigcup\mathcal R$ contains $\Cyl_{2q}$ as a butterfly minor, and \cref{lem:app-grid:lift} gives a
subdivision of $\dwall_q$ in $\Gamma$.
\end{proof}

\subsection{Brambles and the proof of the theorem}

Compare \cite[Lemmas~4.6 and~4.7]{KK}.

\begin{lemma}[Bramble dichotomy]\label{lem:app-grid:dichotomy}
For all integers $q\ge2$ and $z,\xi\ge1$ there is an integer $T$ with the following property. If a digraph $\Gamma$
has an intersecting bramble of order at least $T$, then $\Gamma$ contains a subdivision of $\dwall_q$, or $\Gamma$ has a
well-linked set $\mathcal X$, a linkage $\mathcal Q$ anchored at $\mathcal X$ and a linkage $\mathcal P$ of order $p\ge1$
minimal relative to $\mathcal Q$ such that some $z$ paths of $\mathcal P$ all meet each of at least $\xi p$ paths of
$\mathcal Q$.
\end{lemma}

\begin{proof}
We put many well-linked terminals on one path and assume that the second outcome fails. Then rerouted linkages meet
few reference paths often, which gives disjoint connectors, then disjoint cycles through many terminals, and finally the
wall with one cycle per wall vertex.

\emph{Constants.} Let $v=4q^2-4q$ and $e=6q^2-6q$ be the numbers of vertices and arcs of $\dwall_q$, put
$F_0=4^{z+1}\xi z+1$ and $\theta(t)=F_0^{\,t}\,t!$ for $t\ge1$, and
\begin{gather*}
p_w=\max(4zv,\,2(2e+1)\theta(e)),\quad B_w=\xi p_w(4v)^z,\quad c'=v+v^3B_w+1,\\
p_c=\max(4zc',\,2\theta(c')),\quad B_c=\xi p_c(4c')^z,\quad S'=1+c'+c'^2B_c,\quad d=S'(2p_c+(B_c+1)p_w),
\end{gather*}
and $T=2d(d+1)$. Assume that $\Gamma$ has an intersecting bramble $\mathcal B$ of order at least $T$ and that the
second outcome fails for every choice of $\mathcal X$, $\mathcal Q$ and $\mathcal P$.

\emph{Terminals on a path.} We first find a path meeting every member of $\mathcal B$. Start with one vertex of a member
$B_0$, and keep a member meeting the current path only in its last vertex. While some member $B'$ is missed, extend the
path inside the kept member, which is strongly connected and meets $B'$, along a path to its first vertex on $B'$; the
extension meets the old path only in its last vertex, and $B'$ becomes the kept member. Each step hits a new member, so
this ends with a path $P_0$ meeting every member. Now cut $P_0$ into consecutive disjoint subpaths $I_1,\dots,I_{2d}$,
followed by a rest: $I_\nu$ starts after $I_{\nu-1}$ and ends at the first vertex at which the members meeting $I_\nu$
but no earlier $I_{\nu'}$ form a family of order $d+1$. Adding one vertex raises the order of this family by at most
one. The members missed by $I_1,\dots,I_{\nu-1}$ form a family of order at least $T-(\nu-1)(d+1)\ge d+1$, as the
families counted for earlier intervals have hitting sets of size $d+1$; all of them meet $P_0$ after $I_{\nu-1}$, so
$I_\nu$ is well defined. Put a terminal $\omega_\nu$ at the first vertex of $I_{2\nu}$ and let
$\mathcal Y=\{\omega_1,\dots,\omega_d\}$.

For $S,T'\subseteq\mathcal Y$ with $|S|=|T'|=\ell'\ge1$ and a vertex set $X$ with $|X|<\ell'$, each vertex of $X$ lies in at most one interval, so
some $\omega_\nu\in S$ and $\omega_{\nu'}\in T'$ have $I_{2\nu-1}\cup I_{2\nu}$ and $I_{2\nu'-1}\cup I_{2\nu'}$ disjoint
from $X$. As $|X|<d+1$, some member $B$ counted for $I_{2\nu}$ and some member $B'$ counted for $I_{2\nu'-1}$ avoid $X$.
Follow $I_{2\nu}$ from $\omega_\nu$ to a vertex of $B$, then $B$ to a common vertex of $B$ and $B'$, then $B'$ to a
vertex of $B'$ on $I_{2\nu'-1}$, then $P_0$ to $\omega_{\nu'}$. This walk avoids $X$, so by
\cref{lem:app-grid:menger} the set $\mathcal Y$ is well-linked.

\emph{Few heavy reference paths.} For $0<\eta\le1$ and $p\ge2z/\eta$ put $B(p,\eta)=\lceil\xi
p(2/\eta)^z\rceil$. Let a subgraph $\Gamma'$ of $\Gamma$ contain a linkage $\mathcal Q$ anchored at $\mathcal Y$ and a linkage of order $p$
with start set $S_0$ and end set $T_0$; here and below anchoring refers to $\Gamma$, and the heads and tails need not
lie in $\Gamma'$. Among the $S_0$-to-$T_0$ linkages of order $p$ in $\Gamma'$ let
$\mathcal P$ have fewest arcs outside $\bigcup\mathcal Q$; it is minimal relative to $\mathcal Q$, since a competing
linkage in $(\bigcup\mathcal P\cup\bigcup\mathcal Q)-e'$ for an arc $e'$ of $\mathcal P$ outside $\bigcup\mathcal Q$
would have fewer such arcs. We claim that fewer than $B(p,\eta)$ paths of $\mathcal Q$ meet at least $\eta p$ paths
of $\mathcal P$. Otherwise choose $z$ distinct paths of $\mathcal P$ uniformly at random in order. A path of
$\mathcal Q$ meeting at least $\eta p$ paths of $\mathcal P$ meets all $z$ chosen ones with probability at least
$\prod_{i<z}(\eta p-i)/(p-i)\ge((\eta p-z)/p)^z\ge(\eta/2)^z$, so the expected number of paths of $\mathcal Q$
meeting all $z$ chosen paths is at least $B(p,\eta)(\eta/2)^z\ge\xi p$, and some $z$ paths of $\mathcal P$ all meet
each of at least $\xi p$ paths of $\mathcal Q$, which is the second outcome.

\emph{Disjoint connectors.} We claim: if a subgraph $\Gamma'$ contains linkages $\mathcal L_1,\dots,\mathcal L_t$, each
anchored at $\mathcal Y$ in $\Gamma$ and of order at least $\theta(t)$, then $\Gamma'$ has pairwise disjoint paths $\pi_1,\dots,\pi_t$,
with $\pi_\iota$ from the start set to the end set of $\mathcal L_\iota$. For $t=1$ take a path of $\mathcal L_1$. For
$t\ge2$ put $p_t=\max(4z,2\theta(t-1))$; then $p_t\le4zF_0^{\,t-1}(t-1)!$ and
$\theta(t)\ge\max(p_t,1+(t-1)B(p_t,1/2))$, since $B(p_t,1/2)=\xi p_t4^z$ and
$F_0^{\,t}t!-(t-1)(F_0-1)F_0^{\,t-1}(t-1)!\ge1$. For $\iota\ge2$ apply the previous paragraph in $\Gamma'$ to
$\mathcal Q=\mathcal L_1$ and $p_t$ paths of $\mathcal L_\iota$, giving $\mathcal P_\iota$; fewer than
$(t-1)B(p_t,1/2)<|\mathcal L_1|$ paths of $\mathcal L_1$ meet at least $p_t/2$ paths of some $\mathcal P_\iota$, so
some $\pi_1\in\mathcal L_1$ meets fewer than $p_t/2$ paths of each. Delete the vertices of $\pi_1$ and, from each
$\mathcal P_\iota$, the paths meeting $\pi_1$; more than $p_t/2\ge\theta(t-1)$ paths remain, and they are anchored at
$\mathcal Y$ by the paths of the heads and tails of $\mathcal L_\iota$ ending at their starts and starting at their ends.
Induction in $\Gamma'-V(\pi_1)$ gives $\pi_2,\dots,\pi_t$.

\emph{Cycles through blocks of terminals.} We show that $\Gamma$ has $c'$ disjoint cycles, each containing at least
$p_w$ terminals. Put $\eta=1/(2c')$, so that $p_c\ge2z/\eta$ and $B(p_c,\eta)=B_c$. Along $P_0$ split the
terminals into $S'$ consecutive \emph{segments}, each consisting of a block of $p_c$ terminals, then $B_c+1$
\emph{inner blocks} of $p_w$ terminals, then a block of $p_c$ terminals.
We identify each segment and each block with the subpath of $P_0$ from its first to its last terminal. For a segment
$\Sigma_i$ let $\mathcal L_i$ be a linkage from its last $p_c$ terminals to its first $p_c$ terminals, which exists by
well-linkedness, and let $\mathcal Q_i$ consist of the other segments and the inner blocks of $\Sigma_i$; these are
disjoint paths starting and ending at terminals, so single vertices anchor them. Reroute $\mathcal L_i$ relative to
$\mathcal Q_i$ in $\Gamma$, giving $\mathcal P_i$. Fewer than $B_c$ paths of $\mathcal Q_i$ meet at least $\eta p_c$
paths of $\mathcal P_i$, so some inner block $K_i$ of $\Sigma_i$ meets fewer than $\eta p_c$ of them, and fewer than
$B_c$ other segments are \emph{heavy for} $i$, meeting at least $\eta p_c$ of them. Choose $c'$ distinct segments
uniformly at random in order; for two positions, given the segment in the first, the one in the second is uniform among
the other $S'-1$, so it is heavy for the first with probability less than $B_c/(S'-1)$. The expected number of ordered
pairs of chosen segments with the second heavy for the first is less than $c'(c'-1)B_c/(S'-1)\le1$, so we may fix $c'$
segments, say $\Sigma_1,\dots,\Sigma_{c'}$, none heavy for another.

For $i\le c'$ discard the paths of $\mathcal P_i$ meeting $K_i$ or another chosen segment; fewer than $c'\eta p_c=p_c/2$
are discarded. Let $\Sigma_i^-$ and $\Sigma_i^+$ be the parts of $\Sigma_i$ before and after $K_i$. A remaining path
starts in $\Sigma_i^+$ and ends in $\Sigma_i^-$; cut it to the subpath from its last vertex on $\Sigma_i^+$ before its
first vertex $y$ on $\Sigma_i^-$ to $y$. These subpaths form a linkage $\mathcal L'_i$ of order more than $p_c/2\ge
\theta(c')$ meeting the chosen segments only in its ends, the first in $\Sigma_i^+$ and the last in $\Sigma_i^-$, and it
is anchored at $\mathcal Y$ by the cut-off initial and final parts. Let $\Gamma'$ be the union of $\mathcal L'_1,\dots,
\mathcal L'_{c'}$. A vertex of a chosen segment in $\Gamma'$ lies on exactly one path of these linkages, as its first or
its last vertex, so it has in-degree zero or out-degree zero in $\Gamma'$. The disjoint connectors $\pi_1,\dots,\pi_{c'}$ in
$\Gamma'$ given by the previous paragraph therefore meet the chosen segments only in their ends. Closing $\pi_i$ along
$\Sigma_i$ from its end in $\Sigma_i^-$ to its start in $\Sigma_i^+$ gives a cycle through $K_i$, which contains $p_w$
terminals, and these $c'$ cycles are pairwise disjoint.

\emph{The wall.} Put $\eta=1/(2v)$, so that $p_w\ge2z/\eta$ and $B(p_w,\eta)=B_w$. On each of the $c'$ cycles
delete the arc entering one of its terminals; the resulting paths form a linkage $\mathcal Q$ anchored at $\mathcal Y$ by
single-vertex heads and the deleted arcs as tails. For each ordered pair $(O,O')$ of these cycles let $\mathcal L_{OO'}$
be a linkage from $p_w$ terminals on $O$ to $p_w$ terminals on $O'$, reroute it relative to $\mathcal Q$ in $\Gamma$,
giving $\mathcal P_{OO'}$, and call a cycle \emph{heavy for} $(O,O')$ if it meets at least $\eta p_w$ paths of
$\mathcal P_{OO'}$; fewer than $B_w$ cycles are heavy for $(O,O')$. Choosing $v$ distinct cycles uniformly at random in
order, the expected number of ordered triples of chosen cycles with the third heavy for the first two is less than
$v(v-1)(v-2)B_w/(c'-2)<1$, so we may fix $v$ cycles with no such triple and assign them bijectively to the vertices of
$\dwall_q$, writing $O_x$ for the cycle of $x$.

For each arc $xy$ of $\dwall_q$ discard the paths of $\mathcal P_{O_xO_y}$ meeting a chosen cycle other than $O_x,O_y$;
fewer than $(v-2)\eta p_w<p_w/2$ are discarded. Cut each remaining path to the subpath from its last vertex on $O_x$
before its first vertex $y'$ on $O_y$ to $y'$; these form a linkage $\mathcal L_{xy}$ of order more than $p_w/2$, anchored
at $\mathcal Y$ by the cut-off parts, whose paths meet the chosen cycles only in their ends. Number the arcs of $\dwall_q$
as $f_1,\dots,f_e$ and for $\nu=1,\dots,e$ choose $\theta(e)$ paths of $\mathcal L_{f_\nu}$ and delete from each
$\mathcal L_{f_{\nu'}}$, $\nu'>\nu$, the paths having one of their $2\theta(e)$ ends as an end. Each end lies on at most
one path of a later linkage, so a linkage loses at most $2(e-1)\theta(e)$ paths before its turn and still has
$\theta(e)$, as $p_w/2\ge(2e+1)\theta(e)$. The chosen paths have pairwise distinct ends. Let $\Gamma'$ be the union of
the $e$ chosen families, each a linkage anchored at $\mathcal Y$. A vertex of a chosen cycle in $\Gamma'$ lies on exactly
one chosen path, as its first or last vertex, so the disjoint connectors $\rho_{xy}$ in $\Gamma'$ from the previous
paragraphs run from $O_x$ to $O_y$ and meet the chosen cycles only in their ends, which are distinct.

Every vertex $x$ of $\dwall_q$ has one entering and two leaving arcs or the reverse. In the first case let $\alpha$ be
the end of the connector of the entering arc on $O_x$, and let $\gamma_1,\gamma_2$ be the starts of the connectors of the
leaving arcs, in the order met along $O_x$ from $\alpha$. Make $\gamma_1$ the branch vertex of $x$, extend the connector
of the entering arc along $O_x$ from $\alpha$ to $\gamma_1$, and extend the connector starting at $\gamma_2$ backward along
$O_x$ from $\gamma_1$ to $\gamma_2$. In the second case proceed symmetrically: with $\gamma$ the start of the leaving
connector and $\alpha_1,\alpha_2$ the ends of the entering connectors in the order met along $O_x$ backward from $\gamma$, make
$\alpha_1$ the branch vertex, extend the leaving connector backward from $\gamma$ to $\alpha_1$ and the connector ending at
$\alpha_2$ forward to $\alpha_1$. The two pieces of $O_x$ used share only the branch vertex and contain no other end of a
connector, so the extended connectors are paths of positive length between branch vertices with pairwise disjoint interiors.
With the branch vertices they form a subdivision of $\dwall_q$, the first outcome.
\end{proof}

\begin{proof}[Proof of \cref{thm:cycles:grid}]
Let $z,\xi$ be given by \cref{lem:app-grid:dense} for $q$ and $T$ by \cref{lem:app-grid:dichotomy} for $q,z,\xi$, and
put $Y_0=\max(128,q)$. If $T\le \mathrm{tow}_{500}(Y_0)$, a bramble as in the theorem has order at least $T$, and
\cref{lem:app-grid:dichotomy} gives the wall directly or through \cref{lem:app-grid:dense}.

It remains to bound $T$. Every constant above is defined by an explicit formula, which we evaluate as a sequence of
\emph{operations}, each a sum, difference, product, power, factorial, maximum of two numbers or binomial coefficient
whose operands are $q$, fixed integers at most $128$, or values computed before. If all operands are at most $Y\ge128$,
the result is at most $Y^Y=2^{Y\log_2Y}\le2^{2^Y}=\mathrm{tow}_2(Y)$; so after $j$ operations every value is at most
$\mathrm{tow}_{2j}(Y_0)$. Counting operations, with values computed once reused:
\begin{itemize}
  \item \cref{lem:cycles:fence}, from $s$: $15$ (for $d$, $J$, $k_s$, $\ell_0$, $w_s$: $2+3+4+1+5$);
  \item \cref{lem:app-grid:close}, from $t$: $9$ (for $q_t$ and $s$: $5+4$);
  \item \cref{lem:app-grid:wlfence}, from $k$: at most $72$, namely $9+15$ for $s,u,w$ and at most
    $1+5+3+1+4+9+2+6+4+3+5+5$ for $u',M,p,r_0,r,\ell,c_0,h,E,c_2,c_3,n$;
  \item \cref{lem:app-grid:thirds}, from $k$: at most $73$;
  \item \cref{lem:app-grid:dense}, from $q$: at most $108$, namely $1+73$ for $m$ (with $k=2q$) and
    $1+1+15+4+2+2+2+7$ for $n,s,k_s,w_s,h,c_1,z,M,\xi$;
  \item \cref{lem:app-grid:dichotomy}, from $q,z,\xi$: $52$, namely $4+3+5$ for $v,e,F_0$, $3$ for $\theta(e)$,
    $7+4+4$ for $p_w,B_w,c'$, $3$ for $\theta(c')$, and $3+4+4+5+3$ for $p_c,B_c,S',d,T$.
\end{itemize}
So $T$ is reached after at most $160$ operations, and $T\le \mathrm{tow}_{320}(Y_0)\le \mathrm{tow}_{500}(Y_0)$.
\end{proof}

\section{Proof of the cut theorem for signed graphs}\label{app:cut}
\providecommand{\Pf}{\operatorname{Pf}}
\providecommand{\Dom}{\operatorname{Dom}}
\providecommand{\mc}{\operatorname{mc}}
\providecommand{\cp}{\operatorname{cap}}

This appendix proves \cref{thm:cycles:cut} of \cref{sec:cycles}. We recall it.

\medskip\noindent\textbf{\Cref{thm:cycles:cut} (restated).}\enspace\emph{Fix $q\ge0$. Let a signed graph
with ports in lists $A,B$ and labels in a finite abelian group $G$ with $\abs G\ge2$ have at most $q$ vertex-disjoint unbalanced cycles.
Suppose some element of $G$ is not the label of a binary selection using equally many ports of $A$ and of $B$, at most
$2(\abs G-1)$ of each. Then one can delete a number of vertices bounded in terms of $q$ and $\abs G$, with all objects at them,
such that the labels of all balanced finite collections of surviving port walks lie in a common proper subgroup of
$G$.}

\medskip
The proof extends the character argument behind \cite[Theorem~7.1]{GroupIP} from determinants of digraphs to
Pfaffians of signed graphs. Every object is replaced by two nodes joined by a link, and any two oppositely signed ends
at a vertex are joined by a link; once the leaves of a set of ports are deleted, the perfect matchings of the
remaining links are the binary selections whose ports are exactly those (\cref{lem:app-cut:matchings}). A skew-symmetric matrix with one indeterminate per link, twisted by a character, has
Pfaffians that expand over such matchings, and the missing label makes a character sum of Pfaffians vanish
(\cref{lem:app-cut:fourier}). Testing this identity on few vectors yields a nontrivial character $\psi$ such that the
leaf part of the inverse matrix for $\psi$ agrees, after a constant rescaling, with the one for the trivial character
up to a matrix of rank at most $16\abs G^2$ (\cref{prop:app-cut:difference}). Differentiating this agreement in the link
variables couples the inverse columns at the two ends of every link through $\psi$ (\cref{lem:app-cut:variation}).
Objects with a nondiagonal coupling are few, since many of them would give many vertex-disjoint unbalanced cycles
(\cref{lem:app-cut:few}); where the coupling degenerates modulo their columns, a bounded deletion cuts the port walks
off (\cref{prop:app-cut:cut}). On surviving port walks the
couplings multiply to the value of $\psi$ at the label, and the rescalings at the ports cancel in balanced
collections (\cref{sec:app-cut:proof}). Throughout, $c=4\abs G^2$.

\subsection{Nodes, links and the walk digraph}\label{sec:app-cut:setting}

Throughout this appendix $H$ is a signed graph with ports: a loopless multigraph whose edges have two ends, at
distinct vertices, together with ports, which have one end each. An \emph{object} is an edge or a port. Every end
$x$ lies at a vertex $v_x$ and carries a sign $\epsilon_x\in\set{1,-1}$. An edge $e$ with ends $x,y$ has sign
$\sigma(e)=-\epsilon_x\epsilon_y$, as in \cref{sec:signed}; a cycle is unbalanced if the product of the signs of its edges
is $-1$, and two parallel edges of opposite signs form an unbalanced cycle of length two. Every object $o$ has a label
$\gamma(o)$ in a finite abelian group $G$, written additively. The ports are split into two lists $A$ and
$B$. Deleting a vertex deletes every object with an end at it. A \emph{binary selection} is a set of objects whose
ends have signed sum zero at every vertex; its label is the sum of the labels of its objects.

A \emph{port walk} consists of objects $o_0,o_1,\dots,o_{\ell+1}$, where $\ell\ge0$, $o_0$ and $o_{\ell+1}$ are ports and
$o_1,\dots,o_\ell$ are edges, and of ends $x_i$ of $o_i$ and $y_i$ of $o_{i+1}$ for $0\le i\le \ell$, such that: $x_i$ and
$y_i$ lie at a common vertex $v_i$ and $\epsilon_{x_i}=-\epsilon_{y_i}$; $x_0$ is the end of $o_0$ and $y_\ell$ is the end of
$o_{\ell+1}$; and $y_{i-1},x_i$ are the two ends of $o_i$ for $1\le i\le \ell$. The walk \emph{traverses} $o_0,\dots,o_{\ell+1}$,
\emph{visits} $v_0,\dots,v_\ell$ and \emph{turns} at the pairs $\set{x_i,y_i}$; objects and vertices may repeat. Its
label is $\gamma(o_0)+\dots+\gamma(o_{\ell+1})$, and its \emph{port occurrences} are $o_0$ and $o_{\ell+1}$. Read backward, the
same data form the \emph{reverse} port walk, with the same label. A finite collection of port walks is
\emph{balanced} if, counted with multiplicity, it has as many port occurrences in $A$ as in $B$; its label is the sum
of the labels of its walks.

\paragraph{Nodes and links.} Every object $o$ gets two \emph{nodes}: the two ends if $o$ is an edge, and its end
together with a new node $f_o$, its \emph{leaf}, if $o$ is a port. The \emph{mate} $x^*$ of a node $x$ is the other
node of the same object $o(x)$. Write $\mathcal N$ for the set of nodes, $\mathcal F$ for the set of leaves, and
$\mathcal F_A,\mathcal F_B$ for the leaves of the ports in $A$ and in $B$. Leaves are not ends. The \emph{links} are the pairs
$\set{x,x^*}$, the \emph{baselines}, and the pairs $\set{x,y}$ of ends at a common vertex with $\epsilon_x=1$ and
$\epsilon_y=-1$, the \emph{transitions} at that vertex; since $H$ is loopless, the two ends of a transition belong to
different objects. Let $\mathcal A$ be the set of links. We orient every transition from its end of sign $1$ to its end of
sign $-1$, and every baseline once and for all, the baseline of a port from its end to its leaf. We write $(x,y)$
for a link oriented from $x$ to $y$, and $xy$ for it in subscripts and arguments.

For every edge $o$ with ends $x,x^*$ choose $\gamma(x),\gamma(x^*)\in G$ with $\gamma(x)+\gamma(x^*)=\gamma(o)$; for a port
$o$ with end $x$ put $\gamma(x)=\gamma(o)$ and $\gamma(f_o)=0$. The label $\gamma(xy)$ of a link $(x,y)$ is $\gamma(x)+\gamma(y)$ for a transition
and $0$ for a baseline, and $\gamma(\mathcal M)$ is the sum of the labels of a set $\mathcal M$ of links.

\paragraph{The walk digraph.} The \emph{walk digraph} $\Gamma^{\mathrm w}_H$ has as vertices the nodes, called \emph{object nodes}, and two
\emph{states} $(v,1),(v,-1)$ for every vertex $v$. Its arcs are
\[
  x\to(v_x,-\epsilon_x)\quad\text{for every end }x,\qquad
  (v,\epsilon)\to y^*\quad\text{for every end }y\text{ with }v_y=v,\ \epsilon_y=\epsilon .
\]
The \emph{sources} are the ends of ports and the \emph{sinks} are the leaves. A vertex of $\Gamma^{\mathrm w}_H$ is
\emph{reachable} if some directed walk from a source ends at it. Put $(v,\epsilon)^*=(v,-\epsilon)$, so that $\nu\mapsto\nu^*$
is an involution of the vertex set of $\Gamma^{\mathrm w}_H$; for a walk $\pi$ let $\pi^*$, its \emph{mate-reversal}, be the
sequence of mates of its vertices in reverse order. For an edge with ends $y$ at $v$ and $y^*$ at $v'$, the arcs
$(v,\epsilon_y)\to y^*\to(v',-\epsilon_{y^*})$ and $(v',\epsilon_{y^*})\to y\to(v,-\epsilon_y)$ subdivide the two arcs of the double
cover of \cref{sec:signed}. A directed walk \emph{uses} an object if it contains a node of it, and it \emph{turns at} a
transition $\set{x,y}$ if it contains $x\to(v_x,-\epsilon_x)\to y^*$ or $y\to(v_y,-\epsilon_y)\to x^*$.

\begin{lemma}[The walk digraph]\label{lem:app-cut:walks}
Let $H$ be a signed graph with ports.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every end $x$ has exactly one outgoing arc, to $(v_x,-\epsilon_x)$. An object node $y$ has an incoming arc if
and only if $y^*$ is an end, and then exactly one, from $(v_{y^*},\epsilon_{y^*})$. Leaves have no outgoing arcs,
sources have no incoming arcs, and every arc joins an object node and a state.
\item For vertices $\nu,\nu'$ of $\Gamma^{\mathrm w}_H$, $\nu\to\nu'$ is an arc if and only if $\nu'^*\to\nu^*$ is one. Hence $\pi^*$ is a
directed walk for every directed walk $\pi$, and it runs from a source to a sink if $\pi$ does.
\item Directed walks from a source to a sink correspond bijectively to port walks: the port walk with data $o_i$,
$x_i$, $y_i$, $v_i$ as above corresponds to
\[
  x_0\to(v_0,\epsilon_{y_0})\to y_0^*\to(v_1,\epsilon_{y_1})\to y_1^*\to\dots\to(v_\ell,\epsilon_{y_\ell})\to y_\ell^*,
\]
where $y_{i-1}^*=x_i$ for $1\le i\le \ell$ and $y_\ell^*$ is the leaf of $o_{\ell+1}$. The port walk traverses an object, visits
a vertex or turns at a transition if and only if the directed walk uses that object, passes through a state of that
vertex or turns at that transition. Reversing a port walk corresponds to $\pi\mapsto\pi^*$.
\item For a set $O$ of objects, $\Gamma^{\mathrm w}_{H-O}$ is $\Gamma^{\mathrm w}_H$ with the nodes of the objects of $O$ deleted. Deleting a
vertex deletes its objects and its two states; the states become isolated once the objects are deleted, so
$\Gamma^{\mathrm w}_{H-X}$ is $\Gamma^{\mathrm w}_{H-O_X}$ without the states of $X$, where $O_X$ is the set of objects at $X$.
\item If a port walk traverses an object $o$, both nodes of $o$ are reachable; if it turns at a transition $\set{x,y}$,
both $x$ and $y$ are reachable. If both nodes of an object $o$ are reachable, every directed walk from a source to a
node of $o$ is an initial segment of a directed walk from a source to a sink.
\end{enumerate}
\end{lemma}

\begin{proof}
Parts (a) and (d) are read off the definition of the arcs. For (b), the mate-reversal of an arc $x\to(v_x,-\epsilon_x)$ is
$(v_x,\epsilon_x)\to x^*$, an arc of the second kind for the end $x$; the mate-reversal of an arc $(v,\epsilon)\to y^*$ is
$y\to(v,-\epsilon)$, an arc of the first kind for the end $y$. For (c), a directed walk from a source to a sink
alternates between object nodes and states by (a), so its object nodes are $n_0,\dots,n_{\ell+1}$ with $n_0$ the end of a
port and $n_{\ell+1}$ a leaf. By (a), the state after $n_i$ is $(v_i,-\epsilon_{n_i})$ with $v_i=v_{n_i}$, and the next object
node is $n_{i+1}=y_i^*$ for an end $y_i$ at $v_i$ with $\epsilon_{y_i}=-\epsilon_{n_i}$. Put $x_i=n_i$ and $o_i=o(x_i)$, and let
$o_{\ell+1}$ be the port of the leaf $n_{\ell+1}$. For $1\le i\le \ell$ the node $x_i=y_{i-1}^*$ has an outgoing arc, so it is an
end and $o_i$ is an edge with ends $y_{i-1},x_i$. These data form a port walk, and the construction is inverse to the
displayed one. The statements about traversals, visits and turns are read off the display, and reversal corresponds
to $\pi^*$ by (b). For (e), if a port walk traverses $o$, its directed walk $\pi$ uses a node $y$ of $o$, and $\pi^*$ uses
$y^*$; if it turns at $\set{x,y}$, then $\pi$ contains $x\to(v_x,-\epsilon_x)\to y^*$ (or the same with $x,y$ exchanged), so
$\pi$ visits $x$ and $\pi^*$ visits $y$. Finally, if $\pi_1$ runs from a source to $y$ and $\pi_2$ from a source to $y^*$,
then $\pi_1$ followed by $\pi_2^*$ runs from a source to a sink by (b).
\end{proof}

A \emph{closed walk} of $H$ is a sequence of vertices $v_0,\dots,v_\ell=v_0$ and edges $e_1,\dots,e_\ell$ with $e_j$ joining
$v_{j-1}$ and $v_j$; its sign is $\prod_j\sigma(e_j)$. For a set $X$ of vertices, $H[X]$ is the subgraph formed by the
vertices in $X$ and the edges with both ends in $X$.

\begin{lemma}[Unbalanced closed walks]\label{lem:app-cut:closed}
Let $H$ be a signed graph with ports.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every closed walk of sign $-1$ contains an unbalanced cycle formed by some of its edges.
\item If $X\subseteq V(H)$ and $H[X]$ has no unbalanced cycle, there is $\sigma_0\colon X\to\set{1,-1}$ with
$\sigma(e)=\sigma_0(v)\sigma_0(v')$ for every edge $e$ of $H[X]$ with ends at $v$ and $v'$.
\item Let $\pi$ be a walk in the underlying undirected graph of $\Gamma^{\mathrm w}_H$ from a vertex $\nu$ to $\nu^*$, and let
$X(\pi)$ be the set of vertices $v$ of $H$ such that $(v,1)$ or $(v,-1)$ lies on $\pi$. Then $H[X(\pi)]$ contains an
unbalanced cycle.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) We use induction on the length $\ell$; for $\ell=0$ the sign is $1$. If $v_i=v_j$ for some $0\le i<j<\ell$, the walk splits
at $v_i$ into two shorter closed walks whose signs multiply to $-1$, and one of them has sign $-1$. Otherwise
$v_0,\dots,v_{\ell-1}$ are distinct and $\ell\ge2$, since $H$ is loopless. For $\ell\ge3$ the walk is a cycle. For $\ell=2$ the
edges $e_1,e_2$ are distinct, since $\sigma(e_1)^2=1$, so they are parallel edges of opposite signs.

(b) This is Harary's criterion \cite[Proposition~2.1(ii)]{Zaslavsky82} in switching form
\cite[Corollary~3.3]{Zaslavsky82}; we include the proof.
Choose a spanning forest of $H[X]$ and a root in each component; put $\sigma_0=1$ at the roots and extend along the forest
by $\sigma_0(v')=\sigma_0(v)\sigma(e)$ for a forest edge $e$ from $v$ to $v'$. For an edge $e$ of $H[X]$ outside the forest
with ends at $v,v'$, the forest path from $v$ to $v'$ together with $e$ is a cycle of $H[X]$ (of length two if the
path is one edge parallel to $e$). It is balanced, so $\sigma(e)$ equals the product of the signs along the path, which
is $\sigma_0(v)\sigma_0(v')$.

(c) By \cref{lem:app-cut:walks}(a), an object node $y$ has at most two neighbors in $\Gamma^{\mathrm w}_H$: the state
$(v_y,-\epsilon_y)$ if $y$ is an end, and the state $(v_{y^*},\epsilon_{y^*})$ if $y^*$ is an end; both exist exactly when
$o(y)$ is an edge. Consider two consecutive states on $\pi$ and the object node $y$ between them. Either they are
equal, or they are $(v_{y^*},\epsilon_{y^*})$ and $(v_y,-\epsilon_y)$ in some order; in the second case $o(y)$ is an edge
joining $v_{y^*}$ and $v_y$, and the second coordinate is multiplied by $-\epsilon_y\epsilon_{y^*}=\sigma(o(y))$. Hence, if
$(v,\epsilon)$ and $(v',\epsilon')$ are states on $\pi$ with $(v,\epsilon)$ earlier, the edges crossed between them form a walk
of $H[X(\pi)]$ from $v$ to $v'$ whose sign is $\epsilon\epsilon'$.

If $\nu=(v,\epsilon)$ is a state, this gives a closed walk at $v$ of sign $-1$ in $H[X(\pi)]$, and (a) applies. Let
$\nu=y$ be an object node, and let $s_1$ and $s_2$ be the first and the last state on $\pi$; they exist since $y\ne y^*$.
The state $s_1$ is a neighbor of $y$ and $s_2$ is a neighbor of $y^*$. If $o(y)$ is a port with end $x$, the only
neighbor of $x$ is $(v_x,-\epsilon_x)$ and the only neighbor of the leaf is $(v_x,\epsilon_x)$, so $s_1,s_2$ are opposite states
at $v_x$ and the walk between them is a closed walk of sign $-1$. If $o(y)$ is an edge, the neighbors of $y$ are
$(v_y,-\epsilon_y)$ and $(v_{y^*},\epsilon_{y^*})$, and those of $y^*$ are $(v_{y^*},-\epsilon_{y^*})$ and $(v_y,\epsilon_y)$. If
$s_1,s_2$ lie at the same vertex, they are opposite states there, and the walk between them has sign $-1$. Otherwise
$s_1,s_2$ are $(v_y,-\epsilon_y),(v_{y^*},-\epsilon_{y^*})$ or $(v_{y^*},\epsilon_{y^*}),(v_y,\epsilon_y)$; in both cases the walk between
them has sign $\epsilon_y\epsilon_{y^*}$, and closing it with the edge $o(y)$, whose ends both lie in $X(\pi)$, gives a closed
walk of $H[X(\pi)]$ of sign $\epsilon_y\epsilon_{y^*}\sigma(o(y))=-1$. In each case (a) applies.
\end{proof}

\begin{lemma}[Menger's theorem in the walk digraph]\label{lem:app-cut:menger}
Let $X$ and $X'$ be sets of object nodes of $\Gamma^{\mathrm w}_H$ and let $t\ge0$. Either $\Gamma^{\mathrm w}_H$ has $t$ paths from $X$ to $X'$
that are pairwise disjoint on object nodes, or some set of fewer than $t$ object nodes meets every path of $\Gamma^{\mathrm w}_H$
from $X$ to $X'$.
\end{lemma}

\begin{proof}
Let $n_0$ be the number of object nodes. If $t>n_0$, the set of all object nodes meets every path from $X$; so let
$t\le n_0$. Replace every state by $n_0+1$ copies with the same incoming and outgoing arcs, obtaining a digraph
$\Gamma'$. A path of $\Gamma'$ maps to a walk of $\Gamma^{\mathrm w}_H$ with the same object nodes, which contains a path with the same
ends whose object nodes are among its own. Conversely, $t$ paths of $\Gamma^{\mathrm w}_H$ that are disjoint on object nodes give
vertex-disjoint paths of $\Gamma'$, using distinct copies of each state. Suppose $\Gamma^{\mathrm w}_H$ has no $t$ such paths. By
\cref{lem:app-grid:menger}, some set $X''$ of fewer than $t$ vertices of $\Gamma'$ meets every path of $\Gamma'$ from $X$ to
$X'$. No state has all its copies in $X''$, so a path of $\Gamma^{\mathrm w}_H$ from $X$ to $X'$ avoiding the object nodes of $X''$
gives a path of $\Gamma'$ avoiding $X''$, by choosing at each state a copy outside $X''$. Hence the object nodes of
$X''$ meet every such path.
\end{proof}

\subsection{Characters, Pfaffians and rational functions}\label{sec:app-cut:algebra}

A \emph{character} of $G$ is a homomorphism $\chi\colon G\to\R/\Z$. In this appendix we use the corresponding
homomorphisms $g\mapsto e^{2\pi\mathrm i\chi(g)}$ from $G$ to $\mathbb C^\times$, and write $\chi$ for them as well; every
homomorphism $G\to\mathbb C^\times$ arises in this way, since its values are roots of unity. Write $\widehat G$ for the
set of characters and $1$ for the trivial one.

\begin{lemma}[Characters]\label{lem:app-cut:characters}
A finite abelian group $G$ has exactly $\abs G$ characters, and $\sum_{\chi\in\widehat G}\chi(\varrho)=0$ for every
$\varrho\in G\setminus\set0$.
\end{lemma}

\begin{proof}
Let $G'<G$ be a subgroup, $\varrho\in G\setminus G'$, and $j\ge2$ the least integer with $j\varrho\in G'$. Every element of
$G'+\langle \varrho\rangle$ is $a+i\varrho$ with $a\in G'$ and $0\le i<j$ in exactly one way, since $(i'-i)\varrho\in G'$ with $0<i'-i<j$
is impossible. Every character $\chi'$ of $G'$ has exactly $j$ extensions to $G'+\langle \varrho\rangle$: the value $z$ at $\varrho$
must satisfy $z^j=\chi'(j\varrho)$, which has $j$ distinct solutions in $\mathbb C$, and each solution defines the extension
$a+i\varrho\mapsto\chi'(a)z^i$. This map is a homomorphism: if $i+i'\ge j$, then $(a+i\varrho)+(a'+i'\varrho)=(a+a'+j\varrho)+(i+i'-j)\varrho$, and
$\chi'(a+a'+j\varrho)z^{i+i'-j}=\chi'(a)\chi'(a')z^{i+i'}$. Building $G$ from $\set0$ by adding one element at a time multiplies
the number of characters and the order by the same index at every step, so there are $\abs G$ characters. For $\varrho\ne0$ of
order $j$, the extensions from $\set0$ to $\langle \varrho\rangle$ include one with value $e^{2\pi\mathrm i/j}\ne1$ at $\varrho$, and it
extends to a character $\chi_0$ of $G$. Multiplying by $\chi_0$ permutes $\widehat G$, so
$\sum_\chi\chi(\varrho)=\chi_0(\varrho)\sum_\chi\chi(\varrho)$, and the sum vanishes.
\end{proof}

Let $M$ be a skew-symmetric matrix over a field of characteristic zero, indexed by a totally ordered finite set $I$
of even size $2q$. For a list $(i_1,i'_1,\dots,i_q,i'_q)$ of the elements of $I$ let $\operatorname{sgn}(i_1,i'_1,\dots,i_q,i'_q)$ be the
sign of the permutation that sorts it. The \emph{Pfaffian} is
\[
  \Pf(M)=\sum\operatorname{sgn}(i_1,i'_1,\dots,i_q,i'_q)\prod_{j=1}^qM[i_j,i'_j],
\]
the sum over the partitions $\set{\set{i_1,i'_1},\dots,\set{i_q,i'_q}}$ of $I$ into pairs; each term does not depend on the
order of the pairs or within a pair. The Pfaffian of the empty matrix is $1$, and that of a skew-symmetric matrix of odd size is $0$.

\begin{lemma}[Pfaffians]\label{lem:app-cut:pfaffian}
Let $M$ be skew-symmetric of even size $2q$, indexed by $I$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\Pf(\Pi\T M\Pi)=\det(\Pi)\Pf(M)$ for every $I\times I$ matrix $\Pi$.
\item If $I=I_1\cup I_2$, every element of $I_1$ precedes every element of $I_2$, and $M[I_1,I_2]=0$, then
$\Pf(M)=\Pf(M[I_1,I_1])\Pf(M[I_2,I_2])$.
\item If $M=\left(\begin{smallmatrix}T&F\\-F\T&0\end{smallmatrix}\right)$ with $T$ invertible and indexed by the first
elements of $I$, then $\Pf(M)=\Pf(T)\Pf(F\T T^{-1}F)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\Pi_1,\dots,\Pi_{2q}$ be the columns of $\Pi$ and $h(\Pi_1,\dots,\Pi_{2q})=\Pf(\Pi\T M\Pi)$. The entry of $\Pi\T M\Pi$ at
$(i,i')$ is $\Pi_i\T M\Pi_{i'}$, and every term of the Pfaffian contains each index once, so $h$ is linear in each
argument. Relabeling the partitions shows that a simultaneous permutation $\varpi$ of the rows and columns of a skew
matrix multiplies its Pfaffian by $\operatorname{sgn}(\varpi)$. If $\Pi_i=\Pi_{i'}$ for $i\ne i'$, the transposition of $i$ and $i'$
leaves $\Pi\T M\Pi$ unchanged, so its Pfaffian equals its negative and is $0$. A multilinear function vanishing on lists
with two equal entries changes sign when two entries are exchanged (expand $h(\dots,\Pi_i+\Pi_{i'},\dots,\Pi_i+\Pi_{i'},\dots)=0$).
Expanding every column in the unit vectors $e_i$, $h(\Pi)=\sum_\varpi\operatorname{sgn}(\varpi)\prod_i\Pi[\varpi(i),i]\,h(e_1,\dots,e_{2q})
=\det(\Pi)\Pf(M)$.

(b) A partition with a pair between $I_1$ and $I_2$ contributes zero. The others are unions of partitions of $I_1$
and of $I_2$, and listing the pairs in $I_1$ first gives the product of the two signs.

(c) Put $\Pi=\left(\begin{smallmatrix}\Id&-T^{-1}F\\0&\Id\end{smallmatrix}\right)$, so $\det\Pi=1$. Since $(T^{-1})\T=-T^{-1}$, a direct
computation gives $\Pi\T M\Pi=\left(\begin{smallmatrix}T&0\\0&F\T T^{-1}F\end{smallmatrix}\right)$, and (a), (b) give the claim.
\end{proof}

For a field $\F'$ and indeterminates $z_1,\dots,z_n$ over it, a rational function $f\in\F'(z_1,\dots,z_n)$
\emph{involves} $z_i$ if $\partial f/\partial z_i\ne0$. For a set $M$ of indices let $\mathfrak O_M$ be the ring of $f=\varphi_1/\varphi_2$
with polynomials $\varphi_1,\varphi_2$ such that $\varphi_2$ does not vanish when $z_i=0$ for all $i\in M$; substituting $z_i=0$ for
$i\in M$ is a ring homomorphism $\zeta_M$ from $\mathfrak O_M$ to the field of rational functions in the other
indeterminates.

\begin{lemma}[Rational functions]\label{lem:app-cut:rational}
Let $\F'$ be a field of characteristic zero and $f\in\F'(z_1,\dots,z_n)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $f$ involves none of the $z_i$, $i\in M$, then $f$ is a rational function in the $z_j$, $j\notin M$; so
$f\in\mathfrak O_M$ and $\zeta_M(f)=f$. If $f$ involves no indeterminate, $f\in\F'$. The rational functions involving none
of a given set of indeterminates form a subfield.
\item Every $f\in\mathfrak O_M$ has an expansion as a formal power series in the $z_i$, $i\in M$, with coefficients rational
functions in the other indeterminates. The expansion is an injective ring homomorphism, and for $i\in M$ the
expansion of $\partial f/\partial z_i$ is the derivative of the expansion of $f$. In particular, $f$ does not involve $z_i$
if $z_i$ does not occur in its expansion.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $f=\varphi_1/\varphi_2$ with coprime polynomials. If $\partial f/\partial z_i=0$, then $\varphi_2\,\partial \varphi_1/\partial z_i=\varphi_1\,\partial \varphi_2/\partial z_i$.
If $\varphi_1\ne0$, then $\varphi_2$ divides $\partial \varphi_2/\partial z_i$, which has smaller degree in $z_i$ unless it is zero; so
$\partial \varphi_2/\partial z_i=0$, and then $\partial \varphi_1/\partial z_i=0$. In characteristic zero a polynomial with zero partial
derivative in $z_i$ does not contain $z_i$. The last sentence holds since partial derivatives obey the quotient rule.
(b) The denominator $\varphi_2$ is invertible as a power series, since its constant term in the $z_i$, $i\in M$, is nonzero.
The map is a ring homomorphism, and its kernel is zero since $\varphi_1/\varphi_2\mapsto0$ forces $\varphi_1=0$. The maps sending $f$ to
the expansion of $\partial f/\partial z_i$ and to the derivative of the expansion of $f$ are both derivations into the power
series ring that agree on polynomials; by the quotient rule they agree on $\mathfrak O_M$.
\end{proof}

\subsection{The matrices}\label{sec:app-cut:matrices}

For a signed graph $H$ with ports let $\F_H=\mathbb C(z_{xy}:(x,y)\in\mathcal A)$, with one indeterminate per link. If $H'$
arises from $H$ by deleting objects, its links are links of $H$ and $\F_{H'}\subseteq\F_H$. Fix a total order on
$\mathcal N$. For a character $\chi$ let $T_\chi$ be the skew-symmetric $\mathcal N\times\mathcal N$ matrix with
\[
  T_\chi[x,y]=\chi(\gamma(xy))\,z_{xy},\qquad T_\chi[y,x]=-\chi(\gamma(xy))\,z_{xy}
  \qquad\text{for every link }(x,y),
\]
and zeros elsewhere. Let $\iota$ be the $\mathcal N\times\mathcal F$ matrix whose columns are the unit vectors at the
leaves, and put $\Psi_\chi=\iota\T T_\chi^{-1}\iota=T_\chi^{-1}[\mathcal F,\mathcal F]$. For a set $\mathcal N'$ of nodes, $T_\chi[\mathcal N']$
is the principal submatrix on $\mathcal N'$; for a set $\mathcal M$ of links, $z^{\mathcal M}=\prod_{(x,y)\in \mathcal M}z_{xy}$.

\begin{lemma}[Matchings]\label{lem:app-cut:matchings}
Let $\mathcal F'\subseteq\mathcal F$, and let $P(\mathcal F')$ be the set of ports whose leaves lie in $\mathcal F'$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Sending a perfect matching $\mathcal M$ of the graph on $\mathcal N\setminus\mathcal F'$ formed by the links with both nodes in it to the set of objects whose baseline
is not in $\mathcal M$ maps these perfect matchings onto the binary selections whose set of ports is $P(\mathcal F')$, and the
selection has label $\gamma(\mathcal M)$.
\item $\Pf(T_\chi[\mathcal N\setminus\mathcal F'])=\sum_{\mathcal M}\operatorname{sgn}_{\mathcal M}\chi(\gamma(\mathcal M))\,z^{\mathcal M}$, the sum over these perfect matchings, with
signs $\operatorname{sgn}_{\mathcal M}\in\set{1,-1}$ that do not depend on $\chi$. In particular $\Pf(T_\chi)\ne0$, and $T_\chi$ is invertible.
\item If $\mathcal F'=\set{f_1,\dots,f_t}$ with distinct $f_i$ and $t$ even, then
$\Pf(T_\chi)\Pf(\Psi_\chi[(f_1,\dots,f_t)])=\pm\Pf(T_\chi[\mathcal N\setminus\mathcal F'])$, where $\Psi_\chi[(f_1,\dots,f_t)]$ is the
principal submatrix in this order and the sign does not depend on $\chi$.
\item If $\mathcal F'=\set{f,f'}$ and the graph on $\mathcal N\setminus\mathcal F'$ formed by the links with both nodes in it has a perfect matching, then $H$ has a port walk
whose port occurrences are the ports of $f$ and $f'$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\mathcal M$ be a perfect matching. A leaf outside $\mathcal F'$ lies only on its baseline, so its port is not selected; a
leaf in $\mathcal F'$ is absent, so the end of its port is matched by a transition and the port is selected. For a selected
edge, both ends are matched by transitions. At every vertex, the transitions of $\mathcal M$ pair the ends of selected objects
there into pairs of opposite signs, so their signed sum is zero. Conversely, for a binary selection with set of ports
$P(\mathcal F')$, the selected ends at every vertex are equally many of each sign; pairing them arbitrarily by transitions
and adding the baselines of the other objects gives a perfect matching. Every end of a selected object lies in
exactly one transition of $\mathcal M$, so $\gamma(\mathcal M)$ is the sum of $\gamma$ over the nodes of selected objects (leaves contribute
$0$), which is the label of the selection.

(b) The term of the Pfaffian for a partition of $\mathcal N\setminus\mathcal F'$ into pairs is nonzero only if all pairs are
links, and then equals $\pm\chi(\gamma(\mathcal M))z^{\mathcal M}$, with a sign given by the order and the orientations. Distinct matchings
give distinct monomials, and the matching of all baselines exists for $\mathcal F'=\emptyset$, so $\Pf(T_\chi)\ne0$. Setting the
transition indeterminates to $0$ and the baseline indeterminates to $1$ turns $T_\chi$ into a matrix whose rows and
columns can be permuted simultaneously into diagonal blocks $\left(\begin{smallmatrix}0&\pm1\\\mp1&0\end{smallmatrix}\right)$,
of determinant $1$; hence $\det T_\chi\ne0$.

(c) Let $\Pi$ have the unit columns $e_{f_1},\dots,e_{f_t}$, and border $T_\chi$ by new indices $\hat f_1,\dots,\hat f_t$
placed after $\mathcal N$, with the matrix $\left(\begin{smallmatrix}T_\chi&\iota\Pi\\-(\iota\Pi)\T&0\end{smallmatrix}\right)$. By
\cref{lem:app-cut:pfaffian}(c) its Pfaffian is $\Pf(T_\chi)\Pf(\Pi\T\Psi_\chi\Pi)$, and $\Pi\T\Psi_\chi\Pi=\Psi_\chi[(f_1,\dots,f_t)]$.
In the bordered matrix the only nonzero entry in the row of $\hat f_i$ is at $f_i$, so every contributing partition pairs
$\hat f_i$ with $f_i$, and the rest is a partition of $\mathcal N\setminus\mathcal F'$. Moving the pairs $\set{f_i,\hat f_i}$ to the
end of a list and sorting changes the sign by a factor that depends only on $\mathcal F'$ and the order.

(d) Let $\mathcal M$ be a perfect matching, and consider the graph on $\mathcal N\setminus\mathcal F'$ formed by the transitions of $\mathcal M$ and
the baselines of the selected objects other than the two ports. Every end of a selected edge has degree two in it, one
transition and one baseline, and the ends $x,x'$ of the ports of $f,f'$ have degree one. Hence the component of $x$ is
a path ending at $x'$. Along it, transitions and baselines alternate, starting and ending with a transition, and every
transition joins ends of opposite signs at a common vertex. This is the data of a port walk from the port of $f$ to
the port of $f'$.
\end{proof}

\begin{lemma}[Character sums of Pfaffians]\label{lem:app-cut:fourier}
Let $\rho\in G$ be the label of no binary selection with equally many ports of $A$ and of $B$, at most $2(\abs G-1)$ of
each. Let $\Pi$ be an $\mathcal F\times2j$ matrix over $\F_H$ with $j\le2(\abs G-1)$, of which $j$ columns are supported on
$\mathcal F_A$ and $j$ on $\mathcal F_B$, in any order. Then
\begin{equation}\label{eq:app-cut:fourier}
  \sum_{\chi\in\widehat G}\chi(-\rho)\Pf(T_\chi)\Pf(\Pi\T\Psi_\chi\Pi)=0 .
\end{equation}
\end{lemma}

\begin{proof}
By \cref{lem:app-cut:pfaffian}(c), $\Pf(T_\chi)\Pf(\Pi\T\Psi_\chi\Pi)$ is the Pfaffian of $T_\chi$ bordered by $\iota\Pi$ as in the
proof of \cref{lem:app-cut:matchings}(c). In that Pfaffian every contributing partition pairs each new index with a
node, since the new indices are pairwise joined by zeros; so each term contains exactly one entry of each column of
$\iota\Pi$, and the Pfaffian is linear in each column of $\Pi$. Expanding every column in unit vectors at its supporting
leaves writes the left side of \eqref{eq:app-cut:fourier} as a combination, with coefficients in $\F_H$ that do not depend
on $\chi$, of the same sums for lists of unit vectors $e_{f_1},\dots,e_{f_{2j}}$ with $j$ leaves in $\mathcal F_A$ and $j$ in
$\mathcal F_B$. If two of these leaves coincide, two new indices have their only nonzero entries in one common row, so no
partition contributes and the Pfaffian is zero for every $\chi$. Otherwise, by \cref{lem:app-cut:matchings}(b),(c) the
sum equals $\pm\sum_{\mathcal M}\operatorname{sgn}_{\mathcal M}z^{\mathcal M}\sum_\chi\chi(\gamma(\mathcal M)-\rho)$ over the perfect matchings $\mathcal M$ of
$\mathcal N\setminus\set{f_1,\dots,f_{2j}}$. By \cref{lem:app-cut:matchings}(a), $\gamma(\mathcal M)$ is the label of a binary selection with $j$
ports in each list, so $\gamma(\mathcal M)\ne\rho$, and the inner sum vanishes by \cref{lem:app-cut:characters}.
\end{proof}

For a set $O$ of objects let $\mathcal A_O$ be the set of transitions with a node in an object of $O$, and
$\zeta_O=\zeta_{\mathcal A_O}$, which substitutes $0$ for these indeterminates.

\begin{lemma}[Deleting objects]\label{lem:app-cut:delete}
Let $O$ be a set of objects of $H$ and $H'=H-O$, with nodes $\mathcal N'$ and leaves $\mathcal F'$. The entries of
$T_\chi^{-1}$ lie in $\mathfrak O_{\mathcal A_O}$. The matrix $\zeta_O(T_\chi^{-1})$ agrees with $T_\chi(H')^{-1}$ on $\mathcal N'$,
and its entries between a node in $\mathcal N'$ and a node of an object of $O$ are zero. In particular $\zeta_O(\Psi_\chi)$ is
$\Psi_\chi(H')$ with zero rows and columns added at the leaves of the ports in $O$, and the columns of
$\zeta_O(T_\chi^{-1}[\mathcal F,\mathcal N])$ at the nodes in $\mathcal N'$ are those of
$T_\chi(H')^{-1}[\mathcal F',\mathcal N']$, with zero entries added at the leaves of the ports in $O$. 
\end{lemma}

\begin{proof}
After a simultaneous permutation of rows and columns, $\zeta_O(T_\chi)$ is block diagonal with the block $T_\chi(H')$
and, for every $o\in O$, the $2\times2$ block of its baseline, of determinant the square of the indeterminate of that baseline. So $\det\zeta_O(T_\chi)\ne0$ by
\cref{lem:app-cut:matchings}(b) for $H'$. The entries of $T_\chi^{-1}$ are cofactors divided by $\det T_\chi$, and
$\zeta_O(\det T_\chi)=\det\zeta_O(T_\chi)\ne0$; hence they lie in $\mathfrak O_{\mathcal A_O}$, and $\zeta_O(T_\chi^{-1})=\zeta_O(T_\chi)^{-1}$
is block diagonal with the blocks inverted.
\end{proof}

\begin{lemma}[Walk expansion]\label{lem:app-cut:expansion}
Let $\mathcal A_{\rm t}$ be the set of transitions. The entries of $T_\chi^{-1}$ lie in $\mathfrak O_{\mathcal A_{\rm t}}$. For
$f\in\mathcal F$ and $y\in\mathcal N$, the expansion of $T_\chi^{-1}[f,y]$ in the transition indeterminates, with coefficients in
$\mathbb C(z_{xy}:(x,y)\text{ a baseline})$, involves only transitions at which some directed walk of $\Gamma^{\mathrm w}_H$ from $f^*$
to $y$ turns. In particular $T_\chi^{-1}[f,y]=0$ if $\Gamma^{\mathrm w}_H$ has no directed walk from $f^*$ to $y$.
\end{lemma}

\begin{proof}
Write $T_\chi=T^{\rm b}+T^{\rm t}$ with baseline part $T^{\rm b}$ and transition part $T^{\rm t}$. The baseline part is
invertible, with $(T^{\rm b})^{-1}[x,x']\ne0$ only for $x'=x^*$, and $\det T_\chi$ is nonzero when the transition
indeterminates vanish; so the entries of $T_\chi^{-1}$ lie in $\mathfrak O_{\mathcal A_{\rm t}}$. In the power series ring,
$T_\chi^{-1}=\sum_{i\ge0}\bigl(-(T^{\rm b})^{-1}T^{\rm t}\bigr)^i(T^{\rm b})^{-1}$: the $i$-th term is homogeneous of degree $i$ in
the transition indeterminates, and multiplying the sum by $T_\chi=T^{\rm b}(\Id+(T^{\rm b})^{-1}T^{\rm t})$ gives $\Id$. The entry of the $0$-th term at $(f,y)$ is $(T^{\rm b})^{-1}[f,y]$, and for $i\ge1$ the entry of the
$i$-th term is $(-1)^i$ times a sum of products
\[
(T^{\rm b})^{-1}[f,n_0]\,T^{\rm t}[n_0,m_1]\,(T^{\rm b})^{-1}[m_1,n_1]\,T^{\rm t}[n_1,m_2]\cdots(T^{\rm b})^{-1}[m_i,y].
\]
A nonzero product has $n_0=f^*$, $n_l=m_l^*$, $y=m_i^*$, and $\set{n_{l-1},m_l}$ a transition; the latter says that $m_l$
is an end at $v_{n_{l-1}}$ with $\epsilon_{m_l}=-\epsilon_{n_{l-1}}$, so $n_{l-1}\to(v_{n_{l-1}},-\epsilon_{n_{l-1}})\to m_l^*=n_l$ is a
turn at $\set{n_{l-1},m_l}$. The product thus belongs to a directed walk $f^*=n_0\to\dots\to n_i=y$ and contains only the
indeterminates of the transitions at which this walk turns. If no directed walk runs from $f^*$ to $y$ (for $i=0$ this
means $y\ne f^*$), every term of the series vanishes at $(f,y)$, and since an element of $\mathfrak O_{\mathcal A_{\rm t}}$ is
determined by its expansion, $T_\chi^{-1}[f,y]=0$.
\end{proof}

\subsection{Disjoint paths give rank}\label{sec:app-cut:rank}

\begin{lemma}[Rank from disjoint paths]\label{lem:app-cut:rank}
Let $H$ have at most $q$ vertex-disjoint unbalanced cycles. Let $\mathcal F'\subseteq\mathcal F$ and let $X$ be a set of object
nodes. If $\Gamma^{\mathrm w}_H$ has $t$ paths, pairwise disjoint on object nodes, each from the mate of a leaf in $\mathcal F'$ to a node
of $X$, then $\rank T_1^{-1}[\mathcal F',X]\ge t-q$.
\end{lemma}

\begin{proof}
Let $\mathcal F''\subseteq\mathcal F'$ be the $t$ leaves whose mates start the paths and $X'$ the $t$ endpoints; paths of length
zero are allowed. Write $T=T_1$. Put $I_1=\mathcal N\setminus X'$ and $I_2=\mathcal N\setminus\mathcal F''$. We show that the square
matrix $T[I_1,I_2]$ has nullity at most $q$, and that this nullity equals that of $T^{-1}[\mathcal F'',X']$; then
$\rank T^{-1}[\mathcal F',X]\ge\rank T^{-1}[\mathcal F'',X']\ge t-q$.

\emph{The nullities agree.} If $T^{-1}[\mathcal F'',X']\,a=0$, then $a'=T^{-1}[\mathcal N,X']\,a$ vanishes on $\mathcal F''$, and $Ta'$ is $a$
extended by zeros, so the restriction of $a'$ to $I_2$ lies in the kernel of $T[I_1,I_2]$. Conversely, a kernel vector
of $T[I_1,I_2]$, extended by zeros on $\mathcal F''$, has image under $T$ supported on $X'$, and its restriction there lies in
the kernel of $T^{-1}[\mathcal F'',X']$. These maps are mutually inverse.

\emph{An assignment along links.} We build a bijection $\varpi\colon I_1\to I_2$ with $\set{x,\varpi(x)}\in\mathcal A$ for every $x$.
Start from $\varpi(x)=x^*$. Let a path have object nodes $n_0,\dots,n_\ell$. By \cref{lem:app-cut:walks}(a), $n_{i+1}=y_i^*$
for an end $y_i$ such that $\set{n_i,y_i}$ is a transition; redefine $\varpi(n_i)=y_i=n_{i+1}^*$ for $0\le i<\ell$. The path
changes the rows $n_0,\dots,n_{\ell-1}$, which lie in $I_1$, and the columns hit become $n_1^*,\dots,n_\ell^*$ instead of
$n_0^*,\dots,n_{\ell-1}^*$; since $n_0^*\in\mathcal F''$ is not a column and $n_\ell\in X'$ is not a row, $\varpi$ is a bijection from
$I_1$ onto $I_2$. The paths are disjoint on object nodes, so the rows and the columns changed by different paths are
disjoint.

\emph{Cycles of odd length.} The digraph with arcs $x\to\varpi(x)$ is a disjoint union of directed paths and directed cycles. A
cycle of length two uses one link in both directions. In a cycle of length at least three the nodes are
distinct, so two consecutive links are never both baselines, and no leaf occurs, since a leaf lies only on its
baseline. Such a cycle $Q$ therefore consists of baselines of edges $e_1,\dots,e_\ell$ in cyclic order, separated by runs
of transitions, each run at one vertex $v_j$. The end signs change at every transition, so the product of
$\epsilon_x\epsilon_{x'}$ over the links $\set{x,x'}$ of $Q$ is $(-1)^{\#\text{transitions}}\prod_j(-\sigma(e_j))$; it equals $1$ since
every node lies on two links. So $\prod_j\sigma(e_j)=(-1)^{\abs Q}$. If $\abs Q$ is odd, then $\ell\ge1$ (a cycle of
transitions only alternates signs and has even length), and $e_1,\dots,e_\ell$ form a closed walk of $H$ through
$v_1,\dots,v_\ell$ of sign $-1$. By \cref{lem:app-cut:closed}(a) it contains an unbalanced cycle whose vertices are vertices
at which $Q$ has transitions.

If two cycles $Q_1,Q_2$ of odd length have transitions $\set{x_1,y_1}$ and $\set{x_2,y_2}$ at a common vertex, with
$\epsilon_{x_1}=\epsilon_{x_2}=1$, replace these two links by the transitions $\set{x_1,y_2}$ and $\set{x_2,y_1}$. The result is a
single cycle through all nodes of $Q_1$ and $Q_2$, of even length; orient it cyclically. The new map is again a
bijection from $I_1$ onto $I_2$ along links, with two cycles of odd length fewer. Repeat until no two cycles of odd length have transitions
at a common vertex. Then the unbalanced cycles found for different cycles of odd length are vertex-disjoint, so at most $q$
cycles of odd length remain.

\emph{A nonzero minor.} For each cycle of odd length choose a node $x$ on it and delete row $x$ and column $\varpi(x)$. Let
$I_1'\subseteq I_1$ and $I_2'\subseteq I_2$ be the remaining rows and columns; $\abs{I_1'}\ge\abs{I_1}-q$, and $\varpi$ restricts to a
bijection $\varpi'\colon I_1'\to I_2'$ whose digraph consists of paths and of cycles of even length. We show that the
monomial $\prod_{x\in I_1'}z_{\set{x,\varpi'(x)}}$ has nonzero coefficient in $\det T[I_1',I_2']$. A bijection
$\varpi''\colon I_1'\to I_2'$ producing the same monomial uses the same multiset of links, so its digraph has the same
underlying components. An end of a path component is not in both $I_1'$ and $I_2'$; its unique link is outgoing if it is
not in $I_2'$ and incoming if it is not in $I_1'$, and this propagates along the path, so $\varpi''=\varpi'$ there. On a cycle
of length two the orientation is forced. A cycle $x_1\to\dots\to x_l\to x_1$ of even length $l\ge4$ may be reversed; then
$\varpi'^{-1}\varpi''$ acts on it as $x_i\mapsto x_{i-2}$, an even permutation, and by skew symmetry the product of the entries
changes by $(-1)^l=1$. So all bijections with this monomial contribute the same term, the coefficient is
$\pm2^{(\text{number of cycles of length}\ge4)}\ne0$, and $\rank T[I_1,I_2]\ge\abs{I_1'}\ge\abs{I_1}-q$.
\end{proof}

\subsection{A difference of bounded rank}\label{sec:app-cut:difference}

Over any field $\F$, we read a matrix $M\in\F^{I_1\times I_2}$ as the bilinear form $(a,b)\mapsto a\T Mb$ on $\F^{I_1}\times\F^{I_2}$.

\begin{lemma}[Forms on subspaces]\label{lem:app-cut:forms}
Let $\mathcal Y_1\subseteq\F^{I_1}$ and $\mathcal Y_2\subseteq\F^{I_2}$ have codimension at most $t_1$ and $t_2$. Then
$\rank M\le t_1+t_2+\rank(M|_{\mathcal Y_1\times \mathcal Y_2})$, where $M|_{\mathcal Y_1\times \mathcal Y_2}$ is the restricted form. In particular
$\rank M\le t_1+t_2$ if $a\T Mb=0$ for all $a\in \mathcal Y_1$ and $b\in \mathcal Y_2$.
\end{lemma}

\begin{proof}
In bases of $\F^{I_1}$ and $\F^{I_2}$ that extend bases of $\mathcal Y_1$ and $\mathcal Y_2$, the matrix of the form differs from the
restricted block, padded by zeros, only in at most $t_1$ rows and $t_2$ columns.
\end{proof}

For $a,a'\in\F_H^{\mathcal F_A}$ and $b,b'\in\F_H^{\mathcal F_B}$ (vectors indexed by $\mathcal F$ and supported on $\mathcal F_A$,
respectively $\mathcal F_B$), the \emph{pair test} is $a\T\Psi_\chi b=\Pf(\Pi\T\Psi_\chi\Pi)$ for $\Pi=(a,b)$, and the
\emph{quadruple test} is $\Pf(\Pi\T\Psi_\chi\Pi)$ for $\Pi=(a,a',b,b')$, which equals
\[
  (a\T\Psi_\chi a')(b\T\Psi_\chi b')-(a\T\Psi_\chi b)({a'}\T\Psi_\chi b')+(a\T\Psi_\chi b')({a'}\T\Psi_\chi b).
\]
A test \emph{distinguishes} $1$ from $\psi$ if its values for $\chi=1$ and for $\chi=\psi$ differ.

\begin{lemma}[A failed test]\label{lem:app-cut:tests}
Let $\rho$ be as in \cref{lem:app-cut:fourier} for $H$. There are a character $\psi\ne1$ and subspaces
$\mathcal Y_A\subseteq\F_H^{\mathcal F_A}$, $\mathcal Y_B\subseteq\F_H^{\mathcal F_B}$ of codimension less than $c$ such that no pair test and no
quadruple test with $a,a'\in \mathcal Y_A$ and $b,b'\in \mathcal Y_B$ distinguishes $1$ from $\psi$.
\end{lemma}

\begin{proof}
Let $\psi_1,\dots,\psi_{\abs G-1}$ be the nontrivial characters (\cref{lem:app-cut:characters}). For $j=1,2,\dots$ let
$\mathcal Y_A^{(j)}$ be the set of $a\in\F_H^{\mathcal F_A}$ with $a\T\Psi_\chi\Pi_i=0$ for every $\chi$ and every $i<j$, and define $\mathcal Y_B^{(j)}$
in the same way. If some pair test or quadruple test with vectors from $\mathcal Y_A^{(j)},\mathcal Y_B^{(j)}$ distinguishes $1$ from $\psi_j$,
let $\Pi_j$ be its list of vectors and continue; otherwise stop. Each $\Pi_i$ has at most four columns, so $\mathcal Y_A^{(j)}$ and
$\mathcal Y_B^{(j)}$ have codimension at most $4\abs G(j-1)\le4\abs G(\abs G-2)<c$. If the procedure stops at some $j\le \abs G-1$, the lemma holds
with $\psi=\psi_j$.

Suppose it never stops, and put $\tau_j(\chi)=\Pf(\Pi_j\T\Psi_\chi\Pi_j)$, so $\tau_j(1)\ne\tau_j(\psi_j)$. For
$\mathcal J\subseteq\set{1,\dots,\abs G-1}$ let $\Pi_{\mathcal J}$ list the columns of the $\Pi_j$, $j\in\mathcal J$, in increasing order of $j$.
Columns of different $\Pi_j$ are orthogonal for every $\Psi_\chi$, so $\Pi_{\mathcal J}\T\Psi_\chi\Pi_{\mathcal J}$ is block diagonal and
$\Pf(\Pi_{\mathcal J}\T\Psi_\chi\Pi_{\mathcal J})=\prod_{j\in\mathcal J}\tau_j(\chi)$ by \cref{lem:app-cut:pfaffian}(b). Each $\Pi_{\mathcal J}$ has
equally many columns on each list, at most $2(\abs G-1)$ of each. Expanding the product,
\[
  \tau(\chi):=\prod_{j=1}^{\abs G-1}\bigl(\tau_j(\chi)-\tau_j(\psi_j)\bigr)
  =\sum_{\mathcal J}\Bigl(\prod_{j\notin\mathcal J}(-\tau_j(\psi_j))\Bigr)\Pf(\Pi_{\mathcal J}\T\Psi_\chi\Pi_{\mathcal J}),
\]
with coefficients that do not depend on $\chi$. By \cref{lem:app-cut:fourier}, $\sum_\chi\chi(-\rho)\Pf(T_\chi)\tau(\chi)=0$. Since
$\tau(\psi_j)=0$ for every $j$, this says $\Pf(T_1)\tau(1)=0$, contradicting $\Pf(T_1)\ne0$ (\cref{lem:app-cut:matchings}(b))
and $\tau(1)\ne0$.
\end{proof}

\begin{proposition}[A difference of bounded rank]\label{prop:app-cut:difference}
Let $H$, $A$, $B$, $G$, $q$ be as in \cref{thm:cycles:cut} and $\rho\in G$ the label of no binary selection with
equally many ports of $A$ and of $B$, at most $2(\abs G-1)$ of each. There are a set $X_1$ of at most $10c+10+q$
vertices, a graph $H^\circ$ obtained from $H-X_1$ by deleting objects only, a character $\psi\ne1$ and
$\omega\in\mathbb C^\times$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every set $X_2$ of vertices, every balanced collection of port walks of $H-(X_1\cup X_2)$ is a balanced
collection of port walks of $H^\circ-X_2$.
\item Let $S$ be the diagonal matrix on the leaves of $H^\circ$ with entry $\omega$ at leaves in $\mathcal F_A$ and $\omega^{-1}$
at leaves in $\mathcal F_B$. Then $Y=\Psi_1-S\Psi_\psi S$, computed for $H^\circ$, has rank at most $4c$.
\end{enumerate}
\end{proposition}

\begin{proof}
Exchanging the names of $A$ and $B$ changes neither the hypotheses nor the conclusion. We distinguish two cases.

\emph{Case 1: $\rank\Psi_1[\mathcal F_A,\mathcal F_A]\le10c+10$ for $H$, possibly after exchanging $A$ and $B$.} Let $t$ be the
largest number of paths of $\Gamma^{\mathrm w}_H$ from ends of ports in $A$ to leaves in $\mathcal F_A$ that are pairwise disjoint on
object nodes. By \cref{lem:app-cut:rank} with $\mathcal F'=X=\mathcal F_A$, $t-q\le10c+10$. By \cref{lem:app-cut:menger}, a set
$\Sigma$ of at most $t$ object nodes meets all such paths. Let $X_1$ contain, for each node in $\Sigma$, one vertex at which
its object has an end; then $\abs{X_1}\le10c+10+q$. By \cref{lem:app-cut:walks}(c),(d), $H-X_1$ has no port walk
with both port occurrences in $A$: the source--sink walk of $\Gamma^{\mathrm w}_{H-X_1}$ of such a port walk is a walk of $\Gamma^{\mathrm w}_H$ and contains a
path of $\Gamma^{\mathrm w}_H$ with the same ends, one of the paths that $\Sigma$ meets, while $\Gamma^{\mathrm w}_{H-X_1}$ contains no node of $\Sigma$. Let $H^\circ$ consist of all vertices of $H-X_1$ and the objects traversed by port
walks of $H-X_1$ with one port occurrence in $A$ and one in $B$ (\emph{$A$--$B$ walks}).

For (i), let $\mathcal C$ be a balanced collection of port walks of $H-(X_1\cup X_2)$. None of its walks has both port
occurrences in $A$, and balance forces as many walks with both in $B$ as with both in $A$; so all are $A$--$B$ walks of
$H-X_1$, their objects lie in $H^\circ$, and they avoid $X_2$.

Direct every $A$--$B$ walk of $H-X_1$ from its port in $A$ to its port in $B$; by \cref{lem:app-cut:walks}(c) it is a
directed walk of $\Gamma^{\mathrm w}_{H-X_1}$ from the end of a port in $A$ to a leaf in $\mathcal F_B$, a \emph{forward walk}. No vertex
$v$ has both states on forward walks: if $(v,\epsilon)$ lies on $\pi_1$ and $(v,-\epsilon)$ on $\pi_2$, the initial segment of
$\pi_1$ up to $(v,\epsilon)$ followed by the mate-reversal of the initial segment of $\pi_2$ up to $(v,-\epsilon)$ runs from the
end of a port in $A$ to a leaf in $\mathcal F_A$, which gives a port walk of $H-X_1$ with both port occurrences in $A$. Let
$\epsilon(v)$ be the sign of the state of $v$ on forward walks. By \cref{lem:app-cut:walks}(a), a directed walk passes
through $(v_{y^*},\epsilon_{y^*})$ just before visiting an object node $y$ whose mate is an end, and through $(v_y,-\epsilon_y)$
just after visiting an end $y$ (unless it stops there). Hence forward walks visit only one of the two nodes of each
object of $H^\circ$, its \emph{head}: for an edge with nodes $y,y^*$, visits of both would put both states of $v_y$ on
forward walks. The head of a port in $A$ is its end and the head of a port in $B$ is its leaf, since sources have no
incoming arcs and sinks no outgoing arcs.

Now let $\pi$ be a directed walk of $\Gamma^{\mathrm w}_{H^\circ}$ from a source to a sink, with object nodes $n_0,\dots,n_{\ell+1}$, where
$n_{i+1}=y_i^*$ for a transition $\set{n_i,y_i}$ at $v=v_{n_i}$. If $n_i$ is a head, forward walks pass through
$(v,-\epsilon_{n_i})$ after it, so $\epsilon(v)=-\epsilon_{n_i}=\epsilon_{y_i}$. If $y_i$ were the head of its object, forward walks would
pass through $(v,-\epsilon_{y_i})$ after visiting it; so $n_{i+1}=y_i^*$ is the head. Conversely, if $n_{i+1}=y_i^*$ is a
head, forward walks pass through $(v,\epsilon_{y_i})$ before it, so $\epsilon(v)=-\epsilon_{n_i}$. If $n_i^*$ were the head, forward
walks would pass through $(v,\epsilon_{n_i})$ just before visiting it (its mate $n_i$ is an end, so $n_i^*$ is not a
source); so $n_i$ is the head. Thus either all $n_i$ are heads or none is. The source $n_0$ is a head exactly for a port
in $A$ and the sink $n_{\ell+1}$ exactly for a port in $B$. Hence every port walk of $H^\circ$ is an $A$--$B$ walk.

Consequently $\Psi_\chi(H^\circ)[\mathcal F_A,\mathcal F_A]=0$ for every $\chi$: its diagonal is zero, and for distinct
$f,f'\in\mathcal F_A$, \cref{lem:app-cut:matchings}(b)--(d) show that $\Psi_\chi[f,f']=\Pf(\Psi_\chi[(f,f')])\ne0$ would give a port
walk with both port occurrences in $A$. The same holds for $\mathcal F_B$. The graph $H^\circ$ is a subgraph of $H$, so $\rho$
is not the label of any binary selection of $H^\circ$ of the kind in the hypothesis, and \cref{lem:app-cut:tests} for
$H^\circ$ gives $\psi$, $\mathcal Y_A$, $\mathcal Y_B$. Put $\omega=1$, so $Y=\Psi_1-\Psi_\psi$. Its diagonal blocks vanish, and $a\T Yb=0$ for
$a\in \mathcal Y_A$ and $b\in \mathcal Y_B$ since pair tests fail; by skew symmetry, $Y$ vanishes on $(\mathcal Y_A\oplus \mathcal Y_B)\times(\mathcal Y_A\oplus \mathcal Y_B)$, a
subspace of codimension less than $2c$. By \cref{lem:app-cut:forms}, $\rank Y\le4c$.

\emph{Case 2: both diagonal blocks of $\Psi_1$ have rank more than $10c+10$.} Put $X_1=\emptyset$ and $H^\circ=H$, so (i)
holds. Take $\psi,\mathcal Y_A,\mathcal Y_B$ from \cref{lem:app-cut:tests}. Since pair tests fail, the last two terms of quadruple tests
agree for $1$ and $\psi$, and since quadruple tests fail,
\begin{equation}\label{eq:app-cut:product}
  (a\T\Psi_1a')(b\T\Psi_1b')=(a\T\Psi_\psi a')(b\T\Psi_\psi b')\qquad(a,a'\in \mathcal Y_A,\ b,b'\in \mathcal Y_B).
\end{equation}
By \cref{lem:app-cut:forms}, the restrictions of $\Psi_1[\mathcal F_A,\mathcal F_A]$ to $\mathcal Y_A\times \mathcal Y_A$ and of
$\Psi_1[\mathcal F_B,\mathcal F_B]$ to $\mathcal Y_B\times \mathcal Y_B$ have rank more than $8c+10$, so they are not zero. Fix $b,b'$ with
$b\T\Psi_1b'\ne0$. Then \eqref{eq:app-cut:product} gives $\Psi_1=\theta\,\Psi_\psi$ on $\mathcal Y_A\times \mathcal Y_A$ with
$\theta=(b\T\Psi_\psi b')/(b\T\Psi_1b')$. So $\theta\ne0$ and the restriction of $\Psi_\psi$ to $\mathcal Y_A\times \mathcal Y_A$ is not zero, which
shows that $\theta$ does not depend on the choice of $b,b'$. Inserting this into \eqref{eq:app-cut:product} with $a,a'$ such
that $a\T\Psi_\psi a'\ne0$ gives $\Psi_1=\theta^{-1}\Psi_\psi$ on $\mathcal Y_B\times \mathcal Y_B$.

We show $\theta\in\mathbb C$. The matrix $Y_A=\Psi_1[\mathcal F_A,\mathcal F_A]-\theta\Psi_\psi[\mathcal F_A,\mathcal F_A]$ vanishes on $\mathcal Y_A\times \mathcal Y_A$,
so $\rank Y_A\le2c$ by \cref{lem:app-cut:forms}. Fix a link $(x,y)$ and write $\partial$ for $\partial/\partial z_{xy}$, applied
entrywise. Writing $Y_A$ as a product of matrices with $2c$ columns and $2c$ rows shows $\rank\partial Y_A\le4c$. Since
$\partial T_\chi=\chi(\gamma(xy))(e_xe_y\T-e_ye_x\T)$ has rank two and $\partial(T_\chi^{-1})=-T_\chi^{-1}(\partial T_\chi)T_\chi^{-1}$, every
$\partial\Psi_\chi$ has rank at most two. From
$(\partial\theta)\Psi_\psi[\mathcal F_A,\mathcal F_A]=\partial\Psi_1[\mathcal F_A,\mathcal F_A]-\theta\,\partial\Psi_\psi[\mathcal F_A,\mathcal F_A]-\partial Y_A$ the left
side has rank at most $4c+4$. But $\rank\Psi_\psi[\mathcal F_A,\mathcal F_A]\ge\rank\Psi_1[\mathcal F_A,\mathcal F_A]-\rank Y_A>8c+10$. Hence
$\partial\theta=0$ for every link, and $\theta\in\mathbb C$ by \cref{lem:app-cut:rational}(a).

Choose $\omega\in\mathbb C$ with $\omega^2=\theta$. Then $Y=\Psi_1-S\Psi_\psi S$ has the blocks
$\Psi_1[\mathcal F_A,\mathcal F_A]-\theta\Psi_\psi[\mathcal F_A,\mathcal F_A]$, $\Psi_1[\mathcal F_B,\mathcal F_B]-\theta^{-1}\Psi_\psi[\mathcal F_B,\mathcal F_B]$ and
$\Psi_1[\mathcal F_A,\mathcal F_B]-\Psi_\psi[\mathcal F_A,\mathcal F_B]$, which vanish on $\mathcal Y_A\times \mathcal Y_A$, $\mathcal Y_B\times \mathcal Y_B$ and $\mathcal Y_A\times \mathcal Y_B$. So $Y$
vanishes on $(\mathcal Y_A\oplus \mathcal Y_B)\times(\mathcal Y_A\oplus \mathcal Y_B)$, and $\rank Y\le4c$ by \cref{lem:app-cut:forms}.
\end{proof}

\subsection{Cutting dependent links}\label{sec:app-cut:cuts}

The next statement holds for any signed graph with ports. Let
$c_{\mathrm{lk}}(\xi,q)=4(\xi+q)^2+8(\xi+q)+2+7q$.

\begin{proposition}[Cutting dependent links]\label{prop:app-cut:cut}
Let $H'$ be a signed graph with ports with at most $q$ vertex-disjoint unbalanced cycles, let
$P=T_1^{-1}[\mathcal F,\mathcal N]$ for $H'$, with columns $P_x$, and let $\Xi\subseteq\F_{H'}^{\mathcal F}$ be a subspace of dimension
at most $\xi$. Call a link $\set{x,y}$ \emph{bad} if $P_x$ and $P_y$ are linearly dependent modulo $\Xi$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is a set $O$ of at most $c_{\mathrm{lk}}(\xi,q)$ objects such that no port walk of $H'-O$ traverses an object whose
baseline is bad.
\item There are a set $O$ of at most $c_{\mathrm{lk}}(\xi,q)$ objects and a set $X$ of at most $7q$ vertices such that no port
walk of $H'-O-X$ turns at a bad transition.
\end{enumerate}
\end{proposition}

Badness always refers to $H'$, before any deletion. The proof uses a network form of the walk digraph and a lemma on
minimal cuts. A \emph{network} is a finite digraph $\mathcal D$ with a node $\mathfrak r$ and arc capacities in $\set{1,\infty}$.
For a set $\mathcal T$ of nodes not containing $\mathfrak r$, a \emph{source side} is a set $F$ of nodes with $\mathfrak r\in F$ and
$F\cap\mathcal T=\emptyset$; its capacity $\cp(F)$ is the total capacity of the arcs leaving $F$, and $\mc(\mathcal T)$ is the
least capacity of a source side, with $\mc(\mathcal T)=\infty$ if no source side has finite capacity. The same definitions apply to sets
$\mathcal T$ containing $\mathfrak r$, which have no source side, so that $\mc(\mathcal T)=\infty$. A \emph{cut} for $\mathcal T$ is a set of unit arcs meeting every path from $\mathfrak r$ to
$\mathcal T$. A cut contains all arcs leaving the set of nodes reachable from $\mathfrak r$ without it, so it has at least
$\mc(\mathcal T)$ arcs.

\begin{lemma}[Blocking small minimal cuts]\label{lem:app-cut:blocking}
Let $\mathcal D$ be a network, $\mathcal T_0$ a set of nodes not containing $\mathfrak r$, and $b\ge0$ an integer. There is a set
$\mathcal O$ of at most $\sum_{j=0}^{b-\mc(\mathcal T_0)}b^{j+1}$ unit arcs \textup{(}none if $\mc(\mathcal T_0)>b$\textup{)} such that
for every inclusion-minimal cut $\Sigma$ for $\mathcal T_0$ with $\abs\Sigma\le b$ and every arc $(\nu_1,\nu_2)\in\Sigma$, either
$(\nu_1,\nu_2)\in\mathcal O$ or $\nu_1$ is not reachable from $\mathfrak r$ in $\mathcal D-\mathcal O$.
\end{lemma}

\begin{proof}
For source sides $F,F'$ we have $\cp(F\cap F')+\cp(F\cup F')\le\cp(F)+\cp(F')$: an arc leaving $F\cap F'$ or $F\cup F'$ leaves
$F$ or $F'$, and an arc leaving both $F\cap F'$ and $F\cup F'$ leaves both $F$ and $F'$. Hence, if $\mc(\mathcal T)<\infty$, the
intersection of two source sides of capacity $\mc(\mathcal T)$ has capacity $\mc(\mathcal T)$, and there is a smallest source
side $F_{\mathcal T}$ of capacity $\mc(\mathcal T)$, contained in all others. It is the set of nodes reachable from $\mathfrak r$ after
the arcs leaving it are removed, since that set is a source side inside $F_{\mathcal T}$ whose leaving arcs leave
$F_{\mathcal T}$. All arcs leaving $F_{\mathcal T}$ are unit arcs.

Let $\mathfrak T$ be the smallest family of node sets with $\mathcal T_0\in\mathfrak T$ such that, whenever $\mathcal T\in\mathfrak T$ and
$\mc(\mathcal T)\le b$, the set $\mathcal T\cup\set{\nu_1}$ belongs to $\mathfrak T$ for every unit arc $(\nu_1,\nu_2)$ leaving $F_{\mathcal T}$.
Such a $\nu_1$ lies in $F_{\mathcal T}$, hence in every source side of capacity $\mc(\mathcal T)$, so no source side for
$\mathcal T\cup\set{\nu_1}$ has capacity $\mc(\mathcal T)$, and $\mc(\mathcal T\cup\set{\nu_1})>\mc(\mathcal T)$. Let $\mathcal O$ be the union of the
sets of arcs leaving $F_{\mathcal T}$ over the $\mathcal T\in\mathfrak T$ with $\mc(\mathcal T)\le b$. Sets reached after $j$ steps have
$\mc\ge\mc(\mathcal T_0)+j$, and every set with $\mc\le b$ contributes at most $b$ arcs and has at most $b$ successors,
which gives the bound on $\abs{\mathcal O}$.

We show by induction on $b-\mc(\mathcal T)$, for every $\mathcal T\in\mathfrak T$: for every inclusion-minimal cut $\Sigma$ for $\mathcal T$
with $\abs\Sigma\le b$ and every $e=(\nu_1,\nu_2)\in\Sigma$, either $e\in\mathcal O$ or $\nu_1$ is not reachable in $\mathcal D-\mathcal O$. If
$\mc(\mathcal T)>b$ there is no such $\Sigma$. Otherwise suppose $e\notin\mathcal O$ and $\nu_1$ is reachable in $\mathcal D-\mathcal O$. The arcs
leaving $F_{\mathcal T}$ lie in $\mathcal O$, so $\nu_1\in F_{\mathcal T}$, and since $e$ does not leave $F_{\mathcal T}$, also $\nu_2\in F_{\mathcal T}$. By
minimality of $\Sigma$, some path from $\mathfrak r$ to $\mathcal T$ meets $\Sigma$ only in $e$. Its part after $e$ runs from $\nu_2$ to
$\mathcal T$ avoiding $\Sigma$, so it leaves $F_{\mathcal T}$, the first time through a unit arc $(\nu'_1,\nu'_2)$, and
$\mathcal T':=\mathcal T\cup\set{\nu'_1}\in\mathfrak T$. The set $\Sigma$ is a cut for $\mathcal T'$, since a path from $\mathfrak r$ to $\nu'_1$ avoiding
$\Sigma$, followed by the rest of that part, would reach $\mathcal T$ avoiding $\Sigma$. It is inclusion-minimal for $\mathcal T'$,
because each proper subset fails already for $\mathcal T$. So $\mc(\mathcal T)<\mc(\mathcal T')\le b$, and the induction hypothesis
for $\mathcal T'$ contradicts the assumption on $e$. The statement for $\mathcal T_0$ is the lemma.
\end{proof}

\begin{proof}[Proof of \cref{prop:app-cut:cut}]
Fix the type of link: baselines for (a), transitions for (b). A \emph{bad pair} is a bad link of this type. By
\cref{lem:app-cut:walks}(e) applied to the final graph, whose walk digraph is a subgraph of $\Gamma^{\mathrm w}_{H'}$, it suffices to
delete objects (and vertices) so that afterwards no bad pair has both nodes present and reachable.

\emph{Step 1: access.} Choose bad pairs $\set{x_1,y_1},\dots,\set{x_t,y_t}$ with $2t$ distinct nodes, and $2t$ paths of
$\Gamma^{\mathrm w}_{H'}$ from sources to these nodes that are pairwise disjoint on object nodes, with $t$ as large as possible. Let
$X_0$ be the set of these $2t$ nodes and $\mathcal F'$ the set of leaves whose mates start the paths. By
\cref{lem:app-cut:rank}, $\rank P[\mathcal F',X_0]\ge2t-q$. Each pair is dependent modulo $\Xi$, so the columns $P_x$,
$x\in X_0$, span a space of dimension at most $t+\xi$. Hence $t\le\xi+q$.

\emph{Step 2: the network.} Let $\mathcal D$ have a root $\mathfrak r$, two nodes $x^-,x^+$ and a unit arc $x^-\to x^+$ for every
object node $x$, the states of $\Gamma^{\mathrm w}_{H'}$, and arcs of capacity $\infty$: $\mathfrak r\to x^-$ for every source $x$, $x^+\to\nu$ for
every arc $x\to\nu$ of $\Gamma^{\mathrm w}_{H'}$, and $\nu\to y^-$ for every arc $\nu\to y$. For a set $\Sigma$ of object nodes let $\Sigma^\pm$
be its set of unit arcs. Replacing each object node $x$ by $x^-x^+$ shows: $\mathcal D-\Sigma^\pm$ has a path from $\mathfrak r$ to $y^+$
if and only if $\Gamma^{\mathrm w}_{H'}$ has a path from a source to $y$ avoiding $\Sigma$, and to $y^-$ if and only if it has a path from
a source to $y$ whose nodes other than $y$ avoid $\Sigma$. So the sets of object nodes meeting all paths from sources to
a set $X$ correspond to the cuts for $X^+$, preserving inclusion-minimality. The $2t$ paths of Step 1 need $2t$
distinct unit arcs to leave any source side, and $X_0^\pm$ is a cut, so $\mc(X_0^+)=2t$. Apply
\cref{lem:app-cut:blocking} with $\mathcal T_0=X_0^+$ and $b=2t+1$; then $\abs{\mathcal O}\le(2t+1)+(2t+1)^2$. Let $O_{\mathcal O}$ be the
set of objects of the nodes $x$ with $x^-\to x^+$ in $\mathcal O$, let $O_0$ consist of $O_{\mathcal O}$ and the objects of the nodes in
$X_0$, and put $H'_1=H'-O_0$ and $\Gamma'=\Gamma^{\mathrm w}_{H'_1}$.

\emph{Step 3: domination.} Let $\mathcal K$ be the set of bad pairs whose two nodes lie in $H'_1$ and are reachable in
$\Gamma'$. For $\set{x,y}\in\mathcal K$ there is an object node $w$ of $\Gamma'$ lying on every path of $\Gamma'$ from a source to $x$
or to $y$. Indeed $x,y\notin X_0$, so by the maximality of $t$ and \cref{lem:app-cut:menger}, a set $\Sigma$ of at most
$2t+1$ object nodes meets every path of $\Gamma^{\mathrm w}_{H'}$ from a source to $X_0\cup\set{x,y}$. It contains an inclusion-minimal
set $\Sigma_0$ meeting every path to $X_0$, and $\abs{\Sigma_0}\ge2t$ by the disjoint paths, so $\abs{\Sigma\setminus\Sigma_0}\le1$. Now
$\Sigma_0^\pm$ is an inclusion-minimal cut for $X_0^+$ with at most $2t+1$ arcs; by \cref{lem:app-cut:blocking} and Step 2,
every node of $\Sigma_0$ belongs to an object in $O_{\mathcal O}$ or is not reachable in $\Gamma'$. A path of $\Gamma'$ from a source to
$x$ or $y$ is a path of $\Gamma^{\mathrm w}_{H'}$, so it meets $\Sigma$; all its nodes are reachable in $\Gamma'$, so it meets
$\Sigma\setminus\Sigma_0$. Hence $\Sigma\setminus\Sigma_0$ is a single node $w$, and $w$ lies on every such path.

For a reachable object node $w$ of $\Gamma'$ let $\Dom(w)$ be the set of reachable vertices $\nu$ of $\Gamma'$ such that every
path of $\Gamma'$ from a source to $\nu$ contains $w$; $w$ is its \emph{root}, and by (iii) below $\Dom(w)$ determines
$w$. (i) If $w'\in\Dom(w)$ then $\Dom(w')\subseteq\Dom(w)$. (ii) If
$\nu\in\Dom(w)\cap\Dom(w')$ with $w\ne w'$, then on a path from a source to $\nu$ both $w,w'$ occur, say $w$ first; any path
to $w'$ followed by the rest of this path to $\nu$ contains a path to $\nu$, which contains $w$, and $w$ is not on the
rest; so $w'\in\Dom(w)$. (iii) For $w\ne w'$, not both $w\in\Dom(w')$ and $w'\in\Dom(w)$: on a path to $w$, the node $w'$ would
occur before the end, and the initial segment up to $w'$ would have to contain $w$. (iv) If $\pi$ is a path from a source
through $w$ to a node of $\Dom(w)$, all nodes of $\pi$ after $w$ lie in $\Dom(w)$, by the argument of (ii). Consider the sets
$\Dom(w)$ containing both nodes of some pair of $\mathcal K$, and let $\Dom(w_1),\dots,\Dom(w_{k_0})$ be the inclusion-maximal
ones. If two of them met, then by (ii) and (i) one would contain the other, hence equal it, and
their roots would contradict (iii). So they are pairwise disjoint, and by the domination shown above every pair of $\mathcal K$
lies in one of them.

\emph{Step 4: selected regions.} For (a), take all $k_0$ maximal sets, and in each a pair $\set{x_i,y_i}\in\mathcal K$, where $y_i=x_i^*$.
For (b), form the bipartite graph between the maximal sets and the vertices of $H'$ in which $\Dom(w_i)$ is adjacent to
$v$ if it contains both nodes of a pair of $\mathcal K$ that is a transition at $v$. Take a maximal matching, and for each
matched set its partner $v_i$ and a pair $\set{x_i,y_i}\in\mathcal K$ at $v_i$ inside $\Dom(w_i)$. The taken sets are the
\emph{selected regions}; let $k_1$ be their number and renumber them $1,\dots,k_1$. For selected region $i$ take paths of $\Gamma'$ from
sources to $x_i$ and to $y_i$; both contain $w_i$, and their parts from $w_i$ on are paths $\pi_i$ and $\pi'_i$, the
\emph{arms}, which lie in $\Dom(w_i)$ by (iv). For (b) extend the arms by the arcs $x_i\to(v_i,-\epsilon_{x_i})$ and
$y_i\to(v_i,\epsilon_{x_i})$ (recall $\epsilon_{y_i}=-\epsilon_{x_i}$); for (a) the extended arms are the arms. Let $N_i$ be the set of
vertices of $\Gamma'$ on the extended arms of selected region $i$, and $X_i$ the set of vertices $v$ of $H'$ with a state in $N_i$.

For (b), no state of $v_i$ lies on an arm of a selected region $j\ne i$. Indeed, if the last vertex $\nu$ of an extended arm of
$i$ lay on an arm of $j$, then $\nu\in\Dom(w_j)$; but $w_i\notin\Dom(w_j)$, so some path reaches $w_i$ avoiding $w_j$, and
continuing along the arm of $i$ (inside $\Dom(w_i)$) and its last arc reaches $\nu$ avoiding $w_j$. Since the $v_i$ are
distinct, $v_i\notin X_j$ for $j\ne i$.

\emph{Step 5: an unbalanced cycle per selected region.} The extended arms of selected region $i$ form a walk in the underlying undirected
graph of $\Gamma'$ from the end of one extended arm, through $w_i$, to the end of the other. These ends are mates: $x_i$
and $x_i^*$ in (a), $(v_i,-\epsilon_{x_i})$ and $(v_i,\epsilon_{x_i})$ in (b). By \cref{lem:app-cut:closed}(c), $H'_1[X_i]$ contains
an unbalanced cycle.

\emph{Step 6: few contacts.} Join selected regions $i\ne j$ if $X_i\cap X_j\ne\emptyset$. We show that any $k_1'$ selected regions span at most
$3k_1'$ such edges. Let $v\in X_i\cap X_j$. In (a) the arms are not extended. In (b), the states of $v$ in $N_i$ and in $N_j$ lie on (unextended) arms, since a
state of $v$ appended to an arm of $i$ forces $v=v_i\notin X_j$. As the arms of $i$ and of $j$ lie in disjoint sets, the
two states differ: some state $\nu$ of $v$ lies on an arm $\pi$ of $j$ and $\nu^*$ on an arm of $i$. We then say that $i$
\emph{touches} $\pi$ at $\nu$. Call the ordered pair $(i,j)$ \emph{charged} if $w_i^*\in N_j$. The object node $w_i^*$ lies in
at most one of the disjoint sets $\Dom(w_l)$, and the object nodes of $N_j$ lie in $\Dom(w_j)$, so each $i$ is the first
entry of at most one charged pair. Hence at most $k_1'$ edges have a charged orientation. Assign every other edge
$\set{i,j}$ to an arm of $j$ that $i$ touches. We claim that each arm $\pi$ of $j$ is touched by at most one selected region $i$
with $(i,j)$ uncharged; this bounds the remaining edges by $2k_1'$.

Suppose $i\ne l$ both touch $\pi$ and $(i,j)$, $(l,j)$ are uncharged. Let $\nu_1$ and $\nu_2$ be the first nodes of $\pi$ at which
$i$, respectively $l$, touches it. They differ, since $\nu_1^*$ cannot lie on arms of both $i$ and $l$; by symmetry
$\nu_1$ precedes $\nu_2$. Consider: a path from a source to $w_l$ avoiding $w_i$, which exists since $w_l\notin\Dom(w_i)$; the
arm of $l$ from $w_l$ to $\nu_2^*$; the mate-reversal of the segment of $\pi$ from $\nu_1$ to $\nu_2$, which runs from $\nu_2^*$ to
$\nu_1^*$; and the arm of $i$ from $\nu_1^*$ to its end. The second part lies in $\Dom(w_l)$, which does not contain $w_i$; the
third consists of mates of vertices in $N_j$, and $w_i^*\notin N_j$; the fourth is the part from $\nu_1^*$ on of a path that starts at $w_i$, and $\nu_1^*\ne w_i$ since
$\nu_1\in N_j$ and $w_i^*\notin N_j$. So this walk reaches the end of an arm of $i$, a vertex of $\Dom(w_i)$, avoiding $w_i$, a
contradiction.

Hence every set of $k_1'$ selected regions contains one joined to at most six others. Repeatedly choosing such a selected region and
discarding it with its neighbors gives at least $k_1/7$ pairwise unjoined selected regions. Their unbalanced cycles from Step 5
lie in the pairwise disjoint sets $X_i$, so $k_1/7\le q$ and $k_1\le7q$.

\emph{Step 7: the deletion.} Let $O$ consist of $O_0$ and the objects of the roots $w_i$ of all selected regions. Then
$\abs O\le(2t+1)+(2t+1)^2+2t+7q=4t^2+8t+2+7q\le c_{\mathrm{lk}}(\xi,q)$. For (b) let $X=\set{v_1,\dots,v_{k_1}}$. Let $H''=H'-O$ in
(a) and $H''=H'-O-X$ in (b), so that $\Gamma^{\mathrm w}_{H''}$ is a subgraph of $\Gamma'$ without the nodes of the roots. Suppose a bad
pair has both nodes present and reachable in $\Gamma^{\mathrm w}_{H''}$. They are reachable in $\Gamma'$, so the pair lies in $\mathcal K$ and
in some maximal set $\Dom(w_i)$. In (a) every maximal set is a selected region, and paths of $\Gamma^{\mathrm w}_{H''}$ avoid $w_i$, so the
pair is not reachable. In (b) the set is adjacent to the vertex $v$ of the pair, so by maximality of the matching either
the set is a selected region, which is excluded as in (a), or $v=v_j$ for some $j$, and then both nodes, ends at $v\in X$, are
deleted. By the first paragraph of the proof, this proves (a) and (b).
\end{proof}

\subsection{Variations of the matrices}\label{sec:app-cut:variation}

Fix $H^\circ$, $\psi$, $\omega$ and $S$ as in \cref{prop:app-cut:difference}. For a graph $H''$ obtained from $H^\circ$ by
deleting objects let $Y(H'')=\Psi_1(H'')-S\Psi_\psi(H'')S$, with $S$ restricted to the leaves of $H''$. By
\cref{lem:app-cut:delete}, $\zeta_O(Y(H''))$ is $Y(H''-O)$ padded by zeros, so $\rank Y(H''-O)\le\rank Y(H'')$, since a
vanishing minor stays zero under $\zeta_O$. Put $b_0=c_{\mathrm{lk}}(4c+2,q)$.

\begin{lemma}[A rank-stable graph]\label{lem:app-cut:stable}
There is a set $O_1$ of at most $4c\,b_0$ objects of $H^\circ$ such that $H^\natural=H^\circ-O_1$ satisfies
$\rank Y(H^\natural-O)=\rank Y(H^\natural)$ for every set $O$ of at most $b_0$ objects of $H^\natural$.
\end{lemma}

\begin{proof}
Starting from $H^\circ$, delete a set of at most $b_0$ objects whenever this lowers the rank of $Y$. The rank starts at
most $4c$ and drops each time, so this stops after at most $4c$ deletions.
\end{proof}

From now on, $\F=\F_{H^\natural}$, and $T_\chi$, $\mathcal N$, $\mathcal F$, $\Psi_\chi$ belong to $H^\natural$; $Y=Y(H^\natural)$ has rank
$r_Y\le4c$, and $H^\natural$ has at most $q$ vertex-disjoint unbalanced cycles. Put
\[
  P=T_1^{-1}[\mathcal F,\mathcal N],\qquad Q=S\,T_\psi^{-1}[\mathcal F,\mathcal N],
\]
with columns $P_x,Q_x$ at the nodes $x$. For a field $\F'\supseteq\F$, a bar denotes the image in $\F'^{\mathcal F}/\operatorname{im}Y$.
For an object $o$ with baseline $(x,x^*)$ put $P_o=(P_x,P_{x^*})$ and $Q_o=(Q_x,Q_{x^*})$, which are $\mathcal F\times2$
matrices. For $a_1,a_2\in\F'^{\mathcal F}$ let $a_1\wedge a_2=a_1a_2\T-a_2a_1\T$, and for $\mathcal F\times\mathcal F$ matrices write $M\equiv M'$ if
$\vartheta\T(M-M')\vartheta'=0$ for all $\vartheta,\vartheta'\in\ker Y$ (over $\F'$). These definitions, and \cref{lem:app-cut:wedge,lem:app-cut:variation,lem:app-cut:theta} below, apply
verbatim to every graph obtained from $H^\circ$ by deleting objects, with its own matrices; we state them for
$H^\natural$.

\begin{lemma}[Wedges modulo the image]\label{lem:app-cut:wedge}
Let $\F'\supseteq\F$ be a field and $a_1,a_2,a_3,a_4\in\F'^{\mathcal F}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Whether $a_1\wedge a_2\equiv a_3\wedge a_4$ depends only on $\bar a_1,\dots,\bar a_4$, and $\equiv$ is compatible with
bilinear expansion in the factors.
\item $a_1\wedge a_2\equiv0$ if and only if $\bar a_1,\bar a_2$ are linearly dependent.
\item If $a_1\wedge a_2\equiv a_3\wedge a_4$ and $\bar a_1,\bar a_2$ are independent, then $(\bar a_3,\bar a_4)=(\bar a_1,\bar a_2)B_o$ for a
$2\times2$ matrix $B_o$ with $\det B_o=1$.
\end{enumerate}
Linear dependence of vectors of $\F^{\mathcal F}$ modulo $\operatorname{im}Y$ is the same over $\F$ and over $\F'$.
\end{lemma}

\begin{proof}
Since $Y\T=-Y$, every $\vartheta\in\ker Y$ satisfies $\vartheta\T Y=0$, so the pairing $\langle\vartheta,\bar a\rangle=\vartheta\T a$ of $\ker Y$ with
$\F'^{\mathcal F}/\operatorname{im}Y$ is well defined. It is nondegenerate: both spaces have dimension $\abs{\mathcal F}-r_Y$, and a vector
orthogonal to $\ker Y$ lies in the row space of $Y$, which is $\operatorname{im}Y$. Now
$\vartheta\T(a_1\wedge a_2)\vartheta'=\langle\vartheta,\bar a_1\rangle\langle\vartheta',\bar a_2\rangle-\langle\vartheta,\bar a_2\rangle\langle\vartheta',\bar a_1\rangle$, which gives (a). For (b),
if $\bar a_1,\bar a_2$ are independent, take $\vartheta,\vartheta'$ dual to them; the value is $1$. If they are dependent,
say $\bar a_2=\alpha\bar a_1$ or $\bar a_1=0$, the displayed expression vanishes for all $\vartheta,\vartheta'$. For (c), $a_3\wedge a_4\not\equiv0$, so
$\bar a_3,\bar a_4$ are independent by (b). If $\vartheta$ annihilates $\bar a_1$ and $\bar a_2$, then $\langle\vartheta,\bar a_3\rangle\langle\vartheta',\bar a_4\rangle
-\langle\vartheta,\bar a_4\rangle\langle\vartheta',\bar a_3\rangle=0$ for all $\vartheta'$, and choosing $\vartheta'$ dual to $\bar a_3,\bar a_4$ shows that $\vartheta$
annihilates $\bar a_3$ and $\bar a_4$. By nondegeneracy, $\bar a_3,\bar a_4$ lie in the span of $\bar a_1,\bar a_2$, so
$(\bar a_3,\bar a_4)=(\bar a_1,\bar a_2)B_o$; by (a), $a_3\wedge a_4\equiv\det(B_o)\,a_1\wedge a_2$, and (b) gives $\det B_o=1$. The last
sentence holds since ranks of matrices over $\F$ do not change under field extension.
\end{proof}

\begin{lemma}[Variation identity]\label{lem:app-cut:variation}
Let $\F'\supseteq\F$ be a field and $\partial$ a derivation of $\F'$ vanishing on $\mathbb C$, applied entrywise to matrices.
If $\partial T_1=a_1\wedge a_2$ and $\partial T_\psi=a'_1\wedge a'_2$ with $a_1,a_2,a'_1,a'_2\in\F'^{\mathcal N}$, then
\begin{equation}\label{eq:app-cut:variation}
  (Pa_1)\wedge(Pa_2)\equiv(Qa'_1)\wedge(Qa'_2).
\end{equation}
In particular $P_x\wedge P_y\equiv\psi(\gamma(xy))\,Q_x\wedge Q_y$ for every link $(x,y)$.
\end{lemma}

\begin{proof}
From $T\,T^{-1}=\Id$ we get $\partial(T^{-1})=-T^{-1}(\partial T)T^{-1}$. Since $T_1^{-1}$ is skew-symmetric,
$a_2\T T_1^{-1}\iota=-(Pa_2)\T$, so $\partial\Psi_1=-\iota\T T_1^{-1}(a_1a_2\T-a_2a_1\T)T_1^{-1}\iota=(Pa_1)\wedge(Pa_2)$; as $S$ is a constant
diagonal matrix, likewise $\partial(S\Psi_\psi S)=(Qa'_1)\wedge(Qa'_2)$. So $\partial Y$ is the difference of the two sides of
\eqref{eq:app-cut:variation}. Let $Y[I_0,I'_0]$ be an invertible $r_Y\times r_Y$ submatrix. The columns $I'_0$ of $Y$ are
independent, hence a basis of $\operatorname{im}Y$, so $Y$ is $Y[\mathcal F,I'_0]$ times a matrix with rows $I'_0$;
restricting to the rows $I_0$ shows that this matrix is $Y[I_0,I'_0]^{-1}Y[I_0,\mathcal F]$. Differentiating $Y=Y[\mathcal F,I'_0]\,Y[I_0,I'_0]^{-1}\,Y[I_0,\mathcal F]$, every term of $\partial Y$ has the
factor $Y[\mathcal F,I'_0]$ on the left or $Y[I_0,\mathcal F]$ on the right, and $\vartheta\T Y=0$, $Y\vartheta'=0$ for $\vartheta,\vartheta'\in\ker Y$; so
$\partial Y\equiv0$. For a link $(x,y)$ and $\partial=\partial/\partial z_{xy}$ on $\F$, $\partial T_1=e_x\wedge e_y$ and
$\partial T_\psi=(\psi(\gamma(xy))e_x)\wedge e_y$.
\end{proof}

Call an object $o$ \emph{independent} if $\bar P_x,\bar P_{x^*}$ are linearly independent, and for a field $\F'\supseteq\F$
let $\mathcal P_o$ be the plane they span over $\F'$; by \cref{lem:app-cut:wedge} independence does not depend on $\F'$.

\begin{lemma}[The matrix of an object]\label{lem:app-cut:theta}
Let $o$ be an independent object.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is a unique $2\times2$ matrix $\Theta_o$ over $\F$ such that $Q_o-P_o\Theta_o$ has its columns in $\operatorname{im}Y$; it
has determinant $1$, and we write $Q_o=P_o\Theta_o+Y\Upsilon_o$ with an $\mathcal F\times2$ matrix $\Upsilon_o$ over $\F$.
\item For $\F'$, $\partial$, $a_1,a_2,a'_1,a'_2$ as in \cref{lem:app-cut:variation}, the columns of $\bar P_o\,\partial\Theta_o$ lie in
\[
  \mathcal P_o\cap\operatorname{span}\set{\overline{Pa_1},\overline{Pa_2},\overline{Qa'_1},\overline{Qa'_2}}.
\]
\item If $\mathcal I$ is a family of independent objects whose $2\abs{\mathcal I}$ vectors $\bar P_x$ \textup{(}$x$ a node of an object
in $\mathcal I$\textup{)} are linearly independent, then for $\F'$ and $\partial$ as in \textup{(b)}, $\partial\Theta_o\ne0$ for at most four $o\in\mathcal I$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The baseline has label $0$, so \cref{lem:app-cut:variation} gives $P_x\wedge P_{x^*}\equiv Q_x\wedge Q_{x^*}$, and
\cref{lem:app-cut:wedge}(c) gives $\Theta_o$; it is unique since $\bar P_x,\bar P_{x^*}$ are independent. (b) Applying $\partial$ to
$Q_o=P_o\Theta_o+Y\Upsilon_o$ gives $P_o\,\partial\Theta_o=\partial Q_o-(\partial P_o)\Theta_o-(\partial Y)\Upsilon_o-Y\,\partial\Upsilon_o$. From
$\partial(T^{-1})=-T^{-1}(\partial T)T^{-1}$, the columns of $\partial P$ lie in $\operatorname{span}\set{Pa_1,Pa_2}$ and those of $\partial Q$ in
$\operatorname{span}\set{Qa'_1,Qa'_2}$; the columns of $\partial Y=(Pa_1)\wedge(Pa_2)-(Qa'_1)\wedge(Qa'_2)$ lie in the span of all four.
Projecting modulo $\operatorname{im}Y$ removes the last term. (c) The planes $\mathcal P_o$, $o\in\mathcal I$, form a direct sum. If
$\partial\Theta_o\ne0$ then $\bar P_o\,\partial\Theta_o\ne0$, so $\mathcal P_o$ meets the span of four vectors in a nonzero vector; nonzero
vectors from different summands of a direct sum are independent, so this happens for at most four $o$.
\end{proof}

Call an independent object $o$ \emph{mixed} if $\Theta_o$ is not diagonal. Let $X_o$ be the set of vertices $v$ such
that $\Theta_o$ involves $z_{xy}$ for some transition $(x,y)$ at $v$, and put $\Xi_o=\operatorname{im}Y+\operatorname{im}P_o$.

\begin{lemma}[Where the matrix of an object varies]\label{lem:app-cut:vertexsets}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $\mathcal I$ is as in \cref{lem:app-cut:theta}(c), every vertex lies in at most four sets $X_o$, $o\in\mathcal I$.
\item If $v\in X_o$, then $P_x,P_y$ are linearly dependent modulo $\Xi_o$ for every transition $\set{x,y}$ at $v$.
\item If $o$ is mixed, then $H^\natural[X_o]$ contains an unbalanced cycle.
\end{enumerate}
\end{lemma}

\begin{proof}
Fix a vertex $v$, let $x$ range over the ends of sign $1$ and $y$ over the ends of sign $-1$ at $v$, and let
$\F'=\F(\varsigma_x,\varsigma'_y)$ with new indeterminates. Let $\partial_v=\sum_{(x,y)}\varsigma_x\varsigma'_y\,\partial/\partial z_{xy}$, the sum over
the transitions at $v$; it is a derivation of $\F'$ vanishing on $\mathbb C$ and on the new indeterminates. Since
$\psi(\gamma(x)+\gamma(y))=\psi(\gamma(x))\psi(\gamma(y))$,
\begin{gather*}
  \partial_vT_1=a_1\wedge a_2,\qquad \partial_vT_\psi=a'_1\wedge a'_2,\qquad\text{where}\\
  a_1=\sum_x\varsigma_xe_x,\quad a_2=\sum_y\varsigma'_ye_y,\quad a'_1=\sum_x\psi(\gamma(x))\varsigma_xe_x,\quad a'_2=\sum_y\psi(\gamma(y))\varsigma'_ye_y.
\end{gather*}
The monomials $\varsigma_x\varsigma'_y$ are linearly independent over $\F$, so $\partial_v\Theta_o\ne0$ if and only if $v\in X_o$.

(a) The hypothesis of \cref{lem:app-cut:theta}(c) holds over $\F'$ (\cref{lem:app-cut:wedge}), so at most four $o\in\mathcal I$
have $\partial_v\Theta_o\ne0$.

(b) Suppose some transition $\set{x_0,y_0}$ at $v$ has $P_{x_0},P_{y_0}$ independent modulo $\Xi_o$. Then $Pa_1,Pa_2$ are
independent modulo $\Xi_o$: a dependence means that all maximal minors of a matrix polynomial in the new indeterminates
vanish, and this persists when $\varsigma_{x_0}=\varsigma'_{y_0}=1$ and the other new indeterminates are $0$. So $\overline{Pa_1},\overline{Pa_2}$
span a plane meeting $\mathcal P_o$ only in $0$. By \cref{lem:app-cut:variation}, $(Pa_1)\wedge(Pa_2)\equiv(Qa'_1)\wedge(Qa'_2)$, so
$\overline{Qa'_1},\overline{Qa'_2}$ lie in that plane (\cref{lem:app-cut:wedge}(c)). By \cref{lem:app-cut:theta}(b), the columns of
$\bar P_o\,\partial_v\Theta_o$ lie in $\mathcal P_o\cap\operatorname{span}\set{\overline{Pa_1},\overline{Pa_2}}=0$, so $\partial_v\Theta_o=0$ and $v\notin X_o$.

(c) Suppose $H^\natural[X_o]$ has no unbalanced cycle, and take $\sigma_0$ from \cref{lem:app-cut:closed}(b). Give every
end $x$ at a vertex of $X_o$ the color $\epsilon_x\sigma_0(v_x)\in\set{1,-1}$. The two ends of a transition at such a vertex
get opposite colors, and so do the two ends of an edge with both ends in $X_o$, since
$\epsilon_x\epsilon_{x^*}\sigma_0(v_x)\sigma_0(v_{x^*})=\epsilon_x\epsilon_{x^*}\sigma(o(x))=-1$. Color the remaining nodes so that the two nodes of
every object get opposite colors. Let $\Pi_0$ be the diagonal $\mathcal N\times\mathcal N$ matrix with entry $2$ at nodes of color
$1$ and $1/2$ at nodes of color $-1$, and let $\alpha$ be the automorphism of $\F$ over $\mathbb C$ with
$\alpha(z_{xy})=\Pi_0[x,x]\Pi_0[y,y]z_{xy}$ for every link $(x,y)$. Then $\alpha(T_\chi)=\Pi_0T_\chi\Pi_0$ for every $\chi$, and $\alpha$
fixes the indeterminates of all baselines and of all transitions at vertices of $X_o$. By \cref{lem:app-cut:rational}(a),
$\Theta_o$ is a rational function in these indeterminates, so $\alpha(\Theta_o)=\Theta_o$. With $\Pi_{\mathcal F}=\Pi_0[\mathcal F,\mathcal F]$ and $\Pi_o$
the restriction of $\Pi_0$ to the two nodes of $o$, we get $\alpha(P_o)=\Pi_{\mathcal F}^{-1}P_o\Pi_o^{-1}$,
$\alpha(Q_o)=\Pi_{\mathcal F}^{-1}Q_o\Pi_o^{-1}$ and $\alpha(Y)=\Pi_{\mathcal F}^{-1}Y\Pi_{\mathcal F}^{-1}$, since diagonal matrices commute. Applying
$\alpha$ to $Q_o=P_o\Theta_o+Y\Upsilon_o$ and multiplying by $\Pi_{\mathcal F}$ on the left and $\Pi_o$ on the right gives
$Q_o=P_o\,\Pi_o^{-1}\Theta_o\Pi_o+Y\,\Pi_{\mathcal F}^{-1}\alpha(\Upsilon_o)\Pi_o$. By uniqueness, $\Theta_o=\Pi_o^{-1}\Theta_o\Pi_o$. As $\Pi_o$ is
$\operatorname{diag}(2,1/2)$ or $\operatorname{diag}(1/2,2)$, this conjugation multiplies the off-diagonal entries by $4$ and by $1/4$, so they vanish
and $o$ is not mixed.
\end{proof}

\subsection{Few mixed objects}\label{sec:app-cut:few}

\begin{lemma}[Few mixed objects]\label{lem:app-cut:few}
Let $\mathcal I$ be a family of mixed objects of $H^\natural$ whose $2\abs{\mathcal I}$ vectors $\bar P_x$ are linearly
independent. Then $\abs{\mathcal I}\le q(21b_0+1)$.
\end{lemma}

\begin{proof}
Fix $i\in\mathcal I$. \Cref{prop:app-cut:cut}(a), applied to $H^\natural$ and $\Xi_i$, of dimension at most $r_Y+2\le4c+2$, gives a
set $O_i$ of at most $b_0$ objects such that no port walk of $H'=H^\natural-O_i$ traverses an object whose two columns of
$P$ are dependent modulo $\Xi_i$.

\emph{No port walk of $H'$ visits $X_i$.} Let $x$ be an end at $v\in X_i$. Column $x$ of $PT_1=\iota\T$ is zero,
since $x$ is not a leaf, so $\sum_yP_yT_1[y,x]=0$. The nonzero entries $T_1[y,x]$ are at $y=x^*$, where it is $\pm$ the indeterminate
of the baseline, and at the ends $y$ forming transitions with $x$. So $P_{x^*}$ is a combination of these $P_y$,
each dependent with $P_x$ modulo $\Xi_i$ by \cref{lem:app-cut:vertexsets}(b). If $P_x\in\Xi_i$, then $P_x,P_{x^*}$ are dependent
modulo $\Xi_i$; otherwise each such $P_y$, and therefore $P_{x^*}$, is congruent modulo $\Xi_i$ to a multiple of $P_x$. A
port walk visiting $v$ traverses the object of some end at $v$, so no port walk of $H'$ visits $v$.

Let $\zeta=\zeta_{O_i}$. By \cref{lem:app-cut:stable}, $\zeta(Y)$ has rank $r_Y$. By \cref{lem:app-cut:delete}, $\zeta(Y)$ is
the matrix of $H'$ padded by zeros, and the columns of $\zeta(P)$ and $\zeta(Q)$ at nodes of $H'$ are those of $H'$, padded
by zeros; only these columns are used below. We show that all $j\in\mathcal I$ outside a set of at most $21b_0$
indices satisfy $X_j\cap X_i=\emptyset$.

\emph{First exclusion.} Exclude $j\in O_i$ and every $j$ such that $X_j$ contains a vertex at which an object of $O_i$
has an end. There are at most $2b_0$ such vertices, each in at most four sets $X_j$ (\cref{lem:app-cut:vertexsets}(a)),
so at most $9b_0$ indices are excluded. For the others, $\Theta_j$ involves no indeterminate of $\mathcal A_{O_i}$, so
$\zeta(\Theta_j)=\Theta_j$ (\cref{lem:app-cut:rational}(a)).

\emph{Second exclusion.} Exclude every $j$ whose two columns $\zeta(P_x),\zeta(P_{x^*})$ are dependent modulo
$\operatorname{im}\zeta(Y)$. The matrix $\zeta(T_\chi)-T_\chi$ is supported on the rows and columns of the at most $2b_0$ nodes of
objects of $O_i$, so its rank is at most $4b_0$, and so is that of
$\zeta(T_\chi)^{-1}-T_\chi^{-1}=\zeta(T_\chi)^{-1}(T_\chi-\zeta(T_\chi))T_\chi^{-1}$. Hence $\zeta(P)-P$ has rank at most $4b_0$ and $\zeta(Y)-Y$
rank at most $8b_0$. The matrix $(Y\mid P_o:o\in\mathcal I)$ has rank $r_Y+2\abs{\mathcal I}$, so $(\zeta(Y)\mid\zeta(P_o):o\in\mathcal I)$ has
rank at least $r_Y+2\abs{\mathcal I}-12b_0$. As $\zeta(Y)$ has rank $r_Y$ and the columns of each excluded $j$ add at most one to the
rank modulo $\operatorname{im}\zeta(Y)$, at most $12b_0$ indices are excluded.

\emph{The remaining indices.} Let $j$ survive both exclusions, and choose columns $I'_0$ of $\zeta(Y)$ forming a basis of its
image. The matrix $(\zeta(Y)[\mathcal F,I'_0]\mid\zeta(P_j))$ has full column rank $r_Y+2$, so it has a nonzero maximal minor with
some row set $I_0$. The same minor of $Y_j^+=(Y[\mathcal F,I'_0]\mid P_j)$ is nonzero, so the columns of $Y[\mathcal F,I'_0]$ form a basis
of $\operatorname{im}Y$ and $Y_j^+[I_0,\cdot]$ is invertible. Then $Q_j=P_j\Theta_j+Y[\mathcal F,I'_0]\,\Upsilon'_j$, where $\Upsilon'_j$ and $\Theta_j$ are
the two blocks of rows of $Y_j^+[I_0,\cdot]^{-1}Q_j[I_0,\cdot]$; its entries lie in $\mathfrak O_{\mathcal A_{O_i}}$ because
$\zeta(\det Y_j^+[I_0,\cdot])\ne0$. Applying $\zeta$ gives $\zeta(Q_j)=\zeta(P_j)\Theta_j+\zeta(Y)[\mathcal F,I'_0]\,\zeta(\Upsilon'_j)$. So $\Theta_j$ is
also the matrix of $j$ in $H'$, by the uniqueness in \cref{lem:app-cut:theta}(a) for $H'$.

In $H'$ this matrix is obtained from the entries of $\zeta(Y)$, $\zeta(P_j)$ and $\zeta(Q_j)$ by field operations. By
\cref{lem:app-cut:expansion} for $H'$, an entry of $\zeta(Y)$ at $(f,f')$ involves only transitions at which some
directed walk from $f^*$ to $f'$ turns, and such a walk is a port walk of $H'$ (\cref{lem:app-cut:walks}(c)). An entry of
$\zeta(P_j)$ or $\zeta(Q_j)$ involves only transitions at which some directed walk from a source to a node of $j$ turns. Both
nodes of $j$ are reachable in $\Gamma^{\mathrm w}_{H'}$, since the column of an unreachable node is zero by the same lemma, against
independence; so by \cref{lem:app-cut:walks}(e) every such walk is part of a port walk of $H'$. Port walks of $H'$ do not
visit $X_i$, so by \cref{lem:app-cut:rational} neither these entries nor $\Theta_j$ involve a transition of $H'$ at a vertex
of $X_i$. The entries of $\Theta_j$ lie in $\F_{H'}$, so $\Theta_j$ involves no transition at a vertex of $X_i$, and
$X_i\cap X_j=\emptyset$.

So every $X_i$ meets at most $21b_0$ sets $X_j$ with $j\ne i$. Choosing greedily, some $\abs{\mathcal I}/(21b_0+1)$ of the sets
are pairwise disjoint, and by \cref{lem:app-cut:vertexsets}(c) each contains an unbalanced cycle of $H^\natural$. Hence
$\abs{\mathcal I}/(21b_0+1)\le q$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:cycles:cut}}{the cut theorem}}\label{sec:app-cut:proof}

Let $\rho$ be the missing label, and take $X_1$, $H^\circ$, $\psi$, $\omega$, $S$ from \cref{prop:app-cut:difference}, then
$O_1$ and $H^\natural$ from \cref{lem:app-cut:stable}. Let $\mathcal I$ be an inclusion-maximal family as in \cref{lem:app-cut:few},
and put $\Xi=\operatorname{im}Y+\sum_{o\in\mathcal I}\operatorname{im}P_o$, of dimension at most $\xi_1=4c+2q(21b_0+1)$. \Cref{prop:app-cut:cut}
for $H^\natural$ and $\Xi$ gives a set $O_a$ of at most $c_{\mathrm{lk}}(\xi_1,q)$ objects for baselines, and a set $O_b$ of at most
$c_{\mathrm{lk}}(\xi_1,q)$ objects and a set $X_b$ of at most $7q$ vertices for transitions. Let $H^{\mathrm f}=H^\natural-O_a-O_b-X_b$; its
port walks are port walks of $H^\natural-O_a$ and of $H^\natural-O_b-X_b$.

\emph{Scalars on surviving objects.} Let $o$ be an object traversed by a port walk of $H^{\mathrm f}$, with nodes $x,x^*$.
Its baseline is not bad, so $P_x,P_{x^*}$ are independent modulo $\Xi$; in particular $o$ is independent and $o\notin\mathcal I$. If
$o$ were mixed, $\mathcal I\cup\set o$ would satisfy the hypothesis of \cref{lem:app-cut:few}, contradicting maximality. So
$\Theta_o=\operatorname{diag}(\eta_x,\eta_{x^*})$ with $\eta_x\eta_{x^*}=1$, that is, $\bar Q_x=\eta_x\bar P_x$ and $\bar Q_{x^*}=\eta_{x^*}\bar P_{x^*}$. If $o$
is a port with end $x$ and leaf $f$, column $f$ of $PT_1=\iota\T$ and of $QT_\psi=S\iota\T$ gives $P_xT_1[x,f]=e_f$ and
$Q_xT_\psi[x,f]=S[f,f]e_f$, because the baseline is the only link at $f$. As $T_\psi[x,f]=T_1[x,f]$, we get $Q_x=S[f,f]P_x$
and $\eta_x=S[f,f]$, which is $\omega$ for a port in $A$ and $\omega^{-1}$ for a port in $B$.

\emph{Transitions on surviving walks.} Let a port walk of $H^{\mathrm f}$ turn at a transition $(x,y)$. The
transition is not bad, so $\bar P_x,\bar P_y$ are independent and $P_x\wedge P_y\not\equiv0$ (\cref{lem:app-cut:wedge}(b)). Both
objects are traversed by the walk, so by \cref{lem:app-cut:variation} (for either orientation of the transition) and
\cref{lem:app-cut:wedge}(a), $P_x\wedge P_y\equiv\psi(\gamma(xy))Q_x\wedge Q_y\equiv\psi(\gamma(xy))\eta_x\eta_y\,P_x\wedge P_y$. Hence
$\psi(\gamma(xy))\eta_x\eta_y=1$.

\emph{Walks and collections.} Let a port walk of $H^{\mathrm f}$ have data $o_i$, $x_i$, $y_i$ as in
\cref{sec:app-cut:setting}. Multiplying the identities for its turns $\set{x_i,y_i}$, $0\le i\le \ell$, gives
\[
  \psi\Bigl(\sum_{i=0}^\ell\bigl(\gamma(x_i)+\gamma(y_i)\bigr)\Bigr)\,\eta_{x_0}\Bigl(\prod_{i=1}^\ell\eta_{y_{i-1}}\eta_{x_i}\Bigr)\eta_{y_\ell}=1.
\]
For $1\le i\le \ell$, the nodes $y_{i-1}$ and $x_i$ are the two nodes of $o_i$, so $\gamma(y_{i-1})+\gamma(x_i)=\gamma(o_i)$ and
$\eta_{y_{i-1}}\eta_{x_i}=1$; also $\gamma(x_0)=\gamma(o_0)$ and $\gamma(y_\ell)=\gamma(o_{\ell+1})$. So the label $\gamma_0$ of the walk satisfies
$\psi(\gamma_0)=(\eta_{x_0}\eta_{y_\ell})^{-1}$, where $\eta_{x_0},\eta_{y_\ell}\in\set{\omega,\omega^{-1}}$ are the values for its two port
occurrences. In a balanced collection, as many port occurrences give $\omega$ as give $\omega^{-1}$, so the product of these
factors over its walks is $1$. Hence $\psi$ is $1$ at the label of every balanced collection of port walks of $H^{\mathrm f}$,
which therefore lies in the proper subgroup $\ker\psi$ of $G$.

\emph{The deletion.} Let $X_2$ consist of $X_b$ and, for every object in $O_1\cup O_a\cup O_b$, one vertex at which it has an
end, and put $X=X_1\cup X_2$. Then
\[
  \abs X\le(10c+10+q)+4c\,b_0+2c_{\mathrm{lk}}(\xi_1,q)+7q,
\]
with $c=4\abs G^2$, $b_0=c_{\mathrm{lk}}(4c+2,q)$ and $\xi_1=4c+2q(21b_0+1)$, a bound in terms of $q$ and $\abs G$ only. A balanced collection of
port walks of $H-X$ is, by \cref{prop:app-cut:difference}(i), a balanced collection of port walks of $H^\circ-X_2$. These
walks avoid every object of $O_1\cup O_a\cup O_b$ and every vertex of $X_b$, so they are port walks of $H^{\mathrm f}$, and
their total label lies in $\ker\psi$. \qed

\section{The zero-label fence and the return network}\label{app:fence}
\providecommand{\Forb}{\mathrm{Fb}}

This appendix builds, inside the double cover of a signed graph, a fence all of whose arcs have label zero together
with a box of it at which every nontrivial character detects the label of an exterior walk from an output to an
input, or the sum of the labels of an exterior walk between outputs and one between inputs. It proves
\cref{lem:app-fence:wall,lem:app-fence:return,lem:app-fence:anchored}, which the proof of
\cref{thm:cycles:words}\textup{(i)} uses. \Cref{lem:app-fence:wall} turns a rooted wall into such a fence,
\cref{lem:app-fence:return} cuts the fence at a box, and \cref{lem:app-fence:anchored} obtains the fence, or a
rooted wall, from a fence whose column ends reach the generating component. All assertions are about finite existence;
no running time is claimed.

\subsection{Setting and terms}\label{sec:app-fence:setting}

\paragraph{The setting.} Throughout this appendix we fix an integer $b\ge0$ and a finite abelian group $G$ with
$\abs{G}\ge2$, and we put
\begin{equation}\label{eq:app-fence:constants}
\begin{gathered}
  j_*=2(\abs{G}-1),\qquad m=10(b+2),\qquad c_L=100(m+j_*+2),\qquad T=\abs{G}(\abs{G}-1)+2,\\
  M=100000\,(\abs{G}+1)(m+2)^2,\qquad P=10\abs{G}(T+1)(M+1),\\
  c_N=10TM+10,\qquad s=P+2m+3.
\end{gathered}
\end{equation}
Let $H$ be a signed graph with labels $\gamma_e\in G$ (\cref{sec:cycles}), and let $\Gamma_H$ be its double cover, whose
arcs carry the labels of their edges. For a set $X$ of vertices of $H$, $\Gamma_H-X$ is the double cover with both
states of every vertex of $X$ deleted; a state, walk or subgraph \emph{survives} $X$ if it uses no state of a vertex
of $X$. A \emph{generating family with budget $\varrho$} assigns to every set $X$ of at most $\varrho$ vertices a strong
component $\Omega_X$ of $\Gamma_H-X$ with $\Omega_X^*=\Omega_X$ whose cycle labels generate $G$. Communication is mutual
reachability in the digraph named; for a state $x$ of $\Gamma_H-X$, \emph{$x$ communicates with $\Omega_X$} means that $x$ and
the states of $\Omega_X$ communicate in $\Gamma_H-X$. Since $\Omega_X^*=\Omega_X$ and taking mates reverses walks, $x$ communicates
with $\Omega_X$ if and only if $x^*$ does.

A \emph{character} is a homomorphism $\chi\colon G\to\R/\Z$, as in \cref{app:cut}; it \emph{detects} an element
$z\in G$ if $\chi(z)\ne0$. Through $t\mapsto e^{2\pi\mathrm it}$ these are the characters of \cref{lem:app-cut:characters},
so $G$ has $\abs G$ of them, and there are at most $\abs{G}(\abs{G}-1)$ pairs $(\chi,\zeta)$ of a nontrivial character
$\chi$ and an element $\zeta$ of its image. Walk labels add along the walk, counting every traversal; the mate of a walk has the same label, since
both arcs of an edge carry its label.

\paragraph{One-state subgraphs.} Let $\Xi$ be a subgraph of $\Gamma_H$ that uses at most one state of every
vertex. Its states are \emph{forward}, their mates \emph{reverse}; $\Xi^*$ is the reverse orientation. We identify a
state of $\Xi$ with its vertex, so subgraphs of $\Xi$ are also subgraphs of $H$. An edge $e$ of $H$ gives at
most one arc of $\Xi$: its two arcs use mate states. So edges of $H$ underlying $\Xi$ and arcs of $\Xi$
correspond one to one, and a path of $\Xi$ projects to a path of $H$.

\paragraph{Shifts.} A \emph{potential} is a map $\phi$ from the states of $\Gamma_H$ to $G$ with
$\phi(x^*)=-\phi(x)$ for every state $x$. \emph{Shifting by $\phi$} replaces the label of each arc $xy$ by
$\gamma(xy)-\phi(y)+\phi(x)$.

\begin{lemma}[Shifts]\label{lem:app-fence:shift}
Shifting by a potential gives the two arcs of every edge the same new label, so it is a relabeling of the edges of
$H$. It changes the label of every walk from $x$ to $y$ by $\phi(x)-\phi(y)$, and it preserves the labels of all closed
walks of $\Gamma_H$ and of all words of $H$. In particular it preserves every generating family, communication and
every property stated without labels.
\end{lemma}

\begin{proof}
The arcs of an edge with end signs $\epsilon,\epsilon'$ at $u,v$ are $(u,\epsilon)\to(v,-\epsilon')$ and $(v,\epsilon')\to(u,-\epsilon)$. The new labels are
$\gamma-\phi(v,-\epsilon')+\phi(u,\epsilon)$ and $\gamma-\phi(u,-\epsilon)+\phi(v,\epsilon')=\gamma+\phi(u,\epsilon)-\phi(v,-\epsilon')$, which agree. Along a walk the
changes telescope to $\phi(x)-\phi(y)$, which is zero on closed walks. Pairing opposite end signs at every vertex splits
a word into closed walks of the double cover that together traverse each edge of the word once
(\cref{sec:cycles}), so the label of the word is the sum of their labels and is preserved. The cycle labels of $\Omega_X$
are preserved, so $\Omega_X$ still generates $G$; the digraph itself does not change.
\end{proof}

\paragraph{Fences.} Fences are those of \cref{sec:app-grid:defs}, with two additional requirements (common direction in
crossings, trimming) and our own letters.
An \emph{alternating fence} in $\Xi$ with $r$ rows and $w$ columns consists of pairwise disjoint paths
$R_1,\dots,R_r$ of $\Xi$ (the \emph{rows}) and pairwise disjoint paths $C_1,\dots,C_w$ of $\Xi$ (the
\emph{columns}) such that every $\xi_{ij}=R_i\cap C_j$ is a nonempty path that both $R_i$ and $C_j$ traverse in the same
direction (the \emph{crossing}), the crossings occur along $C_j$ in the order $\xi_{1j},\dots,\xi_{rj}$, and along $R_i$
in the order $\xi_{i1},\dots,\xi_{iw}$ for odd $i$ and in the reverse order for even $i$. Rows and columns meet only in
crossings. Columns run \emph{downward}, odd rows \emph{rightward} and even rows \emph{leftward}. We also require that
every row starts and ends with a crossing and every column starts with $\xi_{1j}$ and ends with $\xi_{rj}$
(\emph{trimmed}); a fence that is not trimmed becomes trimmed by shortening its rows and columns to the subpaths spanning
their crossings, keeping whole crossings.

The first vertex $\xi_{ij}^-$ of a crossing is its \emph{receiving nail} and the last vertex $\xi_{ij}^+$ its
\emph{sending nail}; they coincide if the crossing is one vertex. A \emph{gap} is the subpath of a row or column from
the sending nail of a crossing to the receiving nail of the next crossing along it; gaps of columns are \emph{vertical
links}. The \emph{top} of $C_j$ is its first vertex $t_j=\xi_{1j}^-$ and its \emph{bottom} is its last vertex
$d_j=\xi_{rj}^+$. We write $\mathcal D_0=\set{d_1,\dots,d_w}$ for the forward bottoms and $\mathcal T_0=\set{t_1^*,\dots,t_w^*}$ for the
mates of the forward tops. The \emph{label} of the fence is zero if every arc of its rows and columns has label zero.

\paragraph{Padded fences and boxes.} A \emph{padded fence} is an alternating fence together with integers $\tau_1,\tau_2\ge
c_L$ such that rows $1,\dots,\tau_1$ form the \emph{upper buffer}, the last $\tau_2$ rows the \emph{lower buffer}, and
the remaining rows the \emph{inner rows}; the \emph{inner rectangle} consists of the crossings of inner rows with all
columns and the gaps between them. A \emph{box} $\mathcal O$ is given by intervals $[i_{\mathcal O}^-,i_{\mathcal O}^+]$ of rows and
$[j_{\mathcal O}^-,j_{\mathcal O}^+]$ of columns, each of at least $c_L$ consecutive indices, such that $[i_{\mathcal O}^--c_L,i_{\mathcal O}^++c_L]$ consists of inner
rows and $[j_{\mathcal O}^--c_L,j_{\mathcal O}^++c_L]\subseteq[1,w]$; these are its \emph{enlarged intervals}. A family of boxes is
\emph{separated} if the enlarged row intervals are pairwise disjoint and so are the enlarged column intervals. The
\emph{vertices} of $\mathcal O$ are those of the crossings $\xi_{ij}$ with $i\in[i_{\mathcal O}^-,i_{\mathcal O}^+]$, $j\in[j_{\mathcal O}^-,j_{\mathcal O}^+]$ and of the gaps
joining two of these crossings. For a box column $j$, the \emph{incoming link} of $\mathcal O$ in $C_j$ is the gap of $C_j$ from
$\xi_{i_{\mathcal O}^--1,j}^+$ to $\xi_{i_{\mathcal O}^-,j}^-$, and the \emph{outgoing link} the gap from $\xi_{i_{\mathcal O}^+,j}^+$ to
$\xi_{i_{\mathcal O}^++1,j}^-$; their ends $\xi_{i_{\mathcal O}^--1,j}^+$ and $\xi_{i_{\mathcal O}^++1,j}^-$ are the \emph{outer nails}. The set
$\Forb(\mathcal O)$ of \emph{forbidden sites} of $\mathcal O$ consists of the vertices of $\mathcal O$ and the interior vertices of its incoming and
outgoing links; it contains no outer nail.

If a fence with $r$ rows and $w$ columns has buffers of $\tau\ge c_L$ rows each, $r-2\tau\ge3c_Ln'$ and
$w\ge3c_Ln'$, then its \emph{standard boxes} $[\tau+3c_L(k-1)+c_L+1,\ \tau+3c_L(k-1)+2c_L]\times[3c_L(k-1)+c_L+1,\ 3c_L(k-1)+2c_L]$, $k=1,\dots,n'$, are
separated squares of side $c_L$.

\paragraph{Switches and the two fence properties.} Let a padded fence in $\Xi$ be given, with a generating family of
budget $\varrho_0$. A \emph{bottom switch} for a box $\mathcal O$ under a vertex set $X$ is a walk of $\Gamma_H-X-\Forb(\mathcal O)$ (both
states of the vertices of $\Forb(\mathcal O)$ deleted) from a state of $\mathcal D_0$ to a state of $\mathcal D_0^*$; a \emph{top switch} is such a
walk from a state of $\mathcal T_0$ to a state of $\mathcal T_0^*$. The box $\mathcal O$ is \emph{usable} if for every set $X$ of at most $m$
vertices there are a bottom switch and a top switch for $\mathcal O$ under $X$. The fence has the \emph{nail property up to $p$}
if for every set $X$ of at most $p\le\varrho_0$ vertices some nail of a crossing of an inner row communicates with $\Omega_X$.

\paragraph{Walls.} Rings, spokes and $\dwall_Q$ are as in \cref{sec:app-grid:defs}: the rings of $\dwall_Q$ are indexed
by $1,\dots,Q$, its spokes by $\Z/2Q\Z$, spoke $j$ runs toward increasing ring index for even $j$ and toward decreasing
ring index for odd $j$, and the arcs of ring $i$ run from spoke $j$ to spoke $j+1$. Ring $i$ and spoke $j$ meet in
the arc $x^-x^+$ of $x=(i,j)$ if $1<i<Q$ and in the vertex $(i,j)$ otherwise. A subdivision $\Sigma$ of $\dwall_Q$ in
$\Xi$ inherits rings, spokes and crossings (the images of these arcs and vertices); its \emph{nails} are the images of
the vertices of $\dwall_Q$ and its gaps the images of the other arcs. Given a generating family of budget at least
$s-1$, $\Sigma$ is \emph{rooted} if for every set $X$ of fewer than $s$ vertices some ring of $\Sigma$ survives $X$ and
lies in $\Omega_X$.

\subsection{Three tools}\label{sec:app-fence:tools}

\begin{lemma}[Thinning to label zero]\label{lem:app-fence:thin}
Let $w\ge1$ and let $\Xi$ contain an alternating fence with rows $R_1,\dots,R_r$ and columns
$C_1,\dots,C_{w'}$, $w'\ge w\,\abs{G}^{2r}$. Then there are columns $C_{j_1},\dots,C_{j_w}$, $j_1<\dots<j_w$, and a potential
$\phi$ such that the trimmed fence formed by all rows and these $w$ columns has label zero after shifting by $\phi$. Its rows and columns are subpaths of the given ones, and its
crossings are crossings of the given fence.
\end{lemma}

\begin{proof}
For a crossing $\xi_{ij}$ let $\mathrm{col}(i,j)$ be the label of the subpath of $C_j$ from $t_j$ to $\xi_{ij}^-$ and
$\mathrm{row}(i,j)$ the label of the subpath of $R_i$ from its first vertex to $\xi_{ij}^-$. The sequence
$(\mathrm{col}(i,j),\mathrm{row}(i,j))_{i=1}^r$ takes at most $\abs{G}^{2r}$ values, so some $w$ columns
$C_{j_1},\dots,C_{j_w}$ have the same sequence. Let $\mathcal F'$ be the trimmed fence formed by all $r$ rows and these $w$ columns; it is an
alternating fence, as the orders of crossings are inherited. It suffices to find one potential $\phi$ under which every arc of $\mathcal F'$ has shifted label zero. A
vertex of $\mathcal F'$ lies on a kept column or on exactly one kept row and on no kept column.

Define $\phi$ on the states of $\Xi$ that are vertices of $\mathcal F'$ as follows. For $v$ on a kept column $C_j$, let
$\phi(v)$ be the label of the subpath of $C_j$ from $t_j$ to $v$. For $v$ on a kept row $R_i$ and on no kept column, let
$\xi_{ij}$ be the last crossing of $R_i$ with a kept column before $v$ along $R_i$ (it exists since $\mathcal F'$ is
trimmed), and let $\phi(v)=\mathrm{col}(i,j)$ plus the label of the subpath of $R_i$ from $\xi_{ij}^-$ to $v$. Put
$\phi(v^*)=-\phi(v)$ and $\phi=0$ on all other states; this is a potential, since $\Xi$ contains no mate pair.

We show $\phi(y)-\phi(x)=\gamma(xy)$ for every arc $xy$ of $\mathcal F'$, so that its shifted label is zero. For arcs of
kept columns this is additivity of labels along $C_j$; an arc of a row inside a crossing is an arc of the column, since
the crossing is a common subpath. Let $xy$ be an arc of a kept row $R_i$ outside crossings with kept columns. If $x$ is
on a kept column $C_j$ and $y$ is on no kept column, then $x=\xi_{ij}^+$, and $\phi(x)=\mathrm{col}(i,j)+\gamma(\xi_{ij})$ while
$\phi(y)=\mathrm{col}(i,j)+\gamma(\xi_{ij})+\gamma(xy)$. If neither end is on a kept column, both lie after the same
kept crossing and the claim is additivity along $R_i$. If $y$ is on a kept column $C_{j'}$, then $y=\xi_{ij'}^-$; let
$\xi_{ij}$ be the last crossing of $R_i$ with a kept column at or before $x$. The subpath of $R_i$ from $\xi_{ij}^-$ to $\xi_{ij'}^-$ has label
$\mathrm{row}(i,j')-\mathrm{row}(i,j)=0$, because $C_j$ and $C_{j'}$ have the same sequence, and this label equals
$\phi(x)-\mathrm{col}(i,j)+\gamma(xy)$. With $\mathrm{col}(i,j')=\mathrm{col}(i,j)$ we get
$\phi(y)-\phi(x)=\mathrm{col}(i,j')-\mathrm{col}(i,j)+\gamma(xy)=\gamma(xy)$.
\end{proof}

\paragraph{Grids and atoms.} We use two kinds of \emph{grids} in $\Xi$: a padded fence, whose \emph{horizontal lines}
are its rows and whose \emph{vertical lines} are its columns, and a subdivision of $\dwall_Q$, whose horizontal lines are
its spokes and whose vertical lines are its rings. A crossing is indexed by the pair (horizontal index, vertical index)
of its lines; spoke indices are taken modulo $2Q$, all other indices are integers, and the distance of two spoke
indices is the cyclic one. The \emph{atoms} of the grid are the following vertex sets, empty sets omitted: each nail;
the set of interior vertices of each crossing; the set of interior vertices of each gap. They partition the vertex set
of the grid. The \emph{incident indices} of an atom inside the crossing $(i,j)$ are $i$ and $j$; those of a gap of a
horizontal line $i$ from the crossing $(i,j)$ to the crossing $(i,j')$ are $i$ in the first coordinate and $j,j'$ in
the second, and symmetrically for gaps of vertical lines. So an atom has at most two incident indices in each
coordinate. We \emph{assign} to an atom the index pair of its crossing, or for a gap, of the crossing at which the gap
starts. Each index pair is assigned to at most five atoms: two nails and an interior of its crossing and the two gaps
starting there. Every vertex of a line with index $i$ lies in an atom with incident index $i$.

A set of \emph{marking atoms} is fixed in each application: all atoms whose incident horizontal indices are inner rows,
for a padded fence, and all atoms whose incident ring indices lie in $[c_L+1,Q-c_L]$, for a wall. Their nails are the
\emph{inner nails}. An index is \emph{marked} if it is an incident index of a marked atom.

A \emph{walk family} is a finite family of walks of positive length of $\Gamma_H$ that start and end at states of inner nails, such that every
state of $\Gamma_H$ is visited at most $\abs{G}$ times in total by the walks of the family, counted with multiplicity. A
\emph{rule} for a walk family is a property $\mathcal Q$ of walks such that whenever a walk of the family is split into consecutive
subwalks at any set of positions whose vertices lie in marking atoms, including its first and last positions, some
subwalk has property $\mathcal Q$. A \emph{piece} of a walk is a subwalk between two such positions; its \emph{end atoms} are the atoms
of its first and last vertices.

\begin{lemma}[Marking]\label{lem:app-fence:marking}
Let $t\le T$ walk families with rules $\mathcal Q_1,\dots,\mathcal Q_t$ each have at least $P$ walks. Then there are a set of at most $2tM$
\emph{marked} marking atoms and, for each family $u$, pieces $\eta_{u,1},\dots,\eta_{u,M}$ with property $\mathcal Q_u$ of
$M$ distinct walks of family $u$, such that
\begin{enumerate}[label=\textup{(\alph*)}]
\item every vertex of a piece that lies in a marking atom lies in a marked atom; and
\item every atom is an end atom of at most one of the $tM$ pieces.
\end{enumerate}
\end{lemma}

\begin{proof}
Process the families in turn and choose in each family $M$ walks one at a time, starting with no atom marked. When a walk is
chosen, both its terminal nails must be unmarked. Split it at every position whose vertex lies in a currently unmarked
marking atom; this includes the first and last position. By the rule some piece between consecutive split positions has
property $\mathcal Q_u$; retain it and mark its (one or two) end atoms. Its interior positions lie in no unmarked marking
atom, so they lie outside the marking atoms or in atoms marked earlier; this proves (a), since marks are never removed.
End atoms are unmarked when their piece is retained and marked afterwards, so they never serve again as end atoms; this
proves (b). At most $2tM$ atoms are marked in total.

It remains to see that a walk can always be chosen. A terminal nail is a single vertex with two states, each visited at
most $\abs{G}$ times by the walks of a family, so a marked nail is a terminal of at most $2\abs{G}$ walks of the family. At most $2tM$
nails are marked, so at most $4\abs{G}tM$ walks of the family are excluded, and at most $M-1$ were chosen before. Since
$P>4\abs{G}TM+M$, an admissible walk remains.
\end{proof}

\begin{lemma}[Damage]\label{lem:app-fence:damage}
In the situation of \cref{lem:app-fence:marking}, let $X$ be a set of at most $m$ vertices of $H$. Call an index
\emph{dirty} if it is an incident index of an atom of the whole grid that meets $X$, and call an atom \emph{spoiled} if
its assigned pair $(i,j)$ has a dirty index within distance three of $i$ and a dirty index within distance three of $j$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There are at most $2\abs X$ dirty indices in each coordinate and at most $5(14\abs X)^2$ spoiled atoms.
\item An atom with an incident index that is not dirty survives $X$; a line whose index is not dirty survives $X$.
\item Every walk family has a piece $\eta_{u,k}$ that survives $X$ and whose end atoms are not spoiled.
\end{enumerate}
\end{lemma}

\begin{proof}
The atoms are disjoint, so at most $\abs X$ atoms meet $X$, each with at most two incident indices per coordinate. At most
$7\cdot2\abs X=14\abs X$ indices lie within distance three of a dirty index in each coordinate, so at most $(14\abs X)^2$ index pairs
qualify and at most $5(14\abs X)^2$ atoms are spoiled. An atom meeting $X$ makes all its incident indices dirty, which gives
(b) for atoms, and every vertex of a line with index $i$ lies in an atom with incident index $i$. For (c), a vertex of
$X$ has two states, each visited at most $\abs{G}$ times by the pieces of one family, since the pieces are subwalks of distinct
walks of the family; so at most $2\abs{G}\abs X$ pieces of the family meet $X$. By \cref{lem:app-fence:marking}(b) at most
$5(14\abs X)^2$ pieces have a spoiled end atom. As $2\abs{G}\abs X+5(14\abs X)^2\le2\abs{G}m+1000m^2<M$, some piece of the family remains.
\end{proof}

\subsection{From a rooted wall to a zero-label fence}\label{sec:app-fence:wall}

\begin{lemma}[Zero-label fence from a rooted wall]\label{lem:app-fence:wall}
Let $a,w$ be integers with $2a\ge3c_Lc_N+2c_L$ and $w\ge\max(P+1,3c_Lc_N)$, put $r=2a$ and $w'=w\,\abs{G}^{4a}$,
and let $Q$ be an integer with
\[
  Q\ge\max\bigl\{2s+2c_L+1,\ 2c_L+(10M+10)\max(r+1+2c_L,\ w'+2c_L)\bigr\}.
\]
Let $H$ have a generating family of budget $s-1$, and let a one-state subgraph $\Xi$ of $\Gamma_H$ contain a rooted
subdivision $\Sigma$ of $\dwall_Q$. Then, after shifting by a potential, $\Sigma$ contains a padded fence with $2a$ rows,
$w$ columns and buffers of $c_L$ rows, of label zero, which has the nail property up to $P$ and whose $c_N$ standard boxes
are usable.
\end{lemma}

\begin{proof}
\emph{Rings in $\Omega_X$.} Let $\abs X<s$. Every ring $O$ of $\Sigma$ that survives $X$ lies in $\Omega_X$. Indeed, let $O_0$ be
a surviving ring in $\Omega_X$. At most $\abs X<s<Q$ of the $Q$ spokes of each direction meet $X$, so some surviving spoke runs
from $O$ toward $O_0$ and some surviving spoke from $O_0$ toward $O$; following $O$ to the first, the spoke to $O_0$, and
$O_0$ to the second and back along it to $O$ shows that $O$ and $O_0$ communicate in $\Gamma_H-X$.

\emph{Two walk families.} Take the marking atoms of $\Sigma$ (ring indices in $[c_L+1,Q-c_L]$). Let $S_\to$ be the set of forward
states of the inner nails and $S_\leftarrow=S_\to^*$. We claim that $\Gamma_H$ has an $S_\to$-to-$S_\leftarrow$ linkage
and an $S_\leftarrow$-to-$S_\to$ linkage of order $P$. By \cref{lem:app-grid:menger} it suffices that after deleting a
set $Z$ of fewer than $P$ states a walk remains between the two sets. Let $X'$ be the set of vertices of the states
of $Z$; then $\abs{X'}<P<s$. There are $Q-2c_L\ge2s+1>\abs{X'}$ rings with index in $[c_L+1,Q-c_L]$, so one survives $X'$; it
lies in $\Omega_{X'}$, and so do the mates of its states. For an inner nail $x$ on it, $x$ and $x^*$ lie in the strong
component $\Omega_{X'}$ of $\Gamma_H-X'$, which avoids $Z$, so walks from $x$ to $x^*$ and back avoid $Z$. Each linkage is a
walk family (paths visit each state at most once, and they have positive length since $S_\to\cap S_\leftarrow=\emptyset$). For the first take the rule ``starts at a forward and ends at a reverse
state'', for the second the opposite rule; they are rules, since along a split walk the states at the split positions
are forward or reverse and the first and last differ as required, so two consecutive ones change as required. Apply
\cref{lem:app-fence:marking} with $t=2$: at most $4M$ atoms are marked, hence at most $8M$ indices of each coordinate.

\emph{The sector.} The rings $c_L+1,\dots,Q-c_L$ contain $10M+10$ disjoint blocks of $w'+2c_L$ consecutive rings, since
$Q-2c_L\ge(10M+10)(w'+2c_L)$; at most $8M$ blocks contain a marked ring index, so some block $[\rho+1,\rho+w'+2c_L]$ contains
none. Let $I_{\rm ring}=[\rho+c_L+1,\rho+c_L+w']$. Likewise the spokes $0,1,\dots,(10M+10)(r+1+2c_L)-1$ form $10M+10$ disjoint
blocks of $r+1+2c_L$ consecutive spokes, none wrapping around since $2Q\ge(10M+10)(r+1+2c_L)+4c_L$; choose a block containing
no marked spoke index. Its middle $r+1$ spokes form an interval, and dropping its first or its last spoke we obtain an
interval $I_{\rm sp}$ of $r$ spokes whose first spoke is even. The spokes outside the chosen block, the
\emph{complementary} spokes, form a cyclic interval of at least $2Q-(r+1+2c_L)\ge4c_L$ spokes, so there are at least $c_L$
complementary spokes of each direction. A ring is \emph{outer} if its index lies outside $[\rho+1,\rho+w'+2c_L]$; the $2c_L$
extreme rings $1,\dots,c_L$ and $Q-c_L+1,\dots,Q$ are outer.

For $j\in I_{\rm sp}$ let the row $R'_j$ be the subpath of spoke $j$ spanning its crossings with the rings of $I_{\rm
ring}$, and for $i\in I_{\rm ring}$ let the column $C'_i$ be the subpath of ring $i$ from its crossing with the first to
its crossing with the last spoke of $I_{\rm sp}$, in the direction of the ring. Ring $i$ and spoke $j$ meet exactly in
their crossing, which both traverse from its receiving to its sending nail. Along a ring the crossings with $I_{\rm sp}$
occur in increasing order, along an even spoke the crossings with $I_{\rm ring}$ in increasing ring order and along an
odd one in decreasing order. So, with rings in increasing order as columns and spokes in increasing order as rows,
these paths form a trimmed alternating fence $\mathcal F_0$ with $r$ rows and $w'$ columns. Every vertex of
$\mathcal F_0$ lies in an atom of $\Sigma$ all of whose incident ring indices lie in $I_{\rm ring}$ and all of whose
incident spoke indices lie in $I_{\rm sp}$. Hence \emph{an atom with an incident index outside $I_{\rm ring}$ or outside
$I_{\rm sp}$ is disjoint from $\mathcal F_0$}, and so is every vertex outside the grid.

\emph{Thinning.} As $w'=w\,\abs{G}^{2r}$, \cref{lem:app-fence:thin} gives $w$ columns and a potential $\phi$,
and we shift by $\phi$. The result is a fence $\mathcal F$ of label zero with $2a$ rows
and $w$ columns contained in $\mathcal F_0$. We declare its first and last $c_L$ rows buffers; as $2a-2c_L\ge3c_Lc_N$ and
$w\ge3c_Lc_N$ it has the $c_N$ standard boxes. Each column $C_k$ of $\mathcal F$ is a subpath of a ring $O_k$, its \emph{parent
ring}; distinct columns have distinct parent rings. Labels play no further role in this proof, and by
\cref{lem:app-fence:shift} the shift changes neither the generating family nor rootedness.

\emph{The nail property.} Let $\abs X\le P$. Fewer than $w$ parent rings meet $X$, so some $O_k$ survives $X$ and lies in
$\Omega_X$ by the first paragraph. Every nail of $C_k$ is a state of $O_k$; those on inner rows communicate with $\Omega_X$.

\emph{Pieces avoid the fence.} By \cref{lem:app-fence:marking}(a) every vertex of a retained piece lies outside the
marking atoms or in a marked atom. A marked atom has all its incident indices marked, hence outside both chosen blocks.
An atom that is not a marking atom has an incident ring index outside $[c_L+1,Q-c_L]\supseteq I_{\rm ring}$. In both cases
the atom is disjoint from $\mathcal F_0$, so \emph{every retained piece avoids $\mathcal F_0$}.

\emph{Usability.} Fix a standard box $\mathcal O$ and a set $X$ of at most $m$ vertices; then $\Forb(\mathcal O)\subseteq V(\mathcal F)$. We
apply \cref{lem:app-fence:damage} to the whole grid $\Sigma$ and build the two switches from walks that avoid
$V(\mathcal F)$ except at a top or bottom of $\mathcal F$, which are not forbidden. All walks below are walks of
$\Sigma$ in the forward orientation that survive $X$.

\emph{(A) Outer rings.} Any two surviving outer rings $O,O'$ communicate by such walks. Choose a complementary spoke of
the direction from $O$ to $O'$ that survives $X$; it exists since at most $m<c_L$ spokes meet $X$. Follow $O$ to the spoke,
the spoke to $O'$, and $O'$ onward. The atoms used have a ring index outside $I_{\rm ring}$ or a spoke index outside
$I_{\rm sp}$.

\emph{(B) Unspoiled contacts.} Let $z$ be a forward state in a marked atom $\alpha$ that is not spoiled, with assigned
pair $(j,i)$ (spoke $j$, ring $i$). We show that $z$ is reachable from, and reaches, some surviving outer ring; with (A)
it is then reachable from and reaches every surviving outer ring. All incident indices of $\alpha$ lie outside both
blocks, and $\alpha$ has an incident ring index in $[c_L+1,Q-c_L]$. Since $\alpha$ is not spoiled, all ring indices within
distance three of $i$ are clean (not dirty), or all spoke indices within distance three of $j$ are.

In the first case, if $\alpha$ lies on ring $i$ (a nail, a crossing interior or a gap of ring $i$), ring $i$ survives
$X$ by \cref{lem:app-fence:damage}(b) and is outer, and $z$ lies on this cycle. If $\alpha$ is a gap of spoke $j$ from
its crossing with ring $i$ to its crossing with ring $i'=i\pm1$, both rings are clean, survive and are outer, $\alpha$
survives, and $z$ reaches ring $i'$ along the gap and is reached from ring $i$ along it. In the second case at most
$2\abs X<c_L$ ring indices are dirty, so some extreme ring on each side is clean and survives. If $\alpha$ lies on spoke $j$,
the spoke survives, is complementary, and runs through all rings; as the incident ring indices of $\alpha$ lie in
$[c_L+1,Q-c_L]$, following the spoke forward from $z$ reaches a surviving extreme ring and following it from a surviving
extreme ring on the other side reaches $z$. If $\alpha$ is a gap of ring $i$ from its crossing with spoke $j$ to its
crossing with spoke $j+1$, both spokes are clean and complementary and $\alpha$ survives; $z$ follows the gap to the
receiving nail of the crossing with spoke $j+1$, through the crossing and along spoke $j+1$ to an extreme ring, and an
extreme ring reaches $z$ along spoke $j$, through its crossing with ring $i$ and along the gap. In every case the walks
use atoms with an incident index outside $I_{\rm ring}$ or $I_{\rm sp}$, so they avoid $\mathcal F_0$.

\emph{(C) Access to the fence.} At most $m<w$ parent rings meet $X$; let $O_k$ survive. The ring $O_k$ meets $\mathcal F$ only in $C_k$, since rows of $\mathcal F$ meet
$O_k$ only in their crossings with $C_k$. Following $O_k$ from the bottom $d_k$ of $C_k$ in its direction leaves $C_k$ and
meets every complementary spoke before it returns to the first spoke of $I_{\rm sp}$, where $C_k$ starts, because
$C_k$ spans a nonwrapping interval inside the chosen block. Choose a surviving
complementary spoke leading from $O_k$ to a surviving extreme ring; following $O_k$ from $d_k$ to it and the spoke to the
ring gives a walk from $d_k$ to a surviving outer ring that avoids $\mathcal F$ after its first state. Symmetrically, a
surviving complementary spoke from a surviving extreme ring to $O_k$, followed by $O_k$ in its direction up to the first
crossing with $I_{\rm sp}$, gives a walk from a surviving outer ring to the top $t_k$ that avoids $\mathcal F$ before
its last state.

\emph{The switches.} By \cref{lem:app-fence:damage}(c) the first walk family has a piece $\eta$ that survives $X$ and whose end
atoms are not spoiled; it runs from a forward state $x$ to a reverse state $y$, and it avoids $\mathcal F_0$. By (C), (A)
and (B) there are walks $\omega_1$ from $d_k$ to $x$ and $\omega_2$ from $d_k$ to $y^*$ (the forward state of the atom of
$y$). Then $\omega_1\eta\omega_2^*$ runs from $d_k\in \mathcal D_0$ to $d_k^*\in \mathcal D_0^*$, survives $X$ and avoids $\Forb(\mathcal O)$: it is
a bottom switch. Likewise the second family has a surviving piece $\eta'$ from a reverse state $x'$ to a forward state $y'$
with unspoiled end atoms, and walks $\omega_3$ from $x'^*$ to $t_k$ and $\omega_4$ from $y'$ to $t_k$; then
$\omega_3^*\eta'\omega_4$ is a top switch from $t_k^*\in \mathcal T_0$ to $t_k\in \mathcal T_0^*$. So every standard box is usable.
\end{proof}

\subsection{Cutting at a box: the return network}\label{sec:app-fence:return}

\paragraph{Cutting at a box.} Let $\mathcal F$ be a padded fence of label zero in $\Xi$, with rows $R_1,\dots,R_r$
and columns $C_1,\dots,C_w$, and let $\mathcal O$ be a box. For every box column $j\in[j_{\mathcal O}^-,j_{\mathcal O}^+]$ choose an edge of $H$
underlying an arc of the incoming link of $\mathcal O$ in $C_j$, and one underlying an arc of the outgoing link. Replace each
chosen edge $e$, whose arc in $\Xi$ runs from $(y,\epsilon)$ to $(y',-\epsilon')$ ($\epsilon,\epsilon'$ the end signs of $e$ at $y,y'$),
by a new vertex $p$, a \emph{port}, and two edges $yp$ and $py'$ of label zero with end signs $\epsilon,1$ and $-1,\epsilon'$; the
arc of $e$ is replaced by the arcs $(y,\epsilon)\to(p,-1)\to(y',-\epsilon')$. Call the result $H^{\rm p}$ and let $\Xi'$ and
$\mathcal F'$ be $\Xi$ and $\mathcal F$ with these replacements; $\Xi'$ is a one-state subgraph of $\Gamma_{H^{\rm p}}$ and
$\mathcal F'$ is a padded fence of label zero in it, with the atoms of $\mathcal F$ except that each port joins the
atom of interior vertices of its link, which is the new atom $\set p$ if the link was a single arc; that atom has the
incident indices of the link. Ports on incoming links are \emph{inputs}, forming the list $B$; ports on outgoing links are
\emph{outputs}, forming the list $A$. Let $\Forb'(\mathcal O)$ be $\Forb(\mathcal O)$ together with the ports.

The \emph{box grid} consists of the edges of rows and columns of $\mathcal F'$ with both ends among the vertices of $\mathcal O$.
Delete from $H^{\rm p}$ every edge with an end in $\Forb'(\mathcal O)$ that is neither an edge of the box grid nor an edge of an incoming or
outgoing link of $\mathcal O$; call the result $\hat H$. The
\emph{inner part} $H^{\rm in}$ consists of the vertices of $\mathcal O$, the ports and the vertices of the links between a port
and the box, with the box grid and the link edges between the ports and the box. The \emph{exterior} $H^{\rm ext}$ is
$\hat H$ minus the vertices of $H^{\rm in}$ other than ports. So $\hat H$ is the union of $H^{\rm in}$ and $H^{\rm ext}$,
which share exactly the ports and no edge, and every port has degree one in each. The \emph{stub} of a port consists of
the port and the vertices of its link strictly between it and the outer nail. The \emph{return network} $\mathcal N$ is
the subgraph of $\Xi'$ formed by the arcs of the edges of $H^{\rm in}$ and their states; its arcs have label zero.
In $\Xi'$ every input is entered from its stub and every output left into its stub. The \emph{departure state}
$\operatorname{dep}(p)$ of a port $p$ is its state in $\Xi'$ if $p\in A$ and the mate of that state if $p\in B$; so a walk of
$\Gamma_{H^{\rm ext}}$ leaving $\operatorname{dep}(p)$ starts along the stub, forward at an output and reverse at an input.

\begin{lemma}[Return network]\label{lem:app-fence:return}
Let $H$ have a generating family of budget $P$, let $\mathcal F$ be a padded fence of label zero in a one-state subgraph
$\Xi$ of $\Gamma_H$ with the nail property up to $P$, and let $\mathcal O_1,\dots,\mathcal O_{c_N}$ be a separated family of usable boxes
of $\mathcal F$. Then some $\mathcal O=\mathcal O_k$ has the following properties when $H$ is cut at $\mathcal O$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{Contraction.} Replacing the two edges at each port by the edge they came from maps every word of $\hat H$ to a
word of $H$ with the same label (a word uses both edges at a port or neither), and every unbalanced cycle of $\hat H$ to
an unbalanced cycle of $H$, vertex-disjoint cycles to vertex-disjoint cycles. So $\hat H$ and $H^{\rm ext}$ have at most as
many vertex-disjoint unbalanced cycles as $H$.
\item \emph{Linkage.} For every $0\le \nu\le j_*$, any $\nu$ inputs and any $\nu$ outputs are joined in $\mathcal N$ by $\nu$
vertex-disjoint paths, each from one of the inputs to one of the outputs (the pairing is not prescribed).
\item \emph{Detection.} Let $X$ be a set of at most $b$ vertices of $\hat H$. A column of $\mathcal F'$ is \emph{hit} if $X$
meets it anywhere, buffers, box, links and ports included, and a port is \emph{intact} if its column is not hit.
An \emph{exterior walk} is a walk of $\Gamma_{H^{\rm ext}}-X$ from $\operatorname{dep}(p)$ to $\operatorname{dep}(p')^*$ for intact ports
$p,p'$; its \emph{type} is $AA$, $AB$, $BA$ or $BB$ by the lists of $p$ and $p'$. Exterior walks of types $AA$ and
$BB$ exist, and for every nontrivial character $\chi$ some exterior walk of type $AB$ has a label detected by $\chi$, or
some exterior walks of types $AA$ and $BB$ have labels whose sum is detected by $\chi$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Choice of the box.} Take the marking atoms of $\mathcal F$ (all incident row indices inner). For each pair
$(\chi,\zeta)$ of a nontrivial character and an element of its image, a \emph{test}, let $\theta(x)=0$ for the forward and
$\theta(x)=\zeta$ for the reverse states $x$ of vertices of marking atoms. Let $\Gamma^\chi$ be the digraph with states
$(x,u)$, $x$ a state of $\Gamma_H$ and $u\in\im\chi$, and an arc $(x,u)\to(y,u+\chi(\gamma(xy)))$ for every arc $xy$ of
$\Gamma_H$. A path from $(x,u)$ to $(y,u')$ projects to a walk from $x$ to $y$ whose label has image $u'-u$. Let $S^=_\chi$
consist of the states $(x,\theta(x))$ and $S^{\ne}_\chi$ of the states $(x,u)$ with $u\ne\theta(x)$, for inner nail states $x$.
We claim that $\Gamma^\chi$ has an $S^=_\chi$-to-$S^{\ne}_\chi$ linkage of order $P$. By \cref{lem:app-grid:menger} it suffices to
find a walk from $S^=_\chi$ to $S^{\ne}_\chi$ avoiding any set $Z$ of fewer than $P$ states. The vertices of the states in $Z$
form a set $X'$ of fewer than $P$ vertices, and by the nail property an inner nail $y$ (forward state) communicates with
$\Omega_{X'}$. As $\chi$ is nontrivial and the cycle labels of $\Omega_{X'}$ generate $G$, some cycle $O$ of $\Omega_{X'}$ has
$\chi(\gamma(O))\ne0$. A closed walk $\omega$ from $y$ through a state of $O$ and back lies in $\Gamma_H-X'$, and so
does $\omega$ with $O$ inserted; their images differ, so one of them, $\omega'$, has $\chi(\gamma(\omega'))\ne0=\theta(y)$,
and it is the projection of a walk of $\Gamma^\chi-Z$ from $(y,0)\in S^=_\chi$ to $(y,\chi(\gamma(\omega')))\in S^{\ne}_\chi$.

The projections of the paths form a walk family (of positive length, as $S^=_\chi\cap S^{\ne}_\chi=\emptyset$): each state $x$ has $\abs{\im\chi}\le\abs{G}$ copies $(x,u)$ in $\Gamma^\chi$, each on at most one path. The
property ``$\chi(\gamma(\eta))\ne\theta(y)-\theta(x)$ for a walk $\eta$ from $x$ to $y$'' is a rule: if a projected path
from $x_0$ to $y_0$ is split at positions in marking atoms, the images of the labels of the parts add up to
$\chi(\gamma)\ne\theta(y_0)-\theta(x_0)$, which is the sum of the differences $\theta(\text{end})-\theta(\text{start})$ of
the parts, so some part has the property. By \cref{sec:app-fence:setting} there are at most $\abs{G}(\abs{G}-1)\le T$ tests, and
\cref{lem:app-fence:marking} marks at most $2TM$ atoms. Each marked atom has at most two incident indices per coordinate,
each in at most one enlarged interval of the separated family, so it meets the enlarged intervals of at most four boxes.
As $c_N>8TM$, some box $\mathcal O=\mathcal O_k$ has no marked index in its enlarged row interval nor in its enlarged column interval. We cut
at this $\mathcal O$.

Every vertex of $\Forb(\mathcal O)$ lies in a marking atom with an incident column index in $[j_{\mathcal O}^-,j_{\mathcal O}^+]$: the vertices of $\mathcal O$
are in crossings and gaps between box crossings, and the links lie in box columns and between rows
$i_{\mathcal O}^--1,i_{\mathcal O}^+ +1$ of the enlarged row interval, which consists of inner rows. These atoms are not marked, so by
\cref{lem:app-fence:marking}(a) \emph{every retained piece avoids $\Forb(\mathcal O)$}; so does every switch for $\mathcal O$. A walk
of $\Gamma_H$ avoiding $\Forb(\mathcal O)$ uses no chosen edge and no deleted edge, since each of these has an end in
$\Forb(\mathcal O)$; so it is a walk of $\Gamma_{\hat H}$, and indeed of $\Gamma_{H^{\rm ext}}$, avoiding all ports.

\emph{(a)} At a port $p$ the two edges have signs $1$ and $-1$ at $p$, so a word of $\hat H$ contains both or neither, and
replacing them by $e$ keeps signed degrees zero at the other vertices and adds the label $0+0=0=\gamma_e$ (the fence has
label zero). An unbalanced cycle of $\hat H$ through $p$ uses both edges at $p$, since $p$ has degree two in $H^{\rm p}$; the two
edges have signs $-\epsilon$ and $\epsilon'$, whose product $-\epsilon\epsilon'$ is the sign of $e$, and replacing them by $e$ gives a
cycle of $H$ with the same sign on the vertices of the cycle other than ports. Hence disjointness is kept. The last
sentence holds because $H^{\rm ext}$ is a subgraph of $\hat H$.

\emph{(b)} The input $p$ lies on the incoming link of a box column $j$, the output $p'$ on the outgoing link of a box column
$j'$. In $\mathcal N$ the \emph{input segment} of column $j$ runs from $p$ down $C_j$ through all box rows, and the
\emph{output segment} of column $j'$ runs down $C_{j'}$ from the box row $i_{\mathcal O}^-$ to $p'$. A \emph{box row} is the
subpath of a row $R_i$, $i\in[i_{\mathcal O}^-,i_{\mathcal O}^+]$, spanning its crossings with the box columns. For $\nu\le j_*$ inputs
$p_1,\dots,p_\nu$ and outputs $p'_1,\dots,p'_\nu$ ($\nu=0$ is trivial), apply \cref{lem:app-grid:menger} in $\mathcal N$ to
their state sets. Given fewer than $\nu$ deleted states of $\mathcal N$, the input segments of the $\nu$ distinct columns of the
inputs are disjoint, so one of them, say of $p_{i_1}$, survives; likewise the output segment of some $p'_{i_2}$ survives. The
box has at least $c_L$ consecutive rows, hence at least $\lfloor c_L/2\rfloor>j_*$ rows of each direction, and the box rows
are disjoint, so a box row of the direction from the column of $p_{i_1}$ to that of $p'_{i_2}$ survives. Descending the input
segment to this row, following the row (entering each crossing at its receiving nail and leaving at its sending nail) to
the column of $p'_{i_2}$ and descending its output segment gives a walk from $p_{i_1}$ to $p'_{i_2}$ in $\mathcal N$ avoiding
the deleted states; if the two columns coincide no row is needed. So a linkage of order $\nu$ exists. Inputs have no
entering and outputs no leaving arc in $\mathcal N$, so each path runs from one input to one output.

\emph{(c) Fence walks.} Fix $X$. All walks of this paragraph are walks of $\Xi'$ in the forward orientation. They have
label zero, survive $X$, and use no vertex of $\Forb'(\mathcal O)$ except the stubs of the intact ports at which they start or
end, so they are walks of $\Gamma_{H^{\rm ext}}$. Such a walk moves along columns downward and along rows in
their direction; it enters a crossing at its receiving nail and leaves at its sending nail. A \emph{transfer} on a row
$R_i$ from $C_j$ to $C_{j'}$ follows $R_i$ from $\xi_{ij}$ to $\xi_{ij'}$; it needs a rightward row if $j<j'$ and a
leftward one if $j>j'$, and is empty if $j=j'$. Each vertex of $X$ lies on at most one row, so at most $b$ rows meet
$X$. The upper and lower buffers have at least $c_L$ rows and the margins $[i_{\mathcal O}^--c_L,i_{\mathcal O}^--2]$ and $[i_{\mathcal O}^++2,i_{\mathcal O}^++c_L]$ have
$c_L-1$ rows, so each of these four bands has more than $\lfloor c_L/2\rfloor-2>b$ rows of each direction, and one of each
direction avoids $X$. A transfer on a margin row does not meet $\Forb'(\mathcal O)$, since the box rows are
$i_{\mathcal O}^-,\dots,i_{\mathcal O}^+$ and the links lie between rows $i_{\mathcal O}^--1,i_{\mathcal O}^-$ and $i_{\mathcal O}^+,i_{\mathcal O}^++1$.

Let $p_A$ be an intact output, $p_B$ an intact input, and $C_k$ a column that is not hit. The following walks exist:
$\operatorname{dep}(p_A)\rightsquigarrow d_k$ (from $p_A$ along its stub to the outer nail, down its column, which is not hit, into the
lower buffer, a transfer on a lower buffer row avoiding $X$ to $C_k$, and down $C_k$), and $t_k\rightsquigarrow\operatorname{dep}(p_B)^*$
(down $C_k$ into the upper buffer, a transfer there to the column of $p_B$, down to its outer nail and along the stub).

Now apply \cref{lem:app-fence:damage} to the grid $\mathcal F'$ with dirt from $X$. It holds for this grid and
this $X$: ports lie in atoms of interior vertices of links, which no piece meets, so the count of its part (c) is
unchanged. Let $z$ be a forward state in a marked atom $\alpha$ that is not spoiled. All
incident row indices of $\alpha$ lie outside $[i_{\mathcal O}^--c_L,i_{\mathcal O}^++c_L]$ and differ by at most one, so $\alpha$ lies \emph{below}
the box (indices above $i_{\mathcal O}^++c_L$) or \emph{above} it (indices below $i_{\mathcal O}^--c_L$). Let $(i,j)$ be its assigned pair; if
$\alpha$ is a gap of $R_i$, let $C_{j'}$ be the column of the crossing where the gap ends. We claim:
\begin{itemize}
\item if $\alpha$ is below the box, there are walks $\operatorname{dep}(p_A)\rightsquigarrow z$ and $z\rightsquigarrow d_k$;
\item if $\alpha$ is above the box, there are walks $t_k\rightsquigarrow z$ and $z\rightsquigarrow\operatorname{dep}(p_B)^*$.
\end{itemize}
Since $\alpha$ is not spoiled, the row indices in $[i-3,i+3]$ are all clean or the column indices in $[j-3,j+3]$ are all
clean; by \cref{lem:app-fence:damage}(b), lines of clean index and atoms with a clean incident index survive $X$.

\emph{Columns clean.} The column $C_j$ survives, so does $C_{j'}$ if $\alpha$ is a gap of $R_i$ (then $j'=j\pm1$), and so
does $\alpha$. From $z$ go down $C_j$, or along the
gap and through $\xi_{ij'}$ and then down $C_{j'}$; this reaches any lower row below $z$. Into $z$ one comes down $C_j$,
through $\xi_{ij}$ and, for a gap, along it. Below the box: $z\rightsquigarrow d_k$ goes down to a lower buffer row
avoiding $X$, transfers to $C_k$ and goes down to $d_k$; $\operatorname{dep}(p_A)\rightsquigarrow z$ goes from $p_A$ along its stub
and down its column to a lower margin row avoiding $X$, transfers to $C_j$ and comes down $C_j$ into $z$, which lies below
every margin row. Above the box: $t_k\rightsquigarrow z$ goes down $C_k$ to an upper buffer row avoiding $X$, transfers to
$C_j$ and comes down into $z$; $z\rightsquigarrow\operatorname{dep}(p_B)^*$ goes down to an upper margin row avoiding $X$ (which lies
below $z$), transfers to the column of $p_B$ and goes down to its outer nail and along the stub. The parts of $C_j$,
$C_{j'}$ used lie below row $i_{\mathcal O}^++1$ or above row $i_{\mathcal O}^--1$, so they avoid $\Forb'(\mathcal O)$.

\emph{Rows clean.} The rows $R_{i-3},\dots,R_{i+3}$ survive, and so does every atom with an incident row index in
$[i-3,i+3]$, in particular every crossing and every vertical gap between two of these rows. The rows exist and are not
box rows: $z$ is in an inner row, the buffers have at least $c_L\ge5$ rows, and below the box $i-3\ge i_{\mathcal O}^++c_L-2$, above it
$i+3\le i_{\mathcal O}^--c_L+2$. Two consecutive rows have opposite directions. From $z$ go down $C_j$ to its crossing with row $i+1$ (for a gap of $R_i$, first
along $R_i$ through $\xi_{ij'}$ and then down $C_{j'}$), and on to row $i+2$ if needed; one of the rows $i+1,i+2$ has the
direction toward any given column, and a transfer on it is followed by a descent of that column. Into $z$: descend a column to
row $i-2$ or $i-1$, whichever has the direction toward $C_j$, transfer to $C_j$ and come down through crossings and
vertical gaps of rows in $[i-2,i]$ into $z$ (for a gap of $R_i$, through $\xi_{ij}$ and along the gap). Below the box the
outgoing descent ends at $d_k$ along $C_k$ and the incoming one starts at $\operatorname{dep}(p_A)$ along the stub and the column of
$p_A$; above the box the incoming descent starts at $t_k$ along $C_k$ and the outgoing one ends at $\operatorname{dep}(p_B)^*$ along
the column of $p_B$ and its stub. These columns are not hit, and the parts used avoid $\Forb'(\mathcal O)$ as before.

\emph{(c) Switches.} Let $X_0$ consist of the vertices of $X$ that are vertices of $H$ and of the top and bottom of every
hit column. Then $\abs{X_0}\le3b<m$, so as $\mathcal O$ is usable there are a bottom switch $\varsigma_b$ from some $d_{k_1}$ to some
$d_{k_2}^*$ and a top switch $\varsigma_t$ from some $t_{k_3}^*$ to some $t_{k_4}$ for $\mathcal O$ under $X_0$. They avoid
$\Forb(\mathcal O)$, hence all ports and stubs, so they survive $X$ and are walks of $\Gamma_{H^{\rm ext}}$. Their ends
survive $X_0$, so the columns $C_{k_1},\dots,C_{k_4}$ are not hit. At most $b$ box columns are hit and $c_L-b\ge1$, so
intact inputs and outputs exist. With the fence walks above,
\begin{gather*}
  \omega_{AA}=(\operatorname{dep}(p_A)\rightsquigarrow d_{k_1})\,\varsigma_b\,(\operatorname{dep}(p_A)\rightsquigarrow d_{k_2})^*,\\
  \omega_{BB}=(t_{k_3}\rightsquigarrow\operatorname{dep}(p_B)^*)^*\,\varsigma_t\,(t_{k_4}\rightsquigarrow\operatorname{dep}(p_B)^*)
\end{gather*}
are exterior walks of types $AA$ and $BB$.

\emph{(c) Detection.} Let $\chi$ be nontrivial and suppose that no exterior walk of type $AB$ has a label detected by
$\chi$ and no sum of the labels of an $AA$ and a $BB$ walk is. The mate of a $BA$ walk is an $AB$ walk with the same
label, so $\chi$ vanishes on the labels of all $AB$ and $BA$ walks. For $AA$ walks $\omega,\omega'$ and a $BB$ walk
$\omega''$ we get $\chi(\gamma(\omega))=-\chi(\gamma(\omega''))=\chi(\gamma(\omega'))$, so all $AA$ walks have the same image
$\zeta=\chi(\gamma(\omega_{AA}))\in\im\chi$, and all $BB$ walks have image $-\zeta$. Fence walks have label zero, so every bottom
switch for $\mathcal O$ under $X_0$ has image $\zeta$ (insert it in $\omega_{AA}$) and every top switch image $-\zeta$.

Consider the walk family of the test $(\chi,\zeta)$. By \cref{lem:app-fence:damage}(c), as $\abs X\le b\le m$, it has a piece
$\eta$ from $x$ to $y$ that survives $X$, has end atoms that are marked and not spoiled, avoids $\Forb'(\mathcal O)$ and satisfies
$\chi(\gamma(\eta))\ne\theta(y)-\theta(x)$. Each of $x,y$ is a \emph{contact} of one of four kinds: below forward (port
class $A$), below reverse ($A$), above forward ($B$), above reverse ($B$). We extend $\eta$ to an exterior walk, writing
$\rightsquigarrow$ for the fence walks above and using them for the forward state of the atom of a reverse contact. An
\emph{approach} to $x$ from a departure state of its class is
\begin{itemize}
\item below forward: $\operatorname{dep}(p_A)\rightsquigarrow x$, of image $0$;
\item below reverse: $(\operatorname{dep}(p_A)\rightsquigarrow d_{k_1})\,\varsigma_b\,(x^*\rightsquigarrow d_{k_2})^*$, of image $\zeta$;
\item above forward: $(t_{k_3}\rightsquigarrow\operatorname{dep}(p_B)^*)^*\,\varsigma_t\,(t_{k_4}\rightsquigarrow x)$, of image $-\zeta$;
\item above reverse: $(x^*\rightsquigarrow\operatorname{dep}(p_B)^*)^*$, of image $0$.
\end{itemize}
An \emph{exit} from $y$ to the mate of a departure state of its class is
\begin{itemize}
\item below forward: $(y\rightsquigarrow d_{k_1})\,\varsigma_b\,(\operatorname{dep}(p_A)\rightsquigarrow d_{k_2})^*$, of image $\zeta$;
\item below reverse: $(\operatorname{dep}(p_A)\rightsquigarrow y^*)^*$, of image $0$;
\item above forward: $y\rightsquigarrow\operatorname{dep}(p_B)^*$, of image $0$;
\item above reverse: $(t_{k_3}\rightsquigarrow y^*)^*\,\varsigma_t\,(t_{k_4}\rightsquigarrow\operatorname{dep}(p_B)^*)$, of image $-\zeta$.
\end{itemize}
The approach, $\eta$ and the exit form an exterior walk whose type is given by the classes of $x$ and $y$, so its image
is $0$ for types $AB$, $BA$, $\zeta$ for $AA$ and $-\zeta$ for $BB$. Write $\mathrm{tp}(x,y)$ for this image and $\mathrm{ap}(x)$, $\mathrm{ex}(y)$ for the images of approach and exit; then
$\chi(\gamma(\eta))=\mathrm{tp}(x,y)-\mathrm{ap}(x)-\mathrm{ex}(y)$. With the kinds in the order listed, rows for $x$ and columns for $y$,
\[
  \mathrm{tp}=\begin{pmatrix}\zeta&\zeta&0&0\\\zeta&\zeta&0&0\\0&0&-\zeta&-\zeta\\0&0&-\zeta&-\zeta\end{pmatrix},\qquad
  \mathrm{ap}=\begin{pmatrix}0\\\zeta\\-\zeta\\0\end{pmatrix},\qquad
  \mathrm{ex}=\begin{pmatrix}\zeta&0&0&-\zeta\end{pmatrix},
\]
so that
\[
  \bigl(\chi(\gamma(\eta))\bigr)_{x,y}=\begin{pmatrix}0&\zeta&0&\zeta\\-\zeta&0&-\zeta&0\\0&\zeta&0&\zeta\\-\zeta&0&-\zeta&0\end{pmatrix}.
\]
This is exactly $\theta(y)-\theta(x)$, which is $0$ or $\zeta$ for forward $x$ and $-\zeta$ or $0$ for reverse $x$, by the orientation
of $y$. This contradicts the choice of $\eta$, so $\chi$ detects an $AB$ walk or the sum of an $AA$ and a $BB$ walk.
\end{proof}

\subsection{The anchored alternative}\label{sec:app-fence:anchored}

We now fix the dimensions. Let $2a_1=3c_Lc_N+2c_L$ and $w_1=P+1+3c_Lc_N$, let $Q_1$ be the least $Q$ allowed in
\cref{lem:app-fence:wall} for $a_1,w_1$, and put
\begin{equation}\label{eq:app-fence:anchor}
\begin{gathered}
  l=s+(s-1)\,\mathrm{tow}_{500}(\max(128,Q_1)),\qquad v=201(l+m+s+1),\\
  n_0=12v+12,\qquad f=3c_L,\\
  n=1+n_0(v+2m+2f)+\bigl(n_0!\,2^{n_0}\bigr)^2(4v+4m+2f+1).
\end{gathered}
\end{equation}
Let $n_3=c_N+2n_0$, $\tau=4(l+m+c_L+3)$, $2a_3=2\tau+3c_Ln_3$, $w_3=\max(101n+1,3c_Ln_3)$, $r_3=2a_3$ and
$w'_3=w_3\,\abs{G}^{4a_3}$.

\begin{lemma}[Anchored fences]\label{lem:app-fence:anchored}
Let $H$ have a generating family of budget $n$, and let a one-state subgraph $\Xi$ of $\Gamma_H$ contain an
alternating fence $\mathcal F_0$ with $r_3+4n+4$ rows and $w'_3$ columns such that for every set $X$ of at most $n$
vertices the top and the bottom of all but at most $100\abs X$ columns communicate with $\Omega_X$. Then, after shifting by a
potential, some one-state subgraph of $\Gamma_H$ contains a padded fence of label zero with the nail property up to $P$
and a separated family of $c_N$ usable boxes, so that \cref{lem:app-fence:return} applies.
\end{lemma}

\begin{proof}
We show that after a shift $\Xi$ contains a padded fence $\mathcal F$ of label zero with $2a_3$ rows, $w_3$ columns and
buffers of $\tau$ rows, whose columns are subpaths of columns of $\mathcal F_0$ and which has the nail property up to
$P$, and that one of the following holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $c_N$ of the standard boxes of $\mathcal F$ are usable.
\item For some standard box $\mathcal O$ and some set $X_{\mathcal O}$ of at most $m$ vertices, the set $Y_{\mathcal O}$ of states reachable in
$\Gamma_H-X_{\mathcal O}-\Forb(\mathcal O)$ from the surviving states of $\mathcal D_0$, or from those of $\mathcal T_0$, contains no state together with its
mate, and the subgraph of $\Gamma_H-X_{\mathcal O}-\Forb(\mathcal O)$ induced on $Y_{\mathcal O}$ contains a subdivision $\Sigma$ of $\dwall_{Q_1}$ that is
rooted for the generating family.
\end{enumerate}
In case (i) the fence $\mathcal F$ is as claimed. In case (ii) the induced subgraph is a one-state subgraph of $\Gamma_H$,
the budget $n$ is at least $s-1$, and $2a_1\ge3c_Lc_N+2c_L$, $w_1\ge\max(P+1,3c_Lc_N)$; so \cref{lem:app-fence:wall} with
$a_1,w_1,Q_1$, applied to $\Sigma$, gives the fence of the lemma.

\emph{Thinning.} The rows $2n+3,\dots,2n+2+r_3$ of $\mathcal F_0$ with the columns shortened to them form a trimmed
alternating fence with $r_3=2a_3$ rows and $w'_3=w_3\abs{G}^{2r_3}$ columns (its first row is odd). By
\cref{lem:app-fence:thin} we keep $w_3$ of its columns and shift; the result $\mathcal
F$ has label zero, $2a_3$ rows and $w_3$ columns. Its first and last $\tau\ge c_L$ rows are its buffers, and as
$2a_3-2\tau=3c_Ln_3$ and $w_3\ge3c_Ln_3$ it has $n_3$ standard boxes. Each column $C_k$ of $\mathcal F$ is a subpath of a
column of $\mathcal F_0$, its \emph{parent}; distinct columns have distinct parents. By \cref{lem:app-fence:shift} the
hypothesis on $\mathcal F_0$ is unaffected by the shift.

\emph{Anchoring.} Let $\abs X\le n$. We show that every vertex of every column of $\mathcal F$ whose parent survives
$X$ communicates with $\Omega_X$; in particular the top and the bottom of all but at most $\abs X$ columns of $\mathcal F$
communicate with $\Omega_X$. At most $100\abs X$ columns of $\mathcal F_0$ have an end not communicating with $\Omega_X$ and at
most $\abs X$ meet $X$; as $w'_3\ge w_3>101n$, some column $C^0$ of $\mathcal F_0$ survives $X$ and its top and bottom
communicate with $\Omega_X$. The first $2n+2$ rows of $\mathcal F_0$ contain $n+1$ rows of each direction and at most $n$ of
them meet $X$, and likewise the last $2n+2$ rows. Let $C_k$ have a surviving parent $C'$. Going down $C^0$ from its top
to a surviving row among the first $2n+2$ that leads toward $C'$, along it to $C'$, down $C'$ through all of $C_k$ to a
surviving row among the last $2n+2$ that leads toward $C^0$, along it and down $C^0$ to its bottom gives a walk in
$\Gamma_H-X$ through every vertex of $C_k$ (no row is needed if $C'=C^0$). Its ends communicate with $\Omega_X$, hence so
does every vertex of $C_k$. Since $w_3>P$, the nail property up to $P$ follows.

\emph{Reduction.} If $c_N$ standard boxes are usable we are in case (i). Otherwise more than $2n_0$ standard boxes are
not usable, and at least $n_0$ of them have, for some set of at most $m$ vertices, no bottom switch, or at least $n_0$
have no top switch. In the second case replace $\Xi$ by $\Xi^*$ and $\mathcal F$ by the fence with rows
$R_{2a_3+1-i}^*$ and columns $C_j^*$: it is a trimmed alternating fence of label zero (the row $R_{2a_3+1-i}$ is odd
exactly when $i$ is even, and mates reverse it), its tops are the states $d_j^*$ and its bottoms the states $t_j^*$, so
bottom and top switches exchange their roles; the boxes, their forbidden sites, the buffers and the hypothesis are
unchanged. (The boxes are still the standard boxes of the original $\mathcal F$; the argument below uses only that they
are separated squares of side $c_L$ with these forbidden sites.) So let $\mathcal O_1,\dots,\mathcal O_{n_0}$ be standard boxes and $X_1,\dots,X_{n_0}$ sets of at most $m$ vertices such that
$\Gamma_u=\Gamma_H-X_u-\Forb(\mathcal O_u)$ has no walk from $\mathcal D_0$ to $\mathcal D_0^*$. Let $Y_u$ be the set of states reachable in
$\Gamma_u$ from the surviving states of $\mathcal D_0$, and $\Gamma'_u$ the subgraph of $\Gamma_u$ induced on $Y_u$. If $x$ and
$x^*$ were both in $Y_u$, reached from $d_j$ and $d_{j'}$, then $d_j$ would reach $x$ and $x$ would reach $d_{j'}^*$ by
the mate of the second walk, since $\Gamma_u$ is closed under mates; so $Y_u$ contains no mate pair. A walk of
$\Gamma_u$ starting in $Y_u$ stays in $Y_u$.

\emph{What suffices.} We show in the remaining paragraphs that for some $u$ there is a set $S$ of $v$ states of $Y_u$,
each the bottom $d_j$ or the mate $t_j^*$ of the top of a column, of $v$ distinct columns, such that \emph{for every set
$Z$ of at most $l$ states of $Y_u$ some strong component $B_Z$ of $\Gamma'_u-Z$ contains more than $v/2$ states of
$S$}. Granting this, put $\mathcal O=\mathcal O_u$, $X_{\mathcal O}=X_u$, $Y_{\mathcal O}=Y_u$. Two members $B_Z,B_{Z'}$ share a state of $S$, so they form an
intersecting bramble of $\Gamma'_u$, and its order is at least $l+1$ since a set $Z$ of at most $l$ states misses $B_Z$.
As $Q_1\ge2s+1>s\ge1$ and $l+1\ge\max\bigl(s,(s-1)\,\mathrm{tow}_{500}(\max(128,Q_1))\bigr)$, \cref{lem:cycles:rooted} gives a
subdivision $\Sigma$ of $\dwall_{Q_1}$ in $\Gamma'_u$ such that for every set $Z'$ of fewer than $s$ states of $Y_u$ some
ring lies in the strong component of $\Gamma'_u-Z'$ that contains all members missing $Z'$. As $Y_u$ has no mate pair,
$\Sigma$ uses at most one state per vertex. It is rooted: let $\abs X<s$ and let $Z'$ be the set of states of $Y_u$ at
vertices of $X$, so $\abs{Z'}\le\abs X<s\le l$. Some ring $O$ lies in a strong component of $\Gamma'_u-Z'$ containing
$B_{Z'}$, and $B_{Z'}$ contains more than $v/2$ states of $S$. By the anchoring paragraph at most $\abs X<s<v/2$ of the $v$
columns of these states have an end not communicating with $\Omega_X$, so $B_{Z'}$ contains a state communicating with $\Omega_X$
(mates of such ends communicate too). As $\Gamma'_u-Z'$ is a subgraph of $\Gamma_H-X$, the ring $O$ survives $X$ and lies
in $\Omega_X$. This is case (ii).

\emph{Many paths.} The double cover $\Gamma_H$ has a $\mathcal D_0$-to-$\mathcal T_0^*$ linkage $\mathcal L$ of order $n$. Indeed, let $Z$ be a set of fewer
than $n$ states and $X'$ the set of their vertices. Fewer than $w_3$ parents meet $X'$, so some column $C_k$ has a
surviving parent, and by the anchoring paragraph $d_k$ and $t_k$ communicate with $\Omega_{X'}$; a walk from $d_k$ through
$\Omega_{X'}$ to $t_k$ avoids $Z$, and \cref{lem:app-grid:menger} applies. The paths of $\mathcal L$ start at distinct bottoms,
end at distinct tops and are disjoint as sets of states, so a vertex lies on at most two of them.

Below, \emph{transfers} are as in the proof of \cref{lem:app-fence:return}, also in the reverse orientation (a row read in
reverse runs in the opposite direction). Each buffer of $\mathcal F$ has $\tau$ rows, hence at least $2(l+m+c_L+3)$ of
each direction, while a set of at most $l$ states and at most $m$ vertices meets at most $l+m$ rows, even over $H$; so a buffer row of
each direction avoids any such set. A column outside the enlarged column interval of a box $\mathcal O'$ avoids $\Forb(\mathcal O')$, and
so does every buffer row.

\emph{First case: many paths avoid a box.} Suppose that for some $u$ more than $v+2m+2f$ paths of $\mathcal L$ avoid
$\Forb(\mathcal O_u)$. Drop those meeting $X_u$ (at most $2m$) and those whose first or last column lies in the enlarged column
interval of $\mathcal O_u$, which has $f$ columns (at most $2f$). Keep $v$ of the rest, $\pi_\mu$ from $d_{j_\mu}$ to $t_{j'_\mu}$,
and let $S=\set{d_{j_\mu}}$; these are walks of $\Gamma_u$ from surviving bottoms, so they lie in $Y_u$. Let $Z$ be a set of
at most $l$ states of $Y_u$. Call $\mu$ good if $\pi_\mu$ misses $Z$ and the columns $C_{j'_\mu}$ and $C_{j_\mu}$ miss $Z$
and $X_u$. The paths are disjoint and the columns $C_{j'_\mu}$, and also the columns $C_{j_\mu}$, are distinct, so at most
$l+2(l+m)<v/2$ indices are not good. For good $\mu,\mu'$, the walk along $\pi_\mu$ to $t_{j'_\mu}$, down $C_{j'_\mu}$ to a
lower buffer row avoiding $Z\cup X_u$, by a transfer to $C_{j_{\mu'}}$ and down to $d_{j_{\mu'}}$ lies in $\Gamma_u$ and
misses $Z$. It starts in $Y_u$, so it lies in $\Gamma'_u-Z$. So the good states of $S$ lie in one strong component of
$\Gamma'_u-Z$, as required.

\emph{Second case: visit orders.} Otherwise, for every $u$ at most $v+2m+2f$ paths avoid $\Forb(\mathcal O_u)$; discarding them leaves
at least $1+c_R^2(4v+4m+2f+1)$ paths, $c_R=n_0!\,2^{n_0}$, each meeting all the sets $\Forb(\mathcal O_u)$, which are pairwise
disjoint since the boxes are separated. The \emph{visit order} of such a path $\pi$ is the order in which $\pi$ first visits
these $n_0$ sets, together with the orientation (forward or reverse) of the state of each first visit; the \emph{mate visit order}
is the visit order of $\pi^*$. There are at most $c_R^2$ pairs of a visit order and a mate visit order, so at least $4v+4m+2f+2$ paths share
both. In each of the two orders, the boxes with fewer than $\lfloor n_0/3\rfloor$ predecessors are $\lfloor n_0/3\rfloor$ in
number, and $2\lfloor n_0/3\rfloor<n_0$; so some $\mathcal O=\mathcal O_u$ has at least $\lfloor n_0/3\rfloor=4v+4\ge2v$ predecessors in
both orders. From the common class drop the paths meeting $X_u$ (at most $2m$), those whose first or last column lies in
the enlarged column interval of $\mathcal O$ (at most $2f$), and those whose first column meets $X_u$ in the lower buffer or whose
last column meets $X_u$ in the upper buffer (at most $2m$, as the first columns are distinct and so are the last ones).
At least $4v+2$ paths remain.

\emph{Two families of prefixes.} Assign $2v$ distinct predecessors $\mathcal O'_\mu$ of $\mathcal O$ in the visit order to $2v$
distinct remaining paths $\pi_\mu$, and let $\rho_\mu$ be the prefix of $\pi_\mu$ from $d_{j_\mu}$ to its first visit
$z_\mu$ of $\Forb(\mathcal O'_\mu)$. As $\mathcal O'_\mu$ precedes $\mathcal O$, $\rho_\mu$ misses $\Forb(\mathcal O)$; it misses $X_u$, so it lies in $Y_u$.
Keep $v$ of these prefixes whose contacts $z_\mu$ have a common orientation $\iota_1$. In the same way, with the order of the
mate visit order, take $2v$ distinct remaining paths $\pi_\nu$ (they may coincide with the former) and prefixes $\rho'_\nu$ of
$\pi_\nu^*$ from $t_{j'_\nu}^*$ to its first visit $y_\nu$ of $\Forb(\mathcal O''_\nu)$, and keep $v$ of them with a common orientation
$\iota_2$; they miss $\Forb(\mathcal O)$ and $X_u$.

From a forward contact $z$ in $\Forb(\mathcal O')$, the \emph{continuation} goes down its column, or for a vertex of a row gap of
$\mathcal O'$ along the row to the next crossing and then down that column, to the bottom; from a reverse contact it goes in the
reverse orientation up the column, or back along the row gap to the previous crossing and up, to the mate of the top. It
uses only vertices of crossings and gaps whose column indices lie in the box column interval of $\mathcal O'$. The boxes
$\mathcal O'_\mu$ are distinct and separated, so a vertex lies on at most one continuation of the first family, and none meets
$\Forb(\mathcal O)$; the same holds for the second family.

For a set $Z$ of at most $l$ states of $Y_u$, say that a subgraph \emph{misses $Z$ over $H$} if it has no state over
the vertex of a state of $Z$; the walks below may run in the reverse orientation, through mates, so this is the condition
we need. Call $\mu$ \emph{good} if $\rho_\mu$ and its continuation miss $Z$ over $H$ and miss $X_u$, and the lower buffer
part of $C_{j_\mu}$ misses $Z$ over $H$; call $\nu$ good if $\rho'_\nu$ and its continuation miss $Z$ over $H$ and miss
$X_u$, and the upper buffer part of $C_{j'_\nu}$ misses $Z$ over $H$. In each family at most $2l+(l+m)+l\le4(m+l)<v/2$ indices are
not good: a vertex lies on at most two paths of $\mathcal L$, on at most one continuation and on at most one of the columns. A good $\mu$ with $\iota_1$ forward continues from $z_\mu$ down to a lower buffer row missing $Z$ over $H$ and missing $X_u$,
transfers to $C_{j_{\mu'}}$ and goes down to $d_{j_{\mu'}}$, for every good $\mu'$. With $\iota_1$ reverse it continues up
to an upper buffer row missing $Z$ over $H$ and missing $X_u$, transfers in reverse and goes up $C_{j'_\nu}$ in reverse to $t_{j'_\nu}^*$, for
every good $\nu$. Likewise a good $\nu$ reaches $t^*_{j'_{\nu'}}$ for every good $\nu'$ if $\iota_2$ is reverse, and
$d_{j_\mu}$ for every good $\mu$ if $\iota_2$ is forward (through the lower buffer). All these walks lie in $\Gamma_u$
and miss $Z$ over $H$, hence miss $Z$; with $Z=\emptyset$ every index is good unless its prefix or continuation meets $X_u$.

If $\iota_1$ is forward, take $S=\set{d_{j_\mu}}$: the good states of $S$ reach each other. If $\iota_1$ is reverse,
then with $Z=\emptyset$ some $\mu$ is good and reaches every $t_{j'_\nu}^*$ (the upper buffer parts of these columns miss
$X_u$), so these states and the prefixes $\rho'_\nu$ lie in $Y_u$. If moreover $\iota_2$ is reverse, take $S=\set{t_{j'_\nu}^*}$: the good states of $S$ reach each other.
If $\iota_2$ is forward, take $S=\set{d_{j_\mu}}$ and fix a good $\nu$: every good $d_{j_\mu}$ reaches $t^*_{j'_\nu}$, which
reaches every good $d_{j_{\mu'}}$. In each case the walks start in $Y_u$, so the good states of $S$, more than $v/2$ of
them, lie in one strong component of $\Gamma'_u-Z$. This proves what suffices, and the lemma.
\end{proof}

\section{Labels of words after bounded deletion}\label{app:words}

This appendix proves \cref{thm:cycles:words}(i). The first part extracts an alternating fence on a mate-free subgraph
of the double cover from a path that carries many well-connected vertices (\cref{lem:app-words:marked}). The second part
proves the theorem from a minimal counterexample, using \cref{lem:app-words:marked}, the fence and return-network
lemmas of \cref{app:fence} and the cut theorem \cref{thm:cycles:cut}.

\subsection{Conventions}\label{sec:app-words:conv}

Throughout, $H$ is a signed graph with end signs $\epsilon_e,\epsilon'_e$ and edge signs $\sigma(e)=-\epsilon_e\epsilon'_e$ as in \cref{sec:signed},
with at most $q$ vertex-disjoint unbalanced cycles, and $\Gamma_H$ is its double cover, with states $(v,\pm1)$ and the
two arcs $(u,\epsilon_e)\to(v,-\epsilon'_e)$ and $(v,\epsilon'_e)\to(u,-\epsilon_e)$ for an edge $e=uv$. Paths and linkages of $\Gamma_H$ are taken
in the digraph $\Gamma_H$, whose vertices are the states; so the paths of a linkage share no state. A state $(v,\epsilon)$
\emph{lies over} $v$. Two subgraphs of $\Gamma_H$ \emph{meet over $H$} if some vertex of $H$ has a state in each, and are
\emph{disjoint over $H$} otherwise. A subgraph of $\Gamma_H$ is \emph{mate-free} if it contains at most one state over
each vertex. The \emph{mate} $\Psi^*$ of a subgraph $\Psi$ consists of the mates of its states and arcs; for a path
$P$, $P^*$ is a path traversed in the opposite direction, and $P,P^*$ are the two \emph{traversals} of $P$. A subgraph is
\emph{mate-closed} if it equals its mate. Deleting a vertex set $X$ of $H$ deletes all states over $X$; we write
$\Gamma_H-X$ for $\Gamma_{H-X}$.

Some vertices of $H$ will be \emph{marked}; a \emph{marked state} is a state over a marked vertex, so the mate of a
marked state is marked. A family of walks of $\Gamma_H$ has \emph{congestion at most $c$ over $H$} if for every vertex $v$
of $H$ the number of pairs $(Q,x)$ with $Q$ in the family and $x$ a visit of $Q$ to a state over $v$ is at most $c$. We
use the $(a,b)$-fences of \cref{sec:app-grid:defs}: $2a$ rows, $b$ columns, tops $a_j$ and bottoms $b_j$. An
\emph{anchoring} of a fence in $\Gamma_H$ consists of a \emph{head} for every column, a path of $\Gamma_H$ from a marked state
to its top, and a \emph{tail}, a path of $\Gamma_H$ from its bottom to a marked state; its congestion is the larger of the
congestions over $H$ of the family of heads and of the family of tails.

\begin{lemma}[Signs along the double cover]\label{lem:app-words:sign}
A walk of $\Gamma_H$ from $(u,\epsilon)$ to $(v,\epsilon')$ projects to a walk of $H$ from $u$ to $v$ whose product of edge signs is
$\epsilon\epsilon'$. A closed walk of $H$ with sign product $-1$ contains an unbalanced cycle whose vertices lie on the walk. A
directed cycle of $\Gamma_H$ that is mate-free projects to a cycle of $H$ whose edge set is a word with the same label.
\end{lemma}

\begin{proof}
The arc $(u,\epsilon_e)\to(v,-\epsilon'_e)$ multiplies the second coordinate by $-\epsilon_e\epsilon'_e=\sigma(e)$, and so does its mate arc; this
gives the first sentence. The second sentence is \cref{lem:app-cut:closed}(a), for a signed graph without
ports. For the last sentence, a mate-free directed cycle visits distinct vertices of
$H$ and uses one arc of each of its edges, so it projects to a cycle. It enters a state $(v,\epsilon)$ along an edge whose end
sign at $v$ is $-\epsilon$ and leaves it along an edge with end sign $\epsilon$, so the signed degree of its edge set is zero at every
vertex.
\end{proof}

\subsection{Linking marks and counting losses}

From here to the end of \cref{sec:app-words:marked} we assume the following hypothesis.
\begin{itemize}
\item[(M)] $M$ is a mate-free path of $\Gamma_H$ that visits states over $d$ marked vertices (the \emph{marks}), no other vertex is marked, and
for every vertex set $X$ of $H$ with $\abs X<d$ a nonempty subgraph $\Omega_X$ of $\Gamma_H-X$ is given such that at
least $d-\abs X$ marks lie outside $X$ and have both their states communicating in $\Gamma_H-X$ with every state of
$\Omega_X$.
\end{itemize}
A mark with this property is \emph{good} for $X$; at most $\abs X$ marks are not.

\begin{lemma}[Linking marks]\label{lem:app-words:link}
Assume \textup{(M)}. Let $S$ and $T$ each consist of one state over each of $m\le d$ distinct marks. Then $\Gamma_H$
has an $S$-to-$T$ linkage of order $m$.
\end{lemma}

\begin{proof}
Let $Z$ be a set of fewer than $m$ states and $X$ the set of vertices under $Z$, so $\abs X<m\le d$. At most $\abs X<m$
marks are not good for $X$, so some state $x\in S$ and some $y\in T$ lie over good marks. Both communicate with the
states of $\Omega_X$ in $\Gamma_H-X$, which avoids $Z$, so $\Gamma_H-Z$ has a walk from $x$ through a state of $\Omega_X$ to $y$.
\Cref{lem:app-grid:menger} gives the linkage.
\end{proof}

\begin{lemma}[Losses after deletion]\label{lem:app-words:loss}
Assume \textup{(M)}. Let a fence in $\Gamma_H$ have columns that are pairwise disjoint over $H$ and an anchoring of
congestion at most $10$. Let $X$ be a vertex set of $H$ with $\abs X<d$. Then for all but at most $41\abs X$ columns
the column survives in $\Gamma_H-X$, and its top and its bottom communicate with every state of $\Omega_X$ there.
\end{lemma}

\begin{proof}
A column is lost if $X$ meets it, its head or its tail over $H$, or if its head starts or its tail ends at a mark that
is not good for $X$. The columns are disjoint over $H$, so at most $\abs X$ of them meet $X$. By the congestion bound at
most $10\abs X$ heads and at most $10\abs X$ tails meet $X$, and since at most $\abs X$ marks are not good, at most
$10\abs X$ heads start and at most $10\abs X$ tails end over such marks. This loses at most $41\abs X$ columns. Any
other column survives; its head runs in $\Gamma_H-X$ from a state of a good mark to the top, the column runs from the top to the
bottom, and the tail runs from the bottom to a state of a good mark. These states communicate with $\Omega_X$, so the top
and the bottom are reachable from $\Omega_X$ and reach $\Omega_X$.
\end{proof}

\subsection{Rounding to mate-free paths}

\begin{lemma}[Rounding]\label{lem:app-words:round}
Let $\Psi$ be a mate-closed subgraph of $\Gamma_H$ and $S$ a set of states of $\Psi$ containing at most one state
over each vertex. If $\Psi$ has an $S$-to-$S^*$ linkage of order $n$, then $\Psi$ has at least $(n-q)/2$ mate-free
$S$-to-$S^*$ paths that are pairwise disjoint over $H$.
\end{lemma}

\begin{proof}
\emph{An auxiliary graph.} Let $\Upsilon$ be the undirected multigraph on the states of $\Psi$ with one \emph{baseline} edge
$\set{x,x^*}$ for every pair of mate states and a \emph{step} edge $\set{x,y^*}$ for every pair $\set{xy,y^*x^*}$ of mate arcs of
$\Psi$; the arc $y^*x^*$ gives the same pair, and $x\ne y^*$ since $x$ and $y$ lie over distinct vertices. Each
step edge $\set{x,y^*}$ \emph{realizes} the arcs $xy$ and $y^*x^*$. If the arc $xy$ comes from the edge $e$ of $H$, then
by \cref{lem:app-words:sign} the second coordinate of $y^*$ is $-\sigma(e)$ times that of $x$; along a baseline it is
multiplied by $-1$.

\emph{A fractional solution.} Let $\mathcal P$ be the linkage. Give every step edge the value $\tfrac12$ for each
traversal by a path of $\mathcal P$ of an arc it realizes. The \emph{load} of a state $x$ is the sum of the values of
the step edges at $x$; it equals $\tfrac12$ times the number of paths of $\mathcal P$ leaving $x$ plus $\tfrac12$ times
the number arriving at $x^*$, so it is at most $1$. Since $S\cap S^*=\emptyset$, no path is trivial, and conservation
along the paths shows that the load of $x$ exceeds the load of $x^*$ by $\tfrac12[x\text{ starts a path}]+\tfrac12[x^*
\text{ ends a path}]$ if $x\in S$, and that the two loads agree if $x,x^*\notin S\cup S^*$. Give the baseline $\set{x,x^*}$
the value $1$ minus the larger of the two loads, and give every $x^*\in S^*$ a \emph{slack} equal to the remaining
deficit, the difference of the loads. Then every state has total value $1$ on its edges and slack, and the slacks sum to
$\tfrac12n+\tfrac12n=n$.

\emph{An extreme solution.} Consider the nonnegative solutions of these equations, one per state: the edges at $x$ and
the slack at $x$ (if $x\in S^*$) sum to $1$. They form a nonempty compact set, so some solution maximizes the total
slack, which is at least $n$; take one with the fewest positive variables. If the columns of its positive variables
(the vector $e_x+e_y$ for an edge $\set{x,y}$, the vector $e_x$ for a slack at $x$) satisfied a nontrivial linear
relation, its coefficients would take both signs, since these columns are nonzero and nonnegative. Moving along it keeps
the equations, so the total slack would be unchanged (otherwise one direction increases it), and moving until a
positive variable vanishes would give an optimal solution with fewer positive variables. So these columns are
independent. A component of the support with $p'$ states then has at most $p'$ positive edges and slacks and at least
$p'-1$ edges, so it is a tree with at most one slack, or it contains exactly one cycle and no slack; a cycle of even length would
give a relation with alternating coefficients, so the cycle has odd length. A leaf without slack has its edge at value $1$,
so its neighbor has no other positive variable; hence a tree component is one edge of value $1$ or one state with slack
$1$, and a component with a cycle is a cycle of odd length, whose equations force the value $\tfrac12$ on all its edges.

\emph{Integral up to $q$ defects.} While two of the cycles of odd length contain $x$ and $x^*$ respectively, replace their values
by the value $1$ on the baseline $\set{x,x^*}$ and on a perfect matching of each of the two paths that remain; these
paths have an even number of states. The equations and the slacks are kept. Afterwards the remaining cycles of odd length lie over
pairwise disjoint vertex sets. Going once around a cycle of odd length multiplies the second coordinate by $(-1)^{\ell}\prod
\sigma(e)$, the product over its step edges, where $\ell$ is odd; this equals $1$, so the step edges, read in order,
project to a closed walk of $H$ with sign product $-1$. By \cref{lem:app-words:sign} each contains an unbalanced
cycle, and these cycles are vertex-disjoint, so at most $q$ cycles of odd length remain. In each, leave one state uncovered (a
\emph{defect}) and match the others. Now every state is covered exactly once by an edge of a matching $\mathcal M_1$, by a slack
of value $1$, or is a defect, with at least $n$ slacks and at most $q$ defects.

\emph{Paths.} In the symmetric difference of $\mathcal M_1$ with the set of all baselines, slack states and defects have
degree one and all other states degree two or zero, so its components are paths, between slack states or defects, and
cycles. At least $(n-q)/2$ paths join two slack states. Such a path starts at a slack state $y_0\in S^*$ with the
baseline $\set{y_0,y_0^*}$ and then alternates step edges of $\mathcal M_1$ and baselines: $y_0,y_0^*,w_1,w_1^*,\dots,w_k,w_k^*$
with $w_k^*\in S^*$ a slack state. The step edge $\set{w_{i-1}^*,w_i}$ (with $w_0=y_0$) realizes an arc
$w_{i-1}^*w_i^*$ of $\Psi$, so $y_0^*w_1^*\dots w_k^*$ is a directed walk of $\Psi$ from $S$ to $S^*$, with
$k\ge1$ because $S\cap S^*=\emptyset$. Its states lie over the distinct vertices of the distinct baselines of the
component, so it is a mate-free path, and paths from distinct components are disjoint over $H$.
\end{proof}

\subsection{Dense contacts}

We fix integers $b_0,r_0\ge2$ and put
\[
  s_0=\max(b_0,r_0,2),\quad h=\max(2,k_{s_0},w_{s_0}+2s_0),\quad z=2k_{s_0}h!+w_{s_0},
\]
\[
  m_1=h^{2^z},\qquad m_2=m_1(z+1)(m_1z3^z)^z,
\]
with $k_{s_0}$ and $w_{s_0}$ as in \cref{lem:cycles:fence}. For $0<\eta\le1$ and an integer $n\ge8z/\eta$ put
\[
  m_0=m_1+z+2nm_2+1,\qquad c_{\mathrm d}(n,\eta)=5n+4\bigl\lceil m_0(8/\eta)^z\bigr\rceil .
\]
Let $\Psi$ be a mate-closed subgraph of $\Gamma_H$. A family $\mathcal R$ of \emph{references} in $\Psi$ is a
family of mate-free paths of $\Psi$, pairwise disjoint over $H$, each with a head (a path of $\Gamma_H$ from a marked
state to its first state) and a tail (from its last state to a marked state), such that the heads and the tails each
have congestion at most $4$ over $H$. The \emph{weight} of an arc of $\Psi$ is $0$ if it lies on a traversal of a
reference and $1$ otherwise, and the weight of a path is the sum over its arcs. For a set $S$ of states of $\Psi$ with
at most one state over each vertex, a \emph{lightest} $S$-to-$S^*$ linkage of order $n$ is one of least total weight
among the $S$-to-$S^*$ linkages of $\Psi$ of order $n$. A reference is \emph{dense} for such a linkage $\mathcal P$
if it meets at least $\eta n$ paths of $\mathcal P$ over $H$.

\begin{lemma}[Anchored fence from dense contacts]\label{lem:app-words:dense}
Let $0<\eta\le1$, $n\ge8z/\eta$, let $\Psi$, $S$ and $\mathcal R$ be as above, and let $\mathcal P$ be a lightest
$S$-to-$S^*$ linkage of order $n$ in $\Psi$. If more than $c_{\mathrm d}(n,\eta)$ references are dense for $\mathcal P$,
then a mate-free subgraph of $\Psi$ contains an $(r_0,b_0)$-fence with an anchoring of congestion at most $6$.
\end{lemma}

\begin{proof}
We attach to the states two times, antisymmetric under mates, that order the contacts of $\mathcal P$ with the
references; contacts of one sign of time then form a mate-free configuration in which the argument of
\cref{lem:app-grid:dense} produces ordered traversals.

\emph{The network.} Let $\mathcal N$ have nodes $x^-,x^+$ for the states $x$ of $\Psi$, a source $\mathsf o$ and a
sink $\mathsf o'$, and the arcs $x^-x^+$ (capacity $1$, weight $0$), $x^+y^-$ for every arc $xy$ of $\Psi$ (capacity
$2n+1$, the weight of $xy$), $\mathsf ox^-$ for $x\in S$ and $x^+\mathsf o'$ for $x\in S^*$ (capacity $1$, weight $0$). A
flow of value $n$ from $\mathsf o$ to $\mathsf o'$ is \emph{feasible} if it respects the capacities. The map $\varphi$
with $\varphi(x^-)=(x^*)^+$, $\varphi(x^+)=(x^*)^-$, $\varphi(\mathsf o)=\mathsf o'$ and $\varphi(\mathsf o')=\mathsf o$
maps every arc to an arc with the same capacity and weight in the opposite direction: $x^+y^-$ goes to the arc of
$y^*x^*$, a traversal of a reference goes to a traversal of a reference, and the source arcs at $S$ go to the sink arcs at
$S^*$. For a feasible flow $f$, $f^\varphi(a)=f(\varphi(a))$ is a feasible flow of the same value and weight.

The flow $f$ of $\mathcal P$ has least weight among all feasible flows, fractional ones included. Indeed, a least-weight
feasible flow exists by compactness; take one with as many arcs of integral value as possible. If some arc value were
fractional, then at every node the fractional arcs would number zero or at least two, since the flow conservation at a
node has an integer right-hand side, so they would contain a cycle of the underlying undirected graph. Pushing
$\pm\tau$ around this cycle keeps feasibility for small $\tau$ of either sign, so its weight is zero, and pushing
until an arc value on it becomes an integer gives a least-weight flow with more integral arcs. An integral feasible flow
of value $n$ consists of $n$ paths from $\mathsf o$ to $\mathsf o'$, disjoint by the unit capacities, and of cycles of
nonnegative weight, so its weight is at least that of a linkage of order $n$, and $f$ has least weight.

\emph{Times.} Let $\bar f=\tfrac12(f+f^\varphi)$, again a least-weight feasible flow, with $\bar f\circ\varphi=\bar f$. Its residual
digraph has an arc $\xi\zeta$ of weight $\operatorname{wt}(a)$ for every arc $a=\xi\zeta$ of $\mathcal N$ with $\bar f(a)$ below its capacity,
and an arc $\zeta\xi$ of weight $-\operatorname{wt}(a)$ for every such $a$ with $\bar f(a)>0$. It has no directed cycle of negative weight, since
pushing a small amount of flow around one would lower the weight. Let $\theta(\xi)$ be the least weight of a residual path
ending at $\xi$ (the trivial path included); then $\theta(\zeta)\le\theta(\xi)+c$ for every residual arc $\xi\zeta$ of
weight $c$, since a walk ending at $\zeta$ has weight at least that of the path obtained by deleting its cycles. As $\bar f\circ\varphi=\bar f$,
$\varphi$ maps residual arcs to residual arcs of the same weight in the opposite direction, so $-\theta\circ\varphi$ has
the same property, and so does $\bar\theta=\tfrac12(\theta-\theta\circ\varphi)$, which satisfies $\bar\theta\circ\varphi=
-\bar\theta$. Put $t^-(x)=\bar\theta(x^-)$ and $t^+(x)=\bar\theta(x^+)$; then
\begin{equation}\label{eq:app-words:anti}
  t^-(x^*)=-t^+(x)\qquad\text{for every state }x .
\end{equation}
For an arc $a=\xi\zeta$ of $\mathcal N$, $\bar f(a)>0$ gives $\bar\theta(\zeta)\ge\bar\theta(\xi)+\operatorname{wt}(a)$, and $\bar f(a)$ below
capacity gives $\bar\theta(\zeta)\le\bar\theta(\xi)+\operatorname{wt}(a)$. The flow $\bar f$ is at least $\tfrac12$ on every arc of
$f$, and at most $1$ on every arc $x^+y^-$, since all flow through $y^-$ leaves along $y^-y^+$. Hence:
\begin{enumerate}[label=(T\arabic*)]
\item\label{it:app-words:mono} along every path of $\mathcal P$, read as a path $\mathsf o,x_1^-,x_1^+,\dots,x_\ell^+,
\mathsf o'$ of $\mathcal N$, $\bar\theta$ is nondecreasing, and it increases by at least $1$ across every arc of weight
$1$; in particular $t^-(x)\le t^+(x)$ for the states of $\mathcal P$;
\item\label{it:app-words:ref} $t^-(y)\le t^+(x)$ for every arc $xy$ on a traversal of a reference;
\item\label{it:app-words:jump} if $t^-(x)<t^+(x)$, then $\bar f(x^-x^+)=1$, so $x$ lies on a path of $\mathcal P$.
\end{enumerate}
For a real number $\alpha$ let $Y_\alpha$ be the set of states $x$ with $t^-(x)\le\alpha<t^+(x)$ and $Y'_\alpha$ the set
with $t^-(x)<\alpha\le t^+(x)$. By \ref{it:app-words:jump} their states lie on paths of $\mathcal P$, and along such a
path $x_1,\dots,x_\ell$ we have $t^-(x_1)\le t^+(x_1)\le t^-(x_2)\le\dots$ by \ref{it:app-words:mono}, so the intervals
$[t^-(x_i),t^+(x_i))$ are pairwise disjoint, and so are the intervals $(t^-(x_i),t^+(x_i)]$. Hence
\begin{equation}\label{eq:app-words:strad}
  \abs{Y_\alpha}\le n\quad\text{and}\quad\abs{Y'_\alpha}\le n .
\end{equation}
Since the references are disjoint over $H$, at most $n$ references meet $Y_\alpha$ over $H$.

A \emph{contact} of a path $P\in\mathcal P$ with a reference $R$ is a state of $P$ over a vertex of $R$.
\begin{enumerate}[label=(T\arabic*),resume]
\item\label{it:app-words:sep} If a contact $x$ of $P$ with $R$ precedes on $P$ a contact $y$ of $P$ with another
reference $R'$, then $t^-(y)\ge t^+(x)+1$.
\end{enumerate}
Indeed, let $x'$ be the last state of the subpath $P[x,y]$ over a vertex of $R$ and $y'$ its successor on $P$. If the
arc $x'y'$ lay on a traversal of a reference, this reference would be $R$, the references being disjoint over $H$, and $y'$
would lie over $R$. So $x'y'$ has weight $1$, and \ref{it:app-words:mono} gives $t^-(y)\ge t^-(y')\ge t^+(x')+1\ge
t^+(x)+1$.

\emph{A mate-free configuration.} By \cref{eq:app-words:strad} at most $2n$ references meet $Y_0\cup Y'_0$ over $H$. If
two contacts $x,y$ of a path $P$ with distinct references, $x$ first, both had a time equal to $0$, then $t^+(x)\ge0$
and \ref{it:app-words:sep} would give $t^-(y)\ge1$; so each path of $\mathcal P$ has contacts with a time equal to $0$
with at most one reference. Discard the at most $3n$ references meeting $Y_0\cup Y_0'$ over $H$ or having such a contact.
More than $c_{\mathrm d}(n,\eta)-3n\ge4\lceil m_0(8/\eta)^z\rceil$ dense references remain. A contact $x$ with a remaining
reference has $t^-(x)\le t^+(x)$, neither equal to $0$, and $x\notin Y_0$, so both times are positive or both are
negative; this is the \emph{sign} of $x$. The contact lies on one of the two traversals of the reference. For each
remaining dense reference $R$ choose a traversal $\hat R\in\set{R,R^*}$ and a sign such that at least $\eta n/4$ paths of
$\mathcal P$ have a contact on $\hat R$ of that sign; then choose a set $\mathcal R_2$ of more than
$\lceil m_0(8/\eta)^z\rceil$ of these references with the same sign $\epsilon$ and the same choice between $R$ and
$R^*$. The \emph{retained} contacts are the contacts on some $\hat R$, $R\in\mathcal R_2$, of sign $\epsilon$. The
\emph{hull} $P^h$ of $P\in\mathcal P$ is the subpath of $P$ from its first to its last retained contact (if any), and the
hull $Q_R$ of $R\in\mathcal R_2$ is the subpath of $\hat R$ from its first to its last retained contact.

All states of all hulls have both times of sign $\epsilon$. On path hulls this follows from \ref{it:app-words:mono},
from the first retained contact if $\epsilon>0$ and from the last if $\epsilon<0$. Let $\epsilon>0$ and let $y$ immediately precede
$y'$ on $\hat R$ with $t^-(y')>0$. Then $t^+(y)\ge t^-(y')>0$ by \ref{it:app-words:ref}, and $y\notin Y_0$ gives
$t^-(y)>0$; starting at the last retained contact, all states of $Q_R$ have both times positive. Let $\epsilon<0$ and
let $y$ immediately follow $y'$ on $\hat R$ with $t^+(y')<0$. Then $t^-(y)\le t^+(y')<0$, and $y\notin Y'_0$ gives $t^+(y)<0$;
starting at the first retained contact, all states of $Q_R$ have both times negative. By \cref{eq:app-words:anti} the mate
of a state with both times of sign $\epsilon$ has both times of sign $-\epsilon$, so the union of all hulls is mate-free.
A common state of a path hull and a reference hull $Q_R$ is a retained contact on $\hat R$.

\emph{Sampling horizontals.} Choose $z$ distinct paths of $\mathcal P$ uniformly at random. For $R\in\mathcal R_2$ at least
$a_R\ge\eta n/4\ge2z$ paths have a retained contact on $\hat R$, so all chosen paths do with probability at least
$\prod_{i<z}(a_R-i)/(n-i)\ge((a_R-z)/n)^z\ge(\eta/8)^z$. The expected number of such $R$ exceeds $m_0$, so we may fix
paths $P_1,\dots,P_z$ and a set $\mathcal C\subseteq\mathcal R_2$ of more than $m_0$ references with a retained contact
on each $P_i$. The \emph{horizontals} are the hulls $P_i^h$; each hull $Q_R$, $R\in\mathcal C$, meets each of them.
Write $\Xi$ for the union of the horizontals and the hulls $Q_R$, $R\in\mathcal C$; it is mate-free. By
\ref{it:app-words:sep}, if a common state $x$ of $P_i^h$ and $Q_R$ precedes a common state $y$ of $P_i^h$ and $Q_{R'}$
on $P_i^h$ with $R\ne R'$, then $t^-(y)\ge t^+(x)+1$.

\emph{Sampling references and histories.} Choose an ordered list of $m_1$ distinct references of $\mathcal C$ uniformly
at random, and write $Q_1,\dots,Q_{m_1}$ for their hulls. A \emph{formal history} is a sequence
$((\iota_1,i_1,\xi_1),\dots,(\iota_\ell,i_\ell,\xi_\ell))$ with $1\le\ell\le z$, distinct $\iota_\lambda\in\set{1,\dots,
m_1}$, $i_\lambda\in\set{1,\dots,z}$ and $\xi_\lambda\in\set{\mathrm{before},\mathrm{after},\mathrm{free}}^{\lambda-1}$.
Given the sample, it defines recursively states $v_\lambda$ and levels $\alpha_\lambda=t^+(v_\lambda)$: the piece
$\pi_\lambda$ is the set of states of $P_{i_\lambda}^h$ that lie at or before $v_{\lambda'}$ for each $\lambda'<\lambda$
with $\xi_\lambda(\lambda')=\mathrm{before}$ and after $v_{\lambda'}$ for each $\lambda'$ with $\xi_\lambda(\lambda')=
\mathrm{after}$ (a subpath of $P_{i_\lambda}^h$; a condition with $v_{\lambda'}$ not on $P_{i_\lambda}^h$ is ignored),
and $v_\lambda$ is the last common state of $\pi_\lambda$ and
$Q_{\iota_\lambda}$; the level $\alpha_\ell$ is undefined if some $v_\lambda$ is. So $\alpha_\ell$ depends only on
$Q_{\iota_1},\dots,Q_{\iota_\ell}$. There are at most $(z+1)(m_1z3^z)^z$ formal histories, hence at most $m_2$
pairs of a formal history and an index $\iota\notin\set{\iota_1,\dots,\iota_\ell}$. For such a pair, conditionally on
$Q_{\iota_1},\dots,Q_{\iota_\ell}$ the reference of index $\iota$ is uniform among at least $\abs{\mathcal C}-z>m_0-z$
references, of which at most $n$ meet $Y_{\alpha_\ell}$ over $H$. Since $m_2n/(m_0-z)<1$, we may fix a sample such
that for every formal history with a defined level $\alpha_\ell$ and every index $\iota\notin\set{\iota_1,\dots,\iota_\ell}$
the reference of index $\iota$ does not meet $Y_{\alpha_\ell}$ over $H$. If it does not, then by \ref{it:app-words:ref} the
states $y$ of $Q_\iota$ with $t^-(y)\le\alpha_\ell$ form a final segment of $Q_\iota$.

\emph{Extraction.} We maintain a \emph{pool} $\mathcal I$ of indices of the sample, a list $\pi_1,\dots,\pi_{N_{\mathrm{act}}}$ of
\emph{active} pieces and a set of \emph{finished} pieces, all pairwise disjoint subpaths of horizontals, such that every
pool hull meets every piece, every pool hull $Q$ meets $\pi_1,\dots,\pi_{N_{\mathrm{act}}}$ in this order (all common states of $Q$ with
$\pi_\lambda$ precede on $Q$ all its common states with $\pi_{\lambda+1}$), and on every finished piece the
\emph{intervals} of the pool hulls, the subpaths of the piece spanning its common states with them, are pairwise disjoint.
Every piece arises from a horizontal by the cuts described below; its formal history lists the cuts it descends from and
the side it lies on. Initially the pool is $\set{1,\dots,m_1}$ and there are no pieces. Put $N_\lambda=h^{2^{z-\lambda}}$
and perform operations $\lambda=1,2,\dots$ as long as $2N_{\mathrm{fin}}+N_{\mathrm{act}}<z$; before operation $\lambda$ the
pool has $N_{\lambda-1}=N_\lambda^2$ indices (with $N_0=m_1$). If $N_{\mathrm{act}}=0$, start the list with a horizontal not used
before. Then let $\pi=\pi_{N_{\mathrm{act}}}$, take the pool interval on $\pi$ with the earliest last state, and remove it together with
all remaining pool intervals meeting it; repeat with the remaining intervals.
\begin{itemize}
\item If $N_\lambda$ intervals are taken this way, they are pairwise disjoint: keep $N_\lambda$ of their indices as the
pool, and move $\pi$ to the finished pieces.
\item Otherwise fewer than $N_\lambda$ rounds removed all $N_\lambda^2$ intervals, and since $(N_\lambda-1)N_\lambda<
N_\lambda^2$ some round, with pivot interval of index $\iota_0$ and last state $v$, removed at least $N_\lambda$ others.
These meet the pivot interval and end no earlier than it. Their ends differ from $v$, which lies on the pivot hull
only, so each of them starts before $v$ and ends after $v$, and its hull has common states with $\pi$ strictly before
and strictly after $v$. Keep $N_\lambda$ of their indices as the pool, and
replace $\pi$ in the list by its part after $v$, followed by its part up to $v$.
\end{itemize}
In the second case let $\alpha=t^+(v)$. A common state $y$ of $\pi$ with a kept hull satisfies $t^-(y)\ge\alpha+1$ if it
follows $v$ and $t^-(y)\le t^+(y)\le\alpha-1$ if it precedes $v$. The formal history of the cut consists of the cuts the
piece $\pi$ descends from, followed by this cut; its pivots were removed from the pool, so the kept indices are not
among them, and their hulls avoid $Y_\alpha$. On a kept hull the states with $t^-\le\alpha$ thus form a final segment,
so it meets the part after $v$ before the part up to $v$, and the list order is kept. The other invariants are clear.
Every operation raises $2N_{\mathrm{fin}}+N_{\mathrm{act}}$ by at least one and uses at most one new horizontal, so at most $z$
operations are performed, and at the end the pool has at least $N_z=h$ indices and there are at least $w_{s_0}$ active pieces
or at least $k_{s_0}h!$ finished ones, since $z=2k_{s_0}h!+w_{s_0}$.

\emph{The fence.} If there are at least $w_{s_0}$ active pieces, let $\Pi_1,\dots,\Pi_{k_{s_0}}$ be the hulls of $k_{s_0}$ pool indices and
$C_1,\dots,C_{w_{s_0}}$ the first $w_{s_0}$ active pieces. Otherwise choose $h$ pool indices; on each finished piece their intervals
are disjoint and occur in one of at most $h!$ orders, so some $k_{s_0}$ finished pieces $\Pi_1,\dots,\Pi_{k_{s_0}}$ induce the same order
$Q_{(1)},\dots,Q_{(h)}$; let $C_i=Q_{(s_0+i)}$ for $i=1,\dots,w_{s_0}$. In both cases the $\Pi_j$ are pairwise disjoint paths of
$\Xi$, the $C_i$ are pairwise disjoint paths of $\Xi$, every $C_i$ meets every $\Pi_j$, and on every $\Pi_j$ all common states
with $C_i$ precede all common states with $C_{i+1}$. By \cref{lem:cycles:fence} the digraph $\Xi$ contains an
$(s_0,s_0)$-fence whose tops are first states and whose bottoms are last states of the paths $\Pi_j^0$, on distinct $\Pi_j$
since the columns are disjoint. Its rows $1,\dots,2r_0$ and columns $1,\dots,b_0$ form an $(r_0,b_0)$-fence in the
mate-free subgraph $\Xi$ of $\Psi$, with the same tops and bottoms.

\emph{The anchoring.} For $R\in\mathcal R_2$ the traversal $\hat R$ has a head and a tail: those of $R$ if $\hat R=R$, the
mates of the tail and of the head of $R$ if $\hat R=R^*$. As all of $\mathcal R_2$ made the same choice, these heads, and
these tails, have congestion at most $4$ over $H$. In the first case a top $a$ lies on a hull $Q_R=\Pi_j$; its head is the
head of $\hat R$ followed by the subpath of $\hat R$ from its first state to $a$. In the second case a top $a$ is the first
common state of a finished piece $\Pi_j$ with $C_1\cup\dots\cup C_{w_{s_0}}$, so on $\Pi_j$ it follows the intervals of
$Q_{(1)},\dots,Q_{(s_0)}$; assign to the $s_0$ tops distinct indices $\rho\le s_0$, and let the head of $a$ be the head of
the traversal of $Q_{(\rho)}$, followed by that traversal up to a common state $x$ of $Q_{(\rho)}$ and $\Pi_j$, followed by
$\Pi_j$ from $x$ to $a$. Tails are defined symmetrically, using the traversals of the references after the bottoms in the
first case and $Q_{(s_0+w_{s_0}+1)},\dots,Q_{(2s_0+w_{s_0})}$ in the second, as $h\ge w_{s_0}+2s_0$. Deleting closed subwalks makes these
walks paths. Distinct tops lie on distinct $\Pi_j$ and use distinct $Q_{(\rho)}$, the references are mate-free and disjoint
over $H$, and the finished pieces are disjoint subpaths of the mate-free subgraph $\Xi$, so each of the added families
of subpaths has congestion at most $1$ over $H$. The congestion is at most $4+1+1=6$.
\end{proof}

\subsection{Simultaneous representatives}

The next two lemmas assume, besides \textup{(M)}, the following hypothesis.
\begin{itemize}
\item[(F)] no mate-free subgraph of $\Gamma_H$ contains an $(r_0,b_0)$-fence with an anchoring of congestion at most
$10$.
\end{itemize}
By \cref{lem:app-words:dense}, for every $\Psi,S,\mathcal R$ as there, $0<\eta\le1$ and $n\ge8z/\eta$, at most
$c_{\mathrm d}(n,\eta)$ references are dense for a lightest $S$-to-$S^*$ linkage of order $n$. Define
\[
  u_1=q+2,\qquad n_j=\max(2u_{j-1},16z),\qquad u_j=\max\bigl(n_j,\ q+2\bigl((j-1)c_{\mathrm d}(n_j,\tfrac12)+1\bigr)\bigr)\quad
  (j\ge2).
\]

\begin{lemma}[Simultaneous representatives]\label{lem:app-words:simul}
Assume \textup{(M)} and \textup{(F)}. Let $j\ge1$, let $\Psi$ be a mate-closed subgraph of $\Gamma_H$, and let
$S_1,\dots,S_j$ be sets of states of $\Psi$, each with at most one state over each vertex. Suppose that $\Psi$
has an $S_i$-to-$S_i^*$ linkage of order $u_j$ for every $i$, and that every state $x\in S_i$ has a head, a path of
$\Gamma_H$ from a marked state to $x$, such that the heads of the states of $S_i$ have congestion at most $4$ over $H$ for
every $i$. Then $\Psi$ has mate-free paths $T_1,\dots,T_j$, pairwise disjoint over $H$, with $T_i$ from $S_i$ to
$S_i^*$.
\end{lemma}

\begin{proof}
Induction on $j$. By \cref{lem:app-words:round}, $\Psi$ has at least $(u_j-q)/2$ mate-free $S_1$-to-$S_1^*$ paths,
pairwise disjoint over $H$; for $j=1$ this is at least one. Let $j\ge2$. Then there are at least $(j-1)c_{\mathrm d}(n_j,\frac12)+1$
such paths. They start at distinct states $x\in S_1$ and end at distinct states $y^*$ with $y\in S_1$; give them the
heads of the states $x$ and, as tails, the mates of the heads of the states $y$. This makes them a family of references.
For $2\le i\le j$ let $\mathcal P_i$ be a lightest $S_i$-to-$S_i^*$ linkage of order $n_j\le u_j$. As $n_j\ge16z$, at
most $c_{\mathrm d}(n_j,\frac12)$ references are dense for $\mathcal P_i$ with $\eta=\frac12$, so some reference $T_1$ is
dense for none of them. Let $\Psi'$ arise from $\Psi$ by deleting all states over vertices of $T_1$, and $S_i'$
from $S_i$ likewise; $\Psi'$ is mate-closed. The paths of $\mathcal P_i$ that do not meet $T_1$ over $H$ number more
than $n_j/2\ge u_{j-1}$, lie in $\Psi'$ and form an $S_i'$-to-$S_i'^*$ linkage. By induction, with the same heads,
$\Psi'$ has mate-free paths $T_2,\dots,T_j$, pairwise disjoint over $H$, with $T_i$ from $S_i'$ to $S_i'^*$; they are
disjoint from $T_1$ over $H$.
\end{proof}

\subsection{Cycles through blocks of marks}

\begin{lemma}[Disjoint directed cycles through marks]\label{lem:app-words:cycles}
Assume \textup{(M)} and \textup{(F)}. Let $c>q$ and $a\ge1$ be integers, $n=\max(2u_c,16cz)$, $\bar c_{\mathrm d}=c_{\mathrm d}(n,1/(2c))$
and $\nu=1+c+c^2\bar c_{\mathrm d}$. If $d\ge\nu(2n+(\bar c_{\mathrm d}+1)a)$, then $\Gamma_H$ has $c-q$ mate-free directed cycles, pairwise
disjoint over $H$, each containing states over $a$ marks.
\end{lemma}

\begin{proof}
\emph{Segments.} Split the first $\nu(2n+(\bar c_{\mathrm d}+1)a)$ marks, in their order along $M$, into $\nu$ groups of
consecutive marks; the group of index $j$ consists of a block $I_j^-$ of $n$ marks, then blocks $D_{j,1},\dots,
D_{j,\bar c_{\mathrm d}+1}$ of $a$ marks each, then a block $I_j^+$ of $n$ marks. The \emph{segment} $E_j$ is the subpath of $M$
from the first to the last mark of the group, and the subpath of $M$ from the first to the last mark of $D_{j,i}$ is
again called $D_{j,i}$. For a vertex $v$ of $M$ let $\tau_v$ be the second coordinate of the state of $M$ over $v$. Let
$S_j$ consist of the states of $M$ over the marks of $I_j^+$ and of their mates over the marks of $I_j^-$.
\Cref{lem:app-words:link} gives an $S_j$-to-$S_j^*$ linkage of order $2n$. Let $\mathcal P_j$ be a lightest
$S_j$-to-$S_j^*$ linkage of order $n$ in $\Gamma_H$ for the references $E_{j'}$ ($j'\ne j$) and $D_{j,1},\dots,
D_{j,\bar c_{\mathrm d}+1}$, whose heads and tails are their first and last states; these are marked, so the congestion is at most
$1$. With $\eta=1/(2c)$ and $n\ge16cz=8z/\eta$, at most $\bar c_{\mathrm d}$ references are dense for $\mathcal P_j$; call them
\emph{heavy for $j$}. Fix a block $D_j=D_{j,i}$ that is not heavy for $j$.

\emph{Choosing segments.} For a uniformly random set of $c$ indices, the expected number of ordered pairs $(j,j')$ of
chosen indices with $E_{j'}$ heavy for $j$ is at most $\nu\bar c_{\mathrm d}\cdot c(c-1)/(\nu(\nu-1))<1$, since $\nu-1>c(c-1)\bar c_{\mathrm d}$.
Fix a set $\mathcal J$ of $c$ indices with no such pair. For $j\in\mathcal J$ let $\mathcal P_j'$ consist of the paths of
$\mathcal P_j$ that meet neither $D_j$ nor $E_{j'}$, $j'\in\mathcal J\setminus\set j$, over $H$; it has more than
$n-c\cdot n/(2c)=n/2\ge u_c$ paths.

\emph{Departures and trims.} For $j\in\mathcal J$ and a vertex $v$ of $E_j$ outside $D_j$, the \emph{departure} at $v$
is $(v,\tau_v)$ if $v$ follows $D_j$ on $M$ and $(v,-\tau_v)$ if it precedes $D_j$; its mate is the \emph{arrival} at $v$.
Thus $S_j$ consists of departures and $S_j^*$ of arrivals. The states of a path $P\in\mathcal P_j'$ over vertices of the
segments $E_{j'}$, $j'\in\mathcal J$, are departures or arrivals at vertices of $E_j$; $P$ starts with a departure and
ends with an arrival, so for some consecutive pair of such states, a departure followed by an arrival, the subpath
$P^\circ$ of $P$ between them has no other state over these segments. Let $\Psi_1$ be the union of all paths
$P^\circ$ and $(P^\circ)^*$, $P\in\mathcal P_j'$, $j\in\mathcal J$; it is mate-closed. A state of $\Psi_1$ over a
vertex of a chosen segment is an end of some $P^\circ$ or $(P^\circ)^*$; if it is a departure, $\Psi_1$ has no arc
entering it, and if it is an arrival, no arc leaving it. Let $S_j'$ consist of the first states of the paths
$P^\circ$ and the mates of their last states, $P\in\mathcal P_j'$; these are departures at vertices of $E_j$, at most
one over each vertex, and the paths $P^\circ$ form an $S'_j$-to-$S_j'^*$ linkage of order at least $u_c$. As head of a
first state $x$ of $P^\circ$ take the subpath of $P$ from its first state, which is marked, to $x$; as head of the mate
of a last state $y$ (when it has none yet) take the mate of the subpath of $P$ from $y$ to its last state. The paths of
$\mathcal P_j$ share no state, so the prefixes, and the mates of the suffixes, each have congestion at most $2$ over
$H$, and the heads have congestion at most $4$.

\emph{Cycles.} \Cref{lem:app-words:simul} with the $c$ sets $S_j'$ in $\Psi_1$ gives mate-free paths $T_j$,
pairwise disjoint over $H$, from a departure $x_j$ at a vertex $v$ of $E_j$ to an arrival $y_j$ at a vertex $v'$ of
$E_j$. They contain no other state over the chosen segments, as departures have no entering and arrivals no leaving arc
in $\Psi_1$, and $v\ne v'$ since $T_j$ is mate-free and $x_j^*$ is the arrival at $v$. If $v$ and $v'$ lie on the
same side of $D_j$, then $x_j=(v,\epsilon \tau_v)$ and $y_j=(v',-\epsilon \tau_{v'})$ for some sign $\epsilon$, so $T_j$
projects to a path of sign $-\tau_v\tau_{v'}$ by \cref{lem:app-words:sign}, while the subpath of $M$ between $v$ and $v'$
projects to a path of sign $\tau_v\tau_{v'}$ that meets the projection of $T_j$ only in its ends; together they form an
unbalanced cycle. These cycles are vertex-disjoint for distinct $j$, so this happens for at most $q$ indices. If $v$
follows $D_j$ and $v'$ precedes it, then $T_j$ runs from $(v,\tau_v)$ to $(v',\tau_{v'})$, and with the subpath of $M$ from
$(v',\tau_{v'})$ to $(v,\tau_v)$, which contains $D_j$, it forms a mate-free directed cycle. If $v$ precedes $D_j$ and $v'$
follows it, then $T_j$ runs from $(v,-\tau_v)$ to $(v',-\tau_{v'})$, and with the mate of the subpath of $M$ from $(v,\tau_v)$ to
$(v',\tau_{v'})$ it forms a mate-free directed cycle containing the mates of the states of $D_j$. This gives at least $c-q$
cycles, pairwise disjoint over $H$, each with states over the $a$ marks of a block $D_j$.
\end{proof}

\subsection{An anchored fence from a marked path}\label{sec:app-words:marked}

\begin{lemma}[Anchored fence from a marked path]\label{lem:app-words:marked}
For all integers $q\ge0$, $b_0,r_0\ge2$ and $\ell_0\ge1$ there is an integer $d_*=d_*(q,b_0,r_0,\ell_0)>\ell_0$ with the
following property. Let $H$ be a signed graph with at most $q$ vertex-disjoint unbalanced cycles, and assume
\textup{(M)} with $d\ge d_*$. Then a mate-free subgraph of $\Gamma_H$ contains an $(r_0,b_0)$-fence with an anchoring of
congestion at most $10$. For every such fence with columns disjoint over $H$, and every vertex set $X$ of $H$ with
$\abs X\le\ell_0$, all but at most $100\abs X$ columns survive in $\Gamma_H-X$ and have their top and bottom
communicating with every state of $\Omega_X$ there.
\end{lemma}

\begin{proof}
Let $z$ and $c_{\mathrm d}$ be as defined before \cref{lem:app-words:dense} for $b_0,r_0$, and $u_j$ as before
\cref{lem:app-words:simul}. Put
\[
  n_{\mathrm{req}}=3(q+1),\qquad u=u_{n_{\mathrm{req}}},\qquad \eta_2=\frac1{2n_{\mathrm{req}}},
\]
\[
  a=\max\bigl(16n_{\mathrm{req}}z,\ 2(1+4(n_{\mathrm{req}}-1))u\bigr),\qquad c=q+n_{\mathrm{req}}+4n_{\mathrm{req}}^3c_{\mathrm d}(a,\eta_2)+1,
\]
let $n,\bar c_{\mathrm d},\nu$ be as in \cref{lem:app-words:cycles} for these $c$ and $a$, and $d_*=\max(\ell_0+1,\nu(2n+(\bar c_{\mathrm d}+1)a))$.
The columns of a fence in a mate-free subgraph are disjoint over $H$, and the second assertion follows from
\cref{lem:app-words:loss}, since $\abs X\le\ell_0<d$ and $41\abs X\le100\abs X$. For the first assertion suppose
\textup{(F)}; we derive $q+1$ vertex-disjoint unbalanced cycles in $H$.

\emph{Cycles.} \Cref{lem:app-words:cycles} gives $c'=c-q$ mate-free directed cycles $C_1,\dots,C_{c'}$, pairwise disjoint
over $H$, and on each $C_i$ a set $A_i$ of $a$ marks with states on $C_i$. For a vertex $v$ of $C_i$ let $\tau_v$ be the
second coordinate of the state of $C_i$ over $v$; the state of \emph{traversal} $\rho\in\set{1,-1}$ over $v$ is $(v,\rho
\tau_v)$. Let $C_i^\circ$ be the path obtained from $C_i$ by deleting the arc entering its state over a mark of $A_i$,
with that state as trivial head and the deleted arc as tail; these paths are references in $\Gamma_H$ with congestion at
most $1$. For an ordered pair $(i,i')$ of distinct indices and $\rho,\rho'\in\set{1,-1}$, the \emph{request}
$(i,i',\rho,\rho')$ is the set $S$ of the states of traversal $\rho$ over $A_i$ and of traversal $-\rho'$ over $A_{i'}$.
\Cref{lem:app-words:link} gives an $S$-to-$S^*$ linkage of order $2a$; let $\mathcal P$ be a lightest $S$-to-$S^*$
linkage of order $a$ for the references $C^\circ_1,\dots,C^\circ_{c'}$. As $a\ge16n_{\mathrm{req}}z=8z/\eta_2$, at most
$c_{\mathrm d}(a,\eta_2)$ of these references are dense for it.

\emph{Choosing cycles.} Call a request $(i,i',\rho,\rho')$ and an index $i''\notin\set{i,i'}$ with $C_{i''}^\circ$ dense
a \emph{violation}. There are at most $4c'(c'-1)c_{\mathrm d}(a,\eta_2)$ violations, and for a uniformly random set of $n_{\mathrm{req}}$
indices the expected number of violations with $i,i',i''$ all chosen is at most $4n_{\mathrm{req}}(n_{\mathrm{req}}-1)(n_{\mathrm{req}}-2)c_{\mathrm d}(a,\eta_2)/(c'-2)<1$,
since $c'-2=n_{\mathrm{req}}-1+4n_{\mathrm{req}}^3c_{\mathrm d}(a,\eta_2)$. Fix a set of $n_{\mathrm{req}}$ indices with no violation and split it into $q+1$ triples. For
each triple $(i_1,i_2,i_3)$ consider the three requests $(i_1,i_2,1,1)$, $(i_2,i_3,1,1)$ and $(i_3,i_1,1,-1)$; number
the $n_{\mathrm{req}}$ requests so obtained $1,\dots,n_{\mathrm{req}}$, and call the two cycles of a request its cycles and the other $n_{\mathrm{req}}-2$ chosen
cycles its third cycles.

\emph{Trims.} Let request $j$ have cycles $C_i,C_{i'}$ and traversals $\rho,\rho'$. Its \emph{departures} are the
states of traversal $\rho$ over the vertices of $C_i$ and of traversal $-\rho'$ over the vertices of $C_{i'}$, and its
\emph{arrivals} are their mates; its set $S$ consists of departures. Let $\mathcal P_j'$ consist of the paths of its
lightest linkage that meet no third cycle over $H$. No third cycle is dense, so more than $a-(n_{\mathrm{req}}-2)\eta_2a>a/2$ paths
remain. A path of $\mathcal P_j'$ meets the chosen cycles over $H$ only in vertices of $C_i\cup C_{i'}$, where its
states are departures or arrivals; it starts with a departure and ends with an arrival, so it has a subpath $P^\circ$,
its \emph{trim}, from a departure to an arrival with no other state over a chosen cycle. For $j=1,\dots,n_{\mathrm{req}}$ in turn
choose a set $\mathcal T_j$ of $u$ trims of request $j$ none of whose ends lies over an end vertex of a trim in
$\mathcal T_{j'}$, $j'<j$. This is possible: the ends of the trims in $\mathcal T_{j'}$ lie over at most $2u$ vertices,
which carry $4u$ states, the trims of request $j$ share no state, so at most $4u$ of them have an end among these states,
and $a/2-4(n_{\mathrm{req}}-1)u\ge u$. Thus every vertex of a chosen cycle that is an end vertex of a chosen trim is so for one request
only.

\emph{Representatives.} Let $\Psi_2$ be the union of the chosen trims and their mates; it is mate-closed. A state of
$\Psi_2$ over a vertex of a chosen cycle is an end of a chosen trim of a unique request $j$ or of its mate, and it is
a departure of request $j$, with no arc of $\Psi_2$ entering it, or an arrival, with no arc leaving it. Let $S_j'$
consist of the first states of the trims in $\mathcal T_j$ and the mates of their last states; these are departures of
request $j$, at most one over each vertex, and $\mathcal T_j$ is an $S'_j$-to-$S_j'^*$ linkage of order $u=u_{n_{\mathrm{req}}}$. Heads
are taken as in the proof of \cref{lem:app-words:cycles}, from prefixes of the paths of the lightest linkage and mates of
their suffixes, with congestion at most $4$. \Cref{lem:app-words:simul} gives mate-free paths $T_1,\dots,T_{n_{\mathrm{req}}}$ of
$\Psi_2$, pairwise disjoint over $H$, with $T_j$ from a departure $x_j$ to an arrival $y_j$ of request $j$, at
distinct vertices, and with no other state over a chosen cycle.

\emph{An unbalanced cycle per triple.} Consider a triple and its three requests. If for one of them, with cycles
$C_i,C_{i'}$ and traversals $\rho,\rho'$, both ends of $T_j$ lie over vertices $v\ne v'$ of one cycle, say $C_i$, then
$x_j=(v,\rho \tau_v)$ and $y_j=(v',-\rho \tau_{v'})$, so $T_j$ projects to a path of sign $-\tau_v\tau_{v'}$ by
\cref{lem:app-words:sign}. Either path of the cycle of $H$ under $C_i$ between $v$ and $v'$ has sign $\tau_v\tau_{v'}$ and meets
the projection of $T_j$ only in its ends, so together they form an unbalanced cycle; the case of $C_{i'}$ is the same.
Otherwise every $T_j$ of the triple joins its two cycles. If $T_j$ runs from $C_i$ to $C_{i'}$, it runs from
$(v,\rho \tau_v)$ to $(v',\rho'\tau_{v'})$; if it runs from $C_{i'}$ to $C_i$, it runs from $(v',-\rho'\tau_{v'})$ to
$(v,-\rho \tau_v)$. In both cases it projects to a path of sign $\rho\rho'\tau_v\tau_{v'}$ between $v\in C_i$ and
$v'\in C_{i'}$. Each cycle of the triple carries two such ends, from different requests and hence at distinct vertices;
join them by a path of the cycle of $H$ under it, of sign $\tau_x\tau_y$ for its ends $x,y$. The three projections of the
$T_j$ and the three joining paths form a cycle of $H$, as the $T_j$ are pairwise disjoint over $H$ and meet the chosen
cycles only in their ends. Every end vertex $x$ contributes $\tau_x$ twice, so the sign of this cycle is the product of
$\rho\rho'$ over the three requests, $1\cdot1\cdot(-1)=-1$. So each of the $q+1$ triples yields an unbalanced cycle in
the union of its cycles and paths $T_j$, and these unions are disjoint over $H$. This contradicts the hypothesis on
$H$, so \textup{(F)} fails.
\end{proof}

\subsection{Mate orbits of strong components}

The strong components of $\Gamma_H$ come in pairs $\set{\Omega,\Omega^*}$, since taking mates reverses arcs; such a pair, or a
single component with $\Omega=\Omega^*$ (a \emph{self-mate} component), is a \emph{mate orbit}. For a mate orbit $O$ let $H_O$ be
the signed graph on the vertices of $H$ with states in $O$ whose edges are the edges of $H$ with an arc inside a component
of $O$; the mate arc then lies inside the mate component, so the double cover of $H_O$ is the union of the components of
$O$. For a signed graph $H$ with labels in $G$ let $\operatorname{cost}(H)$ be the least size of a vertex set $X$ with
$\mathcal S(H-X)=\mathcal H(H-X)$.

\begin{lemma}[Mate orbits]\label{lem:app-words:orbits}
Let $H$ be a signed graph with labels in a finite abelian group $G$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The two states over a vertex lie in one mate orbit; so distinct mate orbits are disjoint over $H$, and the graphs
$H_O$ are pairwise vertex-disjoint.
\item For every vertex set $Y$ of $H$, $\mathcal S(H-Y)=\sum_O\mathcal S(H_O-Y)$ and $\mathcal H(H-Y)=\sum_O
\mathcal H(H_O-Y)$, the sums over the mate orbits $O$ of $\Gamma_H$; here $\mathcal H(H_O)$ is generated by the labels
of the cycles inside the components of $O$.
\item For every vertex set $X$, each strong component of $\Gamma_H-X$ lies inside a strong component of $\Gamma_H$, and
its mate inside the mate of that component.
\item A self-mate component $\Omega$ contains a path from a state $x$ to $x^*$, and $H_{\set \Omega}$ contains an unbalanced cycle.
Hence at most $q$ mate orbits of $\Gamma_H$ are self-mate if $H$ has at most $q$ vertex-disjoint unbalanced cycles.
\item If $\Omega\ne \Omega^*$, then $\Omega$ is mate-free, and the edges of every directed cycle of $\Omega$ form a word of $H$ with the label
of the cycle. In particular, if $O=\set{\Omega,\Omega^*}$ and $\mathcal S(H_O)=\set0$, then $\mathcal H(H_O)=\set0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) If $x$ lies in $\Omega$, then $x^*$ lies in $\Omega^*$. (iii) A strong component of $\Gamma_H-X$ is strongly connected in
$\Gamma_H$, and so is its mate. (ii) A closed walk of $\Gamma_{H-Y}$ is a closed walk of $\Gamma_H$, so it lies inside
a strong component of $\Gamma_H$ and uses only arcs of edges of the graphs $H_O$. Pairing opposite end signs at every
vertex splits a word of $H-Y$ into closed walks of $\Gamma_{H-Y}$, so its edges lie in the graphs $H_O-Y$; by (i) the
edges at a vertex of $H_O$ that lie in these graphs lie in $H_O$, so the edges of the word in $H_O-Y$ form a word or the
empty set. Conversely a union of words of the vertex-disjoint graphs $H_O-Y$ is a word of $H-Y$. This gives both
identities, the second because every cycle of $\Gamma_{H-Y}$ lies in the double cover of one graph $H_O-Y$. (iv) A path
from $x=(v,\epsilon)$ to $x^*=(v,-\epsilon)$ projects to a closed walk of sign $-1$ by \cref{lem:app-words:sign}, which contains an
unbalanced cycle of $H_{\set \Omega}$. Distinct self-mate components give vertex-disjoint cycles by (i). (v) If $x,x^*\in \Omega$,
then $\Omega^*$ contains $x$, so $\Omega^*=\Omega$. Hence $\Omega$ and its cycles are mate-free, and \cref{lem:app-words:sign} applies. If
$\mathcal S(H_O)=\set0$, every cycle of $\Omega$ has label $0$, and so has its mate in $\Omega^*$.
\end{proof}

\begin{lemma}[Moving the labels into $\mathcal H(H)$]\label{lem:app-words:shift}
Let $H$ be a signed graph with labels in $G$ and $G_0=\mathcal H(H)$. There is a signed graph $\tilde H$ with labels in $G_0$,
whose edges, with their end signs, are those of the graphs $H_O$, such that $\mathcal S(\tilde H-Y)=\mathcal S(H-Y)$ and
$\mathcal H(\tilde H-Y)=\mathcal H(H-Y)$ for every vertex set $Y$.
\end{lemma}

\begin{proof}
A walk of $\Gamma_H$ between two given states inside a strong component has a label determined modulo $G_0$: two such
walks, each followed by one fixed walk back, give closed walks, and closed walks split into cycles. Fix a mate orbit $O$,
a component $\Omega$ of $O$ and a state $x_0\in \Omega$, and let $\phi(x)\in G/G_0$ be the label of a walk from $x_0$ to $x$ inside $\Omega$.
If $\Omega\ne \Omega^*$, put $\phi(x^*)=-\phi(x)$ for $x\in \Omega$. In both cases $\phi(y)-\phi(x)$ is the label of $xy$ modulo $G_0$ for
every arc $xy$ inside a component of $O$, and $\phi(x)+\phi(x^*)$ is a constant $c_O$ on $O$: for $\Omega\ne \Omega^*$ it is $0$,
and for $\Omega=\Omega^*$ a walk from $x_0$ to $x$ followed by the mate of a walk from $x_0$ to $x^*$ is a walk from $x_0$ to $x_0^*$, so
$c_O=\phi(x_0^*)$. Choose $\tilde c_O\in G$ in the class $c_O$ and, for one state $x$ of each mate pair in $O$, an element
$\tilde\phi(x)\in G$ in the class $\phi(x)$, and put $\tilde\phi(x^*)=\tilde c_O-\tilde\phi(x)$, again in the class
$\phi(x^*)$. For an edge $e$ of $H_O$ with arcs $(u,\epsilon_e)\to(v,-\epsilon'_e)$ and $(v,\epsilon'_e)\to(u,-\epsilon_e)$ the two differences
$\tilde\phi(v,-\epsilon'_e)-\tilde\phi(u,\epsilon_e)$ and $\tilde\phi(u,-\epsilon_e)-\tilde\phi(v,\epsilon'_e)$ agree, since mate sums are equal to
$\tilde c_O$; give $e$ the label $\gamma_e$ minus this difference, which lies in $G_0$. Closed walks of the double cover of
$\tilde H$ keep their labels, as the differences telescope. By \cref{lem:app-words:orbits}(ii), words and cycles of the
double cover of $H-Y$ use only edges of the graphs $H_O$, so they are the words and cycles of $\tilde H-Y$, and since words
split into closed walks, all their labels agree.
\end{proof}

\begin{lemma}[Paired orbits]\label{lem:app-words:paired}
Let $G$ be a finite abelian group with $\abs G\ge2$, let $c_{\mathrm{dir}}$ be the directed-graph deletion bound in
\cite[Theorem~1.3]{GroupIP} for groups of order at most $\abs G$, and let $H$ be a signed graph with labels in $G$ and
$\mathcal S(H)\ne G$. For every strong component $\Omega\ne \Omega^*$ of $\Gamma_H$ there are a proper subgroup $G_0$ of $G$ and a
vertex set $X$ of $H$ with $\abs X\le c_{\mathrm{dir}}$ such that every directed cycle of $\Gamma_H-X$ inside $\Omega$ has its
label in $G_0$.
\end{lemma}

\begin{proof}
Read $\Omega$ as a finite directed multigraph with arc labels in $G$, and $\Sigma(\Omega)$ the set of labels of
collections of vertex-disjoint directed cycles of $\Omega$, including $0$. By \cref{lem:app-words:orbits}(v), $\Omega$ is mate-free,
so vertex-disjoint cycles of $\Omega$ are disjoint over $H$, and the union of their edge sets is a word of $H$ with the sum of
their labels. Hence $\Sigma(\Omega)\subseteq\mathcal S(H)\ne G$. By \cite[Theorem~1.3]{GroupIP}, there are a proper subgroup $G_0$ and a
set $Z$ of at most $c_{\mathrm{dir}}$ states of $\Omega$ with $\Sigma(\Omega-Z)=G_0$. Let $X$ be the set of vertices of $H$ under
$Z$. Since $\Omega$ is mate-free, $\Omega-X=\Omega-Z$, and every directed cycle of it is a collection of one cycle, so its label lies
in $G_0$.
\end{proof}

\begin{lemma}[A marked path through a self-mate bramble]\label{lem:app-words:path}
Let $H$ have at most $q$ vertex-disjoint unbalanced cycles, let $d\ge1$ and $F\ge2(q+1)d(d+1)$, and suppose that for
every vertex set $X$ of $H$ with $\abs X\le2F$ a nonempty self-mate strong component $\Omega_X$ of $\Gamma_H-X$ is given,
with $\Omega_Y\subseteq \Omega_X$ whenever $X\subseteq Y$. Then $\Gamma_H$ has a mate-free path $M$ with $d$ marks such that
\textup{(M)} holds for these subgraphs $\Omega_X$.
\end{lemma}

\begin{proof}
\emph{The bramble.} Let $\mathcal B$ be the family of the components $\Omega_Y$ with $\abs Y\le F$. Two of them contain
$\Omega_{Y\cup Y'}$, so they intersect, and a set of at most $F$ states misses $\Omega_Y$ for the set $Y$ of vertices under it; so
$\mathcal B$ is an intersecting bramble of order at least $F+1$. Its members are self-mate, so a member meets a state if
and only if it meets its mate. If $\Omega_Y$ avoids a vertex set $X$ with $\abs X\le F$, then $\Omega_Y\subseteq \Omega_X$: it lies in a
strong component of $\Gamma_H-X$, which contains $\Omega_{X\cup Y}$, and $\Omega_{X\cup Y}\subseteq \Omega_X$.

\emph{Pieces.} We build mate-free paths, the \emph{pieces}, pairwise disjoint over $H$, and a set $Z_0$ of vertices
containing the vertices of the finished pieces; a member is \emph{missed} if it meets neither $Z_0$ over $H$ nor the
current piece. To start a piece, choose a missed member $B$ and a state $x\in B$, and let the piece be $x$ with
$B$ as \emph{current member}; we keep the property that the current member meets the piece only in its last state.
While some member $B'$ is missed, choose a path $\Pi$ in the current member $B$ from the last state $x$ of the piece
to a state of $B'$, which exists as $B$ and $B'$ intersect and $B$ is strongly connected. Follow $\Pi$ to its first
state $y\ne x$ that lies in a missed member or over the same vertex as a state of the piece or of $\Pi$ before $y$;
the last state of $\Pi$ qualifies. In the second case $y$ is the mate of a state $y^*$ of the piece or of $\Pi$
before $y$, since $y$ lies neither on the piece ($B$ meets it only in $x\ne y$) nor earlier on the path $\Pi$.
\begin{itemize}
\item If $y$ lies over no vertex of the piece or of $\Pi$ before $y$, append $\Pi[x,y]$; the extended piece is a
mate-free path. Make a missed member containing $y$ the current member. It meets neither the old piece nor the states
of $\Pi$ strictly between $x$ and $y$, which lie in no missed member, so its only state on the extended piece is $y$.
\item Otherwise the piece followed by $\Pi[x,y]$ contains a path from $y^*$ to $y$, which by \cref{lem:app-words:sign}
projects to a closed walk of sign $-1$ and so gives an unbalanced cycle over vertices of the piece and of
$\Pi[x,y]$. Finish the piece, add the vertices of the piece and of $\Pi[x,y]$ to $Z_0$, and start a new piece if
a member is missed.
\end{itemize}
A member that becomes current is missed at that moment, so it avoids $Z_0$ over $H$, and $Z_0$ changes only when the
current piece is finished; so every piece and every path $\Pi$ avoids the earlier set $Z_0$ over $H$. Hence the
pieces are pairwise disjoint over $H$, the unbalanced cycles of distinct pieces finished in the second way are
vertex-disjoint, and at most $q$ pieces are finished in this way. A member that is unmissed stays unmissed. Every start
and every step of the first kind makes a missed member unmissed, and steps of the second kind occur at most $q$ times;
as $\mathcal B$ is finite, the process stops, with at most $q+1$ pieces and no missed member. By induction over the
steps, every member that meets $Z_0$ over $H$ meets a piece: a member meeting $\Pi[x,y]$ in a state other than $y$
was not missed when that state was passed, so it meets the piece or the earlier $Z_0$, and a member containing $y$
contains $y^*$. So every member meets some piece.

\emph{Intervals and marks.} Assign every member to a piece it meets. The order of a union of subfamilies is at most the
sum of their orders, so the members assigned to some piece $M$ form a family $\mathcal B_M$ of order at least
$2d(d+1)$. Cut $M$ into consecutive subpaths $I_1,\dots,I_{2d}$ and a rest: $I_i$ is the shortest subpath starting at the
successor of the last state of $I_{i-1}$ (at the first state of $M$ if $i=1$) such that the members of $\mathcal B_M$ meeting $I_i$ but no earlier interval have order at least $d+1$. Adding
one state to an interval raises this order by at most one, so these families have order exactly $d+1$. The members missed by $I_1,\dots,I_{i-1}$ have order at least $2d(d+1)-(i-1)(d+1)\ge d+1$ for $i\le2d$, and they all meet the rest of
$M$, so $I_i$ exists. Mark the vertices of the first states of $I_2,I_4,\dots,I_{2d}$.

\emph{Good marks.} Let $\abs X<d$ and let $X$ miss $I_{2i-1}\cup I_{2i}$ over $H$. The family of members meeting
$I_{2i-1}$ but no earlier interval has order $d+1>\abs X$, so one of its members misses the states $(v,1)$, $v\in X$, and
then all states over $X$; it lies in $\Omega_X$. Likewise a member meeting $I_{2i}$ lies in $\Omega_X$. Following $M$ from the
first member to the mark and on to the second shows that the state of $M$ over the mark communicates with $\Omega_X$ in
$\Gamma_H-X$, and so does its mate, since $\Omega_X$ is self-mate. Each vertex of $X$ lies over at most one interval, so at
least $d-\abs X$ marks are good, and they lie outside $X$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:cycles:words}}{the theorem}(i)}

For a finite abelian group $G$, an integer $q\ge0$ and $\mathcal S_0\subseteq G$ with $0\in \mathcal S_0$, let $\mathcal K(G,q,\mathcal S_0)$ be the
class of signed graphs with labels in $G$, at most $q$ vertex-disjoint unbalanced cycles and $\mathcal S(H)=\mathcal S_0$. There
are finitely many groups of order at most $g$ up to isomorphism and finitely many sets $\mathcal S_0$, so it suffices to show that
$\operatorname{cost}$ is bounded on every class; $c_{\mathrm{del}}(q,g)$ is then the largest of these bounds over $\abs G\le g$. The
last assertion of (i) follows: if $\mathcal S(H)\ne G$ and $X$ is the deletion set, then $\mathcal S(H-X)\subseteq
\mathcal S(H)$, so $\mathcal H(H-X)=\mathcal S(H-X)$ is a proper subgroup.

\emph{A minimal counterexample.} Suppose that some class has unbounded cost, and choose one, $\mathcal K(G,q,\mathcal S_0)$, with
$(\abs G,q,\abs{\mathcal S_0})$ lexicographically least. Every class $\mathcal K(G',q',\mathcal S')$ with $(\abs{G'},q',\abs{\mathcal S'})$
lexicographically smaller has bounded cost; let $c_*$ be the largest of these bounds over the finitely many classes
$\mathcal K(G,q,\mathcal S')$ with $\mathcal S'\subsetneq \mathcal S_0$, $\mathcal K(G,q-1,\mathcal S')$ with $\mathcal S'\subseteq \mathcal S_0$ (if $q\ge1$),
$\mathcal K(G_0,q,\mathcal S')$ with $G_0<G$ a proper subgroup, and $\mathcal K(G/\langle y\rangle,q,\mathcal S')$ with $y\in G\setminus\set0$.
We have $\mathcal S_0\ne G$, since $\mathcal S(H)\subseteq\mathcal H(H)\subseteq G$ makes the cost zero if $\mathcal S(H)=G$; so
$\abs G\ge2$. Let $F\ge c_*$ be a number depending only on $G$, $q$ and $\mathcal S_0$, fixed below, and $H\in\mathcal K(G,q,\mathcal S_0)$ with $\operatorname{cost}(H)>F+(q+\abs G)c_*$. For a vertex
set $X$ with $\abs X\le F$ we show:
\begin{enumerate}[label=(\alph*)]
\item\label{it:app-words:S} $\mathcal S(H-X)=\mathcal S_0$. Otherwise $\mathcal S(H-X)\subsetneq \mathcal S_0$, so $H-X$ lies in a class with
cost at most $c_*$, and $\operatorname{cost}(H)\le F+c_*$.
\item\label{it:app-words:H} $\mathcal H(H-X)=G$. Otherwise \cref{lem:app-words:shift} for $H-X$ gives a graph $\tilde H$
with labels in the proper subgroup $G_0=\mathcal H(H-X)$, at most $q$ vertex-disjoint unbalanced cycles and the same sets
$\mathcal S$ and $\mathcal H$ after every deletion, so $\operatorname{cost}(H)\le F+\operatorname{cost}(\tilde H)\le F+c_*$.
\item\label{it:app-words:aper} $\mathcal S_0$ has no nonzero period. Suppose $\mathcal S_0+y=\mathcal S_0$ with $y\ne0$, and reduce all labels of $H$
modulo $\langle y\rangle$. The reduced graph lies in a class of cost at most $c_*$, so some $Y$ with $\abs Y\le c_*\le F$
gives equality there. Words and cycles of the reduced $H-Y$ are those of $H-Y$, so by \ref{it:app-words:S} and
\ref{it:app-words:H} the image of $\mathcal S_0$ is $G/\langle y\rangle$. As $\mathcal S_0$ is a union of cosets of $\langle y\rangle$, this
gives $\mathcal S_0=G$, a contradiction.
\item\label{it:app-words:orbit} $H-X$ has exactly one mate orbit $O$ with $\mathcal H(H_O)\ne\set0$, and for it
$\mathcal H(H_O)=G$. We use \cref{lem:app-words:orbits}(ii), applied to $H-X$. Equality in every $H_O$ after deleting
sets $Y_O$ gives equality in $H-X$ after deleting their union. So if at most $q+\abs G$ orbits $O$ violate equality and
each has cost at most $c_*$, then $\operatorname{cost}(H)\le F+(q+\abs G)c_*$, a contradiction. By (v) of that lemma a
paired orbit with $\mathcal S(H_O)=\set0$ satisfies equality, and by (iv) at most $q$ orbits are self-mate. Let first
$\mathcal S_0\ne\set0$. Adding the sets $\mathcal S(H_O)\ni0$ one at a time, an orbit with $\mathcal S(H_O)\ne\set0$ enlarges the
partial sum strictly, since otherwise a nonzero element of $\mathcal S(H_O)$ would be a period of the partial sum and of
$\mathcal S_0$; so at most $\abs{\mathcal S_0}-1\le\abs G-2$ orbits have $\mathcal S(H_O)\ne\set0$. If two orbits had $\mathcal S(H_O)\ne\set0$,
then for every orbit $\mathcal S(H_O)\ne \mathcal S_0$, as $\mathcal S_0$ is aperiodic, so all at most $q+\abs G-2$ orbits violating equality
would lie in classes of cost at most $c_*$. Hence exactly one orbit $O_1$ has $\mathcal S(H_{O_1})\ne\set0$, and
$\mathcal S(H_{O_1})=\mathcal S_0$. If another orbit were self-mate, its unbalanced cycle would show $q\ge1$ and that $H_{O_1}$ has at most
$q-1$ vertex-disjoint unbalanced cycles; then $H_{O_1}$ and the at most $q$ other self-mate orbits, with $\mathcal S(H_O)=\set0
\subsetneq\mathcal S_0$, would lie in classes of cost at most $c_*$. So all other orbits are paired with $\mathcal S(H_O)=\set0$,
hence $\mathcal H(H_O)=\set0$, and $\mathcal H(H_{O_1})=\mathcal H(H-X)=G$. Let now $\mathcal S_0=\set0$. Paired orbits have
$\mathcal H(H_O)=\set0$. If two orbits were self-mate, each would have at most $q-1$ vertex-disjoint unbalanced cycles
and $\mathcal S(H_O)=\set0$, and these at most $q$ orbits would have cost at most $c_*$. As $\mathcal H(H-X)=G\ne\set0$,
exactly one orbit is self-mate and it has $\mathcal H(H_O)=G$.
\end{enumerate}
For $\abs X\le F$ write $O_X$ for the orbit of \ref{it:app-words:orbit}. If $X\subseteq Y$ and $\abs Y\le F$, then by
\cref{lem:app-words:orbits}(iii) the components of $O_Y$ lie inside components of $\Gamma_H-X$, mates inside mates, and
the orbit containing them has cycles generating $G$, so it is $O_X$.

\emph{Paired orbits do not occur.} Let $c_{\mathrm{dir}}$ be as in \cref{lem:app-words:paired}; the choice of $F$ below gives
$F\ge2c_{\mathrm{dir}}$. Suppose $O_{X_0}=\set{\Omega,\Omega^*}$ with $\Omega\ne \Omega^*$ for some $\abs{X_0}\le F/2$. By \ref{it:app-words:S}, $\mathcal
S(H-X_0)=\mathcal S_0\ne G$, and \cref{lem:app-words:paired} for $H-X_0$ and $\Omega$ gives $G_0<G$ and $X$ with $\abs X\le c_{\mathrm{dir}}$.
A component $\Omega'$ of $O_{X_0\cup X}$ lies inside $\Omega$ (otherwise take its mate), and its cycles, together with their mates,
generate $\mathcal H(H_{O_{X_0\cup X}})=G$. The cycles of $\Omega'$ are directed cycles of $\Gamma_H-X_0-X$ inside $\Omega$, so their
labels lie in $G_0$, and the mate of a cycle has the same label; so $G\subseteq G_0$, a contradiction. Hence $O_X$ is a single self-mate component $\Omega_X$ for every $\abs X\le F/2$.

\emph{Constants.} Let $c_{\mathrm{cut}}$ be the deletion bound of \cref{thm:cycles:cut} for this $q$ and groups of order
$\abs G$, and put $b=c_{\mathrm{cut}}$. Let $j_*=2(\abs G-1)$ and $s$ be the constants of \cref{lem:app-fence:wall} for $b$
and $G$, and let $b_0$ columns, $2r_0$ rows and the budget $\ell_0$ be the fence dimensions and budget of
\cref{lem:app-fence:anchored} for $b$ and $G$, enlarged to at least $2$ if necessary, since the first rows and columns of a fence form a smaller fence. Let $d=d_*(q,b_0,r_0,\ell_0)$ as in \cref{lem:app-words:marked}, and
choose $F\ge\max\bigl(c_*,2c_{\mathrm{dir}},8(q+1)d(d+1),4(s+\ell_0)\bigr)$. Then $\Omega_X$ is defined for $\abs X\le F/2$, it is a
self-mate strong component of $\Gamma_H-X$ whose cycle labels generate $G$, and $\Omega_Y\subseteq \Omega_X$ for $X\subseteq Y$;
this covers every deletion for which \cref{lem:app-fence:wall,lem:app-fence:return,lem:app-fence:anchored} use $\Omega_X$.

\emph{A return network.} By \cref{lem:app-words:path} with $F/4$ in place of $F$, $\Gamma_H$ has a mate-free path with $d$
marks satisfying (M), and \cref{lem:app-words:marked} gives a mate-free $(r_0,b_0)$-fence, with columns disjoint over $H$,
such that for every $\abs X\le\ell_0$ all but at most $100\abs X$ columns survive in $\Gamma_H-X$ and have both ends
communicating with $\Omega_X$ there. Trimming the rows and the columns to the subpaths spanning their crossings gives an
alternating fence in the sense of \cref{app:fence}: a crossing is a common subpath of its row and its column, so both
traverse it in the same direction, and the rows and columns still meet only in crossings. A trimmed end lies on its
column between the old top and the old bottom; for a surviving column it is reachable from the old top and reaches the
old bottom inside $\Gamma_H-X$, so it communicates with $\Omega_X$. This is the hypothesis of \cref{lem:app-fence:anchored}. By that lemma, after a shift by a potential that keeps the labels of all words and of
all closed walks of the double cover, some one-state subgraph of $\Gamma_H$ contains a padded fence of label zero with the nail property up to
$P$ and a separated family of $c_N$ usable boxes. We keep the shifted labels. \Cref{lem:app-fence:return} gives a chosen box, its inputs $B$ and outputs $A$, the graph $\hat H$ obtained by
splitting the box links at the ports and stripping incidences at the box, and the network $\mathcal N$ of label zero on the inner part; $\hat H$ is the union of the inner part and the
\emph{exterior} $H^{\rm ext}$, which share only the ports. Every port $p$ has degree two in $\hat H$: an
edge of $\mathcal N$ and an exterior edge $pp'$, of label zero, with opposite signs at $p$.

\emph{The port test.} Let $H^\circ$ be the signed graph with ports obtained from the exterior by deleting the ports and
attaching to each $p'$ a port with the end sign of $pp'$ at $p'$ and label zero, in list $A$ if $p$ is an output and
in list $B$ if $p$ is an input. By \cref{lem:app-fence:return}(a), merging the two halves at each port maps every word of $\hat H$ to a word of
$H$ with the same label, and vertex-disjoint unbalanced cycles of $\hat H$ to vertex-disjoint unbalanced cycles of $H$.
Every cycle of $H^\circ$ uses only ordinary edges, so it is a cycle of the exterior; hence $H^\circ$ has at
most $q$ vertex-disjoint unbalanced cycles. Let a binary selection of $H^\circ$ use $j\le j_*$ ports of $A$ and $j$ ports of $B$. By
\cref{lem:app-fence:return} the corresponding $j$ inputs and $j$ outputs are joined by $j$ vertex-disjoint directed paths
of $\mathcal N$. Their edges have signed degree zero at inner vertices; at a port the path's edge and the exterior edge
$pp'$ have opposite signs; at $p'$ the exterior edge has the sign of the port. So the paths, the edges $pp'$ of the used
ports and the edges of the selection form a word of $\hat H$ (or the empty set), whose label is that of the selection.
Hence every such label lies in $\mathcal S_0\ne G$. By \cref{thm:cycles:cut} there are a vertex set $X_0$ of $H^\circ$ with
$\abs{X_0}\le c_{\mathrm{cut}}=b$ and a proper subgroup $G_1$ of $G$ containing the labels of all balanced finite
collections of port walks of $H^\circ-X_0$. Let $G_2\supseteq G_1$ be a maximal proper subgroup; $G/G_2$ is cyclic of prime
order and embeds in $\R/\Z$, which gives a character $\chi\colon G\to\R/\Z$ that vanishes on $G_1$ and is nonzero.

\emph{The contradiction.} Apply \cref{lem:app-fence:return}(c) with $X=X_0$, reading a port of $H^\circ$ at a vertex of $X_0$ as the
corresponding port $p$ of $\hat H$; then $\abs X\le b$, and a deleted port lies on a hit column, so it is not intact. The
lemma gives exterior walks, walks of $\Gamma_{H^{\rm ext}}-X_0$ between intact ports. A port has degree one in
$H^{\rm ext}$, so such a walk visits ports only at its ends, leaves its first port along its exterior edge and arrives at
its last port along its exterior edge. Either one such walk joins an output to an input and its label $\omega_1$ has
$\chi(\omega_1)\ne0$, or two such walks, one with both ends at outputs and one with both ends at inputs, have labels with
$\chi(\omega_2+\omega_3)\ne0$. Replacing the first and last edges $pp'$ by the ports at
$p'$ turns each walk into a port walk of $H^\circ-X_0$ with the same label: consecutive edges of a walk of the double
cover have opposite signs at their common vertex, and the port at $p'$ has the sign of $pp'$. The first walk, or the
second and third together, form a balanced collection, so $\omega_1\in G_1$ or $\omega_2+\omega_3\in G_1$, contradicting
$\chi(G_1)=0$. Hence every class has bounded cost, which proves \cref{thm:cycles:words}(i).
\qed

\section{Cutwidth of signed graphs with few words and few unbalanced cycles}\label{app:balance}

This appendix proves part (i) of \cref{prop:cycles:balance}: a signed graph with few edge-disjoint words, few
vertex-disjoint unbalanced cycles and small imbalance has bounded cutwidth, and a bounded number of deletions makes it
directed after switching.

Throughout, $H$ is a finite loopless signed multigraph with incidence matrix $P_H$, with at most $a$ pairwise
edge-disjoint words, at most $q$ vertex-disjoint unbalanced cycles (cycles of length two included) and
$\norm{P_H\ones}_1\le b$. The \emph{imbalance} of a vertex $v$ is $(P_H\ones)_v$, the sum of the end signs at $v$. An
\emph{end} of an edge at a vertex is its incidence there, with its sign.

\paragraph{Idea.} Make every vertex balanced by a few extra edges and run along an Euler tour that arrives at and
leaves every vertex with opposite end signs. A piece of such a tour between two visits to a vertex is a word if it
leaves both visits with the same end sign, and contains an unbalanced cycle otherwise; pieces of it can be
recombined at repeated vertices. If the visits could not be laid out with small cuts, these recombinations would
produce too many edge-disjoint words or too many disjoint unbalanced cycles. We cut the tour into vertex-simple paths,
the tracks, so that the remaining interactions between tracks are orderly, and then the layout lemma for tracks
(\cref{lem:cycles:tracks}) gives the order.

\subsection{An alternating Euler tour}

An \emph{alternating closed trail} is a cyclic sequence $v_1,e_2,v_2,\dots,e_n,v_n,e_1$ of vertices and pairwise
distinct edges, where $e_i$ joins $v_{i-1}$ and $v_i$ (indices modulo $n$), such that at every $v_i$ the end of $e_i$
and the end of $e_{i+1}$ have opposite signs. The index $i$ is a \emph{position}; the same vertex may occupy several
positions. Every visit contributes the two opposite signs $+1,-1$ at its vertex, so the edge set of an alternating
closed trail is a word. Write $d_i$ for the sign of the end of $e_{i+1}$ at $v_i$, the \emph{departure sign} of position
$i$; the end of $e_i$ at $v_i$ has sign $-d_i$. The edge $e_i$ has end signs $d_{i-1}$ at $v_{i-1}$ and $-d_i$ at $v_i$,
so its sign is $-d_{i-1}(-d_i)=d_{i-1}d_i$. Hence for positions $i<j$
\begin{equation}\label{eq:app-balance:product}
  \prod_{t=i+1}^{j}\sigma(e_t)=d_id_j .
\end{equation}
Traversing a trail backward exchanges arrival and departure; the departure sign of position $i$ for the backward
traversal is $-d_i$.

\begin{lemma}[Balancing the ends]\label{lem:app-balance:balance}
There is a loopless signed multigraph $H^+\supseteq H$, obtained by adding at most $b$ edges and at most $b$ new
vertices, in which every vertex has imbalance zero, at most $a^{+}=\max(1,a+b)$ words are pairwise edge-disjoint and at
most $q^{+}=q+b$ unbalanced cycles are pairwise vertex-disjoint. Every vertex order of $H^+$ restricts to a vertex order of
$H$ with no larger width.
\end{lemma}

\begin{proof}
The total imbalance $\sum_v(P_H\ones)_v$ is the sum over the edges of $\epsilon_e+\epsilon'_e\in\set{0,\pm2}$, so it is even, and so is
$\sum_v\abs{(P_H\ones)_v}\le b$. Add at every vertex $v$ exactly $\abs{(P_H\ones)_v}$ new ends of sign
$-\sign(P_H\ones)_v$, and pair the at most $b$ new ends arbitrarily into new edges. A pair at one vertex $v$, with signs
$\epsilon,\epsilon'$, would be a loop; replace it by two edges $vx$, $xv$ through a new vertex $x$, with signs
$\epsilon$ and $1$ at the ends of the first, $-1$ and $\epsilon'$ at the ends of the second. Every vertex now has
imbalance zero, and at most $b$ edges were added. In a family of edge-disjoint words of $H^+$ at most $b$ members use a
new edge, and the others are words of $H$; so there are at most $a+b\le a^{+}$. In the same way at most $b$ members of a
family of vertex-disjoint unbalanced cycles use a new edge, and the others lie in $H$; so there are at most $q^{+}$. Finally,
a prefix of the restricted order is the trace on $V(H)$ of a prefix of the order of $H^+$, and an edge of $H$ crossing
the first crosses the second.
\end{proof}

\begin{lemma}[Alternating Euler tours]\label{lem:app-balance:tour}
Every connected component of $H^+$ with at least one edge has an alternating closed trail through all its edges, an
\emph{alternating Euler tour}. Every vertex occurs at most $2a^{+}$ times on it, and so has degree at most $4a^{+}$.
\end{lemma}

\begin{proof}
At every vertex the numbers of ends of sign $+1$ and $-1$ are equal. Pair them; following an edge, its paired end at
the far vertex, the next edge, and so on, partitions the edges into alternating closed trails. If two of these trails
share a vertex $v$, where the first leaves $v$ with sign $d$, splice them: run the first trail up to its arrival at $v$,
then the second trail from $v$, traversed in the direction in which it leaves $v$ with sign $d$, back to $v$, and then
the rest of the first. Both junctions arrive with $-d$ and leave with $d$. Since the component is connected, repeated
splicing gives one alternating closed trail through all its edges.

Suppose a vertex $v$ occupies more than $2a^{+}$ positions; then $a^{+}+1$ of them, $i_1<\dots<i_{a^{+}+1}$, have the same departure
sign $d$. The pieces of the tour from $i_t$ to $i_{t+1}$ (and from $i_{a^{+}+1}$ around to $i_1$) arrive at $v$ with $-d$ and
started with $d$, so each is an alternating closed trail and its edge set is a word. These $a^{+}+1$ words are edge-disjoint,
contrary to \cref{lem:app-balance:balance}. Each visit uses two ends, so the degree is at most $4a^{+}$.
\end{proof}

\subsection{Witnesses}

Fix a component of $H^+$ with at least one edge and an alternating Euler tour of it, and number its positions
$1,\dots,n$ by cutting the cyclic order between $n$ and $1$. An \emph{interval} is a set of consecutive positions
$[i,j]$; the edges \emph{internal} to it are $e_{i+1},\dots,e_j$. A \emph{witness} is a union $X$ of one or two disjoint
nonempty intervals such that the edges internal to its intervals contain a word or an unbalanced cycle. Disjoint
witnesses have disjoint internal edges. A \emph{contact} is a pair of distinct positions occupied by the same vertex.

\begin{lemma}[Disjoint witnesses]\label{lem:app-balance:witness}
Put $l=\max(q^{+}+1,4(a^{+}+1))$, $c_{\mathrm{Ram}}=18^{17l+1}$ and $c_{\mathrm{wit}}=a^{+}+c_{\mathrm{Ram}}$. Every family of pairwise disjoint witnesses has fewer than $c_{\mathrm{wit}}$
members.
\end{lemma}

\begin{proof}
Suppose a family of $c_{\mathrm{wit}}$ pairwise disjoint witnesses exists. At most $a^{+}$ of them contain a word among their internal
edges, since those words are edge-disjoint; so at least $c_{\mathrm{Ram}}$ of them contain an unbalanced cycle among their internal
edges. Number these $c_{\mathrm{Ram}}$ witnesses and fix one such cycle in each. Color the pairs of them, $X$ earlier and $Y$ later in the numbering, as follows. A pair with no contact joining a
position of $X$ to a position of $Y$ receives the color \emph{none}. For every other pair, fix such a contact $(x,y)$,
$x\in X$, $y\in Y$. Its color records which interval of $X$ contains $x$ (first or second), which interval of $Y$
contains $y$, whether the interval of $x$ precedes that of $y$, and whether $d_x=d_y$. There
are $1+2^4=17$ colors.

\emph{A homogeneous family.} Let $S_0$ be the set of the $c_{\mathrm{Ram}}$ witnesses. For $t=1,\dots,17l$ choose $w_t\in S_{t-1}$ and
let $S_t$ be a largest class of $S_{t-1}\setminus\set{w_t}$ by the color of its pair with $w_t$, say of color $\theta_t$. Then
$\abs{S_t}\ge(\abs{S_{t-1}}-1)/17$, and induction gives $\abs{S_t}\ge18^{17l+1-t}$, because
$(18^m-1)/17\ge18^{m-1}$ for $m\ge1$; so all the choices are possible. For $t<u$ we have $w_u\in S_t$, so the pair
$\set{w_t,w_u}$ has color $\theta_t$. Some color $\theta$ equals $\theta_t$ for at least $l$ indices $t$, and the corresponding
witnesses form a family $\mathcal F$ of at least $l$ witnesses in which every pair has color $\theta$. This is the usual argument
for Ramsey's theorem \cite{Ramsey}.

If $\theta$ is \emph{none}, no vertex occupies positions in two members of $\mathcal F$, and the fixed cycle of a member uses
only vertices occupying its positions; so these cycles are vertex-disjoint. There are $l\ge q^{+}+1$ of them, contrary to
\cref{lem:app-balance:balance}.

\emph{Words from a homogeneous color.} Otherwise $\theta$ prescribes an interval index $\alpha$ for the earlier witness, an
index $\iota$ for the later one, an order and a sign comparison. Let $X_1,\dots,X_{2(a^{+}+1)}$ be the first $2(a^{+}+1)$ and
$Y_1,\dots,Y_{2(a^{+}+1)}$ the last $2(a^{+}+1)$ members of $\mathcal F$ in the numbering; $l\ge4(a^{+}+1)$ makes them distinct. Let
$I_r$ be the interval $\alpha$ of $X_r$ and $J_s$ the interval $\iota$ of $Y_s$. Every $I_r$ contains a position in contact
with a position of every $J_s$, with the same sign comparison, and all $I_r$ precede all $J_s$ or all follow them; by
symmetry let them precede. Sort the intervals $I_r$ along the tour and group them into consecutive pairs
$(I,I')$, $a^{+}+1$ pairs; do the same with the $J_s$, and match the $k$-th pair $(I,I')$ with the $k$-th pair $(J,J')$.

If the sign comparison is equality, choose contacts $(x,y)$ with $x\in I$, $y\in J'$ and $(x',y')$ with $x'\in I'$, $y'\in J$.
Then $x<x'$ and $y'<y$. Run the tour forward from $x$ to $x'$, pass to $y'$ (the same vertex), run forward from $y'$ to $y$
and return to $x$. At $x'$ we arrive with $-d_{x'}$ and leave with $d_{y'}=d_{x'}$; at $y$ we arrive with $-d_y$ and leave
with $d_x=d_y$. If the comparison is inequality, choose $(x,y)$ with $x\in I$, $y\in J$ and $(x',y')$ with $x'\in I'$,
$y'\in J'$, run forward from $x$ to $x'$, pass to $y'$ and run backward from $y'$ to $y$, then return to $x$. Leaving $y'$
backward has sign $-d_{y'}=d_{x'}$, opposite to the arrival $-d_{x'}$; arriving at $y$ backward has sign $d_y=-d_x$,
opposite to the departure $d_x$. In both cases we obtain an alternating closed trail; its two pieces run inside the
hull of $I\cup I'$ and inside the hull of $J\cup J'$. These hulls are disjoint for different pairs and the $I$-side
precedes the $J$-side, so the $a^{+}+1$ trails are edge-disjoint and give $a^{+}+1$ edge-disjoint words, contrary to
\cref{lem:app-balance:balance}.
\end{proof}

\subsection{Tracks}

A \emph{repetition interval} is an interval $[i,j]$, $i<j$, with $v_i=v_j$. It is a witness: if $d_i=d_j$, the piece of
the tour from $i$ to $j$ is an alternating closed trail, hence a word; if $d_i\ne d_j$, it is a closed trail with distinct
edges of sign $d_id_j=-1$ by \eqref{eq:app-balance:product}, and splitting a closed trail at a repeated vertex splits its
sign as a product, so one of its cycles is unbalanced.

Stab the repetition intervals greedily: take the earliest right endpoint $r_1$ of a repetition interval, discard all
repetition intervals containing $r_1$, take the earliest right endpoint of the rest, and so on. The intervals whose right
endpoints were taken are pairwise disjoint (each later one starts after the previous chosen point), so by
\cref{lem:app-balance:witness} fewer than $c_{\mathrm{wit}}$ points are taken, and every repetition interval contains one of them.
Cut the list of positions into \emph{tracks}: every chosen point forms a track by itself, and the maximal runs of positions
between them form the other tracks. There are at most $2c_{\mathrm{wit}}+1$ tracks. A track contains no repetition interval, so the
vertices of its positions are distinct; the edges internal to a track form a path of $H^+$. The tour edges joining
consecutive positions of different tracks, the closing edge $e_1$ included, are the \emph{connecting edges}; there are
as many as tracks.

Since each track is vertex-simple, the contacts between two distinct tracks form a partial matching of their positions.
An \emph{orientation} of a track $S$ is $o_S\in\set{1,-1}$, meaning that $S$ is read in increasing ($o_S=1$) or
decreasing order; the \emph{oriented departure sign} of a position $x\in S$ is $o_Sd_x$. Reading $S$ in its orientation,
the walk arrives at $x$ with sign $-o_Sd_x$ and leaves with $o_Sd_x$. Two oriented tracks are \emph{compatible} if every
contact $(x,y)$ between them has $o_Sd_x=o_Td_y$ and any two contacts $(x,y),(x',y')$ between them have $x$ before $x'$ in
the oriented order of $S$ exactly when $y$ is before $y'$ in that of $T$. Two contacts $(s_1,t_1),(s_2,t_2)$ between
distinct tracks $S,T$ with $s_1<s_2$ form an \emph{offending pair} if (a) exactly one of $d_{s_1}=d_{t_1}$ and
$d_{s_2}=d_{t_2}$ holds, or (b) both hold and $t_1>t_2$, or (c) neither holds and $t_1<t_2$.

\begin{lemma}[Orderly contacts]\label{lem:app-balance:orderly}
\begin{enumerate}[label=\textup{(\roman*)}]
\item For an offending pair between $S$ and $T$, the union of $[s_1,s_2]$ and the interval between $t_1$ and $t_2$ is a
witness.
\item The tracks can be cut further, into at most $k_1=(2c_{\mathrm{wit}}+1)+16c_{\mathrm{wit}}\binom{2c_{\mathrm{wit}}+1}2$ vertex-simple tracks, such that no
offending pair joins two tracks. Then for every orientation of a track $S$ and every track $T\ne S$ with a contact to $S$
some orientation of $T$ is compatible with $S$. These properties persist when tracks are cut further into
consecutive pieces.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The two intervals lie on different tracks, so they are disjoint. In case (a), the closed trail consisting of the tour
from $s_1$ to $s_2$, a passage to $t_2$, the tour between $t_2$ and $t_1$ and a passage back to $s_1$ has distinct edges and,
by \eqref{eq:app-balance:product}, sign $d_{s_1}d_{s_2}d_{t_1}d_{t_2}=-1$; so it contains an unbalanced cycle. In case
(b) run forward from $s_1$ to $s_2$, pass to $t_2$, run forward from $t_2$ to $t_1$ and pass back to $s_1$; the junctions
have signs $(-d_{s_2},d_{t_2})$ and $(-d_{t_1},d_{s_1})$, which are opposite pairs. In case (c) run forward from $s_1$ to
$s_2$ and backward from $t_2$ to $t_1$; the junctions have signs $(-d_{s_2},-d_{t_2})$ and $(d_{t_1},d_{s_1})$, again
opposite. In (b) and (c) we obtain an alternating closed trail, hence a word.

(ii) Fix two of the at most $2c_{\mathrm{wit}}+1$ tracks, $S$ and $T$. The sets of (i) for their offending pairs are unions of a nonempty
interval of $S$ and a nonempty interval of $T$, and disjoint ones are disjoint witnesses, so by
\cref{lem:app-balance:witness} at most $c_{\mathrm{wit}}-1$ of them are pairwise disjoint. By \cref{lem:cycles:intervals} (with the
bound $\max(1,c_{\mathrm{wit}}-1)$) at most $8c_{\mathrm{wit}}$ positions meet all of them. Cut every track at all these positions for all pairs of
tracks, making each such position a track by itself. Each position adds at most two tracks, which gives the bound $k_1$,
and the new tracks are vertex-simple.

An offending pair between two new tracks lies on two distinct old tracks (an old track has no contacts with itself), and
it is an offending pair between them. Its set from (i) contains a chosen position, which then lies in one of the two new
tracks and forms that track by itself. But a single position has at most one contact with another track, while an offending
pair has two distinct contacts on each side. So no offending pair remains. Given an orientation of $S$ and a track $T$ with
contacts to $S$, either all contacts satisfy $d_x=d_y$ or none does, by (a). In the first case the contacts preserve the
order by (b), and $o_T=o_S$ makes $T$ compatible; in the second case they reverse it by (c), and $o_T=-o_S$ is compatible.
Cutting tracks into consecutive pieces creates no new contacts and no new pairs of contacts, so both properties persist.
\end{proof}

From now on the tracks satisfy \cref{lem:app-balance:orderly}(ii).

\subsection{Chains and returns}

A \emph{chain} on a list $T_1,\dots,T_m$ of tracks, consecutive ones distinct, consists of one contact $(x_i,y_i)$, $x_i\in
T_i$, $y_i\in T_{i+1}$, for each $i<m$. Its \emph{span} on $T_i$ is the interval between $y_{i-1}$ and $x_i$ for $1<i<m$, the
position $x_1$ on $T_1$ and the position $y_{m-1}$ on $T_m$. Chains on the same list are \emph{parallel} if on every track of
the list the spans of distinct chains are disjoint (for a track occurring twice in the list, at both occurrences). Orient
$T_1$ and then every $T_{i+1}$ compatibly with $T_i$, by \cref{lem:app-balance:orderly}(ii).

\begin{lemma}[Parallel chains]\label{lem:app-balance:chains}
Let $c_{\mathrm{list}}=2a^{+}+1$ and $c_{\mathrm{ch}}=\binom{c_{\mathrm{list}}}2+2$. No list of $c_{\mathrm{list}}$ distinct tracks carries $c_{\mathrm{ch}}$ parallel chains.
\end{lemma}

\begin{proof}
Suppose chains $\zeta^1,\dots,\zeta^{c_{\mathrm{ch}}}$ on distinct tracks $T_1,\dots,T_{c_{\mathrm{list}}}$ are parallel, numbered by the oriented order of their
positions $x_1$ on $T_1$. Their spans occur in this order on every $T_i$: if they do on $T_i$, the positions $x_i^1,\dots,
x_i^{c_{\mathrm{ch}}}$, one in each span, are in oriented order; by compatibility so are $y_i^1,\dots,y_i^{c_{\mathrm{ch}}}$ on $T_{i+1}$; and
disjoint intervals containing them occur in their order. In particular the positions used by $\zeta^2,\dots,\zeta^{c_{\mathrm{ch}}-1}$ are
neither the first nor the last position of any $T_i$ in its orientation, and no track is a single position.

\emph{Switching.} Let $(x,y)$ be a contact of one of these chains between $T_i$ and $T_{i+1}$. A walk traversing $T_i$ in its
orientation arrives at $x$ with sign $-o_{T_i}d_x$, and leaving $y$ along $T_{i+1}$ in its orientation has sign
$o_{T_{i+1}}d_y=o_{T_i}d_x$; symmetrically for a walk arriving at $y$ and leaving along $T_i$. So exchanging the
continuations of the two walks at $(x,y)$ keeps both walks alternating.

Let $\pi$ be any bijection from the oriented starts of $T_1,\dots,T_{c_{\mathrm{list}}}$ to their oriented ends. It is a product of at most
$\binom{c_{\mathrm{list}}}2$ transpositions of adjacent tracks, applied one after another (move the track that should reach the end of $T_1$
to the first place by adjacent exchanges, then recurse on the others). Start $c_{\mathrm{list}}$ walks at the starts of the tracks, each
traversing its track in its orientation. Perform the $m$-th exchange, between $T_i$ and $T_{i+1}$, at the contact of
$\zeta^{m+1}$ between $T_i$ and $T_{i+1}$. Since on every track the positions of $\zeta^{m+1}$ follow those of $\zeta^m$, every walk
reaches the positions of the $m$-th exchange after those of the earlier ones, and all walks move forward in the
orientations. We obtain $c_{\mathrm{list}}$ alternating walks, using every edge internal to $T_1,\dots,T_{c_{\mathrm{list}}}$ exactly once, starting with the
first edge of a track and ending with the last edge of a track, and joining the starts to the ends according to $\pi$.

\emph{Closing.} Delete $T_1,\dots,T_{c_{\mathrm{list}}}$ from the cyclic tour. The rest consists of $c_{\mathrm{list}}$ pieces, each joining two endpoints of the
deleted tracks and each with at least one edge, a connecting edge. Each piece joins a start to an end, two starts, or two
ends, in the orientations, and there are as many pieces joining two starts as pieces joining two ends, since each track has
one start and one end. Choose $\pi$ so that it maps a start to the end it is joined to by a piece, whenever that is the case,
and maps the two starts of a start-start piece to the two ends of an end-end piece, pairing these pieces arbitrarily. Each
start-end piece closes with its walk to a closed trail, and each start-start piece with its matched end-end piece and the two
walks between them closes to a closed trail, one of the walks traversed backward. At the endpoints of the tracks the two
edges that meet are the same two edges that are consecutive on the tour, so these closed trails are alternating. They are
edge-disjoint and number at least $c_{\mathrm{list}}/2>a^{+}$, so they give $a^{+}+1$ edge-disjoint words, contrary to
\cref{lem:app-balance:balance}.
\end{proof}

A \emph{return} with $j\ge2$ links is a chain on a list $T,Q_1,\dots,Q_{j-1},T$ in which $T,Q_1,\dots,Q_{j-1}$ are distinct;
its \emph{start} is its position on $T$ in the first contact and its \emph{finish} its position on $T$ in the last contact. A
family of returns on the same list is \emph{parallel} if their spans on every $Q_i$ are pairwise disjoint, their starts are
distinct, their finishes are distinct, and some cut of $T$ (a split between two consecutive positions) has all starts on one
side and all finishes on the other.

\begin{lemma}[Parallel returns]\label{lem:app-balance:returns}
Put $c_{\mathrm{ret}}=c_{\mathrm{ch}}+3c_{\mathrm{list}}+2$. The tracks can be cut further into consecutive pieces, at most $c_{\mathrm{tr}}$ tracks in all for a number $c_{\mathrm{tr}}$
computable from $a,q,b$, such that every family of parallel returns has fewer than $c_{\mathrm{ret}}$ members.
\end{lemma}

\begin{proof}
\emph{Many links.} A family of $c_{\mathrm{ch}}$ parallel returns with $j\ge c_{\mathrm{list}}$ links restricts, on the first $c_{\mathrm{list}}$ tracks
$T,Q_1,\dots,Q_{c_{\mathrm{list}}-1}$ of its list, to $c_{\mathrm{ch}}$ chains on $c_{\mathrm{list}}$ distinct tracks; their spans on $T$ are their distinct starts,
on $Q_1,\dots,Q_{c_{\mathrm{list}}-2}$ they are the original spans and on $Q_{c_{\mathrm{list}}-1}$ they are positions inside the original spans. These
chains are parallel, contrary to \cref{lem:app-balance:chains}. This holds for any cutting of the tracks, since the
properties of \cref{lem:app-balance:orderly}(ii) persist.

\emph{Few links.} For $j=2,\dots,c_{\mathrm{list}}-1$ in turn we cut the tracks so that afterwards no list with $j'\le j$ links carries $3j'+2$
parallel returns. Assume this holds for all $j'<j$ before the step. Fix a list $T,Q_1,\dots,Q_{j-1},T$. A \emph{packet} is a
family of $3j+2$ parallel returns on it, and its \emph{hull} is the interval of $T$ spanned by all starts and finishes of
its members.

We claim that no $a^{+}+1$ packets on the list have pairwise disjoint hulls. Suppose they do. Orient $T$, then $Q_1,\dots,
Q_{j-1}$ along the list compatibly, and let $T$ receive, from $Q_{j-1}$, a second orientation compatible with $Q_{j-1}$. Order
all returns of the packets by their starts in the first orientation of $T$; the hulls are disjoint, so the packets form
consecutive groups. The positions of these returns on $Q_1$ in the contact with $T$ (their \emph{arrivals} on $Q_1$) occur in
this order, strictly, by compatibility. Suppose the arrivals on $Q_i$ of the surviving returns occur strictly in this order.
In each packet discard the first and the last surviving return. The span on $Q_i$ of every other surviving return of a packet
contains its arrival, which lies between the arrivals of the two discarded ones, and it is disjoint from their spans, which
contain those arrivals; so it lies strictly between them. Consequently the spans of all survivors on $Q_i$ are pairwise
disjoint, within a packet by parallelism and across packets because the packets occupy consecutive groups of arrivals.
Their positions in the contact with $Q_{i+1}$ (their \emph{departures} from $Q_i$) therefore occur in the same order, and by
compatibility so do their arrivals on $Q_{i+1}$. After the last intermediate track at least $3j+2-2(j-1)\ge j$ returns survive
in every packet, and their finishes occur in their order in the second orientation of $T$. The finishes of different packets
lie in their disjoint hulls, which occur in the order of the packets in the first orientation; as there are at least two
packets, the two orientations of $T$ agree.

Now build one closed trail per packet. Let $r_1<\dots<r_m$, $m\ge j$, be its survivors in this order. If its finishes precede
its starts on $T$ in the orientation, take indices $i_1<\dots<i_j$; otherwise take $i_1>\dots>i_j$. The trail leaves $T$ at the
start of $r_{i_1}$ to $Q_1$, runs along $Q_1$ from the arrival of $r_{i_1}$ to the departure of $r_{i_2}$, passes to $Q_2$, and so
on, runs along $Q_{j-1}$ from the arrival of $r_{i_{j-1}}$ to the departure of $r_{i_j}$, passes to $T$ at the finish of
$r_{i_j}$, and runs along $T$ back to the start of $r_{i_1}$. In the first case every run goes forward in the orientations (the
spans of later survivors follow those of earlier ones, and the finishes precede the starts); in the second case every run goes
backward. Compatibility is kept when both orientations of two tracks are reversed, so in both cases every passage
arrives and leaves with opposite signs, and the trail is alternating; its runs lie on
the distinct tracks $T,Q_1,\dots,Q_{j-1}$. On $Q_i$ the run lies between survivors of the packet, inside the region bounded by
its discarded arrivals, and on $T$ inside its hull; so trails of different packets are edge-disjoint. We obtain $a^{+}+1$
edge-disjoint words, a contradiction, which proves the claim.

Choosing earliest right endpoints greedily, at most $a^{+}$ positions of $T$ meet all hulls of packets on the list. Do this for all
lists with $j$ links, at most $k^j$ of them when there are $k$ tracks, and cut every track at all chosen positions, making each
a track by itself; there are now at most $k+2a^{+}k^j$ tracks.

Suppose that afterwards a list $T',Q'_1,\dots,Q'_{j'-1},T'$ with $j'\le j$ links carries a family of $3j'+2$ parallel returns.
Each new track is a piece of an old track; replace every track of the list by the old track containing it. If the old tracks
$T,Q_1,\dots,Q_{j'-1}$ are distinct, the family is a family of parallel returns on the old list. For $j'<j$ this contradicts
the assumption, and for $j'=j$ the family is a packet, whose hull contains a chosen position; all its starts and finishes lie on
the piece $T'$, so the chosen position lies in $T'$, which is then a single position, although it carries distinct starts.
Otherwise some old track occurs twice among $T,Q_1,\dots,Q_{j'-1},T$ other than as the first and last entry. Take two such
occurrences, at places $s<t$ of the list, with $t-s$ least. Then $t-s\ge2$, since consecutive tracks of the list have contacts
and an old track has none with itself, and $t-s<j'$. The two occurrences are distinct pieces of one old track $S$, because the
new tracks $T',Q'_1,\dots,Q'_{j'-1}$ are distinct; so a cut of $S$ separates them. Restricted to the places $s,\dots,t$, the
returns give a family of chains on a list $S,X_1,\dots,X_{t-s-1},S$ of distinct old tracks, that is, of returns with $t-s$
links. Their positions on the two occurrences of $S$ are distinct across the family, by parallelism of the original returns,
their spans on the $X$'s are disjoint, and the cut of $S$ separates their starts from their finishes. This family of
$3j'+2\ge3(t-s)+2$ parallel returns with $t-s<j$ links on old tracks contradicts the assumption.

After the step for $j=c_{\mathrm{list}}-1$, every family of parallel returns with $j\le c_{\mathrm{list}}-1$ links has fewer than $3j+2<c_{\mathrm{ret}}$ members, and
with $j\ge c_{\mathrm{list}}$ links fewer than $c_{\mathrm{ch}}<c_{\mathrm{ret}}$ members. The number of tracks is at most $c_{\mathrm{tr}}$, defined by $k_1$ of
\cref{lem:app-balance:orderly} and the recursion $k\mapsto k+2a^{+}k^j$ for $j=2,\dots,c_{\mathrm{list}}-1$.
\end{proof}

\subsection{The layout}

Form the graph $\widehat H$ whose vertices are the positions of the tour and the vertices of the component, and whose edges
join consecutive positions of the same track and join every vertex $v$ of the component to every position that $v$ occupies.
Its tracks are vertex-disjoint paths with no edges between different tracks, and the vertices of the component form an
independent set, as in \cref{lem:cycles:tracks}. For a set $\mathcal T$ of tracks, $\widehat H[\mathcal T]$ is the subgraph
induced by the positions on these tracks and all vertices of the component. Put $h_0=0$ and
\[
  h_k=1+2^k(1+h_{k-1})^k(k+1)^{k+1}\,c_{\mathrm{ret}}\qquad(k\ge1).
\]

\begin{lemma}[Disjoint paths across a cut]\label{lem:app-balance:linkage}
For every set $\mathcal T$ of $k$ tracks, every $T\in\mathcal T$ and every cut of $T$ into a prefix $T^-$ and a suffix $T^+$,
at most $h_k$ vertex-disjoint paths of $\widehat H[\mathcal T]$ join $T^-$ to $T^+$.
\end{lemma}

\begin{proof}
Induct on $k$. Let $\mathcal P$ be a family of vertex-disjoint paths from $T^-$ to $T^+$. Replace each by its subpath from the
last vertex in $T^-$ before its first vertex in $T^+$ to that vertex; the paths stay disjoint and now have no internal vertex
on $T$. At most one of them is the edge of $T$ across the cut. Any other path leaves its first vertex $u\in T^-$ for the
vertex $v_u$ of the component, and then reaches a position of $v_u$; this position is not on $T$, since $v_u$ occupies only
$u$ on the vertex-simple track $T$. So every other path visits a track of $\mathcal T\setminus\set T$. For $k=1$ this shows
$\abs{\mathcal P}\le1\le h_1$.

Let $k\ge2$, and group the other paths by the set $\mathcal S\subseteq\mathcal T\setminus\set T$ of tracks they visit, at most
$2^{k-1}$ groups. Fix a group $\mathcal P_{\mathcal S}$ and $Q\in\mathcal S$. For $P\in\mathcal P_{\mathcal S}$ let $J_Q(P)$ be
the smallest interval of $Q$ containing all positions of $Q$ on $P$. At most $1+h_{k-1}$ of these intervals contain any
position $x$ of $Q$. At most one path contains $x$. Every other path whose interval contains $x$ has positions of $Q$ on
both sides of $x$, hence a subpath between consecutive visits to $Q$ on opposite sides of $x$. These subpaths are
disjoint, avoid $T$ and $x$, and join the positions of $Q$ before $x$ to those from $x$ on in
$\widehat H[\mathcal T\setminus\set T]$, so by induction there are at most $h_{k-1}$ of them. Choosing intervals with earliest right endpoints greedily, and discarding
those meeting a chosen one, keeps pairwise disjoint intervals. Each discarded interval contains the right endpoint of the
chosen one that discards it, so at least a fraction $1/(1+h_{k-1})$ of the paths is kept. Doing this successively for the at
most $k-1$ tracks of $\mathcal S$ leaves at least $\abs{\mathcal P_{\mathcal S}}(1+h_{k-1})^{-(k-1)}$ paths whose intervals are
pairwise disjoint on every track of $\mathcal S$.

For each kept path and each $Q\in\mathcal S$ in turn, replace the part of the path between its first and last position on $Q$
by the segment of $Q$ between these positions. The segment consists of positions of $Q$ inside the interval $J_Q(P)$ of the original path, since replacements on
other tracks only remove positions of $Q$, so
the paths stay vertex-disjoint and stay paths, and afterwards the path visits $Q$ in at most one run. A later replacement on
another track removes a contiguous part bounded by positions of that track, which either contains a run on $Q$ or misses it,
so runs are never split. The paths still join $T^-$ to $T^+$ without internal vertices on $T$. A kept path now reads
$u,v_u,(\text{run on }Q_1),w_1,(\text{run on }Q_2),\dots,w_{r-1},(\text{run on }Q_r),v_{u'},u'$ with distinct tracks
$Q_1,\dots,Q_r$, $r\ge1$, and vertices $w_i$ of the component; the last position of each run and the first position of the
next are a contact. So the path is a return with $r+1$ links on the list $T,Q_1,\dots,Q_r,T$, with start $u\in T^-$, finish
$u'\in T^+$ and spans equal to its runs. Kept paths of $\mathcal P_{\mathcal S}$ with the same list form a family of parallel returns, so by
\cref{lem:app-balance:returns} there are fewer than $c_{\mathrm{ret}}$ of them. There are at most $(k+1)^{k+1}$ lists. Therefore
\[
  \abs{\mathcal P}\le1+2^{k-1}(1+h_{k-1})^{k-1}(k+1)^{k+1}c_{\mathrm{ret}}\le h_k .\qedhere
\]
\end{proof}

\begin{proof}[Proof of the cutwidth bound in \cref{prop:cycles:balance}(i)]
Put $\omega=4a^{+}c_{\mathrm{tr}}(2h_{c_{\mathrm{tr}}}+1)+c_{\mathrm{tr}}$, with $c_{\mathrm{tr}}$ from \cref{lem:app-balance:returns}; it is computable from $a,q,b$. Consider a component
of $H^+$ with at least one edge, with its tracks as above, at most $c_{\mathrm{tr}}$ of them. The sequence $h_k$ is increasing, so by
\cref{lem:app-balance:linkage} the hypothesis of \cref{lem:cycles:tracks} holds for $\widehat H$ with $h_{c_{\mathrm{tr}}}$ in place of $b$, and
$\widehat H$ has a vertex order in which, at every prefix, the edges leaving the prefix are covered by at most $c_{\mathrm{tr}}(2h_{c_{\mathrm{tr}}}+1)$
vertices. Restrict this order to the vertices of the component. For a prefix $S$ of the restricted order let $\widehat S$ be the
prefix of the order of $\widehat H$ ending at the last vertex of $S$, so that $S$ is the set of component vertices in
$\widehat S$. An edge $e_i$ of the component crossing from $S$ to its complement is a connecting edge, at most $c_{\mathrm{tr}}$ of
those, or an edge internal to a track; then $v_{i-1},\,i-1,\,i,\,v_i$ is a path of $\widehat H$ from $\widehat S$ to its
complement, and one of its three edges is covered by a covering vertex. A position lies on at most two such paths, and a
vertex of the component on at most its degree, at most $4a^{+}$ by \cref{lem:app-balance:tour}. So at most
$4a^{+}c_{\mathrm{tr}}(2h_{c_{\mathrm{tr}}}+1)+c_{\mathrm{tr}}=\omega$ edges cross. Concatenating the orders of the components, isolated vertices included, gives an order
of $H^+$ of width at most $\omega$, since every crossing edge lies in the component being cut; by
\cref{lem:app-balance:balance} its restriction to $V(H)$ has width at most $\omega$.
\end{proof}

\subsection{The order, the deletions and the switching}

\begin{proof}[Proof of the rest of \cref{prop:cycles:balance}(i)]
\emph{An optimal order.} Treat each connected component $C$ of $H$ separately, and try $w=0,1,2,\dots$. A vertex set $S$
with at most $w$ edges between $S$ and $V(C)\setminus S$ is a union of components of $C$ minus these edges, of which there are
at most $w+1$. So the list of all such sets is obtained by deleting every set of at most $w$ edges, taking all unions of the
resulting components and keeping those with at most $w$ crossing edges. An order of width at most $w$ is a chain
$\emptyset=S_0\subset S_1\subset\dots\subset S_{\abs{V(C)}}=V(C)$ of listed sets with $\abs{S_i}=i$; mark the listed sets
reachable from $\emptyset$ by such chains in order of size. The least $w$ for which $V(C)$ is reached is the cutwidth of $C$,
at most $\omega$, and a chain gives an optimal order. Restricting an order to a component does not increase its width, so
concatenating optimal orders of the components gives an optimal order of $H$. The enumeration, the component computations and
the comparisons of sets take $(2+\abs{V(H)}+\abs{E(H)})^{O(\omega+1)}$ bit operations.

\emph{The deletions.} Fix this order, of width $\omega'\le\omega$, and identify vertices with their places. Call an
\emph{object} an unbalanced cycle of $H$ or the projection to $H$ of a cycle of the double cover, and its \emph{interval} the
set of places from its first to its last vertex. The projection of a cycle of the double cover contains a word or an unbalanced
cycle on its vertices, by \cref{lem:app-words:sign}: if the cycle visits both states over some vertex, it contains a
path from one to the other, which projects to a closed walk of sign $-1$; otherwise it is mate-free, and its edge set is a
word. Objects with pairwise disjoint intervals are vertex-disjoint, and vertex-disjoint words
are edge-disjoint, so at most $a+q$ objects have pairwise disjoint intervals.

Choose places $z_1<z_2<\dots$ greedily: $z_1$ is the least right endpoint of an interval, and $z_{i+1}$ is the least right
endpoint of an interval contained in the places after $z_i$. The intervals ending at the chosen places are disjoint, so at
most $a+q$ places are chosen, and every interval contains a chosen place. To find $z_{i+1}$, extend the induced subgraph on the
places after $z_i$ one place at a time, and test after each extension whether its double cover has a cycle (by reachability)
and whether it is balanced (by propagating switching signs $\eta$ with $\eta_u\eta_v=-\epsilon_e\epsilon'_e$ for each edge $e$ with end signs
$\epsilon_e,\epsilon'_e$ from one root per component). These tests take polynomial bit time.

Delete every chosen place together with both ends of the at most $\omega'$ edges between the places up to it and the places
after it, at most $(1+2\omega')(a+q)$ vertices. An object surviving the deletion would have an interval containing a chosen
place $z_i$ and would avoid $z_i$; being connected, it would contain an edge between the places before and after $z_i$, whose
ends were deleted. So the rest has no unbalanced cycle and its double cover has no cycle. Every vertex has degree at most
$2\omega'$, since its edges cross the cut just before or just after it; deleting only the edges at the chosen vertices, at most
$2\omega'(1+2\omega')(a+q)$ of them, leaves the deleted vertices isolated and the same graph otherwise.

\emph{The switching.} The rest is balanced, so the propagated signs $\eta$ are consistent; multiplying the rows of the
incidence matrix by $\eta$ makes every edge directed, and the switched incidence matrix is TU
\cite[Section~19.3, Example~2]{Schrijver}, since multiplying rows by $\pm1$ keeps total unimodularity.
\end{proof}

\section{Binary signed flows and vertex lengths}\label{app:flows}

This appendix proves \cref{prop:cycles:flows,prop:cycles:tolls}. Throughout the first part, $H$ is a signed graph with vertex set $V(H)$, edge set $E(H)$
and incidence matrix $P_H$, whose column $(P_H)_e=\epsilon_ee_{u_e}+\epsilon'_ee_{v_e}$ (end signs as in \cref{sec:signed}) has a sign at each of the two distinct ends
$u_e,v_e$ of $e$. For $X\subseteq V(H)$ put $\bar X=V(H)\setminus X$; $E(X,\bar X)$ is the set of edges with exactly one end in $X$, and $z(F)=\sum_{f\in F}z_f$.
We write $m=\abs{E(H)}$. Linear programs are solved by Tardos's algorithm \cite[Theorems~2.3 and~2.4]{Tardos}. Given a linear
program $\max\set{c\T x:Ax=b,\ x\ge0}$, it reports infeasibility or unboundedness, or returns optimal primal and dual
solutions, with a number of arithmetic operations polynomial in the size of $A$ and independent of $b$ and $c$. All our
programs have constraint matrices with entries in $\set{0,\pm1}$ and polynomially many rows and columns, so these calls
are strongly polynomial.

\subsection{The cone of changes}

Fix $y\in\set{0,1}^{E(H)}$ with $P_Hy=b$. Let $P_H^y$ and $c^y$ arise from $P_H$ and $c$ by negating the columns and costs of the
edges with $y_e=1$. Negating a column negates both end signs of the edge and keeps its sign $-\epsilon_e\epsilon'_e$, so $P_H$ and
$P_H^y$ have the same unbalanced cycles. A \emph{change} at $y$ is a vector $z\in\set{0,1}^{E(H)}$ with $P_H^yz=0$. Flipping the
coordinates of $y$ in the support of $z$ gives $y'=y+(\ones-2y)\circ z$, where $\circ$ is the coordinatewise product. Then
$P_Hy'=P_Hy+P_H^yz$ and $c\T y'=c\T y+(c^y)\T z$, so $z\mapsto y+(\ones-2y)\circ z$ maps the changes bijectively onto
the feasible points, the inverse taking $y'$ to the indicator of the coordinates where $y'$ and $y$ differ, and flipping
a change $z$ changes the cost by $(c^y)\T z$. For $X\subseteq V(H)$ and $e\in E(X,\bar X)$ put
\[
  q_{X,e}(z)=z(E(X,\bar X))-2z_e=z(E(X,\bar X)\setminus\set e)-z_e .
\]

\begin{lemma}[The cone of changes]\label{lem:app-flows:cone}
The cone
\[
  \mathcal K=\set{z\in\R^{E(H)}: z\ge0,\ P_H^yz=0,\ q_{X,e}(z)\ge0\text{ for all }X\subseteq V(H)\text{ and }e\in E(X,\bar X)}
\]
is the cone generated by the changes at $y$.
\end{lemma}

\begin{proof}
Every change $z$ lies in $\mathcal K$. Indeed, sum the rows of $P_H^yz=0$ over $v\in X$. An edge with both ends in $X$ contributes
$\pm2z_f$ or $0$, and an edge of $E(X,\bar X)$ contributes $\pm z_f$, so $z(E(X,\bar X))$ is even. Hence a binary $z$ with
$z_e=1$ has a second edge in $E(X,\bar X)$, and $q_{X,e}(z)\ge0$.

Conversely, let $z\in \mathcal K$, $z\ne0$, and scale it so that $z_e<\frac13$ for every $e$. We build an auxiliary simple graph
$\hat H$ with edge weights $x$. Call an end of $e$ a \emph{plus end} or a \emph{minus end} according to its sign in $P_H^y$, and
let $r_v$ be the number of minus ends at $v$. The graph $\hat H$ has the following vertices and edges.
\begin{itemize}
\item For every vertex $v$ of $H$, $r_v$ \emph{slots}, which form the \emph{class} of $v$.
\item For every edge $e$ and each of its ends $w\in\set{u_e,v_e}$, a \emph{private node} $p_{e,w}$. It is joined to every
slot of $w$ by an edge of weight $\omega_{e,w}/r_w$. Here $\omega_{e,w}=z_e$ if the end is a plus end, and
$\omega_{e,w}=1-z_e$ if it is a minus end.
\item For an edge $e$ with two plus ends, an edge $p_{e,u_e}p_{e,v_e}$ of weight $1-z_e$. For two minus ends, the same edge
with weight $z_e$.
\item For an edge with one plus and one minus end, a \emph{midpoint} $m_e$, joined to the private node at the plus end
with weight $1-z_e$ and to the private node at the minus end with weight $z_e$.
\end{itemize}
If $r_w=0$ there are no slot edges at $w$. Then every end at $w$ is a plus end, and the row $w$ of $P_H^yz=0$ reads
$\sum_{e\ni w}z_e=0$, so $\omega_{e,w}=0$ for every private node at $w$.

\emph{Degrees.} All weights are nonnegative. A slot of $v$ has degree
\[
  \frac1{r_v}\Bigl(\sum_{\text{plus ends at }v}z_e+\sum_{\text{minus ends at }v}(1-z_e)\Bigr)=\frac{(P_H^yz)_v+r_v}{r_v}=1 .
\]
A private node has slot weight $\omega_{e,w}$ and one further edge. That edge has weight $1-\omega_{e,w}$ in each of the
three cases, so the degree is one. A midpoint has degree $(1-z_e)+z_e=1$.

\emph{Odd sets.} Let $S$ be a set of an odd number of vertices of $\hat H$; we show $x(E(S,\bar S))\ge1$, where $\bar S=V(\hat H)\setminus S$.

Suppose first that $S$ contains some but not all slots of a vertex $v$. Every private node $p$ at $v$ has an edge of weight
$\omega_p/r_v$ to some slot on the other side of $S$ from $p$. Its contribution is therefore at least $\omega_p/r_v$, and
the private nodes at $v$ together contribute at least $\sum_p\omega_p/r_v=r_v/r_v=1$.

Otherwise every class lies wholly inside or wholly outside $S$. Let $X$ be the set of vertices of $H$ with a nonempty
class lying in $S$. Contract each nonempty class to one vertex $[v]$; this does not change $x(E(S,\bar S))$. For a vertex $v$ with
$r_v=0$, add a formal vertex $[v]$ outside $S$, joined to each private node at $v$ by a formal edge of weight $z_e=0$; this
does not change $x(E(S,\bar S))$ either. Every edge $e$ of $H$ now gives a path from $[u_e]$ to $[v_e]$ through its private
nodes (and its midpoint), whose edge weights alternate between $z_e$ and $1-z_e$, and $[v]$ lies on the side of $S$
given by $X$. Call the edges of weight $1-z_e$ \emph{heavy}.

Every private node and every midpoint lies on exactly one heavy edge, and $[v]$ lies on exactly $r_v$ heavy edges (those
of the minus ends at $v$). Summing heavy degrees over the side $S$ therefore gives $\abs S$, which is odd. This sum is
twice the number of heavy edges inside $S$ plus the number of heavy edges crossing $E(S,\bar S)$, so an odd number of heavy
edges cross.

If at least two cross, $x(E(S,\bar S))>2\cdot\frac23\ge1$. Suppose exactly one heavy edge crosses, on the path of $e$. If
$e\notin E(X,\bar X)$, the path of $e$ starts and ends on the same side of $S$, so it crosses at least twice. Its other
crossing edges are not heavy, so they have weight $z_e$, and the path contributes at least $(1-z_e)+z_e=1$. If
$e\in E(X,\bar X)$, the path of every $f\in E(X,\bar X)\setminus\set e$ crosses and has no heavy crossing edge, so it contributes
at least $z_f$. The total is at least $1-z_e+z(E(X,\bar X)\setminus\set e)=1+q_{X,e}(z)\ge1$.

\emph{Perfect matchings.} Let $\mathcal P$ be the polytope of $x\ge0$ with $x(E(v))\le1$ at every vertex $v$ and
$x(E(\hat H[S]))\le(\abs S-1)/2$ for every odd vertex set $S$; here $E(\hat H[S])$ is the set of edges with both ends in $S$, and $E(v)$ is the set of edges at $v$. By Edmonds's
theorem \cite[Theorem~(P)]{Edmonds65}, the vertices of $\mathcal P$ are the indicators of matchings. The vectors of $\mathcal P$ with
$x(E(v))=1$ for all $v$ form a face of $\mathcal P$. Its vertices are the indicators of perfect matchings, so it is their convex
hull. Our weights satisfy $x(E(v))=1$. For odd $S$ they satisfy
$2x(E(\hat H[S]))=\sum_{v\in S}x(E(v))-x(E(S,\bar S))=\abs S-x(E(S,\bar S))\le\abs S-1$. Hence $x=\sum_M\theta_M\ones_M$ is a
convex combination of perfect matchings $M$ of $\hat H$.

\emph{Changes from a matching.} For a perfect matching $M$ and an edge $e$ of $H$, put $\zeta^M_e=1$ if the private node at a plus end
of $e$ is matched to a slot, or if the private node at a minus end is not matched to a slot, and $\zeta^M_e=0$ otherwise. The
two ends give the same value. For two plus ends, either the edge $p_{e,u_e}p_{e,v_e}$ is in $M$ or both private nodes are
matched to slots. For two minus ends the same holds with the roles exchanged. For opposite ends the midpoint is matched to
exactly one of the two private nodes, and in both cases the two ends agree.

At a vertex $v$, the $r_v$ slots are matched to $r_v$ private nodes at $v$. These are the plus ends with $\zeta^M_e=1$ and the
minus ends with $\zeta^M_e=0$. So $\#\set{\text{plus ends with }\zeta^M_e=1}=\#\set{\text{minus ends with }\zeta^M_e=1}$, that is,
$(P_H^y\zeta^M)_v=0$, and $\zeta^M$ is zero or a change.

Finally, $\sum_M\theta_M\zeta^M_e$ is the total weight of the slot edges at a plus end of $e$, which is $z_e$. At a minus end
it is one minus that total, which is $1-(1-z_e)=z_e$. Hence $z=\sum_M\theta_M\zeta^M$, and undoing the scaling shows that $z$ is
a nonnegative combination of changes.
\end{proof}

\begin{lemma}[A ternary extended formulation]\label{lem:app-flows:ext}
Let $\hat{\mathcal K}$ be the set of vectors $(z,a)$ with $z\ge0$, $P_H^yz=0$ and, for every edge $e$, a flow $a^{(e)}\ge0$ on the
arcs $(f,+)\colon u_f\to v_f$ and $(f,-)\colon v_f\to u_f$ of all edges $f\ne e$, which satisfies $a^{(e)}_{f,\pm}\le z_f$ and
sends $z_e$ units from $u_e$ to $v_e$ (net outflow $z_e$ at $u_e$, $-z_e$ at $v_e$ and $0$ elsewhere). Then the projection
of $\hat{\mathcal K}$ to the $z$ coordinates is $\mathcal K$. In equality form with slack variables, $\hat{\mathcal K}$ is described by a matrix with
entries in $\set{0,\pm1}$, with $O(m^2+m\abs{V(H)})$ rows and $O(m^2)$ columns, and a zero right-hand side.
\end{lemma}

\begin{proof}
Fix $z\ge0$ and $e$. The digraph of the arcs $(f,\pm)$, $f\ne e$, with capacities $z_f$, has a $u_e$--$v_e$ flow of value at
least $z_e$ if and only if every $u_e$--$v_e$ cut has capacity at least $z_e$, by the max-flow min-cut theorem
\cite[Theorem~7.2]{Schrijver}. A flow of larger value can be scaled down to value $z_e$. The arcs leaving a set $X$ with
$u_e\in X$, $v_e\notin X$ are one arc of each $f\in E(X,\bar X)\setminus\set e$, so the cut condition is
$z(E(X,\bar X)\setminus\set e)\ge z_e$, that is, $q_{X,e}(z)\ge0$. If instead $v_e\in X$ and $u_e\notin X$, the condition for
$\bar X$ is the same inequality. The size and the entries can be read off.
\end{proof}

By \cref{lem:app-flows:cone,lem:app-flows:ext}, the projection of
$\hat{\mathcal K}_1=\hat{\mathcal K}\cap\set{\sum_ez_e=1}$ is $\mathcal K\cap\set{\ones\T z=1}$, the convex hull of the vectors
$z'/\norm{z'}_1$ over the nonzero changes $z'$.

\subsection{Improvement steps and their number}

\begin{lemma}[Improvement step]\label{lem:app-flows:step}
Given a feasible $y$, one can decide whether $y$ minimizes $c\T y$ subject to $P_Hy=b$ over $\set{0,1}^{E(H)}$, and if not, find
a change $\ones_F$ at $y$ with $(c^y)\T\ones_F=\abs F\,v^*$, where $v^*<0$ is the least value of $(c^y)\T z/\norm z_1$ over
nonzero changes $z$. This takes $m+1$ linear programs of the kind described above.
\end{lemma}

\begin{proof}
Minimize $(c^y)\T z$ over $\hat{\mathcal K}_1$, in equality form with slacks. All variables are bounded on $\hat{\mathcal K}_1$: $z\le\ones$,
$a\le z$ and the slacks are at most one. So the program is infeasible or has an optimum. If it is infeasible, there is no
nonzero change. If its optimum is nonnegative, every change has nonnegative cost. In both cases $y$ is optimal, because
every feasible point arises from $y$ by flipping a change.

Otherwise the optimum $v^*$ is negative, and it is the least normalized cost of a change by the convex hull description.
Take the optimal dual solution returned with it. The objective coefficient of $z_e$ is $c^y_e$ and that of every flow and
slack variable is $0$; the reduced cost of a variable is its objective coefficient minus the product of its column with the
dual solution, and it is nonnegative. For every feasible point of the program, its objective value minus the dual objective
value is the sum of the reduced costs times the variables. By strong duality the dual objective value is the optimum, so a
feasible point is optimal if and only
if it vanishes on every variable of positive reduced cost. Adding these equations gives the optimal face $\hat{\mathcal K}^{\mathrm{opt}}$, again with
a ternary matrix.

Now test, for $e=1,\dots,m$ in turn, whether $\hat{\mathcal K}^{\mathrm{opt}}$ together with the retained pins and $z_e=0$ is feasible, and retain the
pin $z_e=0$ if it is. Let $F$ be the set of refused pins, and $\hat{\mathcal K}^{\mathrm{opt}}_F$ the final polytope, which is nonempty.

Every point of $\hat{\mathcal K}^{\mathrm{opt}}_F$ has $z_e=0$ for $e\notin F$. It also has $z_e>0$ for $e\in F$: at the test of $e$ the set with $z_e=0$
was empty, and later pins only shrink it. The projection of $\hat{\mathcal K}^{\mathrm{opt}}$ to the $z$ coordinates is the face of the polytope
$Q=\mathcal K\cap\set{\ones\T z=1}$ on which $(c^y)\T z$ is minimal, since the objective involves only $z$. Intersecting it with the
faces $\set{z_e=0}$ of $Q$ keeps a face. A face of the convex hull of finitely many points is the
convex hull of the points it contains, so the projection of $\hat{\mathcal K}^{\mathrm{opt}}_F$ contains a normalized change $z'/\norm{z'}_1$. Its support
is $F$, so $z'=\ones_F$ and $(c^y)\T z'=\abs F\,v^*$.
\end{proof}

\begin{lemma}[Number of improvements]\label{lem:app-flows:count}
Starting from a feasible $y_0$, apply \cref{lem:app-flows:step} and flip $F$ until the current point is optimal. This stops
after fewer than $2m^3(m+1)$ improvements if $m\ge2$, and after at most one if $m=1$.
\end{lemma}

\begin{proof}
The cost decreases strictly on a finite set, so the process stops at an optimum $y^*$; this is the point we output. Let
$y_t$ be the point after $t$ improvements and $\operatorname{exc}_t=c\T(y_t-y^*)\ge0$. Before an improvement, $\operatorname{exc}_t>0$, and the
indicator of the coordinates where $y_t$ and $y^*$ differ is a change at $y_t$ of cost $-\operatorname{exc}_t$ and support at most $m$.
Hence $v^*\le-\operatorname{exc}_t/m$, and the improvement $\abs F\,v^*\le v^*$ gives $\operatorname{exc}_{t+1}\le(1-1/m)\operatorname{exc}_t$. For $m=1$ the
only change leads to an optimum.

Let $m\ge2$, and let $S_t$ be the span of the steps $s_j=y_{j+1}-y_j$ with $j\ge t$. These are vectors with entries in
$\set{0,\pm1}$, and $S_0\supseteq S_1\supseteq\cdots$. Consider an index $t_0$ before which no termination occurred, and
$t_1=t_0+2m^3$, also before termination. We show $S_{t_1}\ne S_{t_0}$.

The vector $d=y^*-y_{t_0}=\sum_{j\ge t_0}s_j$ lies in $S_{t_0}$. Suppose $d\in S_{t_1}$. Choose a basis
$s_{j_1},\dots,s_{j_k}$ of $S_{t_1}$ among the steps, and write $d=\sum_i\theta_is_{j_i}$. Restricted to $k$ rows on which
the basis is independent, Cramer's rule gives $\theta_i$ as a quotient of two determinants of $k\times k$ matrices with
entries in $\set{0,\pm1}$. The denominator is a nonzero integer, and the numerator has at most $k!\le m!$ terms of absolute
value at most one, so $\abs{\theta_i}\le m!$.

Every step $s_j$ with $j\ge t_1$ has $0<-c\T s_j=\operatorname{exc}_j-\operatorname{exc}_{j+1}\le\operatorname{exc}_{t_1}$. Moreover
\[
  \operatorname{exc}_{t_1}\le(1-1/m)^{2m^3}\operatorname{exc}_{t_0}\le2^{-2m^2}\operatorname{exc}_{t_0}<\frac{\operatorname{exc}_{t_0}}{2m\cdot m!},
\]
using $(1-1/m)^m\le\frac12$ and $2m\cdot m!<2^{2m^2}$ for $m\ge2$. Therefore
\[
  \operatorname{exc}_{t_0}=-c\T d=-\sum_i\theta_ic\T s_{j_i}\le k\cdot m!\cdot\operatorname{exc}_{t_1}<\operatorname{exc}_{t_0}/2,
\]
a contradiction, since $\operatorname{exc}_{t_0}>0$.

Now suppose at least $2m^4+1$ improvements occur. Applying this with $t_0=2im^3$ for $0\le i<m$ gives
$\dim S_0>\dim S_{2m^3}>\dots>\dim S_{2m^4}\ge1$, the last because an improvement remains, so $\dim S_0\ge m+1$. This is
impossible, as $\dim S_0\le m$; so there are at most $2m^4<2m^3(m+1)$ improvements.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{prop:cycles:flows}}{the proposition on binary signed flows}}

\begin{proof}[Proof of \cref{prop:cycles:flows}]
If $E(H)=\emptyset$, the problem is feasible if and only if $b=0$, and then $y^*$ is empty, $\varphi=0$ and no cut is
listed. Let $E(H)\ne\emptyset$.

\emph{Initialization.} Every binary $y$ has $\abs{(P_Hy)_v}\le\deg(v)$, and $\sum_v(P_Hy)_v=\sum_ey_e(\epsilon_e+\epsilon'_e)$ is even. If some
$\abs{b_v}>\deg(v)$, or $\sum_vb_v$ is odd, report infeasibility. Otherwise $\sum_v\abs{b_v}\le\sum_v\deg(v)=2m$
is even.

Add a vertex $v_*$, and for each $v$ add $\abs{b_v}$ \emph{artificial} edges $vv_*$ with end sign $\operatorname{sign}b_v$
at $v$. Their end signs at $v_*$ are $+1$ on half of all artificial edges and $-1$ on the other half. Give $v_*$ demand $0$. Using
all artificial edges and no original edge is feasible. The auxiliary graph has at most $3m$ edges.

Minimize the number of artificial edges used, by \cref{lem:app-flows:step,lem:app-flows:count}. If the minimum is positive,
report infeasibility, since an original solution extended by zeros would have value zero. Otherwise the optimum restricted
to $E(H)$ is feasible for $P_Hy=b$. From it, minimize $c\T y$ by \cref{lem:app-flows:step,lem:app-flows:count}; this gives
$y^*$.

\emph{Running time.} There are $O(m^4)$ improvements in each phase, each with $m+1$ linear programs. Every program has a
matrix with entries in $\set{0,\pm1}$ of polynomial size, right-hand side in $\set{0,1}$, and an objective that is zero, has
entries in $\set{0,\pm1}$ (in the first phase), or is $c^y$. By \cite[Theorems~2.3 and~2.4]{Tardos}, each takes a number of
operations polynomial in $m+\abs{V(H)}$. The numbers it produces have size polynomial in the input size. Between programs we
keep only the current binary point and the outcomes of comparisons.

\emph{The certificate.} Let $P_H^*=P_H^{y^*}$ and $c^*=c^{y^*}$. Since $y^*$ is optimal, every change has nonnegative cost, so by
\cref{lem:app-flows:cone,lem:app-flows:ext} the program $\min\set{(c^*)\T z:(z,a)\in\hat{\mathcal K}}$ has optimum $0$ at $z=0$. Its
constraints are the following.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $P_H^*z=0$, with dual $\varphi\in\R^{V(H)}$.
\item For each commodity $e$ and vertex $w$, conservation: the outflow of $a^{(e)}$ at $w$ minus the inflow, minus $z_e$ if
$w=u_e$, plus $z_e$ if $w=v_e$, equals $0$. Its dual is $\psi^{(e)}_w$.
\item For each $e$, each $f\ne e$ and each sign $o\in\set{+,-}$, the capacity equation $z_f-a^{(e)}_{f,o}-\varsigma^{(e)}_{f,o}=0$
with a slack $\varsigma\ge0$. Its dual is $\nu^{(e)}_{f,o}$.
\end{enumerate}
Tardos's algorithm returns an optimal dual solution, which is dual feasible: for every variable, its column times the duals
is at most its cost. The columns of $\varsigma^{(e)}_{f,o}$ give $\nu^{(e)}_{f,o}\ge0$. The columns of
$a^{(e)}_{f,+}$ and $a^{(e)}_{f,-}$ give
\[
  \psi^{(e)}_{u_f}-\psi^{(e)}_{v_f}\le\nu^{(e)}_{f,+}\qquad\text{and}\qquad
  \psi^{(e)}_{v_f}-\psi^{(e)}_{u_f}\le\nu^{(e)}_{f,-} .
\]
So $\abs{\psi^{(e)}_{u_f}-\psi^{(e)}_{v_f}}\le B^{(e)}_f:=\nu^{(e)}_{f,+}+\nu^{(e)}_{f,-}$. The column of $z_f$ gives
\[
  \rho_f:=c^*_f-\bigl((P_H^*)\T\varphi\bigr)_f+\bigl(\psi^{(f)}_{u_f}-\psi^{(f)}_{v_f}\bigr)-\sum_{e\ne f}B^{(e)}_f\ge0 .
\]
For each commodity $e$ let $w^{(e)}\in\R^{E(H)}$ have $w^{(e)}_f=B^{(e)}_f$ for $f\ne e$ and
$w^{(e)}_e=-(\psi^{(e)}_{u_e}-\psi^{(e)}_{v_e})$. Then
\[
  c^*=(P_H^*)\T\varphi+\rho+\sum_ew^{(e)} .
\]

Fix $e$, write $\psi=\psi^{(e)}$. If $\psi_{u_e}\le\psi_{v_e}$, then $w^{(e)}\ge0$, and we
add it to $\rho$.

If $\psi_{u_e}>\psi_{v_e}$, let $\tilde\psi$ be $\psi$ clipped to the interval $[\psi_{v_e},\psi_{u_e}]$. Clipping does not
increase differences: $\abs{\tilde\psi_x-\tilde\psi_{x'}}\le\abs{\psi_x-\psi_{x'}}$. Let
$\psi_{v_e}=\theta_0<\theta_1<\dots<\theta_k=\psi_{u_e}$ be the values of $\tilde\psi$. For $1\le i\le k$ put
$X_i=\set{x:\tilde\psi_x\ge\theta_i}$ and $\alpha_{X_i,e}=\theta_i-\theta_{i-1}>0$. Then $u_e\in X_i$ and $v_e\notin X_i$,
so $e\in E(X_i,\bar X_i)$.

The coordinate $e$ of $\sum_i\alpha_{X_i,e}(\ones_{E(X_i,\bar X_i)}-2\ones_e)$ is $-\sum_i\alpha_{X_i,e}=-(\psi_{u_e}-\psi_{v_e})=w^{(e)}_e$. At $f\ne e$
it is $\sum_i\alpha_{X_i,e}[f\in E(X_i,\bar X_i)]=\abs{\tilde\psi_{u_f}-\tilde\psi_{v_f}}\le B^{(e)}_f=w^{(e)}_f$. So
$w^{(e)}-\sum_i\alpha_{X_i,e}(\ones_{E(X_i,\bar X_i)}-2\ones_e)\ge0$, and we add this difference to $\rho$. This emits at most
$\abs{V(H)}-1$ cuts per commodity.

\emph{Removing balanced shores.} Let $(X,e)$ be an emitted pair, and suppose one shore $S\in\set{X,\bar X}$ is
balanced, that is, the edges with both ends in $S$ form a balanced signed graph. Columns of $P_H^*$ have the signs of $P_H$ up
to negating both ends, so balance does not depend on this choice. By the switching criterion for balance recalled with our conventions on signed graphs, some switching makes all of its edges positive: there are
$\eta_v=\pm1$ ($v\in S$) with $\eta_u\epsilon_f=-\eta_v\epsilon'_f$ for every edge $f$ of $P_H^*$ with ends $u,v\in S$, that is,
every such edge has opposite end signs after multiplying row $v$ by $\eta_v$. Then $\xi=\sum_{v\in S}\eta_v(P_H^*)_v$
has entries $0$ off $E(X,\bar X)=E(S,\bar S)$ and $\pm1$ on $E(X,\bar X)$. Negating all $\eta_v$ if necessary, $\xi_e=1$. Then
$\ones_{E(X,\bar X)}-2\ones_e+\xi$ is $0$ at $e$, lies in $\set{0,2}$ on $E(X,\bar X)\setminus\set e$, and is $0$ elsewhere. So
\[
  \alpha_{X,e}\bigl(\ones_{E(X,\bar X)}-2\ones_e\bigr)=\alpha_{X,e}\bigl(\ones_{E(X,\bar X)}-2\ones_e+\xi\bigr)
  +(P_H^*)\T\Bigl(-\alpha_{X,e}\sum_{v\in S}\eta_ve_v\Bigr),
\]
and we move the first term into $\rho$ and the second into $(P_H^*)\T\varphi$.

After this, both shores of every remaining pair $(X,e)$ contain an unbalanced cycle. The list has at most $m(\abs{V(H)}-1)$ pairs. The certificate is computed from the dual
solution with polynomially many additions, subtractions and comparisons.
\end{proof}

\subsection{Vertex lengths}

Let $\Gamma$ be a finite loopless directed multigraph with vertex set $V(\Gamma)$, arc set $A(\Gamma)$ and $n$ vertices, arc weights $w\ge0$ and arc
labels $\gamma$ in a finite abelian group $G$ of order at most $g$. The \emph{covering graph} $\tilde\Gamma$ has vertex set
$V(\Gamma)\times G$ and, for each arc $uv$ and each $a\in G$, an arc $(u,a)\to(v,a+\gamma(uv))$ of the same weight. A
\emph{list} is a finite family of simple cycles of $\Gamma$ of nonzero label, each with a positive \emph{mass}. Its \emph{load}
at a vertex is the total mass of its members through that vertex. A \emph{sublist} has the same members with masses at most
the original ones (members of mass zero are dropped).

\begin{lemma}[Multiplicative weights]\label{lem:app-flows:mw}
Let $\Pi\ge1$ be an integer and $a_0>0$ rational. For vertex lengths $y\ge0$ give an arc $uv$ the length
$\operatorname{len}(uv)=w(uv)/a_0+y_v$. One finds one of the following:
\begin{enumerate}[label=\textup{(\roman*)}]
\item vertex lengths $y\ge0$ with $\sum_vy_v\le4\Pi$ under which every simple cycle of nonzero label has length at least one;
\item $4\Pi n$ simple cycles of nonzero label and weight less than $a_0$, with repetitions, such that every vertex lies on
fewer than $3n$ of them.
\end{enumerate}
This takes at most $4\Pi n$ rounds, each consisting of $n$ runs of Dijkstra's algorithm on $\tilde\Gamma$.
\end{lemma}

\begin{proof}
If $n=0$, return $y=0$. Otherwise start with integers $u_v=1$. In each of at most $T=4\Pi n$ rounds put
$y_v=4\Pi u_v/\sum_xu_x$, so $\sum_vy_v=4\Pi$. Compute, by Dijkstra's algorithm \cite[Theorem~7.3]{KorteVygen} from each
$(v,0)$ in $\tilde\Gamma$ with the nonnegative lengths $\operatorname{len}$, the shortest walks to the vertices $(v,a)$ with $a\ne0$.

A simple cycle $C$ of nonzero label $a$ through $v$ gives a walk of $\tilde\Gamma$ from $(v,0)$ to $(v,a)$ of length $\operatorname{len}(C)$. Conversely a
walk from $(v,0)$ to $(v,a)$ projects to a closed walk of label $a$. Splitting a closed walk at repeated vertices writes
its label and its length as sums over simple cycles, and the lengths are nonnegative. So if every such shortest walk has
length at least one, every simple cycle of nonzero label has length at least one, and we return $y$.

Otherwise some such walk is shorter than one, and the splitting gives a simple cycle $C$ of nonzero label with
$\operatorname{len}(C)<1$. Store $C$ and double $u_v$ for $v\in V(C)$. Each vertex of $C$ is the head of exactly one arc of $C$, so
$\sum_{v\in V(C)}y_v\le\operatorname{len}(C)<1$ and $w(C)<a_0$. The sum $u(V(\Gamma))=\sum_xu_x$ is multiplied by
$1+\sum_{v\in V(C)}u_v/u(V(\Gamma))=1+\frac1{4\Pi}\sum_{v\in V(C)}y_v<1+\frac1{4\Pi}$.

If all $T$ rounds store a cycle, then afterwards $u(V(\Gamma))<n(1+\frac1{4\Pi})^{4\Pi n}\le ne^n\le n3^n\le6^n<2^{3n}$. A vertex on $k$
stored cycles has $u_v=2^k\le u(V(\Gamma))$, so $k<3n$. Return the stored cycles.
\end{proof}

\begin{lemma}[Integral paths]\label{lem:app-flows:paths}
Let a finite digraph have nonnegative arc weights and disjoint vertex sets $A,B$. Let a family of $A$--$B$ paths with
positive masses have total mass at least an integer $k\ge1$, load at most one at every vertex, and every path of weight less
than $\omega$. Then there are $k$ pairwise vertex-disjoint $A$--$B$ paths of total weight less than $k\omega$.
\end{lemma}

\begin{proof}
Scale the masses by a factor at most one so that their total is $k$; the load stays at most one and the weighted cost
$\sum_Q\theta_Qw(Q)$ is less than $k\omega$. Split every vertex $x$ into $x^-$ and $x^+$ joined by an arc of capacity $[0,1]$ and
weight $0$. Replace every arc $uv$ by $u^+\to v^-$ with capacity $[0,k]$ and its weight. Add a source $s^*$ with arcs
$s^*\to a^-$ ($a\in A$), a sink $t^*$ with arcs $b^+\to t^*$ ($b\in B$), all with capacity $[0,k]$ and weight $0$, and an
arc $t^*\to s^*$ with capacity $[k,k]$ and weight $0$.

The masses give a feasible circulation: put on every arc the total mass of the paths using it. Its cost is
$\sum_Q\theta_Qw(Q)$. The incidence matrix $M$ of a digraph is totally unimodular \cite[Section~19.3, Example~2]{Schrijver}.
Hence so is the matrix with row blocks $M,-M,I,-I$. By \cite[Theorem~19.1]{Schrijver}, the bounded polytope of circulations within the integral bounds is
integral, and some integral circulation has cost at most $\sum_Q\theta_Qw(Q)$.

It carries $k$ on $t^*s^*$ and at most one unit through each $x^-x^+$. Removing $t^*s^*$ and repeatedly following
unit arcs from $s^*$ decomposes the flow into $k$ paths from $s^*$ to $t^*$ and some cycles. The paths use every
split arc at most once in total, so they give $k$ vertex-disjoint $A$--$B$ paths. Dropping the cycles does not increase the
cost, as weights are nonnegative.
\end{proof}

\begin{lemma}[Certified cheap surviving subgraphs]\label{lem:app-flows:certify}
Let $g\ge2$, $c_{\mathrm{dl}}\ge1$, and let $c_{\mathrm{tol}},P_s,F_0$ be as in \cref{prop:cycles:tolls}. Let $1\le s\le c_{\mathrm{dl}}+1$, and let a list of cycles
of $\Gamma$, each of weight less than $a_0$, have total mass at least $P_s$ and load at most one at every vertex. Then the
list contains $s$ pairwise vertex-disjoint cycles, or $\Gamma$ has a subgraph of weight at most $F_0a_0$ that contains a cycle
of nonzero label after the deletion of any $c_{\mathrm{dl}}$ vertices.
\end{lemma}

\begin{proof}
Induct on $s$. For $s=1$ the list is nonempty, as $P_1=1$. Let $s\ge2$.

\emph{Two disjoint heavy parts.} If two sublists with disjoint vertex unions both have mass at least $P_{s-1}$, apply
induction to each. If either gives the subgraph, we are done. Otherwise we get $2(s-1)\ge s$ pairwise disjoint cycles. So
assume from now on
\begin{equation}\label{eq:app-flows:star}
  \text{no two sublists with disjoint vertex unions both have mass at least }P_{s-1}.
\end{equation}

\emph{A heavily charged cycle.} Take a maximal family of pairwise vertex-disjoint members of the list. If it has at least $s$
members, we are done; otherwise it has at most $s-1$. Every member meets one of them; charge its whole mass to one common
vertex with one of them. The total mass is at least $P_s=1+3(s-1)(c_{\mathrm{dl}}+1)(P_{s-1}+2c_{\mathrm{tol}}+1)$, so some member $Q_0$ of the family
receives charge more than $3(c_{\mathrm{dl}}+1)(P_{s-1}+2c_{\mathrm{tol}}+1)$. The charge at a vertex is at most the load there, so at most one.

List the vertices of $Q_0$ along the cycle from an arbitrary first vertex. Cut this order into consecutive disjoint
intervals, closing each interval as soon as its charge reaches $P_{s-1}+2c_{\mathrm{tol}}$. Every closed interval has charge less than
$P_{s-1}+2c_{\mathrm{tol}}+1$, since its last vertex adds at most one. If fewer than $3(c_{\mathrm{dl}}+1)$ intervals closed, the charge of $Q_0$
would be less than $(3(c_{\mathrm{dl}}+1)-1)(P_{s-1}+2c_{\mathrm{tol}}+1)+(P_{s-1}+2c_{\mathrm{tol}})<3(c_{\mathrm{dl}}+1)(P_{s-1}+2c_{\mathrm{tol}}+1)$, the last term bounding the vertices
after the last closed interval. So at least $3(c_{\mathrm{dl}}+1)$ intervals close; we keep the first $3(c_{\mathrm{dl}}+1)$. Group them into $c_{\mathrm{dl}}+1$ triples
$(I_1,I_2,I_3)$ of consecutive intervals, in order. For a vertex $x$ of $Q_0$ let $\varphi(x)$ be the label of the segment
of $Q_0$ from its first vertex to $x$. For $x$ before $x'$, write $Q_0[x,x']$ for the segment from $x$ to $x'$; its label is
$\varphi(x')-\varphi(x)$.

Fix a triple. We build two families of paths.

\emph{Paths in the covering graph.} Every member $C$ charged at $x\in I_2$, of label $a\ne0$, gives the path of $\tilde\Gamma$ that starts at
$(x,\varphi(x))$, follows $C$ once around and ends at $(x,\varphi(x)+a)$. The two copies of $x$ differ and every other vertex
of $C$ occurs once, so this is a path. The load of these paths at a vertex $(v,a)$ of $\tilde\Gamma$ is at most the load of the
list at $v$, so at most one. Their mass is at least $P_{s-1}+2c_{\mathrm{tol}}\ge c_{\mathrm{tol}}$, and each has weight $w(C)<a_0$. They join
$A_2=\set{(u,\varphi(u)):u\in I_2}$ to $B_2=\set{(v,a):v\in I_2,\ a\ne\varphi(v)}$, which is disjoint from $A_2$. By
\cref{lem:app-flows:paths} there are $c_{\mathrm{tol}}$ vertex-disjoint $A_2$--$B_2$ paths in $\tilde\Gamma$ of total weight less than $c_{\mathrm{tol}} a_0$.

\emph{Return paths.} Let $\mathcal A$ and $\mathcal B$ be the sublists of members charged in $I_3$ and in $I_1$. They are
disjoint parts of the list, each of mass at least $P_{s-1}+2c_{\mathrm{tol}}$. While some $C\in\mathcal A$ and $C'\in\mathcal B$ of positive
remaining mass share a vertex, form the pair $(C,C')$ with mass $\theta=\min$ of their remaining masses, and subtract $\theta$
from both. Each step exhausts a member, so this stops. At the end the members of positive remaining mass in $\mathcal A$ and in
$\mathcal B$ have disjoint vertex unions, so by \eqref{eq:app-flows:star} one of the two remainders has mass less than $P_{s-1}$.
Hence the pairs have total mass more than $2c_{\mathrm{tol}}$.

For a pair $(C,C')$ with $C$ charged at $x_3\in I_3$, $C'$ charged at $x_1\in I_1$ and a common vertex $z$, follow $C$ from $x_3$ to
$z$ and then $C'$ from $z$ to $x_1$, and erase closed subwalks. This gives a path from $x_3$ to $x_1$ on vertices of $C\cup C'$, of
weight less than $2a_0$. Give it the mass of the pair. The load of these paths at $v$ is at most the remaining-mass decrease
of the members of $\mathcal A\cup\mathcal B$ through $v$, so at most one. By \cref{lem:app-flows:paths} there are $c_{\mathrm{tol}}$
vertex-disjoint $I_3$--$I_1$ paths in $\Gamma$ of total weight less than $2c_{\mathrm{tol}} a_0$.

\emph{The subgraph.} Let $\Gamma'$ consist of the arcs of $Q_0$, of the projections to $\Gamma$ of the $c_{\mathrm{tol}}$ covering paths of
every triple, and of the $c_{\mathrm{tol}}$ return paths of every triple. Its weight is less than $a_0+(c_{\mathrm{dl}}+1)(c_{\mathrm{tol}} a_0+2c_{\mathrm{tol}} a_0)=F_0a_0$.

Let $X$ be a set of at most $c_{\mathrm{dl}}$ vertices. The $c_{\mathrm{dl}}+1$ triples have disjoint vertex sets, so $X$ misses $I_1\cup I_2\cup I_3$ for
some triple. Each vertex of $X$ has at most $g$ copies in $\tilde\Gamma$, and the covering paths are vertex-disjoint, so at most
$gc_{\mathrm{dl}}<c_{\mathrm{tol}}$ of them meet a copy of $X$. Let $Q'$ be the projection of a covering path that does not, from $u$ to $v$ ($u,v\in I_2$,
ending at $(v,a)$ with $a\ne\varphi(v)$); its label is $a-\varphi(u)$. At most $c_{\mathrm{dl}}<c_{\mathrm{tol}}$ return paths meet $X$; let $S$ be one
that does not, from $x_3\in I_3$ to $x_1\in I_1$. The closed walks
\[
  Q_0[x_1,x_3]\,S\qquad\text{and}\qquad Q_0[x_1,u]\,Q'\,Q_0[v,x_3]\,S
\]
lie in $\Gamma'-X$, since the segments of $Q_0$ stay inside $I_1\cup I_2\cup I_3$. Their labels differ by
\[
  \bigl(\varphi(u)-\varphi(x_1)\bigr)+\bigl(a-\varphi(u)\bigr)+\bigl(\varphi(x_3)-\varphi(v)\bigr)-\bigl(\varphi(x_3)-\varphi(x_1)\bigr)
  =a-\varphi(v)\ne0,
\]
so one of them has nonzero label. Splitting it at repeated vertices writes its label as a sum of labels of cycles of
$\Gamma'-X$, so one of these cycles has nonzero label.
\end{proof}

\begin{proof}[Proof of \cref{prop:cycles:tolls}]
Apply \cref{lem:app-flows:mw} with $\Pi=P_{c_{\mathrm{dl}}+1}$, so $4\Pi=P_0$. It runs $O(n)$ rounds for fixed $g,c_{\mathrm{dl}}$. Each round consists of
$n$ runs of Dijkstra's algorithm on at most $gn$ vertices and $g\abs{A(\Gamma)}$ arcs, with lengths obtained from the input by
arithmetic operations. The integers $u_v$ have at most $3n$ bits. This gives (i), or the list of (ii).

Given the list of (ii), give each stored cycle mass $1/(3n)$. The total mass is $P_0n/(3n)=\frac43P_{c_{\mathrm{dl}}+1}\ge P_{c_{\mathrm{dl}}+1}$,
and the load is less than one at every vertex. \Cref{lem:app-flows:certify} with $s=c_{\mathrm{dl}}+1$ gives the subgraph, or
$c_{\mathrm{dl}}+1$ disjoint cycles of nonzero label of weight less than $a_0$. Their union weighs less than $(c_{\mathrm{dl}}+1)a_0\le F_0a_0$, and
any $c_{\mathrm{dl}}$ deletions miss one of them.
\end{proof}

\section{Ordered partitions}\label{app:order}

This appendix proves \cref{lem:cycles:order}, which orders the vertices of a digraph in pieces of small round-trip
radius so that a hidden short list of paths and cycles crosses every prefix boundary few times; the lemma is used in
\cref{sec:potentials}.

Throughout, $\Gamma$ is a finite loopless directed multigraph on the vertex set $V(\Gamma)$, $n=\abs{V(\Gamma)}$, with nonnegative
rational arc lengths $\ell$, and $d_\Gamma(u,v)\in\Q_{\ge0}\cup\set{\infty}$ is the directed distance, the least length of a walk
from $u$ to $v$. Since lengths are nonnegative, a shortest walk can be taken with at most $n-1$ arcs, so all distances are
found by the recursion $d^{(j+1)}_\Gamma(u,v)=\min\bigl(d^{(j)}_\Gamma(u,v),\min_{wv}(d^{(j)}_\Gamma(u,w)+\ell(wv))\bigr)$ over $n-1$ rounds, with
$d^{(0)}_\Gamma(u,v)=0$ for $u=v$ and $\infty$ otherwise. 

For $c\in V(\Gamma)$ and $r\in\Q_{\ge0}\cup\set\infty$ write
\[
  B^-(c,r)=\set{x\in V(\Gamma):d_\Gamma(x,c)\le r},\qquad B^+(c,r)=\set{x\in V(\Gamma):d_\Gamma(c,x)\le r}
\]
for the \emph{backward} and the \emph{forward ball}. An arc occurrence $xy$ \emph{enters} a set $Y$ if $x\notin Y$ and
$y\in Y$, \emph{leaves} it if $x\in Y$ and $y\notin Y$, and \emph{crosses} it if it does either. A \emph{center} of a
nonempty set $Q\subseteq V(\Gamma)$ is a vertex $c\in V(\Gamma)$, not necessarily in $Q$, with $d_\Gamma(c,x)\le\frac14$ and $d_\Gamma(x,c)\le\frac14$ for
all $x\in Q$.

\subsection{Constants}

Fix an integer $c_C\ge1$ and put
\[
  c_R=12+\lceil\log_2c_C\rceil,\quad c_H=49c_Cc_R,\quad c_D=16c_C+67c_Cc_H,\quad c_K=c_C+c_D,
\]
\[
  a=\frac1{500c_K},\qquad \eta=\frac a{2n},
\]
and $c_N=2c_H+32c_K^2$. Only $\eta$ depends on the graph. We assume $n\ge1$; for $n=0$ the graph with one stage, which is
both the start and the finish, does it. Let $\operatorname{Rad}$ consist of $\frac18$, all finite distances
$d_\Gamma(v,w)$ for $v,w\in V(\Gamma)$, and all multiples $j\eta$ with $j\in\Z$ and $0\le j\eta\le1$; it has at most $n^2+1000c_Kn+2$ elements.
The \emph{basic balls} are the sets $B^-(c,r)$ and $B^+(c,r)$ with $c\in V(\Gamma)$ and $r\in\operatorname{Rad}$. A \emph{$c_N$-set} is a set
\[
  \set{x\in V(\Gamma):\chi\bigl(\mathbf 1[x\in\mathcal B_1],\dots,\mathbf 1[x\in\mathcal B_{c_N}]\bigr)=1}
\]
for basic balls $\mathcal B_1,\dots,\mathcal B_{c_N}$ and a Boolean function $\chi\colon\set{0,1}^{c_N}\to\set{0,1}$. Every Boolean
combination of at most $c_N$ basic balls is a $c_N$-set; so are $V(\Gamma)$ and $\emptyset$. There are at most
$2^{2^{c_N}}\bigl(2n\abs{\operatorname{Rad}}\bigr)^{c_N}$ of them, a polynomial in $n$ for fixed $c_C$.

\subsection{The directed acyclic graph}

\begin{lemma}[The directed acyclic graph of $c_N$-sets]\label{lem:app-order:dag}
For fixed $c_C$, the following directed acyclic graph $\mathcal D$ is constructed in strongly polynomial time. Its main stages
are the distinct $c_N$-sets, each carrying itself; the start carries $V(\Gamma)$ and the finish carries $\emptyset$. For every two
$c_N$-sets $S'\subsetneq S$, every $c_N$-set $Y$ and every vertex $c$ such that $Q=(S\setminus S')\cap Y$ is empty or has center
$c$, $\mathcal D$ contains a private chain of transitions from $S$ to $S'$: first, if $Q\ne\emptyset$, the transition from $S$
to $S\setminus Q$ emitting the piece $Q$ with center $c$; then one transition for each vertex $v$ of
$S\setminus(S'\cup Q)$, in the order of the input, emitting the piece $\set v$ with center $v$. The intermediate stages of a
chain are new and carry the sets reached. Every transition emits a nonempty piece with a center, and every stage carries a
set strictly smaller than the stages before it.
\end{lemma}

\begin{proof}
The distances take $O(n^2(n+\abs{A(\Gamma)}))$ operations, and $\operatorname{Rad}$ follows by additions of $\eta$, a rational of polynomial
encoding length. Each basic ball is listed by $n$ comparisons, and each $c_N$-set by evaluating $\chi$ at $n$ vertices. There
are polynomially many triples $(S,S',Y)$ and vertices $c$; for each, $Q$ and the center test take $O(n^2)$ comparisons, and a
chain has at most $n$ transitions. All numbers are input lengths, sums of at most $n-1$ of them, $\frac18$, or the multiples $j\eta$ with $0\le j\eta\le1$, all of
polynomial encoding length.
A singleton $\set v$ has center $v$. Every transition removes a nonempty piece, so the carried sets strictly decrease along
every path, and $\mathcal D$ is acyclic.
\end{proof}

The rest of the appendix shows that $\mathcal D$ has a good path for every list. We
call a sequence of $c_N$-sets $V(\Gamma)=S_0\supsetneq S_1\supsetneq\dots\supsetneq S_T=\emptyset$, together with $c_N$-sets $Y_t$ and
vertices $c_t$ for $t=0,\dots,T-1$ such that $Q_t=(S_t\setminus S_{t+1})\cap Y_t$ is empty or has center $c_t$, a \emph{schedule}. A schedule is a
path of $\mathcal D$ from start to finish. It emits, for $t=0,1,\dots$, first $Q_t$ and then the vertices of
$S_t\setminus(S_{t+1}\cup Q_t)$ one at a time.

\subsection{Potentials}

\begin{lemma}[Potentials on a piece]\label{lem:app-order:potential}
Let the arcs carry labels $\gamma(xy)$ in a finite abelian group such that every simple cycle of nonzero label has length at least one.
Let $Q$ have center $c$, and for $x\in Q$ let $\phi(x)$ be the label of a fixed walk of length $d_\Gamma(c,x)$ from $c$ to $x$. Then
every arc $xy$ with $x,y\in Q$ and $\ell(xy)<\frac14$ has label $\phi(y)-\phi(x)$.
\end{lemma}

\begin{proof}
A closed walk of length less than one has label zero: its arcs, with multiplicity, split into simple cycles, each of length at
most that of the walk because lengths are nonnegative, and each such cycle has label zero by hypothesis. Let $P_x,P_y$ be the
fixed walks from $c$ to $x$ and to $y$, and let $P_{yc}$ be a walk of length $d_\Gamma(y,c)\le\frac14$ from $y$ to $c$. The closed walks
$P_x\,xy\,P_{yc}$ and $P_yP_{yc}$ have lengths at most $\frac14+\ell(xy)+\frac14<1$ and $\frac12$, so both have label zero: $\phi(x)+\gamma(xy)+\gamma(P_{yc})=0$ and $\phi(y)+\gamma(P_{yc})=0$.
Subtracting the two identities gives $\gamma(xy)=\phi(y)-\phi(x)$.
\end{proof}

The walks are found with the distances. The walk from $c$ to $c$ is empty. For $x\ne c$ with $d_\Gamma(c,x)<\infty$ the least
round $j$ with $d^{(j)}_\Gamma(c,x)=d_\Gamma(c,x)$ is positive, since $d^{(0)}_\Gamma(c,x)=\infty$, and we follow a predecessor that
attains $d^{(j)}_\Gamma(c,x)$ at that round. Any minimizing predecessor $w$ satisfies
$d^{(j-1)}_\Gamma(c,w)=d_\Gamma(c,w)$, so the least round of
the predecessor is smaller, and the walk found has length $d_\Gamma(c,x)$. This
gives the potentials of \cref{lem:cycles:order} with $O(n)$ group operations per vertex.

\subsection{Balls crossed by few occurrences}

Fix a list $\mathcal P$ of at most $c_C$ simple paths or simple cycles of total length at most $c_C$. Occurrences of arcs are
counted with multiplicity over the list.

\begin{lemma}[Radii with few crossings]\label{lem:app-order:radius}
For every $c\in V(\Gamma)$ there are radii $r^-,r^+\in\operatorname{Rad}\cap[\frac18,\frac3{16}]$ such that each of $B^-(c,r^-)$ and $B^+(c,r^+)$
is crossed by at most $33c_C$ occurrences of $\mathcal P$.
\end{lemma}

\begin{proof}
Consider $B^-(c,r)$. An occurrence $xy$ enters it exactly when $d_\Gamma(y,c)\le r<d_\Gamma(x,c)$. Since $d_\Gamma(x,c)\le\ell(xy)+d_\Gamma(y,c)$, this
happens for $r$ in a half-open interval $[d_\Gamma(y,c),d_\Gamma(x,c))$ of length at most $\ell(xy)$, or for no $r$. Let $e(r)$ be the
number of occurrences entering $B^-(c,r)$. Then $\int_{1/8}^{3/16}e(r)\,dr$ is at most the total length $c_C$. So $e(r)\le16c_C$ for some $r\in[\frac18,\frac3{16}]$, an interval of length $\frac1{16}$. The intervals have their endpoints at distances to $c$, so $e$ is constant on $[\theta,\theta')$ for any
two consecutive elements $\theta<\theta'$ of $\set{\frac18}\cup\set{d_\Gamma(v,c):v\in V(\Gamma)}$. Hence the value $e(r)$ is attained at
the largest such element $r^-\le r$, which lies in $\operatorname{Rad}\cap[\frac18,\frac3{16}]$. Along each path or cycle of the list,
entrances into a set and departures from it alternate, so their numbers differ by at most one, and by zero for a cycle. The
occurrences leaving $B^-(c,r^-)$ are therefore at most $16c_C+c_C$, and at most $33c_C$ occurrences cross it. For $B^+(c,r)$ the
argument is the same, with departures: $xy$ leaves $B^+(c,r)$ exactly when $d_\Gamma(c,x)\le r<d_\Gamma(c,y)\le d_\Gamma(c,x)+\ell(xy)$.
\end{proof}

\subsection{The tree of cuts}

We prepare the list. In every cycle of $\mathcal P$ choose one arc, its \emph{closing arc}.
Call an occurrence \emph{long} if its length exceeds $\frac1{16}$; as the total length is at most $c_C$, there are fewer
than $16c_C$ long occurrences. Delete the closing and the long occurrences from the list. Deleting the closing arc turns a
cycle into a path, and every further deletion splits one subpath into at most two. So what remains of the at most $c_C$ walks
are fewer than $c_C+16c_C=17c_C$ subpaths, the \emph{runs}, in which every arc has length at most $\frac1{16}$. Divide each run, from its first vertex, into maximal
consecutive subpaths of length at most $\frac1{16}$, the \emph{segments}, and discard segments without arcs.  Two
consecutive segments of a run have total length more than $\frac1{16}$, since the first cannot be extended by the first arc
of the second. If a run of length $\xi$ has $s$ segments, the first $2\lfloor s/2\rfloor$ of them form $\lfloor s/2\rfloor$
disjoint consecutive pairs, so $\lfloor s/2\rfloor/16<\xi$ when $s\ge2$, and $s\le2\lfloor s/2\rfloor+1\le32\xi+1$ in
all cases. The runs have total length at most $c_C$, so there are at most $32c_C+17c_C=49c_C$ segments $\zeta_1,\dots,\zeta_p$. Every occurrence of the list is closing, long, or an arc of exactly one segment.

A \emph{cut} of a vertex set $S$ is given by two vertices $x,y$ and two radii $r^-,r^+$; with $B^-=B^-(x,r^-)$ and
$B^+=B^+(y,r^+)$ it splits $S$ into the four \emph{children}
\[
  S\cap B^-\cap B^+,\qquad S\cap B^-\setminus B^+,\qquad S\cap B^+\setminus B^-,\qquad S\setminus(B^-\cup B^+).
\]
The first is the \emph{intersection child}. The balls $B^-,B^+$ are the balls of the cut.

\paragraph{Halving a part.} For a subpath $\pi$ of a segment with at least one arc, a \emph{median arc} is an arc $xy$ of $\pi$
such that the subpath $\pi^-$ of $\pi$ from its first vertex to $x$ and the subpath $\pi^+$ from $y$ to its last vertex both
have length at most half the length of $\pi$. One exists: take the first arc at which the length of $\pi$ up to and including
that arc reaches half the length of $\pi$ (the first arc if that length is zero). Every vertex $v$ of $\pi^-$ has
$d_\Gamma(v,x)\le\frac1{16}$ and every vertex $v$ of $\pi^+$ has $d_\Gamma(y,v)\le\frac1{16}$, by following $\pi$. So for any radii in
$[\frac18,\frac3{16}]$, the cut $(x,y,r^-,r^+)$ has $\pi^-\subseteq B^-$ and $\pi^+\subseteq B^+$. Hence the child $S\cap
B^-\setminus B^+$ contains no vertex of $\pi^+$, the child $S\cap B^+\setminus B^-$ no vertex of $\pi^-$, and the child
$S\setminus(B^-\cup B^+)$ no vertex of $\pi$. The arc $xy$ has both ends in no child other than the intersection child,
because $x\in B^-$ and $y\in B^+$. Consequently
\begin{equation}\label{eq:app-order:halve}
\begin{aligned}
&\text{every arc of }\pi\text{ with both ends in }S\cap B^-\setminus B^+\text{ is an arc of }\pi^-,\\
&\text{every arc of }\pi\text{ with both ends in }S\cap B^+\setminus B^-\text{ is an arc of }\pi^+,
\end{aligned}
\end{equation}
and no arc of $\pi$ has both ends in $S\setminus(B^-\cup B^+)$. Also $d_\Gamma(x,y)\le\ell(xy)\le\frac1{16}$, so for $v$ in the
intersection child $d_\Gamma(v,x)\le r^-\le\frac3{16}$ and $d_\Gamma(x,v)\le d_\Gamma(x,y)+d_\Gamma(y,v)\le\frac1{16}+\frac3{16}$: \emph{the intersection
child has center $x$}.

\paragraph{The tree.} We build a rooted tree $\mathcal T$ whose nodes carry vertex sets, the \emph{cells}. Every node also
carries an index $s\in\set{1,\dots,p+1}$ of the current segment, a \emph{part} $\pi_\zeta$ of each segment $\zeta$ (a subpath
of $\zeta$, possibly without arcs), and the number $t_\zeta$ of cuts made for $\zeta$ on the path from the root. The root has
cell $V(\Gamma)$, $s=1$, $\pi_\zeta=\zeta$ and $t_\zeta=0$. At a node with cell $S$ and current index $s$: while $s\le p$ and
($\pi_{\zeta_s}$ has no arc or $t_{\zeta_s}=c_R$), increase $s$. If now $s=p+1$, the node is a \emph{leaf}. Otherwise let
$\pi=\pi_{\zeta_s}$, choose a median arc $xy$ of $\pi$, and radii $r^-,r^+$ for $c=x$ and $c=y$ by
\cref{lem:app-order:radius}. The cut $(x,y,r^-,r^+)$ of $S$ gives the children of the node, in the order displayed above; empty
children are omitted. The intersection child is a \emph{terminal cell}, without children. Each other child inherits all data,
with $t_{\zeta_s}$ increased by one and $\pi_{\zeta_s}$ replaced by $\pi^-$ in $S\cap B^-\setminus B^+$, by $\pi^+$ in
$S\cap B^+\setminus B^-$, and by the empty path in $S\setminus(B^-\cup B^+)$. The vertices $x,y$ need not lie in $S$.

Along every path from the root at most $c_R$ cuts are made for each segment, so every node has depth at most $pc_R\le c_H$, and
the tree is finite. The cells of the children of a node partition its cell, so the cells of the leaves and the terminal
cells partition $V(\Gamma)$. The \emph{branch} of a cell is the path from the root to it; its \emph{branch balls} are the at most
$2c_H$ balls of the cuts at its proper ancestors. Every cell is the set of vertices with prescribed membership in its branch
balls, so it is a Boolean combination of at most $2c_H$ basic balls.

\begin{lemma}[Leaves of the tree]\label{lem:app-order:leaf-data}
Let $T$ be a leaf cell. Call an occurrence of $\mathcal P$ \emph{disregarded for $T$} if it is closing, long, or crosses a
branch ball of $T$; there are at most $c_D$ such occurrences. The occurrences of $\mathcal P$ with both ends in $T$ that are not
disregarded are the arcs of at most $c_K$ simple paths, the \emph{fragments} of $T$, all of whose vertices lie in $T$; the
fragments may share vertices, and their total length is less than $\frac1{1000}$.
\end{lemma}

\begin{proof}
There are fewer than $16c_C$ long and at most $c_C$ closing occurrences, and by \cref{lem:app-order:radius} each of the at most
$2c_H$ branch balls is crossed by at most $33c_C$ occurrences; together at most $17c_C+66c_Cc_H$, which is at most $c_D$ because $c_C\le
c_Cc_H$. Delete the disregarded occurrences
from the walks of the list. As before, this leaves at most $c_C+c_D=c_K$ subpaths, possibly without arcs. Along such a
subpath no arc crosses a branch ball, so all its vertices have the same membership in every branch ball. Following the branch
from the root, at each proper ancestor of $T$ the whole subpath lies in a single child; so either all its vertices lie in $T$
or none does. The fragments are the subpaths of the first kind, and every non-disregarded occurrence with both ends in $T$
lies on one of them. They are simple paths because the walks of the list, opened at their closing arcs, are.

For the length, let $\zeta$ be a segment. By induction along the branch, every arc of $\zeta$ with both ends in the cell
of a node is an arc of the part $\pi_\zeta$ at that node: at a cut for $\zeta$ this is \eqref{eq:app-order:halve} (the
child $S\setminus(B^-\cup B^+)$ contains no such arc, and $T$ is not an intersection child), and at a cut for another
segment the part of $\zeta$ is unchanged while the cell shrinks. At a leaf, $\pi_\zeta$ has no arc or $c_R$ cuts were made
for $\zeta$, and each cut at least halves the length of the part. So the arcs of $\zeta$ with both ends in $T$ have total
length at most $2^{-c_R}/16\le2^{-12}/(16c_C)$, because $2^{\lceil\log_2c_C\rceil}\ge c_C$. The arcs of the fragments are arcs of
segments, so their total length is at most $49c_C\cdot2^{-12}/(16c_C)=49/65536<\frac1{1000}$.
\end{proof}

\subsection{Emptying a leaf}

Fix a leaf $T$ with fragments as in \cref{lem:app-order:leaf-data}. Call a fragment arc \emph{heavy} if its length exceeds
$\frac a2=1/(1000c_K)$. As the fragments have total length less than $\frac1{1000}$, there are fewer than $c_K$ heavy arcs.
Deleting them splits the at most $c_K$ fragments into fewer than $2c_K$ subpaths; discard those without arcs, and divide each
other one, from its first vertex, into maximal consecutive subpaths of length at most $\frac a2$, the \emph{portions}
$P_1,\dots,P_k$. Each portion has an arc. Two consecutive portions of one subpath have total length more than $\frac a2$, so,
as for segments, a subpath of length $\xi$ has at most $4\xi/a+1$ portions. The subpaths have total length less than
$\frac1{1000}$ and $4/(1000a)=2c_K$, so $k<2c_K+2c_K=4c_K$. Every
portion is a simple path in $T$ with at most $n-1$ arcs, and every fragment arc is heavy or an arc of exactly one portion. A
\emph{portion vertex} is a vertex of some portion.

\paragraph{Rounded distances.} Put $\rho(u,v)=\min\bigl(1,\,\eta\lceil d_\Gamma(u,v)/\eta\rceil\bigr)$, with $\rho=1$ if $d_\Gamma=\infty$. Then
$\rho(u,u)=0$, $\rho$ satisfies the triangle inequality (because $\lceil s+t\rceil\le\lceil s\rceil+\lceil t\rceil$ and
capping at one preserves it), $d_\Gamma(u,v)\le\rho(u,v)$ whenever $\rho(u,v)<1$, and $\rho(u,v)\le\ell(uv)+\eta$ for every arc $uv$
of length below $1-\eta$. For a multiple $b$ of $\eta$ with $0\le b<1$,
\[
  \set{x:\rho(u,x)\le b}=B^+(u,b),\qquad \set{x:\rho(x,u)\le b}=B^-(u,b),
\]
since for such $b$ the inequality $\eta\lceil t/\eta\rceil\le b$ holds if and only if $t\le b$. For a portion
$P=(v_0,\dots,v_m)$ and $0\le j\le m$ put $\psi_P(v_j)=\sum_{i=j}^{m-1}\rho(v_i,v_{i+1})$. This is a multiple of $\eta$, and
\[
  \psi_P(v_0)\le\sum_i\bigl(\ell(v_iv_{i+1})+\eta\bigr)\le\frac a2+(n-1)\frac a{2n}<a,
  \qquad \rho(v_i,v_j)\le\psi_P(v_i)-\psi_P(v_j)\quad(i\le j).
\]

\paragraph{Configurations.} A \emph{configuration} $\omega$ assigns to each $i\le k$ a status, \emph{active} or
\emph{finished}, a \emph{head} $h_i\in V(\Gamma)$, a \emph{budget} $b_i\in \eta\Z\cap[0,a]$, and a set $\Xi_i$ that is $\emptyset$ or an
intersection of at most $k$ basic balls of the form $B^-(c,r)$ with $r\in \eta\Z\cap[\frac18,\frac3{16}]$. It determines
\[
  F_i=B^+(h_i,b_i),\qquad X_i=\Xi_i\cap B^-(h_i,a),\qquad
  A(\omega)=T\cap\bigcup_{i\text{ active}}F_i\setminus\bigcup_{i\le k}X_i .
\]
The configuration does not refer to the portions themselves. Since $a$ and the $b_i$ are multiples of $\eta$ in $\operatorname{Rad}$,
$A(\omega)$ is a Boolean combination of the at most $2c_H$ branch balls of $T$ and at most $k+k(k+1)$ further basic balls.

We emit the vertices of $T$ in the following order. Let $\omega_0$ have all portions active, $h_i$ the first vertex of
$P_i$, $b_i=a$ and $\Xi_i=\emptyset$. First emit $T\setminus A(\omega_0)$, one vertex at a time. Then repeat the following
step while some portion is active, passing from $\omega$ to $\omega'$ and emitting $A(\omega)\setminus A(\omega')$. During
the process we maintain the following invariant, where \emph{emitted} refers to the vertices emitted so far.
\begin{enumerate}[label=\textup{(M\arabic*)}]
\item The set of unemitted vertices of $T$ is $A(\omega)$.
\item For every $i$, the emitted vertices of $P_i$ form an initial subpath $v_0,\dots,v_{j-1}$ of $P_i=(v_0,\dots,v_m)$. If
$P_i$ is active, then $j\le m$, $h_i=v_j$ and $b_i\ge\psi_{P_i}(v_j)$. If $P_i$ is finished, all its vertices are emitted
and $h_i=v_m$.
\end{enumerate}
The \emph{remaining part} of an active $P_i$ is $(v_j,\dots,v_m)$, starting at its head. By (M2) every unemitted portion
vertex lies on the remaining part of each portion containing it, and portions are simple paths, so it occurs there once.

At $\omega_0$, (M2) holds with nothing emitted since $\psi_{P_i}(v_0)<a$. Every portion vertex $v$ of $P_i$ satisfies
$\rho(h_i,v)\le\psi_{P_i}(v_0)\le a$, so it lies in $F_i$ and in $A(\omega_0)$; hence the first emissions contain no portion
vertex, and (M1) holds afterwards.

\paragraph{One step.} Let $\omega$ satisfy (M1) and (M2), with at least one active portion. A \emph{remaining arc} is an arc
$v_iv_{i+1}$ of a portion both of whose ends are unemitted; by (M2) it lies on a remaining part.

\begin{lemma}[Good balls]\label{lem:app-order:goodball}
For every active $i$ there is $s_i\in[\frac18,\frac3{16}]$ such that the set $\mathcal B_i=\set{x:\rho(x,h_i)\le s_i}$ satisfies
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{no entrance}: no remaining arc enters $\mathcal B_i$;
\item \emph{slack}: every active head $h_l\in\mathcal B_i$ has $\rho(h_l,h_i)\le s_i-3a$.
\end{enumerate}
Moreover $\mathcal B_i=B^-(h_i,\eta\lfloor s_i/\eta\rfloor)$ is a basic ball with radius in $\eta\Z\cap[\frac18,\frac3{16}]$.
\end{lemma}

\begin{proof}
A remaining arc $yz$ enters $\mathcal B_i$ exactly when $\rho(z,h_i)\le s_i<\rho(y,h_i)$, an interval of length at most
$\rho(y,h_i)-\rho(z,h_i)\le\rho(y,z)$. Summed over the remaining arcs of all portions, these lengths are at most
$\sum_P\psi_P(v_0)<ka$. Condition (b) fails for the head $h_l$ exactly when $\rho(h_l,h_i)\le s_i<\rho(h_l,h_i)+3a$, an
interval of length $3a$, which gives at most $3ka$ more. In total at most $4ka<16c_Ka=\frac{16}{500}<\frac1{16}$ is excluded
from $[\frac18,\frac3{16}]$, so a good $s_i$ exists. Since $s_i<1$, the last assertion follows from the description of
$\rho$-balls above, and $\frac18=125c_Kn\,\eta$ is a multiple of $\eta$.
\end{proof}

Fix such balls $\mathcal B_i$ for the active $i$, and for an active $l$ let $M(l)=\set{i\text{ active}:h_l\in\mathcal B_i}$. Choose an
active $j^*$ for which $M(j^*)$ is maximal under inclusion, and put
\[
  u=h_{j^*},\qquad B=\bigcap_{i\in M(j^*)}\mathcal B_i,\qquad I=\set{l\text{ active}:h_l\in B}.
\]

\begin{lemma}[The selected heads]\label{lem:app-order:heads}
\begin{enumerate}[label=\textup{(\roman*)}]
\item $j^*\in M(j^*)\cap I$, and $B\subseteq\mathcal B_{j^*}$.
\item For every $l\in I$, $\rho(u,h_l)\le\frac3{16}$ and $\rho(h_l,u)\le\frac3{16}$.
\item No remaining arc enters $B$.
\item For every $y\notin B$ and every $l\in I$, $\rho(y,h_l)>3a$.
\item For every active $l$, the vertices of the remaining part of $P_l$ that lie in $B$ form an initial subpath of it, which
is empty if $l\notin I$ and contains $h_l$ if $l\in I$.
\item The unemitted portion vertices that lie in $B$ are exactly the vertices of these initial subpaths for $l\in I$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) $h_{j^*}\in\mathcal B_{j^*}$ as $\rho(h_{j^*},h_{j^*})=0$; so $j^*\in M(j^*)$, $B\subseteq\mathcal B_{j^*}$ and $u\in B$.
(ii) Let $l\in I$. Then $h_l\in B$, so $M(l)\supseteq M(j^*)$, and equality holds by maximality. As $l\in M(l)$, we get
$l\in M(j^*)$, that is, $u\in\mathcal B_l$ and $\rho(u,h_l)\le s_l\le\frac3{16}$. Also $h_l\in B\subseteq\mathcal B_{j^*}$ gives
$\rho(h_l,u)\le\frac3{16}$. (iii) A remaining arc entering $B$ would enter some $\mathcal B_i$ with $i\in M(j^*)$. (iv) Since
$y\notin B$, some $i\in M(j^*)$ has $\rho(y,h_i)>s_i$. For $l\in I$ we have $M(l)=M(j^*)\ni i$, so $h_l\in\mathcal B_i$ and the
slack gives $\rho(h_l,h_i)\le s_i-3a$. By the triangle inequality $\rho(y,h_l)\ge\rho(y,h_i)-\rho(h_l,h_i)>3a$.
(v) Along the remaining part, consecutive vertices are joined by remaining arcs, none of which enters $B$; so once the
remaining part leaves $B$ it does not return. It starts at $h_l$, which lies in $B$ exactly when $l\in I$.
(vi) An unemitted portion vertex of $P_l$ lies on the remaining part of $P_l$, by (M2), so $P_l$ is active; if it lies in $B$,
then by (v) it lies on the initial subpath in $B$, and $l\in I$.
\end{proof}

Define $\omega'$ as follows. For $l\notin I$ nothing changes. For $l\in I$ let the remaining part be $(v_j,\dots,v_m)$ and let
$(v_j,\dots,v_q)$ be its initial subpath in $B$ given by \cref{lem:app-order:heads}(v), $q\ge j$; these vertices are
\emph{consumed}. If $q=m$, the portion becomes finished with $h'_l=v_m$ and $b'_l=0$. Otherwise it stays active with
$h'_l=v_{q+1}$, which is not in $B$, and $b'_l=b_l-\rho(h_l,h'_l)$. In both cases $\Xi'_l=B$. Put
\[
  Y=B\cap\bigcup_{l\in I}B^+(h_l,a)\cap\bigcup_{l\in I}B^-(h'_l,a),\qquad Q=A(\omega)\cap Y.
\]
The step emits first $Q$ and then the vertices of $A(\omega)\setminus(A(\omega')\cup Q)$ one at a time. The set $Y$ is a
Boolean combination of at most $3k$ basic balls.

\begin{lemma}[One step]\label{lem:app-order:step}
\begin{enumerate}[label=\textup{(\roman*)}]
\item $A(\omega')\subseteq A(\omega)$ and $Q\subseteq A(\omega)\setminus A(\omega')$, so
$Q=(A(\omega)\setminus A(\omega'))\cap Y$.
\item $Q$ contains every consumed vertex, in particular $u$, and $u$ is a center of $Q$.
\item Every portion vertex that is unemitted and not consumed lies in $A(\omega')$.
\item $\omega'$ is a configuration, and (M1) and (M2) hold for $\omega'$ after the step.
\end{enumerate}
\end{lemma}

\begin{proof}
For a continuing $l\in I$, (M2) gives $b_l\ge\psi_{P_l}(h_l)\ge\rho(h_l,h'_l)+\psi_{P_l}(h'_l)$, so
$b'_l\ge\psi_{P_l}(h'_l)\ge0$; and $b'_l$ is a multiple of $\eta$, because $\rho(h_l,h'_l)\le b_l<1$ is.

(i) Let $x\in A(\omega')$. Then $x\in T$, $x\in F'_\nu$ for some $\nu$ active in $\omega'$, and $x\notin X'_i$ for all $i$. If
$\nu\in I$, the triangle inequality gives $\rho(h_\nu,x)\le\rho(h_\nu,h'_\nu)+\rho(h'_\nu,x)\le\rho(h_\nu,h'_\nu)+b'_\nu=b_\nu$, so $F'_\nu\subseteq
F_\nu$; if $\nu\notin I$, then $F'_\nu=F_\nu$. In both cases $\nu$ is active in $\omega$, so $x\in\bigcup_{i\text{ active}}F_i$. For
$i\notin I$ we have $X_i=X'_i\not\ni x$. Let $i\in I$, and suppose $x\in X_i\subseteq B^-(h_i,a)$, so $\rho(x,h_i)\le a$. The
head $h'_\nu$ (equal to $h_\nu$ if $\nu\notin I$) is not in $B$: for $\nu\in I$ by construction, and for $\nu\notin I$ by the
definition of $I$. By \cref{lem:app-order:heads}(iv), $\rho(h'_\nu,h_i)>3a$. But $\rho(h'_\nu,h_i)\le\rho(h'_\nu,x)+\rho(x,h_i)\le
b'_\nu+a\le2a$, a contradiction. So $x\notin X_i$ for all $i$, and $x\in A(\omega)$. Next, every $x\in Q$ lies in $B\cap
B^-(h'_l,a)=X'_l$ for some $l\in I$, so $x\notin A(\omega')$.

(ii) Let $x=v_t$ be a consumed vertex of $P_l$, $l\in I$, $j\le t\le q$. It is unemitted, hence in $A(\omega)$ by (M1), and
it lies in $B$. Further $\rho(h_l,x)\le\psi_{P_l}(h_l)-\psi_{P_l}(x)\le a$, and $\rho(x,h'_l)\le\psi_{P_l}(x)\le a$
both when $h'_l=v_{q+1}$ and when $h'_l=v_m$. Since these values are below one, $x\in B^+(h_l,a)\cap B^-(h'_l,a)$, so $x\in Q$.
In particular $u=h_{j^*}\in Q$ by \cref{lem:app-order:heads}(i). For $x\in Q$ we have $x\in\mathcal B_{j^*}$, so
$d_\Gamma(x,u)\le\rho(x,u)\le s_{j^*}\le\frac3{16}$. And $x\in B^+(h_l,a)$ for some $l\in I$, so by
\cref{lem:app-order:heads}(ii), $d_\Gamma(u,x)\le d_\Gamma(u,h_l)+d_\Gamma(h_l,x)\le\frac3{16}+a<\frac14$.

(iii) Let $y$ be an unemitted, unconsumed vertex of a portion $P_\nu$. By \cref{lem:app-order:heads}(vi), $y\notin B$. By
(M2) it lies on the remaining part of $P_\nu$, once. If $\nu\in I$, it comes after $v_q$, as $v_j,\dots,v_q\in B$, so $P_\nu$ is still active and $y$ lies on its new remaining part from $h'_\nu$; if $\nu\notin I$,
$P_\nu$ is unchanged. In both cases $\rho(h'_\nu,y)\le\psi_{P_\nu}(h'_\nu)\le b'_\nu$, so $y\in F'_\nu$; and $y\in T$. As
$y\notin B$, $y\notin X'_i$ for $i\in I$. For $i\notin I$, $X'_i=X_i$, and $y\in A(\omega)$
by (M1), so $y\notin X_i$. Hence $y\in A(\omega')$.

(iv) The heads and budgets of $\omega'$ have the required ranges by the first paragraph, and $\Xi'_l=B$ is an intersection of at
most $k$ balls from \cref{lem:app-order:goodball}. After the step the unemitted vertices of $T$ are $A(\omega)\setminus\bigl(
A(\omega)\setminus A(\omega')\bigr)=A(\omega')$ by (i), which is (M1). By (ii) and (iii), the portion vertices emitted in this
step are exactly the consumed ones, all of them in the piece $Q$; by \cref{lem:app-order:heads}(vi) they are the unemitted
portion vertices in $B$. So for every $\nu$, the vertices of $P_\nu$ emitted in this step are those of the initial subpath of its
remaining part in $B$, which is empty for $\nu\notin I$. For $l\in I$ the consumed vertices
form an initial subpath of the remaining part, so the emitted vertices of $P_l$ again form an initial subpath, the new head is
the first unemitted vertex, and the budget bound was shown above; if $q=m$, all of $P_l$ is emitted and $h'_l=v_m$. Portions
not in $I$ lose no vertex. This is (M2).
\end{proof}

\begin{lemma}[Emptying a leaf]\label{lem:app-order:leaf}
The emissions above end after at most $4c_Kn$ steps with all of $T$ emitted. Let $S^{\mathrm{later}}$ be a set disjoint
from $T$ that is a Boolean combination of the branch balls of $T$. Then the sets $T\cup S^{\mathrm{later}}$, then $A(\omega)\cup
S^{\mathrm{later}}$ for the configurations $\omega$ reached, in order, and finally $S^{\mathrm{later}}$, with repetitions
removed, form a \emph{schedule segment}: consecutive sets $S\supsetneq S'$ are $c_N$-sets, and with the set $Y$ of the step
\textup{(}$Y=\emptyset$ for the first emissions\textup{)} and the vertex $u$, the piece $(S\setminus S')\cap Y$ is empty or has
center $u$, and the vertices of $S\setminus S'$ outside it are those emitted singly. At every moment of the process,
including between the piece and the single vertices of a step, at most $5c_K$ occurrences of fragment arcs have exactly one
end emitted.
\end{lemma}

\begin{proof}
Each step consumes $u$, so the number of unemitted portion vertices drops, and there are at most $4c_Kn$ steps. When no portion
is active, $A(\omega)=T\cap\emptyset=\emptyset$, so all of $T$ is emitted by (M1). Each set $A(\omega)\cup S^{\mathrm{later}}$ is a Boolean
combination of the branch balls of $T$, shared with $S^{\mathrm{later}}$, and $k^2+2k$ further basic balls, at most
$2c_H+16c_K^2+8c_K\le c_N$ in all; so it is a $c_N$-set. So is $T\cup S^{\mathrm{later}}$, and so is each $Y$, a Boolean combination of
at most $3k\le12c_K$ basic balls. The
consecutive sets strictly decrease, since each step emits $u$ and the first emissions are $T\setminus A(\omega_0)$ (skipped if
empty). By \cref{lem:app-order:step}(i),(ii), $Q=\bigl((A(\omega)\cup S^{\mathrm{later}})\setminus(A(\omega')\cup
S^{\mathrm{later}})\bigr)\cap Y$ and $u$ is its center; the first emissions use $Y=\emptyset$.

For the crossings, the heavy arcs are fewer than $c_K$. Every other fragment arc is an arc of a portion. By (M2), at every
moment the emitted vertices of each portion form an initial subpath, and the single vertices emitted in a step are not portion
vertices; so at every moment at most one arc of each portion has exactly one end emitted. With $k\le4c_K$ portions this gives at
most $c_K+4c_K=5c_K$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{lem:cycles:order}}{the lemma}}

\begin{proof}[Proof of \cref{lem:cycles:order}]
The directed acyclic graph is $\mathcal D$ of \cref{lem:app-order:dag}, with the potentials of
\cref{lem:app-order:potential} on its pieces; both are constructed in strongly polynomial time for fixed $c_C$, and neither
uses the list.

Fix a list $\mathcal P$ as in \cref{lem:cycles:order} and build the tree $\mathcal T$. Order its terminal and leaf cells by
depth-first search, visiting the children of every node in the order in which they are listed. Emit them in this order: a
terminal cell as one piece with center $x$, the tail of the median arc of its parent's cut; a leaf cell by the process of
\cref{lem:app-order:leaf}. As the terminal and leaf cells partition $V(\Gamma)$, every vertex is emitted once.

We check that this is a schedule. When a terminal or leaf cell $Z$ is reached, the unemitted vertices are $Z\cup
S^{\mathrm{later}}$, where $S^{\mathrm{later}}$ is the union, over the proper ancestors of $Z$, of the cells of their
children listed after the child on the branch of $Z$; every vertex of a child listed before it, and of its subtree, has been
emitted. Each of these later cells is the set of vertices with prescribed membership in balls of cuts at proper ancestors of
$Z$, so $S^{\mathrm{later}}$ is a Boolean combination of the at most $2c_H$ branch balls of $Z$, and so is $Z$. A terminal cell
is emitted by one transition from $Z\cup S^{\mathrm{later}}$ to $S^{\mathrm{later}}$ with $Y=Z$; it is nonempty, as empty
children are omitted, and its center was verified in the paragraph on halving. A leaf cell is emitted by the schedule segment
of \cref{lem:app-order:leaf}. Consecutive segments share their end sets, so we obtain a schedule, hence a path of $\mathcal
D$ from start to finish.

Consider any moment of this schedule between two transitions. If every vertex is emitted, no occurrence has exactly one end
emitted. Otherwise let $Z$ be the terminal or leaf cell containing the next vertex to be emitted, so the cells before $Z$ in
the order are emitted, the cells after $Z$ are not, and if $Z$ is terminal none of its vertices is emitted. Let an
occurrence $xy$ of the list have exactly one end emitted, and let $Z_0$ be the deepest node on the branch of $Z$ whose cell
contains both $x$ and $y$; it exists since the root cell is $V(\Gamma)$.
\begin{itemize}
\item If $Z_0\ne Z$, the child of $Z_0$ on the branch of $Z$ does not contain both ends. If both ends lay in one other child of
$Z_0$, they would both be emitted (a child listed earlier) or both unemitted (a child listed later). So $x$ and $y$ lie in
different children of $Z_0$, their memberships in one of the two balls of the cut at $Z_0$ differ, and $xy$ crosses a branch
ball of $Z$.
\item If $Z_0=Z$, then $x,y\in Z$, so $Z$ is not terminal and is a leaf. Then $xy$ is disregarded for $Z$, or it is an
occurrence with both ends in $Z$ that is not disregarded, hence an arc of a fragment of $Z$ by \cref{lem:app-order:leaf-data}.
\end{itemize}
The disregarded occurrences number at most $c_D$ by \cref{lem:app-order:leaf-data}; if the cell is terminal, these are
the occurrences crossing one of its at most $2c_H$ branch balls, at most $66c_Cc_H\le c_D$ of them by
\cref{lem:app-order:radius}. The fragment arcs with exactly one end emitted number at most $5c_K$ by \cref{lem:app-order:leaf}. Therefore every prefix of pieces is crossed by at most
\[
  c_D+5c_K=6c_D+5c_C=101c_C+402\,c_Cc_H=101c_C+19698\,c_C^2c_R\le20000\,c_C^2c_R
\]
occurrences, in both directions and with multiplicity, since $101c_C\le302\,c_C^2c_R$.
\end{proof}

\section{Multilinear forms against tests in other characteristics}\label{app:tensor}

This appendix proves \cref{lem:transv:tensor}: part (i) in \cref{lem:app-tensor:one}, and part (ii), with several secondary
tests over distinct primes, in the sharper form of \cref{lem:app-tensor:fields}, which the proof of \cref{thm:transv:main} uses.

Throughout, $p$ is a prime and $A$ is a \emph{$d$-linear form} over $\F_p$ on $d$ Boolean vectors of length $s$, that is,
\[
  A(x^1,\dots,x^d)=\sum_{i_1,\dots,i_d\in[s]}a_{i_1\cdots i_d}\,x^1_{i_1}\cdots x^d_{i_d},\qquad
  x^1,\dots,x^d\in\set{0,1}^s,
\]
with coefficients $a_{i_1\cdots i_d}\in\F_p$. Its \emph{diagonal} consists of the values $A(e_i,\dots,e_i)=a_{i\cdots i}$, and we
say the diagonal is nonzero if all of them are. A \emph{test} over a prime $p'\ne p$ is a polynomial over $\F_{p'}$ in the $ds$
input bits that is nonzero at the zero input. A Boolean input \emph{passes} a polynomial if the polynomial is nonzero there.
A length $s_0$ is \emph{sufficient} for a class of pairs $(A,P)$ if for every $s\ge s_0$ and every pair of the class on
vectors of length $s$ some Boolean input passes both $A$ and $P$.

Restriction to a set $I$ of coordinates means fixing all bits outside $I$ in every slot to zero. It turns $A$ into a
$d$-linear form on vectors of length $\abs I$ with the diagonal entries $a_{i\cdots i}$, $i\in I$, and turns a test of
degree at most $d_P$ into a test of degree at most $d_P$ with the same value at zero. So a length sufficient for vectors of
length exactly $s_0$ is sufficient for all $s\ge s_0$, and we may always restrict to fewer coordinates.

\subsection{Functions on the cube}

Every function $f\colon\set{0,1}^n\to \mathbb K$ to a field $\mathbb K$ is the restriction of a unique \emph{multilinear} polynomial
$\sum_{T\subseteq[n]}c_T\,x_T$, where $x_T=\prod_{i\in T}x_i$.  Replacing every
power $x_i^k$, $k\ge1$, by $x_i$ does not change a polynomial on the cube and does not raise its degree. So a polynomial of
degree at most $d_P$ has a multilinear representative of degree at most $d_P$, and a multilinear polynomial of degree at most
$d_P$ is determined by its values at the points of weight at most $d_P$.

\begin{lemma}[Density of nonzero points]\label{lem:app-tensor:density}
Let $f$ be a polynomial over a field in $n$ Boolean variables, of degree at most $d_P$, that is not identically zero on
$\set{0,1}^n$. Then $f$ is nonzero at at least $2^{n-d_P}$ points of $\set{0,1}^n$.
\end{lemma}

\begin{proof}
Let $\sum_Tc_Tx_T$ be the multilinear representative, which has degree at most $d_P$ and is not the zero polynomial. Choose
$M$ with $c_M\ne0$ and $\abs M$ largest. Fix arbitrary values for the bits outside $M$. The resulting multilinear polynomial in
the bits of $M$ has coefficient $c_M$ at $x_M$, since every other monomial $x_T$ with $T\supseteq M$ has $\abs T>\abs M$ and
hence $c_T=0$. So it is not the zero polynomial, and by uniqueness of the multilinear representation it is nonzero at some
point of $\set{0,1}^M$. Each of the $2^{n-\abs M}$ fixings thus contributes a nonzero point, so there are at least
$2^{n-\abs M}\ge2^{n-d_P}$ of them.
\end{proof}

\subsection{Linear forms}

\begin{lemma}[Linear forms]\label{lem:app-tensor:linear}
Let $p\ne p'$ be primes, $d_P\ge0$ an integer, and $s\ge2d_P+1$. Let $\psi(x)=\sum_{i=1}^sa_ix_i$ with all $a_i\in\F_p$ nonzero, and let $P$
be a polynomial over $\F_{p'}$ in $x\in\set{0,1}^s$ of degree at most $d_P$ with $P(0)\ne0$. Then some $x\in\set{0,1}^s$ has
$\psi(x)\ne0$ and $P(x)\ne0$.
\end{lemma}

\begin{proof}
Let $\mathbb K$ be a finite field containing $\F_{p'}$ whose multiplicative group has order divisible by $p$; for instance the
field with $p'^k$ elements, where $k$ is the order of $p'$ modulo $p$. The multiplicative group of a finite field is cyclic,
so $\mathbb K$ contains an element $\omega$ of order $p$. Then $\omega^a$ is well defined for $a\in\F_p$, and $\omega^a=1$ only for
$a=0$. Put $w_i=\omega^{a_i}$, $c_i=w_i-1$, which is nonzero because $a_i\ne0$, and consider the functions
$u_i=1+c_ix_i$ on $\set{0,1}^s$ with values in $\mathbb K$. Since $u_i(x)=w_i^{x_i}$,
\[
  \prod_{i=1}^su_i(x)=\omega^{\psi(x)},\qquad\text{which equals $1$ exactly when $\psi(x)=0$}.
\]
Suppose, for a contradiction, that $P(x)=0$ whenever $\psi(x)\ne0$. Then $P\cdot\prod_iu_i=P$ as functions on the cube.

For $T\subseteq[s]$ put $u_T=\prod_{i\in T}u_i$. Expanding, $u_T=\sum_{S\subseteq T}\bigl(\prod_{i\in S}c_i\bigr)x_S$, with
coefficient $\prod_{i\in T}c_i\ne0$ at $x_T$. This system is triangular with respect to inclusion, so the functions $u_T$
form a basis of the functions $\set{0,1}^s\to \mathbb K$, and for every $k$ the $u_T$ with $\abs T\le k$ span the same space as the
monomials $x_T$ with $\abs T\le k$. In particular $P=\sum_{\abs T\le d_P}\gamma_Tu_T$ for some $\gamma_T\in \mathbb K$.

On the cube $u_i^2=(1+w_i)u_i-w_i$, as both sides equal $1$ at $x_i=0$ and $w_i^2$ at $x_i=1$. Hence, for every $T$,
\[
  u_T\prod_{i=1}^su_i=\prod_{i\in T}\bigl((1+w_i)u_i-w_i\bigr)\prod_{i\notin T}u_i
  =\sum_{S\subseteq T}\Bigl(\prod_{i\in S}(1+w_i)\prod_{i\in T\setminus S}(-w_i)\Bigr)u_{S\cup([s]\setminus T)} ,
\]
a combination of basis functions $u_{T'}$ with $\abs{T'}\ge s-\abs T$. For $\abs T\le d_P$ this gives $\abs{T'}\ge s-d_P>d_P$, because
$s\ge2d_P+1$. So $P\prod_iu_i$ lies in the span of the $u_{T'}$ with $\abs{T'}>d_P$, while $P$ lies in the span of those with
$\abs{T'}\le d_P$. These spans meet only in zero, so $P=P\prod_iu_i=0$ on the cube, contradicting $P(0)\ne0$.
\end{proof}

\subsection{The threshold for one secondary test}

For integers $d_P\ge0$ define $t_1(d_P)=2d_P+1$ and, for $d\ge2$,
\begin{equation}\label{eq:app-tensor:td}
  t_d(d_P)=1+(d_P+2)\bigl(3t_{d-1}(d_P)+2d_P\bigr).
\end{equation}

\begin{lemma}[One secondary test]\label{lem:app-tensor:one}
Let $p\ne p'$ be primes and $d\ge1$, $d_P\ge0$ integers. The length $t_d(d_P)$ is sufficient for all pairs consisting of a $d$-linear form
over $\F_p$ with nonzero diagonal and a test over $\F_{p'}$ of degree at most $d_P$. Moreover $t_d(d_P)\le[16(d_P+1)]^d$.
\end{lemma}

\begin{proof}
\emph{The bound.} We have $t_d\ge t_{d-1}\ge\dots\ge t_1=2d_P+1$. For $t=t_{d-1}\ge2d_P+1$ we get $(d_P+2)\cdot2d_P+1\le(d_P+2)(t-1)+1\le
(d_P+2)t$, so $t_d\le4(d_P+2)t\le8(d_P+1)t$, using $d_P+2\le2(d_P+1)$. Together with $t_1=2d_P+1\le16(d_P+1)$ this gives
$t_d\le[16(d_P+1)]^d$.

\emph{Sufficiency.} We induct on $d$. For $d=1$ this is \cref{lem:app-tensor:linear}. Let $d\ge2$, put $t=t_{d-1}(d_P)$ and
$k=d_P+2$, and let $s\ge t_d(d_P)$. Let $A$ and $P$ be as in the statement, and suppose, for a contradiction, that no Boolean input
passes both. Define the $s\times s$ matrix $B$ over $\F_p$ by $B_{ij}=A(e_j,e_i,\dots,e_i)$, so that
\[
  (Bx)_i=A(x,e_i,\dots,e_i)\quad\text{for }x\in\set{0,1}^s,\qquad B_{ii}=a_{i\cdots i}\ne0,
\]
and let $P_0(x)=P(x,0,\dots,0)$, a polynomial over $\F_{p'}$ in $s$ bits of degree at most $d_P$ with $P_0(0)=P(0)\ne0$. Write
$\operatorname{wt}(v)$ for the number of nonzero entries of a vector $v$.

\emph{Step 1: if $P_0(x)\ne0$ then $\operatorname{wt}(Bx)<t$.} Let $x\in\set{0,1}^s$ with $\operatorname{wt}(Bx)\ge t$, and let
$I$ be the support of $Bx$. Consider the $(d-1)$-linear form $A'(y^2,\dots,y^d)=A(x,y^2,\dots,y^d)$ and the polynomial
$P'(y^2,\dots,y^d)=P(x,y^2,\dots,y^d)$, both restricted to vectors $y^j$ supported on $I$. The diagonal entries of $A'$ are
$A(x,e_i,\dots,e_i)=(Bx)_i\ne0$ for $i\in I$, and $P'$ has degree at most $d_P$. If $P_0(x)\ne0$, then $P'(0)=P_0(x)\ne0$, and since
$\abs I\ge t$ the induction hypothesis gives an input $y$ with $A(x,y)\ne0$ and $P(x,y)\ne0$, contrary to our assumption. So
$P_0(x)=0$.

\emph{Step 2: few disjoint sets of $k$ independent rows.} Choose disjoint sets $R_1,\dots,R_n\subseteq[s]$ of $k$ rows of $B$
each, the rows of every $R_l$ linearly independent over $\F_p$, greedily: each $R_l$ is taken among the rows outside
$R_1\cup\dots\cup R_{l-1}$, and we stop when the remaining rows have rank less than $k$. We claim $n<2t$. Suppose $n\ge2t$, and
let $x$ be uniformly random in $\set{0,1}^s$. For each $l$, the $k\times s$ submatrix $B_{R_l}$ has an invertible $k\times k$
submatrix on some column set $K_l$. Conditioned on the bits outside $K_l$, the map $x_{K_l}\mapsto B_{R_l}x$ is injective on
$\set{0,1}^{K_l}$, because distinct Boolean vectors are distinct over $\F_p$; so $B_{R_l}x=0$ for at most one of the $2^k$
values of $x_{K_l}$, and $\Pr[B_{R_l}x=0]\le2^{-k}$. Let $Z$ be the number of $l\le2t$ with $B_{R_l}x=0$. Then
$\mathbb E Z\le2t\,2^{-k}$. If $\operatorname{wt}(Bx)<t$, at most $t-1$ of the disjoint sets $R_1,\dots,R_{2t}$ meet the support of
$Bx$, so $Z\ge t+1$. By Markov's inequality,
\[
  \Pr[\operatorname{wt}(Bx)<t]\le\Pr[Z\ge t]\le\frac{2t\,2^{-k}}{t}=2^{-d_P-1}.
\]
By Step 1, $P_0$ is nonzero at fewer than $2^{s-d_P}$ points, which contradicts \cref{lem:app-tensor:density}, as $P_0$ has degree
at most $d_P$ and $P_0(0)\ne0$. So $n\le2t-1$.

\emph{Step 3: a low-rank remainder.} Let $I=[s]\setminus(R_1\cup\dots\cup R_n)$. Then
\[
  \abs I\ge s-(2t-1)k\ge1+k(3t+2d_P)-(2t-1)k=1+k(t+2d_P+1),
\]
and the rows of $B$ indexed by $I$ have rank less than $k$. Let $B'=B_{I,I}$; its rank $b$ satisfies $b\le k-1$, and $b\ge1$ since
its diagonal is nonzero. For $x$ supported on $I$ we have $\operatorname{wt}(Bx)\ge\operatorname{wt}(B'x_I)$, so by Step 1,
\begin{equation}\label{eq:app-tensor:weight}
  x\in\set{0,1}^I,\ \operatorname{wt}(B'x)\ge t\ \Longrightarrow\ P_0(x)=0,
\end{equation}
where $x$ is extended by zeros outside $I$. Choose $b$ columns of $B'$ forming a basis of its column space, let $C$ be the
$\abs I\times b$ matrix of these columns, and let $V$ be the $b\times\abs I$ matrix with $B'=CV$. Write $c_i$ for the rows of $C$
and $v_i$ for the columns of $V$, $i\in I$, so that $c_i\cdot v_i=B_{ii}\ne0$.

Let $Y\subseteq\F_p^b$ be the span of the vectors $z$ with $\operatorname{wt}(Cz)<t$. Choose a basis $z_1,\dots,z_m$ of $Y$ among
these vectors, $m\le b$. A row $c_i$ is orthogonal to $Y$ if and only if $c_i\cdot z_l=0$ for all $l$, and each $z_l$ has
$c_i\cdot z_l\ne0$ for at most $t-1$ indices $i$. So the set $I_0$ of $i\in I$ with $c_i$ orthogonal to $Y$ has
\[
  \abs{I_0}\ge\abs I-b(t-1)\ge1+k(t+2d_P+1)-k(t-1)=1+k(2d_P+2)>2d_Pb .
\]
For $i\in I_0$ we have $v_i\notin Y$, since otherwise $c_i\cdot v_i=0$. Extend $z_1,\dots,z_m$ to a basis of $\F_p^b$ by vectors
$w_1,\dots,w_{b-m}$, and let $\ell_1,\dots,\ell_{b-m}$ be the coordinate functionals of the $w_j$ in this basis. They vanish on
$Y$, and a vector outside $Y$ has $\ell_j\ne0$ for some $j$. Since $I_0$ is nonempty, $b-m\ge1$, and some $\ell=\ell_j$ is nonzero at
$v_i$ for all $i$ in a set $J\subseteq I_0$ with $\abs J\ge\abs{I_0}/b>2d_P$.

\emph{Step 4: the linear case.} For $x\in\set{0,1}^I$ supported on $J$ put $\psi(x)=\ell(Vx)=\sum_{i\in J}\ell(v_i)x_i$, a
linear form over $\F_p$ with nonzero coefficients. If $\psi(x)\ne0$, then $Vx\notin Y$, so $Vx$ is not one of the vectors
spanning $Y$, that is, $\operatorname{wt}(B'x)=\operatorname{wt}(CVx)\ge t$, and $P_0(x)=0$ by \eqref{eq:app-tensor:weight}. So
the restriction of $P_0$ to $\set{0,1}^J$, which has degree at most $d_P$ and is nonzero at zero, vanishes wherever $\psi$ does
not. Since $\abs J\ge2d_P+1$, this contradicts \cref{lem:app-tensor:linear}.
\end{proof}

\Cref{lem:transv:tensor}(i) follows from \cref{lem:app-tensor:one}, since $s\ge[16(d_P+1)]^d\ge t_d(d_P)$.

\subsection{Several secondary tests}

\begin{lemma}[Secondary tests over several primes]\label{lem:app-tensor:fields}
Let $p,p_2,\dots,p_r$ be distinct primes, $r\ge2$, and $d\ge1$, $d_P\ge0$ integers. Put $S_2=t_d(d_P)$ and, for $3\le j\le r$,
\[
  S_j=S_{j-1}\,t_d(\bar d_j),\qquad \bar d_j=(p_j-1)\,d_P\,(1+dS_{j-1})^{d_P} .
\]
Let $A$ be a $d$-linear form over $\F_p$ on Boolean vectors of length $s\ge S_r$ with nonzero diagonal, and for $2\le j\le r$ let
$P_j$ be a polynomial over $\F_{p_j}$ in the $ds$ input bits, of degree at most $d_P$, with $P_j(0)\ne0$. Then some Boolean input
passes $A$ and all $P_j$.
\end{lemma}

\begin{proof}
We induct on $r$; the case $r=2$ is \cref{lem:app-tensor:one}. Let $r\ge3$, and put $t=S_{r-1}$, $p'=p_r$, $\bar d=\bar d_r$ and
$b_0=t_d(\bar d)$. Restricting to the first $tb_0=S_r$ coordinates, we may assume $s=tb_0$. Split $[s]$ into $t$ disjoint
\emph{pools} $B_1,\dots,B_t$ of size $b_0$. We shall choose, for every pool $\pi$ and slot $j\in[d]$, a vector
$y^{\pi,j}\in\set{0,1}^s$ supported on $B_\pi$. Given these, a \emph{switch setting} is a matrix
$\theta\in\set{0,1}^{t\times d}$, and it defines the Boolean input
\[
  x(\theta)=(x^1,\dots,x^d),\qquad x^j=\sum_{\pi=1}^t\theta_{\pi j}\,y^{\pi,j}.
\]
Every input bit of $x(\theta)$ is either $0$ or a single switch bit, so for every polynomial $h$ in the input bits,
$\theta\mapsto h(x(\theta))$ is a polynomial in the switch bits of degree at most $\deg h$ and with the same value at zero.

We choose the pools in the order $\pi=1,\dots,t$, maintaining the following property $(\mathrm I_\pi)$: for every switch setting
$\theta$ whose rows $\pi+1,\dots,t$ vanish, $P_r(x(\theta))=P_r(0)$. Property $(\mathrm I_0)$ holds. Suppose the
pools before $\pi$ are chosen with $(\mathrm I_{\pi-1})$. Let $\Sigma_\pi$ be the set of switch settings of weight at most $d_P$
supported on rows $1,\dots,\pi$. Encoding the support of $\theta$ as a sorted list of at most $d_P$ positions among the $\pi d\le td$
switch bits, padded with zeros to length $d_P$, shows $\abs{\Sigma_\pi}\le(1+dt)^{d_P}$. For $\theta\in\Sigma_\pi$ and Boolean vectors
$z^1,\dots,z^d$ supported on $B_\pi$ put
\[
  h_\theta(z)=P_r\Bigl(\sum_{\pi'<\pi}\theta_{\pi'1}y^{\pi',1}+\theta_{\pi1}z^1,\ \dots,\ \sum_{\pi'<\pi}\theta_{\pi'd}y^{\pi',d}+\theta_{\pi d}z^d\Bigr).
\]
It is a polynomial in the bits of $z$ of degree at most $d_P$, and $h_\theta(0)=P_r(0)$ by $(\mathrm I_{\pi-1})$. Put
\[
  Q(z)=\prod_{\theta\in\Sigma_\pi}\Bigl(1-\bigl(h_\theta(z)-P_r(0)\bigr)^{p'-1}\Bigr).
\]
Since $a^{p'-1}=1$ for every nonzero $a\in\F_{p'}$, each factor is $1$ if $h_\theta(z)=P_r(0)$ and $0$ otherwise. So $Q(z)\ne0$ if
and only if $h_\theta(z)=P_r(0)$ for all $\theta\in\Sigma_\pi$; moreover $Q(0)=1$ and $\deg Q\le(1+dt)^{d_P}(p'-1)d_P=\bar d$. The restriction
of $A$ to the coordinates $B_\pi$ is a $d$-linear form on vectors of length $b_0=t_d(\bar d)$ with nonzero diagonal, and $p'\ne p$. By
\cref{lem:app-tensor:one} some $z$ passes both $A$ and $Q$; set $y^{\pi,j}=z^j$. Then
\begin{equation}\label{eq:app-tensor:pool}
  A(y^{\pi,1},\dots,y^{\pi,d})\ne0
\end{equation}
and $P_r(x(\theta))=P_r(0)$ for all $\theta\in\Sigma_\pi$. The function $\varphi(\theta)=P_r(x(\theta))$ on switch settings
supported on rows $1,\dots,\pi$ is a polynomial of degree at most $d_P$ in these $\pi d$ switch bits. Its multilinear
representative has degree at most $d_P$ and is determined by its values at the points of weight at most $d_P$, all equal to $P_r(0)$;
the constant $P_r(0)$ has the same values. So $\varphi$ is constant, which is $(\mathrm I_\pi)$.

After all $t$ pools, $(\mathrm I_t)$ says that $P_r(x(\theta))=P_r(0)\ne0$ for every switch setting. Write $\theta^j\in\set{0,1}^t$
for the $j$-th column of $\theta$. By multilinearity,
\[
  A(x(\theta))=\sum_{\pi_1,\dots,\pi_d}\theta_{\pi_11}\cdots\theta_{\pi_dd}\,A(y^{\pi_1,1},\dots,y^{\pi_d,d})=A^*(\theta^1,\dots,\theta^d),
\]
where $A^*$ is a $d$-linear form on Boolean vectors of length $t$ whose diagonal entries are nonzero by \eqref{eq:app-tensor:pool}.
For $2\le j\le r-1$ the polynomials $P_j^*(\theta)=P_j(x(\theta))$ have degree at most $d_P$ and $P_j^*(0)=P_j(0)\ne0$. Since
$t=S_{r-1}$, the induction hypothesis for the primes $p,p_2,\dots,p_{r-1}$ gives a switch setting $\theta$ passing $A^*$ and all
$P_j^*$, $j<r$. The input $x(\theta)$ then passes $A$, all $P_j$ with $j<r$, and $P_r$.
\end{proof}

\Cref{lem:transv:tensor}(ii) follows. By \eqref{eq:app-tensor:td}, $t_d(d_P)$ is increasing in $d_P$, and
$t_d(d_P)\le[16(d_P+1)]^d$ by \cref{lem:app-tensor:one}. So induction on $j$ gives $\bar d_j\le\hat d_j$ and $S_j\le\hat S_j$
for the numbers $\hat d_j,\hat S_j$ of \cref{lem:transv:tensor}(ii), and \cref{lem:app-tensor:fields} applies to every
$s\ge\hat S_r$.

\section{Proof of the transversal theorem}\label{app:transv}

This appendix proves \cref{thm:transv:main}. The proof is by induction on the number of fields and, for one distinguished
field, by induction on the degree of a polynomial that detects the positive sets passing all other tests.

\subsection{Conventions and two inequalities}

Throughout, $E$ is finite, $\mathcal L\subseteq2^E$ is a ring family containing $\emptyset$ and $\mathfrak F\colon\mathcal L\to\R$ is supermodular with
$\mathfrak F(\emptyset)=0$. Put $M(\mathfrak F)=\max_{S\in\mathcal L}\mathfrak F(S)$, which is nonnegative. For $X\subseteq E$, the \emph{deletion}
$\mathcal L[E\setminus X]=\set{S\in\mathcal L:S\cap X=\emptyset}$ is again a ring family containing $\emptyset$, and we restrict $\mathfrak F$
to it; its positive sets are the positive sets of $\mathfrak F$ avoiding $X$, so
\begin{equation}\label{eq:app-transv:del}
  \tau\bigl(\mathfrak F|_{\mathcal L[E\setminus X]}\bigr)\ge\tau(\mathfrak F)-\abs X .
\end{equation}
A polynomial over a field is evaluated on membership bits; we always use its multilinear representative, obtained by
replacing every positive power of a bit by the bit, which has no larger degree and the same values. Substituting for the
bits constants, other bits or complements $1-y$ of other bits does not raise the degree.

Two inequalities are used repeatedly. For $X,Y\in\mathcal L$, supermodularity and $\mathfrak F(X\cup Y)\le M(\mathfrak F)$ give
\begin{equation}\label{eq:app-transv:meet}
  \mathfrak F(X\cap Y)\ge \mathfrak F(X)+\mathfrak F(Y)-M(\mathfrak F),\qquad \mathfrak F(X\cup Y)\ge \mathfrak F(X)+\mathfrak F(Y)-\mathfrak F(X\cap Y).
\end{equation}
If $c$ is a nonnegative submodular function on a ring family, then
$c(X\cup Y)\le c(X)+c(Y)$ and $c(X\cap Y)\le c(X)+c(Y)$, since $c(X\cup Y)+c(X\cap Y)\le c(X)+c(Y)$ and both terms on the left
are nonnegative.

\subsection{Protecting a value of a multilinear form}

\begin{lemma}[Classes of cheap sets]\label{lem:app-transv:span}
Let $\mathcal Z$ be a family of subsets of a finite set $\mathcal S$, closed under union and intersection and containing $\emptyset$ and
$\mathcal S$, and let $c\colon\mathcal Z\to\R_{\ge0}$ be submodular. Let $t\ge\max(c(\emptyset),c(\mathcal S))$, put $\mathcal Z_t=\set{Z\in\mathcal Z:
c(Z)\le t}$, and call two points of $\mathcal S$ equivalent if they lie in the same members of $\mathcal Z_t$. Over every field $\mathbb K$,
the indicator of every equivalence class lies in the span of the indicators of the members of $\mathcal Z_{2t}$.
\end{lemma}

\begin{proof}
Let $\psi$ be a linear functional on $\mathbb K^{\mathcal S}$ vanishing on the indicators $\ones_Z$, $Z\in\mathcal Z_{2t}$. We first show that $\psi(\ones_U)=0$ for every union $U$ of members of $\mathcal Z_t$. Suppose
not, and choose such a $U=X_1\cup\dots\cup X_k$ with $X_i\in\mathcal Z_t$, $\psi(\ones_U)\neq0$ and $k$ least. Since
$\psi(\ones_\emptyset)=0$ and $\psi(\ones_{X_1})=0$, we have $k\ge2$. Let $U_2$ be the set of points lying in at least two of the
sets $X_i$, and $U_{-i}=\bigcup_{j\ne i}X_j$. Then $X_i\cap U_{-i}=X_i\cap U_2$ and
$\ones_U=\ones_{X_i}+\ones_{U_{-i}}-\ones_{X_i\cap U_2}$. Minimality of $k$ gives $\psi(\ones_{U_{-i}})=0$, and
$\psi(\ones_{X_i})=0$, so
\[
  \psi(\ones_{X_i\cap U_2})=-\psi(\ones_U)\ne0\qquad(1\le i\le k).
\]
The sets $U_2=\bigcup_{i<j}(X_i\cap X_j)$ and $X_i\cap U_2$ lie in $\mathcal Z$, so $c(X_i\cap U_2)>2t$ for every $i$. Submodularity gives $c(X_i\cap U_2)\le c(X_i)+c(U_2)-c(X_i\cup U_2)$. Any two of the sets
$Y_i=X_i\cup U_2$ meet exactly in $U_2$, since a point of $Y_i\cap Y_j$ outside $U_2$ would lie in $X_i\cap X_j\subseteq U_2$. Hence
$(Y_1\cup\dots\cup Y_{i-1})\cap Y_i=U_2$ for $i\ge2$, and adding the submodular inequalities for these pairs gives
$\sum_ic(Y_i)\ge c(U)+(k-1)c(U_2)$, as $\bigcup_iY_i=U$. Therefore
\[
  \sum_{i=1}^kc(X_i\cap U_2)\le\sum_{i=1}^kc(X_i)+c(U_2)-c(U).
\]
To bound $c(U_2)$, sort the list $X_1,\dots,X_k$: while some adjacent pair has $X_i\not\supseteq X_{i+1}$, replace it by
$X_i\cup X_{i+1},X_i\cap X_{i+1}$. This keeps every member in $\mathcal Z$, keeps the number of sets of the list containing each
point, does not increase the total cost by submodularity, and strictly increases $\sum_i(k-i)\abs{X_i}$, so it stops. At the end the
list is a chain, and its $j$-th set consists of the points lying in at least $j$ of the original sets. In particular its first
two sets are $U$ and $U_2$, and since costs are nonnegative, $c(U)+c(U_2)\le\sum_ic(X_i)\le kt$. So $c(U_2)-c(U)\le kt$, and
$\sum_ic(X_i\cap U_2)\le2kt$. Some $i$ has $c(X_i\cap U_2)\le2t$, a contradiction.

Now let $\omega$ be an equivalence class, the set of points lying in exactly the members of a subfamily $\mathcal P\subseteq\mathcal
Z_t$ and in none of $\mathcal A=\mathcal Z_t\setminus\mathcal P$; we have $\mathcal S\in\mathcal P$. For finite
$\mathcal P'\subseteq\mathcal P$ and $\mathcal A'\subseteq\mathcal Z_t$ put $K(\mathcal P',\mathcal A')=\bigcap\mathcal P'\setminus
\bigcup\mathcal A'$, with $\bigcap\emptyset=\mathcal S$. We show by induction on $\abs{\mathcal P'}$ that $\ones_{K(\mathcal P',\mathcal A')}$
is a linear combination of indicators of unions of members of $\mathcal Z_t$. For $\mathcal P'=\emptyset$ we have
$\ones_{K}=\ones_{\mathcal S}-\ones_{\bigcup\mathcal A'}$, and $\mathcal S\in\mathcal Z_t$. For $Z\in\mathcal P'$,
\[
  \ones_{K(\mathcal P',\mathcal A')}=\ones_{K(\mathcal P'\setminus\set Z,\mathcal A')}-\ones_{K(\mathcal P'\setminus\set Z,\mathcal A'\cup\set Z)},
\]
and induction applies to both terms. So $\psi(\ones_\omega)=\psi(\ones_{K(\mathcal P,\mathcal A)})=0$. As $\psi$ was an
arbitrary functional vanishing on these indicators, the indicator $\ones_\omega$ lies in their span.
\end{proof}

\begin{lemma}[Protecting a multilinear value]\label{lem:app-transv:protect}
Let $\mathbb K$ be a field, $\mathcal S_1,\dots,\mathcal S_d$ finite sets and $T$ a $d$-linear form on $\mathbb K^{\mathcal S_1}\times\dots\times\mathbb K^{\mathcal S_d}$. For
each $j$ let $\mathcal Z_j$ be a family of subsets of $\mathcal S_j$ as in \cref{lem:app-transv:span}, with a nonnegative submodular cost
$c_j$, and put $t_0=\max_j\max(c_j(\emptyset),c_j(\mathcal S_j))$. If $T(\ones_{\mathcal S_1},\dots,\ones_{\mathcal S_d})\ne0$, then there are points $x_j\in \mathcal S_j$
with the following property. For all $H_j\in\mathcal Z_j$ with $x_j\in H_j$ $(1\le j\le d)$ there are $Z_j\in\mathcal Z_j$ with
$Z_j\subseteq H_j$, $c_j(Z_j)\le3\max\bigl(t_0,\max_jc_j(H_j)\bigr)$ and $T(\ones_{Z_1},\dots,\ones_{Z_d})\ne0$.
\end{lemma}

\begin{proof}
For $t\ge t_0$ let $\Pi_j(t)$ be the partition of $\mathcal S_j$ into the classes of \cref{lem:app-transv:span} for $\mathcal Z_j$, $c_j$ and $t$.
As $t$ grows, $\Pi_j(t)$ is refined, and it changes only at the finitely many values of $c_j$. We choose classes
$\omega_j(t)\in\Pi_j(t)$ with $T(\ones_{\omega_1(t)},\dots,\ones_{\omega_d(t)})\ne0$, nested as $t$ grows. At $t=t_0$ this is possible
because $\ones_{\mathcal S_j}$ is the sum of the indicators of the classes and $T$ is multilinear. When the partitions are refined, each
$\ones_{\omega_j}$ is the sum of the indicators of the new classes inside $\omega_j$, and multilinearity again gives a tuple of new
classes with nonzero value. Let $x_j$ be a point of the final class $\omega_j(t)$, $t\ge\max_j\max c_j$.

Given $H_j\ni x_j$, let $t=\max(t_0,\max_jc_j(H_j))$. Then $H_j\in\mathcal Z_{j,t}$, and the class $\omega_j(t)$ contains $x_j\in H_j$,
so $\omega_j(t)\subseteq H_j$ by the definition of the classes. By \cref{lem:app-transv:span},
$\ones_{\omega_j(t)}=\sum_i\alpha_{ji}\ones_{Z_{ji}}$ with $Z_{ji}\in\mathcal Z_j$ and $c_j(Z_{ji})\le2t$. Multiplying coordinatewise by
$\ones_{H_j}$ gives $\ones_{\omega_j(t)}=\sum_i\alpha_{ji}\ones_{Z_{ji}\cap H_j}$, and $c_j(Z_{ji}\cap H_j)\le c_j(Z_{ji})+c_j(H_j)\le3t$.
Expanding $T(\ones_{\omega_1(t)},\dots,\ones_{\omega_d(t)})\ne0$ multilinearly, some tuple $Z_j=Z_{ji_j}\cap H_j$ has
$T(\ones_{Z_1},\dots,\ones_{Z_d})\ne0$.
\end{proof}

\subsection{Reduction to a primary test}

Fix the primes $p_1,\dots,p_r$ and degrees $d_1,\dots,d_r$ of \cref{thm:transv:main}. We induct on $r$. For $r=0$ the hypothesis
says that no set is positive, so $\tau(\mathfrak F)=0$. Let $r\ge1$ and assume the theorem for the $r-1$ primes $p_2,\dots,p_r$ with the
degrees $d_2,\dots,d_r$; let $\varrho_{\rm sec}$ be its bound. Write $p=p_1$. The polynomials $P_2,\dots,P_r$ are the \emph{secondary
tests}; a set \emph{passes} them if all of them are nonzero there. Put $a=1-P_1^{\,p-1}$, a polynomial over $\F_p$ of degree at
most $(p-1)d_1$. By Fermat's little theorem $a(S)=0$ if $P_1(S)\ne0$ and $a(S)=1$ if $P_1(S)=0$, so $a(\emptyset)=0$ and, by the
hypothesis of the theorem, $a(S)=1$ at every positive set $S$ passing the secondary tests. Hence \cref{thm:transv:main} follows
from the next proposition with $d=(p-1)d_1$.

\begin{proposition}[Primary test]\label{prop:app-transv:primary}
For every $d\ge0$ there is a number $\varrho_d$, depending only on $d$, $p$, $p_2,\dots,p_r$ and $d_2,\dots,d_r$, with the
following property. Let $\mathcal L,\mathfrak F$ be as above, let $a$ be a polynomial over $\F_p$ of degree at most $d$, and let $P_i$ be a
polynomial over $\F_{p_i}$ of degree at most $d_i$ with $P_i(\emptyset)\ne0$ $(2\le i\le r)$. Suppose that
\begin{equation}\label{eq:app-transv:star}
  a(\emptyset)=0,\qquad\text{and}\qquad a(S)=1\ \text{for every positive $S$ passing $P_2,\dots,P_r$.}
\end{equation}
Then $\tau(\mathfrak F)\le \varrho_d$.
\end{proposition}

We prove \cref{prop:app-transv:primary} by induction on $d$. For $d=0$ the polynomial $a$ is the constant $a(\emptyset)=0$, so by
\eqref{eq:app-transv:star} no positive set passes all secondary tests, and $\tau(\mathfrak F)\le \varrho_{\rm sec}$ by the induction on $r$; put
$\varrho_0=\varrho_{\rm sec}$. From now on $d\ge1$, and $\varrho_{d-1}$ exists. Data $(\mathcal L,\mathfrak F,a,P_2,\dots,P_r)$ as in the proposition, with
\eqref{eq:app-transv:star}, will be called \emph{admissible data of degree $d$}. Deletions of admissible data, with $a$ and the $P_i$
unchanged, are admissible.

For admissible data write $a=\sum_{\abs I\le d}c_Ix^I$, with $x^I=\prod_{v\in I}x_v$, and let $T$ be the $d$-linear form
\[
  T(w_1,\dots,w_d)=\sum_{(v_1,\dots,v_d)}c_{\set{v_1,\dots,v_d}}\prod_{j=1}^d(w_j)_{v_j},
\]
summed over ordered $d$-tuples of distinct elements of $E$. For pairwise disjoint sets $\mathcal O_1,\dots,\mathcal O_d$ we write $T(\mathcal O_1,\dots,\mathcal O_d)$
for $T(\ones_{\mathcal O_1},\dots,\ones_{\mathcal O_d})=\sum c_{\set{v_1,\dots,v_d}}$ over $v_j\in \mathcal O_j$.

\begin{definition}[Blocks]\label{def:app-transv:blocks}
Let admissible data of degree $d$ be given, and let $B\in\mathcal L$ have $a(B)=0$ and pass the secondary tests. A \emph{block} in $B$
consists of pairwise disjoint sets $O,\mathcal O_1,\dots,\mathcal O_d\subseteq B$, the \emph{slots} $\mathcal O_j$, with $T(\mathcal O_1,\dots,\mathcal O_d)\ne0$. Let
$m$ blocks $(O_i,\mathcal O_{i1},\dots,\mathcal O_{id})$ in $B$ be pairwise disjoint. A \emph{prescribed removal} is a union $Y=\bigcup_iY_i$ in
which every $Y_i$ is either empty or $O_i\cup\bigcup_{j\in J_i}\mathcal O_{ij}$ for some $J_i\subseteq\set{1,\dots,d}$. The blocks are
\emph{admissible with constant $q$} if $B\setminus Y\in\mathcal L$ and $\mathfrak F(B\setminus Y)\ge-q\,M(\mathfrak F)$ for every prescribed
removal $Y$.
\end{definition}

The proof rests on the following lemma, proved in the next three subsections.

\begin{lemma}[Many blocks]\label{lem:app-transv:blocks}
Let $d\ge1$ and assume \cref{prop:app-transv:primary} for $d-1$. For every $m\ge1$ there are numbers $e_m$ and $q_m$, depending
only on $m$, $d$ and the fixed primes and degrees, such that admissible data of degree $d$ with $\tau(\mathfrak F)\ge e_m$ have a set
$B\in\mathcal L$ with $a(B)=0$, passing the secondary tests, and containing $m$ pairwise disjoint blocks admissible with
constant $q_m$.
\end{lemma}

\subsection{One block}

\begin{lemma}[One block]\label{lem:app-transv:one}
\Cref{lem:app-transv:blocks} holds for $m=1$, with $e_1=n_0+\varrho_{d-1}$ and $q_1=n_0+\binom d2+d$, where $n_0$ is the number $s_r$ of
\cref{lem:transv:common} for the primes $p,p_2,\dots,p_r$, $d_0=\max(d,d_2,\dots,d_r)$ and one polynomial per prime.
\end{lemma}

\begin{proof}
Let $\tau(\mathfrak F)\ge e_1$, so positive sets exist. Let $U^*$ be the union of the \emph{minimal positive sets}, those positive sets that contain no other positive set. By \cite[Lemma~3.1]{CongruencySFM}, every nonempty union of minimal positive sets is positive; every union of minimal positive sets lies in $\mathcal L$, and
has $\mathfrak F\ge0$. For $v\in U^*$ let its \emph{profile} $\pi(v)$ be the set of minimal positive sets containing $v$; the \emph{class} of a profile $u$ is
the set of vertices with profile $u$. A set $\mathcal W$ of profiles occurring in $U^*$ is an \emph{up-set} if it contains with every
profile all occurring profiles containing it, and we write $X(\mathcal W)$ for the union of its classes. For an occurring profile
$u$, the set $\set{v:\pi(v)\supseteq u}$ is the intersection of the minimal positive sets in $u$, and every $X(\mathcal W)$ is a union of such
intersections; so $X(\mathcal W)\in\mathcal L$ for every up-set. For a profile $u$ let $N_u$ be the union of the minimal positive sets not in $u$;
it lies in $\mathcal L$, has $\mathfrak F(N_u)\ge0$, and a vertex $v\in U^*$ lies outside $N_u$ if and only if $\pi(v)\subseteq u$.

\emph{A maximal passing up-set.} Among the up-sets $\mathcal W$ with $a(X(\mathcal W))=0$ and $X(\mathcal W)$ passing the secondary
tests choose an inclusion-maximal one, $\mathcal U$; the empty up-set qualifies, by \eqref{eq:app-transv:star} and $P_i(\emptyset)\ne0$.
Put $B=X(\mathcal U)$, and let $u_1,\dots,u_n$ be the occurring profiles that are maximal among those not in $\mathcal U$. Adding to
$\mathcal U$ any set of the $u_k$ gives an up-set, since every occurring profile strictly containing some $u_k$ lies in $\mathcal U$.
Suppose $n\ge n_0$. For $y\in\set{0,1}^{n_0}$ let $B(y)=B\cup\bigcup_{y_k=1}X(\set{u_k})$. Each bit of $B(y)$ is a constant or some
$y_k$, so $a(B(y))$ and the $P_i(B(y))$ are polynomials in $y$ of degree at most $d_0$, over $\F_p$ and the $\F_{p_i}$. By
\cref{lem:transv:common} some $y\ne0$ has $a(B(y))=a(B)=0$ and $P_i(B(y))=P_i(B)\ne0$ for all $i$, so $\mathcal U$ is not maximal.
Hence $n<n_0$.

A vertex $v\in U^*$ lies outside $B$ if and only if $\pi(v)\notin\mathcal U$, that is, $\pi(v)\subseteq u_k$ for some $k$. So
$B=U^*\cap N_{u_1}\cap\dots\cap N_{u_n}$, and $n$ applications of \eqref{eq:app-transv:meet} give $\mathfrak F(B)\ge-nM(\mathfrak F)\ge-n_0M(\mathfrak F)$.
Choose a vertex $x_k$ of profile $u_k$. A minimal positive set $Q\not\subseteq B$ contains a vertex $v$ with $\pi(v)\subseteq u_k$ for some $k$, so
$Q\in u_k=\pi(x_k)$ and $x_k\in Q$. Thus $\set{x_1,\dots,x_n}$ meets every minimal positive set not contained in $B$.

\emph{The top-degree part on up-sets.} On the up-sets $\mathcal W\subseteq\mathcal U$ we use bits $z_u$, $u\in\mathcal U$, with
$z_u=1$ if and only if $u\in\mathcal W$. Since $\mathcal U$ is an up-set, these are exactly the up-sets of the poset
$\mathcal U$; they form a ring family $\mathcal D$ on the ground set $\mathcal U$ containing $\emptyset$. The map
$\mathcal W\mapsto X(\mathcal W)$ preserves unions and intersections, as the classes are disjoint, so $\tilde{\mathfrak F}(\mathcal W)=\mathfrak F(X(\mathcal W))$
is supermodular on $\mathcal D$ with $\tilde{\mathfrak F}(\emptyset)=0$. Substituting $x_v=z_{\pi(v)}$ for $v\in B$ and $x_v=0$ for $v\notin B$
turns $P_i$ into a polynomial $\tilde P_i$ over $\F_{p_i}$ of degree at most $d_i$ with $\tilde P_i(\mathcal W)=P_i(X(\mathcal W))$
and $\tilde P_i(\emptyset)=P_i(\emptyset)\ne0$, and turns $a$ into a polynomial in $z$. A monomial $x^I$, $I\subseteq B$, becomes $\prod_{u\in\pi(I)}z_u$. On up-sets,
$z_u=1$ implies $z_{u'}=1$ for $u\subseteq u'$, so we may delete from each such product every profile that contains another one of
the product. This gives a polynomial
\[
  \tilde a(z)=\sum_{\mathcal A}\tilde c_{\mathcal A}\prod_{u\in\mathcal A}z_u,
\]
summed over antichains $\mathcal A\subseteq\mathcal U$ of at most $d$ profiles, which agrees with $a(X(\mathcal W))$ on all up-sets.
For an antichain $\mathcal A=\set{u_1',\dots,u_d'}$ of exactly $d$ profiles, only monomials $x^I$ with $\abs I=d$ and one vertex
of each profile $u_j'$ contribute, so
\begin{equation}\label{eq:app-transv:coef}
  \tilde c_{\mathcal A}=\theta(u_1',\dots,u_d'),\qquad\text{where}\quad \theta(w_1,\dots,w_d)=\sum_{v_j\in X(\set{w_j})}c_{\set{v_1,\dots,v_d}}
\end{equation}
for pairwise distinct profiles $w_1,\dots,w_d$.

Suppose that all coefficients $\tilde c_{\mathcal A}$ with $\abs{\mathcal A}=d$ vanish. Then $\tilde a$ has degree at most
$d-1$, and $(\mathcal D,\tilde{\mathfrak F},\tilde a,\tilde P_2,\dots,\tilde P_r)$ is admissible data of degree $d-1$: $\tilde a(\emptyset)=a(\emptyset)=0$, and a
positive member passing the secondary tests has $\tilde a=a=1$. By \cref{prop:app-transv:primary} for $d-1$ there is a set
$\mathcal Y\subseteq\mathcal U$ of at most $\varrho_{d-1}$ profiles meeting every positive up-set $\mathcal W\subseteq\mathcal U$. Choose a
vertex of each profile in $\mathcal Y$. A minimal positive set $Q\subseteq B$ equals $X(\set{u:Q\in u})$, a positive member of $\mathcal D$, so some profile
of $\mathcal Y$ contains $Q$ and its chosen vertex lies in $Q$. Together with $x_1,\dots,x_n$ we obtain fewer than $n_0+\varrho_{d-1}=e_1$
vertices that meet every minimal positive set, hence every positive set; this is a contradiction. So some antichain $\set{u_1',\dots,u_d'}$ of $d$ profiles has
$\theta(u_1',\dots,u_d')\ne0$.

\emph{The block.} Let $O$ be the union of the classes of the profiles $u\in\mathcal U$ contained in at least two of the $u_j'$. Since
the $u_j'$ are pairwise incomparable, no $u_j'$ belongs to these profiles. Let $\Pi_j$ be the set of profiles $u\in\mathcal U$ with
$u\subseteq u_j'$ and not contained in any other $u_k'$; then $u_j'\in\Pi_j$, and the sets $\Pi_j$ are pairwise disjoint. For
$w_j\in\Pi_j$ let $\mathcal O_j(w_j)$ be the union of the classes of the profiles in $\Pi_j$ contained in $w_j$. Multilinearity gives
\[
  T\bigl(\mathcal O_1(w_1),\dots,\mathcal O_d(w_d)\bigr)=\sum_{w_j'\in\Pi_j,\ w_j'\subseteq w_j}\theta(w_1',\dots,w_d').
\]
If the left side vanished for all $(w_1,\dots,w_d)\in\Pi_1\times\dots\times\Pi_d$, then $\theta$ would vanish on this product, by
induction along the product of the inclusion orders, contradicting $\theta(u_1',\dots,u_d')\ne0$. Fix $w_j$ with nonzero left side and put
$\mathcal O_j=\mathcal O_j(w_j)$. The sets $O,\mathcal O_1,\dots,\mathcal O_d\subseteq B$ are pairwise disjoint, so they form a block in $B$.

For $J\subseteq\set{1,\dots,d}$,
\[
  B\setminus\Bigl(O\cup\bigcup_{j\in J}\mathcal O_j\Bigr)=B\cap\bigcap_{j<k}\bigl(N_{u_j'}\cup N_{u_k'}\bigr)\cap\bigcap_{j\in J}N_{w_j}.
\]
Indeed a vertex $v\in B$ lies outside $N_{u_j'}\cup N_{u_k'}$ exactly when $\pi(v)\subseteq u_j'$ and $\pi(v)\subseteq u_k'$; a vertex of
$B\setminus O$ lies outside $N_{w_j}$ exactly when $\pi(v)\subseteq w_j\subseteq u_j'$, that is, $\pi(v)\in\Pi_j$ and $\pi(v)\subseteq w_j$.
The sets $N_{u_j'}\cup N_{u_k'}$ and $N_{w_j}$ are unions of minimal positive sets, so each of the at most $\binom d2+d$ intersections lowers $\mathfrak F$ by
at most $M(\mathfrak F)$, by \eqref{eq:app-transv:meet}. With $\mathfrak F(B)\ge-n_0M(\mathfrak F)$ every prescribed removal leaves a member of $\mathcal L$ with
$\mathfrak F\ge-q_1M(\mathfrak F)$.
\end{proof}

\subsection{Deletion of least maximum and shrinking blocks}

In the rest of the proof $d\ge1$ is fixed, admissible data of degree $d$ are given, and $e\ge1$ is an integer with
$\tau(\mathfrak F)\ge e$. Among all $X\subseteq E$ with $\tau(\mathfrak F|_{\mathcal L[E\setminus X]})\ge e$, of which $X=\emptyset$ is one, choose one with
the least value $M=M(\mathfrak F|_{\mathcal L[E\setminus X]})$. Then $M>0$, since positive sets avoiding $X$ exist, and $M\le M(\mathfrak F)$.

\begin{lemma}[Large rewards after deletion]\label{lem:app-transv:large}
Let $t\ge1$ be an integer and $X'\subseteq E$ with $\tau(\mathfrak F)\ge te+\abs{X'}$. Then some $S\in\mathcal L[E\setminus X']$ has $\mathfrak F(S)\ge tM$.
\end{lemma}

\begin{proof}
By \eqref{eq:app-transv:del} the deletion $\mathcal L[E\setminus X']$ has a smallest transversal $H$ of its positive sets with
$\abs H\ge te$. Split $H$ into disjoint sets $H_1,\dots,H_t$ of at least $e$ elements each. The deletion
$\mathcal L[E\setminus(X'\cup(H\setminus H_k))]$ has transversal number at least $\abs{H_k}\ge e$, since a smaller transversal together with
$H\setminus H_k$ would be a transversal of $\mathcal L[E\setminus X']$ smaller than $H$. By the choice of $X$ its maximum is at least $M$;
let $S_k$ attain it. Then $S_k\cap H\subseteq H_k$. For $k\ge2$ the set $S_k\cap(S_1\cup\dots\cup S_{k-1})$ avoids $X'$ and $H$, so it is not
positive, and \eqref{eq:app-transv:meet} gives $\mathfrak F(S_1\cup\dots\cup S_k)\ge \mathfrak F(S_1\cup\dots\cup S_{k-1})+M$. Hence
$S=S_1\cup\dots\cup S_t$ has $\mathfrak F(S)\ge tM$.
\end{proof}

Now let $m\ge1$, suppose $\tau(\mathfrak F|_{\mathcal L[E\setminus X]})\ge e_m$ with $e=e_m$, and let $B\in\mathcal L[E\setminus X]$ and blocks
$(O_i,\mathcal O_{i1},\dots,\mathcal O_{id})$, $1\le i\le m$, be given by \cref{lem:app-transv:blocks} for the deletion, admissible with constant
$q=q_m$ there; so prescribed removals leave sets with $\mathfrak F\ge-qM$. Put $b=(q+1)M$. Call $Y\subseteq B$ \emph{removable} if $B\setminus Y\in
\mathcal L$, and put $c(Y)=M-\mathfrak F(B\setminus Y)$. Removable sets form a family closed under union and intersection containing
$\emptyset$ and $B$, and $c$ is nonnegative (as $B\setminus Y$ avoids $X$) and submodular (as $\mathfrak F$ is supermodular). Every prescribed
removal $Y$ has $c(Y)\le M+qM=b$. For each slot $\mathcal O_{ij}$ let $\mathcal Z_{ij}$ be the family of $Z\subseteq \mathcal O_{ij}$ with $O_i\cup Z$
removable, with cost $c_{ij}(Z)=c(O_i\cup Z)$; it is closed under union and intersection, contains $\emptyset$ and $\mathcal O_{ij}$ (both
$O_i$ and $O_i\cup \mathcal O_{ij}$ are prescribed removals), and its endpoint costs are at most $b$.

\begin{lemma}[Shrinking the blocks]\label{lem:app-transv:shrink}
There is a set $\Xi$ of $md$ vertices, one in each slot, with the following property. Let $S\in\mathcal L$ avoid $\Xi$, put
$h_i=c(H_i)$ for $H_i=(O_i\cup \mathcal O_{i1}\cup\dots\cup \mathcal O_{id})\setminus S$, and $O_i'=O_i\setminus S$, and let $\eta=6d+2$. Then
\begin{equation}\label{eq:app-transv:sum}
  \sum_{i=1}^mh_i\le mb+M-\mathfrak F(B\cap S),\qquad M-\mathfrak F(B\cap S)\ge0,
\end{equation}
and there are sets $Z_{ij}\subseteq \mathcal O_{ij}\setminus S$ with $T(Z_{i1},\dots,Z_{id})\ne0$ such that every set
$Y_i\in\set{\emptyset}\cup\set{O_i'\cup\bigcup_{j\in J}Z_{ij}:J\subseteq\set{1,\dots,d}}$ is removable with $c(Y_i)\le \eta(h_i+b)$.
\end{lemma}

\begin{proof}
For each block $i$ apply \cref{lem:app-transv:protect} to the field $\F_p$, the form $T$ restricted to the slots of the block, and the
families $\mathcal Z_{ij}$ with costs $c_{ij}$, so $t_0\le b$; let $\Xi$ consist of the resulting points $x_{ij}\in \mathcal O_{ij}$. Let $S\in\mathcal
L$ avoid $\Xi$ and write $R_i=O_i\cup \mathcal O_{i1}\cup\dots\cup \mathcal O_{id}$. Since $B\cap S\in\mathcal L[E\setminus X]$, we have $\mathfrak F(B\cap S)\le M$.

The set $H_i=R_i\setminus S$ is removable, because $B\setminus H_i=(B\setminus R_i)\cup(B\cap S)$ and $R_i$ is a prescribed removal; so is
$B\setminus S$, because $B\setminus(B\setminus S)=B\cap S$. For pairwise disjoint removable sets $K_1\subseteq R_1,\dots,K_m\subseteq R_m$
put $\Psi=\sum_ic(K_i)-c(\bigcup_iK_i)$. Replacing $K_1$ by $R_1$ does not decrease $\Psi$: with $Q=K_2\cup\dots\cup K_m$, the sets
$R_1$ and $K_1\cup Q$ meet in $K_1$ and unite to $R_1\cup Q$, so submodularity gives $c(R_1)+c(K_1\cup Q)\ge c(K_1)+c(R_1\cup Q)$.
Starting from $K_i=H_i$ and replacing all $K_i$ in turn,
\[
  \sum_ih_i-c\Bigl(\bigcup_iH_i\Bigr)\le\sum_ic(R_i)-c\Bigl(\bigcup_iR_i\Bigr).
\]
Moreover $\bigcup_iH_i=(\bigcup_iR_i)\cap(B\setminus S)$, so $c(\bigcup_iH_i)\le c(\bigcup_iR_i)+c(B\setminus S)$. Hence
$\sum_ih_i\le\sum_ic(R_i)+c(B\setminus S)\le mb+M-\mathfrak F(B\cap S)$, which is \eqref{eq:app-transv:sum}.

Fix $i$. The set $\mathcal O_{ij}\setminus S$ contains $x_{ij}$, and $O_i\cup(\mathcal O_{ij}\setminus S)=\bigl(H_i\cap(O_i\cup \mathcal O_{ij})\bigr)\cup O_i$ is
removable with cost at most $h_i+b+b$. So $\mathcal O_{ij}\setminus S\in\mathcal Z_{ij}$ with $c_{ij}(\mathcal O_{ij}\setminus S)\le h_i+2b$, and
\cref{lem:app-transv:protect} gives $Z_{ij}\in\mathcal Z_{ij}$, $Z_{ij}\subseteq \mathcal O_{ij}\setminus S$, with $c(O_i\cup Z_{ij})\le3(h_i+2b)$ and
$T(Z_{i1},\dots,Z_{id})\ne0$. For $J\ne\emptyset$, the set $O_i'\cup\bigcup_{j\in J}Z_{ij}$ equals $\bigl(\bigcup_{j\in J}(O_i\cup Z_{ij})\bigr)\cap H_i$,
because $Z_{ij}\subseteq H_i$ and $O_i\cap H_i=O_i'$; for $J=\emptyset$ it equals $O_i\cap H_i$. So it is removable, with cost at
most $3d(h_i+2b)+h_i\le \eta(h_i+b)$ for $J\ne\emptyset$ and at most $b+h_i$ for $J=\emptyset$. Finally $c(\emptyset)=M-\mathfrak F(B)\le b$.
\end{proof}

For $S$ as in \cref{lem:app-transv:shrink}, the \emph{shrunken blocks} are $(O_i',Z_{i1},\dots,Z_{id})$; they are pairwise disjoint,
contained in $B\setminus S$, and satisfy $T(Z_{i1},\dots,Z_{id})\ne0$. A \emph{prescribed removal} of shrunken blocks is a union
$Y=\bigcup_iY_i$ with every $Y_i$ as in \cref{lem:app-transv:shrink}. It is removable, and if $\mathcal I$ is a nonempty set of
blocks containing every $i$ with $Y_i\ne\emptyset$, then subadditivity of $c$ under unions gives
\begin{equation}\label{eq:app-transv:cost}
  \mathfrak F(B\setminus Y)=M-c(Y)\ge M-\eta\sum_{i\in\mathcal I}(h_i+b).
\end{equation}

\subsection{Many blocks}

\begin{proof}[Proof of \cref{lem:app-transv:blocks}]
The case $m=1$ is \cref{lem:app-transv:one}. Assume the lemma for $m$, and let $e=e_m$, $q=q_m$ and
\[
  e_{m+1}=(q+2)e_m+md+e_1,\qquad q_{m+1}=\eta\bigl(2m(q+1)+q+q_1+2\bigr)+q_1+1.
\]
Let admissible data of degree $d$ have $\tau(\mathfrak F)\ge e_{m+1}$. Choose $X$ and $M$ as above for $e=e_m$, and apply the lemma for $m$ to the
deletion $\mathcal L[E\setminus X]$; this gives $B$, blocks admissible with constant $q$ there, $b$, $c$, and the set $\Xi$ of
\cref{lem:app-transv:shrink}.

\emph{A second instance.} On $\mathcal L'=\mathcal L[E\setminus\Xi]$ put $\mathfrak F'(S)=\mathfrak F(S)-b\,[S\ne\emptyset]$, $a'(S)=a(B\cup S)$ and
$P_i'(S)=P_i(B\cup S)$. The function $S\mapsto[S\ne\emptyset]$ is submodular, so $\mathfrak F'$ is supermodular with $\mathfrak F'(\emptyset)=0$, and
$M(\mathfrak F')\le M(\mathfrak F)$. The polynomials $a'$ and $P_i'$ arise by setting the bits of $B$ to one, so their degrees are at most $d$ and $d_i$,
$a'(\emptyset)=a(B)=0$ and $P_i'(\emptyset)=P_i(B)\ne0$. If $\mathfrak F'(S)>0$, then $\mathfrak F(S)>b$, and \eqref{eq:app-transv:meet} with
$\mathfrak F(B)\ge-qM$ and $\mathfrak F(B\cap S)\le M$ gives $\mathfrak F(B\cup S)\ge \mathfrak F(B)+\mathfrak F(S)-\mathfrak F(B\cap S)>0$. If moreover $S$ passes the $P_i'$, then $B\cup S$
passes the $P_i$, so $a'(S)=a(B\cup S)=1$. Thus the second instance is admissible data of degree $d$. Its transversal number is at
least $e_1$: for any $X'$ with $\abs{X'}<e_1$, \cref{lem:app-transv:large} with $t=q+2$ and the set $\Xi\cup X'$ gives $S$ avoiding $\Xi\cup X'$
with $\mathfrak F(S)\ge(q+2)M>b$, a positive set of $\mathfrak F'$.

The degree-$d$ coefficients of $a'$ are those $c_I$ with $\abs I=d$ and $I\cap B=\emptyset$, since setting bits to one lowers the
degree of the other monomials. So the form $T'$ of $a'$ satisfies $T'(\mathcal O_1',\dots,\mathcal O_d')=T(\mathcal O_1'\setminus B,\dots,\mathcal O_d'\setminus B)$.

\emph{Gluing.} \Cref{lem:app-transv:one} applied to the second instance gives $S\in\mathcal L'$ with $a'(S)=0$, passing the $P_i'$, and a
block $(O,\mathcal O_1',\dots,\mathcal O_d')$ in $S$ admissible with constant $q_1$ for $\mathfrak F'$; so $S\setminus Y'\in\mathcal L$ and
$\mathfrak F(S\setminus Y')\ge \mathfrak F'(S\setminus Y')\ge-q_1M(\mathfrak F)$ for its prescribed removals $Y'$. Apply \cref{lem:app-transv:shrink} to this $S$. The new
set is $B\cup S$: it lies in $\mathcal L$, $a(B\cup S)=a'(S)=0$, and it passes the secondary tests. Its $m+1$ blocks are the shrunken
blocks $(O_i',Z_{i1},\dots,Z_{id})\subseteq B\setminus S$ and $(O\setminus B,\mathcal O_1'\setminus B,\dots,\mathcal O_d'\setminus B)\subseteq S\setminus B$, which
has $T\ne0$ by the formula for $T'$. They are pairwise disjoint.

A prescribed removal of these blocks is $Y\cup(Y'\setminus B)$, with $Y$ a prescribed removal of the shrunken blocks and $Y'$ a prescribed removal of the block
in $S$. Since $Y\subseteq B\setminus S$ and $Y'\setminus B\subseteq S\setminus B$,
\[
  (B\cup S)\setminus\bigl(Y\cup(Y'\setminus B)\bigr)=(B\setminus Y)\cup(S\setminus Y'),
\]
where we used that $S\cap B\subseteq B\setminus Y$. Both sets on the right lie in $\mathcal L$, so the left side does. For the reward,
$\mathfrak F(B\cap S)\ge \mathfrak F(B)+\mathfrak F(S)-\mathfrak F(B\cup S)\ge-qM-q_1M(\mathfrak F)-M(\mathfrak F)$, so \eqref{eq:app-transv:sum} gives
$\sum_ih_i\le\bigl(m(q+1)+1+q+q_1+1\bigr)M(\mathfrak F)$, and \eqref{eq:app-transv:cost} with $b\le(q+1)M(\mathfrak F)$ gives
$\mathfrak F(B\setminus Y)\ge-\eta\bigl(2m(q+1)+q+q_1+2\bigr)M(\mathfrak F)$, taking all $m$ blocks for $\mathcal I$. By \eqref{eq:app-transv:meet},
$\mathfrak F\bigl((B\setminus Y)\cup(S\setminus Y')\bigr)\ge \mathfrak F(B\setminus Y)+\mathfrak F(S\setminus Y')-M(\mathfrak F)\ge-q_{m+1}M(\mathfrak F)$.
\end{proof}

\subsection{The contradiction}

\begin{proof}[Proof of \cref{prop:app-transv:primary} for $d\ge1$]
Let $d_{\rm sec}=2^d\max(d_2,\dots,d_r)$, or $0$ if $r=1$. Let $s$ be a length such that the following holds: for every $d$-linear
form $A$ over $\F_p$ on $d$ Boolean vectors of length $s$ with $A(e_\nu,\dots,e_\nu)\ne0$ for all $\nu$, and all polynomials
$f_i$ over $\F_{p_i}$ $(2\le i\le r)$ of degree at most $d_{\rm sec}$ in the $ds$ bits with $f_i(0)\ne0$, some Boolean input makes $A$
and all $f_i$ nonzero. For $r=1$ take $s=1$, since $A(1,\dots,1)\ne0$; for $r\ge2$ take $s=S_r$ of
\cref{lem:app-tensor:fields} for the primes $p,p_2,\dots,p_r$, arity $d$ and degree bound $d_{\rm sec}$ . Let $n_1$ be the number $s_{r-1}$ of \cref{lem:transv:common} for the primes $p_2,\dots,p_r$,
$d_0=\max(d_2,\dots,d_r)$ and one polynomial per prime (so $n_1=1$ if $r=1$), and put $k=sn_1$. Let
\[
  m=2\eta k,\quad e=e_m,\quad q=q_m,\quad u=2\eta k+1,\quad t=u(q+1)+1,\quad \varrho_d=te+md+\varrho_{\rm sec}.
\]
Suppose admissible data of degree $d$ have $\tau(\mathfrak F)>\varrho_d$. Choose $X$, $M$ for $e$, apply \cref{lem:app-transv:blocks} to the deletion to
get $B$ and $m$ blocks admissible with constant $q$ there, and let $b$, $c$ and $\Xi$ be as in \cref{lem:app-transv:shrink}.

\emph{A set beyond the blocks.} On $\mathcal L[E\setminus\Xi]$ let $\mathfrak F'(S)=\mathfrak F(S)-ub\,[S\ne\emptyset]$ and $P_i'(S)=P_i(B\cup S)$. As above, $\mathfrak F'$
is supermodular with $\mathfrak F'(\emptyset)=0$, and $P_i'$ has degree at most $d_i$ and $P_i'(\emptyset)\ne0$. For every $X'$ with $\abs{X'}\le \varrho_{\rm sec}$,
\cref{lem:app-transv:large} for $\Xi\cup X'$ gives a set avoiding $\Xi\cup X'$ with $\mathfrak F\ge tM>ub$, which is positive for $\mathfrak F'$. So $\tau(\mathfrak F')>\varrho_{\rm sec}$,
and by the theorem for the $r-1$ primes $p_2,\dots,p_r$ some $S$ with $\mathfrak F'(S)>0$ passes all $P_i'$, that is, $\mathfrak F(S)>ub$ and $B\cup S$
passes the secondary tests. (For $r=1$ any positive set of $\mathfrak F'$ will do.)

\emph{Every corner is positive.} Apply \cref{lem:app-transv:shrink} to $S$, and keep the $k$ shrunken blocks with the smallest values $h_i$;
by \eqref{eq:app-transv:sum} their values sum to at most $(k/m)\bigl(mb+M-\mathfrak F(B\cap S)\bigr)$. For every prescribed removal $Y$ of the kept
shrunken blocks, \eqref{eq:app-transv:cost} with $\mathcal I$ the kept blocks gives, as $\eta k/m=\frac12$,
\[
  c(Y)\le \eta\Bigl(kb+\frac km\bigl(mb+M-\mathfrak F(B\cap S)\bigr)\Bigr)=2\eta kb+\tfrac12\bigl(M-\mathfrak F(B\cap S)\bigr).
\]
Since $Y\cap S=\emptyset$, we have $(B\setminus Y)\cap S=B\cap S$, and \eqref{eq:app-transv:meet} gives
\[
  \mathfrak F\bigl((B\setminus Y)\cup S\bigr)\ge M-c(Y)+\mathfrak F(S)-\mathfrak F(B\cap S)\ge \mathfrak F(S)-2\eta kb+\tfrac12\bigl(M-\mathfrak F(B\cap S)\bigr)>ub-2\eta kb>0,
\]
using $M-\mathfrak F(B\cap S)\ge0$. So every set $(B\setminus Y)\cup S$ is positive.

\emph{Switching common parts.} Split the kept blocks into $n_1$ bundles of $s$ blocks. For $y\in\set{0,1}^{n_1}$ let $Y(y)$ be the union
of the sets $O_i'$ over the blocks $i$ of the bundles $\rho$ with $y_\rho=1$, a prescribed removal, and $X(y)=(B\setminus Y(y))\cup S$. Each bit of
$X(y)$ is a constant or some $1-y_\rho$, so $P_i(X(y))$ is a polynomial in $y$ of degree at most $d_i$ over $\F_{p_i}$. By
\cref{lem:transv:common} some $y\ne0$ has $P_i(X(y))=P_i(X(0))=P_i(B\cup S)\ne0$ for all $i$ (for $r=1$ take $y=(1)$). Choose $s$ blocks
$i_1,\dots,i_s$ of a bundle with $y_\rho=1$, and put $X^*=X(y)$.

\emph{The cube.} For Boolean vectors $w_1,\dots,w_d$ of length $s$ let $U_j=\bigcup_{\nu:w_{j\nu}=1}Z_{i_\nu j}$, and for
$\zeta\subseteq\set{1,\dots,d}$ let $X_\zeta=X^*\setminus\bigcup_{j\in\zeta}U_j$. Each $X_\zeta$ is $(B\setminus Y)\cup S$ for
the prescribed removal $Y$ of the kept shrunken blocks that removes $O_i'$ in the blocks of the switched bundles together with, in block
$i_\nu$, the slots $Z_{i_\nu j}$ with $j\in\zeta$ and $w_{j\nu}=1$; so $X_\zeta$ is positive. The sets $U_j$ are pairwise
disjoint and contained in $X^*$, since slots are disjoint from the parts $O_i'$ and from $S$. For a multilinear monomial $x^I$,
\[
  \sum_{\zeta}(-1)^{\abs\zeta}x^I(X_\zeta)=[I\subseteq X^*]\sum_{\zeta\subseteq\set{j:I\cap U_j=\emptyset}}(-1)^{\abs\zeta},
\]
which is $1$ if $I\subseteq X^*$ meets every $U_j$ and $0$ otherwise. A set of at most $d$ elements meets the $d$ disjoint sets $U_j$ only
if it has exactly one element in each. Hence
\[
  \sum_{\zeta}(-1)^{\abs\zeta}a(X_\zeta)=T(U_1,\dots,U_d)=:A(w_1,\dots,w_d).
\]
The form $A$ is $d$-linear in $w_1,\dots,w_d$ over $\F_p$, and $A(e_\nu,\dots,e_\nu)=T(Z_{i_\nu1},\dots,Z_{i_\nu d})\ne0$. For
$2\le i\le r$ let $f_i(w)=\prod_\zeta P_i(X_\zeta)$. Each bit of $X_\zeta$ is a constant or of the form $1-w_{j\nu}$, so $f_i$ has
degree at most $2^dd_i\le d_{\rm sec}$, and $f_i(0)=P_i(X^*)^{2^d}\ne0$. By the choice of $s$ some $w$ has $A(w)\ne0$ and $f_i(w)\ne0$ for all
$i$. Then every corner $X_\zeta$ is positive and passes the secondary tests, so $a(X_\zeta)=1$ by \eqref{eq:app-transv:star}, and
$A(w)=\sum_\zeta(-1)^{\abs\zeta}=0$ because $d\ge1$. This contradiction shows $\tau(\mathfrak F)\le \varrho_d$.
\end{proof}

\section{Proofs for Sections~\ref*{sec:stable}--\ref*{sec:boxproof}}\label{app:stablebox}

This appendix contains the proofs that Sections~\ref*{sec:stable}--\ref*{sec:boxproof} only outline.

\subsection{Proof of \texorpdfstring{\cref{thm:stable:lists}}{Theorem~\ref*{thm:stable:lists}} (simultaneous lists of stable sets)}\label{app:stable:lists}

Let $c_*=c_*(g,\nu)$ be the constant of \cref{lem:stable:block}. Replace $p$ by $p'=2^{n}p+\sum_i2^{i-1}e_{v_i}$ for
an order $v_1,\dots,v_n$ of the vertices; strict comparisons are preserved and distinct sets get distinct profits.
We construct the list by induction on $q$.

\emph{Local blocking.} Fix an attainable query and its unique $p'$-optimum $Y$. Flipping $X$
replaces $Y$ by $Y\triangle X$ with gain $f(X)=p'(X\setminus Y)-p'(X\cap Y)$, a modular function. Call $X$
\emph{closed} if for every edge $ij$ with $i\in Y$ and $j\notin Y$, $j\in X$ implies $i\in X$. If $Y\triangle
B$ is stable, then $B$ is closed, and $Y\triangle X$ is stable for every closed $X\subseteq B$; these $X$ form a lattice
containing $\emptyset$, on which a positive gain changes the label, by the optimality of $Y$. Complementing the
bits of $Y$ keeps the arity, so \cref{lem:stable:block} gives $Y_B\subseteq B$ with $|Y_B|\le c_*$ meeting every
closed $X\subseteq B$ of positive gain.

\emph{Pricing.} For a set $J$ of pins let $\mathcal M(J)$ be the largest $f(X)$ over closed sets $X$ avoiding $J$. The
union and intersection of maximizers for $J_1,J_2$ avoid $J_1\cap J_2$ and $J_1\cup J_2$, so $\mathcal M$ is
supermodular and its drops $\mathcal M(J)-\mathcal M(J\cup\{i\})$ decrease as $J$ grows. Replacing the bits of $Y$ on a closed
$X$ by $\frac12$ gives a point of the fractional stable set polytope $\{0\le x\le\ones,\ x_i+x_j\le1\}$ of value
$p'(Y)+f(X)/2$. For prices $\pi\ge0$ supported on $J$, charge $\pi_ix_i$ for $i\notin Y$ and $\pi_i(1-x_i)$ for
$i\in Y$, and let $A(\pi)$ and $I(\pi)$ be the priced maxima over the polytope and over stable sets. Then
$2(A(\pi)-p'(Y))\ge \mathcal M(\emptyset)-\pi(J)$, so it suffices to find prices with
\begin{equation}\label{eq:app:price}
  \pi(J)+4(I(\pi)-p'(Y))\le \mathcal M(\emptyset),
\end{equation}
because then $A(\pi)-p'(Y)\ge2(I(\pi)-p'(Y))$. Choose $J$ attaining
$\eta=\min_{|J'|<4c_*}\mathcal M(J')/(4c_*-|J'|)$; then $\mathcal M(J')\ge\eta(4c_*-|J'|)$ for all $J'$ (also for $|J'|\ge4c_*$, as
$\mathcal M\ge0$), with equality at $J$. Insert the pins of $J$ in some order with drops $a_i$; by the decreasing drops
$a_i\ge \mathcal M(J\setminus\{i\})-\mathcal M(J)\ge\eta$. Put $\pi_i=a_i-\eta$. For a flip $B$ with $Y\triangle B$ stable let
$J'=(J\setminus B)\cup Y_B$ and let $X$ be a closed maximizer for $\mathcal M(J')$. Then $f(X\cap B)\le0$ and $X\cup B$
avoids $J\setminus B$, so
\[
  f(B)+\mathcal M(J')\le \mathcal M(J\setminus B)\le \mathcal M(J)+\sum_{i\in J\cap B}a_i,\qquad
  \mathcal M(J')\ge \mathcal M(J)+\eta(|J\cap B|-c_*).
\]
(The second inequality of the first display follows by adding the pins of $J\cap B$ to $J\setminus B$ in their
insertion order: when $i$ is added, the current set contains every pin inserted before $i$, so its drop is at most
$a_i$.) Subtracting, $f(B)-\pi(B)\le c_*\eta$, so $I(\pi)-p'(Y)\le c_*\eta$, and \eqref{eq:app:price} follows from
$\mathcal M(\emptyset)-\pi(J)=\mathcal M(J)+\eta|J|=4c_*\eta$.

\emph{The list.} For every $J$ with $|J|<4c_*$ and every stable pattern $b$ on $J$, compute the best profit $\bar p_b$ of a stable set with
pattern $b$ and list a realizer: delete $J$ and the neighbors of the ones of $b$, apply \cref{thm:stable:packing}
(with bound $\max(q,1)$) to the rest, and add the ones of $b$. For each guess $y$ of the pattern of $Y$ on $J$, solve the linear program minimizing
$\pi(J)+4\tau$ over $\pi\ge0$ on $J$ and $\tau\ge \bar p_b-\sum_{i\in J:b_i\ne y_i}\pi_i$ for all stable patterns
$b$. At an optimum $\tau=I(\pi)$, so for the correct $J$ and $y$ the computed prices satisfy
\eqref{eq:app:price} without knowing $p'(Y)$. If $Y$ is not yet listed, then $I(\pi)\ge \bar p_y>p'(Y)$, hence
$0<A-p'(Y)\le2(A-I)$ for $A=A(\pi)$, $I=I(\pi)$.

\emph{Finding a cycle.} The priced objective is linear, $v\T x$ up to a constant. Drop the constant and multiply by a
positive common denominator so that $v$ is integral, transforming $A$, $I$ and $p'(Y)$ in the same way; this keeps
$0<A-p'(Y)\le2(A-I)$. Then drop the vertices with $v_i\le0$. This changes neither $A$ nor $I$, and the restriction of
$Y$ to the remaining vertices has value at least $p'(Y)$, so below $Y$ stands for this restriction. Solve the
fractional problem over the polytope above, with an optimal dual consisting of multipliers $z$ on the edge rows and
multipliers on the bounds $x_i\le1$, and let $T_f$ be the set of fractional coordinates; it is nonempty, since
otherwise $A\le I$. The bound multipliers vanish on $T_f$, and tight edge constraints meeting $T_f$ lie inside $T_f$, so
the edge multipliers have incident sums $v_i$ on $T_f$, with total $v(T_f)/2$. Comparing slacks at $Y$ gives
$v(T_f)/2-v(Y\cap T_f)\le A-p'(Y)$, and extending stable sets of $T_f$ by the coordinates at one gives
$A-I\le v(T_f)/2-\alpha_v(T_f)$. Apply \cref{thm:stable:packing} with the bound $q_1=\max(q,1)$ to $T_f$ with the masses
$z$: its cycle coefficients $t_C$ satisfy $16q_1\sum_Ct_C\ge v(T_f)-2\alpha_v(T_f)\ge2(A-I)>0$. An odd cycle $C$ has
$|C|-2|Y\cap C|$ edges missed by $Y$, so
\[
  \sum_Ct_C\bigl(|C|-2|Y\cap C|\bigr)\le v(T_f)-2v(Y\cap T_f)\le2(A-p'(Y))\le4(A-I)\le32q_1\sum_Ct_C,
\]
and some returned odd cycle has at most $32q_1$ edges missed by $Y$. For $q=0$ the graph has no odd cycle, so
$\sum_Ct_C=0$, which is impossible; so $Y$ was listed.

\emph{Branching.} For $q>0$, for every returned cycle and every set of at most $32q$ of its edges taken as the
edges missed by $Y$, propagate the forced pattern around the cycle (two starting bits), fix it, delete the cycle
and the neighbors of its chosen vertices, and list recursively with bound $q-1$ and profits $p'$, extending
every set by the chosen vertices. Substituting fixed bits keeps the arity, and the rest of $Y$ is the unique
optimum of the substituted query, so induction lists $Y$. All linear programs have entries in $\{0,\pm1\}$ and
bounded or polynomial size, and the depth is $q$, so the work is polynomial for fixed $q,g,\nu$. \qed

\subsection{Proof of \texorpdfstring{\cref{thm:stable:pairs}}{Theorem~\ref*{thm:stable:pairs}} (two-variable systems)}\label{app:stable:pairs}

\emph{A common box.} If $\mathcal Q$ is empty, the list is empty. Otherwise let $x^*$ be a vertex of $\mathcal Q$
maximizing $c$. Vertices of such systems are
half-integral, also after adding half-integral unary bounds: in a component of tight pair equations all entries are
signed integral translates of one parameter, a tight unary row or two inconsistent signs fix it to a half-integer,
and otherwise moving it slightly either way contradicts extremality. Fix a query value and an optimal integral point
$x$ for it nearest to $x^*$ in $\ell_1$, and put $a=x-x^*$. For $1\le j\le\max_i|a_i|$ let
$v^j_i=\sign(a_i)[|a_i|\ge j]$, the signed threshold of $a$ at level $j$.

\emph{Claim 1: for every reading $\rho$ the numbers $\rho v^j$ have the weak sign of $\rho a$, and
$\sum_j|\rho v^j|\le\lceil|\rho a|\rceil$.} Write $\rho a$ as $\epsilon_1a_i+\epsilon_2a_k$ (with $a_k=0$ for
a unary reading). For a single entry, $\sum_jv^j_i$ is $a_i$ rounded toward zero, and $\abs{v^j_i}=[\abs{a_i}\ge j]$ is
nondecreasing in $\abs{a_i}$. If $\epsilon_1a_i$ and $\epsilon_2a_k$ have opposite signs, then at each level either both
contributions are present and cancel, or only the one of larger absolute value is, and it has the sign of $\rho a$;
the sum of the absolute values is $\bigl|\lfloor|a_i|\rfloor-\lfloor|a_k|\rfloor\bigr|$, an integer smaller than
$|\rho a|+1$, hence at most $\lceil|\rho a|\rceil$. If they have equal signs, all terms have that sign and
their absolute values sum to $\lfloor|a_i|\rfloor+\lfloor|a_k|\rfloor\le|\rho a|$.

\emph{Claim 2: subtracting any subset sum of the $v^j$ from $x$ keeps the point feasible.} A row $\rho y\le b$
that increases under the subtraction has $\rho a<0$ by Claim 1, so
$\rho x=\rho x^*+\rho a\le b-|\rho a|$, and since $\rho x$ and $b$ are integers the slack at
$x$ is at least $\lceil|\rho a|\rceil$. By Claim 1 the subtraction increases the row by at most this amount. Rows
that do not increase stay satisfied.

Each $v^j$ satisfies the constraints tight at $x^*$ to first order: a tight row $\rho x^*=b$ has $\rho a\le0$,
so $\rho v^j\le0$ by Claim 1. Hence $c\T v^j\le0$ by optimality of $x^*$. A two-sided reading has both endpoints of $x$
and $x^*$ in its interval, so at most $\Xi$ levels $j$ change a two-sided reading. Among the other levels, if there were
$g$ of them, the partial sums of their $\gamma$-weights in increasing order of $j$, starting with zero, would repeat,
so a nonempty consecutive block of levels would have $\gamma$-weight zero. Subtracting it from $x$ keeps the label (it
changes no two-sided reading), keeps feasibility by Claim 2, does not decrease the profit, and strictly decreases the
distance to $x^*$, a contradiction. So every query has an optimum in the box of radius $\Xi+g$ around $x^*$. Round
its endpoints inward and add it to the system. Break ties by an integral price $w$ that orders the half-integral points
of this box by profit and then lexicographically (doubled coordinates as digits in radix $4(\Xi+g)+2$, doubled profit
in the most significant place). Every bounded linear program below then has a unique optimum, which is a vertex.

\emph{Few half bounds suffice.} Assume first that the packing bound holds for the whole graph. Let $x$ be the $w$-best
integral point of the clipped system with the query label, and let $z$ be the $w$-best point of the clipped system with
the additional bounds $|y_i-x_i|\le\frac12$, ignoring the label. After reflecting coordinates (and prices),
$z=x+\frac12\ones_I$ for a set $I$. We show that keeping at most $c_*(g,2\nu)$ of the new upper bounds $y_i\le x_i+\frac12$,
$i\in I$, still gives the optimum $z$. Consider feasible directions at $z$ for the clipped system without the extra
bounds; only rows tight at $z$ matter. Two observations reduce them to $I$. \emph{No tight row mixes $I$ and its complement:}
such a row would have one integral and one half-integral entry at $z$ and an integral right side, so it cannot be
tight. \emph{Directions supported outside $I$ do not improve:} there $z=x$ and the extra bounds have slack $\frac12$, so a
small step along such a direction is feasible with the extra bounds, and $z$ is optimal for that system. On $I$, tight
rows are weak comparisons of signed entries of a direction. A direction $u$ supported on $I$ is the positive combination
of its signed thresholds at the distinct values of $|u_i|$, weighted by the successive gaps. The thresholds are ternary
and satisfy every weak comparison satisfied by $u$, and every retained upper bound. So an improving direction at $z$
gives an improving ternary direction $v=\ones_P-\ones_Q$ supported on $I$.

\emph{From ternary directions to flips.} Start from the direction $-\ones_I$ (toward $x$) and add $v$ twice, each time
keeping only the signed threshold at level one of the result. The first sum is $-\ones_I+v$, with threshold
$-\ones_{I\setminus P}$, discarding $-\ones_Q$; the second is $-\ones_{I\setminus P}+v$, with threshold
$\ones_P-\ones_{I\setminus P}=2\ones_P-\ones_I$, again discarding $-\ones_Q$. Every vector formed
is feasible at $z$ by the comparison rule, and the discarded vector $-\ones_Q$ satisfies the extra bounds, so its
profit is at most zero. The retained vector $2\ones_P-\ones_I$ and the two discarded vectors sum to
$-\ones_I+2v$, so $w\T(2\ones_P-\ones_I)\ge w\T(-\ones_I)+2w\T v$, that is, $w\T\ones_P\ge w\T v$. The last retained direction moves $z$ by a half-step to
$x+\ones_P$: rows with one moving coordinate have slack at least $\frac12$ if they are not tight, and rows with two
moving coordinates at least one. So $x+\ones_P$ is feasible, and if $v$ improves, so does this flip; as $x$ is optimal
for its label, the flip changes the label.

\emph{Blocking.} Choose a feasible ternary direction $v^0$ on $I$ of maximum profit, allowing zero. Any improving
ternary direction $v$ has its common nonzero signs with $v^0$ improving: these form the second threshold of $v+v^0$,
whose first threshold has profit at most that of $v^0$. The feasible restrictions of $v^0$ (keeping its entries on a
subset of its support) form a lattice of supports, since the two thresholds of a sum of two of them are the
restrictions to the union and to the intersection. Project onto the positive positions $P^0$ of $v^0$: for $X\subseteq
P^0$ let $\mathfrak F(X)$ be the largest profit of a feasible restriction whose positive part is $X$. Then $\mathfrak F$ is
supermodular on this lattice (take maximizing witnesses for $X$ and $Y$; their union and intersection restrictions
are feasible, with positive parts $X\cup Y$ and $X\cap Y$, and profits adding up). By the previous paragraph a
negative-only restriction cannot improve, so $\mathfrak F(\emptyset)=0$. A set $X$ with $\mathfrak F(X)>0$ is the positive part of
an improving direction, so the flip $x\to x+\ones_X$ changes the label. Each term of the label reads at most $\nu$
two-sided readings, hence at most $2\nu$ of the flip bits. By \cref{lem:stable:block} at most $c_*(g,2\nu)$ positions of
$P^0$ meet all such $X$. Keep the extra bounds at these positions. Then every improving ternary direction has a positive
entry at a kept position (its common part with $v^0$ has positive part $X$ with $\mathfrak F(X)>0$), which the kept bound
forbids. So $z$ is the optimum of the clipped system with at most $c_*(g,2\nu)$ half bounds.

\emph{Listing.} Try all choices of at most $c_*(g,2\nu)$ half bounds and solve each linear program, skipping
infeasible ones. Keep the integral entries of its optimum and choose a rounding of each fractional entry. A rounding is
\emph{legal} if it satisfies the clipped system; the guessed half bounds serve only to find the fractional point and
are not imposed on the roundings. The rows of the clipped system have integral right sides, so unary and mixed rows
allow both roundings, a pair row on two fractional entries that is not tight allows all four, and a tight one forbids
exactly one combination of the two bits. Encode each bit by a vertex of weight $w_i$, add for each occurrence of a
zero literal in a prohibition a fresh complement vertex of weight zero adjacent to its bit, join the two literal
vertices of each prohibition, and add a bonus larger than $\sum_i|w_i|$ to both ends of every complement edge.
Full-bonus stable sets are exactly the legal roundings, and at every label a full-bonus stable set, if one exists, has
more weight than every stable set without full bonus.
Each complement vertex has degree two, so suppressing them on a cycle gives a cycle on bit vertices (possibly a
digon) of the signed graph. A prohibition contributes a path of length one plus its number of zero literals, which
is odd exactly when its pair has negative sign. So the cycle is odd exactly when it is unbalanced, and disjoint odd
cycles project to disjoint unbalanced cycles. \Cref{thm:stable:lists} with bound $q$, order $g$ and
arity $2\nu$ lists stable sets; we keep those with full bonus and decode them as legal roundings, and for the correct
trial these contain $x$.

\emph{Components.} Compute the unlabeled $w$-best point $y^0$ component by component. For a query optimum $x$,
switching any nonempty set of components on which $x$ and $y^0$ differ from $x$ to $y^0$ improves $w$, so it
changes the label. Each term reads at most $2\nu$ component switches. By \cref{lem:stable:block} at most
$c_*(g,2\nu)$ components differ. Enumerate them, fix the others to $y^0$, and apply the procedure above with total
packing bound $c_*(g,2\nu)q$. \qed

\subsection{Proof of \texorpdfstring{\cref{thm:pot:balances}}{Theorem~\ref*{thm:pot:balances}} (balances with tables)}\label{app:pot:balances}

All constants below are fixed functions of $q$ and $g$. Components of the link graph are solved separately for all
labels and combined by trying all pairs of labels; vertices without tables and unplaced tables are handled
directly. We work in one component. Write $\chi(\xi)=\sum_i\epsilon_{ji}\xi_ie_{v_{ji}}$ for the vertex
contribution of an entry at trace $\xi$ of table $j$.

\emph{The unlabeled problem.} The cheapest costs $\bar c_j$ of the tables have box domains and satisfy the root inequalities
(\cref{lem:tables:exchange}). By the binary form \cref{thm:tables:planar}(iii), with radius one plus the largest trace width, there are for each
table $j$ a base point $\omega_j$ of its domain, an integer $\bar c_{0,j}$ and a planar network with three network terminals and arc
bounds $[0,1]$ such that $\bar c_j(\omega_j+\zeta)-\bar c_{0,j}$ is the least cost of a binary flow with net inflow $\zeta_i$ at network terminal
$i$, for every $\zeta$ with sum zero. Glue the network terminals to the vertices at which the table places them, multiplying
the incidences there by the placement signs, and give the private vertices demand zero. Shift the demand at every
vertex by subtracting the contributions $\chi(\omega_j)$ of the base points, so that the flow of table $j$ carries
$\xi_j-\omega_j$. The result is a signed graph with binary flows, whose least costs at
fixed traces are the cheapest costs up to the constant $\sum_j\bar c_{0,j}$. Solve it by \cref{prop:cycles:flows}; if it is infeasible, so is
the problem. Then multiply all costs by one plus the sum of all trace widths and add to each table the term
$\frac12\norm{\xi-\xi^0_j}_1=\norm{\xi-\xi^0_j}_\infty$, where $\xi^0$ are the traces found. The costs stay integral,
and the added terms total at most the sum of the trace widths, so strict comparisons of totals are preserved; the
exchange property is kept (\cref{lem:tables:compose}). After solving again every unlabeled
optimum has the traces $\xi^0$. Adding the sets of cheapest labels at these traces table by table decides whether
the target is reached at the unlabeled optimum; this settles the trivial group.

\emph{Centering and the certificate.} Subtract the entries of this optimum, so that we look for a \emph{change}:
one entry per table, of total balance zero and prescribed label, of least excess cost $\theta$, which is positive if the
problem is feasible and the optimum was not reached above. The trials below do not use $\theta$; we keep the best
feasible answer. For the binary flips from the optimal routing, \cref{prop:cycles:flows} gives the flip costs
$c^*$ (the costs, negated on the edges of the routing) as
\[
  c^*=(P_H^*)\T\varphi+\rho+\sum_{(X,e)}\alpha_{X,e}(\ones_{E(X,\bar X)}-2\ones_e),\qquad \rho\ge0,\ \alpha_{X,e}>0,
\]
where $P_H^*$ is the vertex incidence of the flips, $X$ runs over a family of vertex sets such that both shores of the cut $E(X,\bar X)$
(the edges with exactly one end in $X$) contain unbalanced cycles, and $e$ is a distinguished edge of this cut. Put $\bar\alpha=\sum\alpha_{X,e}$. An
unbalanced cycle of the flow graph projects to an unbalanced cycle of the link graph on its own shore: a passage
through one table between two placed vertices has sign the product of their placement signs, a return to the same
vertex is balanced, and cycles inside a network are balanced.

\emph{The cut case, $\theta\le\bar\alpha$.} Route an optimal change with every table at a cheapest routing of its trace. Its
flips have total flip cost at most $\theta$ and total incidence zero, so the term $(P_H^*)\T\varphi$ sums to zero. Each cut
$E(X,\bar X)$ is crossed an even number of times, by summing incidences modulo two over a shore. Hence each term
$\alpha_{X,e}(\abs{\mathcal F\cap E(X,\bar X)}-2[e\in\mathcal F])$, where $\mathcal F$ is the set of flips, is nonnegative, and it is at least $2\alpha_{X,e}$ when more than
two flips cross. If every cut were crossed more than twice, the total flip cost would be at least $2\bar\alpha>\theta$. So some
cut is crossed by at most two flips. For every cut of the certificate we try the following. Guess the full entries
of at most two tables split by the cut. In every other table split by the cut one shore contains a single placed
vertex; freeze the change of that coordinate at zero, unplace it, and assign the table to the other shore. This is
correct for the chosen cut, since a table crossed by no flip has, summing its internal balances on that shore,
unchanged contribution at the single vertex. Recurse separately on the two shores with the adjusted demands, for
every splitting $r=r_1+r_2$ of the target. Each shore misses an unbalanced cycle that lies on the other shore, so
the packing bound of each shore is at most $q-1$. Restricting a table to a box of traces keeps the exchange
property.

\emph{Cheap repairs, $\theta>\bar\alpha$.} For an entry of table $j$ let $c$ be its cost change and put
$f=c-\varphi\T\chi$, $\iota_j=-\min f$ over the entries of table $j$, and $w=f+2\iota_j$. Then $w\ge\iota_j\ge0$ and
$\sum_j\iota_j\le\bar\alpha$. Indeed $\iota_j$ is the largest gain of rerouting table $j$ alone at a new entry, routed
cheaply. Such a rerouting is a set $\mathcal F_j$ of flips inside table $j$ whose reduced cost is $f$. In the
certificate the term $\rho$ is nonnegative, while a cut term $\alpha_{X,e}(|\mathcal F_j\cap E(X,\bar X)|-2[e\in\mathcal F_j])$
is negative only if $e\in\mathcal F_j$, and then at least $-\alpha_{X,e}$. Each distinguished edge lies in one table, so
summing over $j$ gives $\sum_j\iota_j\le\sum\alpha_{X,e}=\bar\alpha$. Use the
\emph{double cover} of the link graph, with states $(a,\pm1)$ for the vertices $a$: a move whose ends have signs
$\epsilon,\epsilon'$ at $a,b$ gives the two \emph{mate} arcs $(a,\epsilon)\to(b,-\epsilon')$ and
$(b,\epsilon')\to(a,-\epsilon)$, both carrying the label of the move. By \cref{lem:tables:proximity}, applied from the
unlabeled optimum, some optimal change consists of at most $g-1$ \emph{parts}, each a simple cycle of the double cover
or a single step of zero trace, of total cost $\theta$, and every trace coordinate moves by at most $2(g-1)$; so each
table uses at most $6(g-1)$ unit transfers.

The weights $w$ of the changed tables sum to a number in $[\theta,3\theta)$. Trying every weight times every integer up to
the number of tables gives, among polynomially many trials, a value $B_1$ with $\sum w\le B_1\le6\theta$ (round the sum up to a multiple of its
largest term). We call it the \emph{covering trial}. Put $\tau_0=B_1/(24g)$. For every nonzero label that
some table offers at unchanged trace for cost at most $\tau_0$, reserve $g-1$ tables offering it (or all, if
fewer). The labels with at least $g-1$ such offers generate a subgroup $G_0$, and every element of $G_0$ costs at most
$(g-1)\tau_0$ on reserved tables, by taking a shortest sum, whose prefix sums are distinct. Such a sum has at most $g-1$
terms, and they can be placed on distinct reserved tables one by one: when a term is placed, at most $g-2$ tables
are taken, and its label has $g-1$ reserved tables. On the covering trial $G_0\ne G$:
otherwise the target label would be reached on the reserves at cost at most $(g-1)\tau_0=(g-1)B_1/(24g)<\theta$, against the
least cost $\theta$ of a change. Outside the reserves, use as moves all entries that change the trace by a unit transfer, with weight
$w$. Let $c_{\mathrm{del}}$ be the deletion bound of \cref{thm:cycles:words} for $q$ and $g$, and let $P_0,F_0$ be the
constants of \cref{prop:cycles:tolls} for $g$ and $c_{\mathrm{dl}}=6c_{\mathrm{del}}+1$. For every maximal proper subgroup $G_1\supseteq G_0$
run \cref{prop:cycles:tolls} on the double cover, with labels in $G/G_1$, at scale $b_1=\tau_0/(2^{g+1}F_0)$.

Suppose that no call returns vertex lengths. Then every call returns a list as in \cref{prop:cycles:tolls}(ii),
which certifies a set of moves of weight at most $F_0b_1$, in which no
deletion of $c_{\mathrm{dl}}$ states leaves only cycles with labels in the tested subgroup. Take the union of these sets over all
tested subgroups, counting each underlying move once; there are fewer than $2^g$ subgroups, so its weight is at most
$2^gF_0b_1=\tau_0/2$. Build a signed graph with a private copy of each placed vertex of each table, put the selected
moves on the copies with their labels modulo $G_0$, and join copy $a'$ of vertex $a$, placed with sign $\epsilon$, to $a$
by the two connectors $\pm(\epsilon e_a-e_{a'})$ of label zero. Its packing of unbalanced cycles is still at most $q$
(project passages). After any $c_{\mathrm{del}}$ vertex deletions the surviving cycles generate $G/G_0$: deleting both states of
a deleted vertex and of all placements of a table that loses a copy deletes at most $6c_{\mathrm{del}}<c_{\mathrm{dl}}$ states of the double
cover. For each tested $G_1$ a surviving cycle of label outside $G_1$ expands through the connectors to a surviving
closed walk, so the subgroup generated by the surviving labels lies in no maximal proper subgroup containing $G_0$. By
\cref{thm:cycles:words} there is a balanced binary selection of these moves with any prescribed label modulo $G_0$. In
each table the selected transfers have net incidences of magnitude at most one (by the connector equations), so they
split into simple cycles and at most one path. Composing consecutive transfers from the optimum
(\cref{lem:tables:compose}) leaves zero-trace entries and at most one net transfer per table. Each zero-trace entry has nonnegative cost
at most the table's selected weight, hence at most $\tau_0/2$, since a remaining transfer costs at least $-\iota_j$.
Its label lies in $G_0$. Indeed, a nonzero label outside $G_0$ has fewer than $g-1$ offers
at unchanged trace of cost at most $\tau_0$. We reserved every table making such an offer,
whereas the selected transfers use only unreserved tables. The net transfers balance and cost at most $\tau_0/2$, by cancellation of the potential
terms. Together with at most $g-1$ repairs on reserves this gives a change of cost below $(g-\frac12)\tau_0<\theta$ with the
target label, a contradiction on the covering trial. So on the covering trial \emph{some} call returns vertex lengths
$y$; the algorithm skips a trial in which none does. From now on $G_1$ is the subgroup of one such call, and only this
call is used below.

\emph{Ordering.} Give each nonreserved arc $s\to s'$ of the double cover the length $\operatorname{len}=w/b_1+y_{s'}+y_{s^*}$,
where $s^*$ is the state of opposite sign to $s$. The mate arc $s'^*\to s^*$ gets the same length, and every cycle with
label outside $G_1$ has length at least one. Since lengths are nonnegative, a closed walk of length below one splits
into simple cycles of length below one, so \emph{every closed walk of length below one has label in $G_1$}.

The list to be ordered consists of the cycles of the optimal change and their mate reversals, broken at reserved
moves. Its size and length are bounded by constants. Reserved tables number at most $(g-1)^2$ and each uses at most
$6(g-1)$ transfers, so at most $6(g-1)^3$ reserved occurrences break the at most $g-1$ cycles. Every transfer of the
change is available singly at no more than its assigned cost, so, summing over all steps and using that the potential
terms cancel on a balanced change, that weights are nonnegative and that each table has at most $6(g-1)$ transfers, the
weights of the remaining moves total at most $\theta+12(g-1)\bar\alpha<(1+12g)\theta$. Divided by the scale, this is at most
$(1+12g)\,24g\,2^{g+1}F_0$, since $\theta\le B_1=24g\tau_0$. The vertex lengths add at most $8P_0$ per cycle, since a cycle meets
each vertex at most twice and each state's length enters through at most four arcs. Let $c_C$ be a fixed integer bounding
both the number of members of the doubled list and four times its total length. Apply \cref{lem:cycles:order} with this
$c_C$ to the lengths $4\operatorname{len}$. By the rescaling remark after it, this gives a directed acyclic graph of states whose
transitions emit \emph{pieces}, each with a \emph{center} from which every state of the piece has $\operatorname{len}$-distance at
most $\frac1{16}$ in both directions. Some path through it orders the pieces so that every prefix is crossed by at
most $c_{\mathrm{ord}}=20000\,c_C^2(12+\lceil\log_2c_C\rceil)$ arc occurrences of the list. We use only the order, the pieces and the
centers from the lemma, not its potentials.

\emph{Global guesses.} Put $m_1=g(4g-3)^3$, an upper bound on the number of entries of a table restricted to traces
within $2(g-1)$ of the optimum, with at most one entry per trace and label, $T_1=b_1/32$ and $\eta_1=2^{-m_1-1}T_1$. Enumerate
the entries of the tables in the following four classes, the \emph{global} tables:
\begin{itemize}
\item reserved tables, at most $(g-1)^2$;
\item changed tables having a step of trace zero, at most $g-1$, one per part;
\item changed tables of weight above $\eta_1$, fewer than $B_1/\eta_1$;
\item changed tables with a vertex one of whose states has length $y\ge\frac1{16}$ at one of its changed coordinates, at most
  $64(g-1)P_0$.
\end{itemize}
The third bound holds since the weights sum to at most $B_1$ on the covering trial. For the fourth, at most $16P_0$
states have such a length, each physical vertex has at most four incidences per simple cycle of the change, and there
are at most $g-1$ cycles. Their number is bounded, so all choices can be tried.

\emph{Dynamic programming along the order.} A vertex is \emph{processed} at the transition that emits the first of its
two states; the \emph{new} coordinates of a table at a transition are those placed at vertices processed there. Run a
dynamic program over the states of the directed acyclic graph, keeping the accumulated label and up to $c_{\mathrm{ord}}$
\emph{records}: entries chosen for nonglobal tables whose changed coordinates meet both processed and unprocessed
vertices. Each such entry is crossed by a transfer of the change at the current prefix, by conformity and zero sum (one of
the two lifted copies of the transfer crosses), so at most $c_{\mathrm{ord}}$ records are needed on the correct path. Charge globals
at the start and each other change once, when it is chosen.

Here are the transition tests. The stage determines the processed vertices,
since it specifies which states remain. Apply the global choices and the
incoming records at the new vertices. Keep an incoming record exactly
while it still has a changed coordinate at an unprocessed vertex.
Exclude the global tables and all tables with incoming records, including
those just completed. Among the other tables guess entries for distinct
tables in two groups. No guess may change a coordinate at a previously
processed vertex.
\begin{itemize}
\item Guess entries changing both a new coordinate and a coordinate at
a future vertex. Keep these as new records. Count them together with
the surviving incoming records against the limit $c_{\mathrm{ord}}$.
\item Guess up to $2c_{\mathrm{ord}}$ further entries whose nonempty
trace changes are supported entirely on the new vertices. This allowance
covers the internal changes with a transfer crossing either boundary
of the piece in the doubled list.
\end{itemize}
Subtract the signed contributions of the fixed choices at the new
vertices from the required changes in balance there. Use these residual
balances for the recursive problem below. In each remaining table fix
every coordinate outside the new vertices at its original value.
Whenever fewer than two eligible coordinates remain, keep the original
entry for this transition, with zero change in label and cost. This does
not commit a table that still has two future coordinates. On the path witnessing the desired solution
this is sufficient, since a nonzero trace change has at least two
nonzero coordinates and the tables requiring a zero-trace step were
guessed globally. Tabulate the remaining possibilities by label,
charging the change in cost and label of each chosen entry once.

A completed nonglobal choice has at least two processed coordinates, so
it can never supply two new coordinates again. Nor can it later acquire
a new crossing entry, since such an entry must change at least two of
its at most three coordinates and avoid all previously processed ones.
Thus the stage, outstanding records and accumulated label determine
all feasible continuations for the fixed global choices. Keep the
cheapest history for each such state, with a pointer to its predecessor.
At the final stage require the target label and no outstanding records.

\emph{One correction per piece.} Inside a piece, freeze at zero change every coordinate of a nonglobal table that is
placed at a vertex one of whose states has length $y\ge\frac1{16}$; by the last class of global guesses this keeps the
sought change, and only moves with both vertex lengths below $\frac1{16}$ remain. If the
piece contains no mate pair, group the allowed coordinates of each table by the ratio of emitted sign to placement
sign and keep only a class of size at least two. If no such class exists,
keep the original entry. Otherwise the class is unique and carries the remaining part of the optimal
change. Indeed, entries whose transfers have an arc occurrence crossing a boundary of the piece were guessed above, so
neither lifted copy of a remaining transfer crosses a boundary, and one copy has both ends in the piece; with no mate
pair present, this forces the two coordinates of the transfer to have equal ratio, and the transfers of one table
meet pairwise. Freeze the other coordinates at zero change, restrict the traces to radius $2(g-1)$ around the
optimum, and apply the exchange-preserving cutoff of \cref{lem:tables:exchange}(iv) to $w$ at $T_1=b_1/32$, with at most $m_1$
entries; if the cutoff removes the optimum's entry of a table, fix that table to the optimum's entry instead. The
required entries survive. In a nonglobal changed table the required entry has $w\le\eta_1$, hence $\iota_j\le\eta_1$,
and the optimum's entry has $w=2\iota_j\le2\eta_1=2^{-m_1}T_1$, so both are kept. A table whose optimum's entry is
removed has $2\iota_j>2^{-m_1}T_1=2\eta_1$, and since every entry has $w\ge\iota_j>\eta_1$, a nonglobal such table is
unchanged in the sought change. Every retained change splits into transfers available within the restriction, and steps of trace
zero have labels in $G_0\le G_1$ by the reservation, as in the covering trial. Every retained arc has length
$\operatorname{len}<\frac1{32}+\frac2{16}<\frac14$.

We now construct potentials $\varkappa$ with values in $G/G_1$ on the states of the piece and their opposites, such that
every retained arc $s\to s'$ (both arcs of each retained move) has label $\varkappa(s')-\varkappa(s)$, and such that
$\varkappa(a,1)+\varkappa(a,-1)$ is one element $\varsigma$ for all vertices $a$ with a state in the piece. Let $o$ be the center.
Two properties of the double cover are used: reversing a walk and replacing every arc by its mate gives a walk from the
opposite of its end to the opposite of its start, with the same length and the same label; and every closed walk of
length below one has label in $G_1$.

\emph{Case 1: no vertex has both states in the piece.} For each state $s$ of the piece fix a shortest path $P_s$ from
$o$ to $s$ and a shortest path $Q_s$ from $s$ to $o$, both of length at most $\frac1{16}$, and let $\varkappa(s)$ be the label
of $P_s$; put $\varkappa(s^*)=-\varkappa(s)$. For a retained arc $s\to s'$ inside the piece, the closed walks $P_s$, $s\to s'$,
$Q_{s'}$ and $P_{s'}$, $Q_{s'}$ have lengths below $\frac1{16}+\frac14+\frac1{16}<1$, so the difference of their labels,
$\varkappa(s)+\gamma-\varkappa(s')$ for the arc label $\gamma$, lies in $G_1$. The mate arc $s'^*\to s^*$ has the same label and
$\varkappa(s^*)-\varkappa(s'^*)=\varkappa(s')-\varkappa(s)$. So the arc rule holds on both arcs, with $\varsigma=0$.

\emph{Case 2: some vertex $a_0$ has both states $t=(a_0,1)$ and $t^*$ in the piece.} The opposite $o^*$ of the center is
reached from $o$ by a walk from $o$ to $t^*$ followed by the mate reversal of a walk from $o$ to $t$ (a walk from $t^*$
to $o^*$), of length at most $\frac2{16}$. Likewise $o$ is reached from $o^*$ within $\frac2{16}$, by the mate reversal of
a walk from $t$ to $o$ (a walk from $o^*$ to $t^*$) followed by a walk from $t^*$ to $o$. Mate reversal of the radius paths therefore puts every opposite state $s^*$ within
$\frac3{16}$ of $o$ in both directions. Let $\varkappa(s)$ be the label of a shortest path $P_s$ from $o$, for every state $s$ of
the piece or opposite to one. For a retained arc between such states the two closed walks compared as in Case~1 have
lengths at most $\frac3{16}+\frac14+\frac3{16}<1$, so the arc rule holds. For the common sum, $P_s$ followed by the
mate reversal of $P_{s^*}$ is a walk from $o$ to $o^*$ of length at most $\frac6{16}$ and label $\varkappa(s)+\varkappa(s^*)$.
Appending a fixed walk $Q_0$ from $o^*$ to $o$ of length at most $\frac2{16}$ gives a closed walk of length below one, so
$\varkappa(s)+\varkappa(s^*)$ equals minus the label of $Q_0$ modulo $G_1$, the same element $\varsigma$ for every $s$.

Lift $\varkappa$ and $\varsigma$ to $G$ and write $\varkappa_a=\varkappa(a,1)$. A transfer whose ends have signs $\epsilon,\epsilon'$ at
$a,b$ has the arc $(a,\epsilon)\to(b,-\epsilon')$; since $\varkappa(a,\epsilon)=\epsilon\varkappa_a+\frac{1-\epsilon}2\varsigma$
modulo $G_1$, its label is
\[
  \varkappa(b,-\epsilon')-\varkappa(a,\epsilon)\equiv-\varkappa\T\chi+\tfrac12\Bigl(\sum_a\chi_a\Bigr)\varsigma\pmod{G_1},
  \qquad \chi=\epsilon e_a+\epsilon'e_b .
\]
Subtract the right side from the label of every entry of the piece, with $\chi$ its vertex contribution. The half sum
is an integer on unit transfers, so by splitting into transfers the corrected label of every retained change lies in
$G_1$. The correction is a linear function of the entry plus a constant, so the exchange property survives
(\cref{lem:tables:exchange}). The total correction of a change is determined by its prescribed balances (if the
half sum of the prescribed total is not an integer, the trial is rejected). Recurse with the group $G_1$, of smaller
order; the costs of the retained entries are unchanged, so they stay integral, and the packing bound does not
increase. The recursion has fixed depth, every level makes polynomially many
guesses, and all witnesses are kept, so the algorithm is strongly polynomial. \qed

\subsection{Proof of \texorpdfstring{\cref{lem:split:subtree}}{Lemma~\ref*{lem:split:subtree}} (TU systems on subtrees)}\label{app:split:subtree}

We first give each bag a TU matrix in its real elements and its traces, then glue along tree edges one at a time. We use
the criterion of Ghouila-Houri \cite[Theorem~19.3]{Schrijver}, transposed: a matrix is TU if and only if every set of its
rows can be signed so that every column sum lies in $\set{0,\pm1}$.

\emph{Every trace is realized on each side.} In the tree of \cref{thm:dist:sumtree} a separator copy of size one is
neither a loop nor a coloop and one of size three is a triangle containing no cocircuit (\cref{cor:dist:sumtree}), so the
separator contains no cocircuit of either side. So in every bag the columns outside the separator to its parent span all columns of the bag. Hence prescribed
integral values on that separator extend to an integral vector of the bag: solve for the remaining coordinates on a
column basis outside the separator, which is unimodular because the bag has a TU matrix. Repeating this downward through
the children extends any prescribed trace at a tree edge to an integral vector of the coupled lattice of either side. Every
integral point of $\set{t\in\Z^3:\sum_it_i=0}$ is a trace, since $\cycd(0,-t_2,t_1)=t$, so each side realizes every
integral trace of its tree edge.

\emph{Local trace coordinates.} At a virtual triangle of a graphic bag (a directed triangle), let $v_i$ be the common
endpoint of arcs $i-1$ and $i$ (indices modulo three), and let $\eta=1$ if arc $i-1$ enters $v_i$ and $\eta=-1$ otherwise;
since the triangle is directed, $\eta$ is the same at all three vertices. The triangle contributes the net inflow
$\eta(a_{i-1}-a_i)=\eta t_i$ at $v_i$. Replace it by a new center with arcs from the center to the $v_i$ if $\eta=1$, or
toward the center if $\eta=-1$, carrying $t_i$. Balance at the center enforces $\sum_it_i=0$, and every integral $t$ with sum
zero lifts to the triangle values $(0,-t_2,t_1)$. The augmented bag is a directed graph, whose incidence matrix is TU
\cite[Section~19.3]{Schrijver}, and its integral circulations are exactly the bag's circulations with their traces.

At a virtual triangle of a cographic bag, an all-out star with center $z$ and neighbors $v_1,v_2,v_3$ in the supplied order,
use head-minus-tail tensions $a_i=\phi(v_i)-\phi(z)$ of a potential $\phi$. Then $\cycd a$ is the vector of
tensions of the arcs $v_1\to v_3$, $v_2\to v_1$, $v_3\to v_2$. Remove the center and add these three arcs carrying
$t_1,t_2,t_3$; for an all-in star reverse them. The neighbors are distinct: if two coincided, one of the three arcs would be a loop and
the corresponding trace coordinate would always vanish, whereas every integral trace is realized by the first paragraph.
Two centers are never adjacent, since their
common arc would lie in two separators; so the new triangles keep the retained vertices connected, and every retained
integral potential extends by zero at the deleted centers. On a spanning tree of the augmented graph the tree tensions
are free and determine an integral potential, and the chord tensions are $P\T$ times the tree tensions, where each column
of $P$ is the signed tree path of a chord. So $[-P\T\ I]$ represents exactly the tension lattice; it is TU because
network matrices are TU and total unimodularity survives transposition, sign changes and adjoining unit columns
\cite[Section~19.3]{Schrijver}. Matrix bags keep their given TU matrices; their separators are empty or singletons. A
singleton separator is a column of its bag in every case.

\emph{Gluing.} Let a subtree be a bag $b$ with child subtrees, each of which already has a TU matrix whose integer kernel
is its coupled lattice including its parent trace. Glue the children to the bag one at a time, combining into one matrix the equations of
the two pieces with shared trace columns, after multiplying the child's shared columns by the sign of the tree edge. The
integer kernel of the combined matrix consists of pairs of integral kernel vectors of the two pieces with matching traces, so it is
the coupled lattice of their union; we show that it is TU.

A tree edge with empty separator gives a block diagonal matrix, which is TU. For a tree edge with a singleton separator, sign any set of rows of the combined matrix by signing
its rows on each piece with column sums in $\set{0,\pm1}$, and negate the signing of one piece if the two sums on the
shared column are equal and nonzero.

For a tree edge with a separator of size three, write each piece as $[X\ c_1\ c_2\ c_3]$ with private columns $X$ and the three shared trace columns.
Modulo the column span of $X$ the $c_i$ are equal, because the traces $e_i-e_3$ are realized; they are nonzero there,
because otherwise the trace $e_3$, of sum one, would be realized by a rational and hence by an integral vector. Delete
dependent rows and normalize the piece by the inverse of a basis $Q$ consisting of a column basis of $X$ followed by
$c_3$. The result is TU: a minor of the normalized matrix that uses an identity column whose row is not selected is zero,
and otherwise it extends, by the identity columns of the unselected rows, to a maximal minor of the original divided by
$\det Q=\pm1$. In normalized form the last row is zero on $X$ and equals $(1,1,1)$ on the shared columns, by the equal
classes of the $c_i$, and $c_3$ is its unit column.

Combine the two normalized pieces into one matrix, with the common last row taken once, and leave out the column $c_3$ for now. One
common row $\chi$ remains, with entries $(1,1)$ on $c_1,c_2$ and zero elsewhere. We claim that every set of rows of one
piece other than $\chi$ can be signed with column sums in $\set{0,\pm1}$ on its private columns and in $\set{0,1}^2$ on
$c_1,c_2$. Take a signing of the piece's rows by Ghouila-Houri. If one of the two shared sums has even parity in the
unsigned count, its signed sum is zero, and negating the whole signing if needed makes the other one $0$ or $1$. If both
are odd, add $\chi$ to the set: both parities become even, so a signing gives zero on $c_1$ and $c_2$; negate it so that $\chi$
gets sign $-1$ and remove $\chi$, which leaves $(1,1)$ and does not change the private sums, as $\chi$ vanishes there. Now take
any set of rows of the combined matrix. If it omits $\chi$, sign its rows on the first piece as in the claim and its rows on the second
piece by the negative of such a signing; the shared sums are differences of vectors in $\set{0,1}^2$. If it contains $\chi$,
sign both parts as in the claim and give $\chi$ the sign $-1$; the shared sums are sums of two vectors in $\set{0,1}^2$ minus
$(1,1)$. In both cases all column sums lie in $\set{0,\pm1}$, so the combined matrix without $c_3$ is TU, and restoring the unit
column $c_3$ keeps it TU. Starting from the augmented bags and gluing bottom-up proves the lemma for every rooted
subtree. \qed

\subsection{Proof of \texorpdfstring{\cref{thm:split:circuits}}{Theorem~\ref*{thm:split:circuits}} (fractional packing of positive circuits)}\label{app:split:circuits}

\emph{Directed cycles.} Let a directed graph have at most $q$ vertex-disjoint directed cycles; we bound the weight
$\omega_q$ of a fractional packing of cycles with vertex capacities one, by induction on $q$ ($\omega_0=0$). Let $t$
be the threshold of \cref{thm:cycles:grid} for $q+1$ disjoint cycles and suppose the weight exceeds
$\max(2t,t+q\omega_{q-1})$. After deleting fewer than $t$ vertices more than half the weight, and more than
$q\omega_{q-1}$, survives; if the surviving cycles were in several strong components, each would have packing
number at most $q-1$. So the strongly connected subgraphs carrying more than half the weight pairwise intersect
and have hitting number at least $t$, and \cref{thm:cycles:grid} gives $q+1$ disjoint cycles, a contradiction.
For arc capacities apply this to the line digraph, in which disjoint cycles give arc-disjoint closed trails.

\emph{The tree.} Take a signed sum tree of $T$ (\cref{thm:dist:sumtree}); on every subtree and every side of a
tree edge the coupled lattice is the integer kernel of a TU matrix in the real elements and the traces
(\cref{lem:split:subtree}). On each side the real elements determine the trace: a vector of the coupled lattice
that vanishes on the real elements has zero trace. For a positive circuit take the minimal subtree containing its
coordinates. Each tree edge it crosses has a nonzero trace (otherwise the circuit splits there). Split the restriction of
the circuit to either side conformally in the TU matrix of that side, with the trace coordinates retained: every
summand has trace zero, a signed unit or a unit transfer, and every summand with nonzero trace is nonzero on real
elements. The nonzero traces of the summands on the two sides are the same list of signed units or unit
transfers conformal to the trace; if it had two members, one summand of each side with the same nonzero trace would
glue to a nonzero vector conformal to the circuit with smaller support. So the trace is a signed unit or a unit
transfer $e_i-e_j$. For a fixed trace $t$, the weight $w$ crossing a tree edge is less
than $q+1$: on either side, scaling the crossing circuits to weight $\lfloor w\rfloor$ and rounding gives an
integral solution of trace $\lfloor w\rfloor t$ with real part in $\{0,1\}$. Split it conformally with the trace
retained; exactly $\lfloor w\rfloor$ summands have nonzero trace, each has trace $t$, and they are disjoint on real
elements. Pairing these summands of the two sides gives $\lfloor w\rfloor$ disjoint nonzero nonnegative integral
kernel vectors, each containing a positive circuit, so $\lfloor w\rfloor\le q$.
There are at most six traces, so less than $6(q+1)$ weight crosses any tree edge. Root the tree and
repeatedly take the deepest top of a remaining circuit subtree, discarding the subtrees through it. The chosen
subtrees are disjoint, so at most $q$ bags meet all circuit subtrees, and it suffices to bound the weight
through one bag $b$.

\emph{Sides of the central bag.} Call an incident side of $b$ exceptional if it has a solution with nonnegative
nonzero integral real part and zero trace; it contains a positive circuit, so there are at most $q$ such sides.
Discard the bounded weight crossing to them and force their traces zero. On every other side the realizable
nonzero traces (with nonnegative integral real part) are sums of allowed roots, no nonempty list of allowed roots
sums to zero, and two allowed roots adding to a root have disjoint lifts. Viewing roots on a triple as arrows,
the allowed arrows are transitively closed and acyclic: at most three, forming a total order or sharing a tail
or a head.

\emph{Graphic bag.} Keep the real arcs, replace a singleton separator by an arc in its allowed direction and a
virtual triangle by its allowed arrows (two arrows sharing a tail or head by a common first or last arc; the
order $a<b<c$ by new vertices $a',c'$ and arcs $a\to a'\to b\to c'\to c$, $a'\to c'$). Each counted circuit
gives a nonzero nonnegative circulation, hence a directed cycle, and every cycle lifts to a positive circuit, using a
lift of each allowed arrow it traverses, chosen once on the side of that arrow. Arc-disjoint cycles lift disjointly:
they share no real arc and no singleton separator, and at a virtual triangle two of them can traverse arrows only if
these arrows share no arc of the gadget, that is, only the two composable arrows $a\to b$ and $b\to c$, whose lifts are
disjoint by the preceding paragraph. Every arc carries bounded weight, so the directed case with arc capacities,
through the line digraph, bounds the weight.

\emph{Matrix bag.} Orient every virtual element by its allowed sign. There are at most ten nonzero column classes up
to sign, so the columns have at most $21$ \emph{types}: zero, or a class with a sign. An \emph{occurrence} of a type
is a real element or a virtual element of that type. The bag part of a counted circuit is a nonnegative integral kernel
vector; its sums over the types form a nonnegative kernel vector of the matrix of types, which contains a positive
circuit with entries in $\set{0,1}$, and we call its support the \emph{pattern} of the circuit. So the circuit uses
an occurrence of every type of its pattern. An occurrence carries weight at most one if it is real and less than
$q+1$ if it is virtual. Fix a pattern $P$ of weight $W_P$. If some type of $P$ has at most $q$ occurrences used by
circuits of pattern $P$, then $W_P\le q(q+1)$. Otherwise choose $q+1$ distinct used occurrences of each type of
$P$; the $i$th choices, completed by the side part of a counted circuit through each chosen virtual element, give a
nonnegative integral kernel vector, and these $q+1$ vectors are disjoint, since distinct virtual elements lie at
distinct tree edges of the bag, whose sides are disjoint. Each contains a positive circuit, a contradiction. Hence the
weight through the bag is at most $2^{21}q(q+1)$.

\emph{Cographic bag.} Remove the virtual star centers; a triple trace is then the vector of cyclic differences
of three neighbor potentials, and the allowed roots become comparisons of potentials, giving a connected
comparison graph. Each counted circuit gives nonconstant integral potentials respecting the comparisons, with
differences in $\set{0,\pm1}$ along every edge and triple; we normalize them to $0$ at a fixed vertex. After
contracting mutually reachable vertices the
comparison digraph has at most $q$ sources and $q$ sinks, since lowering one source (or raising one sink) by one
lifts to a positive circuit and these lift disjointly. Sum the potentials with the fractional weights. A real arc
carries load at most one and less than $6(q+1)$ weight crosses each tree edge, so the summed potential changes by at most
$n_1=6(q+1)$ along every edge and triple, and it has range at most $(q+1)(n_1+1)$, since otherwise $q+1$ threshold
cuts at spacing $n_1+1$ lift to disjoint circuits (a real arc or triple, along which the summed potential
changes by at most $n_1$, is cut by at most one of them). Every counted circuit increases along one of at most $q^2$
fixed source--sink paths, which bounds the weight. \qed

\subsection{Proof of \texorpdfstring{\cref{thm:split:words}}{Theorem~\ref*{thm:split:words}} (labeled words)}\label{app:split:words}

Call a label \emph{marked} if it lies outside $G_1$, and a word marked if its label is. We use two elementary observations:
an integral kernel vector of a TU matrix is a conformal sum of circuits with entries in $\set{0,\pm1}$, and a kernel point
in an integral box is a convex combination of integral kernel points in that box (\cref{sec:split}). In particular a
packed word may be replaced by one marked positive circuit inside it, since $G_1$ is a subgroup. A fractional packing of
positive circuits of total weight $w>0$, all with the same trace $t$ at a tree edge, scaled to total weight $\lfloor w\rfloor$,
gives a kernel point whose real coordinates lie in the unit box, since every real element has load at most one, and
whose trace at that tree edge is $\lfloor w\rfloor t$. Take the integral box that is $[0,1]$ on the real coordinates,
the single point $\lfloor w\rfloor t$ on that trace, and a wide enough integral range on the other traces. The point
rounds to an integral kernel point in this box. Its projection onto the real coordinates is a binary kernel vector
of $T$ with trace $\lfloor w\rfloor t$ at that tree edge, a word when $\lfloor w\rfloor t\ne0$.
We call this \emph{rounding at fixed trace}.

\emph{A minimal counterexample.} Suppose that marked fractional packings of unbounded weight exist along a sequence of
instances. Passing to subsequences, we may fix the group table, $G_1$ and $\Sigma=\Sigma(T)$, and among all such
counterexample sequences (over all finite abelian groups of order at most $|G|$) we minimize first the order $\bar g$ of the
group and then $|\Sigma|$. Then $\Sigma$ has no nonzero period: the periods $a$ with $\Sigma+a=\Sigma$ form a subgroup
$\operatorname{Stab}(\Sigma)\subseteq\Sigma$ (as $0\in\Sigma$), hence $\operatorname{Stab}(\Sigma)\le G_1$, and passing to
$G/\operatorname{Stab}(\Sigma)$ would keep every mark and the hypothesis on
subgroups, against minimality. Multiplication by $\bar g$ kills every label. Since marks exist, $\bar g\ge2$.

\emph{The tree.} Take signed sum trees (\cref{thm:dist:sumtree}), absorbing signs of real elements into the bags, and
the TU systems of \cref{lem:split:subtree} on the whole tree and on both sides of each tree edge. A \emph{choice} on a side
is an integral vector of its coupled lattice that is binary on real elements; real elements determine the traces.
Indeed, the difference of two vectors of the coupled lattice with the same real part has at every bag a vector
supported on the separators; at a bag farthest from the tree edge this vector lies on one separator, so it is zero for a
singleton, which is not a loop, and a multiple of $(1,1,1)$, of trace zero, for a triangle, since the triangle is a
circuit of the bag and contains no other; subtracting these multiples bag by bag toward the tree edge, as in
\cref{sec:split}, shows that all traces vanish.
Number the two sides of a tree edge $1$ and $2$. For a nonempty separator we multiply the side-2 trace at that tree edge
by its supplied sign, so that both sides use the same trace coordinates; at an empty separator both traces are empty.
Then choices of equal trace on the two sides glue to a binary kernel vector. A \emph{root} is a signed unit (for a tree edge with a singleton separator) or a
difference $e_i-e_j$ (for a triple). A positive circuit crosses a tree edge with zero or root trace (by the first observation,
applied with the trace retained), and at zero trace it is private to one side, since otherwise it splits.

\emph{Growing roots.} Select one tree edge per instance. Passing to a subsequence, for each root $t$ the largest $n\ge0$ with a
binary kernel vector of trace $nt$ (the zero vector counts for $n=0$) either stays bounded or tends to infinity; in the second case $t$ is \emph{growing}. A non-growing
root carries bounded packed weight, by rounding at fixed trace. Let $\Gamma$ be the lattice generated by the growing
roots, discard the boundedly weighted circuits with other traces, and restrict both sides to traces in $\Gamma$. This
deletes the trace coordinates vanishing on $\Gamma$, a coordinate section, so the restricted side systems remain TU
kernels. Choose a basis of $\Gamma$ among the growing roots. In rank two choose two roots with a common head or a common
tail, viewing $e_i-e_j$ as an arrow from $j$ to $i$ (two independent roots of a triple generate all of
$\set{t\in\Z^3:\sum t_i=0}$, and a directed path of two arrows can be replaced by one arrow and the sum, which grows too:
average equal large multiples of the two witnesses and round at fixed trace). Averaging the witnesses of the basis roots
and rounding shows that words exist at \emph{diagonal} traces $n(t_1+t_2)$ with $n\to\infty$, and binary kernel vectors at all smaller
multiples by scaling down and rounding.

\emph{Pairs on a side.} On each side consider the finite set of \emph{pairs} $(\text{trace modulo }\bar g\Gamma,\
\text{label})$ of restricted choices, and pass to a subsequence on which it is constant. Each pair has a representative
of bounded trace: split a choice conformally with its trace retained (each step has zero or root trace) and delete blocks
between repeated prefix pairs until fewer than $\bar g\,|\Gamma/\bar g\Gamma|$ steps remain. From a bounded representative
move toward a large diagonal choice on the same side and split the difference conformally, with the trace retained. The
number of steps of each basis type tends to infinity (in rank two the common coordinate changes with one sign and the
two others with the opposite sign, each counting the steps of its type; in rank one all steps of nonzero trace are the
basis root). Any subset of the steps can be added at the start or subtracted at the end while staying binary on real
elements, and for each type a growing number of the steps have the same label. Adding multiples of $\bar g$ of these
for each type therefore realizes every bounded increase of the trace by multiples of $\bar g$ in the basis coordinates
without changing the pair. Consequently, \emph{pairs of equal residue on the two sides glue to a binary kernel vector whose label is
the sum of their labels}: write the traces of bounded representatives of both in the chosen basis of $\Gamma$,
increase both, in these basis coordinates, to the coordinatewise maximum of the two coordinate vectors, and glue.

\emph{A common shift.} On one side, two pairs $(s,a)$ and $(s,a')$ of equal residue have a common shift: there is a
homomorphism $c\colon\Gamma/\bar g\Gamma\to G$ such that $(s+d,a+c(d))$ and $(s+d,a'+c(d))$ occur for every $d$. Indeed,
extend a representative of the second pair by large equal multiples of $\bar g$ in all basis coordinates, split the
difference from a representative of the first pair conformally, and for each basis type select $\bar g$ steps of one label;
this defines $c$ on the basis. To shift by $d$ with coordinates $0\le d_i<\bar g$, add $d_i$ of the selected steps at the
first end and subtract the other $\bar g-d_i$ at the second; both shifts have the same label change since $\bar g$ kills
labels. In particular each side contains the graph of a homomorphism, $h_1$ on side~1 and $h_2$ on side~2 (apply this to
the pair $(0,0)$ twice). By gluing, the image of $h_1+h_2$ is a subgroup contained in $\Sigma$, hence in $G_1$.

\emph{One side is linear.} For a packed circuit with common residue $s$ and side labels $x,y$, one of $x+h_2(s)$ and
$y+h_1(s)$ is marked, since their sum $x+y+(h_1+h_2)(s)$ is. Say, on a subsequence, the circuits with $x+h_2(s)$ marked carry
divergent weight. This holds for every homomorphism $c$ whose graph occurs on side~2, because $(c-h_2)(s)\in G_1$ as $h_1+c$
also has image in $G_1$. Let $(0,t)$ be a pair on side~2 and let $c$ be the common shift of $(0,0)$ and $(0,t)$. Give the
choices on side~1 the corrected labels $x+c(s)$, and let $\Sigma_0$ be the set of corrected labels of restricted choices on side~1.
Gluing with the shifted pairs $(s,c(s))$ and $(s,t+c(s))$ on side~2 gives $\Sigma_0\subseteq\Sigma$ and $\Sigma_0+t\subseteq\Sigma$. We make side~1 an
instance of the theorem. Project its restricted system to the real elements of side~1: a projection of a TU kernel is a TU
kernel (\cref{sec:split}), and the projection is injective on the lattice, since real elements determine the traces.
The trace is an integral linear
function of the real elements on this lattice: eliminated columns are solved on independent columns spanning them,
completing to a TU basis. So the binary kernel vectors of the projected TU matrix are exactly the restricted choices on side~1. Free coordinates at a column basis parametrize the integer kernel by independent integers,
so the additive map $x\mapsto c(\text{trace residue of }x)$ is given by labels on the free columns. Adding them to the
labels of the real elements gives every binary kernel vector, in particular every word, its corrected label. In this instance the projections of the packed
circuits to side~1 have unit loads, and those of marked corrected label have divergent weight; in particular side~1 has real
elements, since a choice using none has zero trace and label. Its label set is $\Sigma_0\subseteq\Sigma$, and the subgroup
hypothesis holds for $\Sigma_0$ by inclusion. So this is again a counterexample sequence with the same group, and minimality
of $|\Sigma|$ gives $\Sigma_0=\Sigma$. Then $\Sigma+t\subseteq\Sigma$, so $t$ is a period and $t=0$.
Hence any two labels at equal residue on side~2 agree (shift both to residue zero), and since the graph of $h_2$ occurs,
\emph{every restricted choice on side~2 has label $h_2$ of its trace residue}.

\emph{A central bag.} Let $m_0=c_{\mathrm{del}}(0,\bar g)$ be the deletion bound of \cref{thm:cycles:words}(ii)
for groups of order at most $\bar g$ (see \cite[Theorem~1.3]{GroupIP}), and put $J_0=\max\set{3\bar g,6(m_0+1)}$. For an integer $n_0>4(J_0+2)$, call a root
$t$ \emph{high} at its tree edge if a word of trace $n_0t$ exists. We claim that for some fixed such $n_0$, eventually, at
every tree edge one side has labels linear in the trace on choices with trace in the lattice generated by the high roots.
Otherwise there is a subsequence of failing tree edges with $n_0\to\infty$; on a further subsequence the lists of high roots
stabilize, and then they are growing roots, so the previous paragraph gives linearity on one side, a contradiction.
Orient each tree edge away from a side with this linearity. Following the orientation in the finite tree leads to a
\emph{sink} bag; its branches are the \emph{arms}, and each arm has linear labels on high traces; in particular its
choices of trace zero have label zero.

For each arm keep the \emph{menu} of available labels at each root (only $0$ at trace $0$). Two coupling rules hold.
\emph{(a)} If several menu requests on one arm have traces summing to zero or to one root, the sum of their labels is
available at that trace: add their lifts and split conformally on the arm with the trace retained; at most one term has
nonzero trace, and each term is binary on real elements. In particular opposite menus, when both present, are
singletons with opposite labels. \emph{(b)} One arbitrary menu request and up to $J_0$ high requests can be realized
together, with additive trace and label. To add a high root $t$ to a current choice, move to a choice of trace $n_0t$ and
split the difference conformally. Each current trace entry has absolute value at most $J_0+1$; on a triple, at most
$J_0+1$ steps use the third index, while at least $n_0-J_0-1$ steps use the first endpoint of $t$ with the prescribed
sign, so some step has trace exactly $t$. Add it here (it can also be subtracted at the far end). The labels at $n_0t$ and
$(n_0-1)t$ follow the linear rule, which forces the required label of the step.

A \emph{center solution} consists of binary real elements of the sink bag and one request per arm (zero or a root,
with a menu label) satisfying the bag's equations with these traces; its label is the sum of the real and requested
labels. Each packed circuit projects to a center solution with its marked label. A non-high root request is a
\emph{low use} of its arm, and a real element of the bag is a low use of itself; by rounding at fixed trace, the loads
of the projections are at most $6n_0$ on low uses of each arm and one on each real element. Any list of at most $\bar g$
center solutions, each using at most one root per arm, with pairwise disjoint low uses, can be added and lifted to a
binary kernel vector, by rule (b) and trace matching; its label, the sum of theirs, lies in $\Sigma$. Hence there are no $\bar g^2$ marked center solutions with pairwise disjoint low
uses, even with repetitions: $\bar g$ of them would have equal marked label, and their sublist sums would put its cyclic
subgroup into $\Sigma$, hence into $G_1$.

\emph{Matrix bag.} Only tree edges with empty or singleton separators occur, and the rank is at most ten. Split each projected vector
conformally in the bag, keeping a marked circuit together with its attached labels (every used element occurs with
absolute value one). Each such circuit uses at most eleven elements, by nullity one. Choose such circuits greedily with
disjoint low uses: each choice excludes only bounded weight, and a choice without low uses can be repeated. Divergent
weight would give $\bar g^2$ of them, contradicting the bound.

\emph{Graphic bag.} At a directed virtual triangle the net inflows of its arcs are the trace entries up to order and a
common sign, so each root acts as a directed transfer between two terminals; a tree edge with a singleton separator gives transfers between
the two ends of its arc. Build a network: keep the real arcs; make $m_0+1$ parallel copies of each high transfer, with its
(unique) label; for low transfers give each terminal of each arm a private departure arc to a new vertex and a private
arrival arc from another new vertex, with label zero, and join these inner ends by an arc for every low transfer and
label option. In a binary circulation of this network the selected low transfers at an arm have distinct tails and
distinct heads, so the net imbalance at the arm is zero or one root on at most three terminals. Rule (a) combines their
labels, rule (b) allows all high copies by the choice of $J_0$, and any integral trace of sum zero is produced on the
triangle by $(0,-t_2,t_1)$. So \emph{every binary circulation has a label in $\Sigma$}. Each packed projection routes as
such a circulation, with bounded loads except possibly on high copies.

In the line digraph of this network (arcs as vertices, transitions labeled by the label of the departing arc), vertex-
disjoint simple cycles give binary circulations, so all their packing labels lie in $\Sigma$. By
\cref{thm:cycles:words}(ii), after deleting at most $m_0$ vertices the labels of cycle packings form a subgroup; it lies in
$\Sigma$, hence in $G_1$. A packed projection that avoids the deleted low and real arcs can replace deleted high copies by
surviving ones, using at most one copy per high transfer. Splitting the resulting circulation into arc-disjoint cycles
gives a surviving packing of its marked label, which is impossible. So every packed projection meets one of the at most
$m_0$ deleted low or real arcs, and their bounded loads bound the packed weight, contradicting divergence.

\emph{Cographic bag.} Here the bag is the tension space of a connected directed graph whose virtual triangles are
all-in or all-out stars of degree three. Delete the virtual star centers; they are pairwise nonadjacent, and the
trace at a star is, up to sign, the vector of cyclic differences of the three neighbor potentials. A center
solution is therefore given by integral vertex potentials (tension head minus tail on the real arcs). For a packed
circuit all these differences lie in $\set{-1,0,1}$, the graph of retained arcs and of the comparisons within
triples is connected, and splitting the potentials into upper thresholds would split the circuit or leave an
unmarked part. So after subtracting the minimum the potentials are $0/1$. We call a $0/1$ potential a \emph{cut}.

\emph{Cuts as upsets.} We represent the cuts and their requests by order constraints on bits, adding auxiliary
bits, with labels additive in the bits. A real arc imposes ``tail at most head'' and contributes its label times
the difference of the two bits. At a triple, restore the star center as one private bit $x_0$; if a linear map
$\Upsilon_0$ reads the trace from the three terminal bits $x_1,x_2,x_3$, then
$\Upsilon_0(x)=\sum_i(x_i-x_0)\Upsilon_0(e_i)$, because $\Upsilon_0$ vanishes on constants. Put the menu for the root
$\pm\Upsilon_0(e_i)$ on the pair $(x_i,x_0)$ for $x_i-x_0=\pm1$, with label zero at difference zero. Taking $x_0$ to
be the majority bit, at most one difference is nonzero, so every requested label is realized. Conversely, any
simultaneous choices on the three pairs have total trace zero or a root, and the coupling rules give a valid
label. The two ends of a tree edge with a singleton separator form such a pair as well, with the menu of that tree edge, and are handled by the
same rule. On a pair $(x,x')$, impose equality if neither direction is available; if both are available the label is
linear in $x'-x$, since opposite menus are singletons with opposite labels; if only $x\le x'$ is available, insert
a monotone path from $x$ to $x'$ with one edge per menu option, each contributing its label times its bit
increment, so that exactly one edge rises when $x'-x=1$. Contract mutually implied bits and add their
coefficients. The admissible assignments are exactly the \emph{upsets} of the resulting finite poset, and the
label of an upset is the sum of the coefficients of its elements; both constant cuts have label zero. Each packed
circuit extends to an upset, choosing the majority at each triple. For each oriented pair using a low root the
packed weight is below $n_0$, since this was the whole trace of the arm; the same holds for real arcs.

In any upset all nonzero differences $x_i-x_0$ at a triple have the same sign, so any subset of its requests sums
to zero or a root, and the low requests can be combined into one menu choice. Hence up to $\bar g$ upsets can be added
with their labels and lifted to a binary kernel vector whenever no real arc changes in two of them and no arm has low changes in
two of them; the other requests use at most $3\bar g\le J_0$ high roots per arm.

\emph{Distances and heights.} For two elements $i,j$ of the poset let $\varrho(i,j)$ be the packed weight of the
upsets that separate them; this is a pseudometric. Give each packed upset an adjusted weight between half its
weight and its weight, and let $\eta(i)$ be the sum of the adjusted weights of the packed upsets containing $i$.
Heights respect the order, and
\[
  |\eta(i)-\eta(j)|\le\varrho(i,j),\qquad \varrho(i,j)\le2|\eta(i)-\eta(j)|\quad\text{if $i,j$ are comparable,}
\]
since comparable elements are separated only in one direction. \emph{Clipping} an upset to a closed interval of
heights keeps its elements in the interval, removes the lower ones and adds all higher ones; the result is an
upset. A low pair change or a real arc used by a clipping has both ends within $n_0$ of the interval. Indeed, let the
clipping to $[a,b]$ contain $j$ but not $i$, so that $\eta(j)\ge a$ and $\eta(i)\le b$. Either both lie in the interval,
or $\eta(i)<\eta(j)$; then $\eta(j)-\eta(i)$ is at most the packed weight of the upsets containing $j$ but not $i$, all
of which use this low direction or this real arc, so it is below $n_0$ by the load bound. All pairs at a triple
contain its private center bit $x_0$, so two clippings with low requests on one arm have $x_0$ within $n_0$ of both
intervals. Hence clippings to intervals pairwise separated by more than $2n_0$ can be lifted simultaneously, up to $\bar g$
at a time. Fewer than $\bar g^2$ such separated intervals admit clippings of marked label (otherwise $\bar g$ of them
have equal marked label, whose cyclic subgroup would lie in $\Sigma$).

\emph{Essential classes.} Call an element \emph{essential} if its coefficient lies outside $G_1$.

First, any fixed number of pairs of elements at divergent distances can be separated divergently in height. Let there be
$l>0$ pairs. Start with all adjusted weights equal to half the weights. For each pair $(i,j)$ fix the orientation in which
the upsets separating it carry at least half of $\varrho(i,j)$, and add to the weights of these upsets the same fraction,
chosen from $0,\frac1{2l^2},\dots,\frac{l}{2l^2}$, of their original weights. Distinct pairs may share upsets, but each
upset receives at most $l\cdot\frac l{2l^2}=\frac12$ of its weight, so the adjusted weights stay in the allowed range. With the
other fractions fixed, each step of the fraction of the pair $(i,j)$ changes $\eta(i)-\eta(j)$ by at least
$\varrho(i,j)/(4l^2)$ in one direction, so at most one of the $l+1$ values gives $|\eta(i)-\eta(j)|<\varrho(i,j)/(10l^2)$.
Each pair thus excludes at most $(l+1)^{l-1}$ of the $(l+1)^l$ grid points, and some grid point is good for all $l$
pairs simultaneously. Then $|\eta(i)-\eta(j)|\ge\varrho(i,j)/(10l^2)$ diverges for every pair.

There are no $\bar g^2$ essential elements at pairwise divergent distances. Otherwise separate their heights as above, and
for each of them consider its strict upper set and its principal upset, both clipped to its own height; the two labels
differ by its coefficient, which is outside $G_1$, so one of them is marked, and these clippings use pairwise separated
intervals, against the bound on separated intervals. Hence, on a subsequence, fewer than $\bar g^2$ balls of some bounded
radius cover the essential elements: otherwise choosing greedily outside the previous balls, with radii tending to
infinity, would give the prohibited configuration. Take their centers, stabilize their pairwise distances as bounded or
divergent, and merge classes at bounded distance (the triangle inequality). We obtain fewer than $\bar g^2$
\emph{essential classes} of bounded diameter. Separating representatives as above makes the heights of different essential classes
pairwise divergent, while each essential class has bounded height spread by $|\eta(i)-\eta(j)|\le\varrho(i,j)$.

\emph{Strips.} Around each essential class take $\bar g^2$ thresholds on each side, outside its height range and avoiding the heights
of elements, with consecutive gaps between $3n_0$ and $4n_0$, the first gap being measured from the class. A threshold
(the set of all elements above a height) is a clipped upset. On each side, $\bar g$ of the $\bar g^2$ thresholds have the same
label; this label lies in $G_1$, since all sublist sums of these $\bar g$ thresholds lift simultaneously (their intervals are
separated) and so the cyclic subgroup it generates lies in $\Sigma$. The innermost selected threshold on either side
bounds a \emph{strip}. Strips have bounded height width and, eventually, each contains only its own class of essential
elements.

Let $X_0$ be an upset of the order induced on a strip. Adding all elements above the strip gives a clipped upset $X_0^+$,
since heights respect the order. Adding to $X_0^+$ the $\bar g-1$ selected thresholds beyond the upper end of the strip
(the companions of its upper bounding threshold), all of which lift simultaneously with $X_0^+$ by the spacing, gives a
label in $\Sigma$ equal to the strip sum of $X_0$ plus the label of $X_0^+$ outside the strip plus $\bar g-1$ copies of the
common threshold label. The part outside the strip is the upper bounding threshold, so the total is the strip sum of $X_0$
plus $\bar g$ copies of that label, that is, the strip sum of $X_0$ itself, as $\bar g$ kills labels. So \emph{the sum of the
coefficients of $X_0$ lies in $\Sigma$}. In the same way, using the lower bounding threshold and its companions, the sum
of the negated coefficients of the elements of the strip omitted by $X_0$ lies in $\Sigma$. Subtracting the two bounding
threshold labels, which lie in $G_1$, shows that the total sum of the coefficients of a strip lies in $G_1$.

\emph{Pins.} We use the following observation: \emph{in a finite poset
with labels in $G$ whose upset sums lie in $\Sigma$, at most $\bar g-1$ elements meet every upset of label outside
$G_1$.} Grow an antichain $Y$ from the empty set, and call an element eligible if it lies outside the down-closure
of $Y$ and its label is not a period of the set $\Sigma_Y$ of subset sums of the labels of $Y$; while possible, add a
maximal eligible element. Each addition makes $\Sigma_Y$ strictly larger and keeps its periods, so eligibility only
shrinks and $Y$ stays an antichain; after at most $\bar g-1$ steps every element outside the down-closure has its label
in the period group $\operatorname{Stab}(\Sigma_Y)$ of $\Sigma_Y$. The elements strictly above $Y$ form an upset with sum in
$\operatorname{Stab}(\Sigma_Y)$, and adding subsets of $Y$ realizes all of $\Sigma_Y$ as upset sums, so
$\operatorname{Stab}(\Sigma_Y)\subseteq \Sigma_Y\subseteq\Sigma$ and hence $\operatorname{Stab}(\Sigma_Y)\le G_1$.
An upset missing $Y$ avoids its down-closure and has sum in $\operatorname{Stab}(\Sigma_Y)\le G_1$.

Apply this to the upsets of each strip and to its downsets with negated coefficients. An upset of marked strip sum
also has marked negated sum on its complement in the strip, since the two differ by the strip total in $G_1$, so it
separates an included pin from an omitted pin. Keep only pins that occur in inclusion-minimal marked sets. Each
such pin is comparable to an essential element of the strip (a minimal element of a minimal marked upset is
essential), so by the comparable-element inequality, the strip width and the diameter of the class, all kept pins of a
strip are at bounded distance from each other. Every packed upset has marked label, while all coefficients outside
the strips lie in $G_1$, so it has marked sum on some strip and separates one of the boundedly many pairs of pins
there. Summing the bounded distances of these pairs bounds the packed weight, which contradicts divergence. \qed

\subsection{Proofs of \texorpdfstring{\cref{lem:split:flat,lem:split:interior}}{Lemmas~\ref*{lem:split:flat} and~\ref*{lem:split:interior}}}\label{app:split:interp}

\begin{proof}[Proof of \cref{lem:split:flat}]
Induct on $k$; the case $k=0$ is trivial. Let $\mathcal P$ be the hull, of width $w\ge c_k=(4^k-1)/3$, and choose a
primitive integral direction of least width $w$, made the last coordinate $y$ by a unimodular change. The section
of $\mathcal P$ at the integer level nearest the middle of the $y$-range is a nonempty rational polytope. For a
nonzero integral row $a$ in the other coordinates, minimizing the width of $(a,t)$ over real $t$ gives at least
$w/2$ (rounding $t$ changes the width by at most $w/2$). The width is a maximum of finitely many affine functions of
$t$ that tends to infinity in both directions, so the minimum is attained. At a minimum some maximizing and some
minimizing point of $(a,t)$ have the same height: the heights on the face of maximizing points and on the face of
minimizing points form two closed intervals, and if these were disjoint, all active differences would have slopes of
one strict sign and a small change of $t$ would decrease the width. These two points differ by at least $w/2$ in
direction $a$. Moving both toward a common extreme point to the section keeps a fraction
at least $(w-1)/(2w)$, so the section has width at least $(w-1)/4\ge c_{k-1}$, and induction gives an integer
point.
\end{proof}

\begin{proof}[Proof of \cref{lem:split:interior}]
Every point of $\mathcal P\cap(t+S\Z^k)$ is the level of a point of $X$, by \cref{lem:split:interp} with period
$S$ and zero price. Fix $\omega\in FX$. Since $S'\equiv1\pmod S$, the point $\omega+S'(t-\omega)$ is congruent to $t$ modulo $S$
and to $\omega$ modulo $S'$; applying \cref{lem:split:flat} to $(\mathcal P-\omega-S'(t-\omega))/(SS')$ gives a level
$\omega_1\in\mathcal P\cap(t+S\Z^k)$ with $\omega_1\equiv \omega\pmod{S'}$, attained by a point of $X$. If $\omega_1\ne \omega$, write $\omega-\omega_1=n\zeta$
with $\zeta$ primitive and $S'\mid n$, split the difference of the two lifts by the splitting bound, group the parts
into zero-label groups of at most $|G|$ parts, and take whole lots of groups with total multiplier $lSn/S'$. Adding
them to the lift of $\omega_1$ gives a point of $X$ of level $\omega_2=\omega_1+\frac{lS}{S'}(\omega-\omega_1)\in t+S\Z^k$. Thus
$\omega=\omega_2+\eta(\omega_2-\omega_1)$ with $\omega_2,\omega_1\in\mathcal P$, which proves the first inclusion. If
$z+\eta(\mathcal P-\mathcal P)\subseteq\mathcal K\subseteq\mathcal P+\eta(\mathcal P-\mathcal P)$, cancelling the
maximum of every linear form on $\eta(\mathcal P-\mathcal P)$ shows that $z\in\mathcal P$, and the first sentence
of this proof gives $z\in FX$.
\end{proof}

\subsection{Proofs for \texorpdfstring{\cref{thm:split:equiv,thm:split:main}}{Theorems~\ref*{thm:split:equiv} and~\ref*{thm:split:main}}}\label{app:split:main}

Two observations are used repeatedly. First, signing, repeating and restricting columns keep the hypotheses: on a
column restriction keep independent rows of $T$ and use lattice coordinates of the restricted level span, put on
the first $k'$ axes by a unimodular change $U$, so that the other rows of $UF$ vanish on the kernel of the restriction.
A maximal minor of the new pair is, up to sign, the determinant of the new levels of $k'$ fundamental kernel vectors at
a column basis $I$ of the kept rows. Extend $I$ to a column basis of $T$, at which these vectors are still fundamental,
and add $k-k'$ fundamental kernel vectors at the extended basis so that the $k$ levels are independent. In the
coordinates given by $U$ the matrix of these $k$ levels is block triangular, with the restricted determinant and an
integral matrix of nonzero determinant on the diagonal, and its determinant is, up to sign, a maximal minor of $[T;F]$.
So every restricted maximal minor divides a maximal minor of $[T;F]$, and the minor bound $D$ survives. Second, a lift of an
integral level with entries in $[0,1/m]$ that is a vertex of this box with the level fixed has entries in
$(D!\,m)^{-1}\Z$, by Cramer's rule on a basis of $[T;F]$; in particular, along a sequence of lifts with entries
tending to zero, any bounded set of coordinates can be forced to zero while keeping such lifts (minimize their sum
at cap $1/m$ with $m$ growing slowly; the minimum is below $1/(D!\,m)$, hence zero).

\emph{Bounded width with a margin lowers the rank.} Suppose $\ker T$ contains a point with entries in
$[\vartheta,1-\vartheta]$ and $\mathcal K$ has width at most $w_0$ in the direction of a nonzero integral row $a$.
By linear programming duality,
\[
  \min_\pi\norm{aF-\pi T}_1=\max\set{aFx:Tx=0,\ \abs{x}\le\ones}\le w_0/(2\vartheta),
\]
the inequality by perturbing the margin point by $\pm\vartheta x$. Moving an optimal $\pi$ in the common kernel of
the zero residual columns until they span the row space of $T$ keeps the objective (it is locally affine at a
minimum), and then $\pi$ is integral by the TU basis. So the residual $aF-\pi T$ is integral with $\ell_1$-norm at
most $w_0/(2\vartheta)$, and deleting its support, a bounded set of columns, makes $aF$ vanish on the kernel of the
restriction: the rank of the level map drops.

\emph{Affinely spanning integer points.} Let $c_{k'}=(4^{k'}-1)/3$. A rational polytope in $\R^{k'}$ of width at least
$4c_{k'}$ contains $k'+1$ affinely independent integer points. Indeed, in each nonzero integral direction $a$, the copies
of the polytope scaled by $\frac14$ about a point maximizing $a$ and about a point minimizing $a$ have width at least
$c_{k'}$, so they contain integer points by \cref{lem:split:flat}. These have different values of $a$, since the
two copies are separated in direction $a$. If all integer points of the polytope lay in a proper affine subspace, it
would have a nonzero integral normal $a$ (by rational elimination), and $a$ would be constant on them, a contradiction.
In particular such a polytope contains a nonzero integer point.

\begin{proof}[Proof of \cref{thm:split:equiv}]
\emph{(3)$\Rightarrow$(2).} Fix an integer $M_1\ge1/\rho$. If $\mathcal K$ has
width at least $4c_{k'}M_1s k'd$, choose $k'+1$ affinely independent integer points $\omega_0,\dots,\omega_{k'}$ in
$\mathcal K/(M_1s k'd)$, by the affine form above. For integers $0\le j_i\le d$ the points $s(k'd\omega_0+\sum_ij_i(\omega_i-\omega_0))$ lie in $\mathcal
K/M_1$ by convexity, hence are levels of kernel points bounded by $\rho$ with levels in $s\Z^{k'}$, hence
lie in $\mathcal A$ by (3). They form the image of the grid $\set{0,\dots,d}^{k'}$ under an invertible affine map,
on which no nonzero polynomial of degree at most $d$ vanishes. Since $\mathcal K=\operatorname{conv}\mathcal A$,
this gives (2), with the largest constant over the ranks $k'\le k$.

\emph{(2)$\Rightarrow$(1).} The product of the $d$ affine forms of a cover is a nonzero polynomial of degree $d$.

\emph{Splitting from rounding at lower ranks.} Assume (3) at all ranks below $k''$, for some $k''\le k+1$ (rank zero
holds trivially with the zero vector). We verify the test of \cref{lem:split:tests} for $Y=\ker_\Z T$ and a level map
with $k''$ rows. In a longest conformal partition every part is a signed positive circuit after reorienting
columns. Choose parts with independent levels, at most $k''$ of them, and on their union take one copy of each
column per occurrence, oriented by the partition, so that the chosen parts partition the all-ones word of the copies.
At most $k''$ positive circuits of the copies are pairwise disjoint, since otherwise these circuits and a
decomposition of the rest of the ones vector would lengthen the partition. By \cref{thm:split:circuits} the
fractional packing of positive circuits of the copies is at most a constant $A_0$. Unless the rank already dropped
on the copies, $\tau\mathcal K$ contains no nonzero integral level for $\tau=1/(2A_0D!)$: a lift bounded by $\tau$
of such a level dominates a mixture of nonnegative lifts with independent support, each of which, multiplied by $D!$, is
integral and contains a positive circuit. Weighting one such circuit per lift by its mixture weight divided by
$D!\tau$ gives a fractional packing of weight $2A_0$, which is impossible. Hence $\mathcal K$ has width below
$4c_{k''}/\tau$, since otherwise $\tau\mathcal K$ would contain a nonzero integer point by the affine form above. Half
the ones vector is a kernel point with margin $\frac12$, so by the paragraph on bounded width with a margin, deleting a
bounded number $b$ of copies lowers the rank. This persists after the extra signs of the test, which only change
column signs.

\emph{Rounding on families whose rank drops.} We show that on the family of all pairs $T,F$ so obtained (all choices of
parts, copies and signs), rounding (3) holds with constants depending only on $k''$ and $D$. Otherwise, since a single
successful pair $\rho=1/j$, $s=j!$ already gives (3), there are for every $j$ a member of the family and a kernel
point $x_j$ with $0\le x_j\le\frac1j\ones$, level in $j!\,\Z^{k''}$ and level not in $\mathcal A$. Along this sequence,
the second observation forces the $b$ copies whose deletion lowers the rank to zero while keeping lifts of the same
levels with entries tending to zero. On the remaining copies keep independent rows of $T$ and pass to lattice
coordinates of the restricted level span; by the first observation the new pair has fewer level rows and the minor
bound $D$, and the unimodular change keeps the levels divisible by $j!$. Rounding at that lower rank, with its uniform
constants, applies once the cap $1/m$ of the new lifts is below its threshold and its modulus divides $j!$, and it gives a binary kernel vector of the
restriction with the same level. Extended by zeros, it is a binary kernel vector of $T$, so the level lies in
$\mathcal A$, a contradiction. Now the test holds:
put the small coefficients of the test on their parts with the requested signs, round, and sum the selected signed
copies back. The result has the required level and lies between the negative and the positive sums of parts. \Cref{lem:split:tests} gives a splitting bound for all pairs with $k''$
rows. With $k''=k+1$ this is the last assertion.

\emph{(1)$\Rightarrow$(3).} We prove (3) at rank $k'\le k$ by induction on $k'$, assuming it below $k'$. By the
previous step there is a splitting bound $B$ at rank $k'$. Suppose (3) fails at rank $k'$ for all $\rho=1/i$ and
$s=i!$: there are kernel points with entries tending to zero whose levels $\omega$, divisible by $i!$, are not in
$\mathcal A$. Fix the level and impose the cap $1/m$, with $m\to\infty$ so slowly that $m$ times the original
largest entry tends to zero. Bounded deletions cannot lower the rank along a subsequence, since otherwise the
second observation would force them while keeping vanishing lifts, and rounding at the lower rank would apply. Take
a vertex lift $x$ at cap $1/(2m)$ and restrict to its support; the rank stays full, for the same reason. Then $mx$
has entries in $[\vartheta,1-\vartheta]$ with $\vartheta=1/(2D!)$, and the width of $\mathcal K$ on this support
tends to infinity by the paragraph on bounded width with a margin. By (1), the number of hyperplanes needed to cover $\mathcal A$ tends to
infinity. Put $S=2(k'+1)B\cdot B!$. Among the $S^{k'}$ residue classes of $\mathcal A$ modulo $S$ take one, of
residue $t$, whose hull $\mathcal P$ has the largest width; this width tends to infinity, since otherwise every
class would lie on boundedly many hyperplanes. Every point of $\mathcal P$ in $t+S\Z^{k'}$ is attained, by
\cref{lem:split:interp} with trivial label and zero price. Put $S_1=2S+1$. In each direction, quarter-size copies of
$\mathcal P$ about its two extremes contain levels congruent to $t$ modulo $S$ and to $0$ modulo $S_1$ (subtract
$S_1t$, divide by $SS_1$ and apply \cref{lem:split:flat}), and these are attained. For such a level $\omega'\ne0$ with
coordinate gcd $n'$, divisible by $S_1$, split its word. Grouping equal multipliers $j$ into lots of $B!/j$ parts
leaves fewer than $B\cdot B!$ units outside whole lots, so whole lots of total multiplier $Sn'/S_1$ can be selected.
This gives a word of level $S\omega'/S_1$ in the zero class. Hence the hull $\mathcal P_0$ of the zero class has width at
least $S/(2S_1)$ times that of $\mathcal P$. Fix $l$ with $\eta=(S+1)/(lS)\le\vartheta$. Eventually $m\omega\in S\Z^{k'}$
and $m\omega+\eta(\mathcal P_0-\mathcal P_0)\subseteq\mathcal K$, since adding scaled differences of binary lifts to $mx$
stays in the unit box. By \cref{lem:split:interior} (trivial group, unit box, residue zero), $m\omega\in\mathcal A$. For
$m\ge2$, selecting whole lots of parts of the word of level $m\omega$ with total multiplier equal to the gcd of $\omega$
attains $\omega$ itself, a contradiction.
\end{proof}

\begin{proof}[Proof of \cref{thm:split:main}\textup{(iii)}]
Suppose the width of $\mathcal K$ diverges while a primitive row $a$ has bounded range on $\mathcal A\cap Q\Z^k$
along a sequence. Fix a multiple $Q_1$ of $Q$ exceeding this range, label the columns by $F$ modulo $Q_1$, and give
them the values $aF$; a word of label zero has level in $Q_1\Z^k$ and lies in $\mathcal A\cap Q\Z^k$, so its value is
zero. Choose a prime $\varpi>\max(Q_1,D)$. By \cref{thm:split:words} the positive circuits of value nonzero modulo
$\varpi$ have bounded fractional packing, while \cref{lem:split:width} (with $D_T=1$ for the TU matrix $T$) forces a
diverging one.
\end{proof}

\begin{proof}[Proof of \cref{thm:split:main}\textup{(i)} and \textup{(ii)}]
Induct on $k$. For $k=1$ every signed circuit $c$ has $\abs{Fc}\le D$: completing all but one column of its support
to a column basis of $T$ and eliminating shows that $Fc$ is, up to sign, a maximal minor of $[T;F]$. A conformal
circuit decomposition of a kernel vector of level $n\zeta$, $\zeta=\pm1$, with $n>D$ therefore contains a circuit of
positive multiplier at most $D$; removing it and repeating gives the splitting bound $B=D$. For $k\ge2$, rounding
holds at all ranks below $k$ by induction, so \cref{thm:split:equiv} with parameter $k-1$ gives a splitting bound
at rank $k$. In both cases rounding at rank $k$ follows by the argument of the step (1)$\Rightarrow$(3) above, with
the cover hypothesis replaced by the width transfer (iii). Along the restricted sequence the width of $\mathcal K$
diverges, so by (iii) the hull of $\mathcal A\cap S\Z^k$ has diverging width, and the rest of that argument applies
verbatim with $\mathcal P_0=\operatorname{conv}(\mathcal A\cap S\Z^k)$.
\end{proof}

\subsection{Details of the proof of \texorpdfstring{\cref{thm:box:whole}}{Theorem~\ref*{thm:box:whole}}}\label{app:box:whole}

\emph{Offsets.} Fix a block with its local TU system $[M_i\ F_i]$ from \cref{thm:signed:three}, with the
physical columns first. Choose a square nonsingular submatrix $M_{i,I}$, which exists because the trace is
determined by the physical coordinates. For the local offset $v_i$ choose $y^0$ with
$M_{i,I}\T y^0=\ell_I-v_{i,I}$ and put $v'=v_i+M_i\T y^0$, $\alpha=F_i\T y^0$. The points of the block
are $x=v'+M_i\T y$ with trace $\alpha+\xi$, $\xi=F_i\T y$, and $y$ is integral when $x$ is, with $\norm
y_\infty$ bounded by $N$ times the box width (the inverse is ternary). Reject a nonintegral $v'$. The variables
$(x-v',\xi,y)$ satisfy a TU system, so for every $\xi$ in the polynomial range and every label the table entry is one
call of \cite[Theorem~1.1 and Corollary~5.4]{GroupIP}.

\emph{Components.} Let $H'$ be the link graph of the three-terminal system. A block with an empty list ($r=0$)
lies in no component of $H'$. A block with $r\ge1$ has at least two terminals and at most one ground terminal
(\cref{thm:signed:three}(i)), and any two of its nonzero terminals are linked, so its nonzero terminals lie in one
component of $H'$; we say that the block lies in this component. In the kernel description of
\cref{thm:signed:three}(ii) a ground terminal enters no balance, so a block lying in a component $C$ contributes only
to the balances at vertices of $C$. In the row-space description it reads only the potentials of vertices of $C$,
since a ground terminal has value $0$. A block with $r=0$ has trace zero and meets no vertex. Hence $R$ is
the coordinate direct sum of its parts, one for each component of $H'$, on the coordinates of the blocks lying in
it, and one for each block with $r=0$. The offset, the box and the profit split over the parts, and the label is
the sum of the labels of the parts. We solve every part for every label of $G$, keeping the best profit and a
witness, or infeasibility. The label tables are combined as in the proof of \cref{thm:box:whole}, starting from the entry of label $0$
and profit $0$, in $O(g^2)$ operations per part, and the parts number at most the blocks plus the vertices. No part is unbounded, since the box
is finite after localization. For a block with $r=0$ the label table is its table at trace zero, found above by $|G|$ calls of
\cite[Theorem~1.1 and Corollary~5.4]{GroupIP}. It remains to solve one component $C$
for one label. By the minor formula of \cref{thm:signed:three}(iii) and $\mur\le2^q$, the sum of $q_{C'}-\eta_{C'}$
over the components $C'$ of $H'$ is at most $q$, and every term is nonnegative, so $q_C\le q+\eta_C\le q+1$, and
$q_C\le q$ if $C$ has a grounded vertex.

\emph{Kernels.} The balances of the traces $\xi$ at the vertices of $C$ must equal the negatives of the
contributions of the offsets $\alpha$, which are integral or the instance is infeasible. Place the ground terminal
of a block lying in $C$ at position $j\in\set{0,1,2}$ of its list at a new vertex $d_j$ with sign $+1$, and
enumerate the demand of each $d_j$ in its range, which is polynomial in $N$ by the bound on the traces. Placements
within a block stay at distinct vertices. If $C$ has a ground terminal, the block carrying it has a nonzero
terminal at a grounded vertex of $C$, so $\eta_C=0$ and $q_C\le q$. A family of vertex-disjoint unbalanced cycles after the
placement has at most three members through $d_0,d_1,d_2$, and deleting these vertices leaves the links of $C$, so
it has at most $q+3$ members. If $C$ has no ground terminal, no vertex is added and $q_C\le q+1$. So
\cref{thm:pot:balances} applies with the packing bound $q+3$, once for each enumerated triple of demands.

\emph{Row spaces.} We need potentials $\varphi\in\Q^{V(C)}$ with $\cycd\varphi=\alpha+\xi$ at every block lying in
$C$, with $\xi$ integral, where $\cycd\varphi$ is the trace of \cref{thm:signed:three}(ii): the successive
differences of the terminal values (cyclic for $r=2$), a terminal $\epsilon e_v$ having value $\epsilon\varphi_v$ and $0$ having value
$0$. A block has at most three terminals, so the difference of any two of them is, up to sign, a coordinate of its
trace. Hence every link $uv$ of $C$, between terminals $\epsilon_ue_u,\epsilon_ve_v$ of one block, fixes
$\epsilon_u\varphi_u-\epsilon_v\varphi_v$ modulo one by a coordinate of $\alpha$, and every difference with a ground
terminal fixes some $\pm\varphi_v$ modulo one. Fix a spanning tree of $C$ with root $o$. Along the tree,
$\varphi_v-s_v\varphi_o$ is known modulo one for a sign $s_v\in\set{\pm1}$. Substituted into a link outside the tree the root coefficient is
$\epsilon_us_u-\epsilon_vs_v\in\set{0,\pm2}$, and into a ground difference it is $\pm1$. If one of these
coefficients is nonzero, the congruences leave at most two values of $\varphi_o$ modulo one, and we test all
congruences in each case. If all vanish, the root is free: translating it moves every potential by its signed
shift and changes no trace, so we translate it to zero. In each case write $\varphi=\varphi^0+z$ with a rational
solution $\varphi^0$ of the congruences and integral $z$, and for a free root also fix $z_o=0$ by two unary
readings. A block with $r=2$ places its table on the terminals in the order $(a_1,a_2,a_0)$ and one with $r=1$ in
the order $(a_1,a_0,a_0)$, so that the trace $\cycd$ of \cref{thm:pot:potentials} is the trace
$(\theta_{i1},\theta_{i2},-\theta_{i1}-\theta_{i2})$, respectively $(\theta_i,-\theta_i,0)$, of
\cref{thm:signed:three}(ii); a terminal $0$ is a zero terminal. In each surviving case translate the table of
each block by $\alpha-\cycd\varphi^0$, which is integral of sum zero by the congruences: its entry at the trace
$\xi$ is placed at $\xi+\alpha-\cycd\varphi^0=\cycd z$. The translated table has one option per label at each
translated trace, and translation preserves the domains and root inequalities, so \cref{thm:pot:potentials} is
applied to the integral potentials $z$ and the translated tables. The pair signs are the link signs and unary readings give no edges, so the signed graph of this system
is $C$, with at most $q+1$ vertex-disjoint unbalanced cycles. The system is bounded: every trace has a bounded
range, so along the tree every $z_v-s_vz_o$ is bounded; and $z_o$ is fixed for a free root, while otherwise a trace
coordinate with nonzero root coefficient $c\in\set{\pm1,\pm2}$ bounds $cz_o$ by the same substitution. So
\cref{thm:pot:potentials} applies with the packing bound $q+1$ and $\nu=1$; for each label we keep the better of the
at most two cases. \qed

\subsection{Proof of \texorpdfstring{\cref{lem:box:pins}}{Lemma~\ref*{lem:box:pins}} (few zero pins)}\label{app:box:pins}

\emph{Reductions.} A packing bound $q$ on the link graph gives
$\mur(R)\le2^q$ (\cref{lem:box:minors}), so it suffices to treat the bound $D$. Replace the system by the
three-terminal system of \cref{thm:signed:three}, on the same columns. By its minor formula, the sum over components
of $q_C-\eta_C$ is at most $\log_2D$. Each component with an unbalanced cycle contains a nonempty block (a link needs
terminals of positive rank). The kernel splits over the components and over the individual blocks with empty terminal lists, whose exports are zero: for $z\in\ker M_i$ the vector $Pz$ lies on
the terminal vertices of block $i$, which are pairwise linked. So the ones vector of the system, restricted to all
block columns of a component with an unbalanced cycle, lies in $R$ and is a nonzero word; these words are disjoint, so there are at most
$c$ such components and the total unbalanced-cycle packing of the new link graph is at most $q_0=\lfloor\log_2D\rfloor+c$.

\emph{Exports.} A \emph{binary private vector} of a block is a binary vector $z$ on its columns with $M_iz=0$, for its
private matrix $M_i$, extended by zeros; its \emph{export} is $Pz$. Since $\ones\in R$, the ones vector of each block is
a binary private vector. In each nonempty block decompose the ones vector into disjoint binary circuits: inside a nonzero binary
kernel vector, a minimal support of a nonzero nonnegative kernel vector carries a one-dimensional kernel, whose
generator has entries in $\set{0,\pm1}$, so it is the indicator; subtract it and repeat. The exports $Pz$ of these
circuits are zero or differences of terminals and sum to zero over all blocks, since $P\ones=0$. Disjoint subfamilies with zero
sum lift to disjoint nonzero words, so the exports split into at most $c$ minimal nonempty zero sums. In one of them,
pair opposite ends at every vertex; by minimality the resulting graph on the exports is connected, so it is a path, a
cycle or a single zero export. Hence there are at most two unary exports per zero sum, and at most four ends at each
vertex: three transitions through one vertex would give two arrivals of equal sign, between which a proper nonempty
zero sum could be cut out. So there are at most $2c$ unary exports and at most $4c$ ends at each vertex. These bounds
hold for every such decomposition.

\emph{Choosing the decomposition.} Choose it to expose all terminals that matter: if a block's circuits touch exactly
two of its terminal vertices but some binary private vector of the block has a nonzero export at some other terminal vertex,
decompose that vector and its complement instead. Take all pair exports as the edges of a signed graph on $V(H)$.
Leaving out the unary exports costs imbalance at most $2c$; the graph has at most $c$ disjoint words, by lifting, and
packing at most $q_0$, since its edges are links of the three-terminal system. The balancing part of
\cref{prop:cycles:balance} gives a switching $\psi\in\set{\pm1}^{V(H)}$ with at most $c_{\mathrm{bal}}=c_{\mathrm{bal}}(c,q_0,2c)$ bad edges.

Call a block \emph{exceptional} if it has a bad edge, or a \emph{possible unary export}, or a nonzero binary private
vector with zero export (a word of $R$). Here a block has a possible unary export if, for some binary private vector of the block, some
decomposition of that vector and of its complement in the ones vector into binary circuits has a unary export. There are
at most $c_{\mathrm{bal}}$ blocks of the first kind. For the second kind, refine the decomposition of the ones vector, in every such
block at once, by the decomposition of its witness and its complement. The result is a decomposition of the ones vector
of the whole system with a unary export in each of these blocks, and the exports paragraph bounds the unary exports of
every decomposition by $2c$, so there are at most $2c$ such blocks. For the third kind, witnesses in separate blocks are
disjoint nonzero words, so there are at most $c$ such blocks. Every other block uses only good pairs. If its circuits touch three terminal vertices, its pairs
connect them; if they touch two, all its pairs point the same way, since two opposite pairs would have zero export
together, and by the choice of the decomposition no binary private vector has a nonzero export at any other terminal vertex. (The re-chosen
decomposition still touches the two original vertices: every decomposition of the block's ones vector has the same
total export, and in the original one all pairs point the same way, so that total is nonzero at both, and the re-chosen one touches three terminal vertices.) In both cases the
pairs connect every terminal at which a binary private vector can have a nonzero export, and each of these pairs has opposite end signs after switching, so its switched export sums to zero. Here the \emph{switched export} of $z$ is $Pz$ with the
coordinate of each vertex $v$ multiplied by $\psi_v$; its coordinate sum is $\psi\T Pz$. So all touched
terminal signs agree after switching. Decomposing any binary private vector of the block and its complement into circuits then shows that its switched
export sums to zero. No circuit of such a decomposition has a unary export, since the block is not exceptional, so
each is a pair export between terminals at which binary private vectors of the block have nonzero exports. The two terminals of each such pair have equal switched
signs, so its switched export sums to zero.

\emph{The bound on the switched row.} Let $\pi_0=\psi\T P$. For a binary $x$ with $Mx=0$, only exceptional blocks
contribute to $\pi_0x$; each uses at most three terminal vertices, at each of which its export is at most $4c$ in
absolute value. So
\[
  |\pi_0x|\le m_0=12c\,(3c+c_{\mathrm{bal}})\qquad(Mx=0,\ x\in\set{0,1}^E).
\]
\emph{One dual solution.} Maximize $\pi_0z$ subject to $Mz=0$ and $-\ones\le z\le\ones$. Since $\ones\in R$ we have
$M\ones=0$ and $\pi_0\ones=\psi\T P\ones=0$, so with $x=(z+\ones)/2$ the problem is to maximize $2\pi_0x$ over $Mx=0$,
$0\le x\le\ones$. This TU system has binary vertices, so the optimum is at most $2m_0$. By linear programming duality there are $y$ and $\alpha,\lambda\ge0$ with
\[
  \pi_0=y\T M+\alpha-\lambda,\qquad \ones\T(\alpha+\lambda)\le2m_0,
\]
and they can be chosen integral: the dual is a TU system (transpose, signed repetition and unit rows preserve total
unimodularity), and a vertex of its feasible region with this objective has integral entries. Pin the support of
$\alpha+\lambda$, at most $2m_0$ coordinates. On every surviving private circuit $z$ we then have $\pi_0z=y\T Mz=0$, so
every surviving export is zero or a difference after switching by $\psi$. In the expansion of the proof of
\cref{lem:box:minors}, every cycle block is then balanced, so every nonzero maximal minor is $\pm1$. Normalizing on a
column basis gives TU equations, since every square submatrix either has a zero column (a unit column whose row it
omits) or extends, by the unit columns of its omitted rows, to a maximal minor equal to it up to sign.
Further zero pins (unit pivots) and column sign changes preserve TU. \qed

\subsection{Proof of \texorpdfstring{\cref{lem:box:rows}}{Lemma~\ref*{lem:box:rows}} (a TU section for row spaces)}\label{app:box:rows}

\emph{Potentials and their tests.} Work on $J$, with omitted copies held at zero. Every $y\in R'$ restricted to $J$
has $Cy=M\T\beta+P\T\phi$ with unique vertex potentials $\phi$ (the rows of $\mathfrak S$ are independent). In a closed bounded
box of copies a potential assignment $\phi$ lifts to a point of the box exactly when, for every circuit $z$ of
$\ker M$, the number $(Pz)\T\phi$ lies in the range of $z\T Cy$ over the box. This is Farkas' lemma for the
system $Cy-P\T\phi\in\row M$, whose obstructions are kernel vectors of $M$, and these are conformal sums of
circuits. Circuits of $\ker M$ have entries in $\set{0,\pm1}$, so for integral potentials and integral box bounds an
integral lift exists. On a binary vector of $R'[J]$ that is not the sum of two nonzero binary vectors of $R'[J]$
the potentials have absolute value at most one (they need not be integral). Indeed, work in the box between $0$ and
that vector $y$, so that the free copies are those in the support of $y$. Tests of length zero (no
free copy in the support of the circuit) identify potentials up to sign or force them to zero. If the largest absolute
potential exceeds one, keep one class of largest absolute potential, with its signs, at absolute value one, and set all
other potentials to zero. Every test still holds. Unary and doubled readings shrink toward zero. In a comparison with
another class the old maximizing term dominates, so the new value has the old sign and lies in the integral interval
of the test, which contains $0$, unless the old difference vanished; in that tie the old value, the sum of the
coefficients of the test over its free copies, is zero, so a test of positive length has coefficients of both signs on
its free copies and either unit fits. An integral lift of the new potentials is a binary vector between $0$ and $y$,
nonzero and different from $y$ because potentials are unique, and $y$ minus it is binary as well, a contradiction.
Partitioning a binary vector into such vectors bounds its potentials by $c$. Truncating real potentials toward zero to
integers preserves the tests on the box $[0,1]$, since their integral intervals contain zero, sums of terms of like
sign shrink, and differences of magnitudes keep their weak sign with size at most the old size rounded up. By
integral lifting, potentials on the box $[0,1]$ are at most $c+1$, and
applying this to $(\ones+y)/2$ bounds the potentials on the symmetric unit box by $c_\phi=3c+2$. This persists under
signing and zero pins.

\emph{The literal graph.} Form a graph on the literals $\pm a$ for $a\in V(H)$ and a self-opposite ground $0$. Each
circuit of $\ker M$ with nonzero export $\epsilon e_a-\epsilon'e_b$ (or $\epsilon e_a$) joins the literals
$\epsilon a$ and $\epsilon'b$ (or $\epsilon a$ and the ground), and also their opposites, by an edge whose length
is the number of unpinned copies in its support. On the symmetric unit box the tests say exactly that the values
$\pm\phi_a$ of literals differ along an edge by at most its length. Hence the distance from each literal to its
opposite is at most $2c_\phi$: otherwise distances from that literal, capped at $2c_\phi+1$, minus the distances at the
opposite literals, divided by two, pass all tests and give a potential above $c_\phi$. Literals at distance zero are
forced equal by the pins. A self-opposite class, including the class of the ground,
has value zero.

\emph{The graph used for cuts.}
Use the weighted literal graph only to obtain equalities and certificates for pins.
For cuts, take the quotient $H'$ of the \emph{full link graph} $(H,\sigma)$
from \cref{def:tools:system}. Delete vertices forced to zero as above.
Each remaining pair of opposite classes gives one vertex. Choose one class
as positive, switching the original vertex signs accordingly, and identify
the vertices in each class pair. Keep parallel edges and negative loops
(a negative loop counts as an unbalanced cycle of length one), and discard
positive loops. Thus distinct surviving vertices of one block are pairwise
adjacent even when some pairs do not occur as circuit exports.

Within a surviving class pair the zero-length identifications come from
actual circuit exports between vertices and hence from links of $H$.
They connect its vertices by paths that are positive after switching.
An unbalanced cycle of $H'$ therefore lifts to an unbalanced closed walk
of $H$ by joining successive edge ends inside their classes. Each such
walk contains an unbalanced cycle. Disjoint cycles lift on disjoint
vertex sets, so the packing bound $q$ persists.

To force one remaining vertex to zero, pin all unpinned copies used along
a shortest literal path to its opposite. There are at most $2c_\phi$
such copies. If the path reaches a class already forced to zero, stop
at its first such visit. Each traversed edge of positive length lies
in a block touching a surviving vertex within $2c_\phi$ steps of the
starting class in $H'$, since the zero-length steps are contracted and
every other step between distinct surviving vertices follows a link.
Recompute the identifications and quotient after each round of pinning.
New surviving classes are unions of old ones, connected by newly
zero-length paths, with every class forced to zero removed. The same
lifting argument thus applies from the new quotient to the old quotient
minus the removed vertices.

\emph{A balanced remainder gives a TU section.} Suppose further pins force zero on a set $\mathcal D$ of vertices
such that $H'-\mathcal D$ is balanced. First keep just the current pins and impose
$\phi=0$ on $\mathcal D$. Switch the remaining components so that every
surviving link is positive. Each circuit export in the remaining potential
coordinates is zero, a signed unit or a difference $e_a-e_b$.

Work first on the original coordinates $Cy$. An original column is pinned
exactly when \emph{all} its copies are pinned, since one free copy suffices
to realize any prescribed sum. In each block extend a basis of the pinned
private columns to a column basis of the private matrix. Clear the coupling
rows on this basis by private row operations. The pinned basis coordinates
are now private parameters set to zero. Each remaining pinned column depends
privately only on pinned basis columns. Its fundamental circuit has a
zero-length test, so the identifications and forced zeros already make its
export vanish. Deleting the pinned columns and the corresponding private
parameters leaves a TU chart of the private rows. The coupling columns off
the basis are the fundamental circuit exports. More generally, a circuit
of the remaining private matrix lifts to an original private circuit by
restoring coefficients on the pinned basis columns. These coefficients
are unique, and any dependence of smaller support would project to a
smaller dependence or lie in the pinned basis. Its export therefore
still has the stated form, regardless of which column basis is used.

The proof of \cref{lem:box:minors} gives absolute value one for every
nonzero maximal minor of this representation after deleting dependent rows.
Complementary charts $[I,A]$, $[-A\T,I]$ give TU equations for its row
space. Pulling these equations back to the free copies repeats and signs
columns, preserving TU. Finally impose the further pins by deleting columns
of the equations. These pins already force the imposed zeros on $\mathcal D$,
so the resulting kernel is exactly the required section.

\emph{Choosing a cut.} Let $\vartheta=1/(4D)$ and suppose first that the current lift $z$ has entries in
$[2\vartheta,\frac12]$ on the unpinned positions and that every unbalanced cycle of $H'$ has more than $32c_{\mathrm{cut}}$
edges, where, with $r$ the rank of $F_U$,
\[
  \rho_0=2c_\phi+3+\lceil c_\phi/\vartheta\rceil,\qquad a_0=(8q+1)(2\rho_0+3),\qquad c_{\mathrm{cut}}=1+\lceil2c_\phi ra_0/\vartheta\rceil .
\]
We construct $c_{\mathrm{cut}}$ cuts $\mathcal D_j$, each leaving a balanced graph, such that every vertex is within distance $\rho_0$
of at most $a_0$ of them; distances count edges. Take a shortest unbalanced cycle, of length $l>32c_{\mathrm{cut}}$, cover it by
eight balls of radius $\lfloor l/8\rfloor$ centered along it, and keep as \emph{patches} these balls enlarged by
$4c_{\mathrm{cut}}$. Each patch is balanced: a switching conflict along a shortest-path tree from its center gives an unbalanced
closed walk of length at most $2(\lfloor l/8\rfloor+4c_{\mathrm{cut}})+1<l$, hence an unbalanced cycle shorter than $l$.
Remove the vertices of the cycle and repeat; this happens at most $q$ times, since the removed cycles are
disjoint. The final remainder is balanced and is also a patch. Every ball of radius $2c_{\mathrm{cut}}$ lies in some patch:
in the enlargement of the balls of the first removed cycle that it meets, or in the remainder. For each integer
$c_{\mathrm{cut}}\le j<2c_{\mathrm{cut}}$ assign every vertex to the first patch whose complement is at distance more than $j$ from it, and
let $\mathcal D_j$ be the set of both ends of the edges joining differently assigned vertices. The components of
$H'-\mathcal D_j$ lie in single patches, so they are balanced. Ends of a cut edge have distances $j$ and $j+1$ to the
complement of the earlier patch, so a vertex within $\rho_0$ of $\mathcal D_j$ has that distance within $\rho_0+1$ of $j$.
There are at most $8q+1$ patches, so it is near at most $a_0$ cuts.

For the cut $\mathcal D_j$ pin all copies in blocks touching vertices within $2c_\phi$ of $\mathcal D_j$; by the path
certificates these pins force zero on $\mathcal D_j$. Every $w\in U$ with entries in $[\vartheta,1]$ on the current
support has a modification $w'$ satisfying these pins, with entries in $[0,2c_\phi]$, that differs from $w$ only in
blocks touching vertices within $\rho_0-2$ of the cut: set to zero the potentials within $2c_\phi+1$ of the cut, then
repeatedly set to zero any neighboring potential that is smaller in magnitude by at least $\vartheta$ than a potential
already set to zero. Potentials are at most $c_\phi$, so this stops after at most $\lceil c_\phi/\vartheta\rceil$ steps.
The tests hold for the new potentials: in blocks with both signs available the new interval contains
$[-2c_\phi,2c_\phi]$, one-sided tests had value at least $\vartheta$ and lose their dominant term only together with the
opposing one, and tests of length zero are unchanged. The box criterion then gives $w'$.

Suppose no cut keeps the level $F_Uz$ with a lift of entries at most $2c_\phi$. Then for each cut there is a functional
$f_j$, factoring through $F_U$, that is strictly larger at $z$ than at every lift allowed by the pins of
$\mathcal D_j$. Normalize its maximum over the symmetric unit box of the current section of $U$ to one, attained at
$v_j$; all normalizations below are over this box. The modification
of $w=z+\vartheta v_j$ has error $\xi_j=w-w'$ with $f_j\xi_j>\vartheta$, since $f_jw'<f_jz$ and $f_jw\ge f_jz+\vartheta$.
For every normalized functional $f$, however, $\sum_j\abs{f\xi_j}\le2c_\phi a_0$: after signing the errors, their sum is
a vector of $U$ in which every block is changed by at most $a_0$ of the errors, each with entries bounded by $2c_\phi$.
Leave a block unchanged whenever none of its surviving vertices is
affected. The surviving vertices of each changed block are pairwise
adjacent in $H'$, so every such vertex of a block changed by $\xi_j$
is within $\rho_0-1$ of $\mathcal D_j$, and a fixed vertex is within $\rho_0$ of at most $a_0$ cuts. Choose a basis of
the span of the $f_j$ among them, at most $r$ of them, maximizing the absolute determinant in their span; every $f_j$ is a combination of them with coefficients at most
one in magnitude, by Cramer's rule. Summing $f_j\xi_j$ over $j$ then gives $c_{\mathrm{cut}}\vartheta<\sum_jf_j\xi_j\le
2c_\phi a_0r$, which contradicts the choice of $c_{\mathrm{cut}}$. So some cut keeps the level, and its unpinned set is $J'$.

\emph{Obtaining the margin.} Let $\Pi_0=64c_\phi c_{\mathrm{cut}}$, which bounds the pins forcing all vertices of an unbalanced cycle
of length at most $32c_{\mathrm{cut}}$ to zero, and put $b_0=1+D\Pi_0$ and $c_{\mathrm r}=8c_\phi b_0^q$. If $x=0$, take $J'=\emptyset$ and $x'=0$. Otherwise pin the
copies of $J$ outside the support of $x$, start with $m=\lfloor1/\norm x_\infty\rfloor$
and move $mx$ within the unit box at fixed level to a vertex; its positive entries are at least $1/D$ by Cramer's
rule, and we pin its new zeros. If a short unbalanced cycle exists, choose its at most $\Pi_0$ forcing pins, replace
$m$ by $\lfloor m/b_0\rfloor$, and minimize the sum of the pinned positions at a vertex, at fixed scaled level. The
sum starts at most $\Pi_0/b_0<1/D$, so it becomes zero. Pin every new zero of the vertex and recompute the quotient. All vertices of
the selected cycle are now forced to zero. Disjoint unbalanced cycles in
the new quotient lift to cycles avoiding the selected one in the old
quotient. Adding that cycle proves a strict drop in the packing bound. After at most $q$ such steps
$m\ge1/(2b_0^q\norm x_\infty)$, and $z=my/2$, with $y$ the current vertex divided by $m$, satisfies the hypothesis
of the cut argument. Rescaling its output by $2/m$ gives $x'$ with $\norm{x'}_\infty\le c_{\mathrm r}\norm x_\infty$. \qed

\section*{Use of AI and formal verification}
\phantomsection\addcontentsline{toc}{section}{Use of AI and formal verification}
The results and proofs in this paper were derived with the help of AI agents, which also assisted in drafting the first versions of the manuscript.
The authors directed the work and take full responsibility for its content and all statements therein.

The following index links to the statements and proofs formalized in Lean~4.
\par\noindent{\footnotesize\url{https://github.com/JonathanBodine/group-optimization/blob/main/lean/general-delta/PAPER.md}}

\begingroup
\small\raggedright
\printbibliography[heading=bibintoc]
\endgroup
\end{document}